\documentclass[11pt,a4paper,oneside,openany]{book}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,textwidth=155mm,top=26mm,bottom=26mm,headheight=15pt,headsep=8mm,footskip=13mm]{geometry}
\usepackage{amsmath,amsfonts,amssymb,amsthm,mathtools}
\usepackage{xcolor,booktabs,tabularx,longtable,array,fancyhdr,enumitem}
\usepackage{graphicx}
\usepackage[hypertexnames=false]{hyperref}
\ifdefined\pdfglyphtounicode
\begingroup
\let\mapglyph\pdfglyphtounicode
\def\mapsizes#1#2#3#4#5#6{%
  \mapglyph{#1#3}{#2 FE01}\mapglyph{#1#4}{#2 FE02}%
  \ifx\relax#5\relax\else\mapglyph{#1#5}{#2 FE03}\fi
  \ifx\relax#6\relax\else\mapglyph{#1#6}{#2 FE04}\fi}
\def\opglyph#1#2{\mapsizes{#1}{#2}{text}{display}{}{}}
\def\delimglyph#1#2{\mapsizes{#1}{#2}{big}{Big}{bigg}{Bigg}}
\def\delimpair#1#2#3{\delimglyph{#1left}{#2}\delimglyph{#1right}{#3}}
\opglyph{summation}{2211} \opglyph{product}{220F} \opglyph{integral}{222B}
\opglyph{union}{22C3} \opglyph{intersection}{22C2}
\delimpair{paren}{0028}{0029} \delimpair{brace}{007B}{007D}
\delimpair{bracket}{005B}{005D} \delimpair{floor}{230A}{230B}
\delimpair{ceiling}{2308}{2309} \delimglyph{radical}{221A}
\mapsizes{hat}{02C6}{wide}{wider}{widest}{}
\mapsizes{tilde}{02DC}{wide}{wider}{widest}{}
\mapglyph{mapsto}{21A6} \mapglyph{vextendsingle}{20D3}
\mapglyph{radicaltp}{231C} \mapglyph{radicalvertex}{20D3} \mapglyph{radicalbt}{23B7}
\def\mapstretch#1#2#3#4#5{%
  \mapglyph{#1tp}{#3}\mapglyph{#1#2}{#4}\mapglyph{#1bt}{#5}}
\mapstretch{parenleft}{ex}{239B}{239C}{239D}
\mapstretch{parenright}{ex}{239E}{239F}{23A0}
\mapstretch{bracketleft}{ex}{23A1}{23A2}{23A3}
\mapstretch{bracketright}{ex}{23A4}{23A5}{23A6}
\mapstretch{braceleft}{mid}{23A7}{23A8}{23A9}
\mapstretch{braceright}{mid}{23AB}{23AC}{23AD}
\endgroup
\fi
\definecolor{ink}{HTML}{132E47}
\definecolor{sea}{HTML}{006866}
\definecolor{mist}{HTML}{EAF4F3}
\definecolor{quiet}{HTML}{465D6D}
\definecolor{rust}{HTML}{94411B}
\hypersetup{colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
 pdftitle={Beyond Box Congruences},pdfauthor={Aditya Bhattad},pdfsubject={Short boxes, local laws and arithmetic counting with Lean proofs},pdfdisplaydoctitle=true,bookmarksnumbered=true}

\makeatletter
\g@addto@macro\UrlBreaks{\do\a\do\b\do\c\do\d\do\e\do\f\do\g\do\h\do\i\do\j\do\k\do\l\do\m\do\n\do\o\do\p\do\q\do\r\do\s\do\t\do\u\do\v\do\w\do\x\do\y\do\z\do\A\do\B\do\C\do\D\do\E\do\F\do\G\do\H\do\I\do\J\do\K\do\L\do\M\do\N\do\O\do\P\do\Q\do\R\do\S\do\T\do\U\do\V\do\W\do\X\do\Y\do\Z\do\0\do\1\do\2\do\3\do\4\do\5\do\6\do\7\do\8\do\9}
\makeatother
\renewcommand{\paragraph}[1]{\par\addvspace{.7\baselineskip}\noindent\textbf{#1}\enspace\ignorespaces}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\N}{\mathbb N}
\newcommand{\PP}{\mathbb P}
\newcommand{\eps}{\varepsilon}
\newcommand{\1}{\mathbf 1}
\newcommand{\src}[1]{{\small\color{sea}\def\UrlBigBreaks{\do\.\do\_}\def\UrlBigBreakPenalty{40}\def\UrlBreakPenalty{2700}\nolinkurl{#1}}}
\newcommand{\capline}[1]{\par\medskip{\sffamily\bfseries\small\color{sea}#1}\par\nobreak\smallskip}
\newcommand{\callout}[2]{\par\medskip\noindent\begingroup\setlength{\fboxsep}{10pt}\colorbox{mist}{\begin{minipage}{\dimexpr\linewidth-2\fboxsep\relax}\color{ink}\raggedright{\sffamily\bfseries #1}\par\smallskip #2\end{minipage}}\endgroup\par\medskip}
\newcommand{\rrule}{\par\noindent{\color{sea}\rule{\linewidth}{1.1pt}}\par}
\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newtheorem{sourceclaim}[theorem]{Input}

\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\setlist{itemsep=2pt,topsep=5pt,leftmargin=*}
\renewcommand{\arraystretch}{1.22}

\makeatletter
\def\@makechapterhead#1{\vspace*{6pt}{\parindent0pt\raggedright\sffamily\bfseries\color{ink}
\ifnum\c@secnumdepth>\m@ne\if@mainmatter{\color{sea}\small\MakeUppercase{\@chapapp}\enspace\thechapter}\par\vskip 6pt\fi\fi
\fontsize{25}{29}\selectfont #1\par\nobreak\vskip 8pt\color{sea}\hrule height 1pt\nobreak\vskip 15pt}}
\def\@makeschapterhead#1{\vspace*{6pt}{\parindent0pt\raggedright\sffamily\bfseries\color{ink}
\fontsize{25}{29}\selectfont #1\par\nobreak\vskip 8pt\color{sea}\hrule height 1pt\nobreak\vskip 15pt}}
\renewcommand{\section}{\@startsection{section}{1}{\z@}{-3ex plus -1ex minus -.2ex}{1.2ex plus .2ex}{\normalfont\large\bfseries\sffamily\raggedright\color{ink}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}{-2ex plus -.7ex minus -.2ex}{.9ex plus .2ex}{\normalfont\normalsize\bfseries\sffamily\raggedright\color{sea}}}
\makeatother
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[L]{\sffamily\footnotesize\color{quiet}Beyond Box Congruences}\fancyfoot[R]{\sffamily\bfseries\color{sea}\thepage}}
\allowdisplaybreaks[2]
\newcommand{\leanref}[3]{\href{https://github.com/pissedmf/box-congruences-and-reciprocal-moments/blob/b843a3fbdd6b892d894d463fef1b7af3d9ab2db4/box-congruences-and-moments/lean/#1.lean\#L#2}{\src{#3}}}
\begin{document}
\frontmatter
\begin{titlepage}
\thispagestyle{empty}
\noindent{\sffamily\bfseries\color{sea}ARITHMETIC TENSOR GEOMETRY\hfill RESEARCH SYNTHESIS}
\rrule
\vspace*{26mm}
{\raggedright\sffamily\bfseries\color{ink}\fontsize{43}{48}\selectfont
Beyond Box\\Congruences\par}
\vspace{9mm}
{\raggedright\sffamily\color{sea}\fontsize{19}{24}\selectfont
Counting solutions, controlling fluctuations\\and distinguishing arithmetic objects\par}
\vspace{18mm}
{\Large\color{ink}\noindent
$\displaystyle
\prod_i f_i(x_i)\equiv\lambda\pmod q
\qquad\quad
\#\{\,\Q(\sqrt{F(a,b)})\,\}
$\par}
\vspace{6mm}
\noindent\begin{minipage}{0.84\textwidth}
\large\color{quiet}
A count of solutions can overstate the number of objects they represent. A sharp upper bound can hide a failure of equidistribution. This volume follows both distinctions from short intervals to quadratic twists.
\end{minipage}
\vfill
\rrule

\noindent{\color{ink}\sffamily\bfseries Aditya Bhattad\hfill 27 December 2026}\par
\smallskip
\noindent{\color{quiet}\sffamily Primary research by 6.3 Astra\quad / \quad Lean formalization and editing by Codex}

\end{titlepage}
\chapter*{What this volume establishes}
\markboth{Reader's guide}{}
\addcontentsline{toc}{chapter}{What this volume establishes}
The first problem was to control the number of points on a modular hyperbola inside a small box. The later problems force three separate questions.
\begin{enumerate}
\item \textbf{Can many inputs yield one value?} Polynomial paths detect possible concentrations. When the input is a progression, the path can move inside the kernel of the digit map. The relevant test then uses the ranks of whole spaces of directions.
\item \textbf{Do the counts have the right mean on a short window?} The upper bound for one residue does not control the sum of the errors. Quadratic pair correlation leads to a separate argument about products, shapes and rational approximation.
\item \textbf{Do two parameters describe the same object?} Twists, specializations and small points require counting equivalence classes. Here the decisive issues are repeated ramification, positive-dimensional coincidences and the finite symmetries left after removing them.
\end{enumerate}

\callout{How to read the claims}{A statement marked (V) assumes the fixed-variety height inequality of Chapter~\ref{bc:chapter}. Each \emph{Input} records a premise or a proposed result. The subsequent arguments identify which implications have Lean proofs and what each one needs. In several geometric applications the construction of the fixed models and their compatibility with the heights are separate hypotheses. A claim without (V) can still have other inputs.}

We begin with \emph{Box congruences and reciprocal moments}, abbreviated BC. The account below follows its extensions in eight chapters. Names in \src{typewriter} identify sources or Lean declarations. Named results link to the corresponding lines of Lean code. Most new declarations have prefix \href{https://github.com/pissedmf/box-congruences-and-reciprocal-moments/blob/b843a3fbdd6b892d894d463fef1b7af3d9ab2db4/box-congruences-and-moments/lean/BeyondBox.lean}{\src{BeyondBox}}. The
\href{https://github.com/pissedmf/box-congruences-and-reciprocal-moments}{companion repository}
contains the proofs, a dependency guide and the numerical checks. The appendix identifies earlier drafts for attribution.
\par\medskip
\noindent\textbf{Three routes through the proofs.}
\begin{itemize}
\item \mbox{\leanref{BeyondBox/Avoid/Counterexample}{59}{Pairs.Correlation.Cantor.rsz}} constructs the fourth-correlation counterexample without an external estimate.
\item \mbox{\leanref{BeyondBox/Limit/Truelsen}{67}{Pairs.Limit.Restricted.truelsen}} proves the signed-residue asymptotic from two analytic estimates.
\item \mbox{\leanref{BeyondBox/PlaneEstimate/Main}{24}{PlaneEstimate.area}} proves the plane bound from the height, additive and geometric inputs of Chapter~\ref{sp:chapter}.
\end{itemize}
\noindent The \href{https://github.com/pissedmf/box-congruences-and-reciprocal-moments/tree/main/beyond-box-congruences/guide}{proof guide}
links each route to its hypotheses and source files.
\par\medskip

\noindent\textbf{Contributions.} Aditya Bhattad directed the project. The principal research was carried out by 6.3 Astra. OpenAI Codex (GPT-6) developed the Lean proofs, checked computations and edited this edition. The human contributor reports understanding parts of the work. The arguments have not received a full independent human review.

\clearpage
\section*{Principal results and hypotheses}
\noindent The table summarizes the principal claims in this volume. The chapters give the precise ranges and what remains outside them.
\smallskip

\noindent{\small\renewcommand{\arraystretch}{1.24}\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\dimexpr\linewidth-3pt\relax}{@{}L{31mm}XL{28mm}@{}}
\toprule
\textbf{Problem} & \textbf{Extent of the result in this volume} & \textbf{Basis}\\
\midrule
Modular hyperbolas & Every fixed number of interval factors, all moduli and unit targets. Reciprocal moments have additional conductor restrictions for different lists. & BC, (V), fixed models\\
Projected products & Critical size $p^{1/\nu}$ for $\nu$ factors of bounded doubling. Invertible mixed products and translated circles at their equal-size thresholds. & (V), determinant comparison\\
Sparse equations & Degree-sensitive estimates on common grids, with a separate area bound for path-free plane curves. & (V), geometric comparison\\

Quadratic pairs & Poissonian pairs for $\mu(\alpha)<3$, including moving arcs. A fourth-correlation counterexample distinguishes higher statistics. & Analytic estimates, no (V)\\

Restricted divisors & Thin logarithmic windows, metric laws and reductions for individual exceptional multipliers. The wider Conjecture 1.2 of Truelsen remains open here. & Mixed, specified per result\\
Caps and bands & Sharp cap and unit-band bounds in three dimensions with a uniform estimate for curves. & (V), curve input\\
Field counting & Distinct full-group specializations for fixed regular Galois covers with source genus $\ge2$. Bounds for new points and improved lower bounds for icosahedral fields. & (V) plus specific counting inputs\\
Quadratic twists & Two independent small points with exponents $1/3$ and $1/4$ for different curves. General fixed-rank formula with local and geometric data. & (V), fixed height cap\\

One small point & A split-cubic lower bound tests the logarithm in a precise preprint version. The asymptotics have distinct short- and long-range inputs. & Salberger, local counting\\

\bottomrule
\end{tabularx}}
\par\medskip
\noindent\textbf{A reading route.} Chapters~\ref{bc:chapter}--\ref{sp:chapter} develop the geometric method. Chapter~\ref{pa:chapter} starts an independent analytic argument. Chapter~\ref{an:chapter} compares ways of averaging. Chapters~\ref{fi:chapter}--\ref{tw:chapter} study how many different objects survive. Chapter~\ref{fw:chapter} sets out the next tests.
\clearpage
\tableofcontents
\mainmatter

\chapter{What the box theorem actually controls}
\label{bc:chapter}
\markboth{The box comparison}{}
Let $I_i$ be intervals of consecutive integers of lengths $H_i\ge1$,
$B=\prod_{i=1}^n I_i$, $M=\prod_i H_i$, $q\ge2$. A basic target is
\[
   R_B(\lambda)=\#\{x\in B:x_1\cdots x_n\equiv\lambda\pmod q\}.
\]
A model with independent, uniform residues suggests $M/q$. A singleton box can contain a solution even when $M/q$ is tiny. Thus $1+M/q$ is a sensible scale for a uniform upper bound, allowing small powers and unit densities. It gives no corresponding asymptotic at a specified residue.

\section{The height input and its quantifiers}
Throughout, (V) means the following single hypothesis. On a \emph{fixed} smooth projective geometrically integral $Y/\Q$, let $D$ be a reduced simple normal crossings divisor, $A$ ample and $\eta>0$ rational. Off $D$ and a proper closed subset, assume for rational points $y$ that
\begin{equation}\label{bc:V}
 h_{K_Y+D}(y)\le N_D^{(1)}(y)+\eta h_A(y)+O(1).
 \tag{V}
\end{equation}
Heights are absolute logarithmic heights. A prime outside a fixed finite set contributes $\log p$ once when the point meets the boundary on reduction, regardless of the order of contact or the number of components met. The exceptional set and the constant may depend on all fixed data. The same convention applies when $D$ is empty.

Fix the desired loss, the number of copies and the model. Bound the auxiliary height on that model. Choose $\eta$ in terms of that bound. Only then choose tuples from a growing collection of solutions, leaving room to avoid a fixed closed set. Allowing $Y$ to depend on the counting prime and then dropping the dependence of the exceptional set on $Y$ would change the hypothesis.

\paragraph{How the height theorem enters.}
We use the degree-one specialization of the
\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/lean/OAI/NumberTheory/Vojta/Main.lean}{bounded-degree theorem of OpenAI}.
\href{https://math.mit.edu/~drew/vojta/}{Sutherland's verification record}
identifies the upstream statement, proof and toolchain. BC takes the upstream
statement as a hypothesis and proves the fixed-pair specialization,
including the change of heights and omitted primes. We reuse that
specialization. The choice of each pair, the metrics and the comparison
with the local counting problem must still be justified in each application.

\section{Two forms of the comparison}
A finite down-set $\Lambda\subset\Z_{\ge0}^n$ contains all the unit vectors and every vector coordinatewise below one of its elements. Put
\[
 U(H)=\max_{\nu\in\Lambda}\prod_iH_i^{\nu_i},\qquad
 d_*=\max_\Lambda|\nu|_1,\qquad C_*=1+|\Lambda|d_*.
\]
Suppose that at each $p^a\parallel q$ we impose a system of polynomial congruences modulo $p^a$ with support in $\Lambda$. A site is a simultaneous solution. A path through its reduction is a polynomial tuple $u(T)$ over $\F_p$ starting there, satisfying the reduced equations identically. Degrees are measured by the largest coordinate degree. Vanishing as functions on the finite field is insufficient.

\begin{sourceclaim}[BC, Theorem 1.1]\label{bc:path}
Under (V), take $0<\eps\le1$ and $K=\lceil192n^3 C_*/\eps\rceil$. The number of sites with no nonconstant path of degree at most $K$ at any $p\mid q$ satisfies
\[
    N_K\ll_{\Lambda,\eps}M^\eps
    \min_{\substack{1\le L_i\le H_i\\U(L)\le q}}
                       \prod_i H_i/L_i .
\]
\end{sourceclaim}
The essential theorem is the case $U(H)\le q$. Indeed intervals of target length $L_i$ may be cut at $\lfloor L_i\rfloor$, costing $O_n(\prod H_i/L_i)$ boxes. Translation preserves the down-set. The criterion is sufficient. Both $x=y$ and $x+y=2$ support paths everywhere, but have $H$ and one solutions on $[1,H]^2$ when $p>2H$.

\begin{corollary}[Separate factors]\label{bc:separate}
Given Input~\ref{bc:path}, monic $P_i$ of fixed positive degree $d_i$ and a unit $\lambda$ satisfy
\[
 \#\{x\in B:\prod_iP_i(x_i)=\lambda\bmod q\}
 \ll_{\boldsymbol d,\eps} M^\eps\left(1+\frac{\prod_iH_i^{d_i}}q\right).
\]
\end{corollary}
\begin{proof}
Use $0\le\nu_i\le d_i$. On a path each factor of the product belongs to the unit group of $\F_p[T]$, hence is constant. A monic polynomial composed with a nonconstant polynomial has positive degree, even in inseparable characteristic. Thus every site passes. If $U=\prod H_i^{d_i}>q$, choose $L_i=H_i^{\log q/\log U}$. The cost is $M^{1-\log q/\log U}\le U/q$. When $U\le q$ no cutting is necessary.
\end{proof}
This derives the modular hyperbola estimate by taking $P_i=X_i$. For four sides of length $\lfloor q^{1/4}\rfloor$ the bound is $q^{o(1)}$ uniformly in translations and unit targets. For the zero target even one zero coordinate can leave a whole face free.

For $t\bmod q$ put $\operatorname{cond}_q(t)=q/(q,t)$, its additive order. For a polynomial $G$ of multidegree bounded by $(d_i)$ define
\[
 G_J=\left[\prod_{j\in J}X_j^{d_j}\right]G,\qquad
 U_J=\prod_{j\in J}H_j^{d_j}.
\]
The coefficient retains the variables outside $J$.
\begin{sourceclaim}[BC, Theorem 1.3]\label{bc:lead}
Assume (V). For fixed $C$ the sites $G(x)=0\bmod q$ satisfying
$\operatorname{cond}_q(G_J(x))\ge U_J/C$ for every nonempty $J$
number $O_{\boldsymbol d,C,\eps}(M^\eps)$.
\end{sourceclaim}
For a unit product the partial coefficients are units. For a reciprocal sum $\sum c_i/x_i=t$ on units, clearing denominators gives
\[
 G=\sum_i c_i\prod_{h\ne i}X_h-t\prod_hX_h,\qquad
 G_J(x)=-\left(\prod_{h\notin J}x_h\right)\sum_{j\in J} c_j/x_j .
\]
Indeed precisely the summands indexed outside $J$ supply the top monomial, and the original equation eliminates $t$. A subsum may lose many digits of precision even when the full sum retains them.

\section{Why use many copies of the same problem?}
Here is the structure of the non-elementary inputs in BC, Sections 2--5. The difficult point is to obtain one simultaneous comparison while the box, translations and coefficients vary.
\begin{enumerate}
\item \textbf{Choose a support.} In a hypothetical sequence of power-sized counterexamples, use bounded-degree interpolation to pass to a family with minimal surviving dimension $d_0$. The fibres still supply sufficiently many independent evaluations after discarding lower-dimensional subsets. Extra equations on this support may be more informative than the original congruence.
\item \textbf{Cluster a tuple.} Take $r$ sites over the same parameter and require that they coincide at an auxiliary prime of size about $M^\sigma$. Taking $\sigma$ small leaves enough choices for the tensor evaluation lemma of BC. In the smooth part of the relative $r$-fold product the diagonal has codimension $d_0(r-1)$.
\item \textbf{Apply (V) on a modification.} Blowing up a smooth centre of codimension $c$ adds $(c-1)E$ to the canonical class, where $E$ is the exceptional divisor. Locally this follows by differentiating $x_i=x_1u_i$ for $2\le i\le c$. The wedge of differentials acquires $x_1^{c-1}$. The height of $E$ detects the common reduction. After accounting for the boundary as in BC (5.7), the resulting upper bound has the form
\[
 h_{K_Y+D}(y)\le
       [1-(d_0(r-1)-1)\sigma]\log M+O_r(1).
\]
The coefficient decreases with $r$. The remaining shared parameter costs in that argument stay bounded on the $\log M$ scale independently of $r$.
\item \textbf{Obtain an incompatible lower bound.} BC, Theorem 3.1, asks that the convex hull of a list of divisor classes meet the pseudoeffective cone. A separating moving curve would make all degrees negative at once. Reduction to positive characteristic and Frobenius enlarge the spaces of maps on the test curve. Clustered interpolation gives an identity or excessive contact in a deformation. The local path or leading-coefficient test prevents this. Recovery of the heights on the selected tuple then contradicts the preceding upper bound.
\end{enumerate}
Individual comparisons would let the test curve change with the constraint. The common tuple and common curve are decisive. In the next chapters the constraints range over rational direction spaces.

\section{Reciprocal moments and conductor cycles}
Put $e_q(t)=\exp(2\pi i t/q)$. For coefficients $c_j$, weights $w_j$ on $I_j$ supported on units, and $m_j=\operatorname{cond}_q(c_j)$, define
\begin{align*}
 S_j(u)&=\sum_{x\in I_j}^* w_j(x)e_q(uc_j/x),\quad
 W=\prod_j\|w_j\|_2^2,\\
 \mathcal M&=q^{-1}\sum_{u\bmod q}\prod_j |S_j(u)|^2,\quad
 \Delta=\max_{J\subseteq[n]}\frac{\prod_{j\in J}H_j}
                                     {\operatorname{lcm}_{j\in J}m_j}.
\end{align*}
The empty ratio equals one. Orthogonality makes $\mathcal M$ the sum of squared weighted masses of fibres of $\sum c_j/x_j$. Changing a sign and conjugating the corresponding weights preserves $\mathcal M$.

\begin{lemma}[Necessity of subset tests]
For indicator weights on sets of $h_j$ units in the intervals, $\mathcal M/W\ge\prod_{j\in J}h_j/\operatorname{lcm}_{j\in J}m_j$ for every $J$, when $W>0$.
\end{lemma}
\begin{proof}
Fix all entries outside $J$ equal on the two sides of the collision, giving $\prod_{j\notin J}h_j$ choices. The remaining sums lie in the subgroup of order $\operatorname{lcm}_{j\in J}m_j$. Cauchy--Schwarz gives at least $(\prod_{j\in J}h_j)^2$ divided by this order in collisions. Divide by $W$.
\end{proof}
Thus even at $M=q$ one may need a large factor. Take $q=p^{6h}$, all lengths $p^{2h}$ and $m_1=m_2=p^{2h}$, $m_3=q$. The pair forces a loss of order $p^{2h}$ for full unit supports.

\begin{lemma}[Optimal cutting at a prime power]
If $q$ is a prime power, the minimum of $\prod H_i/L_i$ under $1\le L_i\le H_i$ and $\prod_{j\in J}L_j\le\operatorname{lcm}_{j\in J}m_j$ for all nonempty $J$ is $\Delta$.
\end{lemma}
\begin{proof}
Order the $m_i$ increasingly. Each subset has the order of its last entry. The prefix constraint ending there is at least as strong. Set $V_0=1$, $V_i=\min(m_i,V_{i-1}H_i)$ and $L_i=V_i/V_{i-1}$. Monotonicity gives feasibility. Expanding the recurrence shows that $M/V_n$ is the maximum of one and the prefix ratios, which equals $\Delta$. Every feasible cutting costs at least each subset ratio.
\end{proof}

BC, Lemma 7.1, partitions each list into boundedly many classes and chooses signs so that every subsum retains the maximum order up to a bounded factor at the prime power. On each tile Input~\ref{bc:lead} bounds the signed fibre size by $O(M^\eps)$. Restoring all tiles multiplies this by $O(\Delta)$. Cauchy--Schwarz on each fibre and summation over its target leave exactly $W$ on the right, up to the bounded cost of the partitions. This explains the proposed bound
\begin{equation}\label{bc:moment}
                 \mathcal M\ll_{\eps,n}M^\eps\Delta W .
\end{equation}
At multiple primes a common sign may fail. For example $1+6$ and $1-6$ have orders five and seven modulo $35$, though both entries have order $35$. Reassembling labels from different places is the extra problem.

\capline{Reach of the composite-modulus argument}
Under (V), BC, Theorem 1.4 and Sections 8--13, give \eqref{bc:moment} in the following cases.
\begin{itemize}
\item Prime powers, cube-free moduli and forests. The graph joins list $j$ to $p$ when $v_p(m_j)\ge3$, omitting primes without a repeated exponent at level at least three.
\item Two lists with arbitrary lengths and conductors, or any fixed number of repeats of the same weighted interval with unit frequency. The latter gives $\sum_{u\bmod q}|S(u)|^{2k}\ll H^\eps(q+H^k)\|w\|_2^{2k}$.
\item For three lists, the sign and width cases of BC, Section 11, including two equal lengths when all conductors equal $q$. The three-edge theorem treats
\[
 (m_1,m_2,m_3)=(p^a s^c,p^a r^b,r^b s^c),
 \qquad a,b,c\in\{3,4\}
\]
for distinct primes and independent lengths.
\end{itemize}
The three-edge proof matches residues on six copies, so incompatible local orientations can be compared within a collision. At exponent five, BC, Proposition 13.1, treats specified collisions with at least two deeper cancellations. Proposition 13.2 gives an obstruction to the single-period argument for depth one. It is a counterexample to that proof strategy. The full inequality remains a target.

The analogous prime-field estimate of BC, Theorem 6.1, treats rational functions regular at infinity after removing poles on the input. Subtract each value at infinity. On a polynomial path through a fibre, evaluation at the parameter infinity kills the moving inputs. Subtraction at zero then forces a zero subsum. Separating such subsums is the basis of the extension to structured sets in Chapter~\ref{pr:chapter}.

\section{Two transfers to translated divisor problems}
The early \src{Projected_Boxes} draft gave a concrete application with a coprimality condition. In $I,J\subset[1,q]$ of lengths $X,Y$ with $XY\ge q^{3/2}$, count $xy\equiv a\bmod q$, $(a,q)=1$, with $(x,y)=1$. Corollary~\ref{bc:separate} and the completed Kloosterman estimate used there give
\[
 \frac{6XY}{\pi^2q}\prod_{p\mid q}(1+1/p)^{-1}
              +O_\eps((XY)^{1/2}q^{-1/4+\eps}).
\]
Indeed M\"obius inversion puts $x=du,y=dv$ with $(d,q)=1$. For $d\le T=\sqrt{XY}q^{-3/4}$ completion gives $\varphi(q)XY/(q^2d^2)$ with error $q^{1/2+o(1)}$ per term. Extending the main term costs $O(XY/(qT))$ and gives the Euler product. For $T<d\le\sqrt q$, the two-variable box bound sums to $q^{o(1)}(\sqrt q+XY/(qT))$. For $d\asymp D\ge\sqrt q$ subdivide into $O(\sqrt q)$ pieces of length $O(D/\sqrt q)$. The weighted volume for $d^2uv\equiv a$ is now $O((D/\sqrt q)^2(q/D)^2)=O(q)$ in each piece. Summing dyadically proves the error since $T\sqrt q=XY/(qT)$.

The restriction to standard representatives matters. Give each offset pair $(i,j)$ a distinct prime $\ell_{ij}\nmid q$ and choose shifts divisible by $q$ congruent to $-i,-j$ respectively modulo that prime. The Chinese remainder theorem preserves every modular solution and makes every integer pair nonprimitive.

A more ambitious transfer in the same draft assumes an additional centered estimate. Subtract $U_q(I)U_q(J)/\varphi(q)$ from the unit-target count, where $U_q$ counts units. Suppose the $2r$-th absolute moment over independent uniform translations is $\ll q^\eps(XY/q)^r$ for $XY\ge q$, $X,Y\le q$. With the box bound the proposed transfer gives, uniformly for $2\le q\le N$ and units $a$,
\[
 \left|\sum_{\substack{n\le N\\n\equiv a\bmod q}}\tau(n)
       -\frac1{\varphi(q)}\sum_{\substack{n\le N\\(n,q)=1}}\tau(n)\right|
 \ll N^\eps q^{1/(2r+2)}\sqrt{N/q}.
\]
Here $\tau$ is the divisor function. The centered moment is an open input in this implication. Chapter~\ref{an:chapter} records what the subsequent averaging work supplies.

\begin{proof}
Write $f(z)=\1_{z=a}-\1_{z\in(\Z/q\Z)^\times}/\varphi(q)$.
Let $D(x,y;X,Y)$ sum $f(uv)$ over integer intervals starting at $x,y$
of lengths $X,Y$. A complete period contributes zero. A nonunit multiplier
gives no contribution, while a unit permutes the residues. Thus we may
reduce both lengths modulo $q$.

The sum of $|f(uv)|$ on a whole rectangle is at most $B(1+XY/q)$ with
$B=q^{o(1)}$. The positive count uses Corollary~\ref{bc:separate} for
short sides. If a side has length at least $q$, every row parallel to it
has at most twice that length divided by $q$ hits. For the main term use
$q=\sum_{d\mid q}\varphi(d)\le\tau(q)\varphi(q)$.

Let $\lambda=XY/q$, $s=\sqrt\lambda$ and $Z=q^{1/(2r+2)}$.
Write $L\ge1$ for the subpower loss in the moment input. We claim
\[
 |D(x,y;X,Y)|\le (4B+2L)(1+Zs).
\]
After removing periods assume $X,Y\le q$. The variation bound suffices if
$s\le Z$. Otherwise translate by integers $0\le i\le \rho X$,
$0\le j\le \rho Y$ with $\rho=Z/s<1$. The four boundary strips cost at
most $4B(1+\rho\lambda)=4B(1+Zs)$. If the claim fails, every translated
absolute discrepancy exceeds $2LZs$. The shifts give at least $\rho^2XY$
distinct pairs modulo $q$. Since
\[
 \rho^2XY(Zs)^{2r}=q^2\lambda^r,\qquad (2L)^{2r}>L,
\]
this contradicts the moment input.

For the last step let $g(u)=\lfloor N/u\rfloor$ on positive integers.
Split into blocks $2^i\le u<2^{i+1}$, extending by zero beyond $N$.
In a block of width $X$ let $\ell\le g\le b$, and sum above level
$\ell$ and up to $g$. Write $P=X(b-\ell)/q$. At any depth $k\ge0$
we bound the absolute discrepancy by $4B+2L$ times
\[
 (k+1)(2^k+Z\sqrt P)+2^{-k}P.
\]
At depth zero use variation on the enclosing rectangle. A single column
is itself a rectangle. Otherwise bisect the columns. Let $v$ be the
height of the first column of the right half. Remove the full rectangle
between $\ell$ and $v$ on the left half. The two remaining staircases
have normalized areas $P_1=X(b-v)/(2q)$ and $P_2=X(v-\ell)/(2q)$.
The removed rectangle costs at most $1+Z\sqrt{P_2}$ in the same units.
The induction follows from $P_1+P_2=P/2$ and
$\sqrt{P_1}+\sqrt{P_2}\le\sqrt P$.

Initially $P\le N/q$. Choose $2^k\le\sqrt{N/q}<2^{k+1}$.
Summing over the blocks gives at most
\[
 16(4B+2L)(1+\log N)^2\, Z\sqrt{N/q}.
\]
Each product $n$ occurs $\tau(n)$ times. The two terms of $f$ therefore
give exactly the displayed difference, and the losses are $O_\eps(N^\eps)$.
\end{proof}
The entry point \leanref{BeyondBox/DivisorTransfer/Main}{52}{DivisorTransfer.transfer_of_strict} uses the
two-factor case of BC and the independent translation hypothesis
\leanref{BeyondBox/DivisorTransfer/Discrepancy}{46}{DivisorTransfer.MomentInput}. The exponent in this implication
does not follow from an uncentered maximum alone.

\chapter{From intervals to overlapping linear measurements}
\label{pr:chapter}
\markboth{Overlapping measurements}{}
\section{The first example the path test misses}
For an odd prime $p$, write a proper progression as the image of an integer box under an affine map into $\F_p$, injective on that box. The number of digits is the rank. Start with
\[
           (ax+by+c)(z+d)=\lambda,\quad ab\lambda\ne0,
 \qquad X=Y=\lfloor p^{1/4}\rfloor,\quad Z=\lfloor\sqrt p\rfloor .
\]
The volume is at most $p$. Through every solution passes
$(x+bT,y-aT,z)$. The input moves and the measurement does not.
Applying the original short-box theorem to these three coordinates certifies nothing. In \src{Projected_Boxes} a second independent equation on the surface allowed a reduction to curves, leaving a genuinely two-dimensional supporting variety. Asking for a short integral parametrization of that surface would impose an unwarranted regularity condition.

Instead let $0<\xi<1/8$ and cut at widths $p^{1/4-\xi},p^{1/4-\xi},p^{1/2-2\xi}$, rounded down. There are $O(p^{4\xi})$ pieces. For a primitive integer direction $(u,v)$ the first block has an upper degree estimate, up to a bounded additive error, of
\[
 -\log\max(|u|/X',|v|/Y')-
        (1/2-\xi)\log p\,\1_{au+bv\ne0\bmod p}.
\]
When the residue vanishes, properness puts the maximum at least at one. Otherwise the first term is at most $\log(X'Y')$, below the second charge. The determinant in dimension two has the same bound $\log(X'Y')-(1/2-\xi)\log p$. The next argument works without any special choice of two digits.

\subsection*{Visible solutions and the first projected box}

\begin{proposition}
Let $q\ge2$, let $a$ be a unit modulo $q$, and let $I,J\subset[1,q]$
be intervals of $X,Y$ consecutive integers with $XY\ge q^{3/2}$.
Assume the monic product bound of BC, Corollary 1.2, for degrees
$(2,1,1)$ and the completed modular hyperbola estimate.
The number of solutions of $xy\equiv a\bmod q$ in $I\times J$ with
$\gcd(x,y)=1$ is
\[
 \frac{6XY}{\pi^2 q}
 \prod_{\ell\mid q,\ \ell\ {\rm prime}}(1+1/\ell)^{-1}
 +O_\eps\bigl(\sqrt{XY}\,q^{-1/4+\eps}\bigr).
\]
\leanref{BeyondBox/ProjectedBoxes/Visible}{75}{BeyondBox.ProjectedBoxes.visible_asymptotic}
\end{proposition}

\begin{proof}
For $d\ge1$ let $f(d)$ count the pairs $(u,v)$ with
$du\in I$, $dv\in J$ and $d^2uv\equiv a\bmod q$. The desired count is
$\sum_{d\le q}\mu(d) f(d)$ by summing over the divisors of the gcd.
Nonunits $d$ give zero. Write $W=XY$, $B=\varphi(q)W/q^2$,
$T=\sqrt W\,q^{-3/4}$, $t=\lfloor T\rfloor$ and $r=\lceil\sqrt q\rceil$.
We have $1\le t\le r\le q$, $t\ge T/2$ and $r\le2\sqrt q$.

For $d\le t$ coprime to $q$, use the completed estimate with target
$a/d^2$ on the two quotient intervals. We use formula (10) after
Theorem 13 of I.~E. Shparlinski, \emph{Modular Hyperbolas},
\url{https://arxiv.org/abs/1103.2879}. The lengths differ from $X/d,Y/d$
by at most one, so the product error is at most $2q$ and the main-term
error at most two. The total completion error is
$O_\delta(t q^{1/2+\delta})$. Extending the main sum to infinity costs
at most $B/t$ by comparison with the telescoping sum of $1/(d(d-1))$.
The principal Dirichlet character modulo $q$ gives
\[
 \sum_{(d,q)=1}\frac{\mu(d)}{d^2}
 =\left(\frac{\pi^2}{6}
   \prod_{\ell\mid q,\ \ell\ {\rm prime}}(1-\ell^{-2})\right)^{-1}.
\]
Multiplying by $B$ gives the asserted main term.
\leanref{BeyondBox/ProjectedBoxes/Euler}{75}{BeyondBox.ProjectedBoxes.density}

For $t<d\le r$ apply the monic product bound with the divisor coordinate
fixed, using length one. The two remaining lengths have product at most
$W/d^2+2q$. Thus the middle sum is
$O_\delta(q^{3\delta}(r+W/(qt)))$. Here the ordinary volume in the
subpower factor is at most $q^3$.

For the large divisors use overlapping intervals instead of a dyadic
partition. At each endpoint $r\le n\le2q$ retain $r<d\le q$ with
$d\le n\le d+\lfloor d/(2r)\rfloor$. All retained $d$ lie in an
interval ending at $n$ of length $D=1+\lfloor n/(2r)\rfloor$.
Both other coordinates are at most $U=\lfloor2q/n\rfloor$, since $2d\ge n$.
From $Dr\le2n$ and $Un\le2q$ we get $D^2U^2\le16q$.
The product bound therefore gives $O_\delta(q^{3\delta})$ for each
endpoint. Each $d$ occurs for more than $d/(2r)$ endpoints $n\le2d$,
hence receives total weight at least one when endpoint $n$ has
weight $4r/n$. Summing yields $O_\delta(rq^{4\delta})$.
Now $W/(qt)\le2T\sqrt q$ and $T\ge1$. Taking $\delta=\eps/4$ gives
the claimed error. The Lean argument uses BC's
\leanref{BoxMoments/Counting/Products}{107}{BoxMoments.products_of_leading} and
\leanref{BoxMoments/Counting/Endpoint}{128}{BoxMoments.Leading.tiled_endpoint} to supply the product input
from the strict-range hypothesis for these degrees.
\end{proof}

\begin{remark}
Unrestricted shifts change the problem. Keep a modulus $M$ divisible by
$q$ and by all primes already assigned to offset pairs. For the next
pair $(i,j)$ choose a prime $\ell>M+i+j$. Apply the Chinese remainder
theorem separately to each shift, preserving both modulo $M$ and
requiring residues $-i,-j$ modulo $\ell$. Replace $M$ by $M\ell$.
Starting at zero shifts and $M=q$ preserves every modular product and
makes every final pair nonprimitive.
\leanref{BeyondBox/ProjectedBoxes/Shift}{55}{BeyondBox.ProjectedBoxes.shift_obstruction}
\end{remark}

\begin{lemma}
On $(ax+by+c)(z+d)=\lambda$ over a field with $ab\lambda\ne0$, the
line $(x+bT,y-aT,z)$ leaves both measured factors constant. If a
second equation of degree at most $D$ is independent of the surface,
the projection of the common solutions to $(x,z)$ satisfies a nonzero
polynomial of degree at most $3D$.
\leanref{BeyondBox/ProjectedBoxes/Curve}{91}{BeyondBox.ProjectedBoxes.reduce_to_curve}
\end{lemma}

\begin{proof}
The line identity follows by cancellation of $abT$. Write the surface
as $uY-v$ over the polynomial ring in $(x,z)$, where $u=b(z+d)$
and $v=\lambda-(ax+c)(z+d)$. These generate the unit ideal because
$\lambda$ is a unit. For the second polynomial $P=\sum_{i=0}^m P_iY^i$
take $Q=\sum_i P_i u^{m-i}v^i$. Its degree is at most $D+2m$, and
it vanishes at every projected solution. If $Q=0$ then $uY-v$
divides $u^mP$ by the factor theorem applied before replacing the
variable by $uY$. Coprimality with $u$ forces $uY-v$ to divide $P$.
On a proper box $z$ already determines both digits since $z+d\ne0$.
\end{proof}

\begin{lemma}
Write $X=Y=\lfloor p^{1/4}\rfloor$, $Z=\lfloor p^{1/2}\rfloor$.
For $0<\xi<1/8$ the widths
$w=\lfloor p^{1/4-\xi}\rfloor$ and $w'=\lfloor p^{1/2-2\xi}\rfloor$
give a cover by at most $27p^{4\xi}$ boxes of sides $w,w,w'$.
For an injective first measurement on the original two-digit box and
any nonzero integral direction $(u,v)$ let
$g=\max(|u|/w,|v|/w)$. Then
\[
 -\log g -(1/2-\xi)\log p\,{\bf 1}_{au+bv\ne0\bmod p}\le0.
\]
\leanref{BeyondBox/ProjectedBoxes/Degrees}{71}{BeyondBox.ProjectedBoxes.direction_bound}
\end{lemma}

\begin{proof}
The original volume is at most $p$. The floor of a real number at
least one is at least half that number. Hence shortening one exponent
by $\eta$ needs at most $\lceil 2p^\eta\rceil\le3p^\eta$ pieces.
Multiply for $\eta=\xi,\xi,2\xi$. If the residue vanishes, $g<1$
would give two distinct digit pairs in the short box with equal
images by taking coordinatewise positive and negative parts.
Thus $g\ge1$. Otherwise $g\ge 1/w^2$, whereas
$\log(w^2),\log w'\le(1/2-2\xi)\log p$. This also gives the strict
two-dimensional determinant inequality.
\end{proof}

\section{An arithmetic lemma in every rank}
Let $h_i\ge1$ be integer widths, $S_h=\operatorname{diag}(h_i^{-1})$ and $a$ an $m$ by $n$ matrix over $\F_p$. For a rational subspace $U\subset\Q^n$ use the saturated lattice $L_U=U\cap\Z^n$. Define
\[
 c_h(U)=\operatorname{covol}(S_h L_U),\quad
 r_a(U)=\dim_{\F_p}a(L_U\bmod p),\quad
 D_t(U)=-\log c_h(U)-t r_a(U)\log p.
\]
Covolume uses Euclidean measure in the real span, with value one for the zero lattice. Saturation is essential. Choosing $p$ times a basis could erase every residue direction.

\begin{lemma}\label{pr:flat}
For the multiset $S$ of images of the box under $x\mapsto ax+b$, put
\[
 \Phi_t(S)=\max_{L\ {\rm affine\ over}\ \F_p} p^{-t\dim L}|S\cap L|
\]
with multiplicity. For all rational $U$ and $t\ge0$,
\[
              \exp D_t(U)\le C_n\Phi_t(S).
\]
\end{lemma}
\begin{proof}
In the real span of $S_hL_U$ take a Euclidean ball of radius $1/4$. Some translate contains at least its volume divided by $c_h(U)$ lattice points, by integration over a fundamental domain. Subtract one of those points. After scaling back the resulting $k$ different integer vectors lie in $L_U$, with $k\gg_n1/c_h(U)$. In each coordinate their range is at most $h_i/2$. Its integer span is at most $h_i-1$, also when $h_i=1$. Translate the vectors together into the original box. Their images belong to a translate of $a(L_U\bmod p)$ of dimension $r_a(U)$. The definition of $\Phi_t$ now gives the assertion.
\end{proof}

For a proper scalar projection of volume $V$, $\Phi_t=\max(1,Vp^{-t})$. There is a second useful proof in this case. If the rank is zero, a lattice vector with all coordinates of size strictly less than the widths contradicts properness. A packing bound gives $c_h(U)\gg_n1$. For rank one, a nonzero integral maximal minor of a lattice basis gives $c_h(U)\ge1/V$ by Cauchy--Binet. Hence $\log V\le t\log p$ controls all spaces. Lemma~\ref{pr:flat} also treats non-injective projections and dependent rows in a single inequality.

\begin{lemma}[A converse at bounded rank]\label{pr:converse}
For the same multiset and $0\le t\le1$,
$\Phi_t(S)\ll_n\max_U\exp D_t(U)$, uniformly in the matrix and widths.
\end{lemma}
\begin{proof}
One must account for finite-index lattices. Fix an affine flat with direction $L$ of dimension $s$ and some preimage $x_0$ in the box. Let $U$ be the rational span of differences of all those preimages from $x_0$. Inside $L_U$ take the sublattice $\Gamma$ of vectors whose image belongs to $L$. Its index is
$p^{r_a(U)-\dim(a(L_U\bmod p)\cap L)}\ge p^{(r_a(U)-s)_+}$.
The scaled lattice $S_h\Gamma$ has $\dim U$ independent vectors of length at most $\sqrt n$ among the differences. Thus it has a fundamental region of bounded radius, for instance its Voronoi cell, since even the sublattice generated by those independent vectors has bounded covering radius. The translates of that region centred at the differences fit inside a ball of bounded radius, with disjoint interiors. Therefore the number of preimages is
$\ll_n c_h(U)^{-1}p^{-(r_a(U)-s)_+}$.
For $0\le t\le1$ multiplication by $p^{-ts}$ proves the claim.
\end{proof}

The maximum exists. The zero space gives one after exponentiating, and $c_h(U)\le1$ leaves only finitely many possible primitive integer wedges of a basis. Taken together the two lemmas give a translation between a local count on affine flats and simultaneous inequalities on every determinant. The index in the second proof is needed because reductions of independent integer vectors can coincide.

\section{A product of any fixed number of progressions}
\begin{sourceclaim}[\src{Progression_Fibres}, Theorem 1]\label{pr:prod}
Assume (V). If $A_i\subseteq\F_p$ are nonempty sets of bounded doubling, $|A_i+A_i|\le K_0|A_i|$, and $M=\prod_{i=1}^{\nu}|A_i|$, then for $\lambda\ne0$
\[
       \#\{(x_i)\in\prod A_i:\prod x_i=\lambda\}
                 \ll_{\nu,K_0,\eps} M^\eps(1+M/p).
\]
\end{sourceclaim}
The geometric step in the draft rules out a positive power of sites when every block has bounded maximal $D_{\theta_i}$, with contact fractions in the strict admissible range. A deformation with maximal pole orders $g_i$ in its digit blocks has a leading direction. In the balanced two-block test the faster block accounts for $\max(g_1,g_2)/(g_1+g_2)\ge1/2$. This beats $1/2-\xi$ uniformly at the contacts, including after treating an identically invisible leading term. The common-curve argument in Sections 8--12 of that draft converts this excess into a positive degree for some space of directions. The arithmetic lemmas explain why the resulting inequality is impossible on each proper tile. To pass to the endpoint, a bound $O_{\xi,\eta}(p^\eta)$ on the earlier tiles costs $O(p^{4\xi+\eta})$, with $4\xi+\eta$ arbitrarily small. A separate argument is needed for $p$ unbounded by powers of the box volume.

A proper progression of rank $d$ has doubling at most $2^d$ by covering its doubled digit box by translates. The same covering works for its image with repetitions when counting distinct elements. In the opposite direction the finite-group Freiman theorem used in the draft puts a bounded-doubling set inside a coset progression with bounded rank and comparable cardinality. In a prime field the nontrivial subgroup case is the full field.

\begin{corollary}[The sharp uniform exponent and energy]
Assuming Input~\ref{pr:prod}, the critical common size exponent for a subpower product bound in fixed rank is $1/\nu$. For $A$ of size $N$ and bounded doubling,
\[
 E_\times(A):=\#\{ab=cd:a,b,c,d\in A\}
       \ll N^\eps(N^2+N^4/p),\qquad
 |AA|\gg N^{-\eps}\min(N^2,p).
\]
\end{corollary}
\begin{proof}
At sizes at most $p^{1/\nu}$ the product estimate applies with $M\le p$. For any larger exponent below one take nonzero intervals of that size. Averaging over $\lambda\ne0$ gives some fibre with at least $M/(p-1)$ inputs. For energy, the zero fibre contributes at most $4N^2$. Bound the sum of squares over nonzero fibres by their maximum times $N^2$. Finally $N^4\le |AA|E_\times(A)$.
\end{proof}
Section 14 of the progression draft uses this energy estimate in a Burgess amplification with a complete rational-function character sum. It obtains power cancellation $\ll Np^{-\omega}$ for nonprincipal characters on proper progressions of fixed rank and size $N\ge p^{1/4+\delta}$, with $\omega>0$ depending on rank and $\delta$. That application needs the translation structure of the progression.

\subsection{Attainment and counting in the determinant comparison}
\begin{lemma}[Attainment in the determinant comparison]
For any fixed widths, output map and real weight, a saturated section
of the scaled lattice maximizes the exponentiated determinant degree.
\end{lemma}
\begin{proof}
Let $n$ be the number of digits and $H=\prod_i h_i$. For a section
of rank $r$, take a lattice basis $v_1,\ldots,v_r$ in the scaled
coordinates. The matrix of these vectors in any orthonormal basis
of their span has absolute determinant equal to the covolume $c$.
Thus $\det(\langle v_i,v_j\rangle)=c^2$. Each $Hv_i$ has integral
coordinates, so $H^{2r}c^2$ and therefore $H^{2n}c^2$ are integers.
For each attained residue direction, take a least such integer.
The residue group is finite, so the best of these choices is a
maximizer. This also works for the empty basis. Together with
\leanref{BeyondBox/Geometry/Determinant}{76}{BeyondBox.Widths.determinant_le} and
\leanref{BeyondBox/Geometry/Converse}{67}{BeyondBox.Widths.phi_le}, this gives both directions of the
comparison for $0\le t\le1$.
See \leanref{BeyondBox/ArithmeticChart/Maximum}{51}{BeyondBox.ArithmeticChart.score_maximum}.
\end{proof}

\begin{theorem}[Uniform prime replacement for finite polynomial charts]
Fix the digit and output dimensions, a positive integer $d$, and
integer polynomial equations in the output variables and a fixed
finite tuple of parameters. At level $k$ fix a finite list of integer
polynomial tests in the same variables. At a counted site require all
equations to hold and at least one test to be nonzero. The output is
given by a separate affine digit map for each block.

There are positive exponents $B,C$ independent of $k$ with the following
property. For each $k$ take the total grid volume $M$ sufficiently
large and $p>M^B$ prime. Any sites counted simultaneously for a single
choice of maps and parameters over $\F_p$ can be counted simultaneously
over some $\F_q$ with $M^{2d}\le q\le M^C$. The new maps do not
identify any two digits in a block with originally unequal outputs.
\end{theorem}

\begin{proof}
Use variables for the parameters, offsets and entries of the digit
maps. At each counted site keep one successful test. For each pair of
unequal outputs in each whole input block keep one separating
coordinate difference. For $j$ blocks this uses at most $(1+j)M^2$
tests. Each digit is at most $M$.

We track an integer budget for a polynomial. Constants of absolute
value at most $M^a$ have budget $a$. Multiplication by a variable
increases it by one, as does adding or subtracting terms with the same
budget. Products add budgets by distribution. A budget bounds both
total degree and the exponent in the coefficient bound when $M\ge2$.
Substitution into a fixed chart polynomial thus has bounded budget.
Write $D$ for an equation budget independent of $k$, and $t$ for a
test budget that may depend on $k$. Allow any number of equations
and at most $M^o$ tests, initially $o=3$.

Write the given point as $(z,x)$ and specialize the other variables at
$x$. Suppose an equation survives as a nonzero polynomial $H$ in $X$.
It has degree $r>0$ since $H(z)=0$. For each equation $P$ perform
pseudo-division by $H$, replacing the current polynomial $R$ by
\[
 H_rR-R_{r+j}X^jH
\]
for $j=D-1,\ldots,0$, with subscripts denoting coefficients.
Use the symbolic coefficients throughout. At $x$ the degree falls below
$r$, and at every root of $H$ the remainder vanishes exactly when $P$
does. If any remainder survives, replace $H$ by it and repeat with all
the original equations. The specialized degree strictly decreases.
Thus the final $H$ and the conditions that all remainders vanish have
budgets bounded in terms of $D$ alone. Require also that every
coefficient above $r$ of the final $H$ vanish and that $H_r\ne0$.
These conditions suffice to ensure that every root of the new fibre
solves all the equations.

For each list of $r$ tests, allowing entries equal to $1$, let $U$
be their product. Reduce $U^r$ by $H$ using $tr^2$ or more rounds.
The remainder has a coefficient nonzero at $x$, since its value at
$z$ is nonzero. Keep one such coefficient as an inequation for each
list. There are at most $(M^o+1)^r$ lists. Over the algebraic closure
of the lifted field, suppose every distinct root of $H$ failed some
test. Choose one failed test per root and pad with ones. Then $H$
divides $U^r$, including all multiplicities. The remainder is divisible
by $H$ and of degree below $r$, contradicting the chosen coefficient.
Thus one root works for every test at once.
See \leanref{BeyondBox/ArithmeticChart/Eliminate}{73}{BeyondBox.ArithmeticChart.eliminant} and
\leanref{BeyondBox/ArithmeticChart/Packets}{57}{BeyondBox.ArithmeticChart.solve_tests}.

If every equation specializes to zero, impose vanishing of all its
coefficients and retain one nonzero coefficient of each test. After
lifting, avoid fewer than $M^{o+1}$ forbidden values by taking an
integer between $0$ and $M^{o+1}-1$ when $M>t$. In both cases the
projected equations, the exponent for the number of projected tests,
and the relation for the recovered coordinate have bounds independent
of $t$. Only the budgets of the individual projected tests and the
threshold on $M$ may depend on $t$. In zero variables take $p$ larger
than the absolute values of the equation constants. A nonzero residue
already certifies that a test constant is nonzero in characteristic
zero. This proves the induction for existence.

To track heights, suppose the lifted prefix generates a number field
of degree at most $n$. Let $N\le M^b$ be a positive denominator so
that the scaled coordinates are integral with every complex conjugate
bounded by $M^b$. For a polynomial of budget $a$, multiplication of its
value by $N^a$ gives an algebraic integer bounded at every embedding by
$M^{(b+1)a}$, by induction on the budget. Clear the coefficients of
the relation for the new coordinate $w$ with this same power of $N$.
If $c$ is its leading coefficient, integral normalization gives a
monic equation for $cw$. Cauchy's bound controls every conjugate.
The nonzero constant term of the minimal polynomial of $c$ is
polynomially bounded by expanding over its conjugates. Its absolute
value $D_0$ equals $c$ times an algebraic integer of bounded conjugates,
obtained by deleting the constant term, dividing by $X$ and evaluating
at $c$ with the appropriate sign. Thus $ND_0$ works as common denominator.
Adjoining $w$ increases the degree by a factor at most the relation
degree. This proves uniformity of the field degree and height exponent
in \leanref{BeyondBox/ArithmeticChart/Base}{93}{BeyondBox.ArithmeticChart.uniform}.

Choose an integral linear combination of the scaled coordinates
separating the embeddings. A grid of side $M$ avoids the fewer than
$M$ hyperplanes to exclude for large $M$. Its minimal polynomial is
monic with polynomially bounded coefficients. The power-basis
discriminant is a nonzero integer of polynomial size by the
Vandermonde formula, and its product with any integral coordinate lies
in the generated order. Invert the discriminant and the common
denominator. For each test invert the constant term of the minimal
polynomial of its cleared nonzero value. This makes the test a unit.
The initial
$(1+j)M^2$ tests each cost at most a fixed power of $M$ for fixed
$k$, so the product of all integers inverted is at most $M^{M^3}$
once $M$ is sufficiently large. The order polynomial has degree and
coefficient exponent bounded independently of $k$. The existing
prime-selection theorem \leanref{BeyondBox/Specialization/Reduction}{53}{BeyondBox.Specialization.reduce_model}
gives a suitable prime. Reduction of the order preserves all equations
and all units, proving \leanref{BeyondBox/ArithmeticChart/Lift}{90}{BeyondBox.ArithmeticChart.lift} and
\leanref{BeyondBox/ArithmeticChart/Lift}{103}{BeyondBox.ArithmeticChart.replacement}.
\end{proof}

\begin{corollary}[Use in the sparse comparison]
Assume the truncated height inequality and the geometric realizations
for the indicated layouts. The sparse comparison on affine digit
images follows with the volume loss $M^\eps$. For sets the additive
input is the proper coset-progression theorem of Green and Ruzsa.
\end{corollary}
\begin{proof}
First apply the bounded-range estimate with the upper exponent $C$
of the replacement prime. This fixes the level $k$. At large $p$
apply that estimate after replacement, using uniform weight $1/d$.
Since $M\le q^{1/(2d)}$, a nontrivial residue direction contributes
at most one to the new flat maximum. A point fibre is bounded by an
old point fibre by separation. This gives the comparison for every
old feasible weight. In the remaining bounded range use the original
prime, increasing the level by monotonicity if needed. Small volumes
are absorbed by the constant. See \leanref{BeyondBox/Sparse/Volume}{48}{BeyondBox.Sparse.volume}
and \leanref{BeyondBox/ArithmeticChart/Comparison}{27}{BeyondBox.ArithmeticChart.measured}. The admissible weight
set is a closed subset of the unit cube, since all unit vectors occur
in the support. A flat maximum varies continuously in its weight, as
the maximum of a finite family of continuous functions. The minima
are therefore attained.

In a vector group the subgroup of a proper coset progression is a
linear subspace. Choose a basis with digits of width $p$ and pad
unused directions by width one. Directness gives injectivity and
preserves the size bound. This gives the required progression cover
in \leanref{BeyondBox/ArithmeticChart/Freiman}{47}{BeyondBox.ArithmeticChart.structured_of_cosets}. The scalar
specialization uses canonical integer representatives and the
existing multilinear comparison. For the full multilinear window,
the product of maxima is at least one, and the full monomial gives the
lower bound $\prod_i N_i/p$. Conversely choose lengths
$1\le L_i\le N_i$ with $\prod_i L_i=\min(p,\prod_i N_i)$ using
the existing conductor allocation and take $\theta_i=\log_p L_i$.
This attains the larger lower bound. See
\leanref{BeyondBox/ArithmeticChart/ScalarMin}{40}{BeyondBox.ArithmeticChart.product_cost_optimal}.
At common size at most $p^{1/r}$
the $r$-fold product cost is one. For any $1/r<\gamma<1$, nonzero
intervals of length $\lfloor p^\gamma\rfloor$ have doubling at most
two and yield some fibre of size at least
$\lfloor p^\gamma\rfloor^r/(p-1)$ by averaging.
For energy, charge the zero fibre separately, then bound the sum
of squares on other fibres by their maximum times $N^2$. Apply the
two-variable estimate with exponent $\eps/2$. The product-set
bound follows by Cauchy--Schwarz.

For the reciprocal moment use the existing partition by residue
intervals and the no-motion argument for tuples without a vanishing
reciprocal subsum. Pull weights back along the bijection to canonical
representatives. The moment comparison on $r$ copies with exponent
$\eps/r$ gives loss $N^\eps$ and factor $p+N^r$ in the unnormalized
sum. For the bilinear bound apply both moments with their losses
chosen so that their product after taking the $2rs$-th root costs at
most $p^\eps$. Under $N^r,H^s\ge p$, the remaining power saving is
$p^{-1/(2rs)}$.

For norms, squarefreeness and the existing Vandermonde calculation
exclude all motion at a nonzero level. In an affine image of a
Cartesian product, doubling costs at most the product of the
individual doubling constants. The Cartesian flat formula is
unchanged under translation and invertible linear maps. At equal
side lengths in dimension two its two factors multiply to
$\max(1,N^2/p)$. The loss again uses exponent $\eps/2$, giving
the translated-circle bound. For sparse full-column-rank products
take the maximum of the uniform constants over the finitely many
possible support patterns, using the sum of row maxima to bound the
weight of each resulting monomial.
\end{proof}

\begin{remark}
The additive input is B.~Green and I.~Z.~Ruzsa,
\href{https://arxiv.org/abs/math/0505198}{\emph{Freiman's theorem in an arbitrary abelian group}},
Theorem~1.1. For the library results used in the height argument see
the Mathlib documentation on
\href{https://leanprover-community.github.io/mathlib4_docs/Mathlib/RingTheory/Polynomial/IntegralNormalization.html}{integral normalization},
\href{https://leanprover-community.github.io/mathlib4_docs/Mathlib/Analysis/Polynomial/CauchyBound.html}{Cauchy's root bound}
and
\href{https://leanprover-community.github.io/mathlib4_docs/Mathlib/RingTheory/Discriminant.html}{power-basis discriminants}.
\end{remark}

\subsection{Power cancellation on proper progressions}

\begin{theorem}
Assume the multiplicative energy estimate for sets of doubling at most
$4\cdot2^d$, with an arbitrarily small positive power loss.
For every $\delta>0$ there is $\omega>0$ such that, for every proper
progression $A\subseteq\F_p$ of rank $d$ and size $N\ge p^{1/4+\delta}$
and every nonprincipal character $\chi$ modulo $p$,
\[
 \left|\sum_{a\in A}\chi(a)\right|\ll_{d,\delta}N p^{-\omega}.
\]
The complete character moment used below is an explicit external input.
\end{theorem}

\begin{proof}
Write $A=b+P$ with $P$ the additive image of the integer digit box
$\prod_i[0,H_i)$. Put $r=2d$, $\theta=\min(\delta,1/4)$ and
$\eta=\theta/(2r+2)$. Choose a positive integer $k$ with
$k\eta>1/2$, and take $\omega=\eta/(2k)$,
$U=k+\lceil p^\eta\rceil$.
Use the same digit map without the offset to form $B$ from the sides
$\lceil H_i/U^2\rceil$. Properness gives $N\le |B|U^r$.
For $t\in B$ and $1\le u\le U$, at most $H_i/U$ digits in
coordinate $i$ can leave the original interval on adding the
corresponding digit of $ut$. Hence a proportion at least
$(1-1/U)^d\ge 1-d/U$ of the box survives. The original and translated
character sums differ by at most $2dN/U$.

We use a common container $S=P+\{0,b\}$ for $A$ and $B$.
It has size at most $2N$ and doubling at most $4\cdot 2^d$, since
$|P+P|\le 2^d|P|$. Write $M=N|B|$ and
\[
 f(x)=\left|\sum_{u=1}^U\chi(x+u)\right|,\qquad
 w(x)=\#\{(t,a)\in B\times A:t\ne0,\ a/t=x\},\qquad
 V=\sum_x w(x)f(x).
\]
Factoring $\chi(t)$ from the shifted sum for each nonzero denominator
and treating $t=0$ trivially gives
\[
 |B|U\left|\sum_{a\in A}\chi(a)\right|\le V+NU+2dM.
\]
Swapping denominators sends each collision injectively to an energy
quadruple $at'=a't$ in $S$, including collisions at $x=0$. Thus
$\sum w^2\le E_\times(S)$. Jensen's inequality averaged over the $M$
pairs, with value zero assigned to zero denominators, followed by
Cauchy--Schwarz over $x$, gives
\[
 (V/M)^{2k}M^2
 \le \left(\sum_x w(x)f(x)^k\right)^2
 \le E_\times(S)\sum_x f(x)^{2k}.
\]
For this last moment we use E.~Trevi\~no,
\emph{The Burgess inequality and the least $k$-th power non-residue},
Theorem~A, \url{https://arxiv.org/abs/1412.3062}.
Its restriction $k\le9U$ holds here. Since $U^k\ge\sqrt p$,
the bound $O_k(pU^k+\sqrt p\,U^{2k})$ is $O_k(\sqrt p\,U^{2k})$.

Finally $p^{1/2+2\theta}\le\min(N^2,p)$, so both terms in the
energy bound give
\[
 E_\times(S)\ll_{d,\eta} p^\eta N^4 p^{-1/2-2\theta}.
\]
Consequently
\[
 \left(\frac{V}{MU}\right)^{2k}
 \ll_{d,\eta,k}p^{\eta+2r\eta-2\theta}\le p^{-2k\omega}.
\]
Also $|B|^{-1}\le U^r/N\ll_{d,k}p^{-\omega}$ and
$U^{-1}\le p^{-\omega}$. This covers the entire size range without
cutting a large progression into smaller ones.
\end{proof}

The energy reduction is \leanref{BeyondBox/ProgressionShift/Burgess}{33}{BeyondBox.ProgressionShift.burgess}.
Its specialization to the progression fibre hypotheses is
\leanref{BeyondBox/ProgressionShift/Main}{22}{BeyondBox.ProgressionShift.quarter_threshold}. The published
moment is isolated in \leanref{BeyondBox/ProgressionShift/Base}{37}{BeyondBox.ProgressionShift.CompleteMoment}.

\section{Reciprocal sums on small-doubling sets}
For $A\subseteq\F_p^\times$ of size $N$ and bounded doubling, \src{Reciprocal_Progressions} proposes, under (V) and the projected comparison, that
\begin{equation}\label{pr:rec}
 \sum_{u\bmod p}\left|\sum_{x\in A} w_x e_p(u/x)\right|^{2k}
             \ll_{k,K_0,\eps} N^\eps(p+N^k)\|w\|_2^{2k}.
\end{equation}
At $k=2$, the fibre $1/x+1/y=t\ne0$ reduces to $(x-1/t)(y-1/t)=1/t^2$. A third summand produces $xy+yz+zx-txyz=0$. The comparison in the addendum separates orders of Taylor monomials by perturbing the local weight, with additional interpolation to absorb the error. This is how partial coefficients are tested after projection.

There is also a useful direct implication of the sparse comparison in the next chapter. If $N^k\le p$, a tuple with no vanishing nonempty reciprocal subsum admits no polynomial motion on its fixed fibre. Each moving denominator would tend to infinity in the parameter and hence force the moving subsum to vanish. To treat weights without removing exceptional tuples by counting them individually, use the following elementary partition.
\begin{lemma}\label{pr:sign}
For $p>k$, the nonzero residues can be partitioned into $O_k(1)$ sets such that no sum of at most $k$ members of a set, with repetitions allowed, vanishes.
\end{lemma}
\begin{proof}
For each rational $m/s$ with $1\le s\le k$, $0\le m\le s$, classify $a$ by the side on which $\{a/p\}$ lies. Equality cannot occur because $p>k$. A zero sum of $s$ entries would force their average to equal $m/s$, which is impossible when they are on the same strict side.
\end{proof}
Apply the partition to $1/x$ and use $|\sum_{\ell=1}^L z_\ell|^{2k}\le L^{2k-1}\sum|z_\ell|^{2k}$. For each piece the maximum fibre size times $\|w\|_2^{2k}$ bounds the normalized moment. For $N^k>p$ the scalar weights $\theta_i=1/k$ in Input~\ref{sp:sparse} give a fibre cost $N^k/p$. This recovers \eqref{pr:rec} in both ranges since any restricted fibre is bounded by the count of all admissible sites on the original grid. The small primes cost only a fixed constant.

The bilinear consequence in Section 7 of the addendum, for sets $A,B$ of sizes $N,H\ge p^\delta$, bounded doubling, $c\ne0$, and integers $r\delta,s\delta\ge1$, is
\[
 \left|\sum_{x\in A,y\in B}\alpha_x\beta_y e_p(c/(xy))\right|
 \le p^{-1/(2rs)+o(1)}\sqrt{NH}\|\alpha\|_2\|\beta\|_2 .
\]
Two applications of H\"older produce distributions of reciprocal sums. Their squared norms follow from \eqref{pr:rec}, and the matrix $(e_p(cuv))_{u,v}$ has norm $\sqrt p$. No pointwise cancellation for arbitrary weights follows for a single inverse sum.

\section{Simultaneous rank for mixed products}
Let $f$ be squarefree monic of degree $d$ over $\F_p$. In the algebra $\F_p[T]/(f)$ write
\[
 \operatorname{Nm}_f(z)=
        \prod_{f(\alpha)=0}\left(\sum_{j=0}^{d-1}z_j\alpha^j\right).
\]
The roots are taken over an algebraic closure. Evaluation there is invertible by the Vandermonde determinant. A polynomial motion with nonzero constant norm has constant evaluations at all roots, hence is constant. The argument works for a split algebra and for a field.

\begin{sourceclaim}[\src{Mixed_Norms}, Theorems 1 and 2]
Under (V), for bounded-doubling $S\subset\F_p^d$ or a multiset projection of a fixed-rank digit box, the nonzero norm fibre has size
$\ll |S|^\eps\Phi_{1/d}(S)$.
\end{sourceclaim}
The proof uses a simultaneous vanishing condition on the leading vector, followed by the rank of the entire evaluation map. To see the difference, if two rows coincide on a direction space, their individual ranks can both equal one while their joint rank is one. Charging twice for the same congruence would artificially exclude that space.

\begin{proposition}[Computing the flat factor]
If $S$ is an invertible affine image of $\prod_{i=1}^d A_i$, $|A_i|=N_i$, then
\[
              \Phi_t(S)=\prod_i\max(1,N_i p^{-t}).
\]
\end{proposition}
\begin{proof}
Pull back the flat. An $s$-dimensional affine flat projects injectively onto some $s$ coordinate positions by a nonsingular minor. Its intersection has at most the product of those $s$ cardinalities. The maximizing product is attained by freeing the coordinates with $N_i>p^t$ and fixing the others to elements of their sets.
\end{proof}
For the split case this gives the nonzero fibre bound
$V^\eps\prod_i\max(1,N_i/p^{1/d})$ up to a constant, $V=\prod N_i$. For $d=2$ use $f=T^2+1$. When $p$ is odd, the translated circle $(x-u)^2+(y-v)^2=t\ne0$ on two sets of size $N$ has at most $O(N^\eps(1+N^2/p))$ points. At $\sqrt p$ the conditional answer is $p^{o(1)}$. At $t=0$ a split circle contains entire lines. For unequal sizes the product of maxima is generally larger than $\max(1,V/p)$.

The sparse-matrix version permits $d$ rows on $k$ variables with full column rank. For row supports $J_i$, Section 16 of \src{Mixed_Norms} replaces the common $1/d$ by weights satisfying $\sum_i\max_{j\in J_i}\theta_j\le1$, taking the empty maximum as zero. This follows also by expanding the product and bounding the weight of each monomial. If the rank assumption is dropped, $(x+y)^2=1$ on $A\times(1-A)$ has at least $|A|$ solutions. If squarefreeness is dropped, $f=T^2$ gives the norm $z_0^2$, constant on whole lines.

\section{A partition by counting sums of two flats}\label{sec:partition}
We give an alternative proof of the cutting step of \src{Sparse_Varieties},
Lemma~6. It also works in a finite abelian group. The argument uses a sum
of two subsets of the digit box. The number of ways to write a given sum
detects the intersection of their directions.

Let $B=\prod_{i=1}^n[0,H_i)\cap\Z^n$ with positive integral widths.
Let $a:\Z^n\to W$ be a homomorphism to a finite abelian group. Assume
that every strict chain of subgroups of $a(\Z^n)$ has at most $m$ strict
inclusions. For $t\ge0$ put
\[
 d_B(T)=\max_{b\in W}\frac{\#\{x\in B:a(x)\in b+T\}}{|T|^t},
 \qquad P(B)=\max_{T\le W} d_B(T).
\]
An arbitrary affine offset is allowed because the maximum absorbs it.
One has $P(B)\ge1$ by using the zero subgroup. We may replace $W$ by the
image of $a$. Indeed, a coset which meets the image cuts it in a coset
of the intersection subgroup, whose denominator is no larger.

\begin{theorem}[A finite partition theorem]\label{thm:partition}
For some $C,r$ depending only on $n,m$, the box $B$ has a partition into
at most
\[
                3^n P(B)\big(1+\log P(B)\big)^r
\]
translated boxes, each with flat count at most $C$. The partition is
obtained by one rectangular mesh, truncated at the boundary. In
$W=\F_p^s$ one may take $m=n$, independently of $s$ and $p$.
\end{theorem}

\begin{proof}
In the prime-field case $a$ factors through reduction of the $n$ digits
modulo $p$, so its image has dimension at most $n$. In general let
$r(T)$ be the maximum length of a chain ending at $T$, counting strict
inclusions. Write $D=2^n$ and $P=P(B)$.

\capline{An intersection estimate}
Choose maximizing preimages $X,Y\subseteq B$ for $G,T$ respectively.
Their sums lie in a single coset of $G+T$ after applying $a$, and in
a box of doubled widths before applying it. Cover that larger box by
$D$ translates of $B$. For each sum fix a representation $x_0+y_0$.
Every other representation $x+y$ has
$a(x-x_0)=a(y_0-y)\in G\cap T$, and $x$ determines $y$.
Consequently
\[
 |X|\,|Y|\le DP\,|G+T|^t\,d_B(G\cap T)|G\cap T|^t .
\]
The addition map $G\times T\to G+T$ has kernel isomorphic to $G\cap T$.
Division yields
\begin{equation}\label{eq:flat-intersection}
                 d_B(G)d_B(T)\le DP\,d_B(G\cap T).
\end{equation}

\capline{A direction common to every large fibre}
Fix an integer $k\ge1$. Choose $G$ maximizing
$d_B(G)/(Dk)^{r(G)}$. Then $P\le d_B(G)(Dk)^m$, and
$Dk\,d_B(R)\le d_B(G)$ for $R<G$.
By \eqref{eq:flat-intersection}, if $d_B(T)>P/k$, we must have
$G\subseteq T$.

Suppose $k^n(Dk)^m<P$. A maximizing preimage for $G$ has more than
$k^n$ points since $|G|^t\ge1$. Two of them agree on every integer
$\lfloor k x_i/H_i\rfloor$. Their nonzero difference $v$ has $a(v)\in G$
and $k|v_i|<H_i$ for all $i$. Take the largest positive integral multiple
$w$ of $v$ retaining these strict inequalities. Doubling $w$ now fails
one inequality. Thus for some $j$,
\[
                       k|w_j|<H_j\le2k|w_j|.
\]
Let $B'$ have the same widths except that its $j$th width is $|w_j|$.
At most $2k$ translates cover $B$.

For $T$ containing $G$, shift a maximizing preimage in $B'$ by the
vectors $0,w,\ldots,(k-1)w$. The $j$th intervals are disjoint. Adding
the same offset $\big(\max(0,-kw_i)\big)_i$ puts all points into the
doubled box, with all outputs in one coset of $T$. Hence
$k\,d_{B'}(T)\le DP$. If $T$ does not contain $G$, already
$d_{B'}(T)\le d_B(T)\le P/k$. We have proved
\[
                             kP(B')\le DP .
\]

\capline{The total cost}
Set $d=4(n+m+1)$, $C=\max(2D,\exp(1))^d$ and $q=d/(d+1)$.
Take an integer $r\ge0$ with $2Dq^r\le1$. While $P>C$, let
$x=P^{1/d}$ and $k=\lceil x^2\rceil$. Both $k$ and $Dk$ are at
most $x^3$, so $k^n(Dk)^m<P$. Writing $Q=P(B')$, we have
$xQ\le P$. Since $\log x\ge1$ and $\log P=d\log x$,
\[
  1+\log Q\le q(1+\log P),\qquad
  2kQ(1+\log Q)^r\le P(1+\log P)^r .
\]
One width decreases strictly. Induction on the number of points gives
a cover by at most $P(1+\log P)^r$ translates of a single terminal box
with widths $h_i\le H_i$. A disjoint mesh of these widths uses at most
$\prod_i\lceil H_i/h_i\rceil\le 3^n |B|/\prod_i h_i$ pieces. The volume
ratio is at most the size of the cover. Restricting to edge pieces can
only decrease the flat counts. This proves the assertion.
\end{proof}

\begin{corollary}[Determinant form]\label{cor:det-partition}
For a prime field and $0\le t\le1$, let $L\ge0$ bound every $D_t(U)$
in the original box. There is a partition into
$O_n(e^L(1+L)^{O_n(1)})$ translated boxes on each of which every
determinant degree is bounded above by a constant depending only on $n$.
\end{corollary}
\begin{proof}
Lemma~\ref{pr:converse} bounds the initial flat count by $O_n(e^L)$.
Apply Theorem~\ref{thm:partition}, then Lemma~\ref{pr:flat} on each piece.
\end{proof}

This proof was developed in the course of the Lean formalization.
The conclusion in the determinant form was already in the source draft.
The finite argument applies to all $t\ge0$. Only the passage back from
determinants to flat counts uses $t\le1$.

\chapter{Sparse equations and the geometry of exceptions}
\label{sp:chapter}
\markboth{Sparse equations}{}
\section{A common statement for measured blocks}
Use independent blocks $z_j\in\F_p^{m_j}$, $1\le j\le b$, and a finite down-set $\Lambda$ containing the unit vectors. A monomial in the defining equations has vector $\nu\in\Lambda$ of total degrees within these blocks. Let
\[
                \Theta=\{\theta\ge0:\nu\cdot\theta\le1
                                  \text{ for every }\nu\in\Lambda\}.
\]
In this chapter a path is geometric, over $\overline{\F}_p$. It moves at least one measured coordinate and satisfies all equations identically. This definition discards motion confined to the kernel of a digit map.

\begin{sourceclaim}[\src{Sparse_Varieties}, Theorem 2]\label{sp:sparse}
Assume (V). Each $S_j$ is a nonempty bounded-doubling set, or one uses multiset affine images of independent digit boxes as in the draft. Put $M=\prod|S_j|$, with multiplicity. For every $\eps>0$ there is a fixed $K$ such that the number of solutions admitting no nonconstant path of degree at most $K$ through them is
\begin{equation}\label{sp:comp}
                  \ll M^\eps\min_{\theta\in\Theta}
                               \prod_{j=1}^b\Phi_{\theta_j}(S_j).
\end{equation}
The dimensions, support, rank bounds, doubling constants and $\eps$ are fixed. The coefficients may vary with the prime.
\end{sourceclaim}
For scalar sets of sizes $N_j$, substitute $\theta_j=\log_p N_j$ if all monomial sizes $\prod N_j^{\nu_j}$ are at most $p$. Each factor is then one. For a single vector block of total degree $d$, take $\theta=1/d$. On a nonzero norm fibre the path test always passes. For separate projected products the only maximal monomial is $(1,\ldots,1)$, and the optimum of the scalar problem is $\max(1,M/p)$. Indeed allocate one unit of total weight up to the individual caps $\log_p N_j$, stopping once all caps are met. These specializations explain why the sparse formulation subsumes earlier separate constructions.

\subsection{The argument that has to be uniform}
The geometric proof in Sections 3--18 of the sparse draft has four distinct tasks. It first deals with a strict budget $\nu\cdot\theta\le1-\rho$ and bounded maximal degrees $D_{\theta_j}$. For a putative $p^\alpha$ sites and $n$ total digits, it takes $\beta=\alpha/(4n)$, $\sigma=\beta/(2n)$. One keeps a least-dimensional bounded-degree support of dimension $e$ with $p^{\beta e}$ sites. A new hypersurface of bounded degree cutting that support contains only $O(p^{\beta(e-1)})$ sites, by minimality and bounded decomposition. Clustering at an auxiliary prime of order $p^\sigma$ costs at most $O(p^{n\sigma})$, leaving a power to spare.

Second, parameters assembled on a fixed variety support the diagonal comparison of Chapter~\ref{bc:chapter}. At the counting prime all output conditions are imposed on the same directions. The determinant of a restriction counts their rank exactly once. Third, a passage from the height functional to a curve must preserve the degree inequalities for every subspace. Restriction, slope control and deformations in the cited proof are substantive inputs here. The final local argument forces excessive contact to give a short geometric path. Fourth, partition and transfer arguments remove the strict budget and replace $p^\eta$ by $M^\eps$. If $p$ grows faster than any power of $M$, the former alone is insufficient. The counting prime, auxiliary clustering prime and characteristic used for the deformation play different roles.

\subsection{The normalized estimate and the order of the choices}
\label{sp:normal}

Here is the route used in the formalization of the implication in
Input~\ref{sp:sparse}. It uses the support selection in BC. This
changes the small parameters in the argument above. Write $n$ for the
number of digits and $m$ for the number of scalar outputs. Each
nonempty block is expanded into its individual coordinates. A scalar
exponent vector lies in the expanded support exactly when its sums
within blocks lie in $\Lambda$. Denote the expanded support by
$\Lambda'$. Grids with no digit coordinates give at most one site.
If there are no outputs the zero rank determinant test on the whole
digit space bounds the volume. We may assume $n,m>0$.

Fix $\alpha>0$ and one of the strict rational weight vectors used
in the finite mesh, of parameter $b>1$. Its budget is at most
$1-1/(2b)$. Take
\[
   \sigma=\frac{\alpha}{2n^2},\qquad
   K>3,\qquad \delta=\frac3K,\qquad m\delta<\frac{\sigma}{4},
   \qquad \rho=\frac1{4b}.
\]
The precision $N$ in Section~\ref{sp:marks} is fixed at this stage.
Suppose the number of accepted sites on normalized boxes, divided by
$p^\alpha$, is unbounded. The widths are at most $p$, so the primes
can be taken to tend to infinity. Apply the support theorem of BC to
the digit sites before imposing any conditions on their coefficients.
It gives a fixed prime ideal over the field of sequences of polynomial
height, together with retained sites on which one can meet any fixed
principal open of a tuple space. The sites in a chosen tuple agree
on the smooth chart modulo an auxiliary prime $\ell>p^\sigma$.
This step uses the same $\sigma$ for every fixed tuple length.

Use one free integer parameter per matrix entry and offset, and
$|\Lambda'|^2$ more for the compressed system of equations. Let
$\kappa$ denote this set of slots. Row reduction preserves all
polynomial path identities, since the original equations and the
compressed ones span the same space over the prime field. The
coefficient vector is common to all the sites. In the tuple
selection these entries lift prescribed residues modulo $p$, have
absolute value at most $p^2$, and satisfy the same open condition
as the sites. Thus the cost in base height is at most
$2|\kappa|\log p$ in addition to the cost $C\log p+O(1)$ of the
support parameters. Choose the number $r$ of sites \emph{after}
$C$ so that
\[
    3\le r,\qquad
    2(C+2|\kappa|)+1+rm\delta+2\le(r-2)\sigma .
\]
At each accepted site the equations vanish modulo $p$ and at least
one member of the finite list of path obstruction tests of BC is
a unit. One need not demand that the same member work at every site.

\paragraph{The model used in this implication.}
Spread the support over a fixed base with the additional free
parameters, including the counting parameter $P$ specializing to $p$.
Take the $r$-fold fibre product and a smooth compactification $Y$
with the maps and ideals resolved. Write $D$ for the reduced digit
boundary, $B_0$ for the sum of the base pole divisors, and $F$ for
the divisor of the ideal generated by the zero ideals of $P$ and
of all the evaluated equations. Here and below a sum of ideals
gives the minimum of their orders on a test curve. For each digit use
the map to projective space formed with its values on all $r$ sites
and first coordinate one. Its pole divisor controls every occurrence
of that digit. For the test allowance use the common zero ideal of
the obstruction tests separately at each site, after resolving their
rational functions. Ignore identically zero generators. The sum
$B$ of the resulting divisors and the digit and coefficient pole
divisors bounds the poles of the measured sections and the order of
some test at each relevant point. Principalize the sum defining
$\min(F,NB)$ and put $E=F-\min(F,NB)$. The integral specializations
at $p$ have orders $1,0,1$ on $F,B,E$, respectively, using $P=p$
and the unit test in each list.

In each block take the direct sum of the digit pole bundles and
$m_j$ trivial auxiliary summands. Resolve the quotient given on
the chart by $[a_j\ I_{m_j}]$. On a common finite extension obtained
by adjoining roots of local equations of $E$, use a smooth model $X$
where $T_j=\theta_j E$ after pullback is integral. Take the kernel
of the quotient restricted to $T_j$. Local splitting gives a bundle,
with the same description on test curves meeting the chart. For a
digit section $v$ the image of $(v,0)$ equals the image of the
auxiliary section $a_jv$ wherever the latter is regular. Thus the
order test in Section~\ref{sp:marks} suffices for membership.
The auxiliary identity block is also what makes the ordinary
matrix quotient available at the counting prime.

\paragraph{Two bounds for a common functional.}
On the model before taking roots set
\[
             L^+=K_Y+D+2B_0+(1+rm\delta)F .
\]
Blow up the small diagonal of the relative product and resolve the
boundary. On the smooth chart its discrepancy is
$(r-1)\dim V-1\ge r-2$, where $V$ here denotes the support fibre.
The exceptional height costs at least $\log\ell-O(1)$ and the
truncated digit boundary count is bounded. With $r$ fixed, choose
the rational height error in (V) small enough to contribute at most
$\log p+O(1)$. Since $F\le Z(P)$, the gap above gives
$h_{L^+}\le-\log p+O(1)$. The exceptional set in (V) occurs on
a fixed pair. Its complement, and every further finite list of
generic conditions, can be imposed in the tuple selection.
This is the only use of (V).

Average the heights of each fixed Cartier divisor over all the
geometric lifts, divide by $\log p$, and take a common ultrafilter
limit refining the generic conditions. Heights on each fixed model
are $O(\log p)$ by the rational map and algebraic root height bounds.
Pullback and additivity hold up to bounded errors before division.
For a pseudo-effective class add an arbitrarily small positive
multiple of a big ample pullback. The resulting big class has height
bounded below on a dense open. Passing to the limit and then removing
the perturbation proves positivity. Invariance follows by permutation
of the lifts. The resulting functional has value at most $-1$ on
the pullback of $L^+$. Sections~\ref{sp:joint}--\ref{sp:marks}
give the opposite inequality.

\paragraph{Scope of the Lean theorem.}
The formal proof uses explicit geometric data for these constructions.
In particular \texttt{Layout.Realizations} requires the fixed model,
pullback of generic conditions to tuple opens, comparisons of heights,
local frames, and the geometric inputs to restriction and deformation.
Its base cost is independent of $r$. It assumes no bound on counts.
The formal proof selects the support, fixes the parameters in the
order above, proves nonemptiness of the generic filter, constructs the
common limit, and derives the contradiction. The chart used for the
large-prime transfer is built from the same polynomial tests.
The arithmetic projection and height data of that transfer and the
progression enclosure for bounded doubling are separate inputs.
Thus the machine-checked implication has these additional hypotheses.
A construction of all this data as algebraic geometry in Lean is
outside that implication.

\subsection{Two tests for the determinant}\label{sp:joint}

We give the arithmetic calculation for a single block. It obtains
the consequence of (10) of \src{Sparse_Varieties} directly on the
digit kernel. Let $U$ be a subspace of the generic modified bundle
defined over the base field of rational functions. At a rational
specialization write $\Gamma$ for the intersection of the specialized
subspace with the integral digit and auxiliary lattice. Put
$\Gamma_0=\Gamma\cap(\Z^n\oplus0)$, $V=\Q\Gamma_0$, and let
$T=a(\Gamma_0\bmod p)$. By saturation,
$\Gamma_0=V\cap\Z^n$ in the digit coordinates. We need the bound
\[
 h_{\det S_U}\le O_U(1)-\log c_H(V)-t\log |T|.
\]
Here $S_U$ is the tautological subbundle on the Grassmannian graph.
All constants may depend on the fixed graph and metric.

At a place over $p$, let $A$ be the integral quotient $[a\ I]$
restricted to $\Gamma$ in lattice coordinates, and let $M$ be the
matrix of the integral tautological lattice in this frame. Each
entry of $AM$ belongs to $(\pi)$, where $|\pi|=p^{-t}$.
Choose a minimal subset of the output coordinates separating $T$.
Its cardinality $s$ satisfies $|T|\le p^s$. Minimality gives, for
each chosen coordinate, an element of $T$ supported on that coordinate
among the chosen ones and nonzero there. Lift these elements to
vectors of $\Gamma$ and form the column matrix $Y$. For the selected
rows $X$ of $A$, the reduction of $XY$ is diagonal and invertible.
Writing $XM=\pi Z$, use
\[
 \begin{pmatrix}I&0\\X&I\end{pmatrix}
 \begin{pmatrix}M&-Y\\0&XY\end{pmatrix}
 =
 \begin{pmatrix}I&0\\0&\pi I_s\end{pmatrix}
 \begin{pmatrix}M&-Y\\Z&0\end{pmatrix}.
\]
Taking determinants gives $\pi^s\mid\det M$, hence
$\log|\det M|\le-t\log |T|$. This works in a local ring and charges
dependent measurements just once.

At infinity start a basis of $\Gamma$ with a basis of $\Gamma_0$,
completing by lifts of a basis of the auxiliary image. In the digit
frame the metric divides coordinate $i$ by its observed width $g_i$,
the maximum of one and the absolute values of that digit at all
sites. Apply the contraction $\operatorname{diag}(g_i/H_i)$,
then take scalar products with an orthonormal basis of $S_H V$.
Complete these rows by auxiliary coordinate projections with a nonzero
minor on the auxiliary image. The resulting matrix is block upper
triangular. The first diagonal determinant has absolute value
$c_H(V)$ and the other has absolute value at least one by integrality.
This proves the needed lower bound on the exterior norm, up to a
fixed metric constant. Both arguments allow empty minors.

Using the primitive wedge in the ambient lattice, the finite places
outside $p$ cost a bounded amount by integrality of the inclusion
away from fixed bad primes. Over $p$ the inverse of the determinant
of the inclusion occurs in the norm of that wedge. The height is
the negative sum of the weighted log norms. Since the weights over
$p$ sum to one, the two tests give the assertion, also after averaging
over geometric lifts. In Lean the integral frames and the height
comparison are supplied by \texttt{Joint.Frames}. The selection,
divisibility, metric bound and summation are proved in
\texttt{Joint.Frames.determinant}.

\subsection{A descent argument using the square of the dimension}
\label{sp:descent}

We give the fixed-field argument used in the Lean proof of
\src{Sparse_Varieties}, Lemma~4. It works for any set of field
automorphisms acting coordinatewise on $K^n$. For a subspace $U$
let $k(U)=\dim_K U$. Suppose the function $d$ on subspaces is bounded
above, invariant under the given automorphisms, and satisfies
\[
              d(U)+d(V)\le d(U+V)+d(U\cap V).
\]
If $d$ is nonpositive on every subspace spanned by vectors fixed
by all these automorphisms, then $d$ is nonpositive everywhere.

Indeed, for $\varepsilon>0$ choose $U$ within strictly less than
$\varepsilon$ of the supremum of
$f(U)=d(U)+\varepsilon k(U)^2$.
For any translate $V$ different from $U$ we have
$k(U+V)=k(U)+a$, $k(U\cap V)=k(U)-a$, with $a\ge1$. Thus
\[
        f(U+V)+f(U\cap V)\ge2f(U)+2\varepsilon a^2.
\]
This contradicts the choice of $U$. So $U$ is stable.

To check the field of definition, induct on support size for
$x\in U$. Normalize a nonzero coordinate to one, obtaining $z$.
If $z$ is fixed there is nothing more to prove. Otherwise
$y=\sigma z-z$ is nonzero for some $\sigma$ and has smaller support.
At a coordinate $j$ with $y_j\ne0$, the vector
$z-(z_j/y_j)y$ also has smaller support than $x$. The induction
hypothesis on both vectors gives the assertion. Consequently
$d(U)\le0$, so every value of $d$ is at most
$\varepsilon(n^2+1)$. Let $\varepsilon$ tend to zero.

\subsection{Uniform approximation before restriction}\label{sp:approx}

Here $d(U)=\mathfrak a(D_U)$, with $D_U$ the determinant of the
tautological subbundle on a resolution of the Grassmannian graph.
The height functional $\mathfrak a$ averages over all lifts,
divides by $\log p$, and takes a common limit. It is nonnegative on
effective classes. Saturation gives the effective difference
$D_{U+V}+D_{U\cap V}-D_U-D_V$. For a common ample twist $H$,
$k(U)H-D_U$ is nef, so $d$ is bounded above. Invariance follows by
permuting lifts. The fixed-field test is supplied by the determinant
estimate. These are the geometric links in the descent argument.

We record the quantitative step, since the choice of a subspace
of largest slope can depend on the polarization. Use real Cartier classes modulo linear equivalence on
higher smooth models, compared by pullback. Heights are additive up
to bounded error on these classes. The limiting functional vanishes
on numerically trivial classes $Z$ by testing $H'\pm aZ$ for an ample
$H'$ on the given model and arbitrarily large integers $a$. Thus
numerical inequalities apply to the limit. Write $N$ for
the dimension and $\Delta=H^{N-1}$. For $\tau>0$ put
$\mathfrak b=\mathfrak a+\tau\Delta$. Let $m$ be the infimum of
$\mathfrak b(A)$ over ample classes proportional to rational ones
on any higher model with $A^N=1$. The mixed intersection inequality
gives $m>0$. For every big class $X$, Fujita approximation gives
\[
                     \mathfrak b(X)\ge m\operatorname{vol}(X)^{1/N}.
\]
Indeed, for each positive $t<\operatorname{vol}(X)^{1/N}$ one can
take $A$ as above with $X-tA$ pseudo-effective. Nef approximants
can be perturbed to ample ones while retaining the strict margin.

Given $0<\varepsilon<1$, choose $x>0$ with $Nx<1$ so small that
\[
 (1+Nx)^{1/N}\ge1+(1-\varepsilon/4)x,\qquad
 (1-Nx)^{1/N}\ge1-(1+\varepsilon/4)x.
\]
This uses the derivative at zero. Choose $A$ with
$\mathfrak b(A)\le m(1+\varepsilon x/4)$. For any nef $B$, set
$s=A^{N-1}B$. If $s>0$, the binomial and algebraic Morse inequalities
give $\operatorname{vol}(A\pm(x/s)B)\ge1\pm Nx$ respectively.
The two preceding bounds imply
$(1-\varepsilon/2)ms\le\mathfrak b(B)\le(1+\varepsilon/2)ms$.
For $s=0$, $\operatorname{vol}(A-tB)\ge1$ for all $t>0$ forces
$\mathfrak b(B)=0$. In particular the same $A$ satisfies
\[
       (1-\varepsilon)\mathfrak b(B)\le m A^{N-1}B
                            \le (1+\varepsilon)\mathfrak b(B)
       \qquad\text{for every nef }B .
\]

Apply the upper bound to $H$ and the lower bound to $k(U)H-D_U$,
using $\mathfrak a(D_U)\le0$. For $k(U)>0$ the result is
\[
 \frac{m A^{N-1}D_U}{k(U)}
 \le \tau\Delta H+\varepsilon(\mathfrak b(H)+\mathfrak a(H)).
\]
For the main class $L=X-Y$ with $X,Y$ nef we also have
$m A^{N-1}L\le\mathfrak b(L)+\varepsilon(\mathfrak b(X)+\mathfrak b(Y))$.
If $\mathfrak a(L)<0$, take $\tau$ and then $\varepsilon$ small
enough to retain strict negativity after adding the slope allowance
$r\sum_j(n_j+m_j)$ times the preceding upper bound. Restricting all
Harder--Narasimhan filtrations to one sufficiently ample general
complete intersection multiplies the intersections by one common
positive factor. The Mehta--Ramanathan restriction input then gives
a curve contradicting the inequality proved in Section~\ref{sp:marks}.

The formalization separates the numerical proof from the classical
volume and restriction results. See
\href{https://arxiv.org/abs/math/0608260}{Boucksom, Favre and Jonsson}
and Mehta and Ramanathan, \emph{Math.\ Ann.}\ \textbf{258} (1982),
213--224, Theorem~6.1.

\subsection{Interpolation with a common threshold}\label{sp:marks}

Here we give the measured-coordinate proof used in Lean. This is a
variation on the comparison in \src{Sparse_Varieties}, Sections 10--14.
It reuses both the normalization and the local expansion theorem of the
Box library. We explain where the geometry enters.

Work on a fixed smooth curve over an algebraically closed field.
Write $i$ for a scalar output and $b(i)$ for its digit block.
Expand the support to individual outputs and denote the resulting
down-set by $\Lambda'$. Write $D_*$ for its maximum total degree.
Suppose that $\vartheta_i=\theta_{b(i)}\ge0$ and
\[
     \sum_i e_i\vartheta_i<1-\rho\qquad(e\in\Lambda'),
     \qquad 0<\rho<1,\quad \rho\in\Q.
\]
Choose $K\ge1$ with $3/K\le\delta$. At a point $P$ write $m_P$
for the required contact order, $A_P$ for an allowance bounding
poles of the measured sections and the coefficients. Take the
precision $N$ from the Box expansion theorem for $\Lambda',K,\rho$.
At each $P$ with $m_P>NA_P$ assume that a path obstruction test
at the initial solution is nonzero of order at most $A_P$. The
residual order is $e_P=\max(0,m_P-NA_P)$.

For block $j$ let $\mu_j$ be the maximal slope of its modified
bundle on the curve. Impose
$s_j=\lfloor\max(0,\mu_j)\rfloor+1$ ordinary marks on its digits.
Use the following geometric property of the modification.
A marked digit displacement whose output coordinates vanish to
orders at least $\theta_j e_P$ wherever $e_P>0$ extends to a
section of that bundle. This follows by factoring the quotient
through the regular map from the auxiliary summand. At points
with $e_P=0$ there is no modification condition. A nonzero
extended section would give a saturated line of degree at least
$s_j>\mu_j$. Thus the only such displacement is zero.

Let $W$ be the image of the marked digit space in the space of
output coefficients at one site. Three consequences will be used.
The map to this image is injective. Setting all coordinates of
threshold different from $a$ equal to zero preserves $W$, since
this operation preserves entire blocks. Finally, any nonzero
$x\in W$ has some nonzero output section $x_i$ with
\[
                e_P>0,\qquad \operatorname{ord}_P x_i
                            <\vartheta_i e_P.
\]
If a section has a pole, the nonnegative part of the order is
still at most $\vartheta_i m_P$.

\begin{lemma}[Measured interpolation]\label{sp:measured}
Consider $r$ sites with the same multiplicities and allowances.
Let an affine family through the initial configuration be cut
by $c$ fixed equations, including the marks. Suppose the resulting
family has finite fibre over the initial digit sections and each
output is affine in its own digit block. Suppose also that the
prescribed contact equations hold on that family. With $m$ scalar
outputs and $s$ contact points, the local dimension before these
$c$ equations is at most
\[
                  c+rm\left(\delta\sum_P m_P+s\right).
\]
\end{lemma}
\begin{proof}
For each $P$ and output take the Taylor table of the displacement
after multiplication by a uniformizer to power $A_P$. Impose
its vanishing at $\lceil 3m_P/K\rceil$ distinct nonzero constant
multiples of a common parameter of order $R/m_P$, where
$R=1+\rho/4$. A single auxiliary parameter suffices by clearing
denominators. These equations have total cost at most the second
term of the stated bound.

If the dimension is larger, the simultaneous normalization of the
Box argument supplies a site with growth exponents $0\le u_i\le1$,
$\sum_i e_i u_i\le1$ for all $e\in\Lambda'$ and equality for some
$e$. Indeed the output fibre is finite by injectivity. Each
displacement coefficient of output $i$ has valuation at least
$-u_i$, with equality somewhere if $u_i>0$. Write
$\eta=3\rho/(4D_*)$. Some $i$ satisfies
$u_i>\eta+R\vartheta_i$, since otherwise the sharp monomial
would have weight at most $3\rho/4+R(1-\rho)<1$.
Choose $u_i$ maximal among outputs having this same threshold.

Keep only the coordinates at this threshold. The leading-vector
lemma of the Box proof applied to the entire retained vector gives
a nonzero $x$ over the ground field. Every linear form nonzero
at $x$ has exact valuation $-u_i$ on the retained vector.
All linear forms annihilating $W$ therefore vanish at $x$, so
$x\in W$. Choose a detecting output $j$ and point $P$ as above.
The Taylor table for $j$ has a nonzero coefficient at $x$ in an
index at most $A_P+d$, with
$d=\max(0,\operatorname{ord}_P x_j)$. The table is long enough by
the pole degree bound. This coefficient is a linear form. Its
valuation on the displacement is $-u_i$, forcing
$\vartheta_j=\vartheta_i$ and $u_j\ge u_i$. By maximality there
is equality.

The local expansion inequality of the Box library
(\texttt{Clustered.Table.ceiling}) now applies to the original
unmasked equations. It gives
\[
           u_i=u_j\le\eta+R d/m_P
                  \le\eta+R\vartheta_i,
\]
a contradiction. No independent choice of leading vectors for
correlated rows was made.
\end{proof}

For clarity, write $L$ for the degree on the fixed curve of
$K_Y+D+2B_0+(1+rm\delta)F$ pulled back from the original model.
Write $n_j$ for the number of digits in block $j$. On a good
reduction of characteristic $\ell$, use a field Frobenius of
degree $q=\ell^t$ and let $u_j(t)$ be the new maximal slopes.
Spreading, preservation of the semistable factors, and the
classical semistable Frobenius bound give
$u_j(0)=\mu_j$ and $u_j(t+1)\le\ell u_j(t)+D_0$, with $D_0$
uniform in $\ell$. One can take the maximum over blocks of
$(\operatorname{rank}-1)\max(0,2g-2)$. See
\href{https://arxiv.org/abs/1408.5117}{Zhao, Section 2, (2.1)}
for the Shepherd-Barron bound in positive genus, and use splitting
in genus zero. Apply it to the semistable factors, since the top
slope of an extension is bounded by the larger of the two top slopes.
For any $\xi>0$ choose $\ell$ with $D_0\le(\ell-1)\xi$. Induction
gives $u_j(t)+\xi\le q(\mu_j+\xi)$.

The geometric dimension inputs are the tangent minus obstruction
bound $-\deg h^*K_Y-O(1)$ and a cost at most
$2\deg h^*B_0+\deg h^*(D+F)+O(1)$ for fixing the parameters
and the divisors, as in \src{Sparse_Varieties}, Section 11.
The marks cost at most $r\sum_j n_j(\max(0,u_j(t))+1)$.
The number of geometric points in the contact support stays
bounded under Frobenius. Lemma~\ref{sp:measured} consequently yields
\[
              -O(1)\le qL+r\sum_j n_j\max(0,u_j(t)).
\]
Letting $q$ grow on this reduction and then $\xi$ tend to zero
proves $L+r\sum_j n_j\max(0,\mu_j)\ge0$.
The Lean statement \texttt{Contact.Spread.curve} takes the
geometric reduction and deformation data explicitly.

\subsection{Measured blocks on a fixed support}

Consider the second and third tasks of the sparse comparison, including
the uniformity in the subspace. We use the notation of
\emph{Sparse Varieties}, Proposition 3, Sections 4--14. Write $r$ for
the number of copies and $I$ for the set of observed rows. The exponent
set $\Gamma$ is downward closed. The coefficients, offsets and matrices
are shared among the copies.

\begin{proposition}
For a fixed layout suppose the geometric data described below exist
for each strict rounded weight vector and $K>3$, $N\ge2$. Then the
layout admits the model realizations for the normalized estimate.
Given a presentation by this layout and fixed-pair truncation, the
normalized prime estimate follows.
\end{proposition}

The interfaces are \leanref{BeyondBox/SupportModels/Realize}{94}{BeyondBox.SupportModels.Geometries},
\leanref{BeyondBox/SupportModels/Realize}{99}{BeyondBox.SupportModels.realizations} and
\leanref{BeyondBox/SupportModels/Realize}{110}{BeyondBox.SupportModels.prime}. The prime estimate here is the
bounded determinant case. The remaining partition and transfer steps
are separate.

\begin{proof}
\paragraph{Support and contact.}
Include the prime in the shared parameters so a polynomial $P$ takes
the value $p$. Shrinking by $P$ preserves the generic support and all
selected fibres. This choice precedes $r$, hence so does the base
height constant. On the generic support power every evaluated equation
is nonzero, by specializing its free constant column to one and all
other columns to zero. The path criterion supplies a nonzero test at
each site.

Take the simultaneous compactification and resolution as geometric
inputs, including the diagonal blowup, coordinate maps, discrepancies
and integral generating frames away from fixed bad primes. Let $F$ be
the divisor of the ideal generated by the zero divisors of $P$ and the
equations. Write $S$ for the sum of coefficient poles and enlarged
output poles. The latter use the offset pole and all digit and entry
poles in the row. The valuation inequality thus clears all test poles
by $dS$ for the largest test degree $d$. If $J_a$ is the least cleared
order at site $a$, set
\[
 A=S+\sum_a J_a,\qquad B_*=\min(F,NA),\qquad E=F-B_*.
\]
The minimum uses principalization of the sum of the ideal of $F$ and
the $N$th power of the product of the pole and cleared test ideals.
Its extra generators choose one test per site in each factor. This
leaves the smooth chart with $P$ invertible unchanged, even when the
individual test ideals have base points there.

Impose the prime congruences, auxiliary clustering, digit and lift
bounds, and successful site tests on the generic arithmetic filter.
Each eventual condition excludes the zero of one nonzero chart
function at all sufficiently large indices. Multiplying its polynomial
representative into the tuple open therefore realizes the condition
on every admissible tuple of this smaller open. This argument needs
no properness of the filter. The separate sampling step gives
properness in a counterexample.

The relative comparison with an empty list of extra equations keeps
the diagonal discrepancy. Since $F\le Z(P)$, its height is at most
$\log p+O(1)$. At a good counting prime the generating norm for $F$
is $p^{-1}$, using $P=p$ and the congruences. Repeating the successful
test selections gives a unit word. The quotient of generating norms
gives $\|E\|_p=p^{-1}$.

\paragraph{One charge per independent direction.}
Use the simultaneous root cover, heights with their bounded-error
rules and growth on higher models, and the numerical intersection
inputs. Average over all geometric lifts on the common open of each
finite comparison. Addition and scalar errors stay bounded, and
permuting the lifts preserves the average. The main class is pulled
back from $K_Y+D+2B_0+(1+r|I|\delta)F$ on the original target.
The shared coordinates charge $B_0$ once.

An invariant function descends to the fraction field of the chart
ring by Galois theory. Clear denominators in fixed spanning vectors
and extract a basis. A nonzero minor stays nonzero on a single
principal open, providing the common rational specialization.
In its saturated lattice take bases adapted to the pure digit kernel
and auxiliary image. The local geometric input gives the integral
maps in such frames and the determinant metric comparison.
At infinity the digit denominator is $\max(1,\max_a |x_{ai}|)$, at
most the specified grid width. Multilinearity expands a determinant
of contracted digit rows into coordinate minors with coefficients
of absolute value at most one. With $n$ digits this costs at most
$(n+1)^n$. Adjoining auxiliary rows multiplies each minor by an
auxiliary minor since the lower left block vanishes.

At $p$ subtracting offsets leaves the recorded linear map. Expansion
in the pure digit basis gives residue lifts of its full image. Every
column of the tautological lattice maps to zero modulo the local
equation $\varpi$ of the modification. The root law
$\|\varpi\|^w=\|E\|_p^a$, $w\theta_j=a$, gives
$\|\varpi\|=p^{-\theta_j}$. Other good finite terms are nonpositive
and the bad terms have bounded sum. The resulting frames feed
\leanref{BeyondBox/Joint/Height}{49}{BeyondBox.Joint.Frames.determinant}. Thus all output conditions
on this block charge their joint rank once. For two subspaces, in
adapted local frames the index determinant of the sum in its
saturation is integral. The block determinant identity gives the
effective difference $D_{U+V}+D_{U\cap V}-D_U-D_V$. With the nef
twist and higher model estimates as inputs, this is the inequality
needed by the simultaneous slope comparison.

\paragraph{The restricted curve.}
Use common curve restriction with top slope data and arbitrarily large
good residue characteristics $\ell$. Compute the degree of the main
class by adding the individual intersections at the common scale.
At a curve point let $m,s$ be the orders of $F,S$, and $v_{a,t}$ the
test orders, allowing infinity for zero. Put
$A'=s+\sum_a(ds+\min_t v_{a,t})$. The least word order is $NA'$ by
repeating minimizing choices. The combined generators divided by a
local equation of $B_*$ generate the unit ideal, so one is a unit on
the curve. This gives $\operatorname{ord}(B_*)=\min(m,NA')$ directly.
The corrected multiplicity after amplification by $q=\ell^{be}$ is
$q(m-NA')_+$, with the same contact support.

Use the unmarked Hom chart with tangent and obstruction dimensions
$h^0,h^1$ and the Riemann--Roch identity. Fixing the base, boundary
and common contact costs $2q\deg B_0+O(1)$, $q\deg D$ and $q\deg F$
equations. Common contact forces every evaluated equation to vanish
to the specified order. Write digit sections in complete pole bases.
Multiplication by the fixed matrix sends each bounded digit section
into its enlarged output pole space. In these bases the output change
is a linear projection supported in its own block. Frobenius preserves
the affine formula. The output adds no new boundary charge.

For block $j$ choose $s_j=\lfloor\max(0,\mu_j(q))\rfloor+1$
ordinary marks per site, with $\mu_j(q)$ the amplified top slope
bound. This costs at most $r\sum_j n_j s_j$ linear equations for
digit plus auxiliary ranks $n_j$. A direction with the required
componentwise contact gives integral quotient coordinates after
division by the local equation of the modification. This uses only
the forward auxiliary map. A nonzero marked direction then has
minimum order nonnegative everywhere and positive at each mark.
Summing gives a saturated line of degree at least $s_j$, impossible.
Writing the marked kernels in bases gives the blockwise projection.
The free digit projection has finite fibres, so zero displacement
in the marked coordinates also has finite fibre. The local dimension
is at least $(h^0-h^1)_+$ before the charged equations. The overhead
and contact support size are independent of $q$. Cofinality of $be$
and the one-Frobenius slope input give
\leanref{BeyondBox/SupportModels/Reduced}{55}{BeyondBox.SupportModels.Restrict.spread}. The existing projected
contact, slope comparison and height conflict now apply.
\end{proof}
\paragraph{Scope of the geometric premises.}
The Lean result is conditional on the simultaneous existence and
compatibility of the stated geometric data. It does not construct
resolutions or projective Hom schemes in Lean. Relevant background
includes
\href{https://arxiv.org/pdf/math/0508332}{Koll\'ar, \emph{Resolution of
singularities}, Theorem 26} for characteristic-zero principalization,
\href{https://arxiv.org/pdf/2008.08153}{Matsuzawa, Theorem 4.33} for
local heights, and
\href{https://arxiv.org/pdf/math/0608260}{Boucksom--Favre--Jonsson,
\emph{Differentiability of volumes of divisors}, Proposition 3.3} for
the algebraic Morse inequality. The common restriction uses
\href{https://repository.ias.ac.in/20414/1/308.pdf}{Mehta--Ramanathan,
Math.\ Ann.\ 258 (1982), Theorem 6.1}. Preservation of semistability
after shrinking the arithmetic base can be read from projective
relative Quot schemes for destabilizing quotients, using a uniform
generating twist to bound their degrees below. See
\href{https://arxiv.org/pdf/math/0504590}{Nitsure, \emph{Construction
of Hilbert and Quot schemes}, Theorem 5.1}. For the slope estimate on
semistable factors see
\href{https://arxiv.org/pdf/1408.5117}{Zhao, (2.1) and Proposition 2.1},
and for the local Hom dimension estimate see
\href{https://perso.imj-prg.fr/wp-content/uploads/debarre-pub/NotesGAEL.pdf}{Debarre,
Theorem 1.9}. We use fixed-pair truncation as explained in Chapter~\ref{bc:chapter}.

\section{Cubics and a sharp bound for curves}
A geometrically integral affine curve admits a nonconstant polynomial path exactly when its smooth projective normalization is rational with one point over infinity, geometrically. For necessity extend the path to a surjection from $\PP^1$ onto the normalization and use L\"uroth's theorem. Only the pole of the parameter can map above infinity. Conversely, in this situation the affine coordinates are polynomials $P_j(t)$ in a parameter with its sole pole there. The pullback of the hyperplane at infinity on the normalization has degree $d$, the degree of the curve. The maximum coordinate degree is therefore $d$.

This classification alone would leave the whole graph $y=x^3$ untreated. A sum of several copies supplies a second equation, in which most tuples cannot move. The essential fact is independent of the height hypothesis.

\begin{lemma}[A sum of $e$ polynomial values]\label{sp:jac}
Fix $e\ge2$ and $K\ge0$. There is a bound $B$ such that over any
field $F$ of characteristic zero or greater than $B$, for any
$P\in F[X]$ of degree $e$, a nonzero polynomial in $e$ variables
of total degree at most $B$ vanishes on every $u\in F^e$ admitting
$f_i\in F[T]$ of degrees at most $K$ with $f_i(0)=u_i$,
at least one nonconstant, and
\[
            \sum_i P(f_i(T))=\sum_i P(u_i).
\]
In particular one may take $F$ to be an algebraic closure.
\end{lemma}
\begin{proof}
We use the Jacobian calculation of \src{Sparse_Varieties}, Lemma~7.
For uniformity we give the quotient argument used in the Lean proof.

\emph{The characteristic-zero obstruction.}
Suppose $F$ has characteristic zero and the $u_i$ are algebraically
independent over a subfield $E$ containing the coefficients of $P$.
Choose $E$-derivations $\partial_j$ of $F$ with
$\partial_j u_i=\delta_{ij}$. For example, extend $u$ to a
transcendence basis and use separability. In Lean the same step lifts
$u_i\mapsto u_i+\delta_{ij}\varepsilon$ through the dual numbers
with $\varepsilon^2=0$ by formal smoothness.

Apply $\partial_j$ coefficientwise. The matrix $(\partial_j f_i)$
is the identity at $T=0$. Replace one column by $f'$ retaining a
nonzero determinant. This is possible by Cramer's rule since $f'\ne0$.
Call the resulting matrix $J$ and the replaced column $r$.
Differentiating the identity gives
\[
                  (P'(f_i))_i J=w,\qquad w\in F^e,\quad w_r=0 .
\]
Put $a=\max_i\deg f_i>0$ and take $i$ attaining it. Replace row $i$
of $J$ by $w$. The determinant is $P'(f_i)\det J$, of degree at least
$(e-1)a$. Each nonzero term in its expansion uses the constant row
outside column $r$, hence uses a derivative of degree at most $a-1$
in some other row. Its degree is at most $(e-1)a-1$, a contradiction.

\emph{Uniformity.}
If the statement fails, choose for each $n\ge1$ a field $F_n$ of
characteristic zero or greater than $n$, a polynomial $P_n$ of degree
$e$, and the locus $S_n$ of starting tuples admitting the stated
motions. No nonzero polynomial of degree at most $n$ vanishes on $S_n$.
Consider the ring
\[
     R=\prod_{n,\,x\in S_n} F_n .
\]
Call a section negligible if, for some $d$ and every $n\ge d$, it
vanishes off the zero set of some nonzero polynomial of degree at
most $d$ in that slice. These sections form an ideal, by multiplying
the exceptional polynomials for two sections. It is proper by the
assumption on $S_n$. Take a quotient field $L$ by a maximal ideal
containing it and write $\pi:R\to L$. Each fixed positive integer
is invertible on all sufficiently late slices, so $L$ has
characteristic zero. The image $E$ of the sections constant on each
slice is a subfield. To obtain a reciprocal, take pointwise inverses
with zero sent to zero and use $a^2 a^{-1}=a$ with this convention.

The images $u_i$ of the coordinate sections $x_i$ are independent
over $E$. Indeed, lift any relation coefficientwise to a family $Q_n$
of bounded degree. Let $v(n,x)=Q_n(x)$, so $\pi(v)=0$.
For each coefficient section $c$, put $h=c/v$ where $v\ne0$ and
$h=0$ elsewhere. Then $c-vh$ is negligible. On a slice where $Q_n$
is identically zero, $c$ is already zero and the exceptional
polynomial can be taken to be one. Thus $\pi(c)=0$ for every
coefficient, as required.

Now assemble the $P_n$ and a choice of motions for all $(n,x)$ into
polynomials over $R$. Their degrees are uniformly bounded, so their
identities hold coefficientwise. In the quotient the leading
coefficient of $P$ stays nonzero since it was a unit. At least one
positive coefficient of the motions also stays nonzero. In fact,
for the finite list of such coefficient sections $c$, the product
$\prod_c(1-cc^{-1})$ is zero pointwise. If all their images were
zero this product would map to one. This yields the forbidden
characteristic-zero motion.
\end{proof}

\begin{proposition}[Curve bound from the sparse comparison]
Suppose a geometrically integral curve is defined set-theoretically by equations with $\prod_j N_j^{\nu_j}\le p$ for every monomial. Let $A_j$ be bounded-doubling scalar sets of sizes $N_j$ and $M=\prod N_j$. Assuming Input~\ref{sp:sparse}, its grid count is
\[
        \ll M^\eps\begin{cases}
        1&\text{if there is no geometric polynomial path},\\
        \min_{j:e_j>0}N_j^{1/e_j}&\text{otherwise},
        \end{cases}
\]
where $e_j=\deg P_j$ in the polynomial parametrization.
\end{proposition}
\begin{proof}
Only the second case requires work. Remove the bounded number of singular points, lift each remaining point uniquely to a normalization parameter, and call the resulting number $R$. Choose a coordinate of degree $e=e_j>0$. Degree one is immediate. For $e\ge2$, count $e$-tuples by the sum of that coordinate. The fixed-fold sumset has size $O(N_j)$ by the bounded-doubling sumset estimate. In the system of $e$ copies with one fixed sum, each new monomial is linear. The original weights from each copy are still feasible. Thus tuples without a short path contribute $\ll N_j M^{e\eps}$ in total.

A nonconstant motion lifts in each moving copy to a polynomial on the normalization of bounded degree, by the one-place description and multiplication of degrees. Constant copies retain their parameters. Lemma~\ref{sp:jac} and the elementary polynomial grid bound give $O(R^{e-1})$ exceptional tuples \emph{over all sums}, since the sum is already determined by the tuple. Hence $R^e\ll N_jM^{e\eps}+R^{e-1}$. Absorb the last term for large $R$.
\end{proof}

For an absolutely irreducible plane cubic on two sets of common size $N$ with $N^3\le p$ this yields $N^{1/3+\eps}$ in the worst case. The graph $y=x^3$ on $[1,N]^2$ gives at least $\lfloor N^{1/3}\rfloor$ points. A smooth projective cubic has genus one. The affine cubic $x^2y=1$ has two places at infinity. Both consequently receive the stronger $O(N^\eps)$ estimate.

There is a useful extension when the observed coordinates are linear measurements with multiplicity. Put $\Psi=\min_{\theta\in\Theta}\prod\Phi_{\theta_j}(S_j)$ and $S=\prod S_j$. If $P$ parametrizes the curve, write $e_\ell=\deg(\ell\circ P)$ for a linear functional $\ell$ on the measured space. Corollary 12 of the sparse draft gives the weighted count
\[
              W\ll M^\eps\Psi\min_{e_\ell>0}|\ell(S)|^{1/e_\ell}
\]
with distinct values in $\ell(S)$. To see the extra factor, the point flats bound each point mass by $\Psi$. In the proof above the exceptional tuples now cost $O(\Psi W^{e-1})$ by the weighted polynomial grid bound. If $S_0$ is the support, its largest $\ell$-fibre has size at least $|S_0|/|\ell(S)|$. Translate this fibre by representatives of distinct values of $\ell$ on the $e$-fold sumset. The translates are disjoint in $(e+1)S_0$, which has size $O(|S_0|)$ by bounded doubling. Hence there are $O(|\ell(S)|)$ sums, giving the claim.

\section{Higher dimension and two different improvements}
For geometrically integral $X\subset\mathbb A^m$ of dimension $h\ge1$ and degree $d$, Theorem 10 of \src{Sparse_Varieties} gives under (V), for $|A|=N$, $|A+A|\ll N$, $N^d\ll p$,
\begin{equation}\label{sp:grid}
       |X(\F_p)\cap A^m|\ll N^{h-1+1/d+\eps}.
\end{equation}
One can omit $1/d$ when the geometric support of the boundary at infinity is not a single linear space. The use of a common set matters. Bounded-coefficient changes of variables send each coordinate to a fixed sum or difference of $A$, of size $O(N)$. Sections 22--23 project to a hypersurface while preserving the degree, choose plane sections and bound the exceptional slices. For unrelated inputs the same changes could destroy the size control. The cylinder $x_2=x_1^d$ with $h-1$ free coordinates on the interval grid proves the general exponent necessary.

\subsection{A smoothness test and a grid bound}

The smoothness test of \src{Sparse_Varieties}, Theorem~9, also gives
a statement on projections. We give the proof used in the formalization.
It avoids a degree estimate for the elimination of the path parameters.

\begin{theorem}[Exceptional projections]\label{sp:smooth}
Let $m=c+h$, $h\ge1$, and let $G_1,\ldots,G_c$ have degrees at most
$d_1,\ldots,d_c$, all $d_i>0$, with $\sum_i d_i\ge m$. Work over an
algebraically closed field. Assume the gradients are independent
at every common zero. Assume also that the forms of degrees $d_i$
in the $G_i$ have independent gradients at every common nonzero zero.

Fix $K$. For characteristic zero or sufficiently large, let $S$ consist
of the starting points of nonconstant polynomial paths of degree at
most $K$ on the common zero set. Every projection of $S$ onto $h$
coordinates satisfies a nonzero polynomial relation of degree at most
$B$. Both $B$ and the characteristic threshold depend only on the
degree bounds, $m$ and $K$. If $E\subset S$ is a finite set with at
most $N\ge1$ values per coordinate, then
\[
                         |E|\le (B+1)^m N^{h-1}.
\]
\end{theorem}
\begin{proof}
Fix a projection $\pi$ and a path $f$ of exact degree $1\le a\le K$.
Write $M=(\partial_jG_i(f))_{ij}$ over $F[T]$. Say the path admits
a lift if there is an $m$ by $h$ matrix $J$ of polynomials of degrees
at most $a$ satisfying
\[
                       MJ=0,\qquad \pi J(0)=I_h.
\]
These are the tangent equations for varying the projected starting
point, keeping the path degree at most $a$.

\emph{No lift exists.}
There is a polynomial matrix $U$ with $MU=I_c$. Indeed the scalars
$r$ for which $MV=rI_c$ has a polynomial solution form an ideal.
This ideal contains the determinant of every square completion of $M$
by the adjugate formula. At each $t$ there is a completion by constant
rows with determinant nonzero at $t$, so a generator has no root and
is a unit.

For any $h$ by $m$ matrix $T_0$, block multiplication gives
\begin{equation}\label{sp:completion}
 \det\begin{pmatrix}M\\ T_0\end{pmatrix}
 \det\begin{pmatrix}U&J\end{pmatrix}
 =\det\begin{pmatrix} I_c&0\\T_0 U&T_0J\end{pmatrix}
 =\det(T_0J).
\end{equation}
Taking $T_0=\pi$ shows $\det(U\ J)\ne0$. Since $f'$ is a nonzero
vector in the kernel of $M$ for characteristic zero or greater than
$K$, its expansion in the columns of $(U\ J)$ over $F(T)$ uses only
columns of $J$. Replace a column of $J$ by $f'$ keeping the determinant
nonzero. Equation~\eqref{sp:completion} still holds.

Put $v=[T^a]f$. Taking top coefficients gives $G_i^{(d_i)}(v)=0$
for the degree-$d_i$ parts. Row $i$ of $M$ has degree at most
$a(d_i-1)$ and its coefficient there is $\nabla G_i^{(d_i)}(v)$.
Since $v\ne0$, choose a constant $T_0$ completing these coefficient
rows to an invertible matrix. The first determinant on the left of
\eqref{sp:completion} has degree exactly $a\sum_i(d_i-1)\ge ah$.
The right side has degree at most $ah-1$ because of the derivative
column. This contradiction rules out a lift.

\emph{Uniform critical values.}
For each fixed $a$, consider the projected origins of paths of degree
at most $a$ for which no lift exists. We claim that a nonzero
polynomial of bounded degree vanishes on this set, even without the
rank conditions. If this fails, repeat the quotient construction of
Lemma~\ref{sp:jac} on these projected origins. Choose one witnessing
path per site. The equations and the paths assemble because all
degrees are bounded. Over the quotient field $L$ the projected
origin is independent over the field $E$ of slice constants.
Apply derivations dual to its coordinates to the coefficients of
the path. The chain rule gives a lift over $L$.

Lift the coefficients of this matrix back to the product ring,
retaining the degree bound. The finitely many coefficients of
$MJ$ and entries of $\pi J(0)-I_h$ all map to zero. They vanish
simultaneously at some site by the product argument at the end of
Lemma~\ref{sp:jac}. This contradicts the choice of path at that
site. Multiplying the resulting relations for $1\le a\le K$ proves
the assertion. For a geometrically integral variety of dimension
$h$, some $h$ coordinates are algebraically independent. Choosing
this projection cuts out a proper closed subset on the variety.

\emph{Counting.}
Project away the first coordinate. Each tail has at most $N$ extensions.
Keep separately the tails having more than $B$ extensions. All tails
inherit the relations on $h$ coordinates. The retained tails satisfy
relations on every $h-1$ coordinates, since the leading coefficient
in the first variable of the corresponding relation must vanish
there. It is a nonzero polynomial of degree at most $B$. A relation
on zero coordinates forces the set to be empty. Induction on the
ambient dimension now gives at most
\[
  B(B+1)^{m-1}N^{h-1} + N(B+1)^{m-1}N^{h-2}
     =(B+1)^m N^{h-1}
\]
points for $h\ge2$. For $h=1$ the retained tails are absent. In
dimension zero there is at most one point. This proves the bound,
allowing repeated coordinates in the projection tests.
\end{proof}

The projection and counting conclusions hold without an integrality
assumption. The assertion about a proper closed subset uses the
usual dimension interpretation of a transcendence basis. No height
conjecture is used in Theorem~\ref{sp:smooth}.

\subsection{The curve and common-grid consequences of sparse comparison}

We work geometrically over $k=\overline{\F}_p$. The height hypothesis
enters through the measured comparison. The geometric inputs on the
normalization, the singularities, projections and general sections are
recorded explicitly below.

\begin{lemma}
A geometric integral affine curve admits a moving polynomial path if
and only if its normalization is rational with a single place over
infinity. In a primitive polynomial parametrization the largest
coordinate degree is the degree of the curve.
\end{lemma}
\begin{proof}
Suppose $f=(f_i)\in k[T]^m$ is a moving path. Its image is dense,
since one coordinate takes every value and every proper hypersurface
section is finite. Apply polynomial L\"uroth to $k(f_i:i)$ to obtain a
nonconstant polynomial $r$ and polynomials $P_i$ with
$f_i=P_i(r)$ and $k(f_i:i)=k(r)$. Express $r=A(f)/B(f)$ by clearing
field operations, with $B(f)\ne0$. Surjectivity of $r$ gives
$A(P(t))=tB(P(t))$. Thus $P$ has a rational inverse. The ring $k[T]$
is integral over $k[P_i:i]$, since any nonconstant coordinate gives
a monic equation for $T$ after scaling. Lying over shows that every
affine point has a parameter, including the singular points.

For any moving path $g$ the same rational inverse is defined over
$k(T)$ by density. For each $i$, clear the denominators of the
identity $P_i(A/B)=x_i$ on the curve and evaluate on $g$.
Consequently $P_i(A(g)/B(g))=g_i$. Taking a nonconstant $P_i$
shows that $A(g)/B(g)$ has no finite pole, so is a polynomial. This
also bounds its degree by the maximum coordinate degree of $g$.

The nonsingular projective model of this function field is
$\PP^1$. Its affine coordinates have poles only at the parameter's
infinity. Conversely, on a rational normalization put the unique
place at infinity there. Each reduced denominator has no root over
$k$ and is constant. Pullback of a general affine hyperplane has
degree $d$, while every linear combination has pole order at most
$d$. Thus every $\deg P_i\le d$ and at least one equals $d$. The
formal statements use rational charts with a rational inverse, and
use the normalization invariants and the hyperplane degree formula
as geometric inputs. See \leanref{BeyondBox/SparseApplications/OnePlace}{65}{BeyondBox.SparseApplications.Geometric.rational_iff},
\leanref{BeyondBox/SparseApplications/Lift}{56}{BeyondBox.SparseApplications.Geometric.Resolution.lift},
\leanref{BeyondBox/SparseApplications/Onto}{86}{BeyondBox.SparseApplications.Geometric.onto} and
\leanref{BeyondBox/SparseApplications/Curve}{77}{BeyondBox.SparseApplications.CurveData.hyperplane}.
For the identification with projective models see the Stacks
Project, \emph{Curves and function fields},
\url{https://stacks.math.columbia.edu/tag/0BXX}.
\end{proof}

\begin{proposition}
Write $M$ for the input mass and
$\Psi=\min_{\theta\in\Theta}\prod_j\Phi_{\theta_j}(S_j)$.
For a positive-degree linear observation $e=\deg(\ell\circ P)$
the curve count with multiplicity is
\[
 W\ll M^\eps\Psi\,|\ell(S)|^{1/e}.
\]
\end{proposition}
\begin{proof}
The point flat in each block bounds the mass at every measured point
by the product of its flat factors. This remains true with repeated
digit images. Delete singular points at a cost $O(\Psi)$ by the
bounded singularity count. The parameter of each remaining point
is unique. For a constant motion keep that parameter, and for a
moving one apply the polynomial lift above.

For each of $e$ copies keep the original support in that copy and
repeat the original weights. The additional relation
$\sum_s\sum_i\ell_i x_{si}=y$ only uses constants and coordinate
axes. It follows that the comparison on these copied blocks costs
$O((M^\eps\Psi)^e)$ at each fixed sum for tuples through which
the lifted parameters do not move. Indeed a motion downstairs
would lift to a nonconstant motion on the fixed sum level of
$\ell\circ P$. Digit words are retained as labels throughout.

For the distinct support $S_0$, a largest fibre of $\ell$ has size
at least $|S_0|/|\ell(S_0)|$. Its translates by representatives for
distinct values on $eS_0$ are disjoint in $(e+1)S_0$. Bounded
doubling thus gives $O(|\ell(S_0)|)$ sums. The exceptional parameter
tuples lie on the bounded-degree hypersurface of the polynomial
sum lemma. The weighted polynomial grid bound costs
$O(\Psi W^{e-1})$ over all sums, since each parameter fixes one
output. Absorption proves the result. For the finitely many smaller
characteristics, count all output points and apply the point-mass
bound. All constants are chosen before the prime, and the finite
range $1\le e\le d$ permits taking the best observation.
See \leanref{BeyondBox/SparseApplications/Weighted}{71}{BeyondBox.SparseApplications.Weighted.sets} and
\leanref{BeyondBox/SparseApplications/Digits}{25}{BeyondBox.SparseApplications.Weighted.digits}.

On independent scalar sets choose weights $\log_p N_j$. The
per-monomial condition makes them feasible and every flat factor
equals one. Only finitely many down-sets occur inside the fixed
degree simplex, giving uniform constants even for varying supports.
The path-free case uses a single comparison. In particular plane
cubics on equal sides give $N^{1/3+\eps}$, with $N^\eps$ for
smooth projective cubics by genus one, and also for $x^2y=1$
because $f^2g=1$ forces both polynomials to be constant.
See \leanref{BeyondBox/SparseApplications/Windows}{48}{BeyondBox.SparseApplications.sparse_curve} and
\leanref{BeyondBox/SparseApplications/Cubics}{36}{BeyondBox.SparseApplications.cubics}. For the plane genus
formula see the Stacks Project, \emph{Plane curves},
\url{https://stacks.math.columbia.edu/tag/0BYA}.
\end{proof}

\begin{proposition}
Suppose $X$ is geometrically integral of dimension $h\ge1$ and
degree $d$. On a common bounded-doubling set $A$ of size $N$ with
$N^d\ll p$, the comparison gives
\[
 |X(\F_p)\cap A^m|\ll N^{h-1+\lambda+\eps},
 \qquad \lambda=1/d.
\]
One may take $\lambda=0$ if the support at infinity is not a
single linear subspace.
\end{proposition}
\begin{proof}
Choose $h$ bounded linear forms successively on the boundary. Each
proper section has at most $d$ components by B\'ezout. Pick one point
per component and avoid its annihilating hyperplane. The product of
the corresponding linear tests is nonzero and has degree at most
$d$. A grid of $d+1$ coefficients in each variable therefore suffices
when $p>d$. Each proper cut lowers dimension, so no point survives
all $h$ rows.

With the homogenizing coordinate these rows define a finite map to
$\PP^h$, since the hyperplane pullback is ample. Its degree is $d$
and $p>d$ ensures separability. In the geometric generic fibre
avoid the nonzero pairwise differences to choose one extra row.
If the boundary is nonlinear its span has projective dimension at
least $h$. On that span the initial rows have rank $h$ by finiteness.
Also avoid a nonzero vector in their common kernel on the span.
At most $d^2+1$ linear tests suffice. This projection is finite and
birational onto a degree $d$ hypersurface. Its geometric fibres have
size at most $d$ and in the nonlinear case its boundary still spans
the target hyperplane at infinity.

Write $(u,v,s)=Uy$ with $h-1$ slice coordinates $s$. General
sections are geometrically integral by Bertini and transversality.
For the irreducibility assertion see the Stacks Project,
\emph{Bertini theorems},
\url{https://stacks.math.columbia.edu/tag/0G4C}.
The projective multiplication maps detecting reducible ternary forms
are proper. Their images are closed, so the fixed-degree tests can
be chosen over $\Z$. Substitute the adjugate formula for the section
and retain a test $H(U,s)$ nonzero generically. A nonzero coefficient
in $s$ is a polynomial test in $U$. Multiply by the determinant and
leading-coefficient tests. When the boundary is nonlinear add the
test excluding pure powers on the line at infinity. A general line
misses the singular set of the reduced boundary and meets its smooth
locus transversely in at least two points. Thus this last test is
nonzero generically. Bounded polynomial avoidance selects one
matrix for all slices.

The geometric facts about the generic fibre, degree, span and open
tests enter the Lean statements through
\leanref{BeyondBox/SparseApplications/Higher}{35}{BeyondBox.SparseApplications.Projection.Projective} and
\leanref{BeyondBox/SparseApplications/Charts}{36}{BeyondBox.SparseApplications.Projection.Birational}.
The row choices, extraction of the coefficient, multiplicity,
control of the alphabet and counts on both kinds of slices are
deduced from these inputs. In particular every exceptional slice
still has a nonzero leading $u^d$ term on every vertical line.
With $h\ge2$ there are $O(N^{h-2})$ exceptional slices and each
costs $O(N)$. For $h=1$ the nonzero slice test is constant.
Ordinary slices use the curve bound, and two places at infinity
exclude polynomial parametrizations. The two bounded changes carry
each coordinate into a fixed sumset enlarged by zero, of size
$O(N)$ and bounded doubling. Shortening the comparison lengths
absorbs the constant in $N^d\ll p$. Small primes contribute a
bounded amount. See
\leanref{BeyondBox/SparseApplications/Application}{24}{BeyondBox.SparseApplications.Projection.from_height}.
\end{proof}

On $[1,N]$, the graph $y=x^d$ with $h-1$ free coordinates contributes
at least $N^{h-1}\lfloor N^{1/d}\rfloor$ points. The equation is
prime after every field extension because it is monic linear in $y$.
Taking $N=t^d$ and primes exceeding $N^d$ excludes every smaller
uniform spatial exponent. See
\leanref{BeyondBox/SparseApplications/Sharp}{46}{BeyondBox.SparseApplications.Cylinder.sharp}.

The smoothness assertion uses no comparison. Apply the complementary
minor obstruction and the bounded critical-value elimination of
\leanref{BeyondBox/Smooth/Exceptional}{50}{BeyondBox.Smooth.exceptional} to every selection of $h$
coordinates. Pull each resulting equation back to the ambient space.
Their common zero set on the variety contains all short paths'
origins. Every $h$-coordinate projection of this set has a polynomial
relation, so it has dimension below $h$. It is proper since some
$h$ coordinates of the original variety are algebraically independent.
See \leanref{BeyondBox/SparseApplications/Smooth}{63}{BeyondBox.SparseApplications.smooth}.

\section{Plane curves, contact and expansion}

The draft \src{Expansion_Threshold} isolated $y^3-z^3=1$ on two proper rank-two progressions at size $\sqrt p$. This exceeds the preceding $p^{1/3}$ degree threshold. The subsequent \src{Projected_Curves} proposes for every geometrically integral path-free plane curve of bounded degree
\begin{equation}\label{sp:area}
   \#(C(\F_p)\cap(A\times B))\ll (XY)^\eps(1+XY/p)
\end{equation}
for independent bounded-doubling sets of sizes $X,Y$. Here is the change in the proof. Two infinitesimal variations in the two projected coordinates give a determinant with weight the sum of the two coordinate weights. Vanishing of that determinant is converted into a polynomial pair of degrees $e_1,e_2$ with excessive contact
\[
                  G(P_1(U),P_2(U))\equiv0\bmod U^{e_1+e_2+1}.
\]
There are only boundedly many such starting points on a path-free curve for fixed degrees by the draft's finite test. The critical review step is the passage from the determinant to that bounded osculation. It uses a limiting valuation and a descent to one polynomial parameter in Sections 9--16. Formal rank loss by itself would be insufficient.

\subsection{A finite test and a uniform bound on its exceptions}
\label{sp:excess}

Here are details of the finite test in \src{Projected_Curves},
Section~2. For given caps $e_1,e_2$ let $h=e_1+e_2$. Treat all
coefficients of $G$ and both starting coordinates as independent
parameters over $\Z$. Introduce the positive coefficients of the
two components through degree $h$ and give a coefficient of index $i$
weight $i$. Set entries above the individual caps to zero, and impose
the vanishing of coefficients $0,\ldots,h$ of the composition.
These conditions are stable under the action of scaling the path
variable. Require at least one positive coefficient to be nonzero.

On each chart set one such coefficient equal to one. Contract its
ideal to the parameter ring and intersect the finitely many contracted
ideals. Any finite generating set gives the required test polynomials.
Indeed any solution over an algebraically closed field can be scaled
onto one of the charts. Conversely a prime containing the intersection
contains one of the contracted ideals, since the intersection is
finite. There is a geometric point of that chart whose base kernel
is contained in the given prime. To specialize, factor the base through
a valuation subring of the generic field with the prescribed special
kernel. Scale the positive coefficients so that all are integral
and one is a unit. This is possible by extracting roots of the
appropriate weights and dividing by one of largest absolute value.
Reducing preserves the equations. The two fields with the same
kernel contain the fraction field of the base quotient. A point
over the residue extension descends to the desired algebraically
closed field by specialization of a finitely generated algebra over
that fraction field. This proves closedness, including change of
characteristic. The argument is in \texttt{Cone.finite\_test}
and \texttt{Osculation.criterion}.

For the size assertion we may discard the singular locus, bounded
by B\'ezout for an integral plane curve of bounded degree in large
characteristic. The following stronger statement about the smooth
locus does not require irreducibility. For fixed caps and a degree
bound on $G$, smooth starting points with
\[
       0\ne F=G(x(T),y(T))\equiv0\pmod{T^{h+1}}
\]
are bounded in number uniformly in characteristic zero and all
sufficiently large characteristics. The coefficients of $G$ may vary.

To see this, apply the quotient construction of Lemma~\ref{sp:jac}
to one starting coordinate. If no uniform degree bound for a nonzero
polynomial annihilating that coordinate exists, the quotient gives
a characteristic-zero field with this coordinate transcendental over
the ground field of coefficients. Assemble the bounded polynomials
$x,y,G$ there. The identity through degree $h$ survives. Also $F$
remains nonzero and some gradient entry at zero is nonzero, by
the finite-coefficient argument of that lemma. Choose a coefficient
derivation $D$ fixing the ground field and taking the chosen coordinate
to one. The two derivative identities for $F'$ and $DF$ give
\[
           T^h\mid x'Dy-y'Dx
\]
by eliminating with the unit gradient entry. The determinant is zero
since its degree when nonzero is at most $h-1$. Thus for the chosen
component $u$ we have $F'Du=(DF)u'$. If $F$ has order $a$, the left
side has order $a-1$ and the right side has order at least $a$.
This contradiction gives the uniform bound for each coordinate
and hence for the pair. A finite union handles a bounded range of caps.
For a path-free curve equality $F=0$ is excluded for a nonconstant
pair. See \texttt{Osculation.bound} and \texttt{Osculation.path\_free}.

\subsection{Two invariants and a single polynomial path}
\label{sp:jet}

The following version of the argument in \src{Projected_Curves},
Sections 8--12, allows the full Laurent windows of the jets. It uses
a square of monomials and a one-variable interpolation for the second
invariant. We state the hypotheses on the limiting directions so that
one can isolate the geometric work required to produce them.

Use an ultrafilter on indices $i$ and fields $F_i$ with normalized
additive orders $v_i$, ground subfields $A_i$ and a variable $T_i$.
The residue characteristics tend to infinity, allowing characteristic
zero. In the product take sequences of limiting order at least zero,
then quotient by those of strictly positive limiting order. Here
the first condition means eventual order above each fixed negative
threshold. The second means eventual order at least a fixed positive
number. The quotient $K$ is a characteristic-zero field. In fact a
nonzero class has eventual order smaller than each positive number,
so its termwise inverse, defined arbitrarily at zero, represents an
inverse. Every fixed positive integer has order zero eventually.

Fix nonnegative integers $l_i,u_i$. An element has cost at most $a$
if it has a representative in the $A_i$-span of
$T_i^{-al_i},\ldots,T_i^{au_i}$ eventually. Costs take the maximum
under sums and add under products as upper bounds. Rational numbers
have cost zero. Suppose that we have the following data.
\begin{itemize}
\item A pair $X,Y\in K$ and a set of derivations closed under brackets,
including $D$ with $DX\ne0$. For each allowed $B$ suppose
$(DX)BY=(BX)DY$. Put $\partial=(DX)^{-1}D$.
\item At index $i$ take $r_i+1$ integral elements with reductions
given by polynomials of strictly increasing degrees in a common
transcendental over the residue field of $A_i$. Assume $r_i>0$ and
$l_i+u_i\le C r_i$ eventually, with a fixed integer $C$.
\item For every fixed positive integer $W$ and every sequence of
choices of a neighboring pair $x,y$ and $0\le j\le W$, the class of
$x+jy$ occurs as $BX$ for an allowed $B$. Include the last element
itself. For these $B$ require all $B^kX,B^kY$, including $k=0$,
to have cost at most one.
\end{itemize}

If $I\in K$ and $I(BX)^W$ has cost at most $a$ for all these choices,
then
\[
                         aC<W\quad\Longrightarrow\quad I=0 .
\]
Indeed choose one worst candidate at each index. For a candidate
the thresholds at which its approximation by the given space fails
form an upper set. These finitely many upper sets are nested, so one
contains all the others. The chosen sequence admits an approximation
of order at least some fixed $\eta>0$, hence so do all candidates
at the same indices. If $I\ne0$, divide the whole approximating space
by its representative, whose order is less than $\eta$ eventually.
Integral members of this space now reduce onto the indicated pure
powers. Its reduced dimension is at most its original dimension.
To check this, lift an independent family and in a putative dependence
divide all coefficients by one of least order before reducing.

Over the residue field, polarization via $j=0,\ldots,W$ recovers
$x^{W-b}y^b$ for $0\le b<W$ for each consecutive pair. Together with
the last pure power these have $Wr_i+1$ distinct degrees. They are
independent, whereas the original dimension is at most
$a(l_i+u_i)+1$. This proves the assertion. See \texttt{Size.Table.vanish}.

\capline{Where the hypotheses come from}
At a contact of length $M_0$ the source construction works with
orders divided by $M_0$. The field variable is $T$. Take the upper
Laurent cap $2M_0$ and the lower pole allowance $b=o(M_0)$.
A family of independent first variations of size at least $cM_0$
therefore suffices for some fixed $C$. Here one initially allows
derivations preserving the valuation filtration and the coefficient
field, fixing $T$ and the ground constants. To fix one more base
element $r$ in the coefficient field, choose a derivation $D_j$ from
this family with $D_j r$ of least order. If this derivative is
nonzero, subtract $(D_i r/D_j r)D_j$ from each remaining $D_i$.
These multipliers are integral. Reduction gives a shear with one
column omitted, hence preserves independence of the remaining family.
If all derivatives vanish on $r$ just omit one. Passing to increasing
degrees can be done by repeatedly selecting a polynomial of least
degree in the current span, then restricting to the kernel of that
coefficient. The reduced field scalars lift to integral coefficient
scalars. The resulting operators kill $r$ and preserve the filtration.

Write $f_j=f^0_j+T^b U_j$ for a pair with poles cleared and $G_*$ for
a cleared equation. Assume
\[
 T^{b+n+e}\mid G_*(f),\qquad
 \min_j\operatorname{ord}_T(\partial_j G_*)(f)\le e,
 \qquad v([T^k]U_j)\ge k/M_0-\gamma_j .
\]
The coefficients of $f^0_j$ and of $G_*$ are fixed by all the
operators under consideration. Put $n=M_0-O(b)$ and suppose
$\gamma_1+\gamma_2<1$. Differentiation gives two gradient pairings
divisible by $T^{n+e}$ after cancelling $T^b$. The determinant of
the two columns of variations of $U$ is divisible by $T^n$ by
eliminating with the selected gradient entry. Each coefficient of
index $k$ of the determinant has order at least
$k/M_0-\gamma_1-\gamma_2$. Thus its value at the Gauss point
has order bounded below by a fixed positive number. This proves
rank one in the quotient.

The filtered operators descend because they preserve both the ring
and the ideal defining $K$. They are closed under brackets, preserve
the entire Laurent window and act coefficientwise on its elements.
In particular the cost hypothesis holds with no positive truncation
margin. See \texttt{Size.Source.curve}. This starts with the cleared
contacts and independent variations. Producing these variations in
a special fibre of large dimension requires the separate degree and
differential arguments of Section~7 of the draft.

\capline{The first invariant}
For $g=X,Y$ we have $Bg=(BX)\partial g$. The same property for
$\partial g$ follows by expanding $[B,D]g$ and differentiating the
normalizing factor $(DX)^{-1}$. It is also closed under multiplication.
Take $n=4C+3$, $M=n^2$ and the $M$ monomials $X^bY^c$ with
$0\le b,c<n$. On this list the Wronskian for $B$ is the Wronskian
for $\partial$ times $(BX)^{M(M-1)/2}$. Indeed row $k$ is a
combination of rows through $k$ with diagonal entry $(BX)^k$, by
induction using the preceding derivative identity. The Leibniz rule
bounds its cost by $2nM$. Since $2nMC<M(M-1)/2$, the Wronskian
for $\partial$ vanishes.

For clarity, suppose a vector annihilates the first $s$ rows of
this matrix and has at most $s$ possible nonzero entries. Normalize
a nonzero entry to one. Differentiating the first $s-1$ equations
and subtracting the next equations shows that the derivative vector
annihilates the first $s-1$ rows and has one fewer possible entry.
Repeat if that vector is nonzero. The process gives a nonzero
constant vector annihilating the first row. Thus a nonzero relation
of degree at most $2n$ holds over $\ker\partial$. The linear algebra
can be done in the subfield generated by the $D$-derivatives of
$X,Y$, including order zero. This field is stable under $\partial$
by the quotient rule. The selected coefficients are therefore ratios
of elements of finite cost. This observation keeps the rational degrees
in $T_i$ bounded by a constant times the contact length.

\capline{A path on all bounded relations}
In fact for any fixed degree $d$ there is a single polynomial path
over $\overline K$ from $(X,Y)$ with nonconstant first component
on every relation of degree at most $d$ with coefficients in
$\ker\partial$. For $J\ge1$ let $\xi$ be the Taylor pair through
order $J$ for $\partial$, so its first coordinate is $X+t$.
The Taylor pair for $B$ is $\xi(v(t))$ modulo $t^{J+1}$, where
$v$ is the Taylor polynomial of $X$ for $B$ minus $X$.
Indeed the truncated Taylor operation respects multiplication by
the Leibniz identity. The chain rule follows by induction on the order
using $Bg=(BX)\partial g$ also for $\partial g$. At each step
differentiate, use the identity one order lower and compare the
constant terms. Here $v_1=BX$, and $v_1=0$ forces $v=0$.

Put $m=\lfloor J/(d+1)\rfloor$ and $N=J!$. For any jet pair $f$ put
\[
 u_z(t)=\sum_{i=1}^{J} z_i^i t^i,\qquad
 H_{jh}(f,z)=[t^h]f_j(u_z(t))\quad (m<h\le J).
\]
These are ordinary homogeneous forms of degree $h$ in $z$,
linear in the coefficients of $f$. Suppose that at $f=\xi$ they
have no common projective zero. Form $J$ rational linear combinations
of the forms $H_{jh}^{N/h}$ which still have no common projective
zero there. Indeed, common vanishing at a fixed point imposes $J$
independent conditions on the rows of the matrix of combinations.
Varying the point adds at most $J-1$ dimensions. Rational matrices
are Zariski dense in characteristic zero.

The ordinary resultant $P(f)$ of the combinations has $P(\xi)\ne0$
and has degree at most
\[
                   A=J\,\frac{N}{m+1}\,N^{J-1}
\]
in the jet entries. The input \texttt{Eliminant.Family.Projection}
records the preceding projection step and the usual properties of
this resultant. For the multidegree and linear change of variables
see L.~Bus\'e and A.~Karasoulou,
\href{https://arxiv.org/pdf/1407.2799}{\emph{Resultant of an
equivariant polynomial system with respect to the symmetric group}},
p.~6. No hypothesis on the character of a nonlinear change is needed.

For $v_1=a\ne0$, $P(\xi\circ v)$ remains nonzero. Indeed
$v(u_z)$ is still nonzero through order $J$ if $z\ne0$, by its first
nonzero coefficient. Through this order it is $u_w$ for some
$w\ne0$, by root extraction. Now replace $v$ by
$at+b(v-at)$ with $b$ arbitrary. The resultant is a polynomial in
$b$ without zeros over $\overline K$, hence constant. This reduces
the computation to $v=at$. Choose $q^N=a$. Then $u_z$ is replaced
by $a u_z$ by multiplying $z_i$ by $q^{N/i}$. The ordinary diagonal
change law raises the determinant to $N^J$, giving
\[
               P(\xi\circ v)=a^W P(\xi),\qquad
               W=N^{J-1}\sum_{i=1}^J N/i .
\]
The diagonal formula covers $v=0$ as well. The statements over
$\overline K$ descend since $P$ has rational coefficients.

For $J=2^s$ the sum of reciprocals is at least $s/2$ by dyadic
blocks, whereas $J/(m+1)<d+1$. Choose $s=2C(d+1)+1$.
Then $AC<W$. Every allowed test direction gives cost at most $A$
on its Taylor pair, contradicting $P(\xi)\ne0$ by the first bound.
Consequently some $z\ne0$ kills the high coefficients of both
components. Truncating $\xi(u_z)$ to degree $m$ gives the required
path. Its first component is nonconstant, and each of the stated
relations holds through order $J$ by the Taylor homomorphism.
It holds identically because $dm\le J$.
See \texttt{Size.Table.parametrizes} and
\texttt{Size.Table.parametrized\_curve}.

The hypotheses on the field, the directions and the table are
substantive. The polynomial path has been obtained on the relations
over $\ker\partial$. The original contact equation need only hold
through the prescribed order. Passing to the normalization of the
curve of relations, producing an inverse regular at the moving point,
and controlling the coefficients at other valuations are separate
steps. The next two arguments describe the order estimates used
after that passage.

\subsection{An algebraic replacement for the power series argument}
\label{sp:series}

We record a proof of the transfer in \src{Projected_Curves},
Section~14, which works with formal series. This is a later step
in the argument than the determinant. We spell out exactly what it
requires.

Write $v$ for a real additive valuation, with $v(0)=+\infty$.
Call a formal power series bounded if the orders of its coefficients
are bounded below. Write $v(H)\ge b$ to mean that every coefficient
of $H$ has order at least $b$. Suppose $w\in F[[u]]$,
$w(0)=0$, $[u]w=1$, and
\[
                Z_j=R_j(w),\qquad B(Z)w=A(Z),\qquad B(Z(0))\ne0 ,
\]
where $R_j,A,B$ are polynomials, some $R_j$ is nonconstant, and
the $Z_j$ are bounded. Then $w$ is bounded. Moreover for every
polynomial $P$ and every real $b$,
\[
                 v(P(w))\ge b\quad\Longrightarrow\quad
                 v(P_i)\ge b \text{ for every coefficient }P_i .
\]

For the first assertion put $f=B(Z)$, so that both $f$ and $fw$
have a common lower bound $a$. A nonconstant $R_j$ gives
$w^d=\sum_{i<d}U_i w^i$ with $d\ge1$ and bounded $U_i$. Choose
$q\le0$ below all their coefficient orders. Then
\[
                    v(f^d w^n)\ge da+nq\qquad(n\ge0).
\]
For $n\le d$ use $f^{d-n}(fw)^n$. For $n=d+k$ the recurrence
replaces the power by terms of index $k+i<n$ and costs at most
one step of $q$. If $g=f^d$, the constant term now gives
$v(g(0))+n v(w(0))\ge da+nq$, so $v(w(0))\ge q$. The same
reasoning applies to any series satisfying the power bounds with
this $g$. By the binomial theorem these bounds persist after
subtracting the constant term, and dividing the resulting series
by $u$ just shifts the coefficients of each product by $n$.
Iterating proves the first assertion with lower bound $q$.

For the second assertion we can extend to an algebraically closed
valued field. Choose $t$ of nonnegative order such that $w(tu)$
is integral with a nonzero coefficient after reduction. If $w$
is integral take $t=1$. Otherwise some $w_i$ has negative order.
Making this entry integral already forces $v(t)\ge-v(w_i)/i>0$,
so boundedness leaves only finitely many indices to normalize.
Take the largest of the required orders $-v(w_j)/j$ for those
indices. Normalize a nonzero $P$ by dividing by a coefficient of
least order. Its reduction evaluated on the reduced $w(tu)$ cannot
vanish. In fact the latter has positive $u$-adic order, and the
reduced polynomial is a power of the variable times a polynomial
with nonzero constant term. Thus some coefficient of $P(w(tu))$
attains the least order of a coefficient of $P$. Rescaling has
preserved the proposed lower bound. This proves the assertion.
The formal proofs are \texttt{Series.Powers.bounded},
\texttt{Series.polynomial} and \texttt{Series.Parameter.transfer}.

In particular, if $v(Z_j)\ge-\gamma_j b$ and $b\ge0$, the same
bound applies to every coefficient of $R_j$. If at a distinguished
valuation $v_0$ the inputs satisfy $v_0(Z_j)\ge0$ and $v_0(G(Z))\ge1$,
the corresponding bounds hold for $R_j$ and $G(R)$.

\subsection{A symmetric product formula with the zero depth fixed}
\label{sp:discs}

Here is a finite replacement for the last limiting argument in
\src{Projected_Curves}, Sections 15--16. Write $m$ for the contact
length, $r>0$ for a depth tending to zero after the original
sequence limit, and $T$ for the rational function variable. Use
the finite marks of that draft, including $0,\infty$. These are
labelled points, so repetitions are harmless. Give them positive
weights $w_i$ divided by $m$, with total bounded by a constant $C$
and weight at least one on each of $0,\infty$. Keep also the signed
orders $a_i$ of one rational function $f$, divided by $m$, so
$\sum_i a_i=0$. Use the finite chart for points with absolute value
at most one and the reciprocal chart for the others.

Let $D_{ij}(t)$ be the common depth of $i,j$ clipped at $t$, in
units of $r$. It is zero between charts, $t$ for coincident marks,
and otherwise
\[
        D_{ij}(t)=\min\{t,\max(0,v(x_i-x_j)/r)\}
\]
in the chosen coordinates. By factoring the rational function, the
change of its Gauss order on a disc of depth $rt$ around $i$,
divided by $rm$, is
$\Delta_i(t)=\sum_j a_jD_{ij}(t)$. The possible loss for $T$ itself
is $D_{i\infty}(t)=\max(0,-v_{i,t}(T)/r)$.

Add an arbitrary fixed $Q>0$ to the weight of the zero mark only,
giving weights $w'_i$. Define
\[
 M_i(t)=\sum_j w'_jD_{ij}(t),\qquad
               \rho=M_0(1),\qquad M_i(t_i)=\rho .
\]
The last equations determine unique depths by continuity and
strict increase from the self term. In particular $t_0=1$ exactly.
We have
\[
                 D_{ij}(t_i)=D_{ji}(t_j).
\]
Indeed if $t_i<t_j$ and the two paths were still together at $t_i$,
the ultrametric inequality would make their entire clipped rows
equal there, giving $M_j(t_i)=\rho$, a contradiction. Otherwise
the common segment has already ended. By symmetry of the matrix
and the common row sum, the weighted column sums are $\rho$. Hence
\[
 \sum_i w'_i\Delta_i(t_i)=0,\qquad
 \sum_i w'_iD_{i\infty}(t_i)=\rho\le Q+C .
\]

Suppose the limiting normalized change at zero were greater than
$x>\gamma\ge0$. First choose $Q$, then $\eta>0$, with
$(Q+C)(\gamma+\eta)<Qx$. At any index with $\Delta_0(1)\ge x$
some disc must satisfy
\[
               \Delta_i(t_i)+\gamma D_{i\infty}(t_i)<-\eta.
\]
Otherwise the weighted sum of the left hand side plus $\eta$
is at most $(Q+C)(\gamma+\eta)$ and the zero term alone is at
least $Qx$. The offending disc has mass in the original weights
at most $Q+C$. For every fixed expression with signed orders bounded
in absolute value by $C_f w_j$, its normalized change has absolute
value at most $C_f(Q+C)$. This is why the selected sequence stays
among the admissible discs.

In the application one marks zeros and poles of the successive
expressions in a countable list with summable weights divided by
their degree bounds. A fixed expression is included eventually,
with its own constant $C_f$. Take the iterated limit over indices
and depths. Whenever every such sequence of discs supplies a
valuation with the series bounds of Section~\ref{sp:series},
the selected sequence contradicts the resulting coefficient lower
bound. Thus $v_0(R_{ji})\le\gamma_j$ for each nonzero coefficient.
No measure on the set of departure depths is needed.

Finally scale the variable of $R$ by $t$ of order $-\lambda$
so that both coordinates become integral and some coefficient of
positive index is a unit. The coefficients were integral, so
$\lambda\ge0$. Let $e_j$ be the degrees after reduction. A surviving
coefficient gives $\lambda e_j\le\gamma_j$, with the inequality
automatic at degree zero. Through order $e_1+e_2$ the equation
$G(R(tU))$ has coefficient orders at least $1-\gamma_1-\gamma_2>0$.
Reduction gives the exceptional pair of Section~\ref{sp:excess}.

In Lean, \texttt{Discs.balance} proves the passage from
arbitrary bounded-mass disc sequences to the upper bound.
\texttt{Osculation.impossible} combines it with the series argument
and the surviving witnesses. This implication takes the polynomial
parameter and the valuation models with their bounds on the original
series as inputs. The construction of those objects from the
large family of coefficient tables is an additional step.

\subsection{Normalization of the moving plane branch}

Let $F$ be the characteristic-zero field obtained from the contact
sequence. Write $\partial$ for the varying derivation, $x=(x_0,x_1)$
for the two chosen coordinates, and
\[
 Z_j(u)=\sum_{n\geq 0}\frac{\partial^n x_j}{n!}u^n.
\]
The first coordinate has nonzero velocity. Let $K\subseteq F$ contain
the field generated by all the $\partial^n x_j$. Write $E$ for an
algebraic closure of $K$.

\begin{proposition}
Under the contact and independent-row hypotheses of
\leanref{BeyondBox/Size/Source}{67}{BeyondBox.Size.Source.curve}, including its ordinary projective
resultant input, there are $R_j\in K[T]$ and $w\in E[[u]]$ with
$Z_j=R_j(w)$, $w(0)=0$, $[u]w=1$. The first polynomial is nonconstant.
There are $A,B\in E[X,Y]$ with
\[
 B(x)\ne0,\qquad B(Z)w=A(Z).
\]
\end{proposition}

\begin{proof}
The finite Taylor maps give the coefficients of a single ring
homomorphism $F\to F[[u]]$. The independent-row argument and the
Wronskian bound provide a nonzero relation with coefficients in the
field generated by the coordinate derivatives. Its coefficients are
killed by the normalized derivation, hence also by $\partial$.
Choose such a relation $H$ of minimal total degree. It has a nonzero
partial derivative in characteristic zero. If $H_Y(x)=0$,
differentiating $H(x)=0$ gives $H_X(x)=0$ since $\partial x_0\ne0$.
A nonzero partial would now be a lower-degree relation of the same
kind. Thus $H_Y(x)\ne0$. The Taylor homomorphism gives $H(Z)=0$.

The simultaneous polynomial solution for the bounded relations passes
through $x$ and has nonconstant first coordinate. A finite system of
equations describes its coefficients, with a reciprocal adjoined for
one nonzero coefficient in positive degree. Specializing this system
to $E$ supplies a polynomial path $p$ over $E$ through $x$ on $H$.
Only the finiteness of the degrees is needed here.

We describe the normalization explicitly. By L\"uroth's theorem
$E(p_0,p_1)=E(g)$ for a rational function $g$ of the path parameter.
Write $p_0=f(g)/h(g)$ with coprime polynomials $f,h$. If $h$ is
constant, the polynomial equation for $g$ has constant nonzero
leading coefficient. Otherwise take a zero $\beta$ of $h$.
Translate $f-p_0h$ by $\beta$ and reverse its coefficients. The
resulting equation for $(g-\beta)^{-1}$ has leading coefficient
$f(\beta)\ne0$. In either case the chosen generator is integral over
the polynomial ring in the path parameter and so is polynomial.
Subtract its initial value to obtain $q(0)=0$. A reduced rational
function of $q$ that is polynomial in the path parameter must have
constant denominator, by the B\'ezout identity for its numerator and
denominator. Hence $p=R(q)$ and $E(R_0(T),R_1(T))=E(T)$.

For regularity write
\[
 H=(X-x_0)U+(Y-x_1)V,\qquad V(x)=H_Y(x)\ne0.
\]
A rational inverse gives $T B(R)=A(R)$ with $B(R)\ne0$.
If $B(x)=0$, then $A(x)=0$ as well. For either numerator or
denominator $C=(X-x_0)C_1+(Y-x_1)C_2$ we have
\[
 V(R)C(R)=(R_0-x_0)(VC_1-UC_2)(R).
\]
Cancel the common factor $R_0-x_0$. As $V(R)$ is a unit at zero
the order of the denominator strictly decreases. This gives an inverse
with $B(x)\ne0$. The same cancellation applied to a polynomial
vanishing on $R$ shows that it vanishes on $Z$. Indeed at every
iteration the transformed polynomial vanishes on $R$ and its value
at $x$ is zero. Iterating on $Z$ gives divisibility by arbitrary
powers of $u$. Apply this implication to the cleared identities for
the inverse. Then $w=A(Z)/B(Z)$ satisfies $R(w)=Z$.
The first coordinate forces the linear term of $w$ to be nonzero.
Rescale the parameter to make that term one.

Finally two such normalized parametrizations of the same degrees
give a rational change of parameter by their regular inverses.
Substitution into the formal series is injective, since the linear
coefficient is one. The change of parameter is polynomial by
integrality using the nonconstant first coordinate. Comparing degrees
makes it linear, and the two normalizations make it the identity.
Apply this uniqueness to every $K$-automorphism of $E$. The
coefficients of $R$ descend to $K$ by the fixed-field theorem.
This proves \leanref{BeyondBox/CurveValuation/Source}{125}{BeyondBox.CurveValuation.source_parameter}.
\end{proof}

\subsection{Disc valuations from the contact sequence}

Write $m_i$ for the contact length, $A_i$ for the coefficient field,
and $v_i$ for the finite valuation already divided by $m_i$.
The parameter $T$ has transcendental residue, so evaluation of a
polynomial in $A_i[T]$ has order
$g_i(p)=\min_n v_i(p_n)$.
For a polynomial sequence of degree $O(m_i)$ whose evaluations are
moderate, write $[p]$ for its image in $F$. A nonzero class has
$g_i(p)\to0$. A zero class has $g_i(p)\ge a$ eventually for some
$a>0$, with the convention that a zero polynomial satisfies every
lower bound.

Take $K$ generated by the Taylor coefficients and the coefficients of
the original equation $G$. It is countable. Every $x\in K$ has a
representation $[p_x]/[q_x]$ of the preceding form with $[q_x]\ne0$.
Indeed the cleared Laurent representatives of the generators have
monomial denominators. Sums and products preserve linear degree
growth, and reciprocals interchange numerator and denominator.

\begin{lemma}
Use an ultrafilter on triples $(S,n,i)$ refining the iterated filter
in which $i$ first runs through the original ultrafilter, and
$(S,n)\in\{\text{finite subsets of }K\}\times\N$ tends to infinity
for the inclusion and ordinary orders. Set $\rho=1/(n+1)$.
Suppose $P$ is a polynomial valuation of $A_i[T]$ over $v_i$ at
each triple, and
\[
 \frac{m_iP(T)}{\rho}\longrightarrow t,\qquad
 \frac{P(p)-g_i(p)}{\rho}=O_x(1)
\]
for each chosen nonzero numerator and denominator $p$ of $x$.
There is a real additive valuation $v_*$ on $K$ with
\[
 v_*(x)=\lim \frac{P(p_x)-P(q_x)}{\rho}\qquad (x\ne0).
\]
If $[p]=x[q]$ and $P(q)/\rho$ has finite limit $b$ with $q\ne0$
eventually, then $P(p)/\rho\to v_*(x)+b$ for $x\ne0$.
\end{lemma}

\begin{proof}
Every scalar sequence tending to zero on the original ultrafilter
is $o(\rho)$ on the refined filter, since the inner limit holds for
each fixed $(S,n)$. Thus the indicated rates of the chosen
representatives have finite ultralimits by compactness. For every
polynomial one has
\[
 P(p)\ge g_i(p)-\deg(p)\max(0,-P(T)).
\]
A sequence representing zero therefore has rate tending to positive
infinity whenever nonzero. Two representatives of the same class
have identical valuations eventually if one has finite limiting rate.
Multiply identities of fractions through by the chosen denominators.
The preceding observation now gives independence of representation,
multiplicativity and the ultrametric inequality. For the last assertion
apply the same comparison to $p q_x$ and $p_x q$ and subtract the
rate of $q_x$. This is the content of
\leanref{BeyondBox/CurveValuation/Induce}{36}{BeyondBox.CurveValuation.Gauge.induce}.
\end{proof}

The distinguished choice is the Gauss order
\[
 P_0(p)=\min_n \bigl(v_i(p_n)+n\rho/m_i\bigr).
\]
Its difference from $g_i$ lies between zero and
$\deg(p)\rho/m_i$. Denote the resulting valuation by $v_0$.
For any of the valuations in the lemma the derivative
representatives with margin $\eta>0$ have degree at most
$(\gamma_j+\eta)m_i$, coefficient orders at least $-b_i/m_i$,
and denominator $T^{b_i}$ with $b_i/m_i\to0$.
The displayed lower bound and then $\eta\downarrow0$ give
\[
 v_*([u^n]Z_j)\ge-\gamma_j\max(0,-t).
\]
For the original equation, the numerator for each Taylor coefficient
is divisible by $T^{m_i+(d+1)b_i}$, with denominator
$T^{(d+1)b_i}$ and coefficient orders at least $-(d+1)b_i/m_i$.
Thus $v_0([u^n]G(Z))\ge1$. The polynomial $G$ is integral for
$v_0$ by the same estimate with its cleared coefficients. These
identities concern $G$, whereas the normalization used the distinct
differential relation $H$.

For fixed test data the original finite expressions have exact bounded
representatives even before passage to $F$. At fixed $\rho>0$ the
tilted Gauss order of the moved test is $o(1)$ by its surviving
initial term and the frozen displacement. Therefore its rate is zero.
If the numerator represented zero, the lemma's estimate for such a
representative would give a divergent rate. Thus the test is nonzero
and has value zero. This is why determining only the class of the test
in $F$ would not by itself prove survival.

\paragraph{All disc choices.}
Fix a nonzero coefficient $f$ of $R$. Extend each finite valuation
algebraically. Use the ordinary chart for integral points and the
reciprocal chart otherwise. Let $c(a,b;r)$ be zero across charts,
$r$ for identical points, and otherwise the minimum of $r$ and the
nonnegative part of the order of the coordinate difference. The disc
at $a$ of depth $r$ gives
\[
 P(T-b)-g_i(T-b)=c(a,b;r)-c(a,\infty;r).
\]
In the ordinary chart translate by the centre and use the Gauss
minimum formula. For reciprocal coordinate $y$ take slope $-r$ at
zero if $y=0$ or $v_i(y)\ge r$. Otherwise translate by $y^{-1}$
and take slope $r-2v_i(y)$. Comparing the two terms of each linear
factor proves the formula. Sum over roots with multiplicity, since
the leading coefficient cancels.

Use unit cost marks at zero and infinity. Mark each numerator root
of $f$ and infinity with signed weights $1/m_i,-1/m_i$ and cost
weights $1/m_i$. Reverse the signs for its denominator. For $x\in S$
use zero signed weights and cost weights $w_x/((1+C_x)m_i)$ on
the analogous pairs, where degrees are at most $C_xm_i$ and the
positive $w_x$ sum to at most two. For fixed finite $S$ the degree
bounds hold simultaneously in the inner limit. Total cost weight
is eventually at most $10+4C_f$.

Measure depth in units $\rho/m_i$. The signed change is precisely
the discrepancy of $f$ divided by $\rho$. Cost at most $B$ gives
$|m_iP(T)/\rho|\le B$ and bounds each fixed representative's absolute
discrepancy divided by $\rho$ by $B(1+C_x)/w_x$. The preceding lemma
applies to every bounded-cost choice of discs. Loss is exactly
$\max(0,-m_iP(T)/\rho)$, and the zero direction at unit depth
realizes $P_0$. Extend the resulting valuations to $E$ by valuation
specialization, using that a positive power of each nonzero value in
an algebraic extension is a value over the base.
This supplies the inputs in \leanref{BeyondBox/Osculation/Parameter}{32}{BeyondBox.Osculation.Models}.

\paragraph{Recovering the osculation.}
Formal series transfer via the regular inverse and the finite disc
balance theorem now give
\[
 0\le v_0([T^n]R_j)\le\gamma_j,\qquad
 v_0([T^n]G(R))\ge1.
\]
Take the least ratio $\lambda$ of a nonzero coefficient order to its
positive index. Rescale by an element of value $-\lambda$ and reduce.
A positive-degree coefficient survives. The reduced degrees satisfy
$\lambda e_j\le\gamma_j$. Through index $e_0+e_1$ the rescaled
equation has order at least $1-\gamma_0-\gamma_1>0$. Hence
\[
 G_{\rm red}(P_0(U),P_1(U))\equiv0\pmod{U^{e_0+e_1+1}}.
\]
The degree caps are finite on this limiting pair, so a sequence
retaining tests through all fixed caps cannot exist.

The Lean statement
\leanref{BeyondBox/CurveValuation/Local}{30}{BeyondBox.CurveValuation.Geometric.osculation} returns a
valuation, the specialization of the original plane equation and
point, and a nonconstant pair satisfying the displayed divisibility
with positive total degree cap.

\paragraph{Uniformity and choice of the first coordinate.}
Work over the integer polynomial ring in the starting point and the
coefficients of monomials in the degree box. At a cap $\kappa$ choose
as a single test a product of one ordinary test at $\kappa$ and one
ordinary test at the reversed cap, with both the equation and the
point reversed in its variables. The exceptional condition is
unchanged by this simultaneous reversal. Hence the products cut out
exactly the same exceptional locus over an algebraically closed
field, by \leanref{BeyondBox/CurveValuation/Flags}{87}{BeyondBox.CurveValuation.Geometric.criterion}.
A product of value zero with integral factors has both factors of
value zero.

Choose $N$ with $8\le\delta N$. If no finite cutoff exists for the
first block, take a sequence with all four cutoffs at least
$d^{12N}+2N+i+1$ and an excessive first block. Then $b_i/m_i\to0$.
Each fixed positive cap eventually has a passing test. Finiteness
allows a single choice on an ultrafilter-large set. The preceding
argument gives a contradiction at the cap of the recovered pair.
Apply the same construction with the two weights reversed and take
the maximum of the cutoffs. The large-block conclusion for a
special component of excessive low-coordinate rank supplies one of
the two orientations. Thus
\leanref{BeyondBox/CurveValuation/Uniform}{62}{BeyondBox.CurveValuation.local_bound} bounds that rank by
$\delta m$ for the prescribed completed component data.

\paragraph{Inputs and scope.}
The ordinary resultant premise in
\leanref{BeyondBox/Eliminant/Ordinary}{47}{BeyondBox.Eliminant.Family.Projection} is explicit. For classical
multidegrees and linear change of variables see M.~Demazure,
\emph{R\'esultant, discriminant}, Enseign. Math. 58 (2012),
Propositions 5 and 9, \url{https://doi.org/10.4171/LEM/58-3-5}.
The proof uses the Mathlib developments of L\"uroth's theorem,
polynomial Gauss norms and algebraic valuation extensions in
\url{https://github.com/leanprover-community/mathlib4/tree/58f6e1abecd1dd1ec62c854c5c1d0aa266502bcf/Mathlib},
respectively in \texttt{FieldTheory/RatFunc/Luroth},
\texttt{RingTheory/Polynomial/GaussNorm} and
\texttt{RingTheory/Valuation/Algebraic}.
The global plane counting estimate still requires its geometric and
arithmetic inputs.

\subsection{Derivations from the special fibre and finite contact estimates}

Write $p$ for the positive characteristic of a finite site. Take the
chosen root $r$ of the scaling parameter $s=r^q$. Use the valuation
$v(s)=1/m$ throughout, including in the coefficient field $A$. Thus in
the notation of the local assertion the valuation is already divided by
$m$. The variable $T$ has Gauss value zero. We write $L$ for the residue
field of $A$ and allow the residue of $A(T)$ to be larger.

\paragraph{Geometric input.}
Start with an irreducible component of the generic solution set in the
table coordinates and its horizontal closure over the local base. Work
at a normalized branch above the generic point of a special component.
Write $U$ for the generic table and $n$ for the transcendence degree of
the field generated over $k$ by the reduced entries. The following
classical facts describe the input to the calculation.
\begin{itemize}
\item The generic component has dimension $n$. Its projective degree
is at most $d^{4m+2}$. Indeed, there are at most $4m+2$ affine variables,
and the coefficient conditions obtained by clearing the Laurent poles
have degree at most $d$ in these variables. In projective space follow
the chosen affine component through successive intersections with the
homogenized equations. A cut containing the current irreducible variety
can be skipped. A proper nonempty cut drops dimension by one and each
resulting component has degree at most $d$ times the previous degree.
For the last inequality, multiplication by a nonzero form of degree $e$
in the homogeneous coordinate domain subtracts the Hilbert polynomial
translated by $-e$ from the original polynomial. The coordinate ring of
each component is a quotient. Comparison in dimension one less gives
the factor $e$. This proof also works over $k(r)$. The eventual Hilbert
polynomials of the spaces of polynomials of degree at most $t$ on the
component and on affine $n$-space therefore have degree $n$ and leading
coefficients in ratio at most $d^{4m+2}$. Dehomogenizing sections
identifies these filtered spaces with the graded coordinate pieces.
\item The completed local field is $A=L((\tau))$ with the usual
positive multiple of the order filtration and the stated constant
term reduction. The generic field $k(r)(U)$ is dense in $A$. In fact
the normal local ring at the chosen divisor is a discrete valuation
ring, its completion has this series description, and completion is
dense on passing to fractions. A coefficient field can be made
compatible with the perfect ground field. In characteristic $p$ a
$p^a$-th power series has no positive terms of degree below $p^a$,
so every element of $k$ is constant in any such expansion.
\end{itemize}
For these inputs see the Stacks Project, dimension over a valuation ring
(\url{https://stacks.math.columbia.edu/tag/0B2H}, Lemma 33.19.2),
finite normalization
(\url{https://stacks.math.columbia.edu/tag/0BXR}, Lemma 33.27.1),
complete regular local rings
(\url{https://stacks.math.columbia.edu/tag/0323}, Lemma 10.160.10),
and Hilbert polynomials
(\url{https://stacks.math.columbia.edu/tag/089X}, Lemmas 33.35.14 and
33.35.16). See also Hartshorne, \emph{Algebraic Geometry}, I.7,
especially Theorem 7.7,
\url{https://doi.org/10.1007/978-1-4757-3849-0}.
The construction of schemes, branches and completions from a system
of equations is external to the Lean proof. Its inputs are the
filtered Hilbert polynomial comparison, density, the valued series
presentation and the Gauss rational function field, expressed in
\leanref{BeyondBox/FibreFamily/Special}{40}{BeyondBox.FibreFamily.Special} and
\leanref{BeyondBox/FibreFamily/RationalField}{22}{BeyondBox.FibreFamily.GaussField}.

\begin{proposition}
Let $\delta>0$ and $N\ge1$ be such that $8\le\delta N$. Suppose
$m\ge3N$, $d\ge1$, $p\ge d^{12N}$ and the reduced low-coordinate
image has dimension $>\delta m$. Then one block admits at least
$\lfloor\delta m/4\rfloor+2$ linearly independent residue variations
by derivations preserving the valuation filtration and fixing $r,T$.
\end{proposition}
\begin{proof}
Extend an independent subset of the low residues to a coordinate
transcendence basis $z$ using the algebraic matroid. When several
indices have the same reduction, choose a low representative whenever
possible. Denote the corresponding lifts by $x$. Every nonzero
polynomial in $x$ over $k$ has nonzero reduction. Consequently every
nonzero element of $k(x)$ has value zero. For a nonzero polynomial
in $r$ over $k(x)$ factor out its lowest power of $r$. The remaining
factor is a unit whose reduction belongs to $k(z)$. This proves that
$r$ is transcendental over $k(x)$ and that the residue field of
$P=k(x)(r)$ is exactly $k(z)$. In particular $x$ is algebraically
independent over $k(r)$.

Here is a direct degree argument. Use any finite $P$-independent
family $u_1,\ldots,u_h$ in $k(r)(U)$ and take a common denominator $c$
so each $c u_i$ is a polynomial in $U$ of degree at most $b_0$. The
linear map
\[
 (f_1,\ldots,f_h) \longmapsto \sum_i f_i(x)c u_i
\]
injects $h$ copies of the space of polynomials of degree at most $t$
in $n$ variables into the space of sections of degree at most $t+b_0$
on the generic component. Comparison of leading coefficients gives
$h\le d^{4m+2}$. By density lift any independent residue family in $L$
over $k(z)$ to elements of $k(r)(U)$. A dependence over $P$ can be
scaled so all coefficients are integral with one a unit. Reducing it
contradicts independence. Hence
\[
 [L:k(z)]\le [k(r)(U):P]\le d^{4m+2}.
\]
This argument bounds the residue degree on the normalized branch
directly. See \leanref{BeyondBox/FibreFamily/Hilbert}{45}{BeyondBox.FibreFamily.Hilbert.projection},
\leanref{BeyondBox/FibreFamily/Rank}{23}{BeyondBox.FibreFamily.residue_degree} and
\leanref{BeyondBox/FibreFamily/Component}{69}{BeyondBox.FibreFamily.Component.precise_branch}.

Let $I$ consist of the selected low indices in the larger block, so
$2|I|>\delta m$. Start with coordinate partials on $k(z)$. Use the
dual numbers to prescribe their values on the polynomial algebra,
localize, and extend across the finite separable part. At a purely
inseparable simple step the minimal polynomial is $X^{p^a}-c$.
If one of the partials $B_0$ moves $c$, replace each other $B$ by
$B-(Bc/B_0c)B_0$ and delete the coordinate of $B_0$. Otherwise keep
all the partials. The remaining operators preserve the defining ideal
when the new generator is fixed, hence descend to the extension.
The retained coordinates still have the identity matrix of partials.
Each nontrivial step costs a factor at least $p$ in the degree.
Induction therefore gives a subset $J\subset I$ with
\[
 p^{|I|-|J|}\le [L:k(z)].
\]
This is \leanref{BeyondBox/FibreFamily/Pure}{94}{BeyondBox.FibreFamily.many_partials}.

Differentiate the coefficients of each Laurent series over $L$.
Support can only shrink. The finite convolution at each exponent
gives the product rule. Extension to $A(T)$ with $T$ fixed preserves
the full filtration, by the Gauss minimum formula and the quotient
rule. The low columns of the reduced displacement polynomial still
give the identity matrix because the scaling factor there is one.
First fix $r$ on these displacements by eliminating one direction
whose value on $r$ has smallest valuation among the nonzero values.
The ratios used in elimination are integral and the remaining rows
stay independent. At this point the fixed Laurent base has zero
derivative, so the rows transfer to the actual coordinates.
This order of operations avoids taking the residue of any potentially
polar derivative of the base point.

Put $a=\lfloor m/N\rfloor$. We have $a\ge3$,
$4m+2\le12Na$ and $8a\le\delta m$. It follows that $|I|-|J|\le a$
and $|J|\ge\lfloor\delta m/4\rfloor+3$. This proves the assertion
after the single elimination, as in
\leanref{BeyondBox/FibreFamily/Sharp}{68}{BeyondBox.FibreFamily.Special.independent}.
\end{proof}

\paragraph{Contact and the original equation.}
Work in the original formal series and
clear poles by setting $b$ equal to the common pole bound,
$B=(d+1)b$, $F(t,X)=t^B G(t,t^{-b}X)$ and $f_j(t)=t^b z_j^0(t)$.
The finite input is the original divisibility by $t^{m+B}$ at
$f+t^b y$, together with a gradient witness of order at most $B$
at $f$. The latter is the original witness since differentiating
$F$ in $X_j$ adds $db$ to its order. If the displacements start at
$l>db$, the arguments differ by a multiple of $t^{b+l}$, so this
gradient witness survives. Truncate the original Laurent coefficients
above $2m$. In cleared coordinates the base is kept through degree
$b+2m$ and the equation coefficient of $X^e$ through degree
$(d-|e|)b+b+2m$. Since $db<l\le m$, each cutoff gives at least the
precision needed for both divisibility tests. Reduce in the quotient
by $t^{m+B}$ for the contact and by $t^{B+1}$ for the gradient.
The polynomial images agree coefficient by coefficient. Formal
partial differentiation in $X$ commutes with these coefficient
maps, so both tests transfer. For the comparison with actual Laurent series use
\leanref{BeyondBox/FibreFamily/LaurentData}{62}{BeyondBox.FibreFamily.Laurent.Data.formal}, followed by
\leanref{BeyondBox/FibreFamily/FromFormal}{75}{BeyondBox.FibreFamily.Formal.raw}.
After $t=sT$ use
$s^{-B} F(sT,s^bX)$ and $s^{-b}f_j(sT)$.
The coefficient of $T^i$ in a moving displacement is
\[
 r^{\max(0,iq-c_j)} U_{ji},\qquad c_j v(r)=\gamma_j.
\]
It has valuation at least $\max(0,i/m-\gamma_j)$, as do all its
allowed derivatives. These identities and the pole-cleared orders
are checked by \leanref{BeyondBox/FibreFamily/Raw}{56}{BeyondBox.FibreFamily.Raw.contact} and
\leanref{BeyondBox/FibreFamily/Raw}{72}{BeyondBox.FibreFamily.Raw.control}.

For a sequence with $p\to\infty$, $b/m\to0$ and
$\gamma_1+\gamma_2<1$, the determinant margin
$(m-b)/m-\gamma_1-\gamma_2$ is eventually bounded below by half the
weight gap. After orienting the larger block first, one may spend
one redundant direction in the existing root-fixing interface.
The sequence uses $a=\lfloor m/N\rfloor$ and has Laurent width
$b+2m\le6Na$. This supplies \leanref{BeyondBox/FibreFamily/Sequence}{108}{BeyondBox.FibreFamily.Sequence.source}.
The passage from this source to a polynomial curve in
\leanref{BeyondBox/FibreFamily/Sequence}{127}{BeyondBox.FibreFamily.Sequence.curve} retains the separate
projective projection hypothesis of the eliminant argument.

For every fixed derivative number $h$ and $\eta>0$, divide by $h!$,
a unit at all sufficiently large sites. In the numerator of the
$j$th coordinate with denominator $T^b$, discard terms of degree
above $(\gamma_j+\eta)m$. Each discarded coefficient has valuation
at least $\eta-b/m\ge\eta/2$ eventually. Each retained coefficient
has valuation at least $-b/m$. The resulting representatives give
\leanref{BeyondBox/FibreFamily/Approximation}{90}{BeyondBox.FibreFamily.Sequence.jet_approx}.
The finitely supported limiting polynomial for $G$ has every
coefficient killed by the chosen direction. The $h$th divided
derivative of its evaluation has representatives
\[
 \frac{p_h(T)}{T^B},\qquad T^{m+B}\mid p_h,\qquad
 \deg p_h\le (4d+3)m,\qquad v([T^i]p_h)\ge-B/m.
\]
Indeed the evaluated numerator starts at order $m+B$ and coefficient
differentiation preserves divisibility. The coefficient polynomials
of the cleared equation have degree at most $B+2m$ and each cleared
coordinate has degree at most $b+2m$. Multiplication gives the stated
bound using $b\le m$. This is
\leanref{BeyondBox/FibreFamily/Limit}{83}{BeyondBox.FibreFamily.Sequence.equation_jet}. No exact vanishing
of the original equation in the first limit field is required.

\paragraph{Nonvanishing tests.}
Use an integer polynomial $P$ of total degree $h$ in the two point
coordinates and the coefficient data of $G$. Clear the original
test by $t^{Bh}$. The initial nonvanishing requirement says that
its numerator has a first nonzero coefficient at some $i\le Bh+b$.
For any valuation extending the coefficient filtration and giving
$T$ value $\rho/m$ with $\rho>0$, this unique leading term gives
exact order $(i-Bh)(1+\rho)/m$. A telescoping subtraction of the
moved and unmoved products gives a change of order at least
\[
 l\rho/m - h B (1+\rho)/m .
\]
If $l\ge\zeta m$ with $\zeta>0$, this strictly exceeds the initial
order for each fixed $P,\rho$ at all sufficiently large sites.
The absolute value of the resulting exact order is at most
$(Bh+b)(1+\rho)/m$, which tends to zero. See
\leanref{BeyondBox/FibreFamily/Visible}{54}{BeyondBox.FibreFamily.Sequence.survives}.
To compare the initial tests before and after truncation, work
modulo $t^{Bh+b+1}$. The same cutoffs suffice as soon as $Bh\le2m$.
The finite form, including the interchanged orientation, is
\leanref{BeyondBox/FibreFamily/Threshold}{37}{BeyondBox.FibreFamily.truncation_threshold}.
For each degree cap use a product of two witnesses, one for each
orientation, as in the valuation argument. The product itself
is the chosen integer test of order at most $b$. If $E$ is the cap
threshold supplied by that argument, take
\[
 L_0=\max\left\{E,\max_{P}(d+1)\deg P\right\},
\]
where $P$ ranges over these finite lists for both caps at most $E$,
with empty maximum interpreted as zero. Then $L_0b<m$ suffices for
every required Laurent test by
\leanref{BeyondBox/FibreFamily/LaurentTests}{73}{BeyondBox.FibreFamily.Laurent.Data.raw_passes}.
Together with the valuation obstruction, this gives the bound
$\delta m$ on the reduced low-coordinate transcendence degree
at each such divisor. The combined statement is
\leanref{BeyondBox/FibreFamily/Application}{43}{BeyondBox.FibreFamily.Laurent.local_bound}.

\subsection{The plane estimate on strict boxes and the deformation lower bound}

The strict comparison underlying the area estimate uses the regular
sites of \emph{Projected Curves}, Proposition 3 and Sections 3--5.
Write $D_i$ for the digit coordinate set in block $i$, $i=1,2$,
and $n_i=|D_i|+1$. The last coordinate is auxiliary. Fix $d>0$.
The geometric input is
\leanref{BeyondBox/PlaneDeformation/Main}{25}{BeyondBox.PlaneDeformation.Geometry}. It concerns the prepared
support and its powers with free columns for the projection matrices,
offsets and coefficients of all monomials of total degree at most $d$.

\begin{proposition}
Assume this geometric input, fixed-pair truncation on its specified
pairs, and the exclusion of thick frozen families
\leanref{BeyondBox/PlaneGlobal/Exclude}{18}{BeyondBox.PlaneGlobal.Exclude}. For every $\alpha>0$ and positive
rational $\theta_1,\theta_2$ with $\theta_1+\theta_2<1$ there are
$E$ and $C$ with the following property. For every prime $p$ take
two boxes with injective scalar affine projections and volumes at most
$p^{\theta_i}$. A polynomial of total degree at most $d$ over $\F_p$
has at most $Cp^\alpha$ smooth zero sites on this grid passing the
osculation tests for every $(e_1,e_2)$ with $0<e_1+e_2$ and
$e_i\le E$.
\end{proposition}

\begin{proof}
This is \leanref{BeyondBox/PlaneDeformation/Main}{59}{BeyondBox.PlaneDeformation.strict}.
If there are no digits, the grid has size one. Otherwise put
$n=\sum_i |D_i|$, $\sigma=\alpha/(2n^2)$ and $\delta=\sigma/4$.
Use $\zeta=\min(\delta/8,1/2)$. Apply the exclusion with weights
$\theta_i$ and tolerances $\delta,\zeta$ to choose $E,L$.
Choose $N\ge L$ with $\zeta N\ge d+1$. These choices all precede
the support, the copy count, the characteristic of reduction and
the Frobenius power.

\paragraph{Arithmetic side.}
Scalar injectivity bounds every width by $p$. For the digit lattice
the scalar prime formula bounds the slice functional by
$\max(1,V_i/p^{\theta_i})=1$. The determinant comparison then gives
the uniform subspace bound
\leanref{BeyondBox/PlaneDeformation/Proper}{53}{BeyondBox.PlaneDeformation.Proper.bounded}.
Failure of uniformity for the larger family satisfying these subspace
bounds gives growing primes and a retained support. Include $P=p$
among the shared parameters before choosing $r$ copies for the
diagonal gap $2\delta<\sigma$.

At each accepted site choose one nonzero gradient entry and a
nonzero flag for every degree pair. The finite test criterion gives
these choices over the algebraic closure. Their integral polynomials
have the same evaluations under extension of scalars, so the choices
work over $\F_p$. A product of the choices is a unit at $p$.
Let $F$ denote the common zero divisor obtained from $P$ and the
$r$ evaluations. Use the corrected divisor $F-\min(F,NB)$, with
$B$ an effective pole and test allowance. In the geometric input,
integral frames for the common ideal and its enlargement use as
extra generators all products of one such choice per site in each
of $N$ factors. The common ideal has norm $p^{-1}$ by $P=p$ and
divisibility. Repeating the successful choices gives norm one for
the enlargement. Thus the corrected norm is $p^{-1}$, as proved in
\leanref{BeyondBox/PlaneDeformation/Frame}{81}{BeyondBox.PlaneDeformation.Principal.Ideals.order}.
Choices may vary from site to site.

On the support power, every eventual arithmetic condition in the
lifted filter holds on the corresponding smaller tuple open. Sampling
there gives properness of the filter. The integral frames and the
specialized matrix on the normal cover give bounded determinant
heights by the measured block comparison. Passing to the normalized
height functional $a$ gives the simultaneous tests for both bundles.
The relative diagonal inequality gives $a(M)\le-1$ for
\[
 M=K_Y+D+2B_0+(1+2r\delta)F ,
\]
with $B_0$ the shared parameter pole divisor and $D$ the reduced
digit boundary. The simultaneous slope comparison therefore selects
a common curve with
\[
 M\cdot C+r\sum_i n_i\max(0,\mu_i)<0
\]
in common degree units, where $\mu_i$ are the initial top slopes.

\paragraph{Displacements and ordinary points.}
For a good reduction of characteristic $\ell>E$ take $q$ a power of
the residue field size. Write $f$ for the degree of the unamplified
common divisor on the curve and $s$ for its support size. In the
unmarked pullback chart all shared functions are fixed at their
$q$th powers after the common constraints. The digit section
coordinates recover the chart points. Subtract their initial values,
obtaining one vector space per block across all copies, with finite
joint zero fibre. For every copy and point with amplified orders
$m=qF(P)>Nb=qNB(P)$ retain a label $c$. Thus
\[
 |\{c\}|\le rs,\qquad \sum_c m_c\le rqf,\qquad m_c\ge q .
\]
In the local parameter $t$ the projected displacement is
$t^{-b_c}R_{ci}(x_i)$ where $R_{ci}$ is linear in the section
coordinates. The equation graph and common vanishing constraints
give order at least $m_c$ for the equation on the original output
plus these displacements. This is
\leanref{BeyondBox/PlaneDeformation/Unmarked}{37}{BeyondBox.PlaneDeformation.Digits.Lens.order_at}.

Use $u_i$ for the amplified slope bounds. Impose ordinary zeros at
$\lfloor\max(0,u_i)\rfloor+1$ points per block and copy and set
$l_c=\lceil\zeta m_c\rceil$. Kill the coefficients of $R_{ci}$
of indices below $b_c+l_c$. On the kernel use a basis and record
the coefficients of indices $b_c+a$ for $a\ge l_c$. Division by
$t^{b_c}$ now gives a power series with these coefficients and
initial zeros. The joint zero fibre stays finite by recovery in
the kernel bases.

Suppose a nonzero marked direction has all recorded coefficients
with $a<\theta_i m_c$ equal to zero. Take the saturated line orders
$\nu_P$ supplied by the modified bundle. Their sum is at most $u_i$
and each ordinary mark contributes at least one. A negative order
would come from a quotient coordinate with an associated label $c$
and integral modification order $w=\theta_i(m_c-Nb_c)$. The local
frame inequality gives
$\operatorname{ord}R_{ci}\le\nu_P+b_c+w$ there.
But $w\le\theta_i m_c$ implies $t^{b_c+w}$ divides $R_{ci}$.
Thus all orders are nonnegative and the marks exceed the slope
bound. This proves injectivity of the low coefficient table on the
whole kernel in \leanref{BeyondBox/PlaneDeformation/Series}{104}{BeyondBox.PlaneDeformation.Jets.rank}. The
same determinant weights suffice in the low coefficient test.

\paragraph{The dimension budget.}
The inequalities $Nb_c<m_c$ and $\zeta N\ge d+1$ give
$Lb_c<m_c$, $db_c<l_c\le m_c$ and
$2(b_c+l_c)\le\delta m_c+2$. If $A$ is the charge before marks and
freezing and $A'$ the total charge, then
\[
 A'+\delta\sum_c m_c\le
 A+r\sum_i n_i\max(0,u_i)+r\sum_i n_i+2rs+2r\delta qf .
\]
The tangent and obstruction dimensions on the unmarked chart give
a local dimension bound before the charged equations. If that bound
exceeds the right hand side, the cut chart with its digit and
series coordinates gives a thick frozen family. The contact identity
holds at every point of the cut chart through the actual power
series, including the prescribed coefficients through $2m_c$.
For $q\ge E$ this contradicts the exclusion. These steps are
\leanref{BeyondBox/PlaneDeformation/Cost}{57}{BeyondBox.PlaneDeformation.Settings.thick} and
\leanref{BeyondBox/PlaneDeformation/Freezing}{73}{BeyondBox.PlaneDeformation.Jets.original}.

Using the tangent Euler characteristic and the charge of the common
equations, the resulting inequality is
\[
 -O(1)\le q(M\cdot C)+r\sum_i n_i\max(0,u_i).
\]
After fixing the reduction, the overhead is independent of $q$.
Choose a small positive slope error within the strict negative
margin, then choose $\ell$ sufficiently large for the one-step
slope estimate to give $u_i\le q(\mu_i+\eps)$ at every power.
Finally take $q$ large enough to absorb the overhead. The resulting
contradiction is
\leanref{BeyondBox/PlaneDeformation/Spread}{48}{BeyondBox.PlaneDeformation.Restriction.nonnegative} followed by
\leanref{BeyondBox/PlaneDeformation/Conflict}{54}{BeyondBox.PlaneDeformation.Atlas.conflict}.
\end{proof}

\paragraph{Scope of the inputs.}
The simultaneous geometric package includes the relative resolution,
compatible generating frames, heights and intersection data, common
curve restriction and good models with unmarked Hom charts and
equation graphs. It also includes local series presentations, bounds
by $b$ for the order of one gradient entry and one flag per degree
pair, and the ordinary marks and local saturated line orders.
Construction of these compatible data is an external requirement.
For background on the geometric ingredients see
\href{https://arxiv.org/pdf/math/0508332}{Koll\'ar, \emph{Resolution of
singularities}, Theorem 26},
\href{https://arxiv.org/pdf/2008.08153}{Matsuzawa, Theorem 4.33} on
local heights,
\href{https://repository.ias.ac.in/20414/1/308.pdf}{Mehta--Ramanathan,
Math.\ Ann.\ 258 (1982), Theorem 6.1} on restriction,
\href{https://arxiv.org/pdf/1408.5117}{Zhao, (2.1) and Proposition 2.1}
on Frobenius slopes, and
\href{https://perso.imj-prg.fr/wp-content/uploads/debarre-pub/NotesGAEL.pdf}{Debarre,
Theorem 1.9} on the local dimension of Hom schemes.
We next exclude thick families by examining the limiting valuation and descending the polynomial parameter.

\subsection{From the local plane bound to a contradiction on the frozen family}

The area estimate in the synthesis uses a strict box estimate first.
This step begins with the family of digit movements remaining after
freezing, and ends with its exclusion by the local plane bound. It
uses the two ordinary geometric inputs specified below and the
projective resultant input of the local proof. In particular, no
global bound on the dimension of the low image is assumed.

Let $\mathcal C$ index the retained contacts, including the copy index.
Write $m_c,b_c,l_c$ for the contact length, pole bound and first
unfrozen exponent. Fix positive rational $\gamma_j$ with
$\gamma_1+\gamma_2<1$ and positive $\delta,\zeta$ with $\zeta<1$.
Use the uniform cutoffs $E,L$ of
\leanref{BeyondBox/FibreFamily/Application}{43}{BeyondBox.FibreFamily.Laurent.local_bound} for these data and
degree $d\ge1$. Work over an algebraically closed field $k$ of
characteristic $\ell>E$. We have
\[
 E\le m_c,\qquad Lb_c<m_c,\qquad db_c<l_c\le m_c,\qquad
 \zeta m_c\le l_c.
\]
Each initial test and gradient witness has Laurent order at most $b_c$.

\begin{proposition}
Suppose an affine family through the marked point has local dimension
at least $n$ before $h$ further equations, all through that point.
On the resulting locus let the digit coordinates $x_j$ vanish at the
marked point with finite common zero set. Suppose the unfrozen jet
coefficients are the linear forms $A_{cja}(x_j)$ and the Laurent
contacts hold there. For each $j$ suppose the forms with
$l_c\le a<\gamma_jm_c$ have zero common kernel.
Then
\[
 n\le h+\delta\sum_{c\in\mathcal C}m_c .
\]
The exclusion of a strict surplus is
\leanref{BeyondBox/PlaneGlobal/Main}{22}{BeyondBox.PlaneGlobal.exclude}.
\end{proposition}

\begin{proof}
Adjoin the coefficient coordinates $y_{cja}$ for $0\le a\le2m_c$,
using zero below $l_c$. Write $V$ for the image of the resulting
tuple of digits and coefficients. Let $b_0$ denote the least number
of polynomials vanishing at zero which cut $V$ to a finite set.
Then $n\le h+b_0$. Indeed, pull the $b_0$ polynomials back. On each
irreducible component of the cut through the marked point, every
image coordinate is constant since it takes only finitely many
values. Hence these coordinates all vanish and the component
is a point by the finite fibre hypothesis. Krull's height theorem
gives the claim. The prime ideal argument is in
\leanref{BeyondBox/PlaneGlobal/Cut}{42}{BeyondBox.PlaneGlobal.finite_image_cut} and
\leanref{BeyondBox/PlaneGlobal/Height}{22}{BeyondBox.PlaneGlobal.image_height}.

Noether normalization of the coordinate ring of the closure of $V$
gives an integral injection of a polynomial ring in $s$ variables.
Fixing these variables at their values at zero leaves only finitely
many possibilities for each coordinate, by a monic equation.
Thus $b_0\le s$. Passing to a prime over the zero ideal of the
polynomial ring and then to fractions gives a tuple $x$ satisfying
all relations on $V$ of transcendence rank at least $b_0$.
This is \leanref{BeyondBox/PlaneGlobal/Generic}{67}{BeyondBox.PlaneGlobal.generic}.

Choose a positive integer $q$ divisible by every $m_c$ and every
weight denominator. Give each digit in block $j$ weight
$g_j=q\gamma_j$ and each coefficient weight
$w_{cja}=\min(g_j,aq/m_c)$. In the polynomial family obtained by
multiplying each coordinate by $t$ to its weight, any independent
subtuple remains algebraically independent over $k(t)$. Clear
denominators in a putative relation, then specialize at each
nonzero scalar in $k$. The resulting diagonal changes are invertible,
so all coefficient polynomials vanish identically.
See \leanref{BeyondBox/PlaneGlobal/Freedom}{49}{BeyondBox.PlaneGlobal.free_curve}.

Flat specialization gives an integral tuple of rank at least $b_0$
after reduction, with the parameter $t$ of positive value.
To check the relations explicitly, write $P=\sum_e c_e X^e$ and
$H=\max_e w\cdot e$ over the support, taking zero for empty support.
The scaled equation is
\[
 \sum_e c_e t^{H-w\cdot e}Y^e=0.
\]
Its degree in $Y$ is at most the degree of $P$. Its value at the
scaled tuple is $t^H$ times the original value. This proves that
after undoing the weights, all relations on $V$ hold in the
generic field. See \leanref{BeyondBox/PlaneGlobal/Spread}{36}{BeyondBox.PlaneGlobal.spread_eval} and
\leanref{BeyondBox/PlaneGlobal/Flat}{56}{BeyondBox.PlaneGlobal.specialize}.

Write $X_j,U_{cja}$ for the scaled digits and coefficients.
For $a\ge l_c$ their linear relation reads
\[
 A_{cja}(X_j)=t^{g_j-w_{cja}}U_{cja}.
\]
Consequently the reductions of the digits are killed by all the
strictly low forms. Their common kernel remains zero over the
residue extension. In fact, if one coordinate were nonzero, a
$k$-linear functional on the residue field nonzero there would
give a nonzero common kernel vector over $k$. Hence the digits
reduce to zero. For $a>\gamma_jm_c$ the displayed exponent is
zero, so these coefficient entries also reduce to zero.
The frozen entries were zero already. Thus the rank of the
special tuple is at most the sum of the ranks of the low
subtuples, by subadditivity of the algebraic matroid rank.
See \leanref{BeyondBox/PlaneGlobal/Linear}{47}{BeyondBox.PlaneGlobal.descend} and
\leanref{BeyondBox/PlaneGlobal/Collapse}{76}{BeyondBox.PlaneGlobal.Cone.upper}.

It remains to justify applying the local estimate to each of those
subtuples. Fix a contact and suppress $c$. In the unscaled table
replace the displacement by its terms through $2m$. After clearing
the equation by the usual factor of order $(d+1)b_c$, the change
in each cleared input is divisible by the local parameter to the
power $b_c+2m+1$. This is sufficient modulo the power
$m+(d+1)b_c$ since $db_c\le m$. Substitute formal indeterminates
for the table entries. Each coefficient of the resulting power
series is a polynomial of degree at most $d$ in the indeterminates,
by coefficient convolution. Adjoin the linear equations for the
frozen entries and scale every equation as above. The global
point satisfies this system. These steps are proved in
\leanref{BeyondBox/PlaneGlobal/Tail}{40}{BeyondBox.PlaneGlobal.LocalData.truncate},
\leanref{BeyondBox/PlaneGlobal/Degree}{85}{BeyondBox.PlaneGlobal.LocalData.system_degree} and
\leanref{BeyondBox/PlaneGlobal/Projection}{50}{BeyondBox.PlaneGlobal.Cone.accepts}.

The global point need not be generic for the local system.
Take a horizontal component and a normalized branch over a
special component through the given point. Every polynomial
relation on its generic residue tuple holds at the given residue
tuple. In particular algebraically independent low coordinates
there remain independent on the generic residue tuple. Normalize
the value of $t$ to $1/q$, so the local scaling parameter
$t^{q/m}$ has value $1/m$ and the caps $g_j$ have normalized
weights $\gamma_j$. There are exactly $4m+2$ table variables.
The Laurent equation, point and witnesses extend to this branch
coefficient by coefficient and the unscaled motions are exactly
the original ones. The local lemma therefore bounds the low rank
there by $\delta m$. This passage is
\leanref{BeyondBox/PlaneGlobal/Assemble}{25}{BeyondBox.PlaneGlobal.Cone.projected}.
Summing and using $n\le h+b_0$ proves the proposition.
\end{proof}

\paragraph{Geometric inputs.}
The Lean statement \leanref{BeyondBox/PlaneGlobal/Projection}{23}{BeyondBox.PlaneGlobal.Geometry} uses the
following two general facts about affine families, independent of
digit maps, weights and contacts.
\begin{itemize}
\item For a polynomial tuple $u$ over any extension of $k$,
$k[t,u]$ defines an integral horizontal family. Evaluation at
$t=0$ gives a nonempty special fibre. Over the local base at zero
each special component has dimension equal to that of the generic
fibre. A valuation at a divisor of the normalization gives the
integral tuple and the generic residue point in
\leanref{BeyondBox/PlaneGlobal/Flat}{28}{BeyondBox.PlaneGlobal.Flat}.
\item For a system over $k[t]$ of degree at most $d$ in $N$ variables,
take an integral solution in a valued extension with $t$ of strictly
positive finite value, trivial on $k$. Its parameter is transcendental
over $k$. Choose a generic component containing this solution over
$k(t)$. Equations of its horizontal closure still vanish at the
solution, so reduction lies on the special fibre. Choose a component
there through the reduction and a normalized divisor above it.
The ordinary degree bound $d^N$, the filtered Hilbert polynomials,
density, completed series presentation and Gauss coordinate are
as in the local proof. These data are
\leanref{BeyondBox/PlaneGlobal/Model}{81}{BeyondBox.PlaneGlobal.Components}.
\end{itemize}
For dimension constancy see the Stacks Project, Lemma 33.19.2,
\url{https://stacks.math.columbia.edu/tag/0B2H}. For finite
normalization and the completed regular local ring see Lemmas
33.27.1 and 10.160.10,
\url{https://stacks.math.columbia.edu/tag/0BXR} and
\url{https://stacks.math.columbia.edu/tag/0323}.
The hypersurface degree comparison is the one in Hartshorne,
\emph{Algebraic Geometry}, I.7, Theorem 7.7,
\url{https://doi.org/10.1007/978-1-4757-3849-0}.

\begin{proposition}[From strict projected boxes to the plane area bound]
Fix a total degree bound. Suppose that for fixed ranks, positive
rational weights $\theta_0+\theta_1<1$ and each $\alpha>0$, the
following estimate holds for some fixed $l$ and $C$. In two proper
projected boxes of volumes at most $p^{\theta_i}$, at most $Cp^\alpha$
sites lie on the equation, have nonzero gradient, and admit no
exceptional osculation with both degree caps at most $l$.
Here the equation may be any polynomial of the given degree and the
same hypothesis is available for every degree bound.
Then, using the proper coset-progression theorem, the number of sites
on an irreducible, Frobenius-stable, geometrically path-free component
in two bounded-doubling sets of sizes $X,Y$ is
\[
  O_\eps\bigl((XY)^\eps(1+XY/p)\bigr).
\]
The implied constant also depends on the doubling and degree bounds.
\end{proposition}

\begin{proof}
Use the window $\{0,1\}^2$ for the weight allocation. The actual
equation need not be multilinear. The strict estimate replaces the
usual degree condition for the normalized prime comparison.

To check this comparison, consider one block of digit rank $n$ and
weight $0<t\le1$. For the normalized grids the determinant inequalities
and the converse lattice lemma give $\Phi_t\le B_n$ with a fixed
$B_n$. Consequently every point fibre has size at most $B_n$, and
the whole volume is at most $B_np^t$. Choose an integer $q>2B_n$ and
replace each side $h_i$ by $g_i=\lceil h_i/q\rceil$. At most $q^n$
translates cover the original grid. If two different shortened digits
$x,y$ have equal images, the $q+1$ distinct digits
\[
  jx+(q-j)y,\qquad 0\le j\le q,
\]
lie in the original grid and have equal images. This contradicts the
point-fibre bound. If some $g_i\ge2$, then
$h_i>q(g_i-1)\ge qg_i/2$. Thus the shortened volume is at most $p^t$.
This also holds when every side is one.
Applying the strict estimate on both shortened boxes gives the
normalized comparison with a constant depending only on the fixed
ranks and the strict data. See
\leanref{BeyondBox/PlaneEstimate/Proper}{56}{BeyondBox.PlaneEstimate.proper_cover} and
\leanref{BeyondBox/PlaneEstimate/Normalized}{21}{BeyondBox.PlaneEstimate.normalize}.

Use a universal polynomial with one parameter for each coefficient
and variables for both output coordinates. At level $l$, take as
witness a gradient entry times a product, one factor for every pair
of caps $\kappa_i\le l$ with positive sum. The factor is selected from
the integral tests of \leanref{BeyondBox/Osculation/Tests}{69}{BeyondBox.Osculation.criterion}. The
existence of a nonzero witness is exactly smoothness together with
the absence of all these exceptional pairs. This equivalence holds over
the prime field with the path test interpreted over its algebraic
closure. See \leanref{BeyondBox/PlaneEstimate/Tests}{43}{BeyondBox.PlaneEstimate.pass_iff}.

The rational net now gives the strict estimates required by the
general comparison. The arithmetic replacement exponent is independent
of $l$, by \leanref{BeyondBox/ArithmeticChart/Lift}{109}{BeyondBox.ArithmeticChart.measured_grid}.
Hence the finite net and prime replacement give a fixed cutoff with
loss $(XY)^\eps$, including when $p$ is larger than any prescribed
power of the volume. Only the selected site witnesses have to survive
the prime change. In particular, no preservation of geometric
irreducibility or global path-freeness at the new prime is needed.
The coset cover and the scalar minimum for $\{0,1\}^2$ give the factor
$\max(1,XY/p)$ for these regular sites.

It remains to reach this regular locus from the original geometric
component. Write the equation as a bivariate polynomial $F$ of separate
degrees at most $d$. Since $F$ divides its Frobenius transform,
comparison of outer degrees shows that the quotient is a polynomial in
the inner variable. Comparison of the outer leading coefficients in the
same way shows that the quotient is a scalar. Divide $F$ by the leading
coefficient of its outer leading coefficient. The resulting polynomial
is fixed by Frobenius, hence defined over the prime field, of total
degree at most $2d$. This operation preserves the path-free condition.

A vanishing outer degree gives no sites, since vanishing on an entire
row would give a path. Otherwise for $p>d$ the outer derivative is
nonzero of smaller outer degree. Irreducibility makes the resultant
with this derivative nonzero. Its degree is at most $2d^2$, and each
row contributes at most $d$ sites. The sites at which the outer
derivative vanishes therefore cost at most $2d^3$. At the remaining
sites, a nonconstant osculating pair cannot make the equation vanish
identically, by path-freeness. The uniform finite-origin lemma
\leanref{BeyondBox/Osculation/Bound}{60}{BeyondBox.Osculation.bound} bounds these exceptional sites
independently of $p$ for all sufficiently large primes. The remaining
small primes cost at most $p^2$ each. These losses are absorbed by the
constant. This proves \leanref{BeyondBox/PlaneEstimate/Estimate}{91}{BeyondBox.PlaneEstimate.plane_input}, with
the hypotheses of \leanref{BeyondBox/ExpansionReduction/Main}{82}{BeyondBox.ExpansionReduction.expansion_of_plane}.
\end{proof}

\begin{remark}
The joint result \leanref{BeyondBox/PlaneEstimate/Main}{24}{BeyondBox.PlaneEstimate.area} uses
\leanref{BeyondBox/PlaneDeformation/Main}{59}{BeyondBox.PlaneDeformation.strict} and
\leanref{BeyondBox/PlaneGlobal/Main}{22}{BeyondBox.PlaneGlobal.exclude}. It retains the fixed-pair
height inequalities, the geometric data for compactification,
resolution and deformation, the flat specialization and component
inputs, and the projective resultant input.
The additive input is the proper coset-progression conclusion of
Green and Ruzsa,
\href{https://arxiv.org/abs/math/0505198}{\emph{Freiman's theorem in an arbitrary abelian group}},
Theorem~1.1. The subgroup and digit-rank conversion is
\leanref{BeyondBox/ArithmeticChart/Freiman}{33}{BeyondBox.ArithmeticChart.progressions}.
\end{remark}

Three expansion consequences use this plane estimate.

\begin{enumerate}
\item For bounded-doubling inputs of equal size, the plane draft uses \eqref{sp:area} and a classification of exceptional slices to obtain $|F(A_1,\ldots,A_m)|\gg N^{-\eps}\min(N^2,p)$ outside polynomials in a single affine linear form over the algebraic closure.
\item Under \eqref{sp:area}, \src{One_Structured_Input} gives $O(N^{1/2+\eps})$ points on any integral nonlinear plane curve in two structured inputs of size $N\le\sqrt p$, with geometric integrality understood. For a surface in three variables of bounded degree at least two it gives $O(N^{3/2+\eps})$ for two such sets and an arbitrary third, subject to the geometric integrality and exception $F=H(aX+bY,Z)$ of Proposition 4 there. The exception can be removed when the last set also has bounded doubling.
\item For one structured input $A$ and arbitrary $B$ of size $N$, the proposed energy reduction asks for
\[
 E_\times(D,W)\ll N^\eps(N^2+N^4/p),\qquad
 D=(A-A)\setminus\{0\},\quad |W|\le N,\ W\subset\F_p^\times .
\]
Here $E_\times(D,W)$ counts $dw=d'w'$. With \eqref{sp:area} this would suffice outside $F=Q(X+R(Y))$ for polynomials depending on $X$. The special balanced progression $i+\tau j$, $\tau^2=-1$ in $\F_p$, has a separate argument under finite-order Hecke GRH over $\Q(i)$. The general mixed estimate is left open in this branch.
\end{enumerate}
The last distinction is elementary but instructive. Choosing $W=D^{-1}$ can give a large fibre at one whenever the sizes permit. The correct mixed question asks for the sum of squares of fibre sizes.

\subsection*{From the plane estimate to polynomial expansion}

Let $p$ be prime and let $k=\overline{\F_p}$. A plane equation is
path-free when no nonconstant pair of polynomials over $k$ satisfies
it identically. A set $A$ has doubling at most $K$ when
$|A+A|\le K|A|$.

\begin{sourceclaim}
Assume the plane estimate \eqref{sp:area}. For each degree bound,
doubling bound and $\delta>0$, every geometrically integral path-free
plane curve defined over $\F_p$ meets an independent product of
nonempty sets of sizes $X,Y$ and bounded doubling in at most
\[
 C(XY)^\delta(1+XY/p)
\]
rational points, uniformly in $p$ and the coefficients.
\end{sourceclaim}
\leanref{BeyondBox/ExpansionReduction/Scale}{32}{BeyondBox.ExpansionReduction.PlaneInput}

\begin{theorem}
Under this assumption, take $m\ge2$ independent sets $A_i\subset\F_p$
of common size $N>0$ and doubling at most $K$. If $F$ has total degree
at most $d$ and is not a polynomial in one affine linear form over $k$,
then
\[
 |F(A_1,\ldots,A_m)|\ \gg_{d,K,\eps}\ N^{-\eps}\min(N^2,p).
\]
\end{theorem}
\leanref{BeyondBox/ExpansionReduction/Main}{82}{BeyondBox.ExpansionReduction.expansion_of_plane}

\begin{proof}
It suffices to handle $d<N\le p$. Set
$T=N^\eps(1+N^2/p)$, so $T\ge1$. We use the plane estimate with
$\delta=\eps/2$. All the rectangles below have both sides $O_K(N)$.
A bound on both separate degrees by $d$ gives total degree at most $2d$.

\paragraph{Geometric components.}
Write a plane equation $G$ over $k$ as a polynomial in the first
variable with polynomial coefficients in the second. An irreducible
factor $H$ defines a curve over $\F_p$ exactly when its principal
ideal is stable under coefficient Frobenius $\sigma$. Indeed,
$H\mid \sigma H$ implies that these equations differ by a nonzero
scalar, by equality of degrees. Normalizing any fixed nonzero
coefficient to one gives an equation over $\F_p$.
If $H\nmid \sigma H$ and $\deg_X H>0$, Gauss's lemma over $k[Y]$
gives a nonzero resultant in $Y$. Its Sylvester determinant has size
at most $2d$ and entries of degree at most $d$, so its degree is at
most $2d^2$. At an $\F_p$-point of $H$ both equations vanish, hence
the second coordinate annihilates the resultant. For a path-free
factor every section in $X$ is nonzero, so at most $2d^3$ rational
points arise. A factor of outer degree zero has no hits whenever the
whole equation has no identically zero section. The remaining factors
are at most $d$ in number with multiplicity. Thus the plane input
bounds any path-free equation by $d(R+2d^3)$ when $R$ bounds an
individual rational geometric component.
\leanref{BeyondBox/ExpansionReduction/Intersection}{98}{BeyondBox.ExpansionReduction.nonstable_bound}
\leanref{BeyondBox/ExpansionReduction/Components}{95}{BeyondBox.ExpansionReduction.pathfree_bound}

\paragraph{Exceptional components in a pair of rows.}
For $P,Q\in k[X]$ of degree $0<e<p$, consider $P(X)=Q(Y)$.
A nonconstant polynomial solution $(U,V)$ has
$\deg U=\deg V=r>0$. Let $a$ be the ratio of their leading
coefficients, that of $V$ divided by that of $U$. Comparison of
leading terms gives $a^e\operatorname{lc}(Q)=\operatorname{lc}(P)$
and then $\deg(V^e-(aU)^e)\le(e-1)r$. The geometric sum multiplying
$V-aU$ in this difference has coefficient
$e\operatorname{lc}(V)^{e-1}\ne0$ at degree $(e-1)r$. Therefore
$V=aU+b$ with $b$ constant. Composition by $U$ is injective.
It follows that $P=Q(aX+b)$ and the irreducible component carrying
the path is precisely the line $Y=aX+b$. If it contains two rational
points then $a,b\in\F_p$ by subtraction. The remaining such lines
cost at most one hit per component. For a prescribed slope the
intercept is unique, since
\[
 [X^{e-1}]Q(aX+b)
   =a^{e-1}\bigl([X^{e-1}]Q+e b\operatorname{lc}(Q)\bigr).
\]
Thus at most $e$ rational lines occur, with at most
$d(1+R+2d^3)$ points off them.
\leanref{BeyondBox/ExpansionReduction/Paths}{90}{BeyondBox.ExpansionReduction.path_is_affine}
\leanref{BeyondBox/ExpansionReduction/Cover}{110}{BeyondBox.ExpansionReduction.good_cover}

\paragraph{A binary map.}
Write $F(X,Y)$ with outer degree $e>0$, leading coefficient $L(Y)$,
and suppose $F$ has no representation $Q_0(X+R_0(Y))$ over $\F_p$.
Put $P_y=F(X,y)$ and $U=\{y\in B\mid L(y)\ne0\}$. At most $d$ parameters
are discarded and each remaining row has fibres of cardinality at
most $e$. The row summations in the structured-input argument apply
to these data.
\leanref{BeyondBox/ExpansionReduction/Regular}{59}{BeyondBox.ExpansionReduction.good_regular}

When $L$ is constant, fix $z\in U$ and put $Q=P_z$. The possible
slopes satisfy $a^e=1$. The preceding coefficient identity forces the
intercept of $P_y=Q(aX+b)$ to be $b=b(y)$ of degree at most $d$.
At least one coefficient of $F(X,Y)-Q(aX+b(Y))$ is nonzero,
since otherwise rescaling by $a$ gives the excluded representation.
Its degree in $Y$ is at most $d^2$. Thus at most $d^3N$ ordered
pairs admit any rational line, each contributing at most $eN$
solutions. All other pairs have $O_d(1+R)$ solutions.
\leanref{BeyondBox/ExpansionReduction/Rows}{72}{BeyondBox.ExpansionReduction.good_rare}

When $L$ is nonconstant, let $D=(A-A)\setminus\{0\}$. Charge the
first hit on each rational line separately. Subtracting it from
another hit gives $u,v\in D$ satisfying
\[
 u^e L(y)=v^e L(z).
\]
For each quadruple there are at most $e$ possible lines, as in the
row summation. Every nonzero fibre $X^e L(Y)=t$ is path-free.
Indeed a polynomial product equal to a nonzero constant has both
factors constant, and degrees multiply under composition.
The Pl\"unnecke--Ruzsa inequality gives
$|A-A|\le K^2N$ and $|2A-2A|\le K^4 N$. Since $|A-A|\ge N$,
the full difference set has bounded doubling. Apply the plane
bound on $(A-A)\times B$ to each nonzero fibre.
The sum of squared fibre sizes on $D\times U$ is at most the
maximum fibre size times $|D||U|$, hence $O_{d,K,\eps}(TN^2)$.
This uses the same plane input for both the original and the
difference rectangles.
\leanref{BeyondBox/ExpansionReduction/Scale}{64}{BeyondBox.ExpansionReduction.Small.difference}
\leanref{BeyondBox/ExpansionReduction/Product}{82}{BeyondBox.ExpansionReduction.product_energy}

Both cases now give at most $O_{d,K,\eps}(TN^2)$ ordered collisions,
including discarded rows. Cauchy--Schwarz gives an image of size
$\gg N^2/T\gg N^{-\eps}\min(N^2,p)$.
\leanref{BeyondBox/ExpansionReduction/Binary}{70}{BeyondBox.ExpansionReduction.row_energy}
\leanref{BeyondBox/ExpansionReduction/Binary}{114}{BeyondBox.ExpansionReduction.row_expansion}

\paragraph{Choosing a coordinate plane.}
Suppose that on every coordinate plane through the grid, in every
orientation whose first degree is maximal and positive, there is a
representation $Q(X+R(Y))$. Specializing $X=0$ shows that
$\deg Q\deg R$ is at most the second degree, hence $\deg R\le1$.
If one degree is strictly smaller, the smaller variable is absent.
In a fixed orientation either the first variable is absent or
the representation is $Q(X+aY+b)$.
\leanref{BeyondBox/ExpansionReduction/Oriented}{64}{BeyondBox.ExpansionReduction.simple_of_pair}

Fix a base point $v$ on the grid. Write $P_i(x)$ for the polynomial
in coordinate $i$ obtained by fixing all other coordinates at $x$.
Moving along one coordinate, its degree is constant, as is its
leading coefficient when the degree is positive. These facts
propagate across the grid. If all degrees are zero, the function
is constant on the grid. Otherwise fix $i$ with positive degree $e$
and leading coefficient $l$. On changing $x_j$ to $t$, the polynomial
$P_i(x)$ is translated by $a_j(x)(t-x_j)$, with $a_i=0$.
For $j\ne i$, the coefficient of degree $e$ of $P_j(x)$ equals
$l a_j(x)^e$. This coefficient is constant since $\deg P_j\le e$.
Consequently each slope has constant $e$-th power.
\leanref{BeyondBox/ExpansionReduction/Propagation}{78}{BeyondBox.ExpansionReduction.AllAligned.slopes}

The scalar function $[X^{e-1}]P_i(x)/(el)$ is affine separately in
each coordinate, with slopes $a_j(x)$. Taking a difference quotient
at two fixed distinct $j$-values shows that $a_j$ is itself affine
in each other coordinate. An affine function on more than $e$
distinct points with constant $e$-th power must be constant.
Each slope therefore has one value $a_j$ throughout the grid.
Summing translations along a coordinate path yields
\[
 F(x)=P_i(v)\left(x_i+\sum_j a_j(x_j-v_j)\right).
\]
Both sides have degree at most $d<N$, so interpolation on the
Cartesian product gives a polynomial identity. This also handles the
constant case. Extension of scalars gives the forbidden geometric
representation. Hence one plane satisfies the binary hypothesis,
and its image is contained in the full image.
\leanref{BeyondBox/ExpansionReduction/Grid}{78}{BeyondBox.ExpansionReduction.slopes_constant}
\leanref{BeyondBox/ExpansionReduction/Classification}{82}{BeyondBox.ExpansionReduction.all_aligned_oneForm}
\end{proof}

The checked algebra and combinatorics use the Mathlib developments of
\href{https://leanprover-community.github.io/mathlib4_docs/Mathlib/RingTheory/Polynomial/GaussLemma.html}{Gauss's lemma},
\href{https://leanprover-community.github.io/mathlib4_docs/Mathlib/RingTheory/Polynomial/Resultant/Basic.html}{the resultant},
\href{https://leanprover-community.github.io/mathlib4_docs/Mathlib/Combinatorics/Additive/PluenneckeRuzsa.html}{the Pl\"unnecke--Ruzsa inequality}
and the
\href{https://leanprover-community.github.io/mathlib4_docs/Mathlib/Combinatorics/Nullstellensatz.html}{combinatorial Nullstellensatz}.

\section{One structured input and two consequences for curves}
All Lean names below belong to
\href{https://github.com/pissedmf/box-congruences-and-reciprocal-moments/tree/b843a3fbdd6b892d894d463fef1b7af3d9ab2db4/box-congruences-and-moments/lean/BeyondBox/StructuredEnergy}{\src{BeyondBox.StructuredEnergy}} unless indicated otherwise.
The hypothesis \leanref{BeyondBox/ExpansionReduction/Scale}{32}{ExpansionReduction.PlaneInput} is the proposed
projected-curve estimate \eqref{sp:area}. We write it as (C).
The mixed energy estimate remains an open input in general.

\subsection{From mixed energy to expansion}

Let $A,B\subset\F_p$ have size $N>0$ and assume $|A+A|\leq K N$.
Write $D=(A-A)\setminus\{0\}$. The condition \leanref{BeyondBox/StructuredEnergy/Base}{72}{Mixed} means that
\[
 E_\times(D,W)\leq J N^\eps (N^2+N^4/p)
 \qquad(0\notin W,\quad |W|\leq N).
\]
Here $E_\times(D,W)$ counts ordered collisions of the product map on
$D\times W$. If $W=D^{-1}$ is admissible, the fibre at $1$ has at least
$|D|$ elements, by the injection $u\mapsto(u,u^{-1})$ in
\leanref{BeyondBox/StructuredEnergy/Ratio}{25}{ratio_inverse}. The energy measures the sum of squared multiplicities.

\begin{proposition}
Assume (C) and the displayed mixed estimate for $A$.
If $F$ depends on $X$ and is outside $Q(X+R(Y))$, then
\[
 \sum_t r_F(t)^2\ll_{d,K,\eps,J} N^\eps(N^2+N^4/p),\qquad
 |F(A,B)|\gg_{d,K,\eps,J} N^{-\eps}\min(N^2,p).
\]
Here $r_F$ counts preimages on $A\times B$ and $d$ bounds both variable degrees.
\end{proposition}
\begin{proof}
For $p\leq d$ use the trivial $N^4$ bound for collisions.
Otherwise let $e=\deg_X F>0$, $L=[X^e]F$ and $U=\{y\in B:L(y)\ne0\}$.
At most $d$ rows are lost. A pair with a regular row contributes at most
$eN$ and a pair of lost rows at most $N^2$. The total cost of all pairs
involving lost rows is at most $(d^2+2de)N^2$.

For $y,z\in U$, the separated-row calculation in
\leanref{BeyondBox/ExpansionReduction/Cover}{110}{ExpansionReduction.good_cover} leaves at most $e$ lines
$x'=\lambda x+b$ with $\lambda^e L(z)=L(y)$, at a cost of
$O_d(1+M)$ points off them. Here $M$ bounds (C) on $A\times A$.
For constant $L$, \leanref{BeyondBox/ExpansionReduction/Rows}{72}{ExpansionReduction.good_rare} bounds the number of
row pairs admitting a line by $d^3N$ outside the exceptional form.
The test excludes an identity over $\F_p$, so it applies in particular
under the geometric exclusion in the statement. These bounds give
\leanref{BeyondBox/StructuredEnergy/Rows}{92}{constant_rows}.

For nonconstant $L$, subtract one hit of each line from the remaining hits.
Each resulting pair $(u,v)$ lies in $D^2$ and satisfies
$u^e L(y)=v^e L(z)$. Summing leaves at most $e$ times the collision count of
$(u,y)\mapsto u^eL(y)$ on $D\times U$, plus $eN^2$ first hits
(\leanref{BeyondBox/StructuredEnergy/Line}{23}{extra_line}, \leanref{BeyondBox/StructuredEnergy/Rows}{122}{variable_rows}).

Here is a direct comparison with a single mixed energy.
Choose $L(y)=b_y^e c_y$ with $b_y\ne0$ and a fixed representative $c_y$
for each power coset. Each chosen root occurs at most $de$ times.
Indeed, for a fixed $b$ count the pairs $(y,s)$ with $b_y=b$,
$s\in\F_p^\times$, by the value $s^eL(y)$. For each value the coset is
fixed, hence so is $L(y)$. There are at most $d$ choices of $y$ and $e$
choices of $s$. Cancelling $p-1$ proves \leanref{BeyondBox/StructuredEnergy/RootChoice}{67}{chosen_fibre}.

Set $W=\{b_y:y\in U\}$. Equal values $u^eL(y)$ force equal representatives
and equal powers $(ub_y)^e$. Replacing $y$ by $b_y$ costs at most $(de)^2$
in the collision count. Merging the product fibres under the power map
costs at most $e$ by Cauchy--Schwarz on each fibre of that map. Thus
\leanref{BeyondBox/StructuredEnergy/Mixed}{25}{aux_le_mixed} gives $(de)^2 e E_\times(D,W)$.
Use (C) with exponent $\eps/2$ and the mixed estimate, and sum both cases.
Finally Cauchy--Schwarz gives $N^4\leq |F(A,B)|\sum_t r_F(t)^2$.
The combined statement is \leanref{BeyondBox/StructuredEnergy/One}{126}{one_structured}.
\end{proof}

\subsection{The balanced Gaussian progression}

\begin{proposition}
Suppose $\tau^2=-1$ in $\F_p$ and $H^4\leq p<(H+1)^4$, $H\geq1$.
For $A=\{i+\tau j:1\leq i,j\leq H\}$ we have $N=|A|=H^2$ and
$|A+A|\leq 4N$. The mixed estimate follows from finite-order Hecke GRH
over $\Q(i)$ with the classical analytic inputs specified below.
\end{proposition}
\begin{proof}
A difference $a+\tau b=0$ in the box forces $p\mid a^2+b^2$ and
$0\leq a^2+b^2\leq 2(H-1)^2<p$. This proves injectivity.
Every nonzero difference lifts to a Gaussian integer of norm at most $2H^2$.
Write the lift as $i^j z$ with $0\leq j<4$ and
$\Re z>0$, $\Im z\geq0$. These $z$ represent nonzero integral ideals
without repetition because $\Z[i]$ is principal and its units are powers of $i$.

Fix a smooth $0\leq V\leq1$ on the nonnegative axis equal to $1$ on $[0,2]$
and supported on $[0,4]$. Give each rotated lift weight $V(|z|^2/H^2)$.
All relevant generators have coordinates at most $2H$. Adding weights
over each nonzero residue gives a majorant $f\geq 1_D$.
Its principal coefficient is bounded by $24H^2$.
For a multiplicative character $\chi$ extended by zero, the sum over the
four rotations vanishes if $\chi(\tau)\ne1$. Otherwise it yields four
times the sum over canonical generators, denoted by \leanref{BeyondBox/StructuredEnergy/Radial}{32}{idealSum}.

When $\chi$ is nonprincipal and $\chi(\tau)=1$, reduction
$\phi:i\mapsto\tau$ induces the nonprincipal ray character
$\psi((z))=\chi(\phi(z))$. Indeed the unit ambiguity disappears,
$\phi$ is onto, and the kernel is a prime of norm $p$. Since the
ordinary ideal class group is trivial, the conductor is that prime.
The Lean definition \leanref{BeyondBox/StructuredEnergy/Hecke}{32}{Continuation} specifies a holomorphic continuation
on $\Re s>0$ by its Dirichlet series over those canonical generators.

The external input \leanref{BeyondBox/StructuredEnergy/Hecke}{54}{MellinShift} is smooth Mellin inversion followed
by the shift to the critical line. In the usual notation its kernel is
\[
 K_H(t)=(2\pi)^{-1}\widetilde V(1/2+it)H^{1+2it}.
\]
Start on $\Re s=2$, where absolute convergence permits termwise inversion.
The nonprincipal $L$-function is entire and grows polynomially in fixed
vertical strips. Repeated integration by parts gives rapid decay of
$\widetilde V$ there, so the shift has no residue and
$\int(2+|t|)^2|K_H(t)|\,dt\ll H$.
For these analytic properties see A. Zaman,
\href{https://arxiv.org/abs/1502.05679}{Explicit estimates for the zeros
of Hecke $L$-functions}, Section 2, especially Lemma 2.1.

We keep \leanref{BeyondBox/StructuredEnergy/Hecke}{40}{HeckeGRH} separate from \leanref{BeyondBox/StructuredEnergy/Hecke}{46}{ChandeeEstimate}.
The latter is the Lindel\"of consequence of V. Chandee,
\href{https://arxiv.org/abs/0906.4177}{Explicit upper bounds for
$L$-functions on the critical line}, Corollary 1.1.
Apply it to the height shift of the degree-two series. The local parameters
have modulus at most one and the analytic conductor is $O(p(2+|t|)^2)$.
For $0<\delta\leq1$ this gives
$|L(1/2+it,\psi)|\ll_\delta p^\delta(2+|t|)^2$ under GRH.
The Lean proof integrates this bound to obtain the nonprincipal estimate
$|\widehat f(\chi)|\ll_\delta Hp^\delta$ in \leanref{BeyondBox/StructuredEnergy/Hecke}{62}{hecke_estimate}.
The scope statement for
\href{https://github.com/openai/math/blob/main/lean/docs/384.md}{family 384}
describes the Hecke zero assertion. It is an explicit hypothesis here.

By positivity and character orthogonality,
\[
 (p-1)E_\times(D,W)\leq
 \sum_\chi |\widehat f(\chi)|^2|\widehat{1_W}(\chi)|^2
 \ll_\delta H^4|W|^2+H^2p^{2\delta}(p-1)|W|.
\]
The weighted Parseval identity and the separation of the principal term
are \leanref{BeyondBox/StructuredEnergy/Parseval}{44}{weighted_parseval} and \leanref{BeyondBox/StructuredEnergy/Majorant}{62}{energy_majorant}. Now $|W|\leq H^2$,
$H^4\leq 2(p-1)$ and $p\leq16H^4$. Taking
$\delta=\min(1,\eps/4)$ proves \leanref{BeyondBox/StructuredEnergy/Gaussian}{83}{gaussian_uniform}.
\end{proof}

\subsection{Nonlinear curves without a path restriction}

\begin{proposition}
Assume (C). For $|A|=|B|=N$, both doubling constants at most $K$ and
$N^2\leq p$, every geometrically integral nonlinear plane curve of bounded
degree has $O_{d,K,\eps}(N^{1/2+\eps})$ points on $A\times B$.
\end{proposition}
\begin{proof}
Work over $k=\overline{\F}_p$ and lift the finite sets into $k$.
A geometric component not defined over $\F_p$ is handled by intersection
with a distinct conjugate, as in the projected-curve reduction.
The two classical normalization inputs are isolated in
\leanref{BeyondBox/StructuredEnergy/Geometry}{33}{PlaneLuroth} and \leanref{BeyondBox/StructuredEnergy/Geometry}{44}{SmoothProjection}.

If the curve admits a polynomial path, the map from the affine line
extends to a surjection of smooth projective models. L\"uroth's theorem
and the single possible point above infinity identify its affine
normalization with the affine line. The resulting polynomial pair
$(P,Q)$ covers every geometric point by finiteness and surjectivity of
normalization. Its degrees are bounded by the degree of the curve by
pullback of a general line. For separate degrees at most $d$ this is at
most $2d$. Exchange coordinates so that
$1\leq\deg P\leq m=\deg Q$. Nonlinearity excludes $P=aQ+b$.
Using geometric parameters avoids any descent condition at singular points.

For $p>2d$, consider $Q(u)-Q(v)=t$. Outside the at most $m^2$ differences
of critical values its projective closure is smooth, by the derivative
test in the affine part and the simple roots of $Z^m-1$ at infinity.
Hence it is integral by B\'ezout. The closure of its image under
$(u,v)\mapsto(P(u),P(v))$ is integral of degree at most $m^2$,
by pulling back a general line. If this image admits a polynomial path,
its normalization is again the affine line. The normal source lifts to
that normalization. Its common parameter is a regular function $H$
on the affine source, represented by a polynomial of $v$-degree below $m$
by division in $v$. Thus for some $U,V,A_0,B_0$,
\[
 U(H)-P(u)=A_0 G,\qquad V(H)-P(v)=B_0 G,
 \qquad G=Q(v)-Q(u)+t .
\]
These are the data in \leanref{BeyondBox/StructuredEnergy/Path}{66}{Pullback}. For the classical facts see
the Stacks Project on
\href{https://stacks.math.columbia.edu/tag/035E}{normalization}
and \href{https://stacks.math.columbia.edu/tag/0BXX}{curves and function fields}.
The field-theoretic statement is also available as
\href{https://github.com/leanprover-community/mathlib4/blob/58f6e1abecd1dd1ec62c854c5c1d0aa266502bcf/Mathlib/FieldTheory/RatFunc/Luroth.lean\#L499}{\src{RatFunc.Luroth.algEquiv}} in Mathlib.

Here is a polynomial proof of the obstruction in both degree cases.
Substitute $(u,v)=(T,ZT)$ and take leading coefficients in $T$.
The leading coefficient of $G$ is $[X^m]Q\,(Z^m-1)$.
Every coefficient of the substituted $H$ has $Z$-degree below $m$.
If $A_0$ has positive total degree, then $U(H)$ has degree greater than
$m$, so $Z^m-1$ divides a power of the leading coefficient of $H$.
Squarefreeness contradicts its degree bound. Thus $A_0$ is constant
and the same holds for $B_0$. On the diagonal $v=u$ the polynomial
$H(u,u)$ is nonconstant since $P$ is. Subtracting the identities there
forces $U-V$ constant. Subtracting at $v=0$ then gives $P=aQ+b$.
This proves the desired path exclusion in \leanref{BeyondBox/StructuredEnergy/Path}{107}{Pullback.affine}
and \leanref{BeyondBox/StructuredEnergy/Geometry}{64}{good_image}.

Pick one parameter for each point counted and let $r$ be their number.
For each good $t$ the projected pairs lie on a path-free curve on
$A\times A$, with at most $(\deg P)^2$ lifts per pair.
A bad $t$ costs at most $mr$ by fixing $u$.
Pl\"unnecke--Ruzsa gives $|B-B|\leq K^2 N$.
Consequently \leanref{BeyondBox/StructuredEnergy/Pairs}{64}{parameter_count} gives
$r^2\ll_d r + K^2 N\,O_{d,K,\eps}(N^\eps)$.
Taking square roots, including the direct path-free case and absorbing
$p\leq2d$ by the trivial estimate proves \leanref{BeyondBox/StructuredEnergy/Consequences}{31}{plane_under_estimate}.
\end{proof}

\subsection{A third input}

\begin{proposition}
Keep the plane hypotheses and take any $S$ of size $N$. A geometrically
irreducible surface of degree between $2$ and $d$ has
$O_{d,K,\eps}(N^{3/2+\eps})$ points in $A\times B\times S$ outside
$F=H(aX+bY,Z)$ with $(a,b)\ne(0,0)$. If $S$ also has doubling constant
at most $K$, the estimate holds for every such surface.
\end{proposition}
\begin{proof}
The classical inputs \leanref{BeyondBox/StructuredEnergy/SurfaceGeometry}{88}{SurfaceClassics} consist of factorization of
nonzero plane sections, polynomiality of coordinate restrictions, exclusion
of an affine plane and a special case of B\'ezout. A vanishing coordinate
section or a contained plane would give a linear factor, excluded by
irreducibility. Factorization leaves at most $d$ nonlinear components
and at most $d$ lines per section. Each nonlinear component contributes
$O(N^{1/2+\eps})$ by the preceding proposition.

Use translations to count repeated directions without a characteristic
restriction. For a slope $\lambda$, translate by $(t,\lambda t,0)$.
If some translate changes $F$, the difference has degree at most $d-1$,
is nonzero, and vanishes on every line in that direction on the surface.
The two equations have no common component, so there are at most
$d(d-1)$ such lines over all sections. The same argument applies to
vertical lines. For the degree bound on intersections see Z. Dvir,
\href{https://www.ias.edu/sites/default/files/math/csdm/08-09/zdvir_extractors_for_varieties.pdf}{Extractors for Varieties},
Theorem 2.2. If every translate in a direction preserves $F$, set
$t=-X$ to obtain dependence on $Y-\lambda X,Z$ alone, or set $t=-Y$
for a vertical direction. This proves \leanref{BeyondBox/StructuredEnergy/Directions}{63}{outside_cylinder}.

For the remaining count write $D=(A-A)\setminus\{0\}$ and
$E=(B-B)\setminus\{0\}$. A nonaxis line costs one point plus at most
$r_{D,E}(\lambda)=\#\{(u,v)\in D\times E:v=\lambda u\}$.
By exchanging the second coordinates in a collision and grouping by ratios,
\[
 \sum_\lambda r_{D,E}(\lambda)^2=E_\times(D,E)
 =\sum_\lambda r_{D,D}(\lambda)r_{E,E}(\lambda)
 \leq \tfrac12\big(E_\times(D,D)+E_\times(E,E)\big).
\]
The formal inequality \leanref{BeyondBox/StructuredEnergy/Ratio}{90}{ratio_mean} works on any finite set of slopes.
The two energies are $O(N^{2+\eps})$ by (C) on $xy=c\ne0$ applied to
the full difference sets, whose sizes and doubling are controlled by
Pl\"unnecke--Ruzsa. Each axis direction can be charged $N$, adding $2N^2$
to the sum of squared costs. Cauchy--Schwarz over at most $dN$ lines
with at most $d(d-1)$ repeats gives the stated bound.

In the invariant case with $S$ structured, freeze a coordinate transverse
to the translation. Any line in such a section would sweep out a plane,
a contradiction proved in \leanref{BeyondBox/StructuredEnergy/Directions}{85}{transverse}. Only the nonlinear estimate
is needed there. The complete implication is
\leanref{BeyondBox/StructuredEnergy/Consequences}{46}{surface_under_estimate}. Neither geometric consequence uses the
open mixed estimate.
\end{proof}

\section{Finding a replacement prime by polynomial division}\label{sec:prime}

Here is a finite version of the prime selection in
\src{Sparse_Varieties}, Section~18. This proof uses only valuations of
ordinary integers. Its main convenience is that even many exceptional
primes do not affect the exponent in the upper bound.

\begin{lemma}[Selection on an interval]\label{lem:assigned}
Let $f\in\Z[X]$ be monic of degree $d$. Fix $r\in\Z$ and a prime $p$.
For $S\subset\{0,\ldots,L-1\}$ suppose $0\le w_i\le B$ are integers
and $p^{w_i}\mid f(r+i)$ for $i\in S$. Then
\[
             \sum_{i\in S} w_i \le d\big(B+2v_p(L!)\big).
\]
\end{lemma}
\begin{proof}
A constant monic polynomial is one. Otherwise, for nonempty $S$ take
$t$ with $w_t$ maximal. Write
\[
 f(X)-f(r+t)=(X-r-t)g(X)
\]
with $g$ monic of degree $d-1$. At each $i\ne t$ in $S$, assign
$g$ the exponent $\max(0,w_i-v_p(i-t))$. The divisibility follows
from $w_i\le w_t$, even when $g(r+i)=0$. Each distance from $t$
occurs at most twice and lies between $1$ and $L$. The discarded
exponents therefore sum to at most $B+2v_p(L!)$. Induction proves
the assertion.
\end{proof}

\begin{theorem}[A prime avoiding prescribed exceptions]\label{thm:prime}
Take integers $1\le d\le D$, $0\le c<a$, $b\ge0$ and
$M\ge\max(4,16D^2)$. Let $f$ be monic integral of degree $d$
with all lower coefficients at most $M^b$ in absolute value.
For any set $T$ of at most $M^c$ positive integers there is a prime
$p\notin T$ at which $f$ has a root and
\[
        M^a<p\le M^{2D(1+a+b+32Da)} .
\]
\end{theorem}
\begin{proof}
Put $Y=M^a$, $L=M^{1+a+b+32Da}$, $U=L^{2D}$. For
$2L\le x<3L$, the lower terms have absolute sum at most
$dM^b x^{d-1}\le Lx^{d-1}$, so $L\le f(x)\le U$.
Consequently the log product of these $L$ values is at least $L\log L$.
By Lemma~\ref{lem:assigned}, using $B=\lfloor\log_p U\rfloor$,
the contribution from $p$ is at most
$d(\log U+2v_p(L!)\log p)$.

For $p\le Y$ use $Y\le 2p\,v_p(Y!)$ and
$(p-1)v_p(L!)\le L$. Together these give
$Yv_p(L!)\le4L v_p(Y!)$. Thus
\[
      \sum_{p\le Y} v_p(L!)\log p
      \le (4L/Y)\log(Y!)\le4L\log Y.
\]
For $Y<p\le U$ use $Yv_p(L!)\le L$. If all prime divisors greater
than $Y$ belong to $T$, the log product is at most
\[
 d\left((Y+|T|)\log U+8L\log Y+
                       2|T|L(\log U)/Y\right).
\]
The three terms, including the factor $d$, are each at most
$L(\log L)/4$. Indeed $16D^2Y\le L$, $32D\log Y\le\log L$
and $16D^2|T|\le Y$. This is a contradiction.
\end{proof}

\capline{What must be supplied by the height argument}
Suppose an algebraic model is given over
$(\Z[X]/(f))[1/N]$ with $1\le N\le M^{M^3}$.
At most $M^4$ primes divide $N$ since $2^{\#\{p:p\mid N\}}\le N$
and $M\le2^M$. Take $c=4$ and $a>\max(4,2D_*)$ in
Theorem~\ref{thm:prime}, where $D_*$ bounds the block degrees in total.
Evaluation at the root and extension through the localization give a
homomorphism to $\F_p$. Equations remain zero and units remain nonzero.
Here $D,b$ must be uniform in the test degree. The threshold on $M$
may depend on that degree. This distinction is essential when the
model inverts one test for every site and every separated pair.

\section{Keeping the path cutoff fixed}\label{sec:volume}
Here are the details linking a strict estimate on normalized boxes to
Input~\ref{sp:sparse}. They also describe the boundary of the Lean
argument. The normalized estimate is a separate geometric assertion.

\capline{Two calls to the prime estimate}
Put $d=D_*\ge1$ and $m=\sum_j m_j$. For a fixed integer $N>1$ use
the finite set of weights
\[
 v_j=(1-1/N)\frac{\lfloor N\theta_j\rfloor}{N}
                      +\frac1{2dN}.
\]
Every admissible $\theta$ has $\theta_j\le1$ by the unit tests.
Thus $v$ ranges over a finite set of positive rational vectors,
$\nu\cdot v\le1-1/(2N)$ and $\theta_j-v_j\le2/N$.
On comparing any single flat before taking maxima, we get
$\prod_j\Phi_{v_j}\le p^{2m/N}\prod_j\Phi_{\theta_j}$.

Suppose the normalized grids for these strict weights admit the
bound $A p^\alpha$ for some fixed path cutoff, uniformly in the
prime and all coefficients. We can take the maximum of the finitely
many cutoffs since more path tests can only remove points.
Apply Theorem~\ref{thm:partition} in each block. Periods can be
removed at the end of the partition. All multiples of $p$ inside
the tile have output zero before translation, so their number is at
most the terminal flat bound. They index translates of a box of widths
at most $p$. The logarithmic factors in the partition cost are
$O_\eps(M^{\eps/2})$. For a prescribed $C>0$ take $\alpha$ small
and $N$ large so that $C(\alpha+2m/N)\le\eps/2$. This proves
the required estimate whenever $p\le M^C$.

Suppose now that $C$ is fixed independently of the path test and that
at each fixed cutoff $k$ and all sufficiently large $M$, systems with
$p>M^{B(k)}$ can be transferred to a prime
$M^{2d}<q\le M^C$. Require that all counted sites still pass at $k$
and that unequal outputs for any two inputs in each entire block
remain unequal. First choose $k$ for the range ending at $M^C$.
At the new prime use weights $1/(2d)$. Every nonzero direction costs
at least $q^{1/(2d)}>M$, so each new flat factor equals a maximum
point multiplicity. By separation this multiplicity is bounded by
every old flat factor. This gives the desired estimate for
$p>M^{B(k)}$. Now choose a second cutoff for the range ending at
$M^{B(k)}$ and take the larger of the two cutoffs. Bounded $M$ is
absorbed in the constant. In particular, $B(k)$ is free to grow with
the test degree.

\capline{The algebraic input to transfer}
Write the matrices, offsets and coefficients as variables. The number
of equations in a system can first be bounded by taking a basis of
their span. Impose all equations at all counted sites. For each site
select one nonvanishing defining polynomial of the closed path locus.
For each pair of inputs in one block with different outputs select one
nonzero coordinate of the difference. There are at most
$(1+\#\text{blocks})M^2$ selected tests. All the closed equations in
the new variables have bounded degree and logarithmic height
$O(\log M)$ independently of $k$. The same bounds for the selected
tests may depend on $k$.

The following explains the classical ingredients in the Lean
hypothesis \leanref{BeyondBox/Specialization/Conclusion}{29}{Chart.Arithmetic}. Work over $\overline{\Q}$.
An irreducible component of the closed system must exist on which no
selected test vanishes identically. Otherwise choose a vanishing test
on each component. The number of components is bounded by B\'ezout,
after taking a rational linear basis of the equations. Their selected
product vanishes on the closed system. By the arithmetic
Nullstellensatz a power of this product times a nonzero integer
of size $M^{O_k(1)}$ belongs to the integral ideal of the equations.
See D'Andrea, Krick and Sombra,
\href{https://arxiv.org/abs/1103.4561}{\emph{Heights of varieties in
multiprojective spaces and arithmetic Nullstellens\"atze}},
Theorem~0.2. Evaluation at the original point contradicts
$p>M^{B(k)}$ for a sufficiently large $B(k)$.

On each component use a finite linear projection onto affine space
of the same dimension. The centre at infinity can be chosen with
bounded integer coefficients by avoiding the bounded-degree bad
locus for centres. Each test cutting the component properly has
image of its zero set contained in a nonzero hypersurface of bounded
degree depending on $k$, by finiteness and the degree bound for a
linear projection. Empty sections use the polynomial one. The sum of
these degrees is $O_k(M^2)<M^3$ eventually. Apply the polynomial grid
bound to their product on $\{0,\ldots,M^3-1\}$ in each coordinate.
Lift the resulting point by surjectivity. This gives a point on the
component at which every selected test is nonzero.

The point has bounded field degree and logarithmic height
$O(\log M)$ with constants independent of $k$. One can use arithmetic
B\'ezout on the successive components, beginning with the closed
equations and then the linear equations of the projection fibre.
At each stage retain components contained in the next hypersurface
and intersect the others properly. Over $\Q$ take Galois orbits
of the components. See the same paper, Corollary~2.61.
A common primitive element may be made integral by clearing
denominators in a bounded linear combination separating the embeddings.
The trace pairing gives power-basis coordinates with denominators
of polynomial size. This gives a monic $f$ and a first denominator
$N_0\le M^e$ with a fixed degree bound and fixed $e$. The upper
bounds on the coefficients of $f$ are also polynomial in $M$.

Each nonzero test value is annihilated by an integral polynomial with
nonzero constant term of absolute value at most $M^{t(k)}$, by the
elementary height estimates for evaluation and minimal polynomials.
The value divides this constant term in the order localized at $N_0$.
Multiply $N_0$ by the absolute values of all these constant terms.
The resulting $N$ is at most $M^{M^3}$ eventually. Theorem~\ref{thm:prime}
now gives the required reduction. The upper exponent depends on the
closed system's format and the lower exponent for the new prime.
It is independent of $k$.

\capline{What Lean checks}
Given the stated projection, certificate and height data, Lean checks
the component selection, grid avoidance, inversion of all tests,
prime choice and specialization. It also checks both choices of
cutoff and the transfer from proper progressions to sets. The existence
of the classical data for the intended path charts and the normalized
geometric estimate are distinct dependencies.

\chapter[Quadratic differences and gaps]{Quadratic differences, from mean spacing to the smallest gap}
\label{pa:chapter}
\begingroup

A residue class with few points can still belong to a short block whose
total is far from its mean. Even a sharp modular hyperbola upper bound
leaves this possibility open. The pair problem suggests a way around
it. Keep the product fixed, redistribute the prime factors between the
two coordinates, and test how much this changes the shape of the box.
One can count directly in a very long rectangle. A sufficiently accurate
comparison with that rectangle determines the leading constant in a
square as well.

This chapter reconstructs the arguments and conclusions of the drafts.
The central proof is the revised version in
\src{Quadratic_Pair_Correlation_Revised}. Its arithmetic inputs are
unconditional. The two-factor estimate from the box paper enters some
later results on exceptional multipliers. Neither the primary
Heath-Brown argument nor the construction for higher correlations
requires hypothesis (V), GRH, or the box theorem.

\section{What a rational product asymptotic would settle}

Write $\|x\|$ for distance to the nearest integer. For irrational
$\alpha$ let $\mu(\alpha)$ be the supremum of the $\kappa$ for which
$|\alpha-a/q|<q^{-\kappa}$ infinitely often in reduced fractions.
For an arc $I$ in $\R/\Z$ count pairs once, in the orientation
\[
 C_N(\alpha,I)=\#\{1\le m<n\le N:
             \alpha(n^2-m^2)\bmod 1\in I\}.
\]
There are $\binom N2$ trials. A uniform law on arcs of length $c/N$
therefore predicts $cN/2+o(N)$.

\begin{theorem}[Rational product estimate of the revised draft]
\label{pa:rp}
Fix $0<\delta<1/2$, $c>0$ and a bounded Jordan measurable
$D\subset[0,\infty)^2$. For $(a,q)=1$ and
$N^{1+\delta}\le q\le N^{2-\delta}$ put
$B(w)=\mathbf{1}_{I}(aw/q\bmod1)$. Uniformly in these fractions and
in arcs $I$ of length $c/N$, the estimate is
\begin{equation}\label{pa:rpformula}
 \mathcal M_N(D):=\frac1N\!
 \sum_{\substack{u,v\ge1\\(u/N,v/N)\in D}} B(uv)
     =c\,\operatorname{area}(D)+o(1).
\end{equation}
\end{theorem}

Taking $D=(0,b]\times(0,1]$ and $I=[-s/N,s/N]$ counts the restricted
divisor sum over residues $|r|\le sq/N$ with $auv\equiv r\pmod q$.
Its value is $(2sb+o(1))N$. This includes Truelsen's Conjecture 2.2
(arXiv 0908.4389), dropping the rational type restriction. For each fixed
$0<\lambda<1$ the exponents $3/(2+\lambda)$ and
$3(1+\lambda)/(2+\lambda)$ lie strictly inside $(1,2)$.
Conjecture 1.2 allows shorter blocks and remains a separate problem.

The margins have arithmetic content. Take $a=1$, the unit square,
and a centered arc of length $c/N$ with $0<c<1$. For $q=N$ prime
the count is exactly $2N-1$ from the last row and column. At $q=N^2$
the small products $uv\le cN/2$ alone give $\gg_c N\log N$ pairs.

\begin{corollary}[Heath-Brown's pair problem]\label{pa:hb}
For every irrational $\alpha$ with $\mu(\alpha)<3$ and every fixed $c>0$,
uniformly over arcs of length $c/N$,
\[
 N^{-1} C_N(\alpha,I)=c/2+o(1).
\]
In particular the limit for $\|\alpha(n^2-m^2)\|\le s/N$ is $s$ after
division by $N$. Heath-Brown's Conjecture 1 (2010, arXiv 0904.0714)
assumes irrationality exponent two.
\end{corollary}
\begin{proof}
Take $\mu(\alpha)<\kappa<3$ and choose $\eta>0$ small enough that
$(2-\eta)/(\kappa-1)>1+2\eta$. Each
$\beta\in\{\alpha,2\alpha,4\alpha\}$ has the same exponent, since
multiplication and division by a fixed integer cost only constant
factors in the approximation inequalities. Dirichlet approximation gives
a reduced $a/q$ with
\[
 q\le N^{2-\eta},\qquad
 q^{-\kappa}\ll |\beta-a/q|\ll q^{-1}N^{-2+\eta}.
\]
Thus $q\gg N^{(2-\eta)/(\kappa-1)}$, and the phase error on
products $O(N^2)$ is $O(N^{-1-\eta})$. For fixed $0<\xi<c$,
arcs with the same center and lengths $(c\pm\xi)/N$ sandwich the
count for large $N$. Apply \eqref{pa:rpformula} and send $\xi$ to zero.

Now $u=n-m$, $v=n+m$ identify our pairs with the lattice points in
$0<u<v$, $u+v\le2N$ of equal parity. The normalized triangle has
area one. Its parity indicator is
\[
 1-\mathbf{1}_{2\mid u}-\mathbf{1}_{2\mid v}
           +2\mathbf{1}_{2\mid u}\mathbf{1}_{2\mid v}.
\]
Divide each even coordinate by two in the corresponding term.
The four area contributions sum to $1-1/2-1/2+2/4=1/2$, giving the claim.
\end{proof}

\section{Why the shape of the box can change}

Here is a reconstruction of the proof of Theorem~\ref{pa:rp}, with
the principal estimates from the revised draft stated explicitly.
Write $L=\log N$, $J=\log L$ and $\beta=a/q$. Integrating a test $f$
against $\mathcal M_N$ means summing $B(uv)f(u/N,v/N)/N$.

\subsection{A discrepancy bound on arbitrary sets of rows}

The revised draft uses a shortest lattice vector. The proof here
applies Dirichlet approximation at a scale depending on the observed
discrepancy. It retains the transfer of prime factors used by
D.~R.~Heath-Brown in \S5 of
\href{https://arxiv.org/abs/0904.0714}{\emph{Pair correlation for
fractional parts of $\alpha n^2$}}. We first work with half-open arcs,
of arbitrary origin on the circle.

\begin{lemma}\label{pa:tail}
Let $C\ge\max(1,c)$ and put $\Delta=c/N$. For $A,B\ge0$, $k\ge0$ suppose
\[
 AB\le C^2 N^2,\qquad A+B\le 2CN e^{2k}.
\]
For any set $S$ of positive integers up to $A$ and integer $0\le n\le B$,
uniformly in the rational window and for sufficiently large $N$,
\[
 \sum_{u\in S} R_u\le 8e^k|S|+K N e^{-\delta k/16},
 \qquad R_u=\left|\sum_{v=1}^n B(uv)-n\Delta\right|.
\]
Here $B(uv)$ denotes the arc indicator and $K$ depends only on $C,\delta$.
\end{lemma}

\begin{proof}
\paragraph{The short direction.}
If $z/d$ is reduced and $|\theta d-z|\le1/d$, every translated
block of $d$ consecutive multiples of $\theta$ has discrepancy at most
three on an arc of length $\ell\le1$. Indeed absorb the initial
translation into the arc. After scaling by $d$, compare
$d(\theta i-m)$ with the integer $zi-dm$ for $1\le i\le d$.
Each integer occurs for exactly one pair $(i,m)$, and the two
expressions differ by at most one. Count integers in the interval
enlarged or contracted by one at each end. For the lower bound,
distinct surviving integers give distinct $i$ since the arc is half
open. Bracketing $n$ between multiples of $d$ gives the discrepancy bound
$3(n/d+1)+d\ell$.

If $R_u>7E$, $E\ge1$, apply Dirichlet to $\theta=\beta u$ at
$\lfloor E/\Delta\rfloor$. We obtain
\[
 d\le E/\Delta,\quad |\beta ud-z|\le\Delta/E,\quad (d,z)=1.
\]
The discrepancy bound forces $d\le n/E$. Group the rows with
$R_u>8e^k$ according to
\[
 E=e^{k+i}\le R_u/8<3E,\qquad
 F=e^j\le f=(u,z)<3F
\]
using the integer parts of $\log(R_u/8)-k$ and $\log f$.
Put $D=EF$. Each such row yields a triple $(x,y,z')=(u/f,d,z/f)$ with
\[
 x\le A'=A/F,\quad y\le B'=B/E,\quad (xy,z')=1,\qquad
 |\beta xy-z'|\le H=C/(ND).
\]
The triple and $f$ recover the row. Writing $V$ for the number
of triples in this group, the group costs at most $72DV$. We have
$A'B'\le C^2 N^2/D$ and $A'+B'\le 2CN D^2$. We prove
\begin{equation}\label{pa:group}
 DV\ll_{C,\delta} N D^{-\delta/16}.
\end{equation}
The sum in $i,j\ge0$ then factors as two geometric series, giving
the lemma.

\paragraph{The primitive count.}
At fixed $x$, let $b=\beta xy-z'$. Distinct pairs have
$|b_1y_2-b_2y_1|\ge1$ by integrality and primitivity. In the sector
$B'|b|\le Hy$, the numbers $(B')^2 b/y$ belong to $[-B'H,B'H]$
and are one-separated. In the other sector use $H^2 y/b$.
This bounds the count at fixed $x$ by $4B'H+6$.
Interchanging $x,y$ gives the corresponding vertical bound.

Fix $20\le U\le W$. If $xy$ has a prime divisor with $U\le\log p<W$,
choose one as a function of $xy$. Group by $P=e^{U+j}\le p<3P$
with $j=\lfloor\log p-U\rfloor$. If $p\mid x$, send $(x,y)$ to
$(x/p,py)$ and use the horizontal bound in sides $A'/P,3PB'$.
The product still determines $p$, so the map is injective on this
part. Otherwise transfer in the opposite direction. Summing yields
$24(W+1)A'B'H+12(A'+B')e^{-U}$.

For the other triples, restrict the shorter coordinate to integers
avoiding every prime in this interval. Here is the upper sieve we use
also below. For a finite prime set $\mathcal P$ with $\log p\le W$ put
$\sigma=\sum_{p\in\mathcal P}1/p$. Suppose a set of integers has
$M/d+O(R)$ multiples of every $d$, with absolute error at most $R$.
For any $m\ge1$ count those divisible by $m$ whose quotient avoids
$\mathcal P$. Even truncation at $j_0$ with $j_0\log2\ge3\sigma$
bounds the answer by
\[
  2(M/m)e^{-\sigma}+R e^{j_0 W}.
\]
Indeed the truncated inclusion-exclusion main factor differs from
$\prod(1-1/p)$ by at most $2^{-j_0}\prod(1+2/p)\le e^{-\sigma}$.
The number of terms is at most $e^{j_0 W}$ by unique factorization.
The progressions used are multiples of $m\prod_{p\in S}p$ even
when $p\mid m$.

Use the reciprocal-prime estimate stated below in the proof of
Lemma~\ref{pa:random}. Here $\sigma=\log(W/U)+O(U^{-2})$.
The fixed-coordinate bound and the sieve give in total
\[
 V\le (28+24W)A'B'H+12(A'+B')e^{-U}
  +6\left(2e^2\min(A',B')U/W+e^{j_0W}\right).
\]
For $D\le L^{5/4}$ take $U=32D^{1/8}$, $W=100D^{3/4}$ and
$j_0=2\lfloor10J\rfloor$. For large $N$, $j_0\log2\ge3(\log W+2)$
and $D^{9/8}e^{j_0W}\le N$ since $W\le100L^{15/16}$.
Use $e^{-U}\le D^{-4}$ and $\min(A',B')\le CN/\sqrt D$.
After multiplication by $D$, all terms are $O_C(ND^{-1/8})$.

\paragraph{Counting products.}
In the remaining ranges enlarge the set of products to
\[
 \mathcal W=\{1\le w\le C^2N^2/D:\ \beta w\bmod1\in[-2H,2H)\},
 \qquad M=4C^3N/D^2.
\]
For large $N$ each $w$ has at most one possible $z'$. Thus
$V\le\sum_{w\in\mathcal W}\tau(w)$. For every $d\ge1$ the count of
multiples of $d$ in $\mathcal W$ differs from $M/d$ by at most
\[
 4+(3C^2+4C)N^{1-\delta}/D.
\]
In fact the denominator of $\beta d$ lies between $q/d$ and $q$.
Apply the block bound with this exact rotation and round the length
down. The same argument gives error $4+(3A_1+c)N^{1-\delta}$ for
$w\le A_1N^2$ selected by the original arc.

For clarity we state the precise external divisor estimate. For each
$0<\eta<1$ and all sufficiently large $M$, a set of positive integers
$w\le M^6$ with counts of multiples $M/d$ up to absolute error
$M^{1-\eta}$ for every $d$ satisfies
$\sum_w\tau(w)\ll_\eta M\log M$. This is the specialization of
S.~Chan, P.~Koymans, C.~Pagano and E.~Sofos,
\href{https://arxiv.org/abs/2402.08710}{\emph{Averages of multiplicative
functions along equidistributed sequences}}, Theorem~1.9, used as
\leanref{BeyondBox/Tail/Mean}{27}{Tail.Mean}. Use indicator weights on the positive integers,
$c_a=a$, $h(d)=1/d$ as in their Example~1.8, any fixed level below
one and $\xi=\eta$. The relative error can be taken zero. The
$d=1$ count supplies diverging mass. The divisor function is
submultiplicative, $\tau(n)\le2^{\Omega(n)}$ and
$\tau(n)\ll_\eps n^\eps$. For the last inequality, each large
prime satisfies $a+1\le 2^a\le p^{a\eps}$, and for each remaining
prime $(a+1)p^{-a\eps}$ is bounded. The sieve product in that theorem
is $O(1/\log M)$ by Mertens' theorem, and
$\sum_{n\le M}\tau(n)/n\le(1+\log M)^2$. Uniformity also follows by
applying the result to a single sequence of putative counterexamples
with $M\to\infty$ and unbounded ratios, using the same weights and
parameter throughout each interval of indices $[j,j+1)$.

For $L^{5/4}<D\le N^{\delta/4}$ we have
$N^{1-\delta/2}\le M\le N^2$, $w\le N^3\le M^6$ and the error
is at most $M^{1-\delta/4}$ for large $N$.
This gives $DV\ll NL/D\le ND^{-1/5}$.

Finally a nonempty group has $D\le C^2N^{1-\delta}$. Indeed either
$q\mid xy$, so $q\le C^2N^2/D$, or $1/q\le H$. With
$D\ge N^{\delta/4}$ the bound for $d=1$ therefore gives
$D|\mathcal W|\ll_C N^{1-\delta/4}$. Use the pointwise divisor
bound with exponent $\delta/24$ and $D\le N^2$ to get
\eqref{pa:group}.
\end{proof}

Take $T=e^{2k}$, $A=A_0N/T$, $B=B_0NT$ and $S$ all the rows.
After dividing by $N$ the discrepancy from $cA_0B_0$ is bounded by
\[
 8 A_0 e^{-k}+K e^{-\delta k/16}
      +c(A_0/T+B_0T)/N .
\]
Thus take $N$ large for each fixed $k$, then let $k$ increase.
In a fixed box one may also take $S$ of size $o(N)$. The same order
of limits shows that these rows carry $o(N)$ points. Symmetry gives
the statement for columns.

\subsection{From pairs to products, and back to all divisors}

Set $h=10^{-4}$ and $\lambda=hJ$. Use the $9998$ disjoint bins
$L^{jh}\le\log p<L^{(j+1)h}$ with $1\le j\le9998$.
Write $w=mr$ with $m$ the full part supported on these bins.
For a fixed box $u,v\le CN$ the following conditions on $w=uv$
fail for only $o(N)$ selected pairs.
\[
  m\text{ squarefree},\qquad
  n_j=\#\{p\mid m:p\text{ in bin }j\}\ge1.999\lambda,\qquad
  \Omega(r)\le6\lambda .
\]
We give the details since a statement about the number of products
would not suffice for this step.

\paragraph{One coordinate.}
Take $C\ge2$ and $M_0=\lfloor CN\rfloor$. For a set of primes
$\mathcal P$ up to $M_0$, put $d(n)=\#\{p\in\mathcal P:p\mid n\}$,
$\sigma=\sum_{\mathcal P}1/p$. Then
\[
 \sum_{n\le M_0}d(n)\ge M_0\sigma-|\mathcal P|,\quad
 \sum_{n\le M_0}d(n)^2\le M_0(\sigma^2+\sigma).
\]
For the second inequality count multiples of each pair, using $1/p$
on the diagonal. Thus the sum of $(d(n)-\sigma)^2$ is at most
$3M_0\sigma$. Moreover $\sum_{n\le M_0}(\Omega(n)-\omega(n))\le2M_0$.
Indeed sum the exponents of the primes in $M_0!$ using
$v_p(M_0!)\le M_0/(p-1)$ and subtract the first lower bound for
all primes, using $\sum_{n\ge2}1/(n(n-1))=1$.

For all primes up to $M_0$, the union of the bins and each individual
bin the sums $\sigma$ are respectively $10000\lambda+O(1)$,
$9998\lambda+O(1)$ and $\lambda+O(1)$. The bounds just proved
show that all but $O(M_0/\lambda)$ integers have
$\Omega(n)\le10000.5\lambda$, at least $9997.5\lambda$ distinct bin
primes and at least $0.9995\lambda$ distinct primes in each bin.
The number of sets tested is fixed. Lemma~\ref{pa:tail} removes the
exceptional integers from either coordinate at total cost $o(N)$ pairs.

\paragraph{Products.}
On the remaining pairs $\Omega(w)\le20001\lambda$. The number of
selected products with a repeated prime from the bins is at most
\[
 O_C\left(N e^{-e^\lambda}\sum_{\text{bins}}\frac1p
       + N^{1-\delta}\exp(e^{9999\lambda})\right)
\]
by counting multiples of each $p^2$. Even after multiplication by the
upper bound $\exp(20001\lambda)$ on the number of divisors this is
$o(N)$. For squarefree $m$ the two coordinate counts add, so $m$ has
at least $19995\lambda$ prime factors, which gives all three claims.
We keep products passing the total, union, individual and squarefree
tests, independently of the particular factorization that gave them.

For a fixed retained $m$, apply the upper sieve of
Lemma~\ref{pa:tail} to the quotient $w/m$ with the union of the
bins. Here $\sigma=9998\lambda+O(1)$,
$W=e^{9999\lambda}$ and $j_0=2\lfloor10J\rfloor$.
The number of \emph{distinct} eligible $w\le C^2N^2$ is
\[
 \ll (N/m)e^{-9998\lambda}=(N/m)L^{-1+2h}.
\]
In fact $\log m\le20001\lambda W$ and $\lambda W=o(L)$, so the
sieve error $O_C(N^{1-\delta}e^{j_0W})$ is absorbed uniformly.
The identity $d\mid w/m$ if and only if $md\mid w$ remains valid
for primes already present in $m$.

The following comparison is the reason that one can use this last
estimate without knowing where the complementary factors lie.
For $S_T(x,y)=(Tx,y/T)$ and $f(x,y)=F(\log x)G(xy)$ the second factor
is unchanged. Write $b=\log T$ and define
\begin{align*}
 \nu_m&=2^{-\omega(m)}\sum_{d\mid m}\delta_{\log d-\frac12\log m},
 \\
 Z(m)&=\sup_z\left|\int\big(F(z+y+b)-F(z+y)\big)\,d\nu_m(y)\right|.
\end{align*}
Here $F$ is smooth with compact support, $G$ continuous with compact
support in $(0,\infty)$, and $\omega$ counts distinct primes.
For each $e\mid r$ the divisors $u=ed$ select the shift
$z=\log(e/N)+\frac12\log m$. Once the product is retained, every
factorization is included, with the two test functions imposing their
own supports. The normalized absolute discrepancy is consequently
\begin{equation}\label{pa:cost}
 \ll o(1)+L^{-1+2h+6h\log2}
             \sum_m\frac{2^{\omega(m)}}m Z(m),
\end{equation}
where the sum has the stated bin and squarefreeness restrictions.
A bound at one preassigned shift would not suffice.

\subsection{Lemma 6 and the sixteenth moment}

Write $S_j=\sum_{p\text{ in bin }j}1/p=hJ+O(1)$. Draw $n_j$ primes
independently in each bin, with replacement and probabilities $1/(pS_j)$.
Use one convolution factor $(\delta_{-\log p/2}+\delta_{\log p/2})/2$
per draw, defining $Z$ by the same supremum. At a fixed count vector,
the sum in \eqref{pa:cost} equals
\[
 \prod_j\frac{(2S_j)^{n_j}}{n_j!}\,
   \mathbb E[Z\mathbf{1}_{\{\text{no repetition}\}}].
\]
This follows by counting orderings. Positivity allows the indicator
to be dropped, and the prefactors sum to at most
$\exp(2\sum_j S_j)\ll L^2$. No independence assumption about the
selected integers entered the argument.

\begin{lemma}[Smoothing after sampling]\label{pa:random}
Put $\lambda=hJ$ and $Q=e^\lambda$. For each choice of counts
$n_j\ge1.999\lambda$, the sampling law just described satisfies
\[
 \mathbb E Z\ll_{F,b} Q^{-10080}=L^{-1.008}.
\]
Consequently the sum in \eqref{pa:cost} is $O_{F,b}(L^{0.992})$.
\end{lemma}

\begin{proof}
We give the finite frequency argument used in the Lean proof. It applies
also to complex $F$. The revised source instead integrates a continuous
moment and its derivative, and uses a zeta function argument for the
prime sum.

\paragraph{The arithmetic input.}
For $U=Q^j$, $V=Q^{j+1}$ write
$M(t)=\sum_{t\le\log p<V}p^{-1}$. For $U\le t\le V$ we use
\[
 |M(t)-(\log V-\log t)|\le 2/t^2.
\]
Indeed Theorem 6.10 of P.~Dusart,
\href{https://arxiv.org/abs/1002.0442}{\emph{Estimates of some functions
over primes without R.H.}}, gives an error at most $1/t^2$ in the
reciprocal-prime formula up to $e^t$, for $t\ge20$. A left limit gives
the strict upper endpoint needed when subtracting two such formulas.
This strict-endpoint consequence is the external estimate in
\leanref{BeyondBox/Pairs/PrimeBins}{44}{PrimeBins.Mertens}.

If $|z|U\ge1$ and $|z|\le16U$, partial summation with $f(t)=\cos(zt)$
gives
\[
 \sum_{U\le\log p<V}\frac{\cos(z\log p)}p
 = M(U) f(U)+\int_U^V M(t) f'(t)\,dt.
\]
An approximate primitive of the integrand is
\[
 A(t)=(\log V-\log t)f(t)+\frac{\sin(zt)}{zt}.
\]
Differentiating shows
$|M(t)f'(t)-A'(t)|\le (2|z|+1/|z|)/t^2$.
The integral of this majorant is at most $33$. The logarithmic term
at $U$ cancels up to $2/U^2$, and the two sine quotients contribute
at most $2$ in total. Thus the sum is bounded by $37$. After division
by $S_j=\lambda+O(1)$ this gives at most $10^{-9}$ in absolute value
for all sufficiently large $N$, uniformly in the bins and these $z$.

\paragraph{A mesh chosen after the shifts.}
Let $H(x)=F(x+b)-F(x)$, and write
$H(x)=\int_\R W(t)e^{itx}\,dt$ by Fourier inversion.
The Fourier transform of $F$ is rapidly decreasing, and the difference
contributes the multiplier $e^{ibt}-1$. Thus $|W(t)|\le C|t|$ and
$|W(t)|\le C|t|^{-10081}$ for $|t|\ge1$. Truncate at $|t|=Q$.
For any finite set of evaluation points there is a common symmetric
Riemann sum
\[
 H(x)=\sum_{1\le |k|\le PQ} c_k e^{ikx/P} + O_{F,b}(Q^{-10080}),
 \qquad c_k=P^{-1}W(k/P), \qquad |c_k|\le C|k|/P^2 .
\]
Here $P=n/Q$ for an arbitrarily large integer $n$ chosen so the mesh
error is at most $C Q^{-10080}$. Require $P\ge Q^{10000}$.
For each ordered sample $w$ choose an arbitrary shift $x_w$.
There are finitely many samples and finitely many binary choices in
each. Apply this approximation simultaneously to all their evaluation
points. The bound below is independent of $P$ and the chosen shifts.

Averaging the binary choices multiplies the coefficient at $k$ by
\[
 \Phi_w(k)=\prod_{p\ {\rm drawn}}\cos\!\left(k\log p/(2P)\right)
\]
with one factor per occurrence. Frequencies $|k|\le P Q^{-10000}$
contribute $O(CQ^{-20000})$ by the coefficient bound alone.
Partition the remaining nonzero integers into $10001$ bands
\[
 R/Q<|k|\le R,\qquad R=P Q^{1-a},\qquad 0\le a\le10000 .
\]

\paragraph{Group the eighth power before squaring.}
For one band let $g_w(y)=\sum_k c_k\Phi_w(k)e^{iky}$.
The eighth power has at most $20R$ distinct frequencies. If its
coefficient at $r$ is $d_r(w)$, Cauchy--Schwarz gives, for every $y$,
\[
 |g_w(y)|^{16}\le 20R\sum_r |d_r(w)|^2 .
\]
Expand the square and pair the two ordered octuples with equal sum.
Negate the second octuple to get a unique signed tuple
$\mathbf k=(k_1,\ldots,k_{16})$ with $\sum_i k_i=0$.
Each $\Phi_w$ is even. Take expectation before taking absolute values
of the expanded terms. Independence of different draws gives
\begin{align*}
 \mathbb E |g_w(x_w/P)|^{16}
 &\le 20R (CR/P^2)^{16}
   \sum_{\mathbf k}\prod_j |A_j(\mathbf k)|^{n_j},\\
 A_j(\mathbf k)&=\frac1{S_j}\sum_{p\ {\rm in\ bin}\ j}\frac1p
                 \prod_{i=1}^{16}\cos\!\left(\frac{k_i\log p}{2P}\right).
\end{align*}
In particular a single $p$ occurs in all sixteen cosines inside
$A_j$. Conjugation of the coefficients is allowed.

\paragraph{Counting sign patterns.}
Use the $\ell=\max(9997-a,0)$ active bins $j=a+2+i$,
$0\le i<\ell$. For each let
\[
 \mathcal S_i=\{\epsilon\in\{-1,1\}^{16}:
                 |\epsilon\cdot\mathbf k|\le 2P Q^{1-j}\},
 \qquad d_i=\dim\operatorname{span}_{\R}\mathcal S_i.
\]
The tolerance is $2R Q^{-2-i}<R/Q$. The all-ones vector occurs
in every set. Upon expanding the product of cosines, the prime estimate
applies to all signs outside $\mathcal S_i$ with
$z=\epsilon\cdot\mathbf k/(2P)$ since $|z|Q^j>Q$ and $|z|\le 8Q$.
This gives
\[
 |A_j|\le \#\mathcal S_i/65536 +10^{-9},\qquad
 \#\mathcal S_i\le \min(2^{d_i},12870).
\]
The dimension bound follows by projecting onto independent coordinates.
Flip the signs of negative frequencies so the weights are positive.
The sets of plus coordinates then form an antichain, since strict
inclusion changes the signed sum by more than twice the tolerance.
Sperner's theorem gives $\binom{16}8=12870$.
For $d_i\le13$ the negative logarithm of the upper bound on $|A_j|$
is at least $0.693(16-d_i)-0.0001$. For $d_i\ge14$ it is at least
$1.58$. In either case the bound for the power is
\[
 |A_j|^{n_j}\le Q^{d_i-1-16.15}.
\]

Fix the entire nested pattern of sets. Among tuples in the pattern
there are at most
\[
 (5R)^{15}\prod_{i=0}^{\ell-1} Q^{-(d_i-1)}
\]
possibilities. To see this, begin with the all-ones row whose value is
zero. Extend to a basis of the smallest span, then through the spans
in order of increasing tolerance, and finally to the whole dual space
by coordinate rows. A new sign row at level $i$ takes at most
$5R Q^{-(i+1)}$ integer values, since $R Q^{-(i+1)}\ge1$.
A final coordinate row takes at most $5R$ values. The independent
measurements determine the tuple. Each of the $d_i-1$ extra dimensions
present at level $i$ has been charged for at least this level of
shrinkage. Multiplying the counts gives the displayed bound.

The number of patterns depends only on the fixed number of bins.
The powers of $Q$ involving $d_i-1$ cancel. Bounding the inactive
averages by one, we obtain
\[
 \mathbb E |g_w(x_w/P)|^{16}
 \ll_{F,b} (R/P)^{32} Q^{-16.15\ell}
 \le C_{F,b}' Q^{-16\cdot10080}.
\]
For the last inequality use $\ell+a\ge9997$ and $a\ge0$.
Take the sixteenth root and sum the fixed number of bands. Each
$x_w$ may be chosen within any prescribed error of attaining the
supremum for $w$, so the same bound holds for $\mathbb E Z$.
The ordered-list comparison gives the assertion for squarefree
products. For an arbitrary subset of products it suffices to use the
injection of its ordered lists into the full sample space. This is
the version proved in \leanref{BeyondBox/Pairs/B03}{47}{PrimeBins.divisor_smoothing}.
\end{proof}

The exponent on $L$ in the comparison term of \eqref{pa:cost} is
\[
-1+2h+6h\log2+2-1.008=-0.007384\ldots .
\]

The Lean proof uses the weaker exponent $-0.0072$, sufficient here.
There is a useful strengthening in a different direction. For any
fixed $D>0$, compactly supported smooth $F$ and real $t$,
\begin{equation}\label{pa:absolute}
 \frac1N\sum_{\substack{w\le DN^2\\ B(w)=1}}
 \left|\sum_{d\mid w}\big(F(\log(d/N)+t)-F(\log(d/N))\big)\right|=o(1).
\end{equation}
Indeed in the estimate above the product weight may be arbitrary of
modulus at most one on this range. For each $w$ multiply the inner
sum $z$ by $|z|/z$ if $z\ne0$, and by zero otherwise. Both shifted
and unshifted nonzero summands force $d/N$ to stay in a fixed
compact interval in $(0,\infty)$, so the other factor is also
$O_{D,F,t}(N)$. This justifies using the exceptional pair estimate.
The power saving applies to the retained comparison term only.

\subsection{From smooth cutoffs to rectangles}

Here is a direct use of \eqref{pa:absolute} that avoids any
assumption about the distribution of points on a rectangle edge.
Let $M(A,B)$ be the normalized mass of $(0,e^A]\times(0,e^B]$.
For fixed $w$, write $z=\log(d/N)$ and $s_w=\log(w/N^2)-B$.
The test on divisors is exactly $s_w\le z\le A$.

Fix $\rho>0$, $P\le A$ and $t\in\R$. Choose a finite family of
smooth functions with values in $[0,1]$ such that for every
$P\le s\le A$ one equals one on $[s,A]$ and vanishes outside
$[s-\rho,A+\rho]$. To see this, cover $[P,A]$ by finitely many
balls of radius $\rho/4$ with centers $x$ in that interval.
About $(x+A)/2$ use a smooth bump with inner and outer radii
$(A-x)/2+\rho/4$ and $(A-x)/2+\rho/2$.
For $w\le e^{A+B}N^2$ use $s=\max(P,s_w)$ and take the corresponding
function. The sum of absolute errors over the entire finite family
in \eqref{pa:absolute} is still $o(1)$. Since the choice can thus
depend on $w$, the two support inclusions give
\[
 M(A,B)\le M(P,B)+M(A+\rho-t,B+\rho+t)+o(1).
\]
Apply this once with $P=-2k,t=2k$, and once starting at
$(A-\rho-2k,B-\rho+2k)$ with $P=-4k,t=-2k$.
For each fixed $k$ take the limit bounds as $N\to\infty$.
The long-rectangle estimate makes both thin strips negligible as
$k\to\infty$, and bounds the lower and upper limits of $M(A,B)$
between $ce^{A+B-2\rho}$ and $ce^{A+B+2\rho}$. Let $\rho$ decrease
to zero. The order of these choices is essential.
The formal statement for anchored rectangles is \leanref{BeyondBox/Dilation/Anchored}{52}{Dilation.rational}.

\subsection{General domains, endpoints and the two conjectures}

By inclusion-exclusion the same limit holds on every bounded
half-open rectangle and therefore on every finite signed combination
of their indicators. We use the elementary definition of Jordan
content in the open quadrant. The set lies in $(0,C]^2$, and for
each $\varepsilon>0$ its indicator can be bracketed on the entire
quadrant by rectangular step functions with integrals above
$\operatorname{area}(D)-\varepsilon$ and below
$\operatorname{area}(D)+\varepsilon$, respectively.
One may take the steps as signed sums of anchored rectangles.
Indeed take inner and outer grid approximants and use the four-corner
identity on each grid cell. For the usual boundary formulation of
Jordan measurability the total area of cells touching the boundary
tends to zero. To see this, enclose the compact null boundary in an
open set of arbitrarily small area and take the mesh below the
distance from the boundary to its complement, divided by two.
The axes carry no points in the count. Positivity and the two
bounds on integrals now give the asserted limit.

For either endpoint convention one can replace the arc $[u,u+c/N)$
by the two half-open arcs with initial points $u\pm\eta/N$ and
lengths $(c\mp2\eta)/N$, with $0<2\eta<c$.
The inclusion still holds between the perturbed tests and the
original one if the phase changes by at most $\eta/(2N)$.
Taking $\eta$ arbitrarily small proves uniformity also for these
conventions. This proves Theorem~\ref{pa:rp}.

For Truelsen's
\href{https://arxiv.org/abs/0908.4389}{Conjecture~2.2}, put
$\delta=(1-\lambda)/(2+\lambda)$. Its lower and upper exponents
are exactly $1+\delta$ and $2-\delta$. For $N>2\zeta$ the interval
$|r|\le\zeta q/N$ contains at most one representative of any given
residue. The number of positive factorizations of $w$ in the
rectangle of sides $bN,N$ is $\tau_{bN,N}(w)$. The count for the
closed centered arc is therefore exactly
\[
 \sum_{|r|\le\zeta q/N}\ \sum_{aw\equiv r\bmod q}\tau_{bN,N}(w).
\]
Its ratio to $2\zeta bN$ tends to one, uniformly in the stated
window. The type condition on $a/q$ is unnecessary. This does not
address Conjecture~1.2 in its full range.

For the triangle in Corollary~\ref{pa:hb}, divide $0<x\le1$ into
$m$ strips $(i/m,(i+1)/m]$. On a strip the admissible vertical
interval $(x,2-x]$ contains the interval at its right endpoint and
lies inside the interval at its left endpoint. The inner and outer
areas are $1-1/m$ and $1+1/m$. Scaling one or both coordinates
scales these areas by the reciprocal product, including for the
preimages used in the parity count. In the centered case at $s=0$,
irrationality excludes every pair. This is the normalization of
\href{https://arxiv.org/abs/0904.0714}{Heath-Brown's Conjecture~1}.

\paragraph{What is checked.}
The Lean statements \leanref{BeyondBox/Limit/Jordan}{72}{Limit.product}, \leanref{BeyondBox/Limit/Truelsen}{67}{Limit.Restricted.truelsen},
\leanref{BeyondBox/Limit/Quadratic}{37}{Limit.quadratic}, \leanref{BeyondBox/Limit/HeathBrown}{67}{Limit.below_three} and
\leanref{BeyondBox/Limit/Conjecture}{57}{Limit.conjecture_one} use the two published estimates specified
in the proofs of Lemmas~\ref{pa:tail} and~\ref{pa:random}. The last
statement uses the approximation inequality of Heath-Brown's
equation~(1) directly. For the exponent formulation the supremum
is taken in the extended reals. In the definition using all denominators,
reduction can only improve an inequality with positive exponent.
For irrational $\alpha$ the reduced denominators of any infinite
sequence of increasingly accurate approximants are unbounded.
Thus the definition agrees with the one using reduced fractions.

The source sequence comprises \src{Quadratic_Pair_Correlation},
\src{Pair_Correlation_Audit} and \src{Quadratic_Pair_Correlation_Revised}.
The second records the internal review. The proofs of the row bound,
the Fourier comparison and the cutoff argument above describe the
route used in the formal development. The links between the two
explicit inputs and their published sources, and the identification of
the formal statements with the named conjectures, remain matters
for mathematical review.

\section{Two boundaries of the pair theorem}

\subsection{The arithmetic criterion at exponent three}

For the convergents $p_n/q_n$ of $\alpha$ write
\[
 g(q)=\sum_{d\mid q}\frac{\varphi(d)}d
     =\prod_{p^a\parallel q}(1+a(1-1/p)),\qquad
 L_n=g(q_n)^3\frac{q_{n+1}}{q_n^2}.
\]
The identity $\sum_{u=1}^q(u,q)=qg(q)$ counts the solutions of
$q\mid uv$ in a complete square. This multiplicity detects an
obstruction invisible to the irrationality exponent alone.

\begin{theorem}[Criterion for quadratic pairs]\label{pa:criterion}
For every irrational $\alpha$ the following conditions are equivalent.
\begin{enumerate}
\item $L_n\to0$.
\item For every fixed $c>0$, $C_N(\alpha,I)/N\to c/2$ uniformly in
the position of the arc of length $c/N$ and the choices at its endpoints.
\item For every fixed $s>0$ the normalized count $R(N,s)$ with
$\|\alpha(n^2-m^2)\|\le s/N$ tends to $s$.
\end{enumerate}
If $\limsup L_n=\infty$ then $\limsup_N R(N,s)=\infty$ for every $s>0$.
\end{theorem}

\paragraph{The rational form of the criterion.}
For $r=a/q$ reduced write $H(r)=q^3|\alpha-r|$.
We use the equivalent condition
\begin{equation}\label{pa:regular}
  H(r)/g(q)^3\longrightarrow\infty\qquad (q\to\infty).
\end{equation}
Indeed, for successive convergents $a/q,b/q'$ the determinant
has absolute value one and
$\alpha=(b+\theta a)/(q'+\theta q)$ with $0<\theta<1$.
Thus $q^2/(2q')\le H(a/q)\le q^2/q'$.
Conversely $g(q)\le\tau(q)=q^{o(1)}$, so a violation
$H(r)\le K g(q)^3$ at large $q$ forces
$|\alpha-r|<1/(2q^2)$. Legendre's theorem makes $r$ a convergent.
This proves the equivalence. Condition~\eqref{pa:regular} passes to
$k\alpha$ for each positive integer $k$. The denominator of $r/k$
is a multiple of $q$ at most $kq$, so $g$ can only increase and
$H_\alpha(r/k)\le k^2H_{k\alpha}(r)$.

\paragraph{Necessity.}
Assume the centered limits. First $H(r)\to\infty$. Otherwise fix
$K\ge1$ with $H(r)\le K$ along an unbounded sequence of denominators.
Choose $t>0$ with $32t^2K\le1$, and take $N=\lceil tq\rceil\le2tq$.
Then $N^3|\alpha-r|\le t/4$. A difference counted at radius $t/2$
has rational phase within $3t/(4N)$ of an integer. Since
$3tq/(4N)<1$, the rational phase is integral. The difference is
already counted at radius $t/4$. The two limiting values cannot agree.

For fixed $t>0$ put $g=g(q)$, $M=\lceil tq/g\rceil$ and $N=3M$.
For large $q$ we claim
\begin{equation}\label{pa:fold}
 216t^3 H(r)\le s g^3,\quad
 4\#\{d\mid q:d\le g/t\}\le g
 \quad\Longrightarrow\quad R(N,s)\ge t/48 .
\end{equation}
The divisors $d\le M$ with $q/d\le M$ carry at least $g/2$
of the weight $\varphi(d)/d$, since each excluded end costs at
most the small-divisor count. On a row $u\le M$ where such
a divisor divides $u$, we have $q/(q,u)\le M$. There are at least
$M(q,u)/(2q)$ allowed $v\le M$. Using
$(q,u)=\sum_{d\mid(q,u)}\varphi(d)$ and
$\lfloor M/d\rfloor\ge M/(2d)$ on the retained divisors gives at
least $M^2g/(8q)$ solutions. At least half have $u\le v$.
The injection $(u,v)\mapsto(2v-u,2v+u)$ keeps the diagonal and
gives difference of squares $8uv$. As $N\le6tq/g$, the first
inequality of~\eqref{pa:fold} gives $N^3|\alpha-r|\le s$.
Dividing by $N$ proves the claim.

The second inequality of~\eqref{pa:fold} holds for $t\ge4$ or,
for fixed $t$, as soon as $g$ is large enough. Indeed
\[
 \#\{d\mid q:d\le g/t\}\le(g/t)^{1/2}D(q),\qquad
 D(q)=\sum_{d\mid q}d^{-1/2},\qquad
 D(q)^4\le256^{121}g(q).
\]
For the last inequality multiply over prime powers.
At a prime $p\ge121$ the geometric series is at most $11/10$,
whose fourth power is below $3/2\le g(p)$. Each smaller prime
costs at most $4^4$. Now if $H(r)\le K g^3$ infinitely often,
we must have $g\to\infty$ there. Take $s=t/96$ and choose
$t>0$ so small that $216t^3K\le s$. This contradicts the
centered limit by~\eqref{pa:fold}. For the assertion about infinite
upper limits, take any $t\ge4$ and use convergents with
$L_n>216t^3/s$. Both conclusions are independent of analytic estimates.

\paragraph{Sufficiency and the drift.}
Assume~\eqref{pa:regular}, fix $A,B,c>0$ and put $N=Z^{200}$.
We count positive products $uv$ in a rectangle of sides
$X=AN$, $Y=BN$, with $\alpha uv$ in an arc of length $c/N$.
Choose $a/q$ reduced with $q\le Z^{399}$ and
$|q\alpha-a|\le Z^{-399}$. The denominators must tend to infinity.
Eventually $1<H(a/q)=q^2|q\alpha-a|$, whence $q\ge Z^{199}$.
If $q\ge Z^{202}$ Theorem~\ref{pa:rp} applies with
$\delta=1/200$ and the phase error is at most $AB/(NZ)$.
This leaves
\[
 Z^{199}\le q\le Z^{202},\quad D=q/N,\quad
 T=|q\alpha-a|XY\le ABZ,\quad D^2T=ABH(a/q).
\]
Reflect the arc and negate $\alpha,a$ if necessary so $q\alpha-a>0$.
After multiplication by $q$ the test uses an integer $h$ with
\[
 auv\equiv h\pmod q,\qquad h+T(u/X)(v/Y)\in I .
\]
Here $I$ is a real interval of length $cD$. Split both sides
into $J=\lceil Z^{10}\rceil$ equal parts and replace the factors
$u/X,v/Y$ by $i/J,j/J$ at the upper corner of their half-open cell.
The displacement is in $[0,2T/J]$. For fixed $0<\delta\le c/4$
this is smaller than $\delta D$ eventually. Thus the true count
lies between the counts using the corners, half-open intervals
with initial points shifted by $\pm\delta D$ and lengths
$(c\mp2\delta)D$. In either count write the interval as $[t,t+L)$,
$L=bD$, $c/2\le b\le2c$.
Each point has at most one $h$ since $L\le q$. All labels lie
in $[t-T,t+L)$ of length at most $Z^3$ for sufficiently large $Z$.

\paragraph{The comparison density.}
For $d_u=(q,u)$ write
\[
 G(h)=\sum_{u=1}^q \frac{d_u}{q}\mathbf{1}_{d_u\mid h}.
\]
The complete count is $qG(h)$ by B\'ezout's identity, as the row is
empty or one class of period $q/d_u$. Also
$\sum_{u\le U}d_u/q\le Ug(q)/q$, with equality at $U=q$.
For $(q,h)\le Z^{110}$ and any half-open subrectangle $E$ we use
\begin{equation}\label{pa:each}
 \left|\#\{(u,v)\in E:auv\equiv h\bmod q\}
      -\frac{|E|}{q}G(h)\right|\le 8C^2Z^{161},
\end{equation}
where $C\ge\max(1,A,B,AB)$ and $|E|$ denotes area.

For modulus $m\le Z^{202}$ and a unit right side, the error from
density $\varphi(m)/m^2$ on intervals of length at most $m$
is at most $Z\sqrt m$ for sufficiently large $Z$, by
\href{https://arxiv.org/abs/1103.2879}{Shparlinski, \emph{Modular
hyperbolas}, Theorem~13, equation~(10)}. In fact one may use
$O(m^{1/2+1/404})$, absorb the implied constant and the bounded
moduli into the remaining factor $Z^{1/2}$, and cover rounding
of both lengths at a cost at most three. The coefficient of the
product can be absorbed by a unit, or if it is a nonunit the
count and density are zero. Cutting into intervals of length
at most $m$ gives an extra factor $(1+U/m)(1+V/m)$ for upper
endpoints $U,V$.

Put $d=(h,q)$, $m=q/d$. Each solution has $d\mid uv$.
Group by $j=(u,d)$, so $d/j\mid v$. Expand
$\mathbf{1}_{(u/j,d/j)=1}$ by M\"obius inversion. The term for
$e\mid d/j$ counts, with coefficient $\mu(e)$,
\[
 u=je u',\qquad v=(d/j)v',\qquad
 ae u'v'\equiv h/d\bmod m .
\]
This also works at $h=0$. Eliminate the common density by subtracting
$|E|/q^2$ times the corresponding count on $(0,q]^2$.
For $E$ the two extra factors are bounded by $2CZ(d/j),2CZj$.
For the full square the same bounds hold after incorporating the
two side lengths of $E$ divided by $q$. Thus the error per term is
at most $8C^2Z^3d\sqrt m\le8C^2Z^{159}$, since
$d\sqrt m=\sqrt{dq}$. There are at most $\tau(q)^2\le Z^2$
terms eventually. This proves~\eqref{pa:each}.
Summing over $J^2$ cells and at most $2Z^3$ labels costs at most
$64C^2Z^{184}$.

\paragraph{The exceptional label.}
There is at most one $h$ with $(q,h)>Z^{110}$ in this interval.
Two such divisors of $q$ would have common divisor greater than
$Z^{18}$ since their least common multiple divides $q$.
This common divisor would divide the difference of the labels.

Fix any $\rho>0$ and put $z=\rho D/g(q)$. Eventually
$2c g(q)^3\le\rho^3D^2T$ by~\eqref{pa:regular}.
Hence either $z\ge1$ or $L\le Tz^2$.
A selected cell for $h$ lies in the band
$t-h-L\le T(u/X)(v/Y)\le t-h+L$.
At $u>Xz$ the length available for $v$ is at most $2Yz$.
For an exceptional label either $d_u>Z^{55}$ or $d_v>Z^{55}$,
since $(q,h)$ divides $d_ud_v$. There are at most
$X\tau(q)/Z^{55}\le X/Z^{54}$ rows in the first set.
Counting in one class per row, the part besides this rounding
error is bounded by
\[
 Y\sum_{u\le Xz}\frac{d_u}q+2Yz\sum_{u\le X}\frac{d_u}q
 \le 3XYzg(q)/q .
\]
Use both orientations. The corresponding comparison count is at
most $(XY/q)g(q)(1/J+3z)$, by the same split on the grid.

\paragraph{Mean over the complete grid.}
Let $M_h$ be the number of grid corners with $h+Tij/J^2\in[t,t+L)$,
$1\le i,j\le J$. We show
\[
 \left|\frac1{J^2}\sum_hG(h)M_h-L\right|
 \le g(q)\left(2z+\frac{1+T}{J}\right).
\]
For $d=d_u$ and $\lambda=Ti/J^2$, the sum on row $i$ uses
$\Phi_d(t-\lambda j,L)$, where
$\Phi_d(s,L)=\lceil(s+L)/d\rceil-\lceil s/d\rceil$.
The difference from $L/d$ is at most one. For width $\lambda$,
the sum over $j$ telescopes to $\Phi_d(t-J\lambda,J\lambda)$.
Consequently for width $k\lambda$ the row error is at most $k$
by additivity. Bracket $L$ using $k=\lfloor L/\lambda\rfloor$
and $k+1$. For $i>Jz$, $L\le Jz\lambda$ and the row error
is at most $Jz+1+T$, since $J\lambda/d\le T$.
For $i\le Jz$ use the direct bound $J$.
Average with weights $d_u/q$, whose sum is $g(q)$ and whose
weighted main term sums to $L$.

Combining these estimates, the count using the corners divided by
$N$ differs from $bAB$ by at most
\[
 11AB\rho + \bigl(64C^2+2C+AB(2+C)\bigr)Z^{-7}.
\]
Here $g(q)\le Z$ and $D^{-1}\le Z$.
The true count has an additional error at most $2\delta AB$.
Let $\delta$ and $\rho$ tend to zero. This proves the product law
uniformly in the arc location. The same argument applies to every
positive integer multiple of $\alpha$ by~\eqref{pa:regular}.
The Jordan approximation and equal-parity calculation above now
give the moving-arc law, and its centered specialization completes
the proof of Theorem~\ref{pa:criterion}.

The source is \src{Quadratic_Endpoint}. In Lean the main statements
are \leanref{BeyondBox/Endpoint/Criterion}{53}{Endpoint.criterion}, \leanref{BeyondBox/Endpoint/Obstruction}{62}{Endpoint.divergence} and
\leanref{BeyondBox/Endpoint/Criterion}{59}{Endpoint.product_law}. The proof uses the two analytic inputs
of Theorem~\ref{pa:rp} and the unit estimate just stated.
The general residue reduction and the finite grid argument are
proved in \href{https://github.com/pissedmf/box-congruences-and-reciprocal-moments/tree/b843a3fbdd6b892d894d463fef1b7af3d9ab2db4/box-congruences-and-moments/lean/BeyondBox/Hyperbola}{\src{Hyperbola}} and \href{https://github.com/pissedmf/box-congruences-and-reciprocal-moments/tree/b843a3fbdd6b892d894d463fef1b7af3d9ab2db4/box-congruences-and-moments/lean/BeyondBox/Drift}{\src{Drift}}.

\paragraph{Two examples of exponent three.}
Both examples satisfy
$r^2\|r\alpha\|\to\infty$ over all positive integer denominators.
One has the uniform pair law. In the other, $R(N,s)$ has infinite
upper limit for every $s>0$. We give explicit constructions with
a small change of digits from \src{Quadratic_Endpoint}.

Begin with $(p_{-1},q_{-1})=(1,0)$ and $(p_0,q_0)=(0,1)$, and put
\[
 (p_{n+1},q_{n+1})=a_n(p_n,q_n)+(p_{n-1},q_{n-1}),
 \qquad a_n\ge4 .
\]
The determinants have absolute value one, so the fractions are
reduced. As $q_n\ge4^n$ and consecutive fractions differ by
$1/(q_n q_{n+1})$ in absolute value, they have a limit $\alpha$ with
\[
 |\alpha-p_n/q_n|\le2/(q_n q_{n+1}).
\]
Suppose $q_n^2/q_{n+1}\to\infty$. Given $r\ge1$, take $n$ with
$q_n\le4r<q_{n+1}$. For every integer $b$, $b/r$ differs from
$p_{n+1}/q_{n+1}$, so
\[
 r^3|\alpha-b/r|\ge r^2/(2q_{n+1})
                   \ge q_n^2/(32q_{n+1}).
\]
Here we used $q_{n+2}\ge4q_{n+1}$.
Thus $r^2\|r\alpha\|\to\infty$, forcing irrationality and
$\mu(\alpha)\le3$. If $b/r\ne p_n/q_n$, spacing from this latter
fraction improves the lower bound to $r^2/(2q_n)\ge r/8$.

At a prescribed jump take
$a_n=4+\lfloor q_n/((n+1)W_n)\rfloor$, $1\le W_n\le g(q_n)^3$.
Then
\[
 \frac{q_n^2}{(n+1)W_n}\le q_{n+1}
 \le 5q_n+\frac{q_n^2}{(n+1)W_n}.
\]
The factor $(n+1)g(q_n)^3$ is at most $q_n^\varepsilon$
eventually for each $\varepsilon>0$. Thus infinitely many jumps
give $\mu(\alpha)\ge3$, and $q_n^2/q_{n+1}$ tends to infinity
along the jumps.

For the first number use a jump at every step with $W_n=g(q_n)^3$.
Then $g(q_n)^3q_{n+1}/q_n^2\to0$.
The two spacing bounds, distinguishing equality with $p_n/q_n$
in reduced form, give~\eqref{pa:regular}.

For the second number start each even step with $q_n$ odd and
choose $4\le a_n<4+2^{n+1}$ such that $2^{n+1}\mid q_{n+1}$,
using invertibility of $q_n$ modulo $2^{n+1}$. This step has
$q_{n+1}\le7\cdot 2^n q_n$, so again $q_n^2/q_{n+1}\to\infty$.
At every odd step take a jump with $W_n=1$. The next denominator
is odd, and at these jumps $g(q_n)\ge 1+n/2$. Consequently
$g(q_n)^3q_{n+1}/q_n^2$ is unbounded. The approximation upper
bound and~\eqref{pa:fold} give the asserted divergence directly.
In Lean \leanref{BeyondBox/Examples/Boundary}{53}{Examples.passing} and \leanref{BeyondBox/Examples/Boundary}{45}{Examples.failing} construct
both numbers without the analytic inputs. The conclusion
\leanref{BeyondBox/Examples/Boundary}{59}{Examples.two} uses the inputs for the first pair law.

\subsection{Thinning the arc}\label{pa:thinning}

Here we develop the argument of \src{Thinner_Quadratic_Windows}.
Put $J=\log\log N$. In addition to the two mean estimates used for
Theorem~\ref{pa:rp} we use the ordinary integer form of Shiu's bound.
For $0\le f\le\tau$, $f(1)=1$, submultiplicative on coprime factors,
uniformly for $Y\ge2$ and $a\in\{1,2\}$, it reads
\begin{equation}\label{pa:shiu}
 \sum_{n\le Y}f(n)\ll Y(\log Y)^{a-1}
    \exp\left(\sum_{p\le Y}\frac{f(p)-a}p\right).
\end{equation}
For the uniformity see Nair and Tenenbaum,
\href{https://tenenb.perso.math.cnrs.fr/PPP/ShortSums.pdf}
{\emph{Short sums of certain arithmetic functions}}, introduction,
(a)--(c). The divisor bound and $\tau(p^j)\le2^j$ supply common growth
constants. Sum the interval bound at modulus one over dyadic intervals
above $\sqrt Y$, majorizing the nonnegative prime sum by its value at $Y$.
The remaining $O(\sqrt Y\log Y)$ is absorbed by $Y/\log Y$.
Mertens' formula gives the two normalizations. In Lean this specialization
is the additional input \leanref{BeyondBox/Thin/Shiu}{50}{Thin.Shiu}. In the estimate on siftable
sequences the weight is still the single function $\tau$.

\begin{theorem}\label{pa:thin}
For fixed $0<\rho<1/2$, replace the arc length by $c/(NH)$ and
normalization by $H/N$, uniformly for $1\le H\le(\log N)^{1/2-\rho}$.
The limits in Theorem~\ref{pa:rp} and the quadratic pair law for
irrationality exponent below three are unchanged. In particular for
each $s>0$, eventually for every such $H$ there are $1\le i<j\le N$ and
$z\in\mathbb Z$ with $|\alpha(j^2-i^2)-z|<s/(NH)$.
\end{theorem}

\begin{proof}
Choose $0<\lambda\le\min(\rho,\delta)/128$, decreasing the rational
window exponent $\delta$ when necessary. Write
\[
 U=100J/\lambda,\qquad V=\exp((1-4\lambda)J).
\]
We allow $H\le\exp((1/2-8\lambda)J)$. Eligibility means
$U\le\log p<V$.

\paragraph{A sharper row estimate.}
With the notation of Lemma~\ref{pa:tail}, now $\Delta=c/(NH)$,
the hypotheses $AB\le C^2N^2$ and either $A+B\le2CN e^J$ or
$k\ge(1+2\lambda)J$ give
\begin{equation}\label{pa:thinrows}
 \sum_{u\in S}R_u\le8e^k|S|+
 O_{C,\delta,\lambda}\big(J^2(N/H)e^{-\lambda k}\big).
\end{equation}
To see this, make the same groups with $D=EF$ and sides $A',B'$.
The primitive triples now have error at most $G=C/(HND)$.
We need $O(J^2 N/(HD^{1+\lambda}))$ triples in a group.
For $\log D\le(1+2\lambda)J$ the side sum condition applies
(at equality one may use the next case). The elementary bound
$4A'B'G+6\min(A',B')$ suffices when the shorter side is at most
$N e^{-8J}$. Otherwise apply the primitive prime transfer, with two
changes. Use the \emph{least} eligible prime of the product. In the
interval $U+i\le\log p<U+i+1$, the shortened coordinate avoids primes
of logarithm in $[U,U+i)$. Thus, in counting possible shortened
coordinates, the upper sieve gives a factor $O(U/(U+i))$.
The sum of these factors is $O(UJ)$. If no prime is eligible, apply
the same sieve on the shorter side with factor $O(U/V)$. The depth
condition holds since $J V=o(\log N)$ and each sieved side is at least
$Ne^{-8J-V}$. The two bounds together give
\[
 \ll (A'B'G+(A'+B')e^{-U})UJ
       +(A'B'G+\min(A',B'))U/V .
\]
Here $A'B'G\le C^3N/(HD^2)$ and $\min(A',B')\le CN/\sqrt D$.
The inequality $HD^{1/2+\lambda}\le V$ in this range gives the claim.

For $\log D\ge(1+2\lambda)J$, put $b=H^{1/3}$ and use the preceding
large-product argument with $N'=Nb$, $D'=Db^2$, $\delta'=\delta/2$.
The rational window holds at these parameters for all large $N$.
This preserves $(N')^2/D'=N^2/D$ and gives $C/(N'D')=G$.
Up to $D'\le (N')^{\delta'/4}$ the ordinary divisor estimate costs
$O(N'\log N'/(D')^2)$, sufficient since
$(\log N)D^\lambda\le D$. Above that threshold the power bound
$O(N'/(D')^{1+\delta'/16})$ suffices, since
$b^2D^\lambda\le(D')^{\delta'/16}$ for large $N$. Summing the two
geometric series proves~\eqref{pa:thinrows}.

\paragraph{Classification by two first primes.}
Use sides of area $O(N^2)$, each between $Ne^{-J}$ and $CN e^{J/2}$.
A coordinate of length $A$ with no eligible prime has at most $O(AU/V)$
possibilities. One with $\tau(u)>e^{10J}$ has $O(Ae^{-9J})$
possibilities by the mean divisor bound. In both cases
\eqref{pa:thinrows} with $k=\lambda J$ shows that the pairs lost
are $o(N/H)$. In particular the remaining products have
$\tau(w)\le e^{20J}$.

Divide $[\log U,\log V)$ into a fixed number $n>2500/\lambda$ of
equal intervals. Classify a pair by the interval $[y,z)$ of the larger
of its two first eligible primes, measured on the $\log\log$ scale.
Write $Q=(J-z)/10000$. Then $Q\ge\lambda J/2500$,
$z-y\le Q$ and eventually $\log U\le Q$.
Use the 9,998 consecutive intervals of length $Q$ from $z+Q$ to
$z+9999Q$ as movable bins. Let $R$ consist of these primes together
with the eligible primes below $y$ on the same scale.
Require the following properties of $w$:
\begin{itemize}
\item no square of a movable prime divides $w$, and $\tau(w)\le e^{20J}$,
\item at least $1.999Q$ distinct primes of $w$ in each movable bin,
\item at most $e^{32Q}$ divisors of $w$ coprime to all primes in $R$.
\end{itemize}
Together with class membership these are the retention rules. The
movable primes do not affect which class was selected. The primes
below $y$ must all go to one side, so for each product there are at
most $2e^{32Q}$ assignments outside the movable bins.

\paragraph{Cost of the rules.}
For each coordinate separately enforce $0.9995Q$ distinct primes per
bin and at most $e^{16Q}$ divisors avoiding $R$.
Remove its least eligible prime $p$, transferring it to the opposite
coordinate. In the $i$th logarithmic interval as above the shortened
coordinate has length at most $Y=Ae^{-U-i}$ and avoids the preceding
primes. If the original coordinate failed a bin condition, the
shortened one does too. If the original failed the divisor condition,
the shortened count exceeds $e^{16Q}/2$. Apply~\eqref{pa:shiu} with
the avoidance indicator times respectively
$\exp(-t\omega_{\rm bin})$ for small fixed $t>0$, and the number of
divisors avoiding $R$. Mertens' formula gives bin mass $Q+O(1)$
and mass of $R$ at least $J-8Q$. The avoided interval lies below the
movable bins. In the second weight, excluding a prime in $R$ still
saves one further unit in its prime value. Markov's inequality thus
bounds the exceptional shortened coordinates by
\[
 \ll Y\frac{U}{U+i}e^{-c_0 Q}
\]
with $c_0>0$ absolute. In the first case use
$0.9995t+e^{-t}-1<0$. In the second use $\log Y\ll e^J$.
Apply~\eqref{pa:thinrows} to the shortened rows with
$k=10J/\lambda$. The enlarged second side costs only a constant
factor in area. Summing the principal terms uses
$\sum_i U/(U+i)\ll UJ$. The factor $e^k$ multiplying the number
of rows is absorbed by $e^{-U}$, and the error per interval
is $O(J^2(N/H)e^{-10J})$. There are at most $1+e^J$ intervals.
The transfer has multiplicity at most $40J$ since $2^{\omega(w)}
\le\tau(w)\le e^{20J}$. This proves an $o(N/H)$ loss.
Finally, products divisible by a movable prime square cost
$o(N/H)$ by the progression bound with modulus $p^2$, summing
$p^{-2}$ for $p\ge e^U$ and paying at most $e^{20J}$ assignments.
Here $p^2\le\exp(2e^{J-Q})=N^{o(1)}$, so the progression errors
are negligible. The bin and divisor conditions on the two
coordinates now imply those on the product.

\paragraph{Moving both edges.}
For the arc sample $w\le e^{A+B}N^2$ sum over retained ordered
factorizations $w=ij$, writing $x=\log(i/N)$, $y'=\log(j/N)$.
The finite-frequency estimate above applies on each class with
bin length $Q$, the same 9,998 bins and at most $2e^{32Q}$
complementary assignments. The upper sieve on the sample has
main scale $N/H$ and the same power margin as before.

In particular let $P_F(a)$ be the sum of $F(x+a)$ over these
factorizations. For each fixed smooth compactly supported $F$ and
fixed $b$, the estimate after summing over classes gives
\[
  |P_F(a+b)-P_F(a)|\ll (N/H)\exp(-46\lambda J/2500)
\]
uniformly in $a$. Use the translation-invariant Fourier bound for
the shifted test, retaining the phase in the integral. This is the
estimate proved in \leanref{BeyondBox/Strips/Variation}{45}{Thin.Partition.control}.

Choose a smooth decreasing step $S$ equal to one up to zero and
zero from $\xi>0$ onwards. Since $x+y'\le A+B$, the expression
\[
 S(x-A)+S(y'-B)-1
\]
lies between the indicators of the rectangles with logarithmic sides
$(A,B)$ and $(A+\xi,B+\xi)$. Change the sides to $(A-h,B+h)$ with
$h=\lfloor J/2\rfloor$. By symmetry the change in the sum is
\[
 \sum_{j=0}^{h-1}\big(P_F(-A+j)-P_F(-B-h+j)\big),
 \qquad F(t)=S(t+1)-S(t).
\]
Each difference uses at most $h$ unit translations and one fixed
translation by $A-B$. Thus the whole change is $o(N/H)$.
Apply the same comparison in reverse with sides decreased by $\xi$.
The long rectangle has its asserted main term directly from
\eqref{pa:thinrows} at $k=\lambda J$, since
$H e^{\lambda J-h}=o(1)$. Let $\xi$ tend to zero.

The finite rectangle approximation and the difference-of-squares
bijection work as before. In passing to an irrational rotation the
power margin in the approximation absorbs $H$ and gives error
$o(1/(NH))$ on all products of size $O(N^2)$. A centered arc
of radius $s/(2NH)$ has positive count for all sufficiently large
$N$, proving the strict gap assertion.
\end{proof}

\begin{corollary}\label{pa:block}
Let $M\asymp N$, $(a,q)=1$, $q\le N^{2-\delta}$,
$0<\rho<1/2$, $\eta>0$. Uniformly for arbitrary integers $r_0$ and
$K\ge\max(N^\eta,q/(N(\log N)^{1/2-\rho}))$ one has
\[
 T=\sum_{r_0<r\le r_0+K}
 \#\{1\le u\le M,\ 1\le v\le N:auv\equiv r\pmod q\}
 \sim KMN/q .
\]
\end{corollary}

\begin{proof}
Write $\theta=\min(\delta,1/8,\eta/8)$ and $B=(\log N)^{1/2-\rho}$.
For $q\ge N^{1+\theta}$ put $d=\lfloor KNB/q\rfloor$ and
$H=dq/(KN)$. Thus $d\ge1$ and $B/2\le H\le B$. Partition
$[(r_0+1)/q,(r_0+K+1)/q)$ into $d$ consecutive half-open pieces of
length $1/(HN)$. The sum of their projected indicators at $auv/q$
counts every integer lift in the original interval. Indeed an
interval $[x,y)$ contains $\lceil y\rceil-\lceil x\rceil$ integers,
so after translating by $-auv/q$ these differences telescope,
even when $K>q$. Theorem~\ref{pa:thin} applies to each piece.
A fixed finite grid with mesh depending only on the error tolerance in the compact range
of $M/N$ gives uniformity by monotonicity. The errors sum to
$o(dN/H)=o(KMN/q)$.

For the smaller moduli we give an alternative elementary completion.
Let $e_q(t)=\exp(2\pi it/q)$, $L=4\log(1+q)$ and
$J_D(h)=\sum_{j=1}^D e_q(hj)$. Orthogonality gives
\[
 qT-KMN=\sum_{h=1}^{q-1}e_q(hr_0)J_K(h)
                   \sum_{u=1}^M J_N(-ahu).
\]
For $0<h<q$ put $W(h)=q/h+q/(q-h)$. The geometric sum formula and
$\sin x\ge2x/\pi$ for $0\le x\le\pi/2$ give $|J_D(h)|\le W(h)$.
If $d\mid q$, then $\sum_{0<h<q,\ d\mid h}dW(h)\le qL$ by reflection
and the harmonic bound. Consequently
$\sum_{0<h<q}(h,q)W(h)\le\tau(q)qL$ by summing over divisors.
For a fixed $h$, take $d=(q,h)$. The residues of $-ahu$ are multiples
of $d$, each occurring at most $(M/q+1)d$ times by the period $q/d$.
The residue zero contributes at most $(M/q+1)dN$. Thus
\[
 |qT-KMN|\le(M/q+1)(N\tau(q)+qL)qL .
\]
This includes $q=1$. For $q\le N^{1+\theta}$ use
$\tau(q)\ll_\theta N^\theta$, $L\ll N^\theta$ and $K\ge N^{8\theta}$.
The relative error tends to zero, as asserted.
\end{proof}

The formal endpoints are \leanref{BeyondBox/Windows/Jordan}{70}{Thin.product}, \leanref{BeyondBox/Windows/Quadratic}{57}{Thin.quadratic},
\leanref{BeyondBox/Windows/Gap}{45}{Thin.minimum} and \leanref{BeyondBox/Targets/Consecutive}{29}{Targets.consecutive}. At $H=\sqrt{\log N}$
this argument loses the simultaneous savings in the comparison with
a long rectangle and in the cost of coordinates without an eligible
prime. We leave that scale open.

\section[Higher correlations]{A higher correlation counterexample compatible with the pair law}
\label{sec:rsz}

For an irrational $\alpha$ let $\beta_1<\cdots<\beta_N$ be the
increasing rearrangement of the fractional parts of $\alpha n^d$.
For a continuous symmetric test $f$ invariant under simultaneous
translation and compactly supported modulo that translation, write
\begin{align*}
 R_k&=N^{-1}\sum_{j_1<\cdots<j_k}
           f(N\beta_{j_1},\ldots,N\beta_{j_k}),\\
 I_k&=\int_{0\le x_2\le\cdots\le x_k}
           f(0,x_2,\ldots,x_k)\,dx_2\cdots dx_k .
\end{align*}
Symmetry permits summation over subsets of the original indices.
We use ordinary differences on the line in this definition.

\begin{theorem}[Quadratic correlations]\label{thm:rsz}
There is a set $E\subset(0,1)$ of Hausdorff dimension $3/4$ on which
the following conclusions hold. For every sufficiently large $b$ and
every $a\in\Z$,
\begin{equation}\label{eq:regular-rsz}
 |\alpha-a/b|>\frac1{b^2(\log b)^2},\qquad
 |\alpha-a/b|\le b^{-2}\ \Longrightarrow\
                     \max_{s^2\mid b}s\le(\log b)^2 .
\end{equation}
For squares, $R_2\to I_2$ for every admissible test. Simultaneously
for $s>0$ and $0<\sigma<6/5$,
\[
 \#\{1\le m<n\le N:\|\alpha(n^2-m^2)\|\le sN^{-\sigma}\}
                  \sim sN^{2-\sigma}.
\]
There are fixed nonnegative smooth tests for which
$\limsup R_4>I_4$ and $\limsup R_k=\infty$ for each $k\ge5$.
\end{theorem}

The two arithmetic conditions imply type $2+\eps$ for every $\eps>0$
and, writing each convergent denominator as $b=b_0s^2$ with $b_0$
squarefree, $b_0\ge b/(\log b)^4$ eventually. Indeed convergents
have error at most $1/b^2$. This disproves the all-orders correlation
prediction of Rudnick, Sarnak and Zaharescu
\href{https://www.math.tau.ac.il/~rudnick/papers/rsz.pdf}{(p.~38,
equation (1.5))}. The argument leaves open weak convergence of
nearest-neighbour gaps and the random-window question in
\href{https://arxiv.org/abs/2005.01490}{Technau and Walker,
Conjecture 1.2}. We follow the idea of \src{Quadratic_Correlations}
with a separated construction and a different variance proof.

\subsection{A cluster outside convergent accuracy}

For $d\ge2$ require infinitely many memberships in
\begin{equation}\label{eq:offset}
 \left[A/q+2/q^2,A/q+3/q^2\right],\qquad q=p^d.
\end{equation}
The construction uses prime $p$ and unit $A$. The implication from
recurrence to clustering only needs arbitrarily large integer $p$.
Take $L$ maximal with $(10L)^{d+1}\le p^{d-1}$ and set $N=Lp$.
Then $p^{d-1}\le(20L)^{d+1}$ for large $p$. For each multiple $n$
of $p$ up to $N$, the integral term $An^d/q$ drops out and
\[
 0\le N\{\alpha n^d\}\le 3N^{d+1}/q^2\le 3/1000=:\rho .
\]
Let $\chi$ be a smooth transition from zero on $(-\infty,0]$ to one
on $[1,\infty)$ with values in $[0,1]$. Use
$f_k(x)=\prod_{i,j}\chi(2-((x_i-x_j)/\rho)^2)$.
Its value on this cluster is one, and a nonzero value forces diameter
below $2\rho$. For $L\ge2k$ we have
\[
 I_k\le(2\rho)^{k-1},\qquad
 R_k\ge \frac{\binom Lk}{Lp}\ge\frac{L^{k-1}}{2^k k!\,p}.
\]
For $d=2,k=4$ the last term is at least $1/3200000>(2\rho)^3$.
For $d=3,k=3$ it is at least $1/20000>(2\rho)^2$. The same bound
diverges for $d=2,k\ge5$ and for $d\ge4,k=3$. This leaves the
quadratic third correlation undecided.

\subsection{A nested family carrying the recurrence}

Write $C=8^d$. At a step with parent intervals of common length
$1/R$, choose $P$ sufficiently large, with $R^2\le\log P$, and set
$X=P^d$. The primes $P<p\le8P$ number $M\gg P/\log(8P)$ by the
elementary Chebyshev bounds. For each grid $q=p^d$, take unit
fractions $A/q$ in the middle half of the parent and use children
with left endpoint $A/q+2/q^2$ and length $1/R'$ where
$R'=(CX)^2$. These lie inside both the parent and \eqref{eq:offset}.
Delete a center at distance less than
\[
                  \Delta=(100C^2 RMX)^{-1}
\]
from a center of a different grid. For a fixed $q,q'$ this requires
$0<|Aq'-A'q|\le\Delta qq'$. Each determinant specifies at most one
$A$ in a complete residue interval modulo $q$. The cost per grid
over all other grids is at most $2M\Delta(CX)^2=X/(50R)$.
The original middle half has at least $X/(2R)-1$ numerators and the
nonunits cost at most $CX/P$. Thus at least $X/(4R)$ remain per
grid per parent. The spacing within a grid is at least $1/(CX)$.
We choose $P$ so large that $\Delta\ge10/X^2$. Here for $d=2$
one can already use $M\le8P$. The retained children are separated
by at least $\Delta/2$.

Keep exactly $B=\lfloor MX/(16R)\rfloor$ children in each parent.
Start from $[0,1]$. Divide its address interval $[0,1)$ into equal
half-open pieces at each refinement and map each address to the
point of the nested closed intervals. At a stage with $m$ parents
each has mass $1/m$. All mass estimates below hold for outer
measure of preimages, so arbitrary exceptional sets may be used.
At a radius $1/R'\le t\le1/R$, counting centers on the $M$ grids
and using $1/B\le32R/(MX)$ bounds the mass of a ball by
\[
                O_d\big(R(t+1/X)/m\big).
\]
For $0<s<(d+1)/(2d)$ we have $1/(mB)\le(R')^{-s}$ at all large
stages, by the lower bound on $M$ and $R^2\le\log P$. Hence
$1/m\le R^{-s}$ eventually. For $t\ge1/X$ the ball bound is
$O_d(t^s)$. For $t<1/X$, separation instead gives
$O_d(R^2t+1/(mB))=O_d(t^s)$ since $R^2\le X^{1-s}$ eventually.
The mass distribution principle gives dimension at least
$(d+1)/(2d)$ even after discarding a null set of addresses. Conversely
the recurrence in $(0,1)$ is covered for each $p$ by $O(p^d)$
intervals of length $p^{-2d}$. The series converges at every larger
dimension exponent.

\subsection{Excluding unwanted approximations}

We detail the estimate that allows the recurrence and
\eqref{eq:regular-rsz} to coexist. For $b^{-4}\le w\le b^{-2}$ the
mass of points within $w$ of any fraction $a/b$ satisfies
\begin{equation}\label{eq:avoid-mass}
             \ll_d b w\sqrt{\log b}.
\end{equation}
Choose the step $P\le b^4<P_{\rm next}$, so $R\le2\sqrt{\log b}$.
At the next step the grid error is at most $w$. Inside one current
child the possible $a/b$ number $O(1+b/R')$. Applying the next
mesh bound to the ball about each of them bounds the mass fraction
in that child by $O_d((b+R')w)$, also bounded by one.

If $16b>X^2$ this proves \eqref{eq:avoid-mass}. Otherwise $q\mid b$
is impossible for an active grid. Indeed the interval of possible
$a/b$ starts strictly above $A/q$, since then $w\le q^{-2}$,
and ends below $A/q+1/b$ since $3b/q^2+bw<1$. For $q\nmid b$
the determinant $Ab-aq$ is nonzero by coprimality and has magnitude
at most $Z=qb(w+3/X^2)$. For $h=(b,q)$ only nonzero multiples of
$h$ occur. Each allows at most $h$ choices of $A$ modulo $q$, hence
at most $2Z$ choices in total. Summing over the grids and dividing
by the number of children shows that the fraction of active
children is $O_d(Rb(w+3/X^2))$. If $w\ge X^{-2}$ this suffices.
For smaller $w$ multiply by the local bound $O_d(X^2w)$.
This proves \eqref{eq:avoid-mass} in every case.

In $2^j\le b<2^{j+1}$ take $w=4/(j^2 b^2)$. The sum of the
bounds is $O_d(j^{-3/2})$. Use $w=b^{-2}$ also for $b$ divisible
by some $s^2$ with $4s>j^2$. There are $O(2^j/j^2)$ such $b$ by
summing multiples, so the same bound holds. Borel--Cantelli yields
\eqref{eq:regular-rsz}, using $\log b\ge j/2$. In particular these
coefficients are irrational. This finishes the higher-degree claim
and the arithmetic and higher-order parts of Theorem~\ref{thm:rsz}.

\subsection{Ordinary pairs on the same set}

The exceptional-set estimate proved in Section~\ref{sec:metric-scale}
bounds the dimension of the exceptional coefficients for all widths
at least a constant times $N^{-\sigma}$ by $2\sigma/(2+\sigma)$.
For rational $0<\sigma<6/5$ this is strictly below $3/4$. Remove the
union of these exceptional preimages, of address measure zero by the
ball estimates. Every smaller real exponent is covered by some such
rational exponent, with every fixed positive multiplier.

To remove wrap around zero let $U_N$ count observations in
$[-u/N,u/N)$ modulo one. For fixed $u>0$ and $N$ large the
square-frequency estimate of Section~\ref{sec:metric-scale} gives
$\int_0^1 U_N^2\ll_u\log N$. If $U_N^2\ge\eps N$ somewhere,
the same inequality with $u+1$ holds throughout distance $N^{-3}$.
Equal cells of length comparable to $N^{-3}$ therefore cover
the bad points at cost $O_{u,\eps}((\log N)^{-5})$ for the gauge
$r^{2/3}/(\log(1/r))^6$. Summing over powers of two bounds the
exceptional dimension by $2/3$. Between neighbouring powers of two
compare with the larger size and twice the width multiplier.
A countable choice of integral multipliers and tolerances tending
to zero proves $U_N^2=o(N)$ simultaneously for every $u$ off a
null family of addresses.

A circular pair within $s/N$ that crosses the cut has both ends
in this boundary set for $u=s+1$. Hence ordinary positive distances,
scaled by $N$ and counted with weight $1/N$, have limiting mass $s$
on $[0,s]$. The mass at zero tends to zero by comparison with any
positive $s$. Uniform step approximation on a compact interval
then gives the limit against $y\mapsto f(0,y)$ and proves
Theorem~\ref{thm:rsz}. The Lean theorem
\leanref{BeyondBox/Ordinary/Simultaneous}{61}{Pairs.Spectrum.simultaneous_result} uses no external analytic
estimate.

\subsection{Dimension of the exact congruence obstruction}

Let $T(N,q)$ count ordered tuples of four distinct indices in
$[1,N]$ whose squares all agree modulo $q$. The set of $\alpha$
in $[0,1]$ admitting, for fixed $B,c>0$ and infinitely many $N$,
some $a/q$ with
\[
        |\alpha-a/q|\le B/N^3,\qquad T(N,q)\ge cN
\]
has dimension $3/4$ when we take the union over $B,c$. This remains
true on imposing \eqref{eq:regular-rsz} and both pair conclusions
of the theorem. For the lower bound take $q=p^2,N=Lp$ as above.
Four disjoint blocks of $\lfloor L/4\rfloor$ multiples of $p$ give
at least $(L/8)^4\gg N$ tuples and the error is at most $3/N^3$.

For the upper bound $q\le N^2$ since distinct squares occur. There
are at most $2N^2 A/q$ ordered first pairs, where
$A=\max_{w\le N^2}\tau(w)$, by factoring every nonzero difference
of squares divisible by $q$. Take $g$ largest with $g^2\mid q$.
For fixed $i$, each $j$ with $q\mid(j-i)(j+i)$ permits a split
$q=de$ with $d\mid j-i$ and $e\mid j+i$. For each split, differences
of solutions are divisible by $[d,e]=q/(d,e)\ge q/g$. Thus
\[
            T(N,q)\le 2N^2Aq^{-1}\big(A(2Ng/q+3)\big)^2 .
\]
If $Ng\le q$, then $q\ll_c NA^3$. Otherwise
$q^3/g^2\ll_c N^3A^3$. Writing $q=g^2m$, either estimate gives
$g^4m^3\ll_{c,\eps} N^{3+\eps}$ by the divisor bound of BC.

Fix $s>3/4$ and choose $3/4<r<s$ and $\eps>0$ with
$(3+\eps)r<3s$. In $X\le N<2X$ the number of possible fractions
is at most a constant times
\[
 X^{(3+\eps)r}\sum_{g,m\ge1}g^{2-4r}m^{1-3r}
       \ll_r X^{(3+\eps)r}.
\]
The intervals of radius $BX^{-3}$ have summable $s$-cost over dyadic
$X$. Take a countable union over integer upper bounds for $B$ and
positive reciprocal integer lower bounds for $c$. The formal endpoint
is \leanref{BeyondBox/Mechanism/Exact}{81}{Pairs.Multiplicity.with_pair_laws}. The dimension of the
whole fourth-order failure set may be larger.

\subsection{Metric scales and the size of exceptional sets}\label{sec:metric-scale}

Write $C_N(\alpha,I)$ for the number of $1\le m<n\le N$ with
$\alpha(n^2-m^2)\in I+\Z$ and put $P=\binom N2$.
If $J$ has endpoints $a<b$, let $c_J=(32(1+\max(|a|,|b|)))^{-1}$.

\begin{theorem}\label{th:metric-beyond}
For almost every $\alpha\in[0,1]$, simultaneously for all $\eps>0$
and bounded intervals $J$ of positive length,
\[
 \sup_{N^{-2}(\log N)^{2+\eps}\le\lambda\le c_J}
 \left|\frac{C_N(\alpha,\lambda J)}{P\lambda}-|J|\right|\longrightarrow0.
\]
The ordered count over distinct indices at scale $N^{-t}J$, multiplied
by $N^{t-2}$, tends to $|J|$ for all $0<t<2$ on one set of full measure.
\end{theorem}

The first assertion concerns widths at which the mean still tends to
infinity. Compare \href{https://arxiv.org/abs/2203.06266}{Hille,
Theorem 1.3} for a fixed $t<(9-\sqrt{17})/4$. We give the proof
used in \leanref{BeyondBox/MetricLaw/Uniform}{65}{Pairs.Spectrum.metric_and_ordered}, which takes no
external analytic estimate.

\capline{A second moment for any translated arc}
For $0\le p\le1$, put $I=[u,u+p)$ and $H(X)=\sum_{1\le i\le X}1/i$.
Each hit $w\alpha\in I+\Z$, $w\ge1$, has probability $p$. The covariance
of hits at $w,v$ is at most $3p(w,v)/\max(w,v)$. Indeed, take $w\ge v$
and average over translations of $\alpha$ by $j/w$, $0\le j<w$.
The first hit is unchanged, and the second phase runs through a uniform
grid of $w/(w,v)$ points with equal multiplicities. The bound follows
by counting grid points in the arc.

For $w=n^2-m^2$ let $a_w$ count the representations. Since the map
$(m,n)\mapsto(n-m,n+m)$ is injective, splitting $d\mid w$ between the
two factors gives
\[
 \sum_{d\mid w}\frac{a_w}{\sqrt w}\le\frac{8N\tau(d)}d .
\]
Here and below a sum over $w$ with $d\mid w$ ranges over the multiples
of the fixed $d$. We used
$\sum_{i\le X,\,b\mid i}i^{-1/2}\le2\sqrt X/b$. By
$\tau(d)^2\le\tau_4(d)$, with $\tau_4$ counting ordered four-factor
decompositions, $\sum_{d\le Z}\tau(d)^2/d\le H(Z)^4$.
Thus the contribution from $(w,v)\le Z$ is at most
\[
 3p\sum_{d\le Z}d\left(\sum_{d\mid w}\frac{a_w}{\sqrt w}\right)^2
 \le 192pN^2H(Z)^4.
\]
Taking $Z=N^2$ bounds the full variance. For single squares $n^2$ the
corresponding bound is $12pNH(N)$. Indeed, writing $n=di,m=dj$ with
$d=(m,n)$ leaves a kernel $1/\max(i,j)^2$. Summing over $i,j\le N/d$
and then $d\le N$ gives the claim.

\capline{Removing repetitions in narrow arcs}
For integers $R\ge1$, $Z\ge 2N^2(|u|+p)$ retain only hits
$w\alpha-k\in I$ with $(w,k)\le R$. The discarded mean is at most
$pB$, where $B=(2NH(2N))^2/R$. In fact, for each $d\mid w$, hits with
$d\mid k$ have measure $p/d$. Sum over $d>R$ and use
$\sum_w a_w\tau(w)\le(\sum_{i\le2N}\tau(i))^2$.

For retained hits at $w,v$ with $d=(w,v)>Z$, the integer $vk-wk'$
is divisible by $d$ and has absolute value at most $Z$. It vanishes.
Consequently $w/d\mid k$ and $v/d\mid k'$, so both quotients are
at most $R$. To bound the retained second moment, subtract $p^2$
for each ordered pair of frequencies, using the original covariance
bound wherever a simultaneous hit is possible. The extra contribution
from $d>Z$ is bounded by
\[
 3p\sum_{d\ge1}\sum_{i,j\le R}\frac{a_{di}a_{dj}}{\max(i,j)}
 \le 12p\sum_w a_w^2\tau_{\le R}(w).
\]
Here $\tau_{\le R}$ counts divisors at most $R$. To check the kernel
inequality let $S_i=\sum_{j\le i}b_j$. Completing squares gives
\[
 2b_iS_i/i+S_i^2/i-S_{i-1}^2/(i-1)\le4b_i^2,
\]
with the last term on the left taken as zero for $i=1$. Sum and
reflect the triangle for $b_i=a_{di}$.

Enlarge the factorizations to the box of side $T=2N$. After ordering
the two first factors, write an equal product as
$(ab)(cz)=(ac)(bz)$ where $c\le b$ and $a,z\le T/b$. Dropping
coprimality gives an upper bound. Each divisor at most $R$ splits
among $a,b,c,z$, so the weight is bounded by the product of their
four truncated divisor functions. The sums over $a,z,c$ are bounded
by $(T/b)^2 b H(R)^3$. Since
$\sum_{b\le T}\tau_{\le R}(b)/b\le H(R)H(T)$, restoring the order
costs at most $2T^2H(T)H(R)^4$. Put
\[
 A=192H(Z)^4+96H(2N)H(R)^4.
\]
Expanding the square about $Pp$ for the retained count costs at most
$2Pp^2B$ from the change of mean. Chebyshev for that count and Markov
for the loss now give, for any $h>0$,
\[
 \Pr\{|C_N-Pp|\ge h\}
 \le\frac{pN^2A+2Pp^2B}{(h/2)^2}+\frac{pB}{h/2}.
\]

\capline{Summing over sizes and widths}
It suffices first to handle $[0,p)$ and $[-p,0)$ with $p\le1/4$.
Fix a ratio $1<\gamma\le2$ and a tolerance $0<\delta\le1$. Sample
$N=\lceil\gamma^j\rceil,\lceil\gamma^{j+1}\rceil$ and
$p=\gamma^{-i}\le1/2$. Use $h=\delta N^2p$. If $4pN^2\ge j^8$,
the ordinary second moment gives risk $O_\delta(j^{-4})$. Otherwise
use $R=Z=j^8$. Since $H(R)^4\ll_\sigma j^\sigma$ for any $\sigma>0$,
the risk in either case is
\[
 \ll_{\gamma,\delta,\sigma}
 \frac{j^{1+\sigma}}{p\gamma^{2j}}+j^{-4}.
\]
There are $O(j)$ widths with $p^{-1}\le\gamma^{2j}/j^{2+2\sigma}$.
Their reciprocals form a geometric sequence, so the sum of the risks
is $O(j^{-1-\sigma}+j^{-3})$. Borel--Cantelli applies.

For $\gamma^j\le N<\gamma^{j+1}$, bracket the count by the two
neighboring sizes and the widths just above and below the requested
width. The ratio of either normalizer $N^2p$ to the other is bounded
by $\gamma^3+o(1)$. Taking $2\sigma<\eps$ absorbs every fixed
multiplicative loss in the lower cutoff. Use countable choices
$\sigma,\delta\downarrow0$ and $\gamma\downarrow1$. Signed differences
of the two one-sided primitives recover the count between any two
fixed multiples of the width. Moving both endpoints slightly in and
out handles any endpoint convention. This proves the first assertion
of Theorem~\ref{th:metric-beyond}. Adding the counts for $J$ and $-J$
proves the second.

\capline{The critical covering cost}
For $0<t<2$ write $D=2t/(2+t)$ and $f_k(r)=r^D/(-\log r)^k$
near zero. Outside a set of zero Hausdorff $f_6$-measure the one-sided
asymptotic holds uniformly over $N^{-t}/K\le p\le1/4$ for every fixed
$K>0$. To see this, partition the unit interval into cells of length
$\rho=\delta p/(8N^2)$. If the count at a point deviates by at least
$\delta N^2p$, a displacement by $\rho$ moves every phase by at most
$\delta p/8$. An excess persists on enlarging the arc at both ends
and a deficit persists on shrinking it, with tolerance at least
$\delta N^2p/2$. Thus the union of the affected cells has length
$O_\delta(H(N^2)^4/(N^2p))$ by the ordinary variance bound, with the
last cell treated by periodicity. Its covering cost is
\[
 \ll_{\delta,\gamma} j^{-2} N^{-2D}p^{D-2}.
\]
At the two sampled sizes, sum geometrically over $p^{-1}\ll_{K,\gamma}
\gamma^{jt}$ and use $t(2-D)=2D$. The result is summable in $j$,
with maximal cell diameter tending to zero. Apply the preceding
interpolation for countably many integer $K$. This proves the
assertion, formalized as \leanref{BeyondBox/Gauge/Null}{53}{Pairs.Spectrum.power}. Since
$r^{D+\eta}=o(f_6(r))$ for every $\eta>0$, the exceptional dimension
is at most $D$.

\begin{theorem}\label{th:spectrum-beyond}
Let $\mathcal P_t$ denote the ordered limit in
Theorem~\ref{th:metric-beyond}, or the centered law
$C_N(\alpha,N^{-t}[-b,b])/N^{2-t}\to b$ for every $b>0$.
Put $s_*=\sup(\{0\}\cup\{s\in(0,2):\mathcal P_s\})$. Then on $[0,1]$
\[
 \dim_{\rm H}\{\mathcal P_t\text{ fails}\}
 =\dim_{\rm H}\{s_*=t\}=D .
\]
Set $\nu=1+2/t$. Even requiring irrationality exponent $\nu$, success
for every $0<s<t$, failure for every $t<s<2$, and prescribing either
outcome at $t$ gives dimension $D$. Both statistics may be required
to have this same behavior simultaneously.
\end{theorem}

The critical covering estimate proves the upper bound for failure.
Each level set lies in the failure set at every $s\in(t,2)$, so let
$s\downarrow t$. This uses no monotonicity of the statistics.

For the lower bounds take $c=1/(4\cdot10^\nu)$. A reduced fraction
with $|\alpha-a/q|\le c q^{-\nu}$ gives an empty closed annulus
\[
 N^{-t}\le\|\alpha w\|\le2N^{-t},\qquad
 1\le w\le N^2,\qquad N=\lfloor(10q)^{1/t}\rfloor .
\]
Indeed $N^t\ge5q/2$ and $N^{2+t}\le(10q)^\nu$. The perturbation is
at most $N^{-t}/4$ and the nonzero rational distances are at least
$1/q$. Infinitely many such approximants contradict the two centered
limits at $b=1,2$. More generally, infinitely many approximants of
exponent $\kappa>1+2/s$ force failure at $s$.

\begin{sourceclaim}[Rational grids and mass transference]
For $0<D<1$, integer $k\ge0$, $r_q>0$ eventually and $r_q\to0$, if
$f_k(r_q)\ge b/q^2$ eventually for some $b>0$, the irrationals in
$(0,1)$ within $r_q$ of a reduced $a/q$ infinitely often have positive
Hausdorff $f_k$-measure.
\end{sourceclaim}

This is the explicit input \leanref{BeyondBox/Obstruction/Transfer}{35}{Pairs.Spectrum.RationalTransfer}.
Apply \href{https://arxiv.org/abs/math/0412141}{Beresnevich and
Velani, Theorem 2}, in dimension one. Near zero $f_k$ is increasing
and $f_k(r)/r$ decreasing, as seen by logarithmic differentiation.
Extend the germ linearly past a sufficiently small fixed radius,
keeping $f_k(r)/r$ constant there. Use the gauge $f_k/b$ on balls
about reduced fractions with $|a|\le q^2$. Dirichlet approximation
gives full measure for the enlarged limsup on every real interval.
The original limsup therefore has full gauge measure in every ball.
Rationals are null and replacing radii by diameters changes costs by
bounded factors near zero.

Use the input with $r_q=cq^{-\nu}(\log q)^{k/D}$. We have
$\nu D=2$ and eventually $-\log r_q\le(\nu+1)\log q$, so one may take
$b=c^D/(\nu+1)^k$. Both choices $k=0,6$ give approximants of every
exponent below $\nu$, hence failure at every $s>t$ in our range.
For $k=0$ the annulus forces failure at $t$ too. Remove the null sets
of the critical controls for rational $s<t$, which are also null for
$r^D$. These uniform controls imply the limits at every smaller real
exponent. For $k=6$ remove only the exceptional set for the critical
control at $t$ itself, giving success there and below. In either case
a larger irrationality exponent would force failure somewhere below
$t$ by the annulus argument. Finally $f_k(r)\le r^D$ near zero, so
both surviving sets have dimension at least $D$. This proves
Theorem~\ref{th:spectrum-beyond} as \leanref{BeyondBox/Obstruction/Dimension}{68}{Pairs.Spectrum.scale_spectrum}.

\subsection{A fixed coefficient and variable target}
\label{sec:variable-center}
Fix an irrational real number $\alpha$. We retain multiplicities in either list
\[
  \alpha(j^2-i^2)\quad(1\le i<j\le N),\qquad
  \alpha uv\quad(1\le u\le AN,\ 1\le v\le CN),
\]
where $A,C>0$ are fixed. Let $M_N$ be the list size. For a bounded interval $J$
with endpoints $a<b$, choose either convention at each endpoint and put
\[
  p_J=\frac1{4+4\max(|a|,|b|)}.
\]
Let $C_N(y,p,J)$ count entries in $y+pJ$ modulo one. Each qualifying entry counts
once. In particular, $p\le p_J$ ensures $p|J|<1$. This cutoff is eight times
the $c_J$ used for the logarithmic law in the preceding subsection.

Write $\mu$ for the irrationality exponent of $\alpha$ and set
\[
   t_c=\frac2{\mu-1},\qquad \delta_t=\frac{2(2+t)}{\mu}-2t,
\]
with $t_c=0$ for infinite exponent. Dirichlet approximation gives $\mu\ge2$.
The development checks that reducing the approximating fractions leaves this
exponent unchanged.

\begin{theorem}[Moving targets]\label{thm:moving-targets}
For almost every $y$ modulo one, simultaneously for every $0<t<t_c$,
$0<\beta<\delta_t/(3-2/\mu)$ and every such $J$,
\[
  \sup_{N^{-t}\le p\le p_J}
   \left|\frac{C_N(y,p,J)}{M_Np}-|J|\right|
     \ll_{\alpha,y,t,\beta,J} N^{-\beta}.
\]
Constants may also depend on the fixed side lengths. For a fixed $t$ in this
range the centers at which convergence fails for some interval have Hausdorff
dimension at most $\max(0,1-\delta_t/t)$. If $0<t<\min(1,t_c)$, convergence for
each interval is uniform in $y$.

For $t>t_c$, every center fails the asymptotic at $p=N^{-t}$ for some
symmetric interval $[-s,s]$ with $s>0$. This conclusion also holds for
$t=t_c>0$ when $\liminf_q q^{2/t}\|q\alpha\|<\infty$, where $\|\cdot\|$ denotes
distance to the nearest integer.
\end{theorem}

We give the Fourier estimate first. The proof below uses the same short
rational approximation test as the fixed-scale argument. We apply it once
at a fixed frequency and again to count frequencies with large contributions.

\subsubsection*{A single estimate for frequency prefixes and block increments}
Write $e(x)=\exp(2\pi i x)$, and let $S_h(n)$ be the sum of $e(hx)$ over the
list at length $n$. Use $S_h(0)=0$. For $N=KL$ put
$\Delta_k S_h=S_h((k+1)L)-S_h(kL)$.

\begin{lemma}\label{lem:frequency-prefixes}
Suppose $\mu<\infty$ and fix $0<\theta<1/\mu$. For $\eps>0$ and
$1\le m\le N^6$ we have
\begin{align*}
 \sum_{h\le m}|S_h(N)|
   &\ll_\eps N^\eps\bigl(Nm+N^{2-2\theta}m^{1-\theta}\bigr),\\
 \sum_{h\le m}\sum_{0\le k<K}|\Delta_k S_h|^2
   &\ll_\eps N^\eps\bigl(N^2m+N^{4-4\theta}m^{2-2\theta}\bigr).
\end{align*}
The second estimate holds uniformly over the factorizations $N=KL$.
In particular $K=1$ gives the ordinary second moment. Constants throughout
this argument may depend on the fixed coefficient, side lengths and $\theta$.
\end{lemma}

\begin{proof}
Use $\gamma=2\alpha$ for differences and $\gamma=\alpha$ for products.
There is $U\ge1$ such that
\begin{equation}\label{eq:fixed-type}
  1\le U d^{1-\theta}|\gamma d-z|^\theta
     \qquad(d\in\N,\ d\ge1,\ z\in\Z).
\end{equation}
Indeed $1/\theta>\mu$ gives the assertion eventually for $\alpha$. Irrationality
bounds the distance from zero for each remaining $d$. Replacing $d$ by $2d$
costs at most a factor of two in $U$.

For a positive integer $X$, let $R_h$ be the largest integer $E\ge1$ for which
\[
   1\le d\le X/E,\qquad \|\gamma h d\|\le 2/(XE)
\]
for some integer $d$. Set $R_h=0$ if there is none. Define
\[
 K_X(x)=1+\sum_{i=2}^X \1_{[-1/i,1/i)\bmod 1}(x),
 \qquad
 T_h(X)=X+\sum_{u=1}^X K_X(\gamma h u).
\]
The modulus $r$ of any geometric sum of at most $X$ terms with ratio $e(x)$
is bounded by $K_X(x)$. Indeed $2r\|x\|\le1$ by
$|e(x)-1|\ge4\|x\|$. If $r>1$, then $\lceil r\rceil\|x\|<1$ and the first
$\lceil r\rceil-1$ indicators contribute.

Let $B$ bound $1$, the harmonic sum through $X$, and the divisor counts of all
positive integers up to $mX$. We claim
\begin{align}
 T_h(X)&\le 11BX(R_h+1),\label{eq:fixed-major}\\
 \#\{h\le m:R_h\ge E\}
   &\le64B\left(\frac m{E^2}+\1_{E\le W}\frac W E\right),
   \quad W=16U m^{1-\theta}X^{1-2\theta}.\label{eq:fixed-tail}
\end{align}
Here and below $h$ ranges over positive integers.
For \eqref{eq:fixed-major}, apply the short approximation test
\leanref{BeyondBox/Arc/Short}{38}{Arc.short} to the rotation $\gamma h$ with $X$ trials and the arc
$[-1/i,1/i)$. More than $9(R_h+1)X/i$ hits give discrepancy exceeding
$7(R_h+1)X/i$. The test then supplies a denominator at most
$i/(R_h+1)\le X/(R_h+1)$ with error at most $2/(X(R_h+1))$,
contradicting maximality. Summing in $i$ proves the claim.

For \eqref{eq:fixed-tail}, the trivial bound $m$ suffices for $E<8$.
Otherwise each frequency in question supplies a product $v=hd\le mX/E$
with $\|\gamma v\|\le2/(XE)$. There are at most $B$ possible frequencies
per product. The existence of even one such product implies $2E\le W$,
since \eqref{eq:fixed-type} gives the implication
\[
  1\le v\le mX/Z,\quad \|\gamma v\|\le8/(XZ)
  \quad\Longrightarrow\quad Z\le 8^\theta U m^{1-\theta}X^{1-2\theta}
   \le W/2 .
\]
Enlarge the arc to $[-4/(XE),4/(XE))$ and use $\lfloor mX/E\rfloor$
trials of the rotation $\gamma$. The expected count is at most $8m/E^2$.
If the excess were greater than $7W/E$, the short approximation test would
supply a denominator satisfying the last display with $Z=W$, a contradiction.

Sum \eqref{eq:fixed-tail} over $E\le X$ with weights $1$ and $2E+1$,
respectively. For the second weight, the term from $W/E$ costs at most
$3W\lfloor W\rfloor$. Thus \eqref{eq:fixed-major} gives
\begin{align*}
 \sum_{h\le m}T_h(X)&\le 715 B^3 X(m+W),\\
 \sum_{h\le m}T_h(X)^2&\le 23353 B^4 X^2(m+W^2).
\end{align*}
The bound for $B$ at the largest $X$ suffices also at all shorter lengths.

For differences, group pairs by $u=j-i$. At fixed gap the inner sum is
geometric with ratio $e(2\alpha h u)$. The same argument works if both
indices lie in any interval of $n$ successive integers. Thus this triangular
sum has modulus at most $T_h(n)$. The single quadratic sum on the interval
has squared modulus bounded by $2T_h(n)$, by expansion into the diagonal
and two triangles. At a jump from $kL$ to $(k+1)L$ the new pairs form a
triangle on the new interval and a cross term. The latter factors into a
single sum on the old interval, conjugated, times a single sum on the new
interval. Since $T_h$ is increasing,
\[
 |\Delta_k S_h|^2\le10 T_h(L)T_h(N),\qquad
 \sum_{k<K}|\Delta_k S_h|^2
 \le 5\bigl(K^2 T_h(L)^2+T_h(N)^2\bigr).
\]
Use the second estimate on $T_h$ twice, observing $KL=N$ and $1-2\theta\ge0$.

For products choose an integer $D\ge\max(1,A,C)$ and take $X=DN$.
The complete sum has modulus at most $T_h(X)$ by summing along rows.
When the rectangle grows, add the new rows with the full new width,
then account for the new columns restricted to the old rows.
The sum of the two bounds is exactly the increment of
\[
 V(n)=\sum_{u\le An}K_X(\alpha h u)+\sum_{v\le Cn}K_X(\alpha h v).
\]
Consequently $\sum_{k<K}|\Delta_k S_h|\le V(N)\le 2T_h(X)$. Squaring gives
the desired control of the sum of squares. Finally $mX\le X^7$ and the
elementary divisor bound \leanref{BoxMoments/Pairing/Orient}{80}{BoxMoments.Pairing.divisor_subpower} gives
$B\ll_\eps X^{\eps/4}$ for either list. Substitute $X=N$ or $DN$ and
absorb the fixed powers of $D$. The Lean statements are
\leanref{BeyondBox/Centers/First}{29}{Pairs.Centers.Admissible.first} and \leanref{BeyondBox/Centers/Level}{29}{Pairs.Centers.Admissible.level}.
\end{proof}

\subsection*{Finite Fourier bounds for moving arcs}
Let $s$ be a finite index set of cardinality $L$, and allow repeated values
among the $\xi_i\in\R$. Put $e(x)=\exp(2\pi i x)$ and
$S_h=\sum_{i\in s} e(h\xi_i)$. For $u,y\in\R$ let $F(y)$ count
$\xi_i$ in $y+[u,u+p)$ modulo one, with multiplicity.
For $0\le p\le 1$, the mean of $F$ over $[0,1)$ is $Lp$ by
the substitution $x=\xi_i-y$ and periodicity.
\leanref{BeyondBox/SelbergArc/Base}{43}{BeyondBox.SelbergArc.count_avg}

\begin{proposition}
For every integer $M\ge 1$ and $1/M\le p\le 1$, put
$w_h=\min(p,1/h)$. Then, uniformly in $u$ and $y$,
\begin{align*}
 |F(y)-Lp| &\le 4\left(\frac{L}{M}+
           \sum_{h=1}^{M} w_h |S_h|\right),\\
 \int_{[0,1)} |F(y)-Lp|^2\,dy
   &\le 16\left(\left(\frac{L}{M}\right)^2+
           \sum_{h=1}^{M} w_h^2 |S_h|^2\right).
\end{align*}
Both inequalities hold also for every bounded measurable count between
the corresponding open and closed arc counts.
\end{proposition}
\leanref{BeyondBox/SelbergArc/Main}{169}{BeyondBox.SelbergArc.discrepancy_le}
\leanref{BeyondBox/SelbergArc/Main}{177}{BeyondBox.SelbergArc.variance_le}

\begin{proof}
Write $q=M+1$, $a_h=e(-hu)$ and $b_h=e(-h(u+p))$.
For $\sigma\in\{-1,1\}$, set
\[
 C_{\sigma,h}
 =-i\frac{\widehat J(h/q)}{\pi h}(a_h-b_h)
    +\frac{\sigma}{q}\left(1-\frac hq\right)(a_h+b_h)
 \qquad (1\le h\le M),
\]
where $\widehat J$ is Vaaler's sawtooth weight.
The checked periodic interval minorant and majorant give
\[
 P_{-1}(y)\le F(y)-Lp\le P_1(y),
\]
where
\[
 P_\sigma(y)=\frac{\sigma L}{q}+
       \sum_{h=1}^{M}\operatorname{Re}\big(C_{\sigma,h} S_h e(-hy)\big).
\]
Indeed, for each $x=\xi_i-y$ the sawtooth difference contributes
the difference of the two endpoint sines with weight
$\widehat J(h/q)/(\pi h)$. The two endpoint Fej\'er kernels,
multiplied by $\sigma/(2q)$, contribute the constant $\sigma/q$
and the cosine sum with weight $\sigma(1-h/q)/q$.
Summing in $i$ gives the displayed bounds, including at the endpoints.
\leanref{BeyondBox/SelbergArc/Main}{73}{BeyondBox.SelbergArc.Between.bounds}

Since $0\le\widehat J\le 1$ and
$|a_h-b_h|=2|\sin(\pi hp)|\le 2\min(\pi hp,1)$, one has
\[
 |C_{\sigma,h}|\le 2(w_h+1/q)\le 4w_h .
\]
Taking absolute values gives the first estimate.
For the second, the mean of $e(ky)$ is zero for nonzero integral $k$,
as translation by $1/(2k)$ reverses its sign. Expanding products
of real parts therefore gives
\[
 \int_{[0,1)}P_\sigma(y)^2\,dy
 = (L/q)^2+\tfrac12\sum_{h=1}^M |C_{\sigma,h}|^2 |S_h|^2.
\]
The square of any number between two real numbers is bounded by the sum
of their squares. Applying this to the two polynomials gives
$2(L/q)^2+16\sum_h w_h^2|S_h|^2$ as an upper bound, as required.
\leanref{BeyondBox/SelbergArc/Parseval}{58}{BeyondBox.SelbergArc.avg_poly_sq}
\leanref{BeyondBox/SelbergArc/Main}{116}{BeyondBox.SelbergArc.Between.variance_weighted}
Integrating the original two-sided bounds gives
$|\int_0^1F(y)\,dy-Lp|\le L/(M+1)$ for all $M$.
Thus the same mean holds for every measurable endpoint choice.
\leanref{BeyondBox/SelbergArc/Variance}{30}{BeyondBox.SelbergArc.Between.mean}
\end{proof}

This finite expansion handles the Fourier approximation in B08 for both
a prefix and an individual block. It leaves the separate frequency
moment estimates to be supplied for the lists under consideration.

\subsection*{From frequency moments to moving-interval discrepancy}

For $m\ge1$ put $H_m=\sum_{h=1}^m 1/h$. We apply Lemma~\ref{lem:frequency-prefixes} to the following finite sums.

\begin{lemma}
Let $M,j\ge 1$ be integers, $p>0$, $A,B\ge 0$ and
$0\le\theta\le 1$. Suppose $f_h\ge0$ and
\[
 F_m=\sum_{h=1}^m f_h\le A m+B m^{(1-\theta)j}
 \qquad(1\le m\le M).
\]
Then
\[
 \sum_{h=1}^M \min(p,1/h)^j f_h
 \le (1+j H_M)\bigl(Ap^{j-1}+Bp^{\theta j}\bigr).
\]
\leanref{BeyondBox/FrequencyWeights/Prefix}{51}{BeyondBox.FrequencyWeights.weighted_prefix}
\end{lemma}

\begin{proof}
Set $v_m=\min(p,1/m)$ and $w_m=v_m^j$. Since $v_m\le p$ and
$m v_m\le1$, one has $m w_m\le p^{j-1}$ and
\[
 m^{(1-\theta)j}w_m
 =v_m^{\theta j}(m v_m)^{(1-\theta)j}\le p^{\theta j}.
\]
Thus $w_m F_m\le C=Ap^{j-1}+Bp^{\theta j}$. Both entries in the
minimum defining $v_{m+1}$ are at least $m v_m/(m+1)$.
Bernoulli's inequality yields
\[
 w_m-w_{m+1}\le w_m\bigl(1-(1-1/(m+1))^j\bigr)
 \le j w_m/(m+1).
\]
Consequently summation by parts gives
\[
 \sum_{h=1}^M w_h f_h
 =w_M F_M+\sum_{m=1}^{M-1}(w_m-w_{m+1})F_m
 \le C+jC\sum_{m=1}^{M-1}\frac1{m+1}
 \le (1+j H_M) C .
\]
The Lean proof uses the inductive form of the same estimate.
\leanref{BeyondBox/FrequencyWeights/Abel}{26}{BeyondBox.FrequencyWeights.sum_le_of_drop}
\leanref{BeyondBox/FrequencyWeights/Abel}{64}{BeyondBox.FrequencyWeights.min_pow_drop}
The explicit logarithmic version uses $H_M\le 2\log(1+M)$.
\leanref{BeyondBox/FrequencyWeights/Prefix}{68}{BeyondBox.FrequencyWeights.weighted_prefix_log}
\end{proof}

\begin{proposition}
For a finite index set $s$ and real points $\xi_i$, let $D_s(y)$ be
the count in $y+[u,u+p)$ modulo one minus its mean $|s|p$. Put
$S_h(s)=\sum_{i\in s}\exp(2\pi\mathrm{i} h\xi_i)$.
Suppose $1/M\le p\le1$ with $M,A,B,\theta$ as above.
If $\sum_{h=1}^m|S_h(s)|\le A m+B m^{1-\theta}$ for
$1\le m\le M$, then for all $u,y$,
\[
 |D_s(y)|\le 4\left(\frac{|s|}{M}
       +(1+H_M)(A+Bp^\theta)\right).
\]
For a finite indexed family of blocks $s_b$, assume instead that
\[
 \sum_{h=1}^m\sum_b |S_h(s_b)|^2
 \le A m+B m^{2-2\theta}\qquad(1\le m\le M).
\]
Then
\[
 \int_0^1\sum_b D_{s_b}(y)^2\,dy
 \le16\left(\sum_b\left(\frac{|s_b|}{M}\right)^2
       +(1+2H_M)(Ap+Bp^{2\theta})\right).
\]
\leanref{BeyondBox/FrequencyWeights/Integrated}{55}{BeyondBox.FrequencyWeights.discrepancy_of_prefix}
\leanref{BeyondBox/FrequencyWeights/Integrated}{85}{BeyondBox.FrequencyWeights.block_variance_of_prefix}
\end{proposition}

\begin{proof}
Use the finite interval estimates
\leanref{BeyondBox/SelbergArc/Main}{139}{BeyondBox.SelbergArc.Between.discrepancy_le}
and \leanref{BeyondBox/SelbergArc/Main}{177}{BeyondBox.SelbergArc.variance_le}.
The first leaves the weighted sum in the lemma with $j=1$ and
$f_h=|S_h(s)|$. For the second, each squared discrepancy is
bounded and measurable. Integrate the finite sum termwise,
interchange the block and frequency sums, and take
$j=2$ and $f_h=\sum_b|S_h(s_b)|^2$. This uses the aggregate
prefix estimate just once, regardless of the number of blocks.

For a single list, the same bounds apply with arbitrary endpoint
choices. The pointwise estimate only needs the count to lie between
the open and closed interval counts. The integral estimate also assumes
the count is bounded and measurable.
\leanref{BeyondBox/FrequencyWeights/Integrated}{24}{BeyondBox.FrequencyWeights.discrepancy_between_of_prefix}
\leanref{BeyondBox/FrequencyWeights/Integrated}{39}{BeyondBox.FrequencyWeights.variance_between_of_prefix}

For $L$ levels satisfying the same second moment hypothesis at each
level and $\sum_b|s_b|\le T$ at each level, summing these estimates gives
\[
 \int_0^1\sum_{\ell=1}^L\sum_b D_{s_{\ell,b}}(y)^2\,dy
 \le16L\left((T/M)^2+(1+2H_M)(Ap+Bp^{2\theta})\right).
\]
Indeed, the sum of squares of the block sizes is bounded by the square
of their sum. Pairwise disjoint blocks in a common parent list satisfy
the size condition with $T$ equal to the size of the parent.
\leanref{BeyondBox/FrequencyWeights/Integrated}{160}{BeyondBox.FrequencyWeights.levels_variance_of_size}
\leanref{BeyondBox/FrequencyWeights/Integrated}{121}{BeyondBox.FrequencyWeights.blocks_card_le}
\end{proof}

Take $\theta=1/\kappa$. The single-list moment bound
$D N^j[m+(m^{1-\theta}N^{1-2\theta})^j]$ gives
$A=D N^j$ and $B=D N^{(2-2\theta)j}$. At a fixed block length the
second moment uses $A=D X^2$ and $B=D X^{4-4\theta}$. Here $D$ records
the common loss explicitly. The list-specific moment bounds remain inputs.
\leanref{BeyondBox/FrequencyWeights/Moments}{22}{BeyondBox.FrequencyWeights.weighted_centmom}
\leanref{BeyondBox/FrequencyWeights/Moments}{56}{BeyondBox.FrequencyWeights.weighted_blocksum}

For a level with $T=C X^2$ and $X^2\le M$, the finite-cutoff term
obeys $(C X^2/M)^2\le C^2 X^2p$ by $1/M\le p$. Thus the sum of
the averaged squares at this level is bounded by
\[
 16\bigl(C^2+(1+2H_M)D\bigr)
 \bigl(X^2p+X^{4-4\theta}p^{2\theta}\bigr).
\]
\leanref{BeyondBox/FrequencyWeights/Scale}{37}{BeyondBox.FrequencyWeights.block_avg_of_scale}

\begin{corollary}
Let the finite index sets $s_n$ be nested and suppose
$|s_N|/N^2\to c$. Fix $\mu\ge2$. For each $0<\theta<1/\mu$ and each
$\eps>0$, suppose there exists $D>0$ such that for all large $N$,
all $KL=N$, and all $1\le m\le N^6$, the increments
$B_k=s_{(k+1)L}\setminus s_{kL}$ satisfy
\[
 \sum_{h=1}^m\sum_{k=0}^{K-1}|S_h(B_k)|^2
 \le D N^\eps\bigl(N^2m+N^{4-4\theta}m^{2-2\theta}\bigr).
\]
Then, for each such $\theta,\eps$, a constant $C'>0$ gives
\[
 \sum_{k=0}^{K-1}\int_0^1 D_{B_k}(y)^2\,dy
 \le C' N^\eps\bigl(N^2p+N^{4-4\theta}p^{2\theta}\bigr)
\]
for all large $N$, uniformly over $KL=N$, $u\in\R$ and $N^{-2}\le p\le1$.
\leanref{BeyondBox/FrequencyWeights/Levels}{27}{BeyondBox.FrequencyWeights.LevelMoment.levels}
\end{corollary}

\begin{proof}
The total size of the increments telescopes to $|s_N|-|s_0|$,
which is at most $(c+1)N^2$ eventually. The width restriction allows
the cutoff $M=N^2$, inside the given range. Apply the preceding bound
with $X=N$ and the moment estimate with exponent $\eps/2$.
Write $D$ for its constant. Since $1+H_{N^2}\le7N^{\eps/2}$
eventually, we can take $C'=16((c+1)^2+14D)$.
\leanref{BeyondBox/FrequencyWeights/LevelMoment}{47}{BeyondBox.FrequencyWeights.level_avg_le}
\leanref{BeyondBox/FrequencyWeights/LevelMoment}{73}{BeyondBox.FrequencyWeights.level_cost_le}
Setting $N=2^a$, $L=2^i$ and $K=2^{a-i}$ for $0\le i\le a$
gives the dyadic variance input with the same constant for every level.
\leanref{BeyondBox/FrequencyWeights/Levels}{52}{BeyondBox.FrequencyWeights.listVariance_of_levelMoment}
\end{proof}

The elementary inequalities used above are documented in the Lean
community's Mathlib library under
\href{https://leanprover-community.github.io/mathlib4_docs/Mathlib/Algebra/Order/Ring/Pow.html}{Bernoulli's inequality}
and
\href{https://leanprover-community.github.io/mathlib4_docs/Mathlib/Algebra/Order/BigOperators/Ring/Finset.html}{finite sums in ordered rings}.

\subsection*{A rate uniform over all centers}
For a sequence of finite lists write $L_N$ for the size and
$S_h(N)$ for its exponential sums as above. Assume $L_N/N^2\to c>0$.
The first-moment input is the following assertion for some real $\mu\ge2$.
For each $0<\theta<1/\mu$ and $\eps>0$ there is a constant $C>0$
such that for all sufficiently large $N$ and $1\le m\le N^6$,
\[
 \sum_{h=1}^m |S_h(N)|\le C N^\eps
      \left(Nm+N^{2-2\theta}m^{1-\theta}\right).
\]
\leanref{BeyondBox/SelbergArc/UniformScale}{28}{BeyondBox.SelbergArc.FirstMoment}

\begin{proposition}
Assume the stated first moment and size law. Let
$0<t<\min(1,2/(\mu-1))$ and
$0<d<\min(1-t,(2+t)/\mu-t)$.
Fix $a<b$ and set $c_{a,b}=1/(4+4\max(|a|,|b|))$.
For $J$ between $(a,b)$ and $[a,b]$, let $C_N(y,\lambda,J)$
count points in $y+\lambda J$ modulo one. Then
\[
 \left|\frac{C_N(y,\lambda,J)}{L_N\lambda}-(b-a)\right|
       \ll N^{-d}
 \qquad(N^{-t}\le\lambda\le c_{a,b}).
\]
The bound holds simultaneously for all $y$, $\lambda$ and allowed
endpoint choices. In particular the supremum over $\lambda$ tends to
zero even when the center varies with $N$.
\end{proposition}
\leanref{BeyondBox/SelbergArc/Uniform}{52}{BeyondBox.SelbergArc.FirstMoment.uniform_rate}
\leanref{BeyondBox/SelbergArc/Uniform}{96}{BeyondBox.SelbergArc.Uniform.tendsto_sup}

\begin{proof}
Choose $(d+t)/(2+t)<\theta<1/\mu$, then choose $\eps>0$ with
\[
 2\eps-1+t\le-d,\qquad 2\eps-2\theta+t(1-\theta)\le-d .
\]
Set $p=(b-a)\lambda$ and $K=(b-a)^{-1}$. We have
$p\le1$ and $p^{-1}\le KN^t\le N^2$ eventually.
Use the preceding finite discrepancy estimate with $M=N^2$.
Summation by parts bounds the weighted sum by
\[
 C N^\eps(1+H_M)\left(N+N^{2-2\theta}p^\theta\right),
 \qquad H_M=\sum_{h=1}^M h^{-1}.
\]

\leanref{BeyondBox/FrequencyWeights/Integrated}{24}{BeyondBox.FrequencyWeights.discrepancy_between_of_prefix}
Since $1+H_{N^2}\le 7N^\eps$ eventually and
$L_N\gg N^2$, division by $L_Np$ yields an error bounded by a
constant times
\[
 N^{t-2}+N^{2\eps-1+t}
             +N^{2\eps-2\theta+t(1-\theta)}.
\]
Multiplication by $b-a$ changes the normalizing factor to $L_N\lambda$.
All estimates are independent of $y$ and apply to every endpoint convention.
\leanref{BeyondBox/SelbergArc/Uniform}{25}{BeyondBox.SelbergArc.FirstMoment.arc_rate}
\leanref{BeyondBox/SelbergArc/Uniform}{73}{BeyondBox.SelbergArc.FirstMoment.uniform}
\end{proof}

\paragraph{Direct variance.}
Suppose $L_N/N^2\to c>0$. For $\mu\ge2$, assume the second
frequency estimate for every $0<\theta<1/\mu$, $\eps>0$,
uniformly in $1\le m\le N^6$ once $N$ is large,
\[
 \sum_{h=1}^m |S_h(N)|^2 \le
 C N^{\eps/2}\left(N^2m+N^{4-4\theta}m^{2-2\theta}\right).
\]
At $M=N^2$ summation by parts gives
\[
 \sum_{h=1}^M w_h^2 |S_h(N)|^2
 \le (1+2H_M) C N^{\eps/2}
      \left(N^2p+N^{4-4\theta}p^{2\theta}\right).
\]

\leanref{BeyondBox/FrequencyWeights/Integrated}{39}{BeyondBox.FrequencyWeights.variance_between_of_prefix}
For $N^{-2}\le p\le 1$ the constant contribution $(L_N/N^2)^2$
is bounded by $(3c/2)^2N^2p$ eventually. As
$1+2H_{N^2}\le14N^{\eps/2}$ eventually, the integral for any
bounded measurable count between the open and closed counts is at most
\[
 16\big((3c/2)^2+14C\big)N^\eps
        \left(N^2p+N^{4-4\theta}p^{2\theta}\right).
\]
The same conclusion holds for positive dilates $\lambda J$ upon taking
$p=(b-a)\lambda$. The interval $J$ differs from $(a,b)$ only at a
subset of $\{a,b\}$, so all these counts are measurable. Their mean
is $L_Np$. This gives the single-scale input for the dimension estimate.
\leanref{BeyondBox/SelbergArc/Variance}{45}{BeyondBox.SelbergArc.intervalCount_avg}
\leanref{BeyondBox/SelbergArc/Variance}{118}{BeyondBox.SelbergArc.SecondMoment.scaled}
\leanref{BeyondBox/SelbergArc/Variance}{94}{BeyondBox.SelbergArc.SecondMoment.intervals}
\leanref{BeyondBox/SelbergArc/Variance}{132}{BeyondBox.SelbergArc.SecondMoment.variance}

\paragraph{Interval approximation.}
The interval polynomials come from J.~D.~Vaaler,
\emph{Some extremal functions in Fourier analysis}, Bull.\ Amer.\ Math.\
Soc.\ (N.S.) \textbf{12} (1985), 183--216, Theorem~19,
\url{https://doi.org/10.1090/S0273-0979-1985-15349-2}.
The checked Lean implementation uses the local adaptation of the
CSLib Frontier interval development,
\url{https://github.com/cslib-community/cslib-frontier/tree/866dfc40e7c97b577ca6cb6142a04a68343f4e5d/CslibFrontier/Foundations/Analysis/SpecialFunctions}.

\subsection*{Joint maxima for list size and arc length}

The cutoff in the combined paper is $8c_J=(4+4\max(|a|,|b|))^{-1}$.
Write $\mathbb E$ for integration in the center $y$ against Lebesgue
measure on $[0,1)$. All the finite families of functions below are
bounded and measurable. The proof begins with integrated block
estimates. It is independent of how those estimates are obtained.

\begin{lemma}[Two dyadic axes]
Let $D(n,w)$ vanish on the two coordinate axes. Take
$0\le n\le 2^a$ and $0\le w\le 2^b$, with both variables integral.
Write $\Delta_{i,k}$ for the difference of the values at
$(k+1)2^i$ and $k2^i$ in the first variable and $\Delta'_{j,l}$
for its analogue in the second variable. Suppose that
\[
 \sum_{0\le k<2^{a-i}}\mathbb E
       |\Delta_{i,k}\Delta'_{j,l} D|^2\le B_j
\]
for every $0\le i\le a$, $0\le j\le b$, $0\le l<2^{b-j}$.
Then
\[
 \mathbb E\max_{n,w}|D(n,w)|^2
 \le (a+1)^2(b+1)\sum_{j=0}^b2^{b-j} B_j .
\]
\end{lemma}

\begin{proof}
Set $d_i=2^i\lfloor n/2^i\rfloor$. Then $d_0=n$ and $d_{a+1}=0$,
including the boundary case $n=2^a$. For each $i$ either
$d_i=d_{i+1}$ or $d_i=d_{i+1}+2^i$. In the second case the two
endpoints give one of the allowed blocks. For a function $F$ with
$F(0)=0$, telescope $F(d_i)-F(d_{i+1})$ and apply Cauchy--Schwarz.
This gives
\[
 \max_n |F(n)|^2 \le (a+1)\sum_{i=0}^a
          \sum_{0\le k<2^{a-i}}|\Delta_{i,k}F|^2 .
\]
Apply the same argument first to the length coordinate of $D$.
Maximize in $n$ by taking the maximum of each nonnegative summand.
For each resulting length cell use the displayed one-axis bound,
then integrate the finite sums. The input controls each list level
by $B_j$. Summing over the $a+1$ list levels and the $2^{b-j}$
length cells proves the claim.
\end{proof}
\leanref{BeyondBox/DyadicMax/Blocks}{59}{BeyondBox.DyadicMax.prefix_sq}
\leanref{BeyondBox/DyadicMax/Maxima}{91}{BeyondBox.DyadicMax.avg_sqMax_le}
\leanref{BeyondBox/DyadicMax/Grid}{65}{BeyondBox.DyadicMax.avg_gridMax_le}

\begin{proposition}[The two powers in the exceptional measure]
Let $X>0$ and let $P>0$ be the top length of a band. Take length
$wP/2^b$ at grid point $w$. For $q\le1$ put
\[
 H(v)=X^2v+X^{4-r}v^q .
\]
Suppose the block hypothesis of the lemma holds with
$B_j=A H(P/2^{b-j})$ and $A\ge0$. Then
\begin{align*}
 \frac{\mathbb E\max_{n,w}|D(n,w)|^2}{(X^2P)^2}
 &\le (a+1)^2(b+1)^2 A\\
 &\quad{}\cdot
       \left(X^{-2}P^{-1}+X^{-r}P^{q-2}(2^b)^{1-q}\right).
\end{align*}
For $s$ tests, covering all bands and directions, suppose each
$P\ge c X^{-t}$ and $2^b\le E X^\beta$ with $c,E>0$.
The measure of centers for which some test has
$|D(n,w)|>X^{-\beta} X^2P$ at any grid point is at most
\begin{align*}
 s(a+1)^2(b+1)^2 A
 \big(&c^{-1}X^{2\beta-2+t}\\
      &{}+c^{q-2} E^{1-q}
          X^{\beta(3-q)-r+t(2-q)}\big).
\end{align*}
\end{proposition}

\begin{proof}
At a fixed level with $L=2^{b-j}$ cells the total cost is
$L H(P/L)=X^2P+X^{4-r}P^q L^{1-q}$. It is largest for $L=2^b$.
After dividing by $(X^2P)^2$ the bound decreases with $P$.
Apply Chebyshev's inequality to each normalized maximum square
with threshold $X^{-2\beta}$. The union bound and the two endpoint
substitutions give the stated powers.
\end{proof}
\leanref{BeyondBox/DyadicMax/Profile}{57}{BeyondBox.DyadicMax.avg_gridMax_relative}
\leanref{BeyondBox/DyadicMax/Tail}{58}{BeyondBox.DyadicMax.joint_power_tail}

\begin{theorem}[Simultaneous one-sided rate from integrated blocks]
Let $F_z(n,p,y)$ be any finite family of one-sided counts of
nonnegative mass $M_n$, monotone in $p$ on $[0,1/2]$. Assume that
$M_0=0$, that the list at zero and counts of length zero vanish,
and that $n^2\le K M_n$ eventually for some $K>0$.
Fix $\mu\ge2$. For each $\kappa>\mu$ and $\eps>0$, suppose that
at all sufficiently large dyadic $X=2^m$, uniformly in $z$,
$0\le i\le m+1$, $u\ge0$, $v\ge X^{-2}$ and $u+v\le1/2$,
\begin{align*}
 &\sum_{0\le k<2^{m+1-i}}\mathbb E
       |\Delta_{i,k}(F_z(n,u+v,y)-F_z(n,u,y)-M_n v)|^2\\
 &\hspace{30mm}\le A_{\kappa,\eps} X^\eps
          \left(X^2v+X^{4-4/\kappa}v^{2/\kappa}\right).
\end{align*}
For almost every center $y$, simultaneously for every $c,t,\beta>0$
with
\[
 \beta < \frac{2(2+t)/\mu-2t}{3-2/\mu},
\]
all sufficiently large $n$, all $z$ and all $c n^{-t}\le p\le 1/2$
satisfy
\[
 \left|\frac{F_z(n,p,y)}{M_np}-1\right|
 \le 4(K+1)n^{-\beta}.
\]
The starting index may depend on $c,t,\beta$ and $y$.
\end{theorem}

\begin{proof}
The strict condition reads $(3\mu-2)\beta+(2\mu-2)t<4$.
It still holds with a slightly larger $\kappa$ in place of $\mu$.
Taking $q=2/\kappa$ and $r=4/\kappa$ makes the second power
exponent in the proposition negative. Its excess over the first
exponent equals $(1-q)(\beta+2+t)\ge0$. Choose $\eps>0$ small enough
to keep both powers negative after adding $\eps$.

For a fixed $c_0>0$, use $a=m+1$ and $b=\lceil\beta m\rceil$.
Then $X^\beta\le 2^b\le2X^\beta$. Test the band endpoints
$P=2^{-d-1}\ge c_0 X^{-t}$ with $0\le d\le 2m$. Since
$t+\beta<2$, every such band has finest width at least
$c_0 X^{-t-\beta}/2\ge X^{-2}$ eventually. On each band use
\[
 D(n,w)=F_z(n,wP/2^b,y)-M_n wP/2^b .
\]
Its mixed increments are exactly the block discrepancies in the
hypothesis. The list maximum, the length maximum and the number of
bands cost together at most a constant times $m^5$. The two resulting
geometric sequences times $m^5$ are summable. Borel--Cantelli gives
simultaneous success at every sufficiently late grid.

Every $c_0 X^{-t}\le p\le1/2$ lies in a tested band $P/2\le p\le P$
for all large $m$. At intermediate lengths, bracket $p$ by adjacent
grid points. Monotonicity bounds its discrepancy by the maximum
grid error plus $M_n P/2^b$. As $P\le 2p$, this gives
\[
 |F_z(n,p,y)-M_np|\le 2X^{-\beta}(X^2+M_n)p .
\]
Now take $c_0=c2^{-t}$ and $X\le n<2X$. The lower length
condition follows from $p\ge c n^{-t}$. Use $X^2\le K M_n$ and
$X^{-\beta}\le 2n^{-\beta}$, the latter because $\beta\le1$.
This proves the fixed-parameter assertion.

Intersect the full-measure sets for all admissible rational $t,\beta$
and all $c=1/(k+1)$ with $k\ge0$. The open linear inequality admits
slightly larger rational values of both exponents. Decrease $c$
to one of the tested values. These changes enlarge the length range
and improve the rate, so the same center works throughout.
\end{proof}
\leanref{BeyondBox/DyadicMax/Simultaneous}{88}{BeyondBox.DyadicMax.Counter.ae_all_rates}

\begin{corollary}[Quantitative arbitrary endpoints]
Let $s_n$ be nested finite index sets with $s_0=\varnothing$, each
index carrying a point on the circle, and suppose
$M_n=|s_n|\sim c_* n^2$ with $c_*>0$.
For dyadic $Y=2^a$ write $B_{i,k}=s_{(k+1)2^i}\setminus s_{k2^i}$.
Assume the fixed-level variance bound
\[
 \sum_{0\le k<2^{a-i}}\mathbb E
 \left|C(B_{i,k},y+[u,u+v)) - |B_{i,k}|v\right|^2
 \le C_{\theta,\eps}Y^\eps
       (Y^2 v+Y^{4-4\theta}v^{2\theta})
\]
for all $0<\theta<1/\mu$, $\eps>0$, all sufficiently large $Y$,
$0\le i\le a$, all $u$ and $Y^{-2}\le v\le1/2$.
Here $C$ counts the indicated entries with multiplicity.
For almost every $y$, for all exponent pairs in the theorem, all
$a_0<b_0$ and all $(a_0,b_0)\subseteq J\subseteq [a_0,b_0]$,
\[
 \sup_{n^{-t}\le\lambda\le (4+4\max(|a_0|,|b_0|))^{-1}}
 \left|\frac{C(s_n,y+\lambda J)}{M_n\lambda}-(b_0-a_0)\right|
 \ll_{c_*,a_0,b_0} n^{-\beta}
\]
eventually, with a starting index allowed to depend on the center,
exponents and endpoints.
\end{corollary}

\begin{proof}
Take $Y=2X$ and $\theta=1/\kappa$. The two one-sided counts
use $[0,p)$ and $[-p,0)$. The difference between lengths $u+v$
and $u$ is a count on $[u,u+v)$ or $[-u-v,-u)$, respectively.
Nestedness turns list increments into counts on the displayed
set differences. The preceding theorem now applies with $K=2/c_*$.

To pass from half-open intervals to every endpoint convention,
put $d=n^{-\beta}$, and bracket $J$ by the half-open intervals
$[a_0+d,b_0-d)$ and $[a_0-d,b_0+d)$. The cutoff keeps each
scaled endpoint within $[-1/4,1/4]$ once $d\le1$.
For the signed primitive at endpoint $x$, take the positive
one-sided count if $x\ge0$ and the negative of the other one-sided
count if $x<0$, both at length $|x|\lambda$. Its error after
normalizing by $M_n\lambda$ is $|x|$ times the relative one-sided
error. For $x=a_0\pm d$ and $a_0\ne0$ one has
$|a_0|/2\le|x|\le|a_0|+1$ eventually. The original rate therefore
controls both perturbed endpoints.

If $a_0=0$, the strict exponent condition gives
$(2\mu-2)(t+\beta)<4$. Choose a small $\gamma>0$ so that
$(t+\beta,\gamma)$ is admissible. Now $|x|\lambda\ge n^{-(t+\beta)}$.
The resulting bounded relative error is multiplied by
$|x|=n^{-\beta}$, which suffices. The same argument applies to $b_0$.
Subtract the two signed primitives and account for the change
$2d$ in interval length. This proof handles arbitrary endpoint
masses without a divisor multiplicity estimate.
\end{proof}
\leanref{BeyondBox/DyadicMax/Sides}{67}{BeyondBox.DyadicMax.ListVariance.estimates}
\leanref{BeyondBox/DyadicMax/Endpoints}{65}{BeyondBox.DyadicMax.SideRates.shifted}
\leanref{BeyondBox/DyadicMax/Intervals}{75}{BeyondBox.DyadicMax.ListVariance.ae_intervals}
\leanref{BeyondBox/DyadicMax/Main}{50}{BeyondBox.DyadicMax.ListVariance.ae_sup_rate}

At $\lambda=n^{-t}$ the absolute error against the exact mean is
$O(n^{2-t-\beta})$. For $\mu=2$ and $t=11/10$, take $\beta$ just
below $9/20$ to obtain $O(n^{9/20+\eps})$ for every $\eps>0$.
\leanref{BeyondBox/DyadicMax/Absolute}{68}{BeyondBox.DyadicMax.ListVariance.eleven_tenths}

\begin{remark}
The list-specific Fourier and arithmetic estimates enter through
the integrated block hypothesis. The finite maximal argument above uses the
\href{https://leanprover-community.github.io/mathlib4_docs/Mathlib/Algebra/Order/Chebyshev.html}{Mathlib finite square-sum inequality}.
The almost sure step uses Mathlib's
\href{https://leanprover-community.github.io/mathlib4_docs/Mathlib/Analysis/SpecificLimits/Normed.html}{polynomially weighted geometric series}
and
\href{https://leanprover-community.github.io/mathlib4_docs/Mathlib/MeasureTheory/OuterMeasure/BorelCantelli.html}{first Borel--Cantelli lemma}.
\end{remark}

\subsection{Exceptional centers for a fixed exponent}

Let $S_N$ be increasing finite sets of indices, let $\xi_i\in\R/\Z$,
and put $M_N=\#S_N$. Repetitions of a value $\xi_i$ are allowed.
Write $F_N(y,u,p)$ for the number of indices in $S_N$ with
$\xi_i\in y+[u,u+p)$ modulo one. The measure on the circle has total
mass one.

\begin{theorem}
Suppose that $M_N/N^2\to c>0$, that $\mu\ge 2$ is finite, and that for
every $0<\theta<1/\mu$ and $\eps>0$ one has
\[
 \int_0^1 |F_N(y,u,p)-M_Np|^2\,dy
 \ll_{\theta,\eps} N^\eps
 \bigl(N^2p+N^{4-4\theta}p^{2\theta}\bigr)
\]
uniformly for $u\in\R$ and $N^{-2}\le p\le 3/4$.
Fix $0<t<2/(\mu-1)$ and put $\delta_t=2(2+t)/\mu-2t$.
Outside a set of Hausdorff dimension at most
$\max(0,1-\delta_t/t)$, every interval $J$ with
$(a,b)\subseteq J\subseteq[a,b]$ and $a<b$ satisfies
\[
 \sup_{N^{-t}\le\lambda\le (4+4\max(|a|,|b|))^{-1}}
 \left|\frac{\#\{i\in S_N:\xi_i\in y+\lambda J\bmod 1\}}{M_N\lambda}
       -(b-a)\right| \longrightarrow 0 .
\]
\end{theorem}
\leanref{BeyondBox/MovingDimension/Dimension}{155}{BeyondBox.MovingDimension.upper_dimension_circle}

\begin{proof}
Take $D>\max(0,1-\delta_t/t)$ and choose
$\max(0,t(1-D))<d<\delta_t$. Since $0<\delta_t\le 2-t$, we may
choose $\theta<1/\mu$ close enough to $1/\mu$ and then $\eps>0$
small enough that
\[
 \eps-2+t\le-d,\qquad \eps-4\theta+t(2-2\theta)\le-d.
\]
For fixed $A,L>0$ and $p^{-1}\le LN^t$, the original lower cutoff on
$p$ holds eventually. Dividing the variance estimate by $(AN^2p)^2$
shows that the measure of centers with discrepancy at least $AN^2p$
is $O_{A,L}(N^{-d})$, uniformly up to $p=3/4$ and in the offset $u$.
\leanref{BeyondBox/MovingDimension/Decay}{27}{BeyondBox.MovingDimension.Variance.deviation_rate}

Fix $0<\eta\le1$, and consider a failure
$|F_N(x,u,p)-M_Np|\ge\eta cN^2p$ at $p\le1/2$. Put $r=\eta p/8$.
For $|x-y|\le r$, the interval based at $y$ with offset $u-r$ and
width $p+2r$ contains the original interval. The one with offset
$u+r$ and width $p-2r$ is contained in it. Since $M_N\le 2cN^2$
eventually, the change in either mean is at most $\eta cN^2p/2$.
Thus one modified interval, of width $q$ between $p/2$ and $3/4$,
has absolute discrepancy at least $(\eta c/4)N^2q$ at $y$. The
whole $r$-neighborhood of the failed centers lies in two sets
whose combined measure is $O_{\eta,L}(N^{-d})$.
\leanref{BeyondBox/MovingDimension/Neighborhood}{45}{BeyondBox.MovingDimension.neighborhood_mem}

We use a countable family of fixed ratios. Put $\gamma=1+\eta$,
$X=\gamma^j$ and fix $K>0$. Test $N=\lceil X\rceil,\lceil\gamma X\rceil$,
both $[0,p)$ and $[-p,0)$, and every $p=\gamma^{-i}$ with
$2\le\gamma^i\le8KX^t$. There are $O_{\gamma,K}(j)$ tests.
For each, the preceding argument applies with $L=8K$.
The common radius $R=\eta X^{-t}/(64K)$ satisfies $R\le r$.
Partition $[0,1)$ into $\lceil1/R\rceil$ equal cells. Each cell
meeting the failure set lies in the corresponding neighborhood
and has length between $R/2$ and $R$. Hence at most
$O_{\eta,K}(X^{-d}/R)$ cells are needed per test, giving total
$D$-power cost
\[
 O_{\eta,K,D}\bigl(jX^{t(1-D)-d}\bigr).
\]
This series converges over $j$ and the diameters tend to zero.
The formal proof uses the existing content with gauge
$R^D/(-\log R)^6$, bounded by $R^D$ for small $R$.
Its null sets have zero Hausdorff measure at every exponent
strictly above $D$. We may choose $D$ arbitrarily close to the
claimed bound.
\leanref{BeyondBox/MovingDimension/Cover}{124}{BeyondBox.MovingDimension.Variance.blocks}
\leanref{BeyondBox/MovingDimension/Dimension}{112}{BeyondBox.MovingDimension.hausdorff_null}

On passing to the countable family $\eta=1/(k+1)$ and
$K=1,2,\ldots$, almost every center for this gauge passes all
sufficiently late tests for each fixed pair. For
$X\le N<\gamma X$ and $p^{-1}\le KN^t$, $p\le1/4$, the two
adjacent tested widths bracket $p$ within a factor $\gamma$.
Indeed the larger reciprocal is at most $\gamma KN^t\le8KX^t$.
Monotonicity in both $N$ and $p$ bounds either one-sided count,
divided by $2cN^2p$, between
$(1/2-2\eta)/\gamma^3$ and $(1/2+2\eta)\gamma^5$ for
$\eta\le1/4$ and large $N$. Here $M_N/(cN^2)\to1$ and the upper
rounded sample size is eventually at most $\gamma^2N$.
Letting $\eta$ decrease proves uniform relative convergence to one
after division by $M_Np$.
\leanref{BeyondBox/MovingDimension/Interpolation}{54}{BeyondBox.MovingDimension.Grid.interpolate}
\leanref{BeyondBox/MovingDimension/Dimension}{62}{BeyondBox.MovingDimension.Variance.all}

For an endpoint $a\ne0$, take $p=|a|\lambda$ and $K\ge1/|a|$.
Use the positive one-sided count for $a>0$ and the negative of the
other count for $a<0$. The resulting signed count divided by
$M_N\lambda$ tends uniformly to $a$. At zero take the signed count
to be zero. Subtraction at the endpoints gives the conclusion for
half-open intervals. For $0<h<\min(1,(b-a)/2)$, bound $J$ between
$[a+h,b-h)$ and $[a-h,b+h)$. At the stated upper cutoff all four
dilated endpoints have absolute value at most $1/4$. Sending $h$ to
zero handles every choice of endpoints without a bound on individual
multiplicities. Finally, the quotient map from $\R$ to $\R/\Z$ is
$1$-Lipschitz and cannot increase dimension.
\leanref{BeyondBox/MovingDimension/Signed}{123}{BeyondBox.MovingDimension.AllWidths.intervals}
\leanref{BeyondBox/MovingDimension/Dimension}{80}{BeyondBox.MovingDimension.Regular.tendsto_sup}
\end{proof}

For the metric facts see the Mathlib contributors,
\emph{Hausdorff dimension}, in particular the theorem on Lipschitz
images, \url{https://leanprover-community.github.io/mathlib4_docs/Mathlib/Topology/MetricSpace/HausdorffDimension.html}.

\subsection{A converse for every center}

\begin{theorem}
Let $\alpha$ be irrational, let $\mu$ be its irrationality exponent,
and set $t_c=2/(\mu-1)$ with $t_c=0$ for $\mu=\infty$.
Assume $t>t_c$, or assume $t=t_c>0$ and
$\liminf_{q\to\infty}q^{2/t}\|q\alpha\|<\infty$.
For $w=n^2-m^2$ with $1\le m<n\le N$, or $w=uv$ with
$1\le u\le AN$, $1\le v\le CN$ and $A,C>0$ fixed,
for every center $y$ there is an $r>0$ for which the count in
$y+N^{-t}[-r,r]$ modulo one, divided by the list size times $N^{-t}$,
does not tend to $2r$.
\end{theorem}

\begin{proof}
For each $N$ write $(w_{N,i})_{i\in S_N}$ for the chosen list.
We use only the bound $|w_{N,i}|\le B N^2$ for a fixed $B>0$.
Write $M_N=|S_N|$ and let $C_N(y,r)$ count the indices with
$\|\alpha w_{N,i}-y\|\le r N^{-t}$, where $\|x\|$ denotes distance
to the nearest integer. Fix a center $y$ and put $y_N=y$.
We will find $s>0$ and a fixed $r\in\{s,2s,4s\}$ satisfying
\[
 \left|\frac{C_N(y_N,r)}{M_N N^{-t}}-2r\right|\ge\frac{2r}{3}
 \qquad\text{for infinitely many }N.
\]
The ratio is taken as zero for an empty list.

Dirichlet approximation supplies $a/q$ with $1\le q\le Q$ and
$|\alpha-a/q|\le 1/((Q+1)q)<q^{-2}$.
Irrationality forces these denominators to escape every finite set as
$Q\to\infty$. Thus $\mu\ge2$.
Allowing unreduced approximations gives the same supremum.
Indeed, if $p>1$ and $|\alpha-a/n|<n^{-p}$ along unbounded $n$,
reduce $a/n$ to $b/d$. Then $d\le n$,
$|\alpha-b/d|<d^{-p}$ and $|d\alpha-b|<n^{1-p}$.
Again $d$ escapes every finite set.
\leanref{BeyondBox/MovingObstruction/Threshold}{42}{BeyondBox.MovingObstruction.two_le_exponent}
\leanref{BeyondBox/MovingObstruction/Reduced}{61}{BeyondBox.MovingObstruction.exponent_eq_reduced}

For $t>t_c$ choose an approximation exponent strictly above $1+2/t$.
In the equality case use the given liminf. Either way there is an
$L>0$ and an unbounded sequence of $q$ with
$q^{2/t}|q\alpha-a|\le L$ for suitable integers $a$.
This follows from
\[
 q^{2/t}|q\alpha-a|=q^{1+2/t}|\alpha-a/q|.
\]
Conversely, such a bounded subsequence for $t>0$ forces
$\mu\ge1+2/t$, since one may decrease the exponent by any positive
amount to absorb the constant. Hence the two stated cases describe
exactly when this approximation condition holds.
\leanref{BeyondBox/MovingObstruction/Threshold}{94}{BeyondBox.MovingObstruction.converseRange_iff}

Choose $c>0$ so that $BLc^2\le1/100$, and put
$N=\lfloor c q^{1/t}\rfloor$, $s=c^t/12$, $d=sN^{-t}$.
Then $N\to\infty$, $qd\to1/12$, and eventually
$1/16\le qd\le1/8$. Every frequency $w$ in the list satisfies
\[
 |q\alpha w-aw|\le Lq^{-2/t} B N^2\le1/100.
\]
\leanref{BeyondBox/MovingObstruction/Scale}{69}{BeyondBox.MovingObstruction.grids_recur}

Fix any center $y$. Suppose there is a point in the window of
radius $d$. Compare it with any point in the window of radius $4d$.
Choose lifts relative to $y$ and multiply both by $q$, obtaining
$u,v$ with $|u|\le qd$ and $|v|\le4qd$. A lift $q(\alpha w-y-z)$
is within $1/100$ of $aw-qz-qy\in\Z-qy$. The two lattice points are at distance at most
$5qd+2/100<1$, so coincide. Consequently
$|v|\le qd+2/100<2qd$.
The counts at $2d$ and $4d$ agree, including their endpoints.
\leanref{BeyondBox/MovingObstruction/Geometry}{77}{BeyondBox.MovingObstruction.Grid.dichotomy}

If the smallest window is empty the claimed discrepancy holds there.
Otherwise the common normalized count at the other two windows
cannot lie within relative error strictly less than $1/3$ of both
$4s$ and $8s$, since the first bound would force it below
$16s/3$ and the second above that value. One of the three tests therefore
fails infinitely often.
\leanref{BeyondBox/MovingObstruction/Discrepancy}{62}{BeyondBox.MovingObstruction.recurrent_discrepancy}

Take $B=1$ or $B=AC$, respectively. The lists have sizes
$N(N-1)/2$ and $\lfloor AN\rfloor\lfloor CN\rfloor$, so both are
eventually nonempty. As $N^{-t}$
tends to zero it eventually lies below the cutoff for the resulting
interval. Hence the supremum in the assertion cannot tend to zero.
\leanref{BeyondBox/MovingObstruction/Concrete}{39}{BeyondBox.MovingObstruction.difference_failure}
\leanref{BeyondBox/MovingObstruction/Concrete}{48}{BeyondBox.MovingObstruction.product_failure}
\leanref{BeyondBox/MovingObstruction/Main}{48}{BeyondBox.MovingObstruction.centers_converse}
\end{proof}

The formal argument uses the Mathlib proofs of
\href{https://leanprover-community.github.io/mathlib4_docs/Mathlib/NumberTheory/DiophantineApproximation/Basic.html}{Dirichlet approximation}
and the
\href{https://leanprover-community.github.io/mathlib4_docs/Mathlib/NumberTheory/Transcendental/Liouville/LiouvilleWith.html}{Liouville approximation inequalities}.

\subsection{An upper estimate at every target center}

Write $\mathcal B(x)=(\log\log(10x))^{5/2}$ for $x\ge1$.
For a positive integer $w$ put
\[
 \Delta(w)=\sup_{s\in\R}\#\{d\mid w:s<\log d\le s+1\}.
\]
We use two published results as explicit hypotheses. The second gives
a route to the transfer estimate that allows arbitrary nonnegative
weights.

\begin{sourceclaim}[Mean of the divisor maximum]
For every integer $k\ge1$,
$\sum_{w\le k}\Delta(w)\ll k\mathcal B(k)$.
This is Theorem 1.1 of R. de la Bret\`eche and G. Tenenbaum,
\emph{Note on the mean value of the Erd\H os--Hooley Delta-function},
Acta Arith. \textbf{219} (2025), 379--394,
\href{https://doi.org/10.4064/aa250107-13-2}{doi:10.4064/aa250107-13-2},
with finitely many small $k$ absorbed in the constant.
\leanref{BeyondBox/Hooley/Transfer}{25}{BeyondBox.Hooley.Mean}
\end{sourceclaim}

\begin{sourceclaim}[Upper bound for equidistributed sequences]
Suppose $f\ge0$ and for each $\eps>0$ there exists $C_\eps>0$
such that, for coprime $m,r\ge1$,
\[
 f(mr)\le f(m)\min(2^{\Omega(r)},C_\eps r^\eps).
\]
Fix $a\ge1$ and $0<\xi<1$. If $Y\ge2$ and $\chi$ is nonnegative
on $[1,B]\cap\N$ with $B\le Y^a$ and
\[
 \left|\sum_{\substack{w\le B\\d\mid w}}\chi(w)-Y/d\right|
 \le Y^{1-\xi}\qquad (1\le d\le Y^\xi),
\]
then
\[
 \sum_{w\le B}\chi(w)f(w)
 \ll_{a,\xi,f}
 Y\prod_{p\le Y}(1-1/p)\sum_{w\le Y}\frac{f(w)}w .
\]
The product runs over primes.
\leanref{BeyondBox/Hooley/Transfer}{31}{BeyondBox.Hooley.CKPS}
\end{sourceclaim}

This input specializes Theorem 1.9 of S. Chan, P. Koymans,
C. Pagano and E. Sofos, \emph{Averages of multiplicative functions along
equidistributed sequences}, J. Number Theory \textbf{273} (2025), 1--36,
\href{https://doi.org/10.1016/j.jnt.2025.01.005}{doi:10.1016/j.jnt.2025.01.005}.
Use the density $h(d)=1/d$ of Example 1.8 and take both exponents in
Definition 1.6 equal to $\xi$, with relative error zero. Any omitted
fixed small primes change the product by a bounded factor.
For the finite specialization take the sequence of positive integers,
extend $\chi$ by zero outside $[1,B]$, and use this weight and mass $Y$
at parameter $T=1$. At every $T>1$ take the indicator of $[1,T]$
and mass $\lfloor T\rfloor$. Its divisibility counts have error at most
one, and its total mass tends to infinity. The theorem's constant depends
only on the fixed data and the uniform error bounds. The sequence form
is \leanref{BeyondBox/Hooley/Main}{30}{BeyondBox.Hooley.Families} and the finite specialization is
\leanref{BeyondBox/Hooley/Main}{44}{BeyondBox.Hooley.Families.finite}.

\begin{lemma}
Under the two inputs the preceding estimate with $f=\Delta$
gives $\sum_{w\le B}\chi(w)\Delta(w)\ll_{a,\xi}Y\mathcal B(Y)$.
\leanref{BeyondBox/Hooley/Transfer}{81}{BeyondBox.Hooley.transfer}
\end{lemma}
\begin{proof}
Every divisor of $mr$ is a product of a divisor of $m$ and one of $r$.
Each choice of the latter translates the unit interval in the logarithm,
so $\Delta(mr)\le\Delta(m)\tau(r)$. The inequalities
$\tau(r)\le2^{\Omega(r)}$ and $\tau(r)\ll_\eps r^\eps$
verify the required growth condition. Abel's inequality and the first
input give
\[
 \sum_{w\le Y}\Delta(w)/w
 \ll\mathcal B(Y)\sum_{w\le Y}1/w .
\]
The last sum is bounded by $\prod_{p\le Y}(1-1/p)^{-1}$ since its
expansion includes every positive integer up to $Y$.
\end{proof}

For later use put $D=N^s$ with $0<s\le1$. If $D\le Y\le N^4$,
$B\le N^4$ and the divisibility counts have error at most $Y/D$
for $d\le D$, the lemma applies with $a=4/s$ and $\xi=s/4$.
Indeed $Y^{s/4}\le D$ and $B\le Y^{4/s}$. Also
$\mathcal B(Y)\ll\mathcal B(N)$.
\leanref{BeyondBox/Hooley/Scale}{26}{BeyondBox.Hooley.scaled_transfer}

\begin{corollary}
Fix $0<\xi<1$. For $\mathcal W\subset[1,N^3]\cap\N$ and $Y>0$
assume $\#\{w\in\mathcal W:d\mid w\}=Y/d+O_A(YN^{-\xi})$
for all $1\le d\le N^\xi$. Then
$\sum_{w\in\mathcal W}\Delta(w)\ll_{\xi,A}Y\mathcal B(N)$.
\leanref{BeyondBox/Hooley/Scale}{120}{BeyondBox.Hooley.transfer_delta}
\end{corollary}
\begin{proof}
Take $D=N^{\xi/2}$. At $d=\lceil 2D\rceil\le3D$ the error is
at most $Y/(2d)$ for large $N$. The count is therefore a positive
integer at most $2Y/d$, which implies $D\le Y$. At $d=1$ the same
hypothesis gives $Y\le2\#\mathcal W\le N^4$. The indicator of
$\mathcal W$ now meets the scaled transfer conditions.
\end{proof}

\begin{theorem}
Fix $\eta,\delta>0$ and $C\ge1$. For $q\le N^{2-\delta}$,
$(a,q)=1$, $K\ge N^\eta$ and any integer $z$ one has
\[
 \sum_{z<r\le z+K}\#\{1\le i,j\le CN: aij\equiv r\bmod q\}
 \ll_{\eta,\delta,C}\frac{K N^2}{q}\mathcal B(N).
\]
\leanref{BeyondBox/Hooley/Global}{41}{BeyondBox.Hooley.consecutive_all}
\end{theorem}
\begin{proof}
Write $m=\lfloor CN\rfloor$, $B=m^2$. For $w\le B$ use the weight
\[
 \lambda_B(w)=1+\sum_{w\le k\le B}1/k .
\]
The restricted representations $ij=w$ have
$0\le\log m-\log i\le\log B-\log w$. Grouping by the integer
part of this difference shows that their number is at most
$(1+\log B-\log w)\Delta(w)\le\lambda_B(w)\Delta(w)$.
The last inequality follows on summing $\log(1+1/k)\le1/k$.
\leanref{BeyondBox/Hooley/Restricted}{69}{BeyondBox.Hooley.fibre_le}

Fix a half-open arc $I$ of length $0\le l\le1$ with $ql\ge N^\eta$.
Let $\chi(w)=\lambda_B(w)$ if $aw/q\bmod1\in I$ and zero otherwise.
By \leanref{BeyondBox/Arc/Progression}{39}{BeyondBox.Pairs.Arc.progression}, the number of multiples
of $d$ up to $k\le B$ satisfying the arc condition differs from
$kl/d$ by at most $E=4+3B/q+ql$. This includes $(d,q)>1$.
Summing first over the initial intervals in $\lambda_B$ proves
\[
 \left|\sum_{\substack{w\le B\\d\mid w}}\chi(w)-\frac{2Bl}{d}\right|
 \le E(2+\log B).
\]
\leanref{BeyondBox/Hooley/Weights}{87}{BeyondBox.Hooley.selected_progression}

Take $s=\min(1,\eta/2,\delta/2)$. Then $qD^2\le B$, $D^2\le ql$
and hence $E D^2\le8Bl$. Eventually $4(2+\log B)\le D$ and
$D\le Y=2Bl\le N^4$. The scaled transfer yields
$\sum_{w\le B}\chi(w)\Delta(w)\ll N^2l\mathcal B(N)$.
This bounds the product count on $I$.
\leanref{BeyondBox/Hooley/Rational}{110}{BeyondBox.Hooley.rational_arc}

For $K\le q$ take $I=[(z+1)/q,(z+K+1)/q)$ modulo one.
For $K\ge q$ a product occurs at most $1+K/q\le2K/q$ times.
Both descriptions count the prescribed targets with multiplicity.
For the finitely many remaining $N$, count at most $Km^2$ pairs
with a target specified, use $q\le N^2$ and
$\mathcal B(N)\ge\mathcal B(1)>0$, and increase the constant.
\end{proof}

\begin{corollary}
Let $\alpha$ be irrational with irrationality exponent $\mu$.
Fix $0<t<2/(\mu-1)$, $c>0$ and positive box parameters $A,B$.
On every arc of length $p\ge cN^{-t}$, either list
\[
 \alpha ij\quad(1\le i\le AN,\ 1\le j\le BN),\qquad
 \alpha(j^2-i^2)\quad(1\le i<j\le N)
\]
has $O_{\alpha,t,c,A,B}(N^2p\mathcal B(N))$ points, counting repetitions.
\leanref{BeyondBox/Hooley/Main}{115}{BeyondBox.Hooley.both_lists}
\end{corollary}
\begin{proof}
Use the square of side $CN$ with $C=\max(2,A,B)$, sending
$(i,j)$ in the second list injectively to $(j-i,j+i)$.
Choose $\mu<\kappa<1+2/t$ and $s>0$ satisfying
$(\kappa-1)(t+2s)=2-s$. Dirichlet approximation at
$Q=N^{2-s}$ gives a reduced $a/q$ with $q\le Q$
and $|q\alpha-a|\le1/Q$. The exponent bound gives $Q\le q^{\kappa-1}$
eventually, so $q\ge N^{t+2s}$. In particular
$qp\ge cN^{2s}\ge N^s$ and
\[
 |\alpha-a/q|C^2N^2\le C^2N^s/q\le p/2
\]
for all sufficiently large $N$. An arc from $u$ to $u+p$,
with either endpoint included or excluded, is covered after perturbation
by the half-open arc from $u-p$ to $u+2p$. Apply the rational arc
estimate with $\delta=\eta=s$ if $3p\le1$, and the size of the box
otherwise. For bounded $N$, the size of the square suffices because
$p\ge cN^{-t}$ and $\mathcal B(N)\ge\mathcal B(1)>0$.
At $\mu=2$ the symmetric arc of radius $s_0N^{-11/10}$
about zero therefore costs $O_{\alpha,s_0}(N^{9/10}\mathcal B(N))$
for every fixed $s_0>0$. This gives only an upper bound.
\leanref{BeyondBox/Hooley/Main}{133}{BeyondBox.Hooley.at_zero}
\end{proof}

The combined statement uses the exponent defined by reduced fractions
via \leanref{BeyondBox/MovingObstruction/Reduced}{61}{BeyondBox.MovingObstruction.exponent_eq_reduced}.
\leanref{BeyondBox/Hooley/Main}{164}{BeyondBox.Hooley.upper}

\paragraph{Putting the bounds together.}
For the two lists, \leanref{BeyondBox/Centers/Rates}{44}{Pairs.Centers.almost_all_centers},
\leanref{BeyondBox/Centers/Uniform}{35}{Pairs.Centers.uniform_centers} and \leanref{BeyondBox/Centers/Dimension}{36}{Pairs.Centers.centers_dimension}
give the rates and the dimension bound in Theorem~\ref{thm:moving-targets}.
For the converse use \leanref{BeyondBox/MovingObstruction/Main}{48}{MovingObstruction.centers_converse} and
\leanref{BeyondBox/MovingObstruction/Reduced}{61}{MovingObstruction.exponent_eq_reduced}. At $\mu=2$ and $t=11/10$
we obtain dimension at most $2/11$ and absolute error
$O(N^{9/20+\eps})$ at almost every center by
\leanref{BeyondBox/Centers/Eleven}{46}{Pairs.Centers.eleven_tenths_centers}. The every-center upper
estimate is \leanref{BeyondBox/Hooley/Main}{164}{Hooley.upper}. Neither argument decides whether zero
can be exceptional for an individual coefficient at this scale.

\subsection{Prescribing zero and the common frequency}

\src{Shared_Frequency} puts $P=q^{1/31}$, $H=P^{20+o(1)}$,
$K=P^{9+o(1)}$, $\lambda=H^2/q=P^{9+o(1)}$. For a unit $a$ put
\begin{align*}
 A(a;y)&=\frac1R\sum_{r=1}^R
   \#\{u\in I,\ y<v\le y+L:auv\equiv r\pmod q\},\\
 V_z(a)&=\sup_{I,L,R}\mathbb E_{y\bmod q}
                |A(a;y)-|I|L/q|^2,
\end{align*}
where $I$ is an interval inside $(z,z+H]$, $1\le L\le H$ and
$K/2\le R\le K$. The supremum is outside the expectation.
In the class $(u,q)=g$ write $u=gw$, $r=gj$, $Q=q/g$. Then
$v\equiv j\bar a\bar w\pmod Q$. After Fourier expansion in the second
translation, the two copies in the square have the same frequency.
This equality survives even for different targets $j,j'$. Estimating
the two copies separately discards that restriction.

A discrepancy $s\lambda$ with $0<s\le1$ persists for order $sH$
neighboring translations by lengthening the interval for an excess,
shortening it for a deficit. The mean changes by at most $s\lambda/8$
if the change is $\lfloor sH/8\rfloor$. Allowing doubled windows,
the variance cost for $sH\ge16$ is $\gg s^3(H/q)\lambda^2$.
The threshold for a fixed relative error is thus $P^{7+o(1)}$.

For every modulus, the draft gets $\sum_a V_z(a)\ll P^{31+o(1)}$
over units unconditionally for each fixed window. The same total
order holds for maximal absolute signed blocks restricted by a lower
bound on $|j-j'|$ and an upper bound on $(j,j')$. This needs a
separate proof because a subsum of a positive square can have either
sign. For any subset $\mathcal A$ of units the stronger bound is
\[
 \sum_{a\in\mathcal A} V_z(a)\ll
 P^{o(1)}\left(|\mathcal A|+P^{31/2}\sqrt{|\mathcal A|}\right).
\]
It uses Dirichlet GRH when $z=0$, and also the two-factor box
estimate for general $z$. Indeed for translated $w$ the frequency
calculation needs to count $w v\equiv t$ with $v$ in a short signed
interval and $t$ a unit. At the origin ordinary integer divisor
bounds suffice. This is the precise reentry of the box theory.

For $0<\theta<3/2$ the stronger estimate excludes at most
$P^{17+2\theta+o(1)}$ units above $P^{7-\theta}$ in a fixed window.
Covering the first translations by $P^{11+o(1)}$ doubled windows and
using persistence gives discrepancy $\ll\lambda P^{-\theta/3+o(1)}$
uniformly in both translations off $P^{28+2\theta+o(1)}$ units under
both hypotheses. A given irrational could repeatedly select exceptional
units. An unconditional construction instead chooses digits $1$ to
$32$ to pass finite rational tests. It yields a computable member and
a family of dimension at least $1-\log_2(17/16)>0.91$ satisfying
\[
 C_N(\alpha,[-sN^{-11/10},sN^{-11/10}])
 =sN^{9/10}+O_{\alpha,s}(N^{9/10-1/500})\qquad(s>0).
\]

The draft supplies a diagnostic for further work. For large prime $q$
and any unit $a$, take the full square and $R=K$ at the integer parts
of the indicated powers. Positive row weights $w_u=1\pm\delta b_u$
with opposite signs of $b$ on adjacent pairs, $0<\delta\le1/2$, can
satisfy $\max_I|\sum_{u\in I}(w_u-1)|\le2\delta$ while the variance
about their exact mean is $\gg\delta^2P^9$. Even $\delta=P^{-1}$
reaches the critical scale. Thus an estimate for arbitrary weights
with small interval discrepancy cannot by itself settle the universal
claim. A useful next step is to exploit the exact interval sum before
taking absolute values in the common-frequency expression, or to show
that successive convergents cannot keep selecting the exceptional
multipliers at the required scales. The universal $11/10$ theorem
and Truelsen's wider Conjecture 1.2 remain open here.

\subsection{A single frequency for all target pairs}

Fix $1\le r_0\le K\le H\le q$ with $HK\le q$. In a window
$(z,z+H]$ choose any subinterval $I$, $L\le H$ and $r_0\le R\le K$.
Write $e_m(x)=\exp(2\pi i x/m)$ and let
\[
 A(y)=\frac1R\sum_{u\in I}\sum_{v=1}^L\sum_{j=1}^R
       \mathbf{1}_{au(y+v)\equiv j\bmod q},\qquad
 V_z(a)=\max_{I,L,R}\frac1q\sum_{y\bmod q}
       \left|A(y)-\frac{|I|L}{q}\right|^2 .
\]
Here $a$ ranges over the units modulo $q$. The maximum lies outside the sum over $y$. A natural starting point $z$
suffices, since adding multiples of $q$ preserves all the counts.
Let $D\ge1$ dominate $\tau(n)$ and $1+4\log(1+n)$ for
$1\le n\le10q^2+1$ and suppose $H^2K\le Dq r_0^2$.
The arithmetic part of this loss can be taken to be $q^\eps$ for every
fixed $\eps>0$ and sufficiently large $q$.
\leanref{BeyondBox/CommonFrequency/Loss}{44}{BeyondBox.CommonFrequency.loss_eventually}

\begin{theorem}
For every modulus,
\[
 \sum_{a\in(\Z/q\Z)^\times}V_z(a)\le 88 D^{10}q .
\]
The corresponding total for the largest absolute signed block with
the two filters below is at most $80D^{12}q$.
\end{theorem}
\begin{proof}
Group rows by $g=(u,q)$ and put $Q=q/g$, $Z=\lfloor z/g\rfloor$,
$U=\lfloor(z+H)/g\rfloor-Z$, $M=\lfloor K/g\rfloor$.
Write $u=g(Z+w)$, $1\le w\le U$. The admissible targets are $gj$,
$j\le R/g$, and the second coordinate satisfies
$y+v\equiv\bar a j\overline{Z+w}\bmod Q$. Let $\mathcal S$ denote
the resulting pairs $(j,w)$, including the unit condition on $Z+w$.
The rounding error in replacing the number of available
$j$ by $R/g$ contributes at most
$L\min(g,R)(H/g+1)/q\le2H^2/q$ to the mean before division by $R$.
\leanref{BeyondBox/CommonFrequency/Strata}{87}{BeyondBox.CommonFrequency.row_split}
\leanref{BeyondBox/CommonFrequency/Bias}{75}{BeyondBox.CommonFrequency.bias_le}

With $J_L(k)=\sum_{v=1}^L e_Q(kv)$, the contribution of a single
stratum before division by $R$ has variance about its own mean equal to
\[
 \frac1{Q^2}\sum_{k\ne0\bmod Q}|J_L(k)|^2
 \left|\sum_{(j,w)\in\mathcal S}
        e_Q(-k\bar a j\overline{Z+w})\right|^2 .
\]
Indeed, expand the congruence and sum the square over $y$. The same
frequency survives in both copies, for every pair $j,j'$.
\leanref{BeyondBox/CommonFrequency/Fourier}{70}{BeyondBox.CommonFrequency.weighted_parseval}
\leanref{BeyondBox/CommonFrequency/Period}{66}{BeyondBox.CommonFrequency.class_energy}

We give the maximal argument using Fourier completion.
On a cyclic group of order $b=q+1$ the normalized coefficients of
any interval are majorized by $c(0)=1$ and
$c(i)=1/i+1/(b-i)$ for $0<i<b$. Their total is at most
$1+4\log(1+b)$. Complete each interval in $w,j$ and apply weighted
Cauchy to each transform. This gives a common envelope of weighted
full squares with total coefficient cost at most $D^4$. The twists
have absolute value one. Average over all $\bar a\bmod Q$ after
extending from units. Orthogonality in this variable forces
\[
 j(Z+w')\equiv j'(Z+w)\pmod T,\qquad T=Q/(k,Q).
\]
Only now discard the remaining twists.
\leanref{BeyondBox/CommonFrequency/Maximal}{116}{BeyondBox.CommonFrequency.maximal_sum}
\leanref{BeyondBox/CommonFrequency/Phase}{52}{BeyondBox.CommonFrequency.phase_collision}

For $j\ge j'$ the integer $b'=jw'+j'(U-w)$ lies in $[0,2jU]$
and is fixed modulo $T$. For fixed $b'$, coprimality after dividing
by $(j,j')$ fixes $w$ modulo $j/(j,j')$. Thus the two quotients
$\lfloor b'/T\rfloor$ and $\lfloor w/(j/(j,j'))\rfloor$
determine the pair. Using $M\le U$ and
$\sum_{j'\le j}(j,j')\le j\tau(j)$, the number of collisions is at
most $2MD(2U+4U^2M/T)$. Since $UM\le2Q$, this is at most
$20DUM(k,Q)$. The maximal square therefore costs at most
$20D^5 QUM(k,Q)$ on summing over the reduced multiplier.
\leanref{BeyondBox/CommonFrequency/Lines}{42}{BeyondBox.CommonFrequency.lines_card}
\leanref{BeyondBox/CommonFrequency/Aggregate}{100}{BeyondBox.CommonFrequency.translated_collisions}

For $1\le k<Q$, put $\omega(k)=Q/k+Q/(Q-k)$.
The elementary geometric bound gives $|J_L(k)|^2\le H\omega(k)$
and $\sum_k(k,Q)\omega(k)\le D^2Q$ by summing over divisors of $Q$.
Each inverse multiplier lifts at most $g$ times. The cost before
division by $R^2$ is at most $20D^7HgUM\le40D^7H^2K$ per stratum.
Use $(x+y)^2\le2x^2+2y^2$ for the rounding error, Cauchy over
the divisors, and $H^2\le Dqr_0$. This proves the stated total.
The formal statement allows independent choices of every interval
and length for each multiplier, so it applies to maximizers.
\leanref{BeyondBox/CommonFrequency/Translated}{56}{BeyondBox.CommonFrequency.variance_translated}
\leanref{BeyondBox/CommonFrequency/Average}{79}{BeyondBox.CommonFrequency.unconditional}

For the signed version restrict the expanded square to
$|j-j'|>\Delta$ and $(j,j')<G$, where $\Delta\ge0$ and $G$ is real. Its normalization is $R^2Q^2$.
One may select any subset of the nonzero frequencies. Fourier
expand the first filter on the group of order $4M+2$ by subtracting
a centered interval from one. For $M>0$ the total coefficient cost is
at most $2D$. Expand the second filter as
$\sum_{d\mid j,\,d\mid j'}c_d$ with
$c_d=\sum_{e\mid d}\mu(e)\mathbf{1}_{d/e<G}$.
This gives ordinary twisted squares on multiples of $d$.
Each surviving collision costs at most
$\sum_{d\mid j}\tau(d)\le D^2$. The three additional powers of $D$
and the factor two now follow by the same argument. Sum over
$g$ to bound the maximum over $g$.
\leanref{BeyondBox/CommonFrequency/Mirror}{41}{BeyondBox.CommonFrequency.target_pairs}
\leanref{BeyondBox/CommonFrequency/Mirror}{23}{BeyondBox.CommonFrequency.correlation_real}
\leanref{BeyondBox/CommonFrequency/Meet}{69}{BeyondBox.CommonFrequency.combined_filter}
\leanref{BeyondBox/CommonFrequency/SignedFlags}{80}{BeyondBox.CommonFrequency.signed_uniform}
\end{proof}

\subsection{Averages over arbitrary subsets}

Use two explicit inputs. The translated box input is
\[
 \#\{1\le w\le U,\ 1\le v\le X:(Z+w)v\equiv t\bmod T\}
 \le D(1+UX/T)
\]
for $1<T\mid q$, $U,X\le T$ and any unit $t\bmod T$. Only the
first interval is translated. At $Z=0$ this follows for $U,X\le q$
from the divisor bound. There are at most $1+UX/T$ choices of the
positive product, each with at most $D$ divisors. For $U>T$ and a unit
target, each $v$ has at most $2U/T$ partners for any $Z$.
The box input also follows from the existing product theorem on two
coordinates under its stated hypotheses. Embed $(v,w)$ as $(Z+w,v)$ in its integer sites with
side lengths $U,X$. The volume factor $(UX)^\eta$ costs at most
$q^{2\eta}$. Taking $\eta$ small absorbs this and the fixed constant
in any prescribed power of $q$.
\leanref{BeyondBox/CommonFrequency/Boxes}{126}{BeyondBox.CommonFrequency.rectangle_bound}
\leanref{BoxMoments/Counting/Products}{129}{BoxMoments.modular_hyperbola}
\leanref{BeyondBox/CommonFrequency/Bridge}{74}{BeyondBox.CommonFrequency.products_eventually}

The character input is
\[
 \left|\sum_{j=1}^X\chi(j)\right|\le D\sqrt X
 \qquad (T\mid q,\ X\le T,\ \chi\bmod T\text{ nonprincipal}).
\]
The analytic justification under Dirichlet GRH is external to Lean.
Granville and Soundararajan, \emph{Large character sums}, Theorem~2,
\url{https://arxiv.org/pdf/math/9903196}, bound this sum for large
$T$ by a constant times the number of $y$-smooth integers up to $X$,
where $y=(\log T)^2(\log\log T)^{20}$. For fixed $0<\xi<1/2$,
majorize their indicator by $(X/n)^{1/2+\xi}$ on the smooth numbers
$n\le X$ and extend the sum to all smooth numbers. The result is
\[
 X^{1/2+\xi}\prod_{p\le y}(1-p^{-1/2-\xi})^{-1}
 \le X^{1/2+\xi}\exp(O_\xi(y^{1/2-\xi})).
\]
Here $y^{1/2-\xi}=o(\log T)$, so $D=q^\eps$ suffices for all large
$q$ by taking $\xi<\eps/2$ and absorbing small $T$.
\leanref{BeyondBox/CommonFrequency/Operator}{27}{BeyondBox.CommonFrequency.CharBound}

\begin{theorem}
For $\mathcal A$ a set of $A$ units and $C=1032D^{11}$,
\[
 \sum_{a\in\mathcal A} V_z(a)\le C(A+\sqrt{qA})
\]
under the character input and, if $z\ne0$, the translated box input.
\end{theorem}
\begin{proof}
Write $k=d\ell$, $d=(k,Q)$, $T=Q/d>1$. Define
\[
 f(t)=\max_{\mathcal S}
 \left|\sum_{(j,w)\in\mathcal S}e_T(tj\overline{Z+w})\right|^2,
\]
where the maximum uses any subinterval in $w$ and a prefix in $j$,
with $(Z+w,Q)=1$. The collision estimate at modulus $T$
gives
\[
 \sum_{t\bmod T} f(t)\le4D^5UM(T+2UM)
     \le P_0,\qquad P_0=20D^5 QUM .
\]
At a unit $t$, the geometric bound for the $j$-sum involves the
two least positive representatives of $\pm t\overline{Z+w}$.
For each sign the number at most $X$ is at most $2D(1+UX/T)$
by the unit rectangle bound. Partial summation against
$\min(M,T/j)$ costs at most $2D(M+U\sum_{j\le T}1/j)$ per sign.
Thus $f(t)\le W=64D^4U^2$. Only this pointwise step needs a
translated box bound when $z\ne0$.
\leanref{BeyondBox/CommonFrequency/Peak}{70}{BeyondBox.CommonFrequency.peak_profile}
\leanref{BeyondBox/CommonFrequency/Cap}{36}{BeyondBox.CommonFrequency.peak_cap}

Put $p(j)=\mathbf{1}_{(j,T)=1}\sum_{a\in\mathcal A}f(\bar a j)$.
The sign can be dropped because $f(-t)=f(t)$. For an arbitrary subset use multiplicative characters modulo $T$.
The multiplicity of each inverse modulo $T$ is at most $q/T$,
so the sum of squared multiplicities is at most $qA/T$.
By multiplicative Parseval the squared Fourier norms of the inverse
multiplicity function and of $f$ restricted to the units are at most
$\varphi(T)qA/T$ and $\varphi(T)WP_0$ respectively. Separate the
principal character, use the character input on the rest, and apply
Cauchy. This gives
\[
 \sum_{j\le X}p(j)\le
 \frac{P_0AX}{\varphi(T)}+D\sqrt{XWP_0qA/T}.
\]
\leanref{BeyondBox/CommonFrequency/Mix}{61}{BeyondBox.CommonFrequency.mixing}
\leanref{BeyondBox/CommonFrequency/Mix}{97}{BeyondBox.CommonFrequency.inverse_multiplicity}

For $m_j=\min(H,T/j)$, the two signs and the geometric bound
cost at most $4\sum_{j\le T}m_j^2 p(j)$. A prefix bound
$c_0+c_1 X+c_2\sqrt X$ for $p$ transfers by summation by parts to
\[
 \sum_{j\le T}m_j^2 p(j)
   \le H^2c_0+
   (HTc_1+H\sqrt{HT}c_2)\sum_{j\le T}1/j .
\]
Indeed $1/\sqrt{j}$ has prefix sums at least $\sqrt X$, and
$m_j^2\le HT/j$ and $m_j^2/\sqrt j\le H\sqrt{HT}/j$.
Using $T/\varphi(T)\le D$, the resulting bound before division
by $Q^2R^2$ is
\[
 4D^2H(P_0 A+\sqrt{HWP_0qA}).
\]
The scale condition, $M\le K/g$ and $U\le 2H/g$ when $M>0$ give
\[
 HUM\le 2DQr_0^2,\qquad (HU)^3M\le8D^3Q^3r_0^4 .
\]
For the second inequality use $H^2\le Dqr_0$ twice and
$H^2K\le Dq r_0^2$ once. Thus the cost is
at most $512D^8Q^2r_0^2$ times the required factor
$A+\sqrt{qA}$. Summing over $d$ and $g$, Cauchy over strata and
the mean correction give $C$ as stated.
\leanref{BeyondBox/CommonFrequency/Prefix}{56}{BeyondBox.CommonFrequency.mixed_prefix}
\leanref{BeyondBox/CommonFrequency/Collapse}{30}{BeyondBox.CommonFrequency.scale_class}
\leanref{BeyondBox/CommonFrequency/Strong}{44}{BeyondBox.CommonFrequency.subset_average}
\end{proof}

\subsection{Persistence, two translations and finite rational tests}

Let $\lambda=H^2/q$. Suppose a discrepancy has absolute value at least
$s\lambda$ with $0<s\le1$. Take $x=sH/8$ and $j=\lfloor x\rfloor$.
For an excess, enlarge the length to $L+j$ and subtract $0,\dots,j$
from the start. For a deficit positivity implies $L\ge sH$, so use
length $L-j$ and add $0,\dots,j$ to the start. All the resulting
translations are distinct, their number is at least $x$, and the
expected count changes by at most $s\lambda/8$. The variance test at
this one new length, allowed up to $2H$, therefore costs at least
\[
     \frac{49}{512}s^3\frac{H}{q}\lambda^2 .
\]
Using the inclusive range handles even $x<1$.
\leanref{BeyondBox/CommonFrequency/Persistence}{66}{BeyondBox.CommonFrequency.persistence}
\leanref{BeyondBox/CommonFrequency/Exceptional}{69}{BeyondBox.CommonFrequency.cubic}

Apply the estimates with $2H$ in place of $H$. At a variance threshold
$B_0>C$, the number $n$ of failures in a fixed window satisfies
$nB_0\le88D^{10}q$ unconditionally. In the subset case apply the estimate to the
failures themselves to obtain
\[
 n(B_0-C)\le C\sqrt{qn},\qquad
 n\le C^2q/(B_0-C)^2 .
\]
A first interval of length at most $H$ whose starting point modulo
$q$ is $w$ lies in the doubled window beginning at
$H\lfloor w/H\rfloor$. This cover costs at most $q/H+1$ windows.
\leanref{BeyondBox/CommonFrequency/Exceptional}{28}{BeyondBox.CommonFrequency.flagged_size}
\leanref{BeyondBox/CommonFrequency/Excluded}{39}{BeyondBox.CommonFrequency.flagged_subset}
\leanref{BeyondBox/CommonFrequency/Cover}{49}{BeyondBox.CommonFrequency.both_translations}

Set $P=q^{1/31}$, $H=P^{20+o(1)}$, $K=P^{9+o(1)}$ and
$r_0=\lceil K/2\rceil$. In the cases stated above we may use
$D=P^{o(1)}$, since $(2H)^2 K/(qr_0^2)=P^{o(1)}$.
At $B_0=P^{7-\theta}$ with $0<\theta<7$ the exceptional count in the subset case is
$P^{17+2\theta+o(1)}$ at most. For $0<\theta<3/2$ the union over first windows
costs $P^{28+2\theta+o(1)}$ under both inputs, and the discrepancy
outside the union is $O(\lambda P^{-\theta/3+o(1)})$ for all first
and second translations. The formal power statements use any
$\eps>0$ in place of the final $o(1)$, uniformly for side exponents
in sufficiently small two-sided ranges. The exceptional set bound
alone gives no assertion about which multipliers occur as convergents
of a fixed irrational. The general exponent $11/10$ problem and the
wider Truelsen conjecture (Conjecture 1.2) remain open in the paper.
\leanref{BeyondBox/CommonFrequency/Allowances}{29}{BeyondBox.CommonFrequency.controlled_eventually}
\leanref{BeyondBox/CommonFrequency/Rates}{31}{BeyondBox.CommonFrequency.Controlled.subset_size}
\leanref{BeyondBox/CommonFrequency/Uniform}{64}{BeyondBox.CommonFrequency.uniform_eventually}
\leanref{BeyondBox/CommonFrequency/Translated}{68}{BeyondBox.CommonFrequency.TwoTranslations.integer}

For the construction by continued fractions, a narrow power range
suffices. Test the first window at zero of length
$2\lfloor q^{0.645}\rfloor$ with
$\lfloor q^{0.2906}\rfloor\le R\le \lfloor q^{0.2909}\rfloor$
and variance threshold $q^{1/5}$. With $D=q^{0.0001}$ the scale inequality follows from
$2(0.645)+0.2909<1.0001+2(0.2906)$. The number of failures is at
most $q^{0.802}$ for all sufficiently large $q$.
\leanref{BeyondBox/CommonFrequency/Scales}{66}{BeyondBox.CommonFrequency.blacklist_size_small}

Suppose $N^{1.551}/4\le q\le33N^{1.551}$ and $s/2\le t\le2s$ for
fixed $s>0$. Then $2N\le\lfloor q^{0.645}\rfloor$, and
$R=\lfloor tqN^{-1.1}\rfloor$ lies in the variance test range
for all sufficiently large $N$. For positive initial rectangles
of side lengths $u,v\le2N$, apply persistence with
$x=N^{0.99}/8$ and discrepancy $N^{1.99}/q$. The retained discrepancy
is at least half this size. Thus a failure would force
$32q^{3.2}\ge N^{4.97}$, impossible since $1.551\cdot3.2<4.97$.
Multiply back by $R$ and use $uv/q\le16N^{0.89}$ for the rounding
cost. For every unit $a$ passing the test,
\[
 \left|\#\{1\le i\le u,\ 1\le j\le v,\ 1\le k\le R:
             aij\equiv k\bmod q\}-tN^{-1.1}uv\right|
      \le(2s+16)N^{0.89}.
\]
This is the positive-residue input to the centered construction.
\leanref{BeyondBox/CommonFrequency/Range}{36}{BeyondBox.CommonFrequency.test_range}
\leanref{BeyondBox/CommonFrequency/Initial}{26}{BeyondBox.CommonFrequency.rectangle_small}
\leanref{BeyondBox/CommonFrequency/Center}{23}{BeyondBox.CommonFrequency.digit_test}

\subsection*{Constructing bounded continued fractions for the centred statistic}

Write $r_n=p_n/q_n$ for the convergents of $[0;a_1,a_2,\ldots]$,
with $(p_{-1},q_{-1})=(1,0)$ and $(p_0,q_0)=(0,1)$.
We give the common selection argument for C03 and C04, then specialize
it to the test at the centre zero in C03.

\begin{lemma}
Give each allowed digit a positive rational conditional probability.
At a node with current denominator $q$, let $C'$ be any of its
child cylinders. Suppose that $0<s\le 1$, $K\ge 1$ and
\[
             \nu(C')\le K(q^2)^{1-s}|C'|
\]
at every node. Here $\nu(C')$ denotes the probability of the
prefix and $|C'|$ its continued-fraction interval length.
Then the addresses whose limiting values are within $r$ of any
fixed point have Lebesgue outer measure at most $4Kr^s$.
Consequently any set of values whose addresses have positive outer
measure has Hausdorff dimension at least $s$.
\leanref{BeyondBox/DigitPath/Frost}{114}{BeyondBox.DigitPath.Law.Density.frost}
\leanref{BeyondBox/DigitPath/Dimension}{57}{BeyondBox.DigitPath.Law.Density.dimension}
\end{lemma}

\begin{proof}
Partition $[0,1)$ successively into half-open intervals in digit order
with these probabilities. The interval of addresses is distinct from
the geometric cylinder. If $p,q$ are the current numerator and
denominator and $b,d$ the preceding ones, the latter has chart
\[
        x\longmapsto (p+xb)/(q+xd),\qquad 0<x<1.
\]
The determinant has absolute value one. The chart is strictly
monotone and the interval has length $1/(q(q+d))$.
Child $j$ substitutes $1/(j+x)$, so siblings have disjoint
interiors. At depth $n$,
$2^n\le q(q+d)\le 2q^2$, by the recursion $q'=jq+d$.
Thus the closed intervals have a unique common point $\alpha$,
with $|\alpha-r_n|\le q_n^{-2}$.
Separation from every rational of smaller denominator implies
irrationality. Removing a digit effects the Gauss map, so the floor
of the reciprocal at step $n$ recovers $a_{n+1}$.
The recursion for the fractional part of the reciprocal agrees with
Mathlib's continued fraction of $\alpha$.
\leanref{BeyondBox/DigitPath/Cell}{102}{BeyondBox.DigitPath.Sound.volume_cell}
\leanref{BeyondBox/DigitPath/Nested}{87}{BeyondBox.DigitPath.Law.Valid.approx}
\leanref{BeyondBox/DigitPath/Standard}{48}{BeyondBox.DigitPath.Law.Valid.coefficients}

For $0<r<1$ stop when $q_n^{-2}\le r$. Depth is uniformly bounded
by the exponential estimate. A stopped interval meeting the test
window lies in the concentric window of radius $2r$.
Its parent satisfies $q^2<1/r$, hence the stopped address length is at
most $Kr^{s-1}$ times its geometric length. Disjoint interiors bound
the sum of the latter lengths by $4r$. For $r\ge1$ the result is
immediate. Apply the estimate to a point of each nonempty member
of any countable cover, using radii decreasing to its diameter.
Subadditivity bounds the sum of diameter powers from below by the
outer measure of the covered addresses divided by $4K$.
\end{proof}

For the alphabet $1,\ldots,B$ assign probabilities proportional
to child lengths. The retained fraction is
$Bq/((B+1)q+d)\ge B/(B+2)$.
If $(B+2)/B\le 2^\xi$ from depth $k$ on, with $0\le\xi<1$,
the ratio of address length to geometric length at depth $n+1$
is at most $3^k(2^{n+1})^\xi\le 2\cdot3^{k+1}(q_n^2)^\xi$.
The lemma applies with $s=1-\xi$, including variable alphabets.
For $B=32$ use
\[
       s_0=1-\log_2(17/16)>0.91,\qquad K=6.
\]
The strict inequality follows from $(17/16)^{100}<2^9$.
\leanref{BeyondBox/DigitPath/Length}{104}{BeyondBox.DigitPath.length_density}
\leanref{BeyondBox/DigitPath/ThirtyTwo}{40}{BeyondBox.DigitPath.density32}

\begin{lemma}
Consider countably many tests, each decided at a prescribed finite
depth from the rational convergent there. Let $c_i$ be the test's
unconditional failure probability. Suppose finite sets $T_m$ satisfy
\[
       \sum_{i\in E} c_i\le 2^{-m}
       \qquad(E\text{ finite},\ E\cap T_m=\varnothing).
\]
Almost every address fails only finitely many tests. Given effective
finite sets, tests and transition probabilities, one can also select
such a path deterministically.
\leanref{BeyondBox/DigitPath/Almost}{54}{BeyondBox.DigitPath.Law.Tail.almost}
\leanref{BeyondBox/DigitPath/Count}{78}{BeyondBox.DigitPath.Law.Tail.finite}
\end{lemma}

\begin{proof}
Failure events are finite unions of address intervals. The probability
of infinitely many failures is bounded by $2^{-m}$ for every $m$.
For the deterministic choice, write $F_E(v)$ for the conditional
expected number of failures in $E$ whose depths are at least the
depth of $v$. Compute this by summing the masses of failing
descendants and dividing by the mass of $v$. These are rational
calculations on finite trees.

At depth $n$, put $m=n+1+\sum_w b_w$, where $b_w$ is the reduced
denominator of the mass of child $w$. Thus
$2^{-m}/\nu(w)\le 2^{-n-1}$ for every child. Select the least digit
minimizing $F_{T_m}(w)$. For any finite $E$, the omitted
conditional charge at the selected child is at most $2^{-n-1}$.
For any other finite $G$, the current failures in $G$ plus the
chosen minimum are bounded by $F_{G\cup T_m}(v)$, since the
children's weighted average is at least their minimum.
Consequently past failures in $G$ plus future charge in $E$ stay
bounded by $F_{T_0}(\mathrm{root})+2$ uniformly over $E,G,n$.
Apply this to any finite collection of failures after their last
depth. Their total number is bounded. No comparison of infinite
real expectations is required.
\leanref{BeyondBox/DigitPath/Count}{41}{BeyondBox.DigitPath.Law.Tail.bound}
\end{proof}

\begin{theorem}
There is a family of dimension at least $s_0$, consisting of
irrationals with all partial quotients after the integer part
in $\{1,\ldots,32\}$, such that for every fixed $s>0$,
\[
 \#\{1\le m<n\le N:\ \|\alpha(n^2-m^2)\|\le sN^{-11/10}\}
   =sN^{9/10}+O_{\alpha,s}(N^{9/10-1/500}).
\]
Here $\|x\|$ is distance to the nearest integer. The family
contains a computable member.
\leanref{BeyondBox/DigitPath/Main}{24}{BeyondBox.DigitPath.centre_zero}
\leanref{BeyondBox/DigitPath/Statistic}{19}{BeyondBox.DigitPath.centredPairs_formula}
\leanref{BeyondBox/DigitPath/Statistic}{33}{BeyondBox.DigitPath.CentreLaw.error}
\end{theorem}

\begin{proof}
For a modulus $q\ge1$ take the finite list of units failing the
positive-residue test. For each interval in the first
$2\lfloor q^{0.645}\rfloor$ positions, each second length up to this
bound and each $R$ from $\lfloor q^{0.2906}\rfloor$ to
$\lfloor q^{0.2909}\rfloor$, compute the variance over the second
translation with its nominal mean. Its terms involve only counts and
rational arithmetic. Mark the unit when some variance has fifth power
greater than $q$. Floors of rational powers are obtained by bounded
integer searches. The exceptional estimate gives at most $q^{0.805}$
entries for all sufficiently large $q$.
\leanref{BeyondBox/DigitPath/RationalFlags}{64}{BeyondBox.DigitPath.exactList_eq}
\leanref{BeyondBox/CommonFrequency/Center}{23}{BeyondBox.CommonFrequency.digit_test}

Empty any list of size greater than
$q^{0.81}$, which affects only finitely many moduli. For a retained
numerator $a$ use the centres
\[
             (a/q+k)/j,\qquad -5\le k\le5,\quad
             j\in\{\pm1,\pm2,\pm4\}.
\]
Test whether $r_q$, the convergent at \emph{depth} $q$, lies within
$2/q^2$ of some such centre. Since $q_q\ge q$, failure places
$\alpha$ within $3/q^2$ of a centre. The first lemma bounds
the probability by
\[
  66 q^{0.81}\cdot 24(3/q^2)^{s_0}\le 5000q^{-1.01}.
\]
The tail after $(500000\cdot2^m)^{100}$ is at most $2^{-m}$
by integral comparison. Apply the second lemma and the dimension
bound to the family of values of paths that fail at most finitely
many of the tests.
\leanref{BeyondBox/DigitPath/Family}{31}{BeyondBox.DigitPath.family32_dimension}

The selected path has rational approximations of error
at most $2^{-m}$ from $m+1$ digits. This procedure need not be
efficient.
\leanref{BeyondBox/DigitPath/Risk}{21}{BeyondBox.DigitPath.charge32}
\leanref{BeyondBox/DigitPath/Risk}{51}{BeyondBox.DigitPath.tail32}
\leanref{BeyondBox/DigitPath/Plain}{18}{BeyondBox.DigitPath.centreCoefficient_error}

If $jr_n$ reduces modulo one to $a/q$, then
$q\le q_n\le4q$ and $r_n$ equals one of the listed centres
whenever $a$ is marked. Indeed $r_n\in[0,1]$, so the indicated
shifts suffice. Also $|r_q-r_n|\le2/q^2$. Thus every late
convergent passes the variance test at all six signed dilates.
\leanref{BeyondBox/DigitPath/Good}{54}{BeyondBox.DigitPath.eventually_pass}

Choose the first $q_n\ge N^{1.551}$. The preceding denominator
gives $q_n\le33N^{1.551}$ and every reduced denominator lies in
$[N^{1.551}/4,33N^{1.551}]$. In this range the positive-residue
test gives absolute error $O_s(N^{0.89})$ on every initial
rectangle of sides at most $2N$, uniformly for radii
$s'N^{-1.1}$, $s/2\le s'\le2s$. Meanwhile
$|\alpha-r_n|\le N^{-3.102}$. These are the hypotheses of the
six-dilate polygon transfer with $\sigma=1.1$, $\rho=0.01$ and
$\nu=0.002$, proving the claimed power saving.
\leanref{BeyondBox/DigitPath/Return}{41}{BeyondBox.DigitPath.approx32}
\leanref{BeyondBox/ApproxPath/Transfer}{72}{BeyondBox.ApproxPath.ApproxTest.pair}
\end{proof}

The supporting Mathlib results are documented in
\href{https://leanprover-community.github.io/mathlib4_docs/Mathlib/Algebra/ContinuedFractions/Computation/Translations.html}{Continued-fraction recursions},
\href{https://leanprover-community.github.io/mathlib4_docs/Mathlib/Topology/MetricSpace/HausdorffDimension.html}{Hausdorff dimension}
and
\href{https://leanprover-community.github.io/mathlib4_docs/Mathlib/Analysis/SumIntegralComparisons.html}{Comparing sums and integrals}.

\subsection{Adjacent weights in the translated row}

Let $P=q^{1/31}$, $H=\lfloor P^{20}\rfloor$, $K=\lfloor P^9\rfloor$.
Here $q$ is prime and $a\ne0\bmod q$.
For real weights $b$ put
\[
 \begin{aligned} A_b(y)&=\frac1K\sum_{u=1}^H b_u\sum_{r=1}^K
  \#\{1\le v\le H: au(y+v)\equiv r\bmod q\},\\ V(b)&=\frac1q\sum_{y\bmod q}\left|A_b(y)-\frac Hq\sum_{u=1}^H b_u\right|^2 .\end{aligned}
\]
Each pair $(u,r)$ determines one residue for $y+v$, which gives the
displayed mean. Write $c=-a^{-1}$, $x_u=c/u$ in $\F_q$ and
$|x|_q$ for the least absolute value of an integral representative.
Use $e_q(z)=\exp(2\pi i z/q)$ and put
\[
 I_m(x)=\sum_{r=1}^m e_q(rx),\qquad
 S_b(t)=\sum_{u=1}^H b_u e_q(t x_u),\qquad
 F_b(k)=\sum_{u=1}^H b_u I_K(kx_u)=\sum_{r=1}^K S_b(kr).
\]
By character orthogonality and Parseval in $y$,
\[
 V(b)=\frac1{K^2q^2}\sum_{k\ne0}|I_H(k)|^2 |F_b(k)|^2 .
\]
The formalization uses $c$ as the multiplier in the Fourier
expression. The congruence interpretation is
\leanref{BeyondBox/AdjacentWeights/Fourier}{66}{BeyondBox.AdjacentWeights.row_formula} and the centering and identity are
\leanref{BeyondBox/AdjacentWeights/Fourier}{106}{BeyondBox.AdjacentWeights.centered_zero} and
\leanref{BeyondBox/AdjacentWeights/Fourier}{43}{BeyondBox.AdjacentWeights.parseval}.

\begin{theorem}
For all sufficiently large primes and every $a$, one can choose opposite
signs on $(2j-1,2j)$, with a final unpaired index given weight zero,
such that
\[
 V(b)\ge P^9/4096000000\gg H^4/(q^2K).
\]
For $0<\delta\le 1/2$ one choice of $w=1\pm\delta b$ has positive
entries, discrepancy $\left|\sum_{u\in I}(w_u-1)\right|\le2\delta$
on every interval $I\subseteq[1,H]$, and
$V(w)\ge\delta^2P^9/4096000000$.
\end{theorem}

\begin{proof}
Take $X=\lfloor P^{11}/6\rfloor$ and $Z=16P^{22}$.
These constants make the real part of $I_H(k)$ at least $H/2$
for $1\le k\le X$. For any $x$ the number $M$ of these $k$ with
$|kx|_q\le q/(12K)$ is at least $P^2/400$. To see this, distribute
the residues $ix$ for $1\le i\le X$ into $12K$ equal arcs.
From any fixed element of a nonempty arc, every other element of that
arc gives an index difference $\pm k$ of the indicated kind.
Thus $X\le12K(1+2M)$ and the bound follows for large $P$.

We give the argument excluding many simultaneous returns. For each
$1\le u<H$, count positive pairs $(k,z)$ with $k\le X$, $z\le Z$,
$z\equiv kx_u$ and $|kx_{u+1}|_q\le Z$. We will discard the $u$ with
at least $P^2/10000$ such pairs, for each of $c$ and $-c$.
Suppose first there are two pairs $(k,z),(l,w)$ with $kw\ne lz$.
Choose signed lifts $v,t$ of $kx_{u+1},lx_{u+1}$ of size at most $Z$.
Then
\[
 (h,n,m)=\frac1q(zt-wv,\;vl-tk,\;kw-lz)
\]
is integral. Indeed, writing $z=\alpha k+qA$, $w=\alpha l+qB$,
$v=\beta k+qC$, $t=\beta l+qD'$ with integral lifts
$\alpha,\beta$ of $x_u,x_{u+1}$ gives $n=Cl-D'k$, $m=kB-lA$ and
$h=-\alpha n-\beta m+q(AD'-BC)$. In particular,
\[
 h u(u+1)+cn(u+1)+cmu\equiv0\bmod q,\quad
 |h|\le512P^{13},\quad |n|,|m|\le32P^2 .
\]
Here $m$ is nonzero even modulo $q$. The quadratic is nonzero since a
zero polynomial forces first $h$, then $n$ and then $m$ to vanish.
There are at most two roots per triple and only $O(P^{17})$ triples.
This counts all nonparallel projections at once. No minimum-area
selection is necessary.
\leanref{BeyondBox/AdjacentWeights/Cross}{79}{BeyondBox.AdjacentWeights.cross_bound}
\leanref{BeyondBox/AdjacentWeights/Cross}{187}{BeyondBox.AdjacentWeights.exceptional_card}

In the remaining case the $N$ projected pairs are on one ray.
Among all positive solutions of $z\equiv kx_u$ on this ray in the
box take $(k_0,z_0)$ with least $k_0$. Positive differences along the
ray are again solutions in the box. Consequently the quotients
$\lfloor k/k_0\rfloor$ are distinct positive integers and each is at
most both $X/k_0$ and $Z/z_0$. Thus $Nk_0\le X$ and $Nz_0\le Z$,
even when the observed set omits the first solution.
If $N\ge P^2/10000$, then $k_0\le10000P^9$ and $z_0\le160000P^{20}$.
For fixed $k_0$ the product $uz_0\equiv ck_0$ has $O(P^9)$ possible
values. Each has $q^{o(1)}$ divisors, so the discarded set has
size $O(P^{18+o(1)})$. The divisor bound here is the
uniform bound up to $q^2$ supplied by \leanref{BoxMoments/Lines/Size}{22}{BoxMoments.Lines.divisor}.
The finite proof uses the weaker bound $P$ at this step.
\leanref{BeyondBox/AdjacentWeights/Ray}{70}{BeyondBox.AdjacentWeights.first_hit}
\leanref{BeyondBox/AdjacentWeights/Joint}{150}{BeyondBox.AdjacentWeights.few}

Splitting the first lift by sign, the two exclusions leave at least
$P^2/1000$ frequencies on each of at least $P^{20}/8$ odd indices $u$
with $|kx_u|_q\le q/(12K)$ and $|kx_{u+1}|_q>Z$.
On these frequencies the cosine bound gives $\Re I_K(kx_u)\ge K/2$,
while the geometric bound gives $|I_K(kx_{u+1})|\le2q/Z=P^9/8$.
Writing $d_{j,k}=\Re(I_K(kx_{2j-1})-I_K(kx_{2j}))$, each such pair
therefore has $M_j=\sum_{k\le X}d_{j,k}^2\ge P^{20}/64000$.
\leanref{BeyondBox/AdjacentWeights/Contrast}{124}{BeyondBox.AdjacentWeights.contrast_energy}

Average over signs $e_k$ common to all pairs and put
$L_j=\sum_k e_k d_{j,k}$. Adding one sign at a time gives
$\mathbb E L_j^2=M_j$ and $\mathbb E L_j^4\le3M_j^2$ by expansion.
For $R=\sqrt{M_j}$ the inequality
$9R^2 t^2\le27R^3|t|+t^4$ follows by splitting at $|t|=3R$.
Averaging yields $\mathbb E |L_j|\ge R/5$. Hence one common
choice gives $\sum_j |L_j|\ge P^{30}/16000$.
Taking $b_{2j-1}=\operatorname{sgn}(L_j)$ with sign $+1$ at zero
and $b_{2j}=-b_{2j-1}$ gives
\[
 P^{30}/16000\le\sum_{k=1}^X e_k\Re F_b(k)
 \le \sqrt{X\sum_{k=1}^X|F_b(k)|^2}.
\]
The lower bound for $I_H$, $X\le P^{11}$ and Parseval give the claimed
constant. The parallelogram identity averages the two perturbed
variances to $V(1)+\delta^2 V(b)$. An interval can cut only two pairs.
\leanref{BeyondBox/AdjacentWeights/Perturb}{98}{BeyondBox.AdjacentWeights.eventual_obstruction}
\end{proof}

At $\delta=P^{-1}$ this gives $V(w)\ge P^7/4096000000$.
Consequently interval discrepancy of size $O(P^{-1})$ does not give
a uniform $o(P^7)$ bound on the weighted variance. The argument leaves
the unweighted interval problem open. It gives no conclusion about
repeated selection of exceptional multipliers by convergents, the
universal $11/10$ claim or the full Truelsen conjecture.

\paragraph{Sources.}
This is the diagnostic in \emph{Beyond Box Congruences}, the subsection
on prescribing zero and the common frequency. The proof uses the
adjacent-denominator argument in \emph{Shared frequencies in averages
of modular hyperbolas and the role of interval weights} with the direct
cross-product count above. The implementation uses Mathlib's
\href{https://leanprover-community.github.io/mathlib4_docs/Mathlib/Analysis/SpecialFunctions/Complex/CircleAddChar.html}{additive characters of cyclic groups}
and
\href{https://leanprover-community.github.io/mathlib4_docs/Mathlib/NumberTheory/Divisors.html}{finite sets of divisors}.

\section{Extreme gaps and simultaneous factorizations}

\subsection*{Minimum circular spacings of quadratic dilates}

For a real irrational root $\alpha$ of $A X^2+B X+C$ with
$A,B,C\in\Z$ and $A>0$, put
\[
 D=B^2-4AC,\qquad F(p,q)=Ap^2+Bpq+Cq^2 .
\]
Write $m$ for the minimum of $|F|$ on nonzero integer vectors and
$m_*$ for the corresponding minimum restricted by $q\not\equiv2\bmod4$.
For $1\le i<j\le N$ use the circular distance
$\|\alpha(j^2-i^2)\|$ from the nearest integer. Denote the least such
distance by $\Delta_\alpha(N)$ and its number of attaining pairs by
$R_\alpha(N)$.

\begin{theorem}
For every $N\ge2$ one has $\Delta_\alpha(N)\asymp_\alpha N^{-2}$.
Moreover
\[
   \frac{m}{\sqrt D}\le\frac{m_*}{\sqrt D}
   \le \liminf_{N\to\infty}N^2\Delta_\alpha(N)
   \le\frac A{\sqrt D}.
\]
If $m=A$, including the monic case, there is a strictly increasing
sequence of $N$ along which $N^2\Delta_\alpha(N)\to A/\sqrt D$ and
\[
  \log\log R_\alpha(N)\ge
       (\log 2-o(1))\frac{\log\log N}{\log\log\log N}.
\]
\end{theorem}

\begin{proof}
The polynomial equation gives $\sqrt D=|2A\alpha+B|$, an irrational
positive number. Both minima exist and lie between $1$ and $A$, since
the form never vanishes away from the origin and $F(1,0)=A$.
For $e=|\alpha q-p|$ the factorization
\[
 F(p,q)=(p-\alpha q)\big(A(p-\alpha q)+(2A\alpha+B)q\big)
\]
gives $|F(p,q)|\le e(\sqrt D\,|q|+Ae)$. A difference of two squares
avoids $2\bmod4$. Applying this estimate at a minimizing pair and using
$e\le1/2$ gives
\[
 m_*\le N^2\Delta_\alpha(N)
               \left(\sqrt D+\frac A{2N^2}\right).
\]
This proves the lower estimates.

Let $E=x_1+y_1\sqrt d$ be a positive norm-one Pell unit with
$x_1>1$, $y_1>0$ and write $E^k=x_k+y_k\sqrt d$.
Take $d=D$. For $k\ge1$,
\[
 q_k=4Ax_ky_k=2Ay_{2k}
        =(Ax_k+y_k)^2-(Ax_k-y_k)^2.
\]
The smaller index is positive since $x_k>y_k$. The integer
$p=-By_{2k}\pm x_{2k}$ with sign chosen according to $2A\alpha+B$
has $|\alpha q_k-p|=E^{-2k}<1/2$ since $E>2$. Hence this is
the nearest-integer error. Also
\[
   4\sqrt d\,x_ky_k=E^{2k}-E^{-2k}.
\]
Hence $q_k|\alpha q_k-p|\le A/\sqrt D$. At large $N$ take $k$ with
$(A+1)E^k\le N<(A+1)E^{k+1}$. This proves the uniform upper estimate
since $E^k/2\le Ax_k+y_k\le(A+1)E^k$. These inequalities also
bound the ratio of consecutive upper indices by $2(A+1)E$.
Smaller $N$ obey the same estimate after enlarging the constant.

\emph{Biasing both factors.}
To keep all representations oriented in the same direction we construct a single odd $h_0$ and positive integers $r,s$ such that
$r\mid x_{h_0}$, $s\mid y_{h_0}$ and, for a prescribed $\delta>0$,
\[
 \delta\le C_0=\log(A\sqrt d)+2\log(s/r)\le2\delta .
\]
For this, choose a large odd $t$, put $x=x_t$ and use
\[
 R=4x^2-3,\quad S=4x^2-1,\quad
 x_{3t}=xR,\quad y_{3t}=y_tS.
\]
Both $R,S$ are odd, and $0<2\log(S/R)\le4/R$.
Starting at $\log(A\sqrt d)-2\log x\le0$, take the first number
of steps $i$ of length $2\log(S/R)$ reaching $\delta$.
Set $r=xR^i$, $s=S^i$.

To justify the simultaneous divisibilities, the Pell recurrence
gives, for $m=2j+1$,
\[
 x_{mu}=x_u\big((-1)^jm+x_u v\big),\qquad
 y_{mu}=y_u\big(m+y_u w\big)
\]
with integers $v,w$. Indeed, the identities
$x_{n+2u}=-x_n+2x_ux_{n+u}=x_n+2d y_uy_{n+u}$ give
$x_{2ju}\equiv(-1)^j\bmod x_u$ and
$x_{2ju}\equiv1\bmod y_u$. Substitution in the first identity
and in $y_{n+2u}=y_n+2y_ux_{n+u}$ proves the formulas by induction.
Thus each odd multiple preserves both divisibilities. Multiplying
the index by $RS$ gains a factor $R$ in the first coordinate and $S$
in the second. Iterating from $3t$ gives the promised $h_0$.
For every odd multiple $h$ of $h_0$, start with the integers
\[
 U_0=A(x_h/r)s,\qquad V_0=(y_h/s)r.
\]

\emph{Independent allocations.}
Let $L$ be a product of $n$ distinct odd primes, $\mathcal D$ its
set of divisors, $J=|\mathcal D|=2^n$, and $k=hL$. For each odd
$e>1$ define
\[
 X_e=\left|E^{-h\varphi(e)}\Phi_e(-E^{2h})\right|,
 \qquad
 Y_e=\left|E^{-h\varphi(e)}\Phi_e(E^{2h})\right|.
\]
Take $X_1=x_h$ and $Y_1=y_h$. The polynomial product over divisors
of $l$ is $T^l-1$, and $\sum_{e\mid l}\varphi(e)=l$.
Substituting the two arguments and correcting the factor at $1$
therefore gives, for odd $l$,
\[
 \prod_{e\mid l}X_e=x_{hl},\qquad \prod_{e\mid l}Y_e=y_{hl}.
\]
Each factor lies in $\Z[\sqrt d]$ because $E^{-1}=x_1-y_1\sqrt d$.
By induction on $l$, it becomes an ordinary integer after
multiplication by a nonzero integer, the product of the factors
at proper divisors. Irrationality of $\sqrt d$ then forces its
radical coefficient to vanish. All factors are positive.

For each $e>1$ in $\mathcal D$, independently assign one factor
of $(X_e,Y_e)$ to each side of $(U_0,V_0)$ to form $U,V$.
Thus $4UV=q_k$. Put $z=E^{-2h}$, $K_l=\log(1-z^l)-\log(1+z^l)$ and
\[
 f_e=\log(Y_e/X_e)+{\bf1}_{e=1}\log\sqrt d.
\]
The product identities give $\sum_{e\mid l}f_e=K_l$.
M\"obius inversion yields
\[
 \log(U/V)=C_0+\sum_{l\mid L} c_l K_l,\qquad
 c_l=\sum_{l\mid e\mid L}\sigma_e\mu(e/l),
\]
where $\sigma_e=1$ for assigning $Y_e$ to $U$ and $-1$ otherwise,
with $\sigma_1=-1$. For $0<z\le1/2$,
$z^l\le |K_l|\le4z^l$. Since $|c_l|\le J$, the correction to $C_0$
has absolute value at most $4J^2z$.

Distinct allocations have different coefficient vectors. At the
largest changed divisor the difference is the difference of the
two signs. Now take the least $l$ where the coefficients differ.
Its contribution to the logarithmic difference has absolute value
at least $z^l$, and the other terms together have absolute value
at most $8J^2z^{l+1}$. Thus $8J^2z<1$ proves distinctness.

\emph{Putting all pairs at the minimum.}
Take $0<\rho\le1/4$, set $\delta=\log(1+\rho)/3$ and require
$8J^2z<\min(\delta,1)$. The bias then gives $1<U/V\le1+\rho$
for every allocation, so $0<U-V<U+V$ and
$(U+V)^2\le(1+\rho)q_k$. Taking $N$ to be the maximum $U+V$
gives $q_k\le N^2\le(1+\rho)q_k$ and at least $2^{J-1}$
distinct admissible pairs $(U-V,U+V)$.

Suppose $q=q_k$ and $e=|\alpha q-p|$ satisfy
$qe\le m/\sqrt D$ and $16Ae^2\le m$.
For any $0<q'\le5q/4$ and $|\alpha q'-p'|\le e$, the norm
estimate gives
\[
 15m/16\le e\sqrt D\,q,\ e\sqrt D\,q'\le5m/4 .
\]
Consequently $e\sqrt D\,|q'-q|\le5m/16$.
If the two vectors differed, applying the same estimate to their
difference would give
$m\le 2e\sqrt D\,|q'-q|+4Ae^2\le14m/16$.
Thus every constructed pair attains the actual minimum when $m=A$
and $q$ is large enough.

\emph{The size of the family.}
Use the odd primes at most $w$ and $h=(2w+1)h_0$.
Then $8J^2z\le 8\cdot4^{-w}$ and the prime number theorem gives
$\log L\sim w$, hence $\log k\sim w$. The inequalities
$E^k\le q_k\le N^2\le8AE^{2k}$ give $\log\log N\sim w$.
Since $n\log w\ge\log L$, the pair count gives the claimed constant
in $\log\log R_\alpha(N)$. More explicitly, for each fixed
$0<\eta<1$ the estimates yield
\[
 \eta^4\log 2\,\frac{\log\log N}{\log\log\log N}
      \le\log\log R_\alpha(N)
\]
at sufficiently large stages. Choosing $\rho\to0$ and $\eta\to1$
and extracting increasing indices proves the simultaneous assertions.
For arbitrary $m$ the constructed pairs still give
$N^2\Delta_\alpha(N)\le(1+\rho)A/\sqrt D$, proving the upper liminf.
\end{proof}

\begin{proposition}
The liminf at $\sqrt2$ is $1/(2\sqrt2)$. At $\sqrt2/3$ one has
$m=1$, $m_*=2$, giving the lower bound $2/\sqrt{72}$.
\end{proposition}
\begin{proof}
The monic case gives the first value. For $\sqrt2/3$ the form
$9p^2-2q^2$ is $1$ at $(1,2)$ and $-2$ at $(0,1)$. It cannot be
$-1$ modulo three. In a representation of $1$, the pair
$(3|p|,|q|)$ comes from a power of the fundamental solution
$3+2\sqrt2$. Advancing the exponent by two sends
$(x,y)$ to $(17x+24y,12x+17y)$. Thus $3\mid x$ forces an odd
exponent and $y\equiv2\bmod4$.
\end{proof}

\paragraph{Lean and references.}
The main declarations are \leanref{BeyondBox/PellGaps/Scale}{64}{BeyondBox.PellGaps.Quad.all_scales},
\leanref{BeyondBox/PellGaps/Path}{56}{BeyondBox.PellGaps.Quad.circle},
\leanref{BeyondBox/PellGaps/Main}{34}{BeyondBox.PellGaps.sqrt_two} and
\leanref{BeyondBox/PellGaps/Main}{44}{BeyondBox.PellGaps.third_root_two}.
The argument uses the
\href{https://leanprover-community.github.io/mathlib4_docs/Mathlib/NumberTheory/Pell.html}{Mathlib development of Pell solutions}
and the
\href{https://leanprover-community.github.io/mathlib4_docs/Mathlib/NumberTheory/LSeries/WeakPNT.html}{formal prime number theorem in Chebyshev form}.
For the metric setting, see Z.~Rudnick,
\href{https://arxiv.org/abs/1710.01911}{\emph{A metric theory of minimal gaps}},
Mathematika 64 (2018), 628--636.

\subsection{Simultaneous differences of squares}
\begin{theorem}[Two differences of squares]
Let $d>0$ be a nonsquare integer and write $K=\Q(\sqrt d)$.
For irrational $\alpha>0$ in $K$ order the levels
$\alpha m^2+n^2$, $m,n\in\N$ positive, increasingly.
Write $\delta_\alpha(N)$ for the least consecutive gap through rank $N$.
For some positive $c,B,C$ and all integers $N\ge2$,
\[
 \frac cN\le\delta_\alpha(N)\le
 \frac B N\exp(C\sqrt{\log N}).
\]
If $K$ represents $2$ by the norm and
$\alpha=r\sqrt d\,b^2$ with $r\in\Q_{>0}$ and $b\in K^\times$,
the upper estimate improves to $B/N$. In particular the latter
holds for $\sqrt2,\sqrt7,\sqrt{14}$.
\end{theorem}

\begin{proof}
The level map is injective by irrationality.
On a fixed compact interval of positive coefficients, every level
from a square of side $Y$ is $O(Y^2)$, and all levels below that
height come from a square of side $O(Y)$. Thus a square of side
$\lceil\sqrt N\rceil$ supplies at least $N$ levels and the first
$N$ have both coordinates $O(\sqrt N)$. In Lean, deleting maxima
from a finite truncation yields a downward closed set of exactly
$N$ levels in the full spectrum. The minimum over distinct pairs
is consecutive, since any intervening level would give a smaller
gap. These comparisons are uniform on the compact interval.
See \leanref{BeyondBox/DoublePell/Rank}{21}{BeyondBox.DoublePell.Initial} and
\leanref{BeyondBox/DoublePell/Rank}{71}{BeyondBox.DoublePell.first_spec}. The consecutive-gap specification is
\leanref{BeyondBox/DoublePell/Main}{19}{BeyondBox.DoublePell.consecutiveGaps}.

Put $a=A\alpha\in\Z[\sqrt d]$ for a positive integer $A$.
For a minimizing pair $(m,n),(s,t)$ the nonzero element
$z=a(m^2-s^2)+A(n^2-t^2)$ has $|z|=A\delta_\alpha(N)$ and
$|\bar z|=O(N)$. Its norm is a nonzero integer, proving the
lower bound. Conversely, let $p\ne0$ and $q$ be integers, each a
product of two signed integer factors of absolute value at most $T\ge1$.
Write the factors as $v,w$ in decreasing order of absolute value.
For nonzero products, $|2v+w|$ and $|2v-w|$ are positive, at most
$3T$, and their squared difference is $8vw$. For a zero product use
the equal pair $1,1$. Crossing the two coordinate pairs gives
distinct points of gap $8|p-\alpha q|$ through rank at most $K_0T^2$,
for a fixed positive integer $K_0$.
See \leanref{BeyondBox/DoublePell/Lower}{50}{BeyondBox.DoublePell.billiard_lower} and
\leanref{BeyondBox/DoublePell/Pairs}{69}{BeyondBox.DoublePell.paired_gap}.

Write $U(v+w\sqrt d)=w$. We start with the norm-two case.
Clear denominators to obtain $W,B_0\in\Z[\sqrt d]$ and positive
integers $D,H$ with $W\bar W=2D^2$ and $B_0=Hb$. Put
$E=W\bar B_0$. For $r=r_1/r_2$ take $A'=r_2 H^2$ and
$k=r_1(B_0\bar B_0)^2$, so $k\ne0$ and
$A'\alpha E^2=k\sqrt d\,W^2$.
Given a norm-one unit $z\ge1$, set
$Wz=x+y\sqrt d$, $Ez=u+v\sqrt d$ and
\[
 p_z=2k(x-D)(x+D),\qquad q_z=2A'uv .
\]
Here $x^2\ge 2D^2$, and each displayed product splits into two
factors of size $O(z)$ since $\bar z=z^{-1}$. Expanding the squares
in the two embeddings gives
\[
 2\sqrt d\,(p_z-\alpha q_z)
    =(k\sqrt d\,\bar W^2+A'\alpha\bar E^2)z^{-2}.
\]
This is the exact scaling identity of
\leanref{BeyondBox/DoublePell/NormIdentity}{77}{BeyondBox.DoublePell.NormPair.error_scaled}.
Choose a Pell unit $\zeta>1$ in the order. With $z=\zeta^n$ we
obtain a gap at most $C_1\zeta^{-2n}$ through rank
$C_2\zeta^{2n}$. Successive ranks have bounded ratio, so taking
the last scale fitting below $N$ proves the claim.
The norm-two witnesses are $2+\sqrt2$, $3+\sqrt7$ and $4+\sqrt{14}$.
For the first example, if
$x+y\sqrt2=(2+\sqrt2)(3+2\sqrt2)^n$ with $n\ge1$, the points
$(x+2y,x+3)$ and $(|x-2y|,3x+1)$ have signed difference
$-4(x-\sqrt2\,y)^2$. Here $y\ge2$, so $x=2y$ is impossible by
the norm equation. See \leanref{BeyondBox/DoublePell/Scope}{67}{BeyondBox.DoublePell.billiard_norm_two_shape}
and \leanref{BeyondBox/DoublePell/Examples}{74}{BeyondBox.DoublePell.sqrt_two_pair}.

For general $\alpha$ enlarge $A$ so that $a\ge1$.
Take a power of a positive Pell unit so that its value $P$ satisfies
\[
 P\ge\max(8,2A,K_0,|a|,|\bar a|,|U(a)|).
\]
Use an odd degree $h=105\cdot11^{2j}=2l+1$ and an integer $m\ge1$.
Set $u=aP^{2m}$, $v=a^l P^{mh}$. Then $u^h=av^2$, and
\[
 p=U(u^h),\qquad q=A\,U(v^2)=2A\,\operatorname{Re}(v)U(v),
 \qquad |p-\alpha q|=|U(a)\bar v^2|\le P^{h-2mh}.
\]
Here $\operatorname{Re}$ denotes the rational coordinate in the order.
The equality follows by expanding $U(az)-aU(z)=U(a)\bar z$.
Both factors of $q$ have magnitude at most $P^{l+mh+1}$.

For $p$ the degree partition has a short induction.
At $h=105$ the subset $\{5,105\}$ has totient sum $52$.
Passing from $105t$ to $105\cdot121t$, with $t=11^{2j}$, add
\[
  t\{55,77,1155,605,12705\}
\]
to this subset of divisors. The five new divisors have larger
$11$-adic valuation than any previous divisor and their totients
sum to $6300t$. Indeed their totients at $t=1$ are
$40,60,480,440,5280$, and multiplication by $t$ multiplies each
totient by $t$. Consequently the new sum is exactly
$(105\cdot121t-1)/2$. Since $\sum_{i\mid h}\varphi(i)=h$,
the complementary sum is $l+1$. This proves the signed totient
identity in \leanref{BeyondBox/DoublePell/Signs}{80}{BeyondBox.DoublePell.balanced_105} and
\leanref{BeyondBox/DoublePell/Signs}{102}{BeyondBox.DoublePell.Balanced.signs}.

For $i>1$ use the homogeneous factor
$\Phi_i(u,\bar u)=\bar u^{\varphi(i)}\Phi_i(u/\bar u)$.
It lies in the order by the integral coefficients. Conjugation
fixes it, as can be seen by induction over proper divisors.
The product over $i\mid n$, $i>1$, is
$(u^n-\bar u^n)/(u-\bar u)$, which is symmetric and nonzero since
$|\bar u|<u$. Cancel the smaller factors to get symmetry for the
last one. Thus each factor is an integer. Use $U(u)$ for $i=1$,
giving a product of integers equal to $p\ne0$.
By the triangle inequality at each primitive root, a subproduct
of degree $s$ is at most $(|u|+|\bar u|)^s$ in magnitude.
This also bounds the degree-one factor since $\sqrt d\ge1$.
Using $|u|+|\bar u|\le P^{2m+2}$ and the partition gives
a common factor bound $T=P^{(m+1)(h+1)}$ for $p,q$.
This coarser bound absorbs a constant per degree in the final
exponential. See \leanref{BeyondBox/DoublePell/Cyclotomic}{54}{BeyondBox.DoublePell.symCyc_swap},
\leanref{BeyondBox/DoublePell/Integral}{81}{BeyondBox.DoublePell.factor_prod} and
\leanref{BeyondBox/DoublePell/Factors}{39}{BeyondBox.DoublePell.balanced_split}.

Finally put $t=\sqrt{\log N/\log P}$. For $t\ge1000$ select
$t\le h\le121t$ in the displayed progression and take
$m=\lfloor t^2/(2(h+1))\rfloor-2$. The floor bounds give
$m\ge1$, $m\le t$ and
\[
 2(m+1)(h+1)+1\le t^2,\qquad
 t^2+h+1\le2mh+900t .
\]
In the second inequality use $t^2<2(m+3)(h+1)$.
Hence $K_0T^2\le N$ and
\[
 \delta_\alpha(N)\le P^{h+1-2mh}
   \le N^{-1}\exp(900\sqrt{\log P}\sqrt{\log N}).
\]
A larger multiplicative constant covers the finitely many smaller
ranks in each assertion. The full statement is \leanref{BeyondBox/DoublePell/Main}{57}{BeyondBox.DoublePell.billiard}.
For the polynomial version, $A\alpha^2+B\alpha+C=0$ with $A>0$
gives $(2A\alpha+B)^2=B^2-4AC$. Irrationality makes the latter
a positive nonsquare, giving the required field representation in
\leanref{BeyondBox/DoublePell/Scope}{59}{BeyondBox.DoublePell.billiard_quadratic}.
\end{proof}

\begin{remark}
For the relation to simultaneous factorizations, see
V.~Blomer, J.~Bourgain, M.~Radziwi\l\l\ and Z.~Rudnick,
\href{https://arxiv.org/abs/1604.02413}{\emph{Small gaps in the spectrum of the rectangular billiard}},
and D.~Carmon,
\href{https://arxiv.org/abs/1612.00382}{\emph{Evenly divisible rational approximations of quadratic irrationalities}},
Theorem~1.2 and Lemma~1.3. The argument above uses the Pell
existence theorem and cyclotomic product identities from Mathlib.
\end{remark}

\subsection{The sparse multiplication table for the billiard gap law}

Write $c=1-(1+\log\log 2)/\log 2$,
$X=2^i$ and $d_i=i^{-c}(\log i)^{-3/2}$. All constants below are
independent of $i$. We control the product of the prime factors below
each cutoff while retaining the coprime pair count needed in the metric
argument.

\begin{proposition}
There exist $T,K\ge 1$ such that, for arbitrarily small fixed
$\xi>0$, the following holds for all sufficiently large $i$. Write
$t_j=T2^j$ and choose $m$ with $t_m\le \xi\log X<t_{m+1}$.
There is a set $B_i$ with at least $\delta(Xd_i)^2$ ordered
coprime pairs for some fixed $\delta>0$. Each $n\in B_i$ equals
$vw$ for positive integers $v,w\in[\sqrt X,1.1\sqrt X]$. For each $0\le l\le m$
there is a set $\mathcal A_l$ of positive integers such that every
$n\in B_i$ has a divisor $a\in\mathcal A_l$ with every prime divisor
of $n/a$ exceeding $\exp(t_l)$. With $u=m-l$ the sets satisfy
\[
 \log a\le K(1+u)t_l,\qquad
 \frac1{t_l}\sum_{a\in\mathcal A_l}\frac1a
 \ll \frac{2^{-cl}(1+u)^2}{(1+l)^{3/2}}(1/\log2)^{u/20}.
\]
The constants in the pair count and the sum bound may depend on
the fixed range parameters.
\end{proposition}

\begin{proof}
Two established estimates suffice. We use the reciprocal-prime estimate
of P.~Dusart, \emph{Estimates of some functions over primes without
R.H.}, \href{https://arxiv.org/pdf/1002.0442}{Theorem 6.10}, in its
left-limit form for primes below $\exp(t)$, $t\ge20$, with error at
most $t^{-2}$. We also use L.~Addario-Berry and B.~Reed,
\emph{Ballot theorems for random walks with finite variance},
\href{https://problab.ca/louigi/papers/ballot.pdf}{Theorem 1}.
For independent $Z_j$ of Poisson law of mean one, write
$W_j=j-\sum_{k\le j}Z_k$, with $W_0=0$. For each sign of this walk
the probability of staying nonnegative and ending at $h\ge0$ in $r$
steps is $O((h+1)(1+r)^{-3/2})$. Indeed, prepend $+1$ and use the
strict ballot bound at $h+1$. The cost of that first step is a fixed
positive constant. For $W$ the first step of a strictly positive path
must equal $+1$, giving the matching lower bound at $h=0$. The
increments have mean zero, variance one and lattice span one.
Time reversal identifies a nonnegative return from $h$ with the
opposite sign started at zero. The strict inequalities are
recorded in \leanref{BeyondBox/BilliardTable/Ballot}{34}{BeyondBox.BilliardTable.StrictBallot}. Their use here
is justified by \leanref{BeyondBox/BilliardTable/Ballot}{128}{BeyondBox.BilliardTable.strict_to_ballot}.

Put $D_r=(1+r)^{-3/2}$. For nonnegative bridges from zero to zero,
cut at time $j$ with $r=m-j$. The unconditioned mass with $W_j=h$
is at most a constant times $(h+1)^2 D_jD_r$. The unrestricted
Poisson generating function at $1/100$ also gives the bound
\[
  O\big((h+1)D_j\exp(r/8000-h/100)\big).
\]
Consequently the total weighted cost
\[
  \sum_{j=0}^m\left(2^{-W_j}+
      \exp(W_j/200-(m-j)/4000)\right)
\]
integrated over the bridge event is $O(D_m)$. For the first term use
$D_jD_r\le 4D_m(D_j+D_r)$ and sum the geometric tail in $h$.
For the second use $D_j\le D_m(1+r)^2$ and sum the remaining
exponential tails in $r,h$. Markov's inequality leaves mass
$\gg D_m$ of paths satisfying simultaneously
\[
  W_m=0,\quad 0\le W_j\le C+(m-j)/20,\quad
  \sum_{j=0}^m2^{-W_j}\le C
\]
for a fixed $C\ge1$. See \leanref{BeyondBox/BilliardTable/Bridge}{108}{BeyondBox.BilliardTable.excursions}.

Use primes with $t_j\le\log p<t_{j+1}$ for $1\le j\le m$.
The extra factor two in the cutoff keeps the cofactor strictly above
the sieve threshold. The reciprocal sum $S_j$ in bin $j$ is
$\log 2+O(t_j^{-2})$. Conditional on an admissible word, draw
$Z_j$ primes in this bin, independently with probabilities $1/(pS_j)$.
Uniformly through any initial $l$ bins,
\[
  \prod_{j\le l} S_j^{Z_j}\asymp (\log 2)^{l-W_l}
\]
since $Z_j\le j$. In each bin forbid any prescribed set of at most
$j$ primes. The chance of hitting a forbidden or a previously drawn
prime is $O(\sum_j j^2/t_j^2)$, at most $1/8$ on choosing $T$
large enough.

For each fixed subset of the $m$ labelled positions, count the
subsets whose logarithmic sums differ from its sum by at most two.
The identical subset contributes one. For highest differing bin $j$
there are at most $2^{j-W_j}$ choices since all higher positions
agree. Redraw one differing label. The allowed logarithms occupy
an interval of length four, whose reciprocal-prime mass is
$O(1/t_j)$ by the same estimate of Dusart. The expected count is
therefore $O(1+\sum_j2^{-W_j}/T)=O(1)$.
Outside an event of probability at most $1/4$ the total count of
ordered pairs is $O(2^m)$. At a maximal set of logarithmic sums
separated by at least one, assign each subset to a centre within
distance one. Subsets with a common centre give a counted pair.
Cauchy--Schwarz yields $\gg 2^m$ centres, hence that many separated
divisors of the product when the labels are all distinct.
See \leanref{BeyondBox/BilliardTable/Packing}{97}{BeyondBox.BilliardTable.energy_bound} and \leanref{BeyondBox/BilliardTable/Packing}{113}{BeyondBox.BilliardTable.pack}.

Each squarefree product determines its counts. The fibre over it
consists of precisely $\prod_j Z_j!$ labellings, cancelling the
Poisson factorials. The resulting products have reciprocal mass
$\gg(e\log2)^m D_m$, uniformly under the stated exclusions.
Forbid the first product's prime factors in the second draw.
This gives ordered coprime reciprocal mass
$\gg((e\log2)^m D_m)^2$ by \leanref{BeyondBox/BilliardTable/Pool}{181}{BeyondBox.BilliardTable.pool_pair}.
For a prefix of length $l$, group counts by $W_l=h$ and use the
forward ballot estimate. The mass at height $h$ is
$O((e\log2)^lD_l(h+1)(1/\log2)^h)$. Sum through $C+u/20$
and use $(e\log2)/2=2^{-c}$ to obtain the claimed reciprocal
bound. The height bound follows by summing $Z_jt_{j+1}$ with
$Z_j\le1+W_{j-1}$. At $l=m$ choose $\xi$ sufficiently small that
$a\le X^{1/6}$ for every product.

For each separated divisor $d\mid a$ attach two distinct primes $p,q$
with $dp,(a/d)q\in[\sqrt X,1.1\sqrt X]$. Both primes exceed
$\exp(t_{m+1})$ when $\xi$ is small. Each window starting at $y$
has $\gg y/\log X$ primes even after three deletions. Indeed the
logarithmic interval $[\log y,\log y+1/20)$ has reciprocal mass
$\gg1/\log y$ by Dusart, uniformly for $\log y\ge(\log X)/3$.
The small factor $a$ is determined by $apq$. An ordering of $p,q$
fixes $d$ by logarithmic separation, so multiplicity is at most two.
For coprime $a,a'$ exclude the first two attached primes in the
second selection. The number of resulting ordered coprime pairs is
\[
 \gg\left(
   \frac{X\,2^m}{(\log X)^2}(e\log 2)^m D_m
 \right)^2\asymp (Xd_i)^2,
\]
since $2^m\asymp\log X$ and $m\asymp\log i$.
The bound $|B_i|\ge\sqrt{\delta}\,Xd_i$ follows immediately.
Each prefix through bin $l$ leaves only primes with logarithm at least
$t_{l+1}$, so the stated cofactor condition still holds after attaching
these primes.
See \leanref{BeyondBox/BilliardTable/Coprime}{28}{BeyondBox.BilliardTable.pair_lower}, \leanref{BeyondBox/BilliardTable/Coverage}{148}{BeyondBox.BilliardTable.supply}
and \leanref{BeyondBox/BilliardTable/Main}{22}{BeyondBox.BilliardTable.tables_of_strict}.
\end{proof}

\subsection{The metric lower envelope for the rectangular billiard}

For irrational $\alpha>0$, let $\delta_\alpha(N)$ be the minimum
consecutive gap among the first $N$ values of
$\alpha m^2+n^2$, ordered increasingly, with $m,n$ positive integers.
This is the convention of
\href{https://arxiv.org/abs/1604.02413}{Blomer, Bourgain, Radziwi{\l}{}{\l} and Rudnick}.
The finite initial segment is characterized by
\leanref{BeyondBox/DoublePell/Rank}{71}{BeyondBox.DoublePell.first_spec} and
\leanref{BeyondBox/DoublePell/Rank}{77}{BeyondBox.DoublePell.Initial.unique}. Its minimum over distinct
pairs is attained by a consecutive pair, since an intervening level
would give a smaller gap.
Write $X_i=2^i$, $c=1-(1+\log\log 2)/\log 2$ and
$d_i=i^{-c}(\log i)^{-3/2}$ for $i\ge 3$.

\begin{theorem}
Let $\psi$ be positive and nonincreasing on the positive integers.
For almost every $\alpha>0$ with respect to Lebesgue measure,
\[
 \delta_\alpha(N)\le \frac{\psi(N)}N
 \text{ for infinitely many }N
 \quad\Longleftrightarrow\quad
 \sum_{i\ge3}\psi(2^i)d_i^2=\infty .
\]
For the same $\alpha$ the quotient $N\delta_\alpha(N)/\psi(N)$
has lower limit zero in the divergent case and tends to infinity
in the convergent case.
\end{theorem}

The Lean statement \leanref{BeyondBox/BilliardLaw/Main}{49}{BeyondBox.BilliardLaw.billiard_criterion}
uses the two literature inputs of the multiplication-table construction,
\href{https://arxiv.org/pdf/1002.0442}{Dusart, Theorem 6.10}
and \href{https://problab.ca/louigi/papers/ballot.pdf}{Addario-Berry and Reed, Theorem 1},
together with one upper bound of K.~Ford,
\emph{The distribution of integers with a divisor in a given interval},
\href{https://arxiv.org/pdf/math/0401223}{Theorem 1(v) and Corollary 2}.
For $100\le y\le\sqrt x$ the number $H(x,y,2y)$ of positive
integers at most $x$ with a divisor in that interval satisfies
\[
 H(x,y,2y)\ll x(\log y)^{-c}(\log\log y)^{-3/2}.
\]
This is the predicate \leanref{BeyondBox/BilliardLaw/Defs}{45}{BeyondBox.BilliardLaw.FordUpper}.
The reduction from Ford's printed Corollary 2 is
\leanref{BeyondBox/BilliardLaw/Ford}{28}{BeyondBox.BilliardLaw.FordCorollaryTwo.upper}. For interval
multiplier two, the parameter there is $\min(y,x/y)+3=y+3$,
so monotonicity suffices. The three estimates enter as explicit hypotheses.

\begin{proof}
\emph{Convergence.}
Fix $0<a\le\alpha\le b$ and put $X=2^i$. The coordinates of all
levels of rank less than $2X$ are $O_{a,b}(\sqrt X)$, by counting lattice
points in squares. A successful gap for $X\le N<2X$ is at most
$E=\psi(X)/X$. Eventually $E<\min(1,a)$. Neither difference of squares
can vanish, and their signs must be opposite. Thus
$|\alpha n-m|\le E$ with $m\le(b+1)n$ and $m,n$ in the set
$\mathcal T(U)$ of distinct products of two positive integers at most
$U=M\sqrt X$ for a constant $M\ge1$.

We claim the uniform estimate
\[
 \sum_{n\in\mathcal T(U)}n^{-1/2}\ll U d_i .
\]
Put $y_r=U2^{-r-1}$ and split the two factors into
$(y_r,2y_r]$ and $(y_s,2y_s]$ with $r\ge s\ge0$.
Their products have a divisor in the first interval and are at most
$x=4y_ry_s\ge y_r^2$. For $\log y_r\ge i/10$ the count is
$O(xd_i)$ by Ford. Otherwise $i\le5(1+r)$, so the trivial bound $x$
is $O(x d_i(1+r)^2)$ since $i^2d_i\ge1$ for large $i$.
Each product exceeds $y_ry_s$. The weighted contribution is
$O(Ud_i(1+r)^2 2^{-(r+s)/2})$, summable in $r,s$.
This proves \leanref{BeyondBox/BilliardLaw/Charge}{107}{BeyondBox.BilliardLaw.product_charge}.

A strip for $(m,n)$ has length $2E/n\le2E\sqrt{b+1}/\sqrt{mn}$.
Summing the last bound and using the claim twice gives
$O_{a,b}(\psi(X)d_i^2)$. The first Borel--Cantelli lemma and a
countable exhaustion by compact intervals give the finite-occurrence
statement. Applying it to every positive integer multiple of $\psi$
gives the quotient limit, as in \leanref{BeyondBox/BilliardLaw/Criterion}{30}{BeyondBox.BilliardLaw.convergence}.

\emph{A sieve uniform in the coefficients.}
Consider an integral affine map $(r,s)$ of determinant one on
$H$ by $B$ consecutive integer points, with $1\le H\le B$.
For positive integers $A,A'$ count points with $A\mid r$, $A'\mid s$
such that both quotients have no prime factor at most $z$.
Provided $z\ge2$ and $AA'z^{10}\le H$, the count is at most
\[
 \frac{7HB}{AA'(\log z)^2}.
\]
See \leanref{BeyondBox/BilliardLaw/Sieve}{184}{BeyondBox.BilliardLaw.Chart.sieve}.

Use unnormalized weights, with $\mu$ the M\"obius function,
\[
 G=\sum_{v\le z}\frac{\mu(v)^2}{v},\qquad
 \lambda_d=d\sum_{\substack{v\le z\\d\mid v}}
                 \frac{\mu(v/d)\mu(v)}{v}.
\]
Writing a positive integer as $ab^2$ with $a$ squarefree, and using
$\sum b^{-2}\le2$, gives $\log z\le\sum_{n\le z}1/n\le2G$.
We have $\lambda_1=G$, $|\lambda_d|\le dG$ and
$\sum_{w\mid d,\,d\le z}\lambda_d/d=\mu(w)/w$ for $w\le z$.
Indeed the last sum reduces to the identity
$\sum_{w\mid d\mid v}\mu(v/d)=\mathbf1_{v=w}$.
With $[d,e]$ the least common multiple, the identity
$\gcd(d,e)=\sum_{w\mid d,\,w\mid e}\varphi(w)$ gives
\[
 0\le \sum_{d,e\le z}\frac{\lambda_d\lambda_e}{[d,e]}
   =\sum_{w\le z}\varphi(w)\frac{\mu(w)^2}{w^2}\le G.
\]

Weight a point by the product of the two squares
$(\sum_{d\le z,\,Ad\mid r}\lambda_d)^2$ and
$(\sum_{d\le z,\,A'd\mid s}\lambda_d)^2$.
Each counted point contributes $G^4$. In an expanded term put
$D=A[d,e]$, $D'=A'[f,g]$, $P=DD'$. Modulo $P$ the map is bijective,
and exactly $P$ pairs satisfy $D\mid r$, $D'\mid s$, even when
$D,D'$ have common factors. Inscribing and circumscribing rectangles
tiled by full $P$ by $P$ squares gives an error at most $H+B+P$ from
$HB/P$. Here $P\le AA'z^4\le B$. The total weight is therefore bounded
by $HB G^2/(AA')+3Bz^8G^4$. Divide by $G^4$ and use
$AA'z^8(\log z)^2\le H$ to obtain the sieve bound.

\emph{The two-scale estimate.}
Use the sparse multiplication table with $T,K\ge1$ fixed first and
$\xi\le 1/(4(2K+10))$ chosen afterwards. Denote the set at scale
$X=2^i$ by $\mathcal B_i$. Its members have both factors between
$\sqrt X$ and $1.1\sqrt X$, so Ford's estimate at
$y=0.9\sqrt X$, $x=2X$ bounds its size by $O(Xd_i)$. The coprime
pair count supplies the matching lower bound
(\leanref{BeyondBox/BilliardLaw/Main}{31}{BeyondBox.BilliardLaw.billiard_table_cardinality}).
For any positive nonincreasing $\tau_i\le1/100$ put
$w_i=\tau_i d_i^2$ and take
\[
 E_i=\bigcup_{\substack{m,n\in\mathcal B_i\\(m,n)=1}}
 \{\alpha\in\R:|\alpha-m/n|\le \tau_i/X^2\}.
\]
These intervals lie in $[1/2,2]$. Distinct centres are separated
by at least $(1.21X)^{-2}$, so the intervals are disjoint and
$|E_i|\asymp w_i$ uniformly in $\tau$.

Let $j>i$, $k=j-i$, $B=2^k$, $Y=XB$ and $H=B\tau_i$.
For a fixed earlier fraction $m/n$, an intersecting later interval
with centre $r/s$ gives
\[
 0<|h|=|nr-ms|\le8H.
\]
Indeed equal reduced fractions are excluded by the denominator
ranges. Choose $u,v\in\Z$ with $nu-mv=1$, $0\le u<m$. Then
$t=us-vr$ satisfies $mt=r-uh$, whence $|t|\le10B$, and
\[
 r=uh+mt,\qquad s=vh+nt .
\]
If there is any candidate, $H\ge1/8$. Thus the centred rectangle
of half-widths $\lfloor10H\rfloor,\lfloor10B\rfloor$ has at most
$784HB$ points.

For $H\ge\sqrt B$, put $t_l=T2^l$ and choose $M$ with
$t_M\le\xi\log Y<t_{M+1}$. Take $n_0$ least with
$2^{n_0}\ge j/k$, $v_0=\min(M,2n_0)$, $l=M-v_0$.
When $l>0$, $(1+v_0)j/k\le2\cdot 2^{v_0}$. By the table
construction $r,s$ admit prefix divisors $A,A'\in\mathcal A_l$
with cofactors free of primes up to $z=\exp(t_l)$, and
\[
 \log(AA'z^{10})
 \le(2K+10)(1+v_0)t_l\le\tfrac12\log B .
\]
The shorter side of the rectangle has at least $H$ integer points.
The sieve summed over $A,A'$ bounds the candidate count by
\[
 O\left(HB\left(\frac1{t_l}
              \sum_{A\in\mathcal A_l}\frac1A\right)^2\right).
\]
For $l=0$ the same bound follows from the unrestricted count,
with a constant depending on $T$, since $1\in\mathcal A_0$.

The reciprocal bound on prefixes and
$2^{-cM}(M+1)^{-3/2}\asymp d_j$ give
\[
 \frac1{t_l}\sum_{A\in\mathcal A_l}\frac1A
 \ll d_j(1+v_0)^4
       \left(2^c(1/\log 2)^{1/20}\right)^{v_0}
 \ll d_j(j/k)^{7/20}.
\]
For the last inequality, the base is strictly below $2^{7/40}$,
so the spare exponential factor absorbs the polynomial, and
$2^{n_0}\le2j/k$. See \leanref{BeyondBox/BilliardLaw/Geometric}{102}{BeyondBox.BilliardLaw.prefix_loss}.
Multiplying both candidate bounds by $O(X^2d_i^2)$ earlier
fractions and by the interval length $2\tau_j/Y^2$ proves
\[
 |E_i\cap E_j|\ll w_i\tau_j,\qquad
 |E_i\cap E_j|\ll w_iw_j\left(\frac j{j-i}\right)^{7/10}
                    \quad(H\ge\sqrt B).
\]
The first bound holds without restriction. The constants are uniform
in $\tau$ in \leanref{BeyondBox/BilliardLaw/Overlap}{23}{BeyondBox.BilliardLaw.billiard_overlap}.

\emph{Uniform recurrence.}
When $H<\sqrt B$ we have $\tau_j\le\tau_i<2^{-k/2}$, so the
first estimate sums to $O(w_i)$ for each $i$. For the second, extend
$w_i$ to $i=0,1,2$ by using $d_{\max(2,i)}$ in its definition.
This sequence is nonincreasing. For fixed $j$, write
$s_i=(j/(j-i))^{7/10}$ for $0\le i<j$. Then
$\sum_{i<j}s_i\le4j$, by telescoping
$k^{-7/10}\le4(k^{3/10}-(k-1)^{3/10})$. As $s_i$ increases,
summing $(w_i-w_h)(s_i-s_h)\le0$ over $i,h<j$ gives
$\sum_{i<j}w_i s_i\le4\sum_{i<j}w_i$.
This is \leanref{BeyondBox/BilliardLaw/Weights}{70}{BeyondBox.BilliardLaw.weighted_skew}.

Suppose $\sum w_i$ diverges and write $S_J=\sum_{i<J}w_i$.
For each sufficiently large fixed $I$ put
$f=\sum_{I\le i<J}\mathbf1_{E_i}$. For all sufficiently large $J$
the preceding estimates give $\int f\ge D S_J/2$ and
$\int f^2\le V S_J^2$ for fixed $D,V>0$ independent of $I,\tau$.
Integrate $2Lf-f^2\le L^2\mathbf1_{\{f>0\}}$ with
$L=2VS_J/D$. Every tail union has measure at least $D^2/(4V)$,
and so does the limsup by continuity from above inside $[1/2,2]$.
See \leanref{BeyondBox/BilliardLaw/Profile}{176}{BeyondBox.BilliardLaw.uniform_recurring}.

\emph{Dilation and conversion into levels.}
For each positive integer $L$ take
$\tau_i=\min(1,\psi(2^{i+L}))/(100L)$. The series for $w_i$
still diverges, by shifting the original series, using
$d_{i+L}\le d_i$ and bounding $\psi$ by $\psi(1)$.
These limsup sets decrease with $L$ inside a fixed bounded interval.
The uniform lower bound gives their intersection $S$ positive measure.

The union of positive rational dilates of $S$ has full measure on
the positive line. Otherwise choose density points $\alpha\in S$
and $\beta$ in the positive complement $T$ of that union.
For $r>0$ take rational $q$ with
$\alpha/\beta<q<(\alpha/\beta)(1+r/\beta)$.
Then $|q\beta-\alpha|\le qr$ and $qr\to0$ as $r\to0$.
In the interval of radius $qr$ about $q\beta$ the fraction occupied
by $S$ tends to one, by the density theorem at $\alpha$.
Scaling this interval by $1/q$ preserves that fraction and puts it in
the interval of radius $r$ about $\beta$, disjoint from $T$ on the
part coming from $S$. This contradicts density of $T$ at $\beta$.
See \leanref{BeyondBox/BilliardLaw/Dilations}{128}{BeyondBox.BilliardLaw.ae_dilates}.

For irrational $\beta=(a/b)\alpha$ with $\alpha\in S$ and positive
integers $a,b$, every successful window at scale $X$ gives
$|\beta bn-am|\le 2a\tau_i/X$. For $n=uv$ with $u\ge v$ use
\[
 8bn=(2bu+v)^2-(2bu-v)^2 ,
\]
and use the same identity for $am$. The coordinates are positive
and $O_{a,b}(\sqrt X)$. Pairing the larger square of one difference
with the smaller square of the other gives two distinct levels at
distance at most $16a\tau_i/X$. Both have rank at most $K'X$ for
an integer $K'$ independent of $L$ and $i$, by counting lattice
points. Take $2^L\ge K'$. At infinitely many $N=K'X$ monotonicity
then gives $N\delta_\beta(N)/\psi(N)\le16aK'/L$. Sending $L$ to
infinity proves \leanref{BeyondBox/BilliardLaw/Divergence}{132}{BeyondBox.BilliardLaw.divergence}, and completes
the proof.
\end{proof}

\begin{corollary}
Set
\[
 F_p(N)=\frac{(\log\log N)^{2-p}}{N(\log N)^{1-2c}} .
\]
For almost every $\alpha>0$ the inequality $\delta_\alpha(N)\le F_0(N)$
holds infinitely often,
and simultaneously for every $p>0$ the inequality
$\delta_\alpha(N)\le F_p(N)$ holds only finitely often.
\end{corollary}
\begin{proof}
For $0\le p\le1$ the gauge $NF_p(N)$ is eventually nonincreasing,
as follows by applying $\log(y/x)\le y/x-1$ to
$x=\log\log M$, $y=\log\log N$ for large $M\le N$.
Extend it by a constant on the initial segment.
Since $\log(2^i)=i\log2$ and eventually
$\tfrac12\log i\le\log\log(2^i)\le\log i$, the resulting terms
are comparable to $1/(i(\log i)^{1+p})$. In particular the
critical series diverges by comparison with $1/(i\log i)$.
In Lean the comparison follows by applying Cauchy condensation
to the ordinary logarithmic weights. A second condensation
reduces convergence to the usual test for $p$-series with
exponent $1+p$. See \leanref{BeyondBox/BilliardLaw/Harmonic}{20}{BeyondBox.BilliardLaw.critical_harmonic}
and \leanref{BeyondBox/BilliardLaw/Harmonic}{54}{BeyondBox.BilliardLaw.lowered_converges}.
Apply the criterion with $p=0$ and $p=1/k$ for positive integers $k$,
then compare thresholds for arbitrary $p>0$. This proves
\leanref{BeyondBox/BilliardLaw/Main}{57}{BeyondBox.BilliardLaw.billiard_iterated_logs}.

Since the minimum over the first $N$ gaps is $\delta_\alpha(N+1)$,
it is at most $\delta_\alpha(N)$ for $N\ge2$. The first bound
therefore implies, using $\log x=o(x)$,
$\delta_\alpha(N+1)\le(\log N)^{2c+\eps}/(N\log N)$ infinitely
often for every $\eps>0$. This is
\href{https://arxiv.org/pdf/2108.02227#page=7}{prediction (13) of Aistleitner, El-Baz and Munsch}
in their first-$N$-gaps convention, formalized in
\leanref{BeyondBox/BilliardLaw/Main}{66}{BeyondBox.BilliardLaw.billiard_prediction13}.
The separate upper-envelope prediction (14) is outside this result.
\end{proof}

An upper bound for the probability of missing every good fraction across a block of scales would address the remaining upper-envelope problem. The positive-measure second moment alone supplies no such bound.

\endgroup

\chapter{From concentration bounds to local laws}
\label{an:chapter}
\begingroup
\newcommand{\anE}{\mathbb E}
\newcommand{\anP}{\mathcal P}
\newcommand{\anU}{\mathcal U}
\newcommand{\anD}{\mathcal D}
\newcommand{\anS}{\mathfrak S}

A box bound answers a question about a maximum. For an asymptotic one
also needs to know how much the count can fall below its mean. The
distinction is visible even for one product $uv$. Orthogonality converts
a moment of the count into an incidence problem, where another box
bound can help. Applying absolute values too early can lose precisely
the cancellation needed at a specified centre.

We follow this distinction through three choices of what to average.
We first vary the equations, then translate the inputs, and finally
vary the multiplier. The last part of the chapter looks at a different
way of obtaining local information. We keep almost all of a
factorization fixed and quantify the freedom in its remaining prime
factors. The arguments concerning random products and uniform
approximation have no height hypothesis. Throughout, theorems attributed
to individual manuscripts retain their stated inputs. The short
deductions given here can be read independently of their longer proofs.

\section{Varying the equations}

For fixed integers $1\le k_1<\cdots<k_t$ put $K=\sum_j k_j$ and
$F_m(x)=(\sum_{i=1}^m x_i^{k_j})_{j=1}^t$. Write $e_p(u)=e^{2\pi i u/p}$.
The point of retaining the degrees separately is already visible in
the first nontrivial transition.

\begin{theorem}[Weighted mean value]\label{an:moment}
Assume (V), the comparison results of \src{Sparse_Varieties}, and
the geometric input of Davidson and Wooley used in
\src{Modular_Mean_Values}. If $A\subseteq\F_p$, $|A|=N\ge1$,
$|A+A|\le C_0N$ and $w$ is any complex weight on $A$, then
\[
 \frac1{p^t}\sum_{\xi\in\F_p^t}
 \left|\sum_{x\in A}w_x e_p\left(\sum_j \xi_j x^{k_j}\right)\right|^{2K}
 \ll_{\eps,C_0,\mathbf k} N^\eps \|w\|_2^{2K}
       \prod_j\max\{1,N^{k_j}/p\}.
\]
The norm uses counting measure. For the $2s$-th moment with $s\ge K$,
replace $\|w\|_2^{2K}$ by $N^{s-K}\|w\|_2^{2s}$.
\end{theorem}

\begin{proof}[Sharpness and the higher moments]
Take the first $N$ positive integers reduced modulo $p$ and unit weights.
The power sums $F_s$ take at most
$O_{s,\mathbf k}(\prod_j\min\{p,N^{k_j}\})$ values, by first computing
each sum in the integers. Orthogonality counts ordered pairs of tuples
with identical image. Cauchy--Schwarz bounds this from below by
\[
  \gg_{s,\mathbf k} N^{2s-K}\prod_j\max\{1,N^{k_j}/p\}.
\]
For the upper bound beyond $K$, bound each extra copy of the inner
sum by $\sqrt N\|w\|_2$. This also proves that the powers in the
higher moment estimate are necessary in general.
\end{proof}

For degrees $1,2,3$ and $N\asymp\sqrt p$ the twelfth moment thus
costs a factor $p^{1/2}$, entirely from the cubic. The mechanism
in the manuscript is to choose an auxiliary affine congruence on
the sites and apply the resulting height saving with a different
order of contact for each equation. At $N=p^\alpha$ the cost in units
of $\log p$ becomes $\sum_j(k_j\alpha-1)_+$. This intermediate comparison
applies away from bounded-degree polynomial paths. At $m=K$, adjunction
on the projective power-sum fibre with its hyperplane at infinity
gives trivial log canonical class. The log canonical singularity
input lets a top form pull back to a resolution with only simple
boundary poles. A covering family of polynomial paths would then
give, after transverse slicing, a nonzero form whose restriction
as a section along a general parameter line belongs to
$\mathcal O_{\PP^1}(-1)$. This excludes a dense path locus. Exceptional
tuples still have to be counted, including those carrying most of
the weight. The following deduction explains how the uniform cutoffs
enter the weighted argument.

\paragraph{Counting the exceptional tuples.}
For every nonempty set $I$ of indices choose a nonzero polynomial
$B_I$ of bounded degree vanishing on all subtuples admitting a path
of degree up to the common cutoff in the corresponding fibre.
Set $B_\varnothing=1$. In descending order of size construct
$D_I$ by multiplying $B_I$ by one nonzero coefficient of
$D_{I\cup\{j\}}$ in the variable $x_j$ for every $j\notin I$.
All $D_I$ are nonzero polynomials and $D_\varnothing$ is constant.
Assign each tuple to a maximal $I$ for which $D_I(x_I)\ne0$,
breaking ties consistently. Put $J=I^c$. Each fixed $x_I$ admits
$O(1)$ completions in this class, because each omitted coordinate
must annul a nonzero univariate polynomial. Conversely, fixing
$x_J$ and the value of $F_K$ gives at most
$B\ll N^\eps\prod_j\max(1,N^{k_j}/p)$ choices of $x_I$ by the
path-free comparison. Writing $W_I=\prod_{i\in I}|w_{x_i}|$,
Cauchy--Schwarz over $x_J$ and then on the fibre in $x_I$ bounds
the squared contribution at a value $\nu$ by
\[
 \|w\|_2^{2|J|}\, B
       \sum_{\substack{x\text{ assigned to } I\\F_K(x)=\nu}} W_I^2.
\]
After summing in $\nu$ the completion bound gives
$O(B\|w\|_2^{2K})$. There are boundedly many classes. This proves
the critical moment from the two geometric inputs by orthogonality.

The tenth moment for degrees $1,2,3$ at $N\asymp\sqrt p$ is a
useful next test. The sixth moment of the quadratic subsystem
bounds the sixth moment of the full system by twisting the weights
by a fixed cubic phase and averaging. H\"older interpolation with
the twelfth moment then costs $N^{2/3+\eps}$ over $\|w\|_2^{10}$.
The interval lower bound permits $N^\eps$. Closing this gap calls
for an estimate below the critical number of summands.

\paragraph{Exact equations.}
In a characteristic-zero integral domain, sum
$\prod_{i=1}^s w_{x_i}\overline{w_{y_i}}$ over $x,y\in A^s$ with
$F_s(x)=F_s(y)$. The conditional upper bound is
\[
   \ll N^\eps\max\{1,N^{s-K}\}\|w\|_2^{2s}
\]
for fixed $s$, degrees and doubling bound. Indeed the finite
specialization theorem of Vu, Wood and Wood, \emph{Mapping incidences},
allows passage to an arbitrarily large prime field preserving nonzero
differences in $A$, in $A+A$, and in all corresponding power-sum
coordinates. Choose $p>N^{k_t}$ and transport the weights unchanged.
Orthogonality gives the desired sum exactly. For $s<K$ use monotonicity
of the frequency norms on a probability space. For example degrees
$1,3,7$ give $O(N^{11+\eps})$ solutions on twenty-two variables for
unit weights, regardless of gaps in the progression. Removing the
doubling condition would require control of the sites beyond the
progression model.

\subsection{Path-free comparison and exceptional tuples}

Write $d=(d_1,\dots,d_t)$ with $t,d_j>0$, and put
\[
 P_d(x)=\sum_j(d_jx-1)_+,\qquad Q_d(N,p)=\prod_j\max\{1,N^{d_j}/p\}.
\]
Call a common zero of $G_1,\ldots,G_t$ regular at level $a$ if every
polynomial map of degree at most $a$ through it, over the algebraic
closure and contained in the zero set, is constant. This condition
also makes sense at singular points.

\begin{proposition}
Fix $n\ge1$, $d$, a doubling bound and $\eps>0$. Assume the proper
progression and sparse comparison inputs and the geometric data
described below, with truncated Vojta for the indicated fixed pairs.
There exist $a,D$ such that, for every prime $p$, every $1\le N\le p$,
every product of $n$ sets in $\F_p$ of sizes at most $N$ satisfying
the doubling bound and every system $\deg G_j\le d_j$, the number of
common zeros regular at level $a$ in the product is at most
$D N^\eps Q_d(N,p)$.
\end{proposition}

\begin{proof}
An empty factor is immediate. For $N^{\max d_j}\le p$, every monomial
in the simplex of degree $\max d_j$ fits the scalar box. Apply the
sparse grid comparison with exponent $\eps/n$. The volume is at most
$N^n$. This gives the desired estimate with $Q_d=1$, and is sufficient
for the specialization to exact equations. See
\leanref{BeyondBox/MomentGeometry/Small}{31}{BeyondBox.MomentGeometry.Arithmetic.small_case} and
\leanref{BeyondBox/MomentGeometry/Models}{49}{BeyondBox.MomentGeometry.SmallModels.input}.

Suppose the remaining range fails. At level $m$ take a counterexample
with $D=(m+1)^n$. The trivial bound $p^n$ gives $p>m$.
Writing $x=\log_pN$, the loss is exactly
$p^{x\eps+P_d(x)}$. Pass to a subsequence with
$x\to\alpha\in[1/\max d_j,1]$. Fix $\beta$ strictly between
$P_d(\alpha)$ and $P_d(\alpha)+\alpha\eps$. There are eventually at
least $p^\beta$ sites. Choose rational $\theta,v,r$ and an integral
path level $L>3$ so that
\[
 \theta>\alpha,\quad 0<v\le1,\quad N\le p^v,\quad
 r\ge 2/3,\quad r\theta>1,\quad rv<1,\qquad
 h:=P_d(\theta)+3n/L<\sigma<\beta .
\]
Indeed one can first take $\theta$ close to $\alpha$, then choose
$v$ between $\alpha$ and $\min(1,\theta)$ if $\alpha<1$, and $v=1$
otherwise. The interval for $r$ is nonempty. The level $L$ is fixed
before returning to the sequence. These choices are formalized in
\leanref{BeyondBox/MomentGeometry/Escaping}{88}{BeyondBox.MomentGeometry.Arithmetic.escape} and
\leanref{BeyondBox/MomentGeometry/Escaping}{185}{BeyondBox.MomentGeometry.Arithmetic.choose_rates}.

Use the proper progression enclosure of Green and Ruzsa,
\emph{Freiman's theorem in an arbitrary abelian group}, Theorem 1.1
(\url{https://arxiv.org/pdf/math/0505198}).
In the prime cyclic group the whole-group case uses one digit of
length $p$. Unit lengths pad the ranks. Properness bounds each
digit by $p-1$. Use positive representatives of the projection
coefficients and the row lifts described in the moment argument.
Extra constant rows leave $P_d$ unchanged. The scalar determinant
bound from the sparse comparison applies because each progression
has size $O(p^v)$ and is proper.

Fix a common integral path witness from the finite list. On the
resulting family apply the prime-support descent starting at an
exponent $\alpha'\in(\sigma,\beta)$. For $b$ digit coordinates,
decrease by $(\alpha'-\sigma)/(b+1)$ each time a strictly larger prime
ideal of relations is imposed. The height bound stops the descent.
This gives a stable support of size exceeding every fixed multiple
of $p^{\tau+\gamma}$ on the chosen ultrafilter, with $\tau\ge\sigma$
and $\gamma>0$. Every subfamily exceeding every fixed multiple of
$p^\tau$ there has the same relations. See
\leanref{BeyondBox/MomentGeometry/Series}{70}{BeyondBox.MomentGeometry.Arithmetic.Series.choose_support}.

\paragraph{Choosing a single auxiliary congruence.}
Here are the chart assumptions in
\leanref{BeyondBox/MomentGeometry/Assembly}{57}{BeyondBox.MomentGeometry.Arithmetic.Model.Charts} and
\leanref{BeyondBox/MomentGeometry/Trial}{127}{BeyondBox.MomentGeometry.Selection.Prepared}. Fix $B\ge1$ with
$B>\sigma$ and a parameter height constant $C_1$ before the number
$R$ of copies. For any required open, chart tests of polynomial height
are nonzero on at least half the support. A prime
$p^B<\ell\ll p^B$ preserves a further half by the sparse prime
selection lemma. Set $U=\lfloor\ell p^{-\sigma}\rfloor$ and
$\pi=U/\ell\ge p^{-\sigma}/2$. On these sites the data give integral
evaluation columns $v_x$ with Gram determinant at most $p^D$.
Any subset on which the evaluations lose rank has size $O(p^\tau)$.
The auxiliary columns $c(u)$ vanish off $1\le u\le U$ and satisfy
$\mathbb E_u c(u)c(u)^t=\pi I$, with squared entries bounded by $M$.
If $s$ is the dimension of the tensor of the two systems,
$s^2 M=O(1)$. A polynomial specifying the desired open has a
nonzero evaluation before selection. Separately in each site and
auxiliary integer it expands in the indicated tensor basis, and
separately in each form coefficient it has degree less than $p$.
Successful integral tuples must lift to the desired open.

Choose $\tau<q<q'<\tau+\gamma$, set $\eta=p^{-q}$ and
$J=\lceil p^{q'}\rceil$. After at most $J$ deletions independence
persists. Normalize the evaluation columns to $b_x$ with
$\sum_x b_x b_x^t=I$, by taking an orthonormal basis of the span.
Deleting $x$ multiplies the original Gram determinant by
$1-\|b_x\|^2$. Delete a site whenever any squared entry exceeds
$\eta$, renormalizing each time. The determinant remains a positive
integer, and $(1-\eta)^Jp^D<1$, so the procedure stops before $J$
deletions. This is \leanref{BeyondBox/MomentGeometry/Pruning}{82}{BeyondBox.MomentGeometry.Selection.prune}.

For a uniform random affine form $a$ modulo $\ell$, distinct remaining
sites have pairwise independent uniform images, since the digits are
separated modulo $\ell$. Write $G$ for the Gram matrix of
$b_x\otimes c(a(x))$. Each entry of $G-\pi I$ is a sum of centered
terms. Its mean square is at most $\eta M\pi$ by pairwise independence,
$\sum_x(b_{xi}b_{xj})^2\le\eta$ and
$\mathbb E(c_i c_j)^2\le M\pi$. Consequently
\[
 \mathbb E\|G-\pi I\|_{\mathrm F}^2\le s^2\eta M\pi<\pi^2 .
\]
For one form the sampled evaluations are injective on the tensor
space by Cauchy--Schwarz. Apply this in each of the $R$ places and
use univariate interpolation on the $p$ lifts of each coefficient.
Vanishing on all selected tuples would give identical vanishing
before selection. This proves existence of an allowed tuple with
$1\le u_i\le U$, $a(x_i)\equiv u_i\bmod\ell$ and form coefficients
in $[0,p\ell)$. See \leanref{BeyondBox/MomentGeometry/Trial}{78}{BeyondBox.MomentGeometry.Selection.Trial.choose}
and \leanref{BeyondBox/MomentGeometry/Records}{136}{BeyondBox.MomentGeometry.Selection.OpenData.hit}.

\paragraph{The height inequality.}
For the original model use the class
$H=K_Y+D_Y+2B_0+(1+Rh)F$. The geometric height hypotheses are
\leanref{BeyondBox/MomentGeometry/Graph}{34}{BeyondBox.MomentGeometry.Arithmetic.Evaluation}. They include the
graph blowup formula with discrepancy $R-1$, exceptional height at
least $\log\ell-O(1)$ from the congruence, bounded truncated count,
ample height $O(\log p)$, and upper bounds $C_1\log p+O(1)$ and
$\log p+O(1)$ for $B_0$ and $F$. Truncation on the allowed fixed pair
costs at most $\log p+O(1)$ by taking its rational error small enough.
The integers and form coefficients cost at most
$R(\log\ell-\sigma\log p)+(b+1)(\log p+\log\ell)$.
Combining gives
\[
 h_H\le[-R(\sigma-h)+B+(b+1)(B+1)+2C_1+2]\log p+O(1).
\]
Choose $R\ge3$ so the bracket is at most $-1$. This proves
\leanref{BeyondBox/MomentGeometry/Graph}{103}{BeyondBox.MomentGeometry.Arithmetic.Heights.negative}.

\paragraph{The unequal contact orders.}
Use the marked deformation, reduction and restriction data of the
sparse comparison with the given supports and corrected class $H$.
More precisely, \leanref{BeyondBox/MomentGeometry/Surface}{25}{BeyondBox.MomentGeometry.Arithmetic.ComparisonClass}
and \leanref{BeyondBox/MomentGeometry/Dimension}{132}{BeyondBox.MomentGeometry.Contact.Spread} specify the bundle
and curve realizations, the slope steps and marked families with the
tangent and equation counts. At a place of contact $m$ and common
pole allowance $a_0$, add
$e_j=\lceil m(d_j\theta-1)_+\rceil$ coefficients of
$G_j(x+y)-G_j(x)$ starting at order $m$ after accounting for the
common pole clearing. Taking differences retains the base point.
Together with the moving zeros from the clustered interpolation
argument the expense is at most $hm+O(1)$ per place.

If the dimension exceeds the resulting number of equations, the
normalization argument produces a moving direction. Normalize its
largest pole to order one. The marked sections detect a nonzero
coefficient of order at most $vm$ before the pole shift. At slope
$r/m$ the peak has size $g\ge1-rv>0$, and each row enjoys the margin
\[
 -d_j+(m+e_j)r/m\ge r-1/\theta>0 .
\]
For the witness exponent $C$ and support degree $\Delta$, choose
$N_0\ge2$ so that
$(C+\Delta+1)r/N_0<\min(r-1/\theta,(1-rv)/L)$.
The active place has $m>N_0a_0$. The bound $r\ge2/3$ and
$2a_0<m$ exclude terms above degree $2m$ in the leading polynomial.
The clustered jet estimate gives a zero of multiplicity at most $L$.
The second substitution at that zero leaves precision greater than
$Ca_0r/m$, contradicting the surviving path witness.
This proves the dimension bound
\leanref{BeyondBox/MomentGeometry/Interpolation}{42}{BeyondBox.MomentGeometry.Contact.height}.

The marked tangent and equation estimates now give the corrected
curve inequality up to a fixed error. At sufficiently large reduction
characteristic the iterated slope cost divided by the Frobenius power
is at most the initial cost plus any prescribed positive error.
Letting the power grow removes the fixed error
(\leanref{BeyondBox/MomentGeometry/Dimension}{139}{BeyondBox.MomentGeometry.Contact.Spread.curve}). Polarization
therefore gives a nonnegative normalized value on $H$ for the height
functional satisfying the determinant tests. The required height
rules, symmetry and frame realizations are part of the model data.
Selection makes the generic filter nontrivial, so the negative height
bound contradicts this value. This proves the conditional comparison
in \leanref{BeyondBox/MomentGeometry/Large}{71}{BeyondBox.MomentGeometry.Arithmetic.proposition_two}.
The construction of the chart and geometric model data themselves
remains external.
\end{proof}

\paragraph{Excluding paths at the critical number of coordinates.}
Let $K=\sum_j k_j$ for distinct positive $k_j$, and
$H=\prod_j F_{K,j}$, where $F_{K,j}=\sum_{i=1}^K x_i^{k_j}$.
The geometric premise
\leanref{BeyondBox/MomentGeometry/Charts}{43}{BeyondBox.MomentGeometry.GenericInput} supplies a logarithmic
chart for $dx_1\wedge\cdots\wedge dx_K/H$ at infinity along a
polynomial arc meeting $H\ne0$. The next subsection derives it from
jet-flatness for power sums, a general jet criterion and the local
description of a resolution. Here is why the latter description is
appropriate. Homogeneity gives the dehomogenized pair on
each chart by splitting off the invertible scaling variable. At
infinity add the transverse coordinate divisor. Since $\deg H=K$
the displayed form has just the additional simple boundary pole.
On a log resolution choose local parameters at the centre of the
arc over infinity, translating ordinary parameters to units.
The resulting logarithmic expression has a coefficient $A/B$
regular there, hence $\deg A\le\deg B$.

\begin{lemma}
Under this chart premise, at any fixed path level and all sufficiently
large primes the full path locus is contained in a nonzero hypersurface
of uniformly bounded degree. Together with the regular comparison this
gives both counts of \leanref{BeyondBox/MomentGeometry/Counts}{23}{BeyondBox.MomentGeometry.Counts}.
\end{lemma}
\begin{proof}
Write $f$ for the arc and $u_i/v_i$ for its resolution coordinates.
For any list of derivations $\delta_j$ the cleared chart identity is
\[
 B\prod_i(u_iv_i)\det(\delta_j f_i)
 =A H(f)\det(v_i\delta_j u_i-u_i\delta_j v_i).
\]
Suppose the initial coordinates are algebraically independent in
characteristic zero and all power sums are constant along the arc.
They are nonzero by independence. Derivations dual to the initial
coordinates give a Jacobian equal to the identity at zero. If the
arc moves, its derivative vector is nonzero, so replacing some
column by this vector leaves the determinant nonzero. In the new
column on the right every nonzero entry has degree strictly below
$\deg u_i+\deg v_i$. In every other column the same inequality holds
weakly. The determinant identity is impossible by degree. See
\leanref{BeyondBox/MomentGeometry/Pole}{94}{BeyondBox.MomentGeometry.LogChart.vanish} and
\leanref{BeyondBox/MomentGeometry/Obstruction}{34}{BeyondBox.MomentGeometry.generic}.

If uniformity failed, the product-of-fields construction of
\href{https://github.com/pissedmf/box-congruences-and-reciprocal-moments/tree/b843a3fbdd6b892d894d463fef1b7af3d9ab2db4/box-congruences-and-moments/lean/BeyondBox/Generic}{\src{BeyondBox.Generic}} would give an independent point in
characteristic zero. The bounded-degree paths assemble coefficient
by coefficient. The positive-degree coefficients generate the unit
ideal in the product since at each point one is nonzero and the
list is finite. Hence motion survives passage to the field quotient,
a contradiction. This proves \leanref{BeyondBox/MomentGeometry/Transfer}{77}{BeyondBox.MomentGeometry.hypersurface}.

Choose the path cutoff uniformly over the finitely many nonempty
coordinate sets. Start with the full test of degree at most $b$ over
the algebraic closure. Descending to $I$, for each $j\notin I$
specialize coordinate $j$ of the parent test on $I\cup\{j\}$ at a
constant leaving it nonzero. Multiply these specializations.
The new test is nonzero, has degree at most $b(K+1)^{|I^c|}$ and
excludes paths because a path can be padded by a constant coordinate.
The empty test is a nonzero constant.

Choose a passing set $I$ of maximum cardinality for each tuple.
For fixed retained coordinates the parent test in each omitted
variable is nonzero by construction, and must vanish at the omitted
coordinate. Root counting gives at most $(b(K+1)^K+1)^K$ completions.
Conversely, fixing the omitted coordinates and the full sum specifies
the retained power sums by subtraction. The retained tuple passes
the regularity test, so there are at most $D N^\eps Q_k(N,p)$ choices.
For empty $I$ there is at most one choice. At bounded primes use the
full set of coordinates and enlarge $D$ by a bounded factor.
These are \leanref{BeyondBox/MomentGeometry/Hierarchy}{106}{BeyondBox.MomentGeometry.tests},
\leanref{BeyondBox/MomentGeometry/Completions}{95}{BeyondBox.MomentGeometry.completion_bound} and
\leanref{BeyondBox/MomentGeometry/Partition}{80}{BeyondBox.MomentGeometry.counts}.
\end{proof}

\subsection{Jet calculation for the logarithmic chart}
This supplies the product step in the geometric premise for excluding
paths at $K=\sum_j k_j$ coordinates.

\begin{lemma}
Let $F=(F_j)_j$ be a polynomial map with rational coefficients, and
suppose its maps on jets over $\C$ are flat. For $H=\prod_j F_j$ the
locus of length-$m$ jets on $H=0$ has codimension at least $m$ for
each $m\geq 1$.
\end{lemma}

\begin{proof}
Write the universal arc as
$x_i(T)=\sum_{0\leq a<m}x_{ia}T^a$. In the spectrum of the polynomial
ring in the $x_{ia}$ the underlying locus is
\[
 \{T^m\mid H(x(T))\}=
 \bigcup_{\substack{0\leq b_j\leq m\\ \sum_j b_j=m}}
 \bigcap_j\{T^{b_j}\mid F_j(x(T))\}.
\]
Indeed, reduce coefficients modulo any prime. In the resulting domain
$T$ is prime. Remove a factor of $T$ from one divisible factor and
repeat $m$ times, counting the removals for each $j$. This also works
when a factor is zero. Multiplication gives the converse. See
\leanref{BeyondBox/PowerJets/Locus}{59}{BeyondBox.PowerJets.vanishing_prod}.

Each intersection pulls back a coordinate subspace on the target jet
space, defined by exactly $m$ distinct variables. Adding these variables
one at a time gives a chain of $m$ strict inclusions of prime ideals.
For any source prime in the intersection, its contraction contains the
last ideal. Going down for the flat map gives height at least $m$ for
the source prime. The same bound holds on the finite union
(\leanref{BeyondBox/PowerJets/Locus}{79}{BeyondBox.PowerJets.product_codim}).
\end{proof}

Take $0<k_1<\dots<k_t$ and $F_j=\sum_{i=1}^K x_i^{k_j}$. The external
jet-flatness input is the consequence of Davidson and Wooley,
\emph{Bombieri--Lang and the main conjecture for systems of diagonal
equations}, Theorems 1.8, 1.9(ii), Lemma 2.3 and p.~7
(\url{https://hexagonmath.org/pdf/2612.01303v1}). For consecutive
degrees starting at $1$, the all-ones coefficient sum is $K\ne 0$.
The other systems already have threshold $K$. The external jet
criterion of Musta\c{t}\u{a}, \emph{Singularities of pairs via jet
schemes}, Theorem 0.1
(\url{https://arxiv.org/pdf/math/0102201}), uses jet index $m-1$
here. With the analytic interpretation of the threshold it gives
local integrability of $|H|^{-2s}$ for $0<s<1$.

The remaining resolution input concerns any log canonical homogeneous
form of degree the ambient dimension $K$. Along a polynomial arc $f$
with $H(f)\ne 0$, it supplies coordinates $u_i/v_i$, a matrix $J$ and
a common denominator $D$ with
\[
 D\,df_i=\sum_j J_{ij}(v_j\,du_j-u_j\,dv_j),\qquad
 \frac{A}{B}=
 \frac{\det J\prod_i u_iv_i}{D^K H(f)}
 \quad\text{regular at infinity}.
\]
After changing to the reciprocal parameter, clearing a local unit
denominator gives $\deg A\leq\deg B$ by comparing orders at zero.
Taking determinants on arbitrary lists of derivations gives precisely
the cleared chart identity. Thus \leanref{BeyondBox/PowerJets/Main}{25}{BeyondBox.PowerJets.genericInput}
provides the premise for the path argument. The conditional weighted
bound is \leanref{BeyondBox/PowerJets/Main}{41}{BeyondBox.PowerJets.modular}.

\subsection{Weighted power sums and exact equations}

Let $k_1<\cdots<k_t$ be positive integers and $K=\sum_j k_j$.
For $A\subseteq\F_p$ with $N=|A|\ge1$ and $|A+A|\le C_0N$,
put $m=\sum_{x\in A}|w_x|^2$ and
\[
 S(\xi)=\sum_{x\in A}w_x e_p\Bigl(\sum_j\xi_j x^{k_j}\Bigr),
 \qquad
 M_s=p^{-t}\sum_{\xi\in\F_p^t}|S(\xi)|^{2s}.
\]
Write
\[
 L(N,p)=\prod_j\max(1,N^{k_j}/p).
\]
We use $e_p(z)=\exp(2\pi i z/p)$.
The geometric result for this chapter supplies a partition of $A^K$ by
subsets $I$ of the coordinate positions. Write $J=I^c$. In class $I$
at most $C$ tuples share a fixed $x_I$. At most $B$ share a fixed
$x_J$ and a value of $F_K(x)=(\sum_i x_i^{k_j})_j$.
Here $C$ is bounded independently of the field, and
$B=D N^\eps L(N,p)$ under the hypotheses on doubling and the geometric
and arithmetic inputs of \leanref{BeyondBox/MomentGeometry/Partition}{80}{BeyondBox.MomentGeometry.counts}.
The constants $C,D$ can be taken at least one, depending only on
$\mathbf k,C_0,\eps$.
More precisely, the geometric input is a characteristic-zero
logarithmic chart for the power-sum product. The arithmetic input
bounds the number of regular solutions, after excluding polynomial
paths at a cutoff independent of the prime and of the sets. The
proof below needs both bounds only for systems on subsets of the
$K$ positions.

\begin{theorem}[C01, Theorem A]
Under these inputs,
\[
 M_s\le 4^K CD\,N^\eps L(N,p)\,N^{\max(0,s-K)}m^s
\]
for all integer $s\ge0$. In the range $N^{k_j}\le p$ for every $j$
one only needs the comparison restricted to that range.
\end{theorem}

\begin{proof}
Write $W_I(x_I)=\prod_{i\in I}w_{x_i}$.
Expanding $S(\xi)^s$ and summing each character separately gives
\[
 M_s=\sum_\nu\Bigl|\sum_{F_s(x)=\nu}\prod_i w_{x_i}\Bigr|^2 .
\]
This also identifies $M_s$ with the complex sum over ordered pairs
of tuples with equal power-sum vectors, including all conjugations
(\leanref{BeyondBox/ModularMoment/Fourier}{86}{BeyondBox.ModularMoment.moment_eq_matching}).
At order $K$, denote the contribution of class $I$ to the inner
sum at $\nu$ by $g_I(\nu)$. Cauchy--Schwarz on $x_J$, followed by
Cauchy--Schwarz within the fibre at fixed $x_J,\nu$, gives
\[
 |g_I(\nu)|^2\le m^{|J|}B
 \sum_{\substack{x\text{ in class }I\\F_K(x)=\nu}}|W_I(x_I)|^2 .
\]
When we sum in $\nu$, each $x_I$ contributes at most $C$ times. The
product formula for the mass therefore gives
$\sum_\nu|g_I(\nu)|^2\le BCm^K$. The triangle inequality in the
profile norm over at most $2^K$ classes gives the asserted critical
estimate. The Lean proof sums the profile norms of the fixed-$x_J$
pieces before applying Cauchy--Schwarz, with the same bound
(\leanref{BeyondBox/ModularMoment/Completion}{117}{BeyondBox.ModularMoment.counts_energy}).

For $s>K$ use $|S(\xi)|^2\le Nm$ on the extra factors.
For smaller orders use $M_i^2\le M_{i-1}M_{i+1}$, another application
of Cauchy--Schwarz. Indeed if $M_i$ first exceeds $E m^i$ for $E\ge1$,
then $M_i>m M_{i-1}$ since $M_0=1$. Log convexity preserves that
strict inequality at the next index, forcing $M_K>E m^K$.
This reasoning includes $m=0$.
See \leanref{BeyondBox/ModularMoment/Theorem}{25}{BeyondBox.ModularMoment.modular}. Combining the regular
comparison with the fixed-pair truncation hypothesis, the small
sparse models and the large-range geometric models gives the
critical statement \leanref{BeyondBox/ModularMoment/Application}{32}{BeyondBox.ModularMoment.theorem_A}.
The same data give every order via
\leanref{BeyondBox/ModularMoment/Application}{23}{BeyondBox.ModularMoment.from_models}.
\end{proof}

\begin{corollary}[Sharpness and the cubic transition]
For $1\le N\le p$, unit weights on the first $N$ positive integers
reduced modulo $p$, and $s\ge K$,
\[
 M_s\ge (s+1)^{-t} N^{2s-K}L(N,p).
\]
For $(k_j)=(1,2,3)$ and $N^2\asymp p$, the conditional twelfth moment
is $O(p^{1/2+\eps}m^6)$ and the conditional tenth moment is
$O(N^{2/3+\eps}m^5)$.
\end{corollary}

\begin{proof}
The interval has distinct entries and doubling at most two.
The $j$th power sum before reduction lies between $0$ and $sN^{k_j}$,
so its number of residues is at most $\min(p,sN^{k_j}+1)$.
Multiplying by $\max(1,N^{k_j}/p)$ gives at most
$(s+1)N^{k_j}$. Cauchy--Schwarz on the image of $F_s$ now proves
the lower bound (\leanref{BeyondBox/ModularMoment/Lower}{91}{BeyondBox.ModularMoment.interval_lower}).
In the cubic example the loss is comparable to $N$, entirely from
the last degree. The upper bound for $M_6$ follows from Theorem A,
and the interval gives $M_6\gg N^7$. For $M_3$ hold the cubic
frequency fixed, absorb its phase in the weights and apply the
quadratic estimate. Averaging gives $M_3\ll N^\eps m^3$.
Combining $M_5^2\le M_4 M_6$ and $M_4^2\le M_3 M_5$ gives
$M_5^3\le M_3 M_6^2$, proving the stated exponent
(\leanref{BeyondBox/ModularMoment/Example}{26}{BeyondBox.ModularMoment.cubic_example}).
The expression from the interval
support argument is $N^4 L(N,p)=O(N^5)$ at this scale. This lower bound does not account for the additional $N^{2/3}$ in the upper bound.
\end{proof}

\begin{corollary}[Exact equations]
Assume the restricted geometric and arithmetic inputs for
$N^{k_j}\le p$ and the finite specialization theorem below.
For a finite nonempty subset $A$ of a characteristic-zero integral
domain with $|A+A|\le C_0N$,
\[
 0\le \sum_{F_s(x)=F_s(y)}\prod_i w_{x_i}\overline{w_{y_i}}
 \ll_{\mathbf k,C_0,\eps}N^\eps N^{\max(0,s-K)}m^s .
\]
\end{corollary}

\begin{proof}
Grouping summands by their common power-sum vector expresses the
weighted count as a sum of squared moduli, without any restriction
on the ambient cardinality.
Theorem 1.1 of V.~H.~Vu, M.~M.~Wood and P.~M.~Wood,
\href{https://arxiv.org/abs/0711.4407}{\emph{Mapping incidences}},
yields maps from $\Z[A]$ into arbitrarily large prime fields which
preserve nonvanishing of a prescribed finite set. Use all nonzero
differences among the sites, their pairwise sums and all coordinates
of the power-sum vectors of the tuples. The same indexing then
preserves the cardinality, doubling and each equality of moment
vectors. Leave the complex weights unchanged. For $p>\sum_jN^{k_j}$
all degree losses are one. Orthogonality identifies the exact sum
with the real nonnegative modular moment. The restricted estimate
applies uniformly in the domain
(\leanref{BeyondBox/ModularMoment/Models}{25}{BeyondBox.ModularMoment.exact_from_models}).
For unit weights, degrees $1,3,7$ on twenty-two variables give
$O(N^{11+\eps})$ solutions. Taking the two tuples identical
forces the power eleven. A rank-$r$ progression
has doubling at most $2^r$, since each doubled digit interval is
covered by two translates of the original one. Taking images of
the resulting covering shows that even an improper progression
satisfies this bound in terms of its image size
(\leanref{BeyondBox/ModularMoment/Progression}{47}{BeyondBox.ModularMoment.progression_examples}).
\end{proof}

\paragraph{Positive integral lifts for the comparison.}
Let $G_j$ over $\F_p$ have total degree at most $d_j$. Index the
rows and columns by a finite monomial set $\Lambda$ containing
every monomial of degree at most $\max_j d_j$, and assign the
equations to distinct rows. In row $j$ take the unique coefficient
in $[1,p]$ reducing to the coefficient of $G_j$ at every monomial
of degree at most $d_j$, including the zero coefficients. Set every
higher coefficient to zero. Each unused row represents the constant
$p$, with degree allowance zero. Thus the nonzero entries in every
row have precisely its prescribed degree range, their sizes are at
most $p$, and each integral polynomial is positive on positive
integral points (\leanref{BeyondBox/ModularMoment/Rows}{79}{BeyondBox.ModularMoment.Lift.bounds} and
\leanref{BeyondBox/ModularMoment/Rows}{102}{BeyondBox.ModularMoment.Lift.positive}).
For any ring map $\phi\colon\F_p\to R$, evaluation in $R$ of this
lift equals evaluation of $G_j$ via $\phi$, by expanding in
monomials. Hence integral lifts of solutions give positive multiples
of $p$ on positive sites. Taking $R=\overline{\F}_p[T]$ shows that
each polynomial path for the lifted system after reduction solves
the original system. If there is no nonconstant path through the
site of degree at most the cutoff, the square system is rigid there.
The existing integral witness criterion then gives a test whose
value is prime to $p$ (\leanref{BeyondBox/ModularMoment/Lift}{71}{BeyondBox.ModularMoment.Lift.unit}). The test list is finite,
so one fixed test works on at least the reciprocal list size as a
proportion of all sites (\leanref{BeyondBox/ModularMoment/Lift}{77}{BeyondBox.ModularMoment.Lift.retain}).

\subsection{A separate sixth-moment implication}

For an odd integer $q$, a unit $c\bmod q$ and an integer $H>0$, let
\[
 D_H(u,v;c)=
 \#\{u<x\le u+H,\ v<y\le v+H: xy\equiv c\bmod q\}
 -H^2\varphi(q)/q^2,\qquad \lambda=H^2/q .
\]
The average below runs over two complete periods.

\begin{proposition}[C01, Proposition 3]
Suppose for some $\eta,\delta>0$ and all sufficiently large odd $q$,
uniformly in the units $c$ and $q^{2/3-\delta}\le H\le q^{2/3+\delta}$,
\[
 \mathbb E_{u,v}|D_H(u,v;c)|^6\ll q^{-\eta}\lambda^4 .
\]
Then for each irrational $\alpha$ of irrationality exponent two
and all $s\ge0$,
\[
 \frac1N\#\{1\le m<n\le N:\|\alpha(n^2-m^2)\|_{\R/\Z}\le s/N\}
 \longrightarrow s .
\]
The moment estimate
is an open input, independent of the hypotheses for Theorem A.
\end{proposition}

\begin{proof}
We prove a rational rectangle estimate with explicit margins.
Choose $\tau>0$ with $200\tau\le1$, $400\tau\le\eta$ and
$50\tau\le\delta$. Write $R=N^\tau$, where $N$ may be real,
and take an odd denominator in the window
\[
  N^{3/2}R\le q\le N^{3/2}R^3 .
\]
Eventually $R^8 N\le q\le N^2$ and every positive integer up to
$R^2N^2$ has at most $R$ divisors, by the checked elementary
divisor estimate \leanref{BeyondBox/Tail/Divisor}{44}{BeyondBox.Pairs.Tail.pointwise}.
Set $H=\lfloor N/R^{20}\rfloor$ and $e=R^{-20}$.
If $d\mid q$ and $d\le R^8$, put $Q=q/d$.
Every integer $K\in[H/2,2H]$ is in the assumed band at $Q$.
Indeed $N^{3/2}R^{-7}\le Q\le N^{3/2}R^3$,
$N/R^{22}\le K\le N/R^{19}$ and $Q\ge N$.

\paragraph{Individual squares.}
For any unit target modulo $Q$,
\[
 |D_H(u,v;c)|\le eH^2/Q
\]
uniformly in the translations. Otherwise put
$\ell=\lfloor eH/10\rfloor\ge eH/20$.
For an excess enlarge to side $H+\ell$ and allow independent shifts
backwards by up to $\ell$. For a deficit shrink to side $H-\ell$
and allow independent forward shifts. The expected counts change by
at most $3\ell H/Q\le eH^2/(2Q)$. At least $\ell^2$ translated
squares therefore have discrepancy of magnitude at least $eH^2/(2Q)$.
Periodicity handles squares meeting the edge of a chosen period.
Comparison with the unnormalized sixth moment at the new side gives
\[
 e^8 H^6 \ll Q^{4-\eta}.
\]
But $H\ge N/R^{21}$, so the left side is at least $N^6/R^{286}$,
while the right is $O(N^6/R^{388})$.
This proves the claim simultaneously at all the required divisors
(\leanref{BeyondBox/ModularMoment/Delivery}{52}{BeyondBox.ModularMoment.Pair.available}).

\paragraph{Composite moduli.}
Write $T_q(a,c;X,Y)$ for the number of solutions with
$0<x\le X$, $0<y\le Y$ and $axy\equiv c\bmod q$.
For unit $c$ modulo $Q$, the coefficient can be absorbed into the
target if it is invertible. Otherwise the count is zero.
In either case take the corresponding density $\rho$, equal to
$\varphi(Q)/Q^2$ or zero. Tiling by squares and sandwiching each
side between adjacent multiples of $H$ yields
\[
 |T_Q(a,c;X,Y)-XY\rho|\le 7eD^2/Q
 \quad(0\le X,Y\le D,\ H\le eD).
\]
The surrounding grid rectangle has sides at most $2D$, so the sum
of square errors is at most $4eD^2/Q$. The change in area contributes
at most $3eD^2/Q$ (\leanref{BeyondBox/ModularMoment/Bound}{76}{BeyondBox.ModularMoment.Pair.rectangle_error}).

Now let $a$ be a unit modulo $q$, $c$ arbitrary and $d=(c,q)$.
The exact divisibility identity \leanref{BeyondBox/Hyperbola/Transform}{32}{BeyondBox.Pairs.Hyperbola.transform}
gives
\[
 T_q(a,c;X,Y)=\sum_{j\mid d}\sum_{b\mid d/j}
 \mu(b)\,T_{q/d}\bigl(ab,c/d;X/(jb),Y/(d/j)\bigr).
\]
For each solution the inner sum selects $j=(x,d)$ and then $d/j$
divides $y$. Dividing out $d$ makes $c/d$ a unit.
For $d\le R^8$ compare each transformed rectangle with the transformed
complete square of side $q$, multiplied by $XY/q^2$. Use the preceding
estimate with $D=RN$ and $D=q$, respectively. The main terms cancel
exactly. For $X,Y\le RN$ the error per term is at most
$14eR^2dN^2/q$ and there are at most $R^2$ terms. Thus
\[
 \left|T_q(a,c;X,Y)-\frac{XY}{q}G_q(c)\right|
 \le \frac{14N^2}{qR^8},\qquad
 G_q(c)=\sum_{\substack{1\le i\le q\\(q,i)\mid c}}\frac{(q,i)}q .
\]
Here $qG_q(c)=T_q(a,c;q,q)$ by counting complete rows.
The comparison uses no squarefree hypothesis
(\leanref{BeyondBox/ModularMoment/Good}{28}{BeyondBox.ModularMoment.Pair.Supply.good}).

\paragraph{A moving band.}
For any half-open interval of length $0\le L\le Rq/N$ sum in $c$ over
the integers in that interval. There are at most $2Rq/N$ terms, at
most $2q/(NR^6)$ of which have $(c,q)>R^8$. The latter bound follows
by summing $1+L/d$ over the large divisors of $q$. Even for these
residues the count is at most $R(1+XY/q)$ by counting the possible
positive products and their divisors. Also $G_q(c)\le R$, since
\[
 \sum_{i=1}^q (q,i)/q=\sum_{d\mid q}\varphi(d)/d\le R.
\]
Consequently the absolute error per exceptional residue is at most
$2R^3N^2/q$. Interchanging the residue sum and the row sum gives
$\sum_c G_q(c)=L+O(R)$ because each row has $L/(q,i)+O(1)$ allowed
multiples, with absolute error at most one. Combining the bounds gives
\[
 \left|\sum_c T_q(a,c;X,Y)-XYL/q\right|\le 33N/R^3
\]
(\leanref{BeyondBox/ModularMoment/Aggregate}{25}{BeyondBox.ModularMoment.Pair.Supply.aggregate}).
In particular for fixed positive $A,B,\gamma$, taking $X=AN$, $Y=BN$
and $L=\gamma q/N$ gives the normalized count
$\gamma AB+O(R^{-3})$ for $axy/q$ in any circular interval of length
$\gamma/N$.

\paragraph{Selecting an odd denominator.}
For an irrational $\beta$ of exponent at most two apply Dirichlet
approximation with $P=N^{3/2}R^2$. A reduced $a/b$ with $b\le P$ and
$|\beta b-a|\le1/P$ has $P\le b^{1+\tau/4}$ eventually, by the
definition of the exponent. Since $P\le N^2$, this implies
$b\ge N^{3/2}R$. If $b$ is even, take $b\le q<2b$ with $aq\equiv1\bmod b$.
Writing $aq-b a'=1$ gives an odd $q$ and a reduced fraction $a'/q$
at distance $1/(bq)$ from $a/b$. With odd $b$ just keep $a/b$.
In either case $q$ is in our window and
$|\beta-a'/q|N^3\le2/R^2$
(\leanref{BeyondBox/ModularMoment/Choose}{59}{BeyondBox.ModularMoment.Pair.near}).
An arbitrarily small enlargement and contraction of the arc, measured
in units $1/N$, now proves the rectangular limit for $\beta$.

This applies to every positive integer multiple of $\alpha$.
The checked triangle and parity argument
\leanref{BeyondBox/Limit/Parity}{69}{BeyondBox.Pairs.Limit.Dilations.same} uses the triangle
$0<u<v$, $u+v\le2N$ of area $N^2$. Subtracting the two sectors
with one coordinate even and adding twice the sector with both even
retains exactly half the area. The substitution $u=n-m$, $v=n+m$
then gives the limit for the arc of length $2s/N$.
For $s=0$ irrationality excludes every pair.
This proves the sufficient moment condition (\leanref{BeyondBox/ModularMoment/Conclusion}{27}{BeyondBox.ModularMoment.Pair.heath_brown}).
\end{proof}

The target normalization is that of D.~R.~Heath-Brown,
\href{https://arxiv.org/abs/0904.0714}{\emph{Pair correlation for
fractional parts of $\alpha n^2$}}, Conjecture 1.

\section{Translating the inputs}

Fix $q\ge2$, a unit $a$ modulo $q$ and $1\le H,K\le q$. Here $K$ now
counts target residues. Write $I_H(x)=x+\{1,\ldots,H\}$ and
\[
 A_H(x,y)=\frac1K\sum_{r=1}^K
 \#\{(u,v)\in I_H(x)\times I_H(y): auv\equiv r\ (q)\},
\quad D_H=A_H-\lambda,\quad\lambda=H^2/q .
\]
Translation averages use independent uniform residues. For composite
$q$, centring deserves some care. Put
$b_q(r)=\sum_{g\mid(q,r)}\varphi(q/g)/(q/g)$. There are
$\varphi(q/g)$ choices of $u$ with $(u,q)=g$ and then $g$ choices of $v$
if $g\mid r$, zero otherwise. Thus the complete count is $q b_q(r)$.
Each pair is seen by $H^2$ shifts, so
\[
 \anE A_H=\frac{\lambda}K\sum_{r\le K}b_q(r)
          =\lambda+O(\lambda\tau(q)/K).
\]
The last equality follows by replacing $\lfloor K/g\rfloor$ by $K/g$
and using $\sum_{g\mid q}\varphi(q/g)=q$.

The single-residue argument in \src{Modular_Mean_Values} is
separate. For a unit target and odd $q$, a sixth central moment
$\ll q^{-\eta}\lambda^4$ for some $\eta>0$ uniformly near
$H=q^{2/3}$ would imply the mean-spacing pair law for every
coefficient of irrationality exponent two. That moment remains an
open sufficient condition. The prime redistribution proof of the
mean-spacing law bypasses it.

Write (BH) for the two-factor box bound for a unit target modulo
\emph{every} $m$, with interval lengths $U,V\le m$ and arbitrary
translations, namely $O_\eps(m^\eps(1+UV/m))$. This is the particular
consequence of the conditional box paper used here.
\src{Averaged_Hyperbola_Moments} gives the following estimates for
$\anE|D_H|^2$, up to $q^{o(1)}$. The last column is its upper exponent
at $H=q^{7/11+o(1)}$, $K=q^{3/10+o(1)}$.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Inputs & Bound & Exponent\\
\midrule
All $q$, unconditional &
 $H^2/(qK)+H^{10/3}/q^2+H^4/(q^2K^2)$ & $4/33$\\
Prime $q>K$, unconditional &
 $H^2/(qK)+H^4/q^{5/2}$ & $1/22$\\
All $q$, (BH) &
 $H^2/(qK)+H^3/q^2+H^4/(q^2K^2)$ & $-3/110$\\
\bottomrule
\end{tabular}
\end{center}
In particular the last estimate bounds the proportion of translates
with $|D_H|\ge c\lambda$ by $q^{-63/110+o(1)}$ for fixed $c>0$,
since $\lambda=q^{3/11+o(1)}$.

\paragraph{How a box reappears.}
Write $e_Q$ as above for any modulus. Reducing the additive characters
to their conductors $Q\mid q$, $Q>1$, produces coefficients
\[
 C_Q(n)=\sum_{b\bmod Q}^{*} F_Q(b)e_Q(-\bar a n\bar b),\qquad
 F_Q(b)=K^{-1}\sum_{r=1}^K e_Q(-rb)
\]
at products $n=hk$ of translation frequencies. Here the star selects
units and bars on residues denote inverses. Indeed the complete
sum of $e_Q(abu v-hu-kv)$ over $u,v$ equals
$Qe_Q(-\bar a\bar b hk)$ by summing over $v$. A second completion,
now of $|C_Q(n)|^2$ against $e_Q(tn)$, forces
$\bar b-\overline{b'}\equiv at\bmod Q$.

\begin{lemma}[The modulus in the second completion]\label{an:lift}
For $t\ne0\bmod Q$ put $g=(t,Q)$. Choose a unit $d\bmod Qg$
with $gd\equiv at\bmod Q$ and let $w=d^{-1}\bmod Qg$. On pairs
of units $b,b'$ the last condition is equivalent to
\[
              (w-gb)(w+gb')\equiv w^2\pmod{Qg}.
\]
\end{lemma}
\begin{proof}
The prescribed value of $d$ is a unit modulo $Q/g$ and may be made
a unit at the other prime factors of $Q$ by the Chinese remainder
theorem. Expand the product and divide the congruence by $g$,
obtaining $w(b'-b)\equiv gbb'\bmod Q$. Multiplication by $d$
and division by $bb'$ recover the inverse difference. Each of
the two changes of variable is injective from residues modulo $Q$
to residues modulo $Qg$.
\end{proof}

This explains the need for the composite-modulus version of (BH)
even at a single conductor. In its absence the manuscript uses the
Weil--Estermann estimate. The weights $F_Q$ localize $b,b'$ on
dyadic intervals, while a nonzero integer $hk$ has subpolynomially
many factorizations. The axes require a separate Ramanujan sum.

\subsection{The cost of an individual centre}

Write $\|x\|$ for distance to the nearest integer. The statistic is
\[
 T_\sigma(N,s;\alpha)=\#\{1\le i<j\le N:
            \|\alpha(j^2-i^2)\|\le sN^{-\sigma}\},\qquad s>0 .
\]
For an irrational of irrationality exponent two, consecutive
convergent denominators satisfy $q_{i+1}=q_i^{1+o(1)}$. One can
choose $q=N^{1/b+o(1)}$ so that replacing $\alpha$ by $a/q$
costs $O(N^2/q^2)=o(N^{-\sigma})$ whenever
$1/2<b\le 2/(2+\sigma)$, taking $q$ just beyond the threshold
by a growing subpower factor at equality. Factoring $j^2-i^2$ gives
a triangle $0<u<v$, $u+v\le 2N$ with $u\equiv v\bmod 2$.
Its area is $N^2$, the parity density is $1/2$, and there are two
signs of the target. This accounts for the proposed main term
$sN^{2-\sigma}$.

For $0<\sigma<2$, take $H=q^{b+o(1)}$, $K=q^{1-\sigma b+o(1)}$.
Either of the following estimates uniformly along such sequences
would suffice for the main term via the translation argument.
\begin{align*}
 \anE_{x,y}|D_H|^4 &= o((H/q)^2\lambda^4),\\
 \sup_x\anE_y|D_H|^2 &= o((H/q)\lambda^2).
\end{align*}
Indeed if $|D_H|\ge c\lambda$ at one square, enlarge its side by
$\lfloor cH/10\rfloor$ for an excess or shrink by this amount for
a deficit, reducing $c$ to at most one. Every containing or contained
square of this new side retains discrepancy at least $c\lambda/2$
in absolute value by positivity. This gives $\gg_c H^2$ translates,
or $\gg_c H$ along the row with first endpoint unchanged. Either
moment estimate contradicts this. Tiling the triangle by squares
of fixed small relative side and treating parity by inclusion and
exclusion gives the stated transfer. In the latter step the
coefficients of the unrestricted, singly even and doubly even
products are $1,-1,-1,2$, with area factors $1,1/2,1/2,1/4$.

At $\sigma=11/10$ the row bound from (BH) is
$q^{o(1)}(\lambda+\lambda^2/K)$. From $b=7/11$ to $20/31$ its
exponent is $2b-1$, whereas the sufficient threshold is $5b-3$.
The gap decreases from $1/11$ to $2/31$. At the latter endpoint
one can see what a further estimate must exploit. For $g\mid q$,
$g\le K$, set $Q=q/g$, $M=\lfloor K/g\rfloor$ and
\[
 S_g(t)=\sum_{\substack{gw\in I_H(x)\\(w,Q)=1}}
            e_Q(-t\overline{aw}),\qquad I_Q(k)=\sum_{v=1}^H e_Q(kv).
\]
Subtracting the row mean for this stratum, Parseval gives its
squared norm exactly as
\[
 \frac{1}{K^2Q^2}\sum_{k\ne0\bmod Q}|I_Q(k)|^2
                         \left|\sum_{r\le M} S_g(kr)\right|^2 .
\]
Cauchy--Schwarz in $r$ loses a factor $M$ over the diagonal.
The manuscript isolates the remaining signed sum for small
$\eta>0$, $d_0=2/31+\eta$, with $g\le q^{d_0}$,
$|r-r'|>Mq^{-d_0}$, $(r,r')<q^{d_0}$ and dyadic frequency scales
between $q^{7/31-\eta}$ and $q^{13/31+\eta}/g$. Cancellation for
these distinct dilates remains an open input.

\subsection{The averaged hyperbola and its product frequencies}

Fix $q\ge2$, an integer $a$ prime to $q$, and $1\le H,K\le q$.
Write $e_m(z)=\exp(2\pi i z/m)$. We use the count
\[
 A_H(x,y)=\frac1K\sum_{r=1}^K\sum_{u,v=1}^H
     {\bf 1}_{a(x+u)(y+v)=r\bmod q},\qquad
 D_H=A_H-\lambda,\qquad \lambda=H^2/q.
\]
Here $x,y$ are independent uniform residues. Lists retain multiplicity
when a side or target interval traverses a period.

\begin{lemma}[Translation bias]
With $b_q(r)=\sum_{g\mid (r,q)}\varphi(q/g)/(q/g)$,
\[
 {\mathbb E} A_H=\frac{\lambda}{K}\sum_{r=1}^K b_q(r),\qquad
 \big|{\mathbb E} A_H-\lambda\big|\le \lambda\tau(q)/K .
\]
\end{lemma}
\begin{proof}
At fixed offsets $u,v$, addition permutes both coordinates. If the
first residue has greatest common divisor $g$ with $q$, the second has $g$ choices
if $g\mid r$, and none otherwise. There are $\varphi(q/g)$ such first
residues, so the complete count is $q b_q(r)$. Sum over the $H^2$ offsets.
After interchanging the target and divisor sums, the multiplicity of $g$
is $\lfloor K/g\rfloor$. Replacing this by $K/g$ gives total $K$ by the
totient identity. The error is at most one per divisor.
See \leanref{BeyondBox/HyperCompletion/Mean}{80}{BeyondBox.HyperCompletion.mean_exact} and
\leanref{BeyondBox/HyperCompletion/Mean}{137}{BeyondBox.HyperCompletion.mean_bound}.
\end{proof}

For $Q\mid q$, $Q>1$, write
\[
 I_Q(h)=\sum_{u=1}^H e_Q(hu),\qquad
 F_Q(b)=\frac1K\sum_{r=1}^K e_Q(-br),\qquad
 C_Q(n)=\sum_{b\bmod Q}^{*} F_Q(b)e_Q(-a^{-1}nb^{-1}),
\]
where the star selects units. Orthogonality removes the constant mode
as $\lambda$. Every remaining residue has a unique representative
$(q/Q)b\bmod q$ with $b$ a unit modulo $Q$, since its gcd with $q$
is $q/Q$. For each $b$, the sum over $h,k\bmod Q$ of
$e_Q(-a^{-1}b^{-1}hk+hx+ky)$ is $Qe_Q(abxy)$, since summing over $k$
forces $h=aby$. Applied to all translated offsets this gives
\[
 D_H(x,y)=\sum_{\substack{Q\mid q\\Q>1}}
 \frac1{qQ}\sum_{h,k\bmod Q} I_Q(h)I_Q(k)C_Q(hk)e_Q(hx+ky).
\]
In the other direction summing first over $v$ forces $u=(ab)^{-1}k$, so
\[
  \sum_{u,v\bmod Q}e_Q(abuv-hu-kv)=Qe_Q(-a^{-1}b^{-1}hk).
\]
See \leanref{BeyondBox/HyperCompletion/Expansion}{65}{BeyondBox.HyperCompletion.complete_bilinear} and
\leanref{BeyondBox/HyperCompletion/Expansion}{165}{BeyondBox.HyperCompletion.discrepancy_expansion}.

\begin{lemma}[Lifting the completed graph]
Put $R_Q(t)=\sum_{n\bmod Q}|C_Q(n)|^2e_Q(tn)$. Then
\[
 R_Q(t)=Q\sum_{\substack{b,c\bmod Q\\b,c\ {\rm units}\\
                          b^{-1}-c^{-1}=at\bmod Q}}
            F_Q(b)\overline{F_Q(c)}, \qquad
 0\le R_Q(0)\le Q^2/K .
\]
For $r=(t,Q)$ and $m=Qr$, there is a unit $d\bmod m$ with
$rd=at\bmod Q$. Put $w=d^{-1}\bmod m$. The substitutions $X=w-rb$, $Y=w+rc$ send the
graph bijectively onto
\[
 \{(X,Y)\bmod m: XY=w^2\bmod m,\ (w-X,m)=r\}.
\]
\end{lemma}
\begin{proof}
Open the square and sum in $n$. At $t=0$ the graph is diagonal.
At nonzero frequencies the full periods of $K$ vanish, leaving
$s=K\bmod Q$ terms. Parseval over all frequencies on this remainder
gives the upper bound $Q^2s/K^2$.

The class of $at/r$ modulo $Q/r$ is a unit. Surjectivity of reduction
on unit groups lifts it to $d$ modulo $m$, so $atw=r\bmod Q$.
Multiplication by $r$
embeds residues modulo $Q$ in those modulo $m$. Expanding the product
and using this injection gives
\[
 XY=w^2\bmod m \quad\Longleftrightarrow\quad c-b=atbc\bmod Q.
\]
For unit $b$, $(w-X,m)=r$. Conversely this gcd condition recovers a
unique unit $b$. A point on the hyperbola has $X$ a unit, and
$Y-w=(w-X)wX^{-1}$ recovers the unit $c=bwX^{-1}\bmod Q$.
No coprimality between $r$ and $Q/r$ is needed.
See \leanref{BeyondBox/HyperCompletion/Weil}{80}{BeyondBox.HyperCompletion.graph_formula},
\leanref{BeyondBox/HyperCompletion/Weil}{119}{BeyondBox.HyperCompletion.R_zero_le},
\leanref{BeyondBox/HyperCompletion/Lift}{77}{BeyondBox.HyperCompletion.Lift.lifted_iff} and
\leanref{BeyondBox/HyperCompletion/Lift}{129}{BeyondBox.HyperCompletion.Lift.graph_sum}.
\end{proof}

\begin{sourceclaim}[Two separate inputs]
The classical Weil--Estermann estimate used below is
\[
 \Big|\sum_{X\bmod m}^{*}e_m(AX+BX^{-1})\Big|
    \le \tau(m)\sqrt{m}\sqrt{(A,B,m)} .
\]
See V.~Blomer, M.~S.~Risager and I.~E.~Shparlinski,
\emph{Triple sums of Kloosterman sums and the discrepancy of modular
inverses}, J.~London Math.~Soc. \textbf{112} (2025), e70291,
equation (1.4), \url{https://doi.org/10.1112/jlms.70291}.
It is a named input \leanref{BeyondBox/HyperCompletion/Base}{66}{BeyondBox.HyperCompletion.WeilEstermann}.
The alternative hypothesis \leanref{BeyondBox/HyperCompletion/Base}{59}{BeyondBox.HyperCompletion.BH} asks
that, for every $m\ge2$ and every unit target modulo $m$, the number of
solutions of a product congruence in arbitrary translated intervals of
lengths $U,V\le m$ be at most $B(m)(1+UV/m)$ for some uniform
$1\le B(m)\ll_\eps m^\eps$. Set $B(1)=1$.
\end{sourceclaim}

\begin{remark}[Interface to the box library]
The bridge uses the two linear factors in
\leanref{BoxMoments/Counting/Products}{129}{BoxMoments.modular_hyperbola}. At positive lengths its bound is
$A_\eta(UV)^\eta\max(1,UV/m)$. Represent the two translated coordinates
by integer lifts of the shifts plus the positive offsets. This embeds
the counted pairs in the library's fibre of the product map. Since
$UV\le m^2$, taking $\eta=\eps/2$ gives the required bound for every
$\eps>0$. A single loss $B(m)$ is obtained by taking the supremum of
$1$ and the counts divided by $1+UV/m$, over all admissible data for
that modulus. Empty sides contribute zero.
The implication \leanref{BeyondBox/HyperCompletion/Bridge}{132}{BeyondBox.HyperCompletion.BH_of_strict} starts
from \leanref{BoxMoments/Counting/Endpoint}{104}{BoxMoments.Leading.StrictRanges} in dimension two with
degree one on both sides. All prerequisites for that input remain
separate from the completion argument.
\end{remark}

The translation variance uses $C_Q(hk)$ at products of frequencies.
The following interval estimate controls such products even when their
integer representatives span several periods.

\begin{lemma}[Product-frequency input to the translation variance]
Let $1<Q\le q$, $(a,Q)=1$, $K\ge1$, and let $\mathcal I$ be any
interval of $T$ consecutive integers. Then
\[
 \sum_{n\in\mathcal I}|C_Q(n)|^2
 \ll_\eps q^\eps\left(\frac{TQ}K+E_Q\right),
 \qquad
 E_Q=\begin{cases}
 Q^{3/2} &\text{using Weil--Estermann},\\
 Q+Q^2/K^2 &\text{under (BH)}.
 \end{cases}
\]
The first input also gives $|C_Q(n)|\le \tau(Q)^2\sqrt Q$ for every $n$.
\end{lemma}
\begin{proof}
For the classical estimate, open the target sums on the lifted graph.
For $u,v\in[1,K]$ the phase is
$e_m(uX+vY-(u+v)w)$. The gcd restriction is exactly
\[
 \sum_{e\mid Q}\mu(e){\bf 1}_{re\mid w-X}.
\]
For each $e$, expand the indicator into its $re$ additive characters
with weight $1/(re)$. These change only the first coefficient of the
complete Kloosterman sum, leaving second coefficient $vw^2$. Its
absolute value is therefore bounded by $\tau(m)\sqrt m\sqrt{(v,m)}$.
The elementary estimate
\[
 \sum_{v=1}^K \sqrt{(v,m)}
 \le \sum_{v=1}^K (v,m)
 = \sum_{f\mid m}\varphi(f)\lfloor K/f\rfloor\le K\tau(m)
\]
gives $|R_Q(t)|\le Q\tau(Q)\tau(m)^2\sqrt m$.
Applying the same average to the single Kloosterman sum obtained by
opening $F_Q$ in $C_Q$ proves the pointwise bound.
See \leanref{BeyondBox/HyperCompletion/Restricted}{170}{BeyondBox.HyperCompletion.R_weil} and
\leanref{BeyondBox/HyperCompletion/Weil}{187}{BeyondBox.HyperCompletion.C_bound}.

For the box estimate let $j_+(b),j_-(b)$ denote the positive
representatives of $b,-b$ and put $f(j)=\min(1,Q/(Kj))$.
The geometric series gives $|F_Q(b)|\le f(j_+(b))+f(j_-(b))$.
For any fixed choice of signs on $b,c$, the conditions
$j_\pm(b)\le U$ and $j_\pm(c)\le V$ put $X,Y$ in intervals of lengths
$rU,rV$. Injectivity and (BH) bound the count by $B(m)(1+rUV/Q)$.
To sum with weights, set $f(Q+1)=0$ and $\delta_u=f(u)-f(u+1)$ for
$1\le u\le Q$. These differences are nonnegative and satisfy
\[
 f(j)=\sum_{u\ge j}\delta_u,\quad
 \sum_u\delta_u\le1,\quad
 \sum_u u\delta_u=\sum_{j=1}^Q f(j)
 \le \frac{2Q}K\log(1+Q).
\]
Applying the prefix count to both factors and summing the four sign
choices yields
\[
 |R_Q(t)|\le 4QB(m)\left(1+\frac{rQ}{K^2}(2\log(1+Q))^2\right).
\]
See \leanref{BeyondBox/HyperCompletion/Layers}{98}{BeyondBox.HyperCompletion.layer_bound} and
\leanref{BeyondBox/HyperCompletion/Signed}{175}{BeyondBox.HyperCompletion.R_BH}.

Finally, Fourier inversion on the interval gives the term
$TR_Q(0)/Q$ at zero. At $1\le j<Q$, the interval sum is bounded by
$Q/j+Q/(Q-j)$, including for $T>Q$. Both estimates above have
$|R_Q(j)|\ll_\eps q^\eps E_Q (j,Q)$ because $m\le q^2$. The needed
weighted harmonic sum satisfies
\[
 \sum_{j=1}^{Q-1}(j,Q)\left(\frac1j+\frac1{Q-j}\right)
 \le 4\tau(Q)\log(1+Q)
\]
by reflection and summation over divisors of $(j,Q)$.
See \leanref{BeyondBox/Targets/Weights}{76}{BeyondBox.Pairs.Targets.gcd_total} and
\leanref{BeyondBox/HyperCompletion/Complete}{88}{BeyondBox.HyperCompletion.complete_bound}.
For explicit constants set $L=4(1+\log q)$,
$P=\max_{1\le m\le q^2}\tau(m)$ and
$B_*=\max_{1\le m\le q^2}B(m)$. The factors multiplying
$TQ/K+E_Q$ can be taken as $P^4 L$ and $4B_* P L^3$ respectively.
Splitting the exponent among these factors gives the stated bound. This proves
\leanref{BeyondBox/HyperCompletion/Main}{102}{BeyondBox.HyperCompletion.short_weil} and
\leanref{BeyondBox/HyperCompletion/Main}{141}{BeyondBox.HyperCompletion.short_BH}.
\end{proof}

\subsection{Translation moments for an initial segment of targets}

For $q\ge2$, $(a,q)=1$ and $1\le H,K\le q$, let $A(x,y)$ be
$1/K$ times the number of triples $1\le u,v\le H$, $1\le r\le K$
with $a(x+u)(y+v)\equiv r\bmod q$. Set $\lambda=H^2/q$ and
$D=A-\lambda$. Write $\mathbb E$ for the uniform translation average.
In this subsection $\ll_* $ allows a factor $O_\eps(q^\eps)$ for
each $\eps>0$, uniform in all remaining integer data. The box input
(BH) bounds the number of solutions to $uv\equiv c\bmod m$, with
$c$ a unit and $u,v$ in arbitrary translated intervals of lengths
$U,V\le m$, by $O_\eps(m^\eps(1+UV/m))$.

\begin{theorem}
With the classical Weil--Estermann bound as input,
\[
 \mathbb E D^2 \ll_* H^2/(qK)+H^{10/3}/q^2+H^4/(q^2K^2).
\]
For prime $q>K$ this improves to $H^2/(qK)+H^4/q^{5/2}$
with the same convention. Under (BH),
\[
 \mathbb E D^2\ll_* H^2/(qK)+H^3/q^2+H^4/(q^2K^2).
\]
\end{theorem}
\begin{proof}
For each $Q\mid q$, $Q>1$, use the conductor expansion of
\leanref{BeyondBox/HyperCompletion/Expansion}{165}{BeyondBox.HyperCompletion.discrepancy_expansion}. With
$I_Q(h)=\sum_{1\le u\le H} e_Q(hu)$ and
$C_Q(n)=K^{-1}\sum_{r=1}^K\sum_{b\bmod Q}^{*}
e_Q(-rb-\bar a n\bar b)$ the coefficient at $(h,k)$ is
$I_Q(h)I_Q(k)C_Q(hk)/(qQ)$.
Averages of periodic functions modulo $Q$ agree over the two
translation domains. Apply Parseval before combining conductors by
Cauchy--Schwarz. This costs at most $\tau(q)^2$ times the largest
individual variance bound.

The zero-product coefficient on the axes satisfies
$|C_Q(0)|\le \tau(Q)\min(1,Q/K)$ by removal of complete periods
and M\"obius inversion on the units. For $Q$ prime and $K<Q$ it is
$-1$. Writing $B=\min(H,Q)$, the nonzero frequencies have
$\sum |I_Q(h)|^2\le QB$. Thus the origin costs
$\ll_* H^2/(qK)$ pointwise, and the rest of the axes cost
$\ll_*H^2B/(q^2Q)$ in mean square.

For $X\le |h|<2X$, $Y\le |k|<2Y$ in least absolute representatives,
group by the nonzero \emph{integer} product $n=hk$. There are
$O(\tau(|n|))$ pairs per product, with $|n|\le Q^2$. The completion
estimates apply even if the interval of products spans several periods.
They give a block sum of $|C_Q(hk)|^2$ bounded by
$\ll_* XYQ/K+E_Q$, where $E_Q=Q^{3/2}$ classically and
$E_Q=Q+Q^2/K^2$ under (BH). With $W_X=\min(B,Q/X)$ we have
$XW_X\le Q$ and $XW_X^2\le BQ$. The corresponding bound for the
mean square of this block is
\[
 \ll_* \frac{B^2Q}{q^2K}+\frac{B^4 E_Q}{q^2 Q^2}.
\]
Under (BH) use
$B^4/Q\le H^3$. Classically the complete Kloosterman bound also gives
$|C_Q(n)|\ll_*\sqrt Q$. For $Q\le H^{4/3}$ it gives
$B^2Q\le H^{10/3}$ in place of $B^4/\sqrt Q$. Otherwise
$B^4/\sqrt Q\le H^{10/3}$ directly. A prime modulus has the single
conductor $Q=q$. The named classical input is equation (1.4) of
\href{https://arxiv.org/pdf/2411.17823}{V.~Blomer, M.~S.~Risager
and I.~E.~Shparlinski, \emph{Triple sums of Kloosterman sums and the
discrepancy of modular inverses}}.

See \leanref{BeyondBox/HyperTranslate/Main}{28}{BeyondBox.HyperTranslate.variance_weil} and
\leanref{BeyondBox/HyperTranslate/Main}{42}{BeyondBox.HyperTranslate.variance_boxes}.
\end{proof}

\paragraph{Moments and persistence.}
Along every sequence $q\to\infty$, $H=q^{7/11+o(1)}$,
$K=q^{3/10+o(1)}$ with arbitrary unit multipliers, the upper exponents for $\mathbb E D^2$ are $4/33$ in
general, $1/22$ for primes and $-3/110$ under (BH). These follow
by taking the largest exponent among the displayed terms.
Since $\lambda=q^{3/11+o(1)}$, under (BH) the proportion with
$|D|\ge\eps\lambda$ is at most $q^{-63/110+o(1)}$ for fixed
$\eps>0$, by division by $\eps^2\lambda^2$.
See \leanref{BeyondBox/HyperTranslate/Main}{53}{BeyondBox.HyperTranslate.Standard.weil}
and \leanref{BeyondBox/HyperTranslate/Main}{59}{BeyondBox.HyperTranslate.Standard.boxes}.

\begin{lemma}
Fix $0<b,c<1$ and quantify over all sequences $q\to\infty$,
$H=q^{b+o(1)}$, $K=q^{c+o(1)}$ with $(a,q)=1$.
Either of the hypotheses
\[
 \text{(F)}\quad \mathbb E D^4=o((H/q)^2\lambda^4),
 \qquad
 \text{(R)}\quad \sup_x\mathbb E_y D(x,y)^2=o((H/q)\lambda^2)
\]
implies $\|D\|_\infty=o(\lambda)$.
\end{lemma}
\begin{proof}
Fix $0<t<1$ and let $d=\lfloor tH\rfloor$. If $D\ge4t\lambda$,
increase the side to $H+d$ and move each starting point backwards
by any integer from $0$ to $d$. For $D\le-4t\lambda$, decrease the
side to $H-d$ and move forwards instead. The count is monotone
under containment, and the main term changes by at most
$3t\lambda$. The new discrepancies thus have magnitude at least
$t\lambda$. The shifts are distinct modulo $q$ for large $q$.
The fourth moment sum is at least $t^6 H^2\lambda^4$, and fixing
the first starting point gives a row sum at least $t^3 H\lambda^2$.
The changed lengths have the same logarithmic exponent, so each
hypothesis rules out the corresponding lower bound.
See \leanref{BeyondBox/HyperTranslate/Persistence}{136}{BeyondBox.HyperTranslate.persistence}.
\end{proof}

\paragraph{One fixed coordinate.}
Let $H_1,H$ be the first and second lengths, with $K\le H_1\le q$,
$1\le H\le q$. Replace $\lambda$ by $H_1H/q$ in the definition of
$D$. At $K=q$ the discrepancy vanishes. Otherwise group the first
coordinate by its gcd $g$ with $q$. Only $g\mid q$ with $g\le K$
contribute. Write $Q=q/g$, $U=H_1/g$, $M=\lfloor K/g\rfloor$,
and $\mathcal U=\{w:x<gw\le x+H_1,\ (w,Q)=1\}$.
The exact row mean of $A$ is
\[
 \frac H{qK}\sum_{x<u\le x+H_1}(u,q)\lfloor K/(u,q)\rfloor .
\]
Its difference from $\lambda$ is $\ll_*\lambda/K+H/q$ since the
rounding loss before normalization is at most
$\sum_{g\mid q}\min(g,K)(H_1/g+1)\le(H_1+K)\tau(q)$.

\begin{theorem}
Under (BH) one has $\sup_x\mathbb E_y D(x,y)^2\ll_*
\lambda+\lambda^2/K$.
\end{theorem}
\begin{proof}
Set $S_g(t)=\sum_{w\in\mathcal U}e_Q(-t\overline{aw})$.
For each fixed $w$ the number of $w'$ whose inverses have cyclic
distance at most $2Y$ from $\overline{aw}$ is
$\ll_*1+UY/Q$ by (BH) applied to $w'z\equiv\bar a\bmod Q$.
Expanding the square and summing over $1\le t\le T$, equal inverses
cost $O(TU)$ since the interval has length at most $Q$. A distance
block $Y\le d<2Y$ costs per $w$ at most
$\ll_*\min(T,Q/Y)(1+UY/Q)\ll_* T+U$. Hence
$\sum_{1\le t\le T}|S_g(t)|^2\ll_* TU+U^2$, even for $T>Q$.

Subtract the mean of this class. Orthogonality in the second coordinate
and Parseval express its row variance as
\[
 \frac1{K^2Q^2}\sum_{k\bmod Q,\ k\ne0}
 |I_Q(k)|^2\left|\sum_{r=1}^M S_g(kr)\right|^2 .
\]
Here each residue appears once, including the possible endpoint
$Q/2$. On $X\le |k|<2X$, put $W=\min(H,Q/X)$. Cauchy--Schwarz
in $r$, the divisor bound on representations of the integer $kr$,
and the preceding second moment bound give
\[
 \ll_* \frac{MW^2}{K^2Q^2}(MXU+U^2)
 \ll_* \frac{\lambda}{g^2}+\frac{\lambda^2}{Kg}.
\]
This uses $XW^2\le HQ$ and $W\le H$. The dyadic decomposition,
the sum over divisors by Cauchy--Schwarz and the squared mean error
give the claim. Moreover, if the expanded square is restricted to
pairs with at most $D_0$ partners in either position, the factor
$M$ outside the parentheses can be replaced by $D_0$. Apply
$2|zz'|\le |z|^2+|z'|^2$ before summing.
See \leanref{BeyondBox/HyperTranslate/AllRows}{70}{BeyondBox.HyperTranslate.row_variance} and
\leanref{BeyondBox/HyperTranslate/RowBlock}{60}{BeyondBox.HyperTranslate.restricted_le}.
\end{proof}

\paragraph{The remaining signed block.}
For $H=q^{b+o(1)}$ and $K=q^{1-(11/10)b+o(1)}$ with
$7/11\le b\le20/31$, \leanref{BeyondBox/HyperTranslate/RowScale}{60}{BeyondBox.HyperTranslate.row_comparison}
gives the row exponent $2b-1$ because $1-(11/10)b\ge2b-1$.
The threshold $(H/q)\lambda^2$ has exponent $5b-3$.
The gap $2-3b$ drops from $1/11$ to $2/31$.
At $H_1,H=q^{20/31+o(1)}$, $K=q^{9/31+o(1)}$, the preceding
estimate has exponent $9/31$ while (R) needs a saving at $7/31$.
Fix $0<\eta<1/31$ and put $D_0=q^{2/31+\eta}$. In the displayed
row variance expand the square. Keep only
\[
 g\le D_0,\quad q^{7/31-\eta}< X<q^{13/31+\eta}/g,\quad
 |r-r'|>M/D_0,\quad (r,r')<D_0.
\]
All other terms are controlled under (BH). For $g>D_0$ use the
divisor saving above. Otherwise $M\ge D_0$ eventually, and the lost
pairs have degree at most
$1+2M/D_0+\sum_{d\mid r,\ d\ge D_0}\lfloor M/d\rfloor
\ll_*M/D_0$. At large $X$, using $W\le Q/X$ saves at least
$q^{2/31+\eta+o(1)}$ in the block estimate.

At small $X$, reduce the nonzero fraction $k/Q$ to $k'/Q'$.
For each $w$ the sum over $r$ is bounded by
$O(\min(M,Q'/|z|))$ where $z$ represents
$k'\overline{aw}\bmod Q'$ and is nonzero.
A block $Y\le |z|<2Y$ has $\ll_*1+UY/Q'$ possible $w$ by
(BH) or by counting representatives for each $z$ when the interval
is longer than $Q'$. Hence $|\sum_r S_g(kr)|\ll_*M+U$.
Each frequency costs $\ll_*\lambda^2/K^2$, so a small block costs
at most $q^{7/31-\eta+o(1)}$.

The retained sum is real by interchange of the two indices.
A bound $q^{7/31-\rho+o(1)}$ for its absolute value, including
the normalization and frequency weight, with fixed $\rho>0$,
would therefore imply (R) for squares. See \leanref{BeyondBox/HyperTranslate/SignedEffects}{46}{BeyondBox.HyperTranslate.row_of_signed}.
The signed estimate and (F), (R) remain hypotheses.

\subsection{From translated moments to quadratic differences}

Write $\|x\|$ for distance to the nearest integer and $\mu(\alpha)$ for
the supremum of the exponents $\nu$ for which $|\alpha-a/q|<q^{-\nu}$
for infinitely many reduced fractions. The increasing-index count is
\[
 T_\sigma(N,s;\alpha)=
 \#\{1\le i<j\le N:\|\alpha(j^2-i^2)\|\le sN^{-\sigma}\}.
\]

\begin{theorem}[Conditional quadratic transfer]
Let $0<\sigma<2$, $1/2<b\le 2/(2+\sigma)$ and $c=1-\sigma b$.
Suppose one of the two estimates
\[
 \mathbb E_{x,y}|D_H(x,y)|^4=o((H/q)^2\lambda^4),
 \qquad
 \sup_x\mathbb E_y |D_H(x,y)|^2=o((H/q)\lambda^2)
\]
holds with $\lambda=H^2/q$ along every sequence of unit multipliers,
$q\to\infty$, $H=q^{b+o(1)}$, $K=q^{c+o(1)}$. Then
$T_\sigma(N,s;\alpha)\sim sN^{2-\sigma}$ for every irrational
$\alpha$ with $\mu(\alpha)=2$ and every fixed $s>0$.
\end{theorem}

\begin{proof}
Persistence gives relative error $o(1)$ on every translated square,
uniformly in both translations. To pass to origin rectangles, let
$D=K/q$. For a nonnegative weight with square sums within $\eta DL^2$
of $DL^2$ on all translates of side $L$, the error from $DXY$ on
$(0,X]\times(0,Y]$ is at most
\[
 \eta DXY+(1+\eta)DL(X+Y+L).
\]
Indeed take the largest array of complete squares inside the rectangle
and the array with one further row and column outside. Their areas
differ from $XY$ by at most $L(X+Y+L)$. For $0<\eta\le1$ and
$L\le\eta\min(X,Y)$ this gives error at most $7\eta DXY$.
Apply this to the positive residue count with $Y=H$, $X/H\to A>0$
and $L=\lfloor\eta\min(1,A/2)H\rfloor$. The side retains exponent $b$.
Letting $\eta\downarrow0$ proves the required rectangle estimate.
See \leanref{BeyondBox/HyperTransfer/Tiles}{142}{BeyondBox.HyperTransfer.relative_tile} and
\leanref{BeyondBox/HyperTransfer/Origin}{35}{BeyondBox.HyperTransfer.origin_of_squares}.

For each fixed positive integer $d$, put $\gamma=d\alpha$.
The exponent hypothesis implies that for every $\delta>0$,
\[
 h\|h\gamma\|\ge h^{-\delta}
\]
for all sufficiently large integers $h$. Otherwise dividing the
approximations to $\gamma$ by $d$ and reducing yields infinitely many
reduced approximants to $\alpha$ of exponent $2+\delta/2$. Indeed
the reduced denominator is at most $dh$, the fixed factor is absorbed
by $h^{\delta/2}$, and irrationality forces the reduced denominators
to escape every bounded set. For consecutive convergents $a_i/q_i$
and $a_{i+1}/q_{i+1}$ of $\gamma$ we have
$|\gamma q_i-a_i|\le 1/q_{i+1}$. Thus eventually
$q_i\le q_{i+1}\le q_i^{1+\delta}$. See
\leanref{BeyondBox/HyperTransfer/Reduced}{55}{BeyondBox.HyperTransfer.typeTwo_of_reduced},
\leanref{BeyondBox/HyperTransfer/Exponent}{34}{BeyondBox.HyperTransfer.TypeTwo.mul} and
\leanref{BeyondBox/HyperTransfer/Convergents}{72}{BeyondBox.HyperTransfer.consecutive_exponent}.

Set $\beta=1/b$ and take the first convergent $a/q$ with
$q\ge X=N^\beta\log N$. Its predecessor has denominator below $X$,
so $\log q/\log N\to\beta$. Moreover
\[
 |\gamma-a/q|N^{2+\sigma}\le N^{2+\sigma}/q^2
 \le N^{2+\sigma-2\beta}(\log N)^{-2}\to0.
\]
The logarithm handles $\beta=(2+\sigma)/2$. See
\leanref{BeyondBox/HyperTransfer/Approximation}{120}{BeyondBox.HyperTransfer.approximants}.

Take $K=\lfloor sqN^{-\sigma}\rfloor$. Then $K=q^{c+o(1)}\to\infty$,
since $c>0$, and $2K<q$ eventually. In the rectangle with sides
$AN,BN$ for fixed $A,B>0$, the condition $\|auv/q\|\le sN^{-\sigma}$
is the disjoint sum of the zero class and the first $K$ positive
classes for each of $a,-a$. The zero class contributes at most
\[
 BN\sum_{1\le u\le AN}\frac{(u,q)}q
 \le \frac{ABN^2}q\sum_{d\mid q}\frac{\varphi(d)}d
 \le \frac{ABN^2}q\tau(q)=o(N^{2-\sigma}).
\]
The first inequality uses the exact period $q/(u,q)$ of admissible
$v$ and positivity of the coordinates. The second uses
$(u,q)=\sum_{d\mid (u,q)}\varphi(d)$.
For each sign the rectangle estimate gives $(sAB+o(1))N^{2-\sigma}$.
Replacing $s$ by $s-\eta$ and $s+\eta$ sandwiches the count with
coefficient $\gamma$ by the phase estimate. Let $\eta\downarrow0$.
See \leanref{BeyondBox/HyperTransfer/Zero}{170}{BeyondBox.HyperTransfer.rational_identity},
\leanref{BeyondBox/HyperTransfer/Zero}{87}{BeyondBox.HyperTransfer.zero_small} and
\leanref{BeyondBox/HyperTransfer/Rational}{137}{BeyondBox.HyperTransfer.rectangle_limit}.

By addition and subtraction the same limit with density $2s$ holds
for signed rectangular step functions. Taking upper and lower steps of
arbitrarily close integrals proves the limit for bounded Jordan regions
in the positive quadrant. Set $u=j-i$, $v=j+i$. The image consists of
pairs of equal parity in $N$ times the triangle $0<x<y$, $x+y\le2$
of area one. The equal-parity indicator is
$1-{\bf1}_{2\mid u}-{\bf1}_{2\mid v}+2{\bf1}_{2\mid u}{\bf1}_{2\mid v}$.
Dividing an even coordinate by two halves the area and doubles
the coefficient. Apply the product limits at $\alpha$, $2\alpha$,
$4\alpha$ with independently chosen rational approximants. This gives
$2s(1-1/2-1/2+2/4)=s$.
See \leanref{BeyondBox/HyperTransfer/Jordan}{42}{BeyondBox.HyperTransfer.jordan_limit},
\leanref{BeyondBox/HyperTransfer/Jordan}{87}{BeyondBox.HyperTransfer.transfer_origin} and
\leanref{BeyondBox/HyperTransfer/Conclusion}{71}{BeyondBox.HyperTransfer.count_asymptotic}.
\end{proof}

\begin{remark}
The two threshold exponents are $10b-6$ and $5b-3$. For
$\sigma=11/10$ the row comparison gives a decreasing exponent gap
from $1/11$ to $2/31$. At the latter endpoint $b=20/31$, $c=9/31$,
the box estimate (BH) together with the stated signed block saving
would yield $T_{11/10}(N,s;\alpha)\sim sN^{9/10}$. The saving remains
open. See \leanref{BeyondBox/HyperTransfer/Origin}{107}{BeyondBox.HyperTransfer.criterion_exponents},
\leanref{BeyondBox/HyperTransfer/Main}{28}{BeyondBox.HyperTransfer.bh_gap},
\leanref{BeyondBox/HyperTransfer/Conclusion}{82}{BeyondBox.HyperTransfer.gap_decreases} and
\leanref{BeyondBox/HyperTransfer/Main}{35}{BeyondBox.HyperTransfer.signed_transfer}.
\end{remark}

\section{Varying the multiplier}

For intervals $I,J,L$ inside $[1,M],[1,N],[1,K]$, respectively,
let $F_q(a;I,J,L)$ count triples with $auv\equiv r\bmod q$. Use
the lengths as arguments for the three full initial intervals.
Set $D=MNK/q$ and $X=2+q+M+N+K$. \href{https://arxiv.org/pdf/0908.4389}{Truelsen's Conjecture 1.2} asks for
$F_q(a;M,N,K)\sim D$ for \emph{all} units, uniformly when
\[
             M\asymp N,\qquad q\le N^{2-\delta},\qquad K\ge N^\eta
                    \quad(\delta,\eta>0\text{ fixed}).
\]
The direct estimates of \src{Exceptional_Multipliers} use the
average $\overline F$ over units. They give unconditionally
\begin{align*}
 \overline F &= |I||J||L|/q+
 O\left(X^{o(1)}\frac{MN+(M+N+1)K}{q}\right),\\
 \anE_a|F_q-\overline F|^2 &\ll X^{o(1)}(D+K^2).
\end{align*}
The second bound comes from completing two sums with the same
character. Under Dirichlet GRH one may put the maximum over all
three intervals inside the expectation and use $X^{o(1)}D$ on
the right. For $K\le N^4$ in the conjectural range this gives
at most $N^{o(1)}q^2/(MNK)$ exceptional units at tolerance $D/\log N$,
by Chebyshev. For larger $K$ the full initial count follows by
counting complete periods in $r$.

At $M,N=q^{20/31+o(1)}$ and $K=q^{9/31+o(1)}$ even the unconditional
variance is $q^{18/31+o(1)}$ or smaller. Here $D=q^{18/31+o(1)}$.
At most $q^{13/31+o(1)}$ units fail simultaneous control at tolerance
$D/\log q$ around the volume prediction. To see this, use a grid of
$\lceil(\log q)^3\rceil$ equal parts on each axis with integer
rounding. Chebyshev and a union bound over the grid rectangles
cost $q^{1-18/31+o(1)}$ exceptions at tolerance $D/(2\log q)$.
Inclusion between inner and outer rectangles costs
$O(D/(\log q)^3)$ in predicted volume, and the bias is negligible.
This is an absolute tolerance measured against the full box.

\subsection{A signed test equivalent to the full conjecture}

Define $S_M(\chi)=\sum_{n\le M}\chi(n)$ and
\[
 \anP_q(a;M,N,K)=\frac1{D\varphi(q)}
 \sum_{\substack{\chi\bmod q\\\operatorname{cond}(\chi)=q}}
         \chi(a)S_M(\chi)S_N(\chi)\overline{S_K(\chi)} .
\]
This expression is real by conjugation. Its sign carries information
that the variance loses. For example, if $F_f^{(q)}$ denotes the
count modulo $f$ with $uvr$ coprime to $q$, then
\[
   D\varphi(q)\anP_q=\sum_{f\mid q}\mu(q/f)\varphi(f)F_f^{(q)} .
\]
Indeed orthogonality modulo $f$ sums exactly the characters of
conductor dividing $f$ lifted to $q$. M\"obius inversion selects
conductor $q$. This identity explains the utility of restricting
the prime factors of nearby denominators.

Here is one exact version of the reduction in
\src{Exceptional_Multipliers}. Fix $0<b<1/20$, $C\ge1$,
$0<e<1/10$ and $0<c<e/(2C)$. Take
\[
 N/C\le M\le CN,\quad q\le N^{2-2b},\quad K\ge N^{10b},
       \quad q/K>N^{1-b/2},\quad (a,q)=1 .
\]
Set $U=N^{2-b}$, $L=cKN^{-b}$, $S=LU/q$. For each sign
$\sigma=\pm1$ use the family $\mathcal G_\sigma$ of solutions of
\begin{gather*}
 U<Q\le 2U,\qquad 0<-\sigma(aQ-Aq)\le L,\qquad
 (Q,q)=(A,Q)=1,\\
                 P^-(Q)\ge S^{1/4},
 \qquad R_Q=\lfloor(1+\sigma e)KQ/q\rfloor ,
\end{gather*}
where $P^-$ denotes the least prime factor. A planar lattice estimate
and a lower-bound sieve supply $\gg S/\log N$ denominators.
The full conjecture is equivalent to the uniform test
\[
 \frac1{|\mathcal G_\sigma|}\sum_{(A,Q)\in\mathcal G_\sigma}
                \anP_Q(A;M,N,R_Q)=o(1)
\]
for all these fixed parameters and both signs. Even an upper
bound $o(1)$ for $\sigma$ times the average suffices. The forward
direction uses inversion and the bounded number of divisors of
$Q$. In the reverse direction a discrepancy of fixed sign persists
at nearby fractions with a slightly adjusted cutoff. If the primitive
average is small, the discrepancy must survive at a proper divisor.
Removing a prime of size at least $S^{1/4}$ decreases the ratio
of modulus to target length by a power, allowing descent. The
equivalence leaves the signed test unproved.

\paragraph{An obstruction specific to $11/10$.}
A failure of $T_{11/10}\sim sN^{9/10}$ at an irrational of
exponent two would force simultaneous biases. Put $P=N^{1/20}$.
For appropriate successive convergents $a_i/q_i$, $i=0,1$, with
$q_i=P^{31+o(1)}$, form
\[
 (A,Q)=m(a_0,q_0)+n(a_1,q_1),\qquad P^{8.9}<m,n\le2P^{8.9}.
\]
Along a subsequence there would be $\gg P^{17.8}/\log P$ distinct
squarefree $Q=P^{39.9+o(1)}$ with at most three prime factors, each
at least $P^{7.48}$, for which
\[
 \sigma\anP_Q(jA;\lfloor xN\rfloor,\lfloor yN\rfloor,
                    \lfloor sQP^{-22}\rfloor)\ge c_1>0
\]
with common $x,y>0$, sign $\sigma$, $j\in\{\pm1,\pm2,\pm4\}$
and $c_1$. The number of moduli alone can mislead. For any integer
pair $(w,k)$ there are unique integers $X,Y$ with
$(w,k)=X(q_0,a_0)+Y(q_1,a_1)$, by unimodularity. Expansion gives
\[
        Aw-Qk=(a_1q_0-a_0q_1)(nX-mY).
\]
Thus a single product $w$ can contribute systematically across
the family. A useful next estimate would separate such shared
contributions before applying a large sieve to the remainder.

\paragraph{Selected coefficients.}
The construction in \src{Exceptional_Multipliers} is unconditional.
For any computable nondecreasing unbounded sequence of positive
integer bounds $B_n$ it gives a set of Hausdorff dimension one,
including a computable member, with partial quotients $a_n\le B_n$
and irrationality exponent two. For each fixed $\delta,\eta>0$
there are $\gamma,\nu>0$ such that the full initial count in
Truelsen's range is $D(1+O(N^{-\nu}))$ whenever
$\|t\alpha-a/q\|\le q^{-2+\gamma}$, for every fixed nonzero integer
$t$. The same set satisfies, for every fixed $0<\sigma<2$ and $s>0$,
\[
       T_\sigma(N,s;\alpha)=sN^{2-\sigma}
                  +O_{\alpha,\sigma,s}(N^{2-\sigma-\nu_\sigma})
                  \qquad(\nu_\sigma>0).
\]
Restricting to $0<\sigma\le5/4$ allows just the four digits
$1,2,3,4$, with dimension at least $0.78$ and a computable member.
The selection avoids bad rational approximations at successive
scales. A prescribed coefficient need not be selected. Both the
universal $11/10$ assertion and the unrestricted Truelsen asymptotic
remain open in this argument.

\subsection{Varying the multiplier}

Write $U_q=(\Z/q\Z)^\times$. For a unit $a$ and finite integer intervals
$I,J,L$, let $F_q(a,I,J,L)$ count triples satisfying $auv\equiv r\bmod q$.
A number in place of an interval denotes $[1,M]\cap\Z$ with that endpoint.
Set $D_q=MNK/q$ and $E_q=F_q(a,M,N,K)/D_q-1$. For initial intervals put
\[
 P_q(a)=\frac{1}{D_q\varphi(q)}
 \sum_{\substack{\chi\bmod q\\ \operatorname{cond}\chi=q}}
 \chi(a)S_M(\chi)S_N(\chi)\overline{S_K(\chi)},\qquad
 S_I(\chi)=\sum_{u\in I}\chi(u).
\]
The exact projection proved below makes this quantity real.
Throughout, a finite cost $T$ at height $B$ majorizes $1$, the divisor
function and $H(n)=4\log(1+n)$ for $n\le B$. For $B=X^d$ and fixed
$d,k,C$, the cost can be chosen so that $CT^k\le X^\eps$ for every sufficiently
large $X$, for any fixed $\eps>0$.
\leanref{BeyondBox/MultiplierMoment/Subpower}{83}{BeyondBox.MultiplierMoment.eventually_cost}

\begin{proposition}
Suppose $1<q\le MN$, $K\ge1$, and each prime divisor of $q$ is at least
$z>1$. With a cost at height $MN$ one has
\[
 \left|P_q(a)-\sum_{f\mid q}\mu(q/f)E_f(a)\right|
 \le \frac{8T^4}{z}.
\]
Thus for $M\asymp N$ the error is bounded by $N^\eps/z$ for all large
$N$, uniformly in $K$.
\end{proposition}
\begin{proof}
Let $F_f^{(q)}$ denote the count modulo $f$ restricted to $(uvr,q)=1$ in this
proof. The parent modulus in this restriction is essential. Lifting from
$f$ to $q$ bijects characters modulo $f$ with the characters modulo $q$
whose conductors divide $f$. On a triple of units the values agree under
lifting, while all other triples give zero at the parent level.
Orthogonality therefore gives the sum $\varphi(f)F_f^{(q)}$ over these
characters. Inverting on divisors gives the exact identity
\[
 D_q\varphi(q)P_q(a)=\sum_{f\mid q}\mu(q/f)\varphi(f)F_f^{(q)}.
\]
\leanref{BeyondBox/MultiplierMoment/Arithmetic}{112}{BeyondBox.MultiplierMoment.exact_projection}
\leanref{BeyondBox/MultiplierMoment/Normalized}{39}{BeyondBox.MultiplierMoment.normalized_projection}

For fixed $r$, all the positive products lie in one class modulo $f$.
Each occurs at most $T$ times, giving $F_f\le 2TD_f$. A bad prime
$p\mid q$ dividing $r$ costs at most $2TD_f/p$ solutions. When
$p\mid uv$ and $p\mid f$ this case already covers the triple.
Otherwise the conditions on $uv$ specify a single residue class modulo
$pf$. Since $pf\mid q$, the same bound $2TD_f/p$ applies after summing
over $r$. Summing over the primes gives $0\le F_f-F_f^{(q)}\le 4T^2D_f/z$.
\leanref{BeyondBox/MultiplierMoment/Removal}{152}{BeyondBox.MultiplierMoment.exclusion}

For each $n\mid q$ use $\sum_{d\mid n}\varphi(d)=n$. Each proper divisor
is at most $n/z$, giving $1-\varphi(n)/n\le T/z$. Also
$n/\varphi(n)\le T$ since $\varphi(d)\mid\varphi(n)$ for $d\mid n$.
Consequently the ratio of the unit densities at $f$ and $q$ differs from
$1$ by at most $2T^2/z$. Replacing $\varphi(f)F_f^{(q)}/(D_q\varphi(q))$
by $F_f/D_f$ now costs at most $8T^3/z$. There are at most $T$
divisors, and the constant terms vanish by the M\"obius sum for $q>1$.
\leanref{BeyondBox/MultiplierMoment/Removal}{237}{BeyondBox.MultiplierMoment.separation}
\leanref{BeyondBox/MultiplierMoment/Removal}{258}{BeyondBox.MultiplierMoment.mobBound}
\end{proof}

\begin{proposition}
For initial intervals, $M\asymp N$, $q\ge1$ bounded by a fixed power of
$N$, and any positive $K$, one has
\[
 |F_q(a,M,N,K)-D_q|\ll_\eps N^\eps (N+K+N^2/q).
\]
\end{proposition}
\begin{proof}
We give the harmonic summation used in the formalization. For
$R(w)=|\sum_{v\le N} e(awv/q)|$, multiplication by $a$ permutes
the nonzero residues. The geometric progression bound yields
$\sum_{1\le j<q} R(j)\le qH(q)$. Expand the congruence by additive
characters, separating the constant term. The two ends of the geometric
bound for the $K$-sum give frequencies $h$ and $q-h$ with respective
weights $\min(K,q/h)$ and $\min(K,q/(q-h))$. Reversing the second
frequency and combining $w=hu$ costs at most $T$ representations
when $T$ controls divisors through $qM$. The remaining weight on $w$
is bounded by $\min(K,qM/w)$. The initial incomplete period costs
$KqH(q)$. On the subsequent periods $w=tq+j$ with $t\ge1$ and
$0\le j<q$, use $M/t$ and include $R(0)=N$. This proves
\[
 |qF_q-KMN|\le 2T\{KqH(q)+MH(M)(N+qH(q))\}.
\]
The estimate follows after division by $q$. The relative version used
in the descent has been specialized to $q\le MN$.
\leanref{BeyondBox/MultiplierMoment/Endpoint}{216}{BeyondBox.MultiplierMoment.harmonic_end}
\leanref{BeyondBox/MultiplierMoment/Endpoint}{236}{BeyondBox.MultiplierMoment.endBound}
\end{proof}

\begin{theorem}
Write $X=2+q+M+N+K$, and let $I,J,L$ be integer subintervals of the
three initial intervals with these lengths. Write $\bar F$ for the
average over $a\in U_q$. Uniformly,
\begin{align*}
 \bigl|\bar F-|I||J||L|/q\bigr|
 &\ll_\eps X^\eps\{MN+(M+N+1)K\}/q,\\
 \frac{1}{\varphi(q)}\sum_{a\in U_q}|F_q(a,I,J,L)-\bar F|^2
 &\ll_\eps X^\eps(D_q+K^2).
\end{align*}
\end{theorem}
\begin{proof}
For an integer $d>0$, write $I/d=\{u\in\Z:du\in I\}$. With $r$ fixed,
put $d=(r,q)$, $Q=q/d$. The congruence forces $d\mid uv$. We insert
\[
 1=\sum_{j\mid d}\sum_{b\mid d/j}
   \mu(b){\bf1}_{jb\mid u}{\bf1}_{d/j\mid v}.
\]
Indeed the inner inversion forces $(u,d)=j$ and then $(d/j)\mid v$.
After writing $u=jb x$, $v=(d/j)y$, the reduced congruence is
$abxy\equiv r/d\bmod Q$. The right side is a unit. This choice of
inversion leaves the same modulus on all three reduced variables.
\leanref{BeyondBox/MultiplierMoment/Partitions}{104}{BeyondBox.MultiplierMoment.single_pieces}

For the mean, a term has density zero when $(b,Q)>1$. Otherwise it
is the product of the two unit counts on $I/(jb),J/(d/j)$ divided
by $\varphi(Q)$. To see this, expand by characters modulo $Q$ and
average their lifts over $U_q$. Only the principal character survives.
For $cQ\mid q$, compare the number of units modulo $Q$ on $I/c$
with $|I|/q$ times its value on $[1,q]/c$. Inclusion-exclusion gives
a difference of at most $\tau(Q)$ since each $(ce)$-progression for
$e\mid Q$ has rounding error at most one. Bounding the other factor
in each product by its interval length gives total error at most
$T^4(M+N)d/q$ at $r$.
\leanref{BeyondBox/MultiplierMoment/Intervals}{148}{BeyondBox.MultiplierMoment.unitMass_period}
\leanref{BeyondBox/MultiplierMoment/Principal}{137}{BeyondBox.MultiplierMoment.avgSingle_error}

On the complete square $[1,q]^2$ the count at $r$ is
$\sum_{u\le q,\ (q,u)\mid r}(q,u)$ for every unit $a$.
Summing this over $r\in L$ yields $q|L|+O(qT)$ since the rounding
errors cost at most $\sum_{u\le q}(q,u)\le q\tau(q)$.
Also $\sum_{r\in L}(r,q)\le K\tau(q)$. Combining with the
complete-period comparison proves the first estimate.
\leanref{BeyondBox/MultiplierMoment/Bias}{93}{BeyondBox.MultiplierMoment.bias_initial_windows}

For the second estimate use a cost at height $X^4$. First take a
primitive character $\chi$ of conductor $f>1$. Write
$W_A(i)=\sum_{u\in A}e(iu/f)$ and $h_i=\min(i,f-i)$ for $0<i<f$.
The Gauss sum of $\overline\chi$ has modulus $\sqrt f$ and
multiplication by it changes $S_A(\chi)$ into
$\sum_{0<i<f}\overline{\chi(i)}W_A(i)$. Complete both long sums
this way. For $A,B$ integer intervals and any subset $C$ of $[1,K]$,
the completed expression has the form
\[
 \sum_{0<i,j<f,\ r\in C}\overline{\chi(ijr)}W_A(i)W_B(j).
\]
All three factors now have the same character orientation.
\leanref{BeyondBox/MultiplierMoment/Completion}{79}{BeyondBox.MultiplierMoment.complete_pair}

One can sum the frequencies directly. Give each triple weight
$w=1+h_i h_jr/f$. For a fixed positive product $m=h_i h_jr$
there are at most $4\tau(m)^2$ triples, allowing both signs at
each frequency. In a given residue class of $ijr$ the product $m$
lies in at most two residue classes. In each such class the sum
of $(1+m/f)^{-1}$ up to $X^4$ is at most $T$, by grouping according
to $\lfloor m/f\rfloor$. Thus the sum of $w^{-1}$ on each fibre
is at most $8T^3$. Orthogonality after enlargement to all characters
and weighted Cauchy--Schwarz bound the mean square by
$8T^3\sum w|W_A(i)W_B(j)|^2$. Here the normalization is $\varphi(f)$.
\leanref{BeyondBox/MultiplierMoment/Spikes}{160}{BeyondBox.MultiplierMoment.product_row}
\leanref{BeyondBox/MultiplierMoment/Collision}{72}{BeyondBox.MultiplierMoment.compressed_moment}

The bounds $|W_A(i)|\le\min(|A|,2f/h_i)$ give
$\sum |W_A(i)|^2\le 2f|A|T$ and
$\sum h_i|W_A(i)|^2\le4f^2T$. Using these twice and removing $f^2$
from double completion gives
\[
 \sum_{\chi\bmod f}^{*}
 |S_A(\chi)S_B(\chi)\overline{S_C(\chi)}|^2
 \le 128T^5\varphi(f)(|A||B|K+fK^2).
\]
\leanref{BeyondBox/MultiplierMoment/Completion}{166}{BeyondBox.MultiplierMoment.dual}

Group nonprincipal characters at level $Q$ by conductor $f\mid Q$.
For a primitive $\psi$ at $f$, a lifted sum is
$\sum_{e\mid Q}\mu(e)\psi(e)S_{A/e}(\psi)$.
Cauchy--Schwarz in each sum, the three divisor sums, and the
conductor sum cost at most $T^7$ in total. This gives the preceding
estimate with $128T^{12}Q$ and $QK^2$ in place of
$128T^5\varphi(f)$ and $fK^2$.
\leanref{BeyondBox/MultiplierMoment/Lifting}{147}{BeyondBox.MultiplierMoment.imprimitive}

For each $d,j,b$, sum over all $r$ with $(r,q)=d$. The three reduced
intervals lie in initial windows with endpoints at most $M/j$,
$N/(d/j)$ and $K/d$. The characters automatically restrict $r/d$
to units modulo $Q$. After removing the principal term,
orthogonality in $a\in U_q$ divides the last second moment by
$\varphi(Q)^2$. Use $Q/\varphi(Q)\le T$, then Cauchy--Schwarz
in the three divisor sums at cost at most $T^6$. Centering at the
exact mean minimizes the resulting square sum. The finite loss is
at most $512T^{20}$, which gives the claimed uniform estimate.
\leanref{BeyondBox/MultiplierMoment/Layers}{115}{BeyondBox.MultiplierMoment.level_variance}
\leanref{BeyondBox/MultiplierMoment/Variance}{124}{BeyondBox.MultiplierMoment.variance}
\leanref{BeyondBox/MultiplierMoment/Direct}{23}{BeyondBox.MultiplierMoment.direct_bounds}
\end{proof}

\begin{corollary}
If $M,N=q^{20/31+o(1)}$ and $K=q^{9/31+o(1)}$, at most
$q^{13/31+o(1)}$ units violate
$\bigl|F_q(a,I,J,L)-|I||J||L|/q\bigr|\le D_q/\log q$
for some subintervals in the three windows.
\end{corollary}
\begin{proof}
Use a grid with $H=\lceil56\log q\rceil$, spacing
$\lfloor M/H\rfloor+1$ along the first axis, capped at $M$, and
the analogous choices on the other axes. The bias at every grid
prefix is at most $D_q/(2H)$ for large $q$. Apply Chebyshev at
$D_q/(2H)$ about the mean on these prefixes and take a union bound.
The number of exceptions is at most
$q^{1+o(1)}(D_q+K^2)/D_q^2=q^{13/31+o(1)}$.
Monotonicity between successive prefixes costs at most $6D_q/H$
in volume, giving absolute error $7D_q/H$ throughout the prefixes.
Inclusion-exclusion costs a factor eight for arbitrary subintervals.
\leanref{BeyondBox/MultiplierMoment/Grid}{98}{BeyondBox.MultiplierMoment.grid_transfer}
\leanref{BeyondBox/MultiplierMoment/Balanced}{144}{BeyondBox.MultiplierMoment.balanced_exceptions}
\end{proof}

\paragraph{Analytic input for the maximal estimate.}
The extra hypothesis in Lean is the following twisted initial-sum
estimate for every $\eps>0$ and all sufficiently large $X$,
\[
 \left|\sum_{1\le n\le W}\chi(n)e(t\log n)\right|^2
 \le W X^\eps,\qquad
 W,f\le X,\quad |t|\le X^9,\quad \chi\bmod f,\quad\chi\ne1.
\]
Here $e(x)=\exp(2\pi i x)$.
\leanref{BeyondBox/MultiplierMoment/Twist}{24}{BeyondBox.MultiplierMoment.TwistInput}

We explain the standard analytic implication outside the Lean proof.
Dirichlet GRH allows an analytic logarithm of $L(s,\chi)$ for
$\Re s>1/2$, agreeing with the Euler series to the right of $1$.
Omitted Euler factors do not vanish there. For fixed $0<\rho<1/4$,
partial summation and period cancellation bound
$|L(s,\chi)|\ll f(3+|y|)$ on the disc about $2+iy$ with radius
$3/2-\rho/4$. Borel--Carath\'eodory bounds $|\log L|$
by $O_\rho(\log(f(3+|y|)))$ at radius $3/2-\rho/2$.
At radius $1/2$ the bound is absolute. Three circles at radius
$3/2-\rho$ therefore gives a fixed power less than one of this
logarithm. See K. Ramachandra,
\href{https://mathweb.tifr.res.in/Documents/Publications/Lectures/tifr85.pdf}
{Lectures on the Mean-Value and Omega-Theorems for the Riemann Zeta-Function},
Theorems 1.5.2 and 1.6.1.
Exponentiating and using the Euler series further right gives
$|L(\sigma+iy,\chi)|\ll_{\rho,\xi}(f(3+|y|))^\xi$
for $\sigma\ge1/2+\rho$, any $\xi>0$.

For $W\ge2$ apply the
\href{https://terrytao.wordpress.com/2014/12/09/254a-notes-2-complex-analytic-multiplicative-number-theory/}
{truncated Perron formula, T. Tao, 254A Notes 2, Proposition 12},
at height $X^{12}$ to $L(s-2\pi it,\chi)$. Its coefficients
have modulus at most one. Shifting from $1+1/\log W$ to
$1/2+\rho$ crosses no pole. The horizontal integrals cost
$O_{\rho,\xi}(WX^{13\xi-12})$, the new vertical integral costs
$O_{\rho,\xi}(W^{1/2+\rho}X^{13\xi}\log X)$, and the truncation
error is $O(\log^2(2W))$. Taking $\rho,\xi$ sufficiently small
gives the stated input. The cases $W=0,1$ are immediate.

\begin{lemma}
Assume the twisted initial-sum estimate. For any disjoint family
of integer intervals $I_j$ in $[1,W]$ one has
$\sum_j|S_{I_j}(\chi)|^2\ll_\eps W X^\eps$
for every nonprincipal character modulo $f\le X$ and $W\le X$.
\end{lemma}
\begin{proof}
The formal proof uses a finite Fourier argument. For a complex
path $g$ on a discrete interval put $R(z)=|z|z$. Then
\[
 |u-v|^2\le4|R(u)-R(v)|,\qquad
 |R(u)-R(v)|\le(|u|+|v|)|u-v|.
\]
Indeed the reverse triangle inequality bounds
$\big||u|-|v|\big||v|$ by $|R(u)-R(v)|$. This gives
$|u||u-v|\le2|R(u)-R(v)|$ and the symmetric estimate.
Telescope $R(g)$ on the chosen disjoint intervals and apply
Cauchy--Schwarz to the second inequality. The sum of squared
increments of $g$ is at most
\[
 4\left(\sum_n (|g(n)|+|g(n-1)|)^2\right)^{1/2}
  \left(\sum_n |g(n)-g(n-1)|^2\right)^{1/2}.
\]
\leanref{BeyondBox/MultiplierMoment/Variation}{112}{BeyondBox.MultiplierMoment.variation_band}

On the mesh $0\le j<U$ consider
$b_j=\sum_{0\le k<U}v_ke(kj/U)$ with $|v_k|\le B$.
For $R\le\min(k,U-k)<2R$, $R=2^t$, take a discrete
antiderivative by dividing $v_k$ by $e(k/U)-1$.
There are at most $4R$ such frequencies, the new coefficients
have modulus at most $BU/R$, and Parseval bounds the two
square sums above by $16U^3B^2/R$ and $4URB^2$.
The resulting variation is $O(U^2B^2)$ per shell. The constant
frequency satisfies this directly. Cauchy--Schwarz over the shells
gives $O((1+\log U)^2U^2B^2)$ for arbitrary disjoint sums of $b_j$.
\leanref{BeyondBox/MultiplierMoment/Oscillation}{131}{BeyondBox.MultiplierMoment.signal_bound}

Set $U=X^9$, $\theta_n=1/4+(\log n)/(8X)$ and
$\delta=1/(16X^2)$. The angles are ordered, separated by at
least $2\delta$, and stay at least $\delta$ from either end of
the unit interval. Replace the mass $\chi(n)$ at $\theta_n$ by
the mesh distribution with weights
\[
 K_n(j)=U^{-2}\left|\sum_{\ell<U} e(\ell(j/U-\theta_n))\right|^2
 \qquad(0\le j<U).
\]
Parseval gives total mass one. At distance at least $\delta$
from $\theta_n$ the geometric sum bound gives
$K_n(j)\le (\delta U)^{-2}$. For each nonempty $I$ take all
mesh points in $[\theta_{\min I}-\delta,\theta_{\max I}+\delta)$.
These mesh intervals remain disjoint. The sum of the interpolated
signal on each differs from $S_I(\chi)$ by at most
$W\delta^{-2}/U\le1$ when $X\ge4$.
\leanref{BeyondBox/MultiplierMoment/Nodes}{90}{BeyondBox.MultiplierMoment.log_nodes}
\leanref{BeyondBox/MultiplierMoment/MeshVariation}{57}{BeyondBox.MultiplierMoment.feed_error}

Expand the square in $K_n$. For frequency $k$, the coefficient
of $U^2\sum_n\chi(n)K_n(j)$ is the sum over $0\le m<U$ of
\[
 \sum_{n\le W}\chi(n)e((m-\ell)\theta_n),
 \qquad\ell=(m+k)\bmod U.
\]
The inner twist parameter has modulus at most $U/(8X)$.
Thus each coefficient is bounded by $U\sqrt{WX^\eps}$.
Apply the mesh estimate and divide by $U^4$. The approximation
errors cost $O(W)$ since there are at most $W$ nonempty intervals.
Absorb the logarithms by beginning with a smaller exponent.
\leanref{BeyondBox/MultiplierMoment/Fejer}{112}{BeyondBox.MultiplierMoment.feed_expand}
\leanref{BeyondBox/MultiplierMoment/Twist}{73}{BeyondBox.MultiplierMoment.twist_variation}
\end{proof}

\begin{corollary}
Under the same twisted estimate,
\[
 \frac{1}{\varphi(q)}\sum_{a\in U_q}
   \max_{I,J,L}|F_q(a,I,J,L)-\bar F(I,J,L)|^2
 \ll_\eps X^\eps D_q.
\]
For $M\asymp N$, $q\le N^2$, $N^\eta\le K\le N^4$, $\eta>0$ fixed,
at most $N^\eps q^2/(MNK)$ units violate simultaneous control
at absolute tolerance $D_q/\log N$ for all sufficiently large $N$.
\end{corollary}
\begin{proof}
At fixed dyadic levels take all triples from the three disjoint
block families. After rescaling, the three families remain disjoint.
For each nonprincipal character the variation lemma bounds the sum
of the threefold energies by $X^{o(1)}MNK/d^2$. Orthogonality
divides the bound by $\varphi(q/d)$, and the remaining divisor sums
cost at most a subpower. Every prefix is a disjoint union of at most
one block per level. Cauchy--Schwarz in all three coordinates and
subtraction of prefixes give the maximal estimate. Its Lean
formulation permits arbitrary choices of the intervals depending
on the multiplier, equivalent to a maximum on these finite windows.
\leanref{BeyondBox/MultiplierMoment/Bands}{58}{BeyondBox.MultiplierMoment.disjoint_second}
\leanref{BeyondBox/MultiplierMoment/Maximal}{47}{BeyondBox.MultiplierMoment.variation_maximal}

The bias is at most $D_q/(2\log N)$ for large $N$. Chebyshev gives
the stated exceptional count. For $K>N^4$ the unweighted count
of representatives in $L$ for each product has error at most one.
Consequently the discrepancy is at most $MN\le D_q/\log N$ without
any analytic assumption.
\leanref{BeyondBox/MultiplierMoment/Exceptional}{88}{BeyondBox.MultiplierMoment.exceptional_units}
\leanref{BeyondBox/MultiplierMoment/Large}{34}{BeyondBox.MultiplierMoment.no_large_exceptions}
\end{proof}

\paragraph{References.}
The character arguments use the Mathlib developments on
\href{https://leanprover-community.github.io/mathlib4_docs/Mathlib/NumberTheory/DirichletCharacter/Basic.html}{conductors and lifting},
\href{https://leanprover-community.github.io/mathlib4_docs/Mathlib/NumberTheory/DirichletCharacter/Orthogonality.html}{character orthogonality}
and \href{https://leanprover-community.github.io/mathlib4_docs/Mathlib/NumberTheory/ArithmeticFunction/Moebius.html}{M\"obius inversion}.
Double completion uses the verified
\href{https://leanprover-community.github.io/mathlib4_docs/Mathlib/NumberTheory/DirichletCharacter/GaussSum.html}{primitive Gauss sum identity}
and
\href{https://leanprover-community.github.io/mathlib4_docs/Mathlib/NumberTheory/LSeries/Nonvanishing.html}{absolute value of the Gauss sum}.
The additive expansion and geometric progression bounds are the existing
\leanref{BeyondBox/Targets/Expansion}{54}{BeyondBox.Pairs.Targets.expansion} and
\leanref{BeyondBox/Targets/Geometric}{53}{BeyondBox.Pairs.Targets.geometric}.

\subsection*{Primitive averages at nearby fractions}

Use the initial-interval discrepancy
\[
 E_q(a;M,N,K)=\frac{q}{MNK}
    \#\{(u,v,j)\in[1,M]\times[1,N]\times[1,K] : auv\equiv j\pmod q\}-1.
\]
Write $\mathcal P_q$ for the real part of the normalized full-conductor
character sum in the multiplier estimates. The initial-interval conjecture
$\mathcal T$ asks for $E_q=o(1)$ uniformly for units $a$ when
$N/C\le M\le CN$, $q\le N^{2-\delta}$ and $K\ge N^\eta$, for every fixed
$C\ge1$ and $\delta,\eta>0$. This is
\href{https://arxiv.org/pdf/0908.4389#page=2}{J.~L.~Truelsen, \emph{Divisor
problems and the pair correlation for the fractional parts of $n^2\alpha$},
Conjecture 1.2}, with the progression parameter inverted.
\leanref{BeyondBox/SignedTest/Base}{115}{BeyondBox.SignedTest.Truelsen}

\subsubsection*{A discrete lattice estimate}

\begin{lemma}
Let $\phi\colon\Z^2\to G$ be onto a finite abelian group of order $h$.
In coordinates scaled by $1/U,1/L$, suppose each nonzero point of
$\ker\phi$ has maximum norm at least $\lambda>0$. The number $C_0$ of
kernel points in any translate of $(0,U]\times(0,L]$ satisfies
\[
 \left|C_0-\frac{UL}{h}\right|\le1000(1+\lambda^{-1}).
\]
\end{lemma}
\leanref{BeyondBox/SignedTest/Planar}{27}{BeyondBox.SignedTest.planar}

\begin{proof}
Put $u=\min(\lambda,1)$, let $B_t$ be the centered closed box of scaled
radius $t$ in $\Z^2$, and let $A_t=\phi(B_t)$. The map is injective on
$B_{u/3}$. Write $J=|B_{u/3}|$ and $r=\max(u/3,1/U,1/L)$. Then
\[
 J\ge\max(1,uU/3)\max(1,uL/3)\ge ruUL/3.
\]
If $A_{t+3r}\ne G$ and $t\ge0$, then $A_{t+r}\ne G$. The images of the
signed coordinate vectors generate $G$. Thus some element of $A_{t+r}$
leaves $A_{t+r}$ upon adding the image of a signed coordinate vector.
The new element lies in $A_{t+2r}$. Its translate of $A_{u/3}$ is disjoint
from $A_t$ and contained in $A_{t+3r}$. The resulting growth by at least
$J$ gives, for $t\ge u/3$,
\[
 A_t\ne G\quad\Longrightarrow\quad 12|A_t|\ge tuUL.
\]
For $t<4r$ this follows from the bound on $J$. Above that range one
subtracts $3r$ and applies the growth estimate.
\leanref{BeyondBox/SignedTest/Growth}{129}{BeyondBox.SignedTest.Plane.image_large}

Take $s=\min(1,24h/(uUL))$. The bound on $J$ gives $s\ge u/3$, and
$s<1$ forces $A_s=G$. For each element of $A_s$ choose a representative
in $B_s$. Translating kernel points into their distinct cosets gives
\[
 |A_s|C_0\le ((1+2s)U+1)((1+2s)L+1).
\]
If $A_s=G$, translating in the opposite direction also gives the lower
bound by counting ordinary integer points in the rectangle with each side
moved inward by scaled distance $s$. For $s<1/3$, one has $sU,sL\ge1$,
so $hC_0\ge (1-3s)^2UL$. For $s\ge1/3$, $uUL\le72h$ already suffices
for the lower bound. On expanding the upper bound, use $uU,uL\le3|A_s|$
and $suUL\le24|A_s|$. When $A_s\ne G$, we have $s=1$ and
$uUL\le12|A_s|$. These inequalities give $u|C_0-UL/h|\le250$.
\end{proof}

\subsubsection*{The quarter-power sieve}

\begin{proposition}
Fix $\alpha>0$, $U\le N^2$, $W=U/q\ge N^\alpha$ and $N^\alpha\le L<q$.
Write $S=LW$. For $(a,q)=1$ count
\[
 U<Q\le2U,\qquad 0<m\le L,\qquad m\equiv aQ\pmod q,\qquad (m,Q)=1.
\]
There are $\gg S/\log N$ distinct $Q$ with all prime factors at least
$S^{1/4}$.
\end{proposition}
\leanref{BeyondBox/SignedTest/Abundance}{77}{BeyondBox.SignedTest.nearby_fractions}

\begin{proof}
Before imposing coprimality or factorization, write $\mathcal A_d$ for
the count with $d\mid Q$. The map $(Q,m)\mapsto(Q,m-aQ)$ with entries
reduced modulo $d,q$ respectively is onto. Denote its shortest nonzero
scaled kernel length by $\lambda_d$. For $0<t\le1$, the congruence
without $d\mid Q$ has at most
\[
 4St^2+2(W+L)t
\]
nonzero points in $B_t$. There are at most $2tL$ nonzero choices of $m$,
each with at most $2tW+1$ points by spacing. On $m=0$ one counts the
nonzero multiples of $q$. As $L<q$, each such point has $Q\ne0$.
If $\tau(n)\le H$ up to $U$, the number of indices with $\lambda_d\le t$
is bounded by $H$ times this expression. Every vector can account only
for divisors of $|Q|$.
\leanref{BeyondBox/SignedTest/Remainder}{101}{BeyondBox.SignedTest.short_distribution}

For $U\le 2^k$ and $0<T\le1$, summing reciprocals first above $T$, then
on the dyadic intervals below $T$, gives
\[
 \sum_{d\le D}|\mathcal A_d-S/d|
 \le1000\left(D+D/T+16HST+4kH(W+L)\right).
\]
Indeed no $\lambda_d$ is smaller than $T/2^k$. The quadratic term in
the distribution gives a convergent geometric sum, and the linear term
is paid at most $k$ times. For a direct power saving take
\[
 D=S^{3/4},\qquad z=S^{1/4},\qquad H=N^{\alpha/48},
 \qquad T=H^{-6},\qquad k=\lfloor H\rfloor.
\]
For large $N$ the elementary divisor bound in the underlying library
permits this $H$ uniformly up to $N^3$, and $N^2\le2^k$. Since
$N^\alpha\le S\le U\le N^2$, we have $DH^{12}\le S$ and
$H^6\le\min(L,W,z)$. Hence the remainder is at most $S/H^3$ eventually.
\leanref{BeyondBox/SignedTest/Remainder}{129}{BeyondBox.SignedTest.remainder_sum}
\leanref{BeyondBox/SignedTest/Window}{51}{BeyondBox.SignedTest.Window.margins}

The linear sieve input is
\href{https://ford126.web.illinois.edu/Sieve_methods_notes_part6.pdf#page=3}
{K.~Ford, \emph{Sieve Methods}, Part 6, Theorem LS}, with the functions
on the first page. We use local density $1/p$ and the Mertens product
normalization. The parameter is
$\log D/\log z=3$, where the lower sieve function equals
$2e^\gamma\log(2)/3$. After accounting for the error, the main term
is at least $(4\log 2/3)S/\log S$. The remainder can be bounded above
by the sum over all $d\le D$ already estimated.
\leanref{BeyondBox/SignedTest/Sieve}{24}{BeyondBox.SignedTest.list_lower}

To impose $(Q,m)=1$, consider a common prime. One
dividing $q$ removes at most $2(L/z)(W+1)$ points, and there are at most
$\tau(q)$ such primes. For primes outside $q$ fix $m$. Each of its prime
divisors $p\ge z$ then restricts $Q$ to one class modulo $pq$, leaving at most
$W/z+1$ possibilities. Thus the total cost is at most
\[
 H\big(2(L/z)(W+1)+L(W/z+1)\big).
\]
\leanref{BeyondBox/SignedTest/Pruning}{139}{BeyondBox.SignedTest.pruning}

This cost is also at most $S/H^3$ eventually. Since
$\log S\le2\log N$, the positive main term dominates both error terms.
Finally $L<q$ forces uniqueness of $m$ given $Q$.
\end{proof}

\subsubsection*{The signed reduction}

Fix $0<b<1/20$, $C\ge1$, $0<\varepsilon<1/10$ and
$0<c<\varepsilon/(2C)$. Put $r=N^{b/2}$. Test all initial data with
\[
 N/C\le M\le CN,\qquad qr^4\le N^2,\qquad K\ge r^{20},\qquad
 KN<qr,\qquad (a,q)=1 .
\]
For $\sigma\in\{1,-1\}$ take the preceding family with $U=N^2/r^2$,
$L=cK/r^2$ and coefficient $-\sigma a$. Define
\[
 A=\frac{aQ+\sigma m}{q},\qquad
 R_Q=\left\lfloor(1+\sigma\varepsilon)\frac{KQ}{q}\right\rfloor.
\]
Here $(m,Q)=1$ is equivalent to $(q,Q)=(A,Q)=1$, since $qA=aQ+\sigma m$.
Denote the resulting set of pairs $(A,Q)$ by $\mathcal G_\sigma$.
The change of coordinates is bijective since $m=-\sigma(aQ-Aq)$.
\leanref{BeyondBox/SignedTest/Fractions}{39}{BeyondBox.SignedTest.mem_nearby}

\begin{theorem}
The assertion $\mathcal T$ is equivalent to
\[
 \frac1{|\mathcal G_\sigma|}\sum_{(A,Q)\in\mathcal G_\sigma}
 \mathcal P_Q(A;M,N,R_Q)=o(1)
\]
for all fixed parameters above and each sign, uniformly in the test
data. Equivalently, for every $e>0$ the average multiplied by $\sigma$
is eventually at most $e$.
\end{theorem}
\leanref{BeyondBox/SignedTest/Main}{92}{BeyondBox.SignedTest.quarter_test}
\leanref{BeyondBox/SignedTest/Main}{96}{BeyondBox.SignedTest.quarter_test_absolute}

\begin{proof}
For all large $N$, $U/q\ge r^2$, $L\ge r^{14}$, $L<q$, and $S\ge r^{16}$.
The preceding sieve applies with $\alpha=b$ and shows in particular that
the test sets are nonempty. Every prime factor of $Q$ is at least $r^4$.
Moreover
\[
 Qr\le N^2,\qquad
 R_Q\ge \frac{KQ}{2q}\ge\frac{Kr^2}{2}\ge K.
\]
Write $B_b$ for the uniform divisor bound, for instance $2^j$ with
$jb/2>2$. The full-conductor approximation from the multiplier estimates
gives uniformly
\[
 \left|\mathcal P_Q-\sum_{f\mid Q}\mu(Q/f)E_f(A;M,N,R_Q)\right|\le1/r .
\]
Under $\mathcal T$, all the discrepancy terms are uniformly small by
taking $\delta=b/2$ and $\eta=10b$. This gives even the pointwise estimate
on the family.
\leanref{BeyondBox/SignedTest/Step}{118}{BeyondBox.SignedTest.Scale.compare}

Conversely use the one-sided tests. For fixed $b,C$ prove $E_q=o(1)$
by induction on $j\ge0$ in the range
\[
 N/C\le M\le CN,\quad qr^4\le N^2,\quad K\ge r^{20},
 \quad q\le Kr^j,\quad (a,q)=1 .
\]
If $qr\le KN$, the end estimate with subpower factor $N^{b/4}$ gives
$|E_q|\le3C N^{-b/4}$. Indeed, after multiplying $N+K+N^2/q$ by $qr$,
each term is bounded by $KN^2$. This proves the base case $j=0$ and
reduces every further step to the test data.
\leanref{BeyondBox/SignedTest/End}{73}{BeyondBox.SignedTest.end_of_small_ratio}

At step $j+1$, fix $0<\lambda\le1$. Suppose $\sigma E_q\ge\lambda$.
Take $\varepsilon=\lambda/20$ and $c=\varepsilon/(4C)$.
For $\sigma=1$, every original solution with target index $t$ maps to
the lifted solution with index $t'=(Qt+muv)/q$. The integral quotient
$(t-auv)/q$ is preserved, giving both integrality and injectivity.
The upper endpoint follows from $mMN\le\varepsilon KQ$. For $\sigma=-1$
apply the same injection in the opposite direction, using
$t=(qt'+muv)/Q$. Both maps keep the target positive. The ratio of the
lifted main term to the original lies between $1-2\varepsilon$ and
$1+\varepsilon$, even after rounding since $KQ/q\ge r^2$. Hence every lift satisfies
$\sigma E_Q\ge\lambda/2$.
\leanref{BeyondBox/SignedTest/Lift}{105}{BeyondBox.SignedTest.persist}

For each proper divisor $f\mid Q$, one has $fr^4\le Q$ and therefore
\[
 fr^4\le N^2,\qquad f\le R_Qr^j .
\]
The second inequality follows from $R_Q\ge KQ/(2q)$,
$q\le Kr^{j+1}$ and $2r\le r^4$. The signed test at tolerance $\lambda/8$ supplies at least one member
with $\sigma\mathcal P_Q\le\lambda/8$. Taking $1/r\le\lambda/16$ and
retaining the exact coefficient $\mu(1)=1$, the proper divisors contribute
in absolute value at least $5\lambda/16$. Thus at least one satisfies
$|E_f|>\lambda/(4B_b)$, contradicting the uniform induction hypothesis
at that fixed tolerance.
\leanref{BeyondBox/SignedTest/Escape}{26}{BeyondBox.SignedTest.proper_failure}

Finally, for given $\delta,\eta>0$ choose
$b=\min(1/40,\delta/20,\eta/20)$ and $jb/2>2$.
The resulting induction range covers every datum in $\mathcal T$.
\leanref{BeyondBox/SignedTest/Step}{69}{BeyondBox.SignedTest.Scale.descend}
\leanref{BeyondBox/SignedTest/Tests}{133}{BeyondBox.SignedTest.all_stages}
\end{proof}

\subsection{Squarefree denominators for the prescribed coefficient}

Write $L=\log P$, $P=N^{1/20}$. The quantitative argument uses only
\[
 (q_0,q_1)=1,\qquad P^{31}\le q_i\le P^{31.001},\qquad
 T=P^{8.9},\quad Q(m,n)=m q_0+n q_1,\quad T<m,n\le2T.
\]
For large $P$, these values are distinct. Equality gives equality of
the second coordinates modulo $q_0$ and hence equality of both coordinates.
They are at most $P^{39.91}$. The sieve thresholds are
\[
 D=P^{17.6},\quad \rho=17/40,\quad\beta=7/10,\quad
 z=D^\rho=P^{7.48},\quad y=D^\beta,\quad c_0=149/200.
\]

\begin{proposition}
Assume the two dimension-one linear sieve bounds specified below and the
reciprocal-prime estimate of Dusart. For all sufficiently large $P$, uniformly
in the displayed band, at least $P^{17.8}/(10000\log P)$ pairs are primitive
and have $Q$ coprime to $q_0q_1$, squarefree, with at most three prime factors,
all at least $z$.
\end{proposition}

\begin{proof}
For a finite list indexed by $i$ write
$r_d=\#\{i:d\mid Q_i\}-Y/d$. The linear sieve inputs are the lower and
upper bounds for the count with no prime factor strictly below $z$.
Put $s=\log D/\log z$. In the normalization obtained from the Mertens
product formula their respective main terms are
\[
 \frac{2Y}{\log D}(\log(s-1)-\eps)\quad (2<s\le4),\qquad
 \frac{2Y}{\log D}(1+\eps)\quad (1\le s\le3).
\]
For each fixed $\eps>0$ the bounds hold for all sufficiently large $z$,
subtracting or adding $\sum_{d\le D,(d,m)=1}|r_d|$ respectively.
Here every prime factor of $m$ must be at least $z$, so this sum includes
every index in the support of the sieve weights.
See K.~Ford, \emph{Sieve methods}, Part 6, Theorem LS,
\url{https://ford126.web.illinois.edu/Sieve_methods_notes_part6.pdf},
and K.~Matom\"aki and S.~Zuniga-Alterman, \emph{Weighted sieves with switching},
equations (4)--(5) and Lemma 2.5,
\url{https://arxiv.org/abs/2405.19063}.
The Lean hypotheses are \leanref{BeyondBox/SparseSieve/LinearSieve}{41}{BeyondBox.SparseSieve.LowerSieve} and
\leanref{BeyondBox/SparseSieve/LinearSieve}{49}{BeyondBox.SparseSieve.UpperSieve}.

Take $Y=T^2$. Each $d$ gives a surjective map
$\Z^2\to\Z/d\Z$ by evaluating the form. With $t_d$ the shortest
nonzero sup norm in its kernel, the planar lattice estimate gives
$|r_d|\le1000(1+T/t_d)$. Write $H=P^{8.8}$, $B=P^{0.02}$.
The library's elementary divisor estimate
\leanref{BeyondBox/Tail/Divisor}{44}{BeyondBox.Pairs.Tail.pointwise} gives $\tau(w)\le B$ uniformly
for $1\le w\le P^{70}$ once $P$ is sufficiently large.
A nonzero vector of norm at most $u\le H$ has nonzero form value since
$H<q_0$ and $(q_0,q_1)=1$. Its absolute value is at most $P^{70}$.
Hence at most $9Bu^2$ indices have $t_d\le u$, by counting vectors
and then divisors. Dyadic summation gives
\[
  \sum_{d\le D}\frac1{t_d}\le H+36BH,\qquad
  \mathcal E=\sum_{d\le D}|r_d|
    \le 1000\bigl(H^2+T(H+36BH)\bigr).
\]
See \leanref{BeyondBox/SparseSieve/Distribution}{85}{BeyondBox.SparseSieve.distribution_cost}.

On the sifted list use the weight
$c_0-\sum_{z\le p<y,\,p\mid Q}(1-\log p/\log y)$.
The list marked by $p\mid Q$ has size parameter $Y/p$ at level $D/p$.
Use $m=p$ in the upper bound. If $D/p<z$, lower the cutoff to $D/p$.
The normalized main term is unchanged, and $D/p\ge D^{3/10}$.
Every index $pd$ in the marked errors occurs at most twice since
$z^3>D$. This contributes at most $2\mathcal E$ in total,
as formalized by \leanref{BeyondBox/SparseSieve/Marked}{59}{BeyondBox.SparseSieve.sum_marked_cost} and
\leanref{BeyondBox/SparseSieve/Logs}{46}{BeyondBox.SparseSieve.level_multiplicity}.

For $t=\log p/\log D$ the normalized marked main term involves
$K(t)=(1-t/\beta)/(1-t)$. For $\log D\ge1000$ the total is at most
\[
 \sum_{z\le p<y}\frac{K(t)}p
 \le \int_\rho^\beta\frac{K(t)}t\,dt+10^{-4}
 < 0.2202+10^{-4}.
\]
Indeed $K(t)=\int_t^\beta(\beta^{-1}-1)(1-u)^{-2}\,du$.
Interchanging this finite sum and integral reduces the error estimate to
$\sum_{z\le p<D^u}1/p\le\log(u/\rho)+10^{-4}$.
This is the strict-endpoint version of P.~Dusart,
\emph{Estimates of some functions over primes without R.H.},
Theorem 6.10, \url{https://arxiv.org/abs/1002.0442}.
The integral equals
$\log(\beta/\rho)+(\beta^{-1}-1)\log((1-\beta)/(1-\rho))$.
Expansion of the logarithms in odd powers of $(x-1)/(x+1)$,
with geometric tail bounds, certifies the displayed estimate and
$c_0\log(1/\rho-1)>0.2251$.
Taking $\eps=10^{-3}$ on both branches gives a lower bound
$2Y/(300\log D)-3\mathcal E$ for the weighted sum.
A positive weight forces $\omega(Q)<c_0+\log Q/\log y<4$,
and each weight is at most one. This proves the same lower bound for
the count before removing common divisors or square factors.
See \leanref{BeyondBox/SparseSieve/Integral}{143}{BeyondBox.SparseSieve.band_integral} and
\leanref{BeyondBox/SparseSieve/Weighted}{87}{BeyondBox.SparseSieve.weighted_sieve}.

A common prime of $m,n$ is at least $z$. Bounding both coordinates
by $2T/z$ after division and summing over at most $2T$ possible primes
costs at most $2T(2T/z)^2$. For any $d\ge1$ the number of primitive
pairs with $d\mid Q$ is at most $1+8T^2/d$. To see this, fix one
such pair $v$. The determinant of $v$ with any other pair is divisible
by $d$, by Bezout applied to $q_0,q_1$. Its absolute value is at most
$4T^2$. A determinant class contains at most one point, since equal
determinants force the difference of the first coordinates to be a
multiple of $v_1>T$. Thus the cost of primes common to $Q$ and $q_0q_1$
is at most $B(1+8T^2/z)$. The cost of squares of primes in $[z,T]$
is at most $T(1+8T^2/z^2)$ and in $(T,P^{17.5}]$ at most $9P^{17.5}$.
See \leanref{BeyondBox/SparseSieve/Primitive}{101}{BeyondBox.SparseSieve.primitive_count}.

There is a direct difference argument for the remaining squares.
Write $Q=rk^2$ with $k>P^{17.5}$, so $r\le P^{4.91}$.
Fix $r$ and let $s_r$ be the number of such points.
There are at most $(2T+1)^2$ difference vectors.
For each vector realized by two distinct points the signed difference
$D'=Q-Q'$ is nonzero. The positive integer $k+k'$ divides $|D'|$,
and given that divisor one recovers $k-k'=D'/(r(k+k'))$.
The two denominators and hence the ordered pair of points are determined.
Thus
\[
 s_r(s_r-1)\le(2T+1)^2B,\qquad
 \sum_{r\le P^{4.91}}s_r\le P^{4.91}\bigl(1+(2T+1)B\bigr).
\]
This replaces the exponential-sum estimate for these squares.
See \leanref{BeyondBox/SparseSieve/LargeSquare}{52}{BeyondBox.SparseSieve.square_fibre} and
\leanref{BeyondBox/SparseSieve/LargeSquare}{134}{BeyondBox.SparseSieve.large_squares}.
All losses including $3\mathcal E$ total at most $120000P^{17.75}$,
which leaves the asserted lower bound for large $P$.
The combined result is \leanref{BeyondBox/SparseSieve/Squarefree}{52}{BeyondBox.SparseSieve.squarefree_grid}.
\end{proof}

\subsection{What failure for the prescribed coefficient would force}

Let $\alpha$ be irrational with $\|h\alpha\|\gg_{\alpha,\eps}h^{-1-\eps}$
for each $\eps>0$. For each $N$ take the first convergent $a_0/q_0$
whose denominator is at least
\[
 P^{31}U,\qquad U=\exp\left(\frac{\log N}{\sqrt{\log\log N}}\right),
\]
and let $a_1/q_1$ be the next convergent. Put
$A=ma_0+na_1$, $\Delta=a_1q_0-a_0q_1$.
For the square used above, let $\mathcal B_N$ comprise all points
satisfying the conclusion of the proposition.
For positive integer $M_1,M_2,K$ put
$D_f=M_1M_2K/f$, $E_f=F_f/D_f-1$, where $F_f$ counts
$auv\equiv r\pmod f$ with positive $u\le M_1,v\le M_2,r\le K$.
Write $\PP_Q$ for the full-conductor character contribution normalized
by $D_Q\varphi(Q)$. The characters at each conductor are those modulo
$Q$, vanishing on nonunits.

\begin{theorem}
Assume the preceding linear sieve and reciprocal-prime inputs.
Suppose for some fixed $s>0$ that
\[
 P^{-18}\#\{1\le i<i'\le N:\|\alpha((i')^2-i^2)\|\le sP^{-22}\}
 \ \text{does not tend to } s.
\]
There exist fixed $0<x,y\le2$, $j\in\{\pm1,\pm2,\pm4\}$,
$\sigma\in\{-1,1\}$ and $\lambda>0$ such that along a subsequence,
for every $(m,n)\in\mathcal B_N$,
\[
 \sigma\PP_Q(jA;\lfloor xN\rfloor,\lfloor yN\rfloor,
      \lfloor sQP^{-22}\rfloor)\ge\lambda.
\]
Here $Q=P^{39.9+o(1)}$ and $jA$ is a unit modulo $Q$.
\end{theorem}

\begin{proof}
For adjacent denominators $q,q'$ the inequality
$|\alpha q-a|q'\le1$ and the exponent assumption give
$q'\ll_{\alpha,\eps} q^{1+\eps}$. Apply this twice, starting immediately
before the first crossing, and use $U=P^{o(1)}$ to obtain
$q_i=P^{31+o(1)}$. The required band and $Q=P^{39.9+o(1)}$ follow.
The determinant identity $\Delta^2=1$ gives coprimality of $q_0,q_1$.
By linearity and the bounds on both convergents,
\[
 |\alpha Q-A|(P^{31}U)^2\le Q.
\]
See \leanref{BeyondBox/SparseSieve/Convergents}{84}{BeyondBox.SparseSieve.first_band},
\leanref{BeyondBox/SparseSieve/Scale}{22}{BeyondBox.SparseSieve.first_scale},
and
\leanref{BeyondBox/SparseSieve/Drift}{48}{BeyondBox.SparseSieve.Basis.drift}.

Let $B(j,x,y)$ count positive $u\le xN$, $v\le yN$ with
$\{j\alpha uv\}\in(0,sP^{-22}]$. The two signed arcs are disjoint
for large $N$ and irrationality excludes the zero residue. Use
$u=i'-i$, $v=i'+i$ and the parity identity
\[
 {\bf1}_{u\equiv v\bmod 2}
 =1-{\bf1}_{2\mid u}-{\bf1}_{2\mid v}+2{\bf1}_{2\mid u}{\bf1}_{2\mid v}.
\]
Dividing even coordinates by two gives multipliers $1,2,2,4$.
The finite polygon estimate
\leanref{BeyondBox/ApproxPath/Polygon}{65}{BeyondBox.ApproxPath.GridRectangles.pair_bound} implies that if
$|B(j,x,y)-sP^{18}xy|\le\eta P^{18}$ on its finite mesh of order $l$
for both signs and these multipliers, the error in the normalized pair
statistic is at most $10s/l+40l\eta$.
For a recurring positive discrepancy choose $l$ large, then $\eta$ small.
Finite pigeonholing gives fixed data $x,y,j,\sigma$ with
$\sigma(B(j,x,y)-sP^{18}xy)>\eta P^{18}$ along a subsequence.
This is \leanref{BeyondBox/SparseSieve/Failure}{71}{BeyondBox.SparseSieve.signed_failure}.

Put $M_1=\lfloor xN\rfloor$, $M_2=\lfloor yN\rfloor$.
Unimodularity and primitivity give $(A,Q)=1$, and roughness makes $Q$
odd. Thus $jA$ is a unit. Changing $\alpha$ to $A/Q$ changes each
phase multiplied by $Q$ by at most $W=16Q/(P^{22}U^2)$.
If membership changes, an integer representative of the rational
residue lies within $W$ of $0$ or $sQP^{-22}$. Including the zero residue
costs at most $4W+4$ integers in these two intervals.
Each fixed residue admits at most
$U(M_1M_2/Q+1)$ pairs by counting products in one progression.
Indeed the library divisor estimate with exponent
$1/(10\sqrt{\log\log N})$ gives $\tau(w)\le U$ for $w\le P^{60}$.
Consequently the total cost is bounded by
\[
 U(M_1M_2/Q+1)(4W+4)
 \le 512P^{18}/U+32UP^{0.1}=o(P^{18}).
\]
See \leanref{BeyondBox/SparseSieve/Buffer}{78}{BeyondBox.SparseSieve.reserve_cost},
\leanref{BeyondBox/SparseSieve/Arcs}{166}{BeyondBox.SparseSieve.unchanged_cutoff} and
\leanref{BeyondBox/SparseSieve/Boundary}{28}{BeyondBox.SparseSieve.edge_cost}.

For $K=\lfloor sQP^{-22}\rfloor$, the three rounding errors give
\[
 |D_Q-sP^{18}xy|\le4P^{0.1}+4sP^{-2}=o(P^{18}).
\]
Bounding both errors by $\min(1,\eta/4)P^{18}$ gives
$\sigma E_Q\ge 2\lambda$, where $\lambda=\eta/(4(4s+1))$.
See \leanref{BeyondBox/SparseSieve/MainTerm}{34}{BeyondBox.SparseSieve.main_term_error} and
\leanref{BeyondBox/SparseSieve/Persistence}{23}{BeyondBox.SparseSieve.signed_ratio}.

For each proper divisor $f$ of $Q$, $f\le QP^{-7.48}\le P^{33}$.
The ranges $P^{19.97}\le M_i\le P^{21}$, $K\ge P^{17}$ suffice in
\leanref{BeyondBox/MultiplierMoment/Endpoint}{216}{BeyondBox.MultiplierMoment.harmonic_end}. With $B=P^{0.02}$ bounding
divisors and the harmonic factors through $P^{60}$ it gives
\[
 |E_f|\le2\left(\frac{B^2 f}{M_1M_2}+\frac{B^2}{K}
                       +\frac{B^3 f}{M_2K}\right)\le6P^{-2}.
\]
Apply the full-conductor inversion, retaining coprimality modulo $Q$
at every level. By \leanref{BeyondBox/MultiplierMoment/Removal}{237}{BeyondBox.MultiplierMoment.separation},
$\PP_Q$ differs from $\sum_{f\mid Q}\mu(Q/f)E_f$ by at most
$8B^4/P^{7.48}\le8P^{-2}$. Since $\tau(Q)\le64$, the loss on passing
from $\sigma E_Q$ to $\sigma\PP_Q$ is at most $392P^{-2}$.
This is eventually below $\lambda$. The pointwise implication alone
uses no sieve inputs, as recorded in \leanref{BeyondBox/SparseSieve/Forced}{60}{BeyondBox.SparseSieve.simultaneous}.
The result including the denominator count is
\leanref{BeyondBox/SparseSieve/Main}{24}{BeyondBox.SparseSieve.synthesis}.
\end{proof}

The points share a common arithmetic structure. For any integers $w,k$,
unimodularity yields a unique representation
$(w,k)=(q_0X+q_1Y,a_0X+a_1Y)$ independent of $(m,n)$. Its inverse is
$X=\Delta(a_1w-q_1k)$, $Y=\Delta(q_0k-a_0w)$. Consequently
$Aw-Qk=\Delta(nX-mY)$ on the whole grid. When $w=juv$ with $u,v\le2N$
and $16P^{-22}U^{-2}<\alpha w-k\le sP^{-22}-16P^{-22}U^{-2}$,
this same integer $k$ gives $1\le Aw-Qk\le\lfloor sQP^{-22}\rfloor$
for every grid point by the phase bound.
See \leanref{BeyondBox/SparseSieve/Shared}{24}{BeyondBox.SparseSieve.common_coordinates_identity},
\leanref{BeyondBox/SparseSieve/Shared}{47}{BeyondBox.SparseSieve.coordinates_unique} and
\leanref{BeyondBox/SparseSieve/Shared}{68}{BeyondBox.SparseSieve.shared_target}. Separating the shared
contributions before a large sieve remains a research direction.

\subsection{Uniformity along close approximants}

\begin{theorem}
Let $B_n$ be a computable nondecreasing unbounded sequence of positive integers.
There is a set of Hausdorff dimension one of irrationals
$\alpha=[0;a_1,a_2,\ldots]$ with $a_n\le B_n$ and irrationality exponent two.
The set contains a computable member.
For each $\delta,\eta>0$ there are $\gamma,\nu>0$ such that, for every
fixed nonzero integer $t$, every coefficient in the set satisfies
\[
 |E_q(a;M,N,K)|\ll N^{-\nu}
 \quad\text{if}\quad
 \begin{aligned}
 &M\asymp N,\qquad q\le N^{2-\delta},\qquad K\ge N^\eta,\\
 &\|t\alpha-a/q\|\le q^{-2+\gamma},\qquad (a,q)=1 .
 \end{aligned}
\]
The constant and starting point may depend on $t$, $\alpha$, $\delta$,
$\eta$ and the aspect bounds.
For each $0<\sigma<2$ there exists $\nu_\sigma>0$ such that, for every
$s>0$ and each coefficient in this same set,
\[
 \#\{1\le i<j\le N:\|\alpha(j^2-i^2)\|\le sN^{-\sigma}\}
 =sN^{2-\sigma}+O_{\alpha,\sigma,s}(N^{2-\sigma-\nu_\sigma}).
\]
There is also a set with all digits at most four, of dimension at least
$39/50$, with a computable member and this last conclusion simultaneously
for $0<\sigma\le5/4$.
\end{theorem}

\begin{proof}
We give the details of an alternative implementation of the finite tests in
C04. Write $F$ for the initial box count, $D=MNK/q$ and $E=F/D-1$.
The estimates used are the bias and centered variance for initial boxes and
the preliminary pointwise estimate of C04. In the formal argument they are
separated as \leanref{BeyondBox/MultiplierMoment/Initial}{21}{BeyondBox.MultiplierMoment.BiasBound},
\leanref{BeyondBox/MultiplierMoment/Initial}{28}{BeyondBox.MultiplierMoment.VarBound} and
\leanref{BeyondBox/MultiplierMoment/Defs}{66}{BeyondBox.MultiplierMoment.EndBound}.

\paragraph{A logarithmic grid.}
Let $H=q^a$, $L=q^b$, $v=q^{-g}$, with $0<g<b\le a$ and $qL\le H^2$.
List a unit if $|F-D|>vD$ at some integer lengths
$H\le M,N\le q^3$, $L\le K\le q^3$.
In each coordinate retain the least and greatest length in each nonempty
class of $\lfloor 100\log x/v\rfloor$.
For $x\le y$ in a single class we have
$1-x/y\le\log(y/x)\le v/100$, hence $y\le(1+v/20)x$.
The predicted volumes of the bracketing boxes differ by a factor at most
$(1+v/20)^3\le1+v/4$. By positivity a failure forces a grid error
larger than $vD/2$ at the grid point's own volume.

Put $D_*=H^2L/q$. Since $D_*\le D$ and $D_*K^2\le D^2$, we have
$D_*(D+K^2)\le2D^2$. Fix a small $\xi>0$. The bias is at most
$4q^\xi D/L$, hence at most $vD/4$ eventually. The variance estimate
and Chebyshev give at most $32q^{1+\xi}/(v^2D_*)$ exceptional units per
grid point. There are $O((\log q)/v)$ choices per side. Thus for each
$c>2-2a-b+5g$ the entire list has size at most $q^c$ for all sufficiently
large $q$. Replace the list by the empty list when its size exceeds $q^c$.
All tests, including the cap, reduce to comparisons of integer powers and
rational numbers for rational input exponents. The index from which the cap
has no effect is never needed by the digit rule.
\leanref{BeyondBox/ApproxPath/Mesh}{144}{BeyondBox.ApproxPath.interpolate},
\leanref{BeyondBox/ApproxPath/Cost}{159}{BeyondBox.ApproxPath.listed_cost},
\leanref{BeyondBox/ApproxPath/Profile}{95}{BeyondBox.ApproxPath.Profile.raw_bound},
\leanref{BeyondBox/ApproxPath/Finite}{77}{BeyondBox.ApproxPath.Recipe.cap_eq}.

\paragraph{Testing at a finite depth.}
For a row with multiplier bound $T$, exponent $1\le e\le2$, and modulus $q$,
put $r=q^{-e}$. Inspect the rational convergent $u$ at depth $(T+1)q$.
Record a hit if
\[
 |ju-a/q-k|\le2r
\]
for a capped numerator $a$, $1\le|j|\le T$ and $|k|\le T+3$.
The convergent has denominator at least $(T+1)q$, so $|j(u-\alpha)|\le r$.
A violation $\|j\alpha-a/q\|\le r$ forces a hit. Indeed its witnessing integer
is in the tested range, since $0\le\alpha\le1$, $0\le a/q<1$ and $r\le1$.
Conversely a hit puts $\alpha$ within $3r$ of a center $(a/q+k)/j$.
This argument handles both endpoints directly. With
$P=(2T+1)(2T+7)$ and the interval bound $4K r^\theta$ for balls of
radius $r$, the event has probability at most
\[
 12KP q^{c-e\theta}.
\]
The tests use rational arithmetic since $e$ is rational.
\leanref{BeyondBox/ApproxPath/Tickets}{127}{BeyondBox.ApproxPath.Scheme.detected},
\leanref{BeyondBox/ApproxPath/Tickets}{156}{BeyondBox.ApproxPath.Scheme.risk}.

Use the continued-fraction measures and finite conditional expectations of
the digit selection argument in C03. In the variable-alphabet case at depth
$n$ use $\min(B_{n+1},n+4)$ and normalize the child lengths. Enumerate
$(l,T)$ with $l,T\ge4$ once each. Set
\[
 a=\tfrac12+1/l,\quad b=1/l,\quad g=1/(10l),\quad c=1-2/l,
 \quad e=2-1/l,\quad \theta=1-1/(4l).
\]
Here $2-2a-b+5g=1-5/(2l)$ and $c-e\theta\le-1-1/(4l)$.
To obtain the interval constant, search for the first depth $i$ with
allowed ceiling at least $16l$. At all later depths the inverse loss of
length is at most $1+1/(8l)\le2^{1/(4l)}$, so one can take $K=2\cdot3^{i+1}$.
Only the row parameters and the ceiling are used in this computation.

For fixed digits $1,\ldots,4$, put $x=q_n/(2q_n+q_{n-1})\in[1/3,1/2]$,
$D_j(x)=2+(2j-3)x$, and $x_0=10/21$.
Use probabilities proportional to the rational numbers
\[
 L_j(x)=\frac{m_j}{10^5}
 \left(1-\frac{39}{25}\left(\frac{D_j(x)}{D_j(x_0)}-1\right)\right),
 \qquad (m_1,m_2,m_3,m_4)=(51835,24305,14629,9980).
\]
Checking the endpoints gives $L_j>0$ and $\sum_jL_j\ge1$, since these
functions are affine. Integer powers give $m_j/10^5\le D_j(x_0)^{-39/25}$.
The inequality $1-(39/25)(y-1)\le y^{-39/25}$ follows by taking
$\log y\le y-1$ and $1+z\le\exp z$. Therefore each transition probability
is at most
\[
 D_j(x)^{-39/25}=
 \left(\frac{2q_n+q_{n-1}}{2q_{n+1}+q_n}\right)^{39/25}.
\]
The product telescopes, giving the interval bound with
$\theta=39/50$ and $K=50$ by the bounded-ratio cylinder argument.
Use the row $T=4$,
$(a,b,g,c,e)=(0.613,0.226,0.001,0.554,1.995)$.
The threshold for $c$ is $0.553$ and $c-e\theta=-1.0021\le-1-1/500$.
\leanref{BeyondBox/ApproxPath/Four}{104}{BeyondBox.ApproxPath.Four.weight_bound},
\leanref{BeyondBox/ApproxPath/Family}{128}{BeyondBox.ApproxPath.full_priced},
\leanref{BeyondBox/ApproxPath/Family}{146}{BeyondBox.ApproxPath.fixed_priced}.

\paragraph{Truncation and selection.}
Number the rows by $n\ge0$, repeating the fixed row in the four-digit case.
Let $C_n=12K P$ in the row and $d_n=4l$ or $500$, respectively, so that
the probability bound is $C_nq^{-1-1/d_n}$.
Put
\[
 Q(n,m)=\left(2^{n+m+2}(C_n+1)d_n\right)^{d_n}.
\]
Use only moduli $q>Q(n,n)$ in row $n$. By integral comparison the sum
over $q>Q(n,m)$ is at most $2^{-n-m-2}$. To truncate at precision $m$,
in each row $n<m$ retain the first $Q(n,m)$ tests. For $n\ge m$ the entire
row costs at most $2^{-2n-2}\le2^{-n-m-2}$. Summing proves that all omitted
tests together cost at most $2^{-m}$. The C03 digit selection theorem now
applies to the full countable system. It gives both almost sure finiteness of
hits and an explicit path with finitely many hits. Thus the former sets have
dimension at least each $1-1/(4l)$, or at least $39/50$ in the four-digit
case. Every row passes its tests at all sufficiently large moduli.
More explicitly, at a prefix of length $h$ choose precision
$m=h+1+\sum_j\operatorname{den}(\mu_j)$, where $\mu_j$ is the positive
rational mass of child $j$. The omitted conditional expectation in that
child is at most $2^{-m}/\mu_j\le2^{-h-1}$. For each retained test whose
depth is at least $h+1$, enumerate the descendants at that depth and
sum the rational masses of those with a hit, dividing by $\mu_j$.
Choose the least digit minimizing the resulting sum. Hence the increases in the conditional expectations are summable.
The cutoff $Q(n,n)$ applies to the capped list. The point from which the
raw list agrees with it is not needed in this computation.

The only unbounded search is for the first ceiling reaching $16l$.
Given any $N$ with $B_{N+1}\ge16l$, the search terminates at or before
$\max(N,16l-4)$ by monotonicity. The selected convergent at depth $m+1$
approximates the coefficient to within $2^{-m}$. This is an algorithm
with no running time guarantee.
\leanref{BeyondBox/ApproxPath/Budget}{87}{BeyondBox.ApproxPath.SeriesData.tail},
\leanref{BeyondBox/ApproxPath/Family}{49}{BeyondBox.ApproxPath.Ceiling.startAt_le},
\leanref{BeyondBox/ApproxPath/Selected}{33}{BeyondBox.ApproxPath.selected_mem},
\leanref{BeyondBox/ApproxPath/Selected}{45}{BeyondBox.ApproxPath.full_dimension},
\leanref{BeyondBox/ApproxPath/Selected}{68}{BeyondBox.ApproxPath.fixed_dimension},
\leanref{BeyondBox/ApproxPath/Program}{40}{BeyondBox.ApproxPath.Program.error},
\leanref{BeyondBox/ApproxPath/Program}{45}{BeyondBox.ApproxPath.Program.error4}.

On each path $2^n\le2q_n^2$ and $q_{n+1}\le(n+5)q_n$. At the first
denominator $q\ge4N^d$ with $d>0$, this gives
$q\ll_{d,\eps}N^{d+\eps}$ for every $\eps>0$.
Taking $d=1$ and using the separation of distinct fractions gives
$\|N\alpha\|\ge1/(2q)\gg_\eps N^{-1-\eps}$. The convergents give strict
errors below $q_n^{-2}$, since equality would force a rational value.
Thus two is the largest exponent admitting approximations at arbitrarily
large reduced denominators.
\leanref{BeyondBox/ApproxPath/Denominators}{48}{BeyondBox.ApproxPath.first_den},
\leanref{BeyondBox/ApproxPath/Exponent}{63}{BeyondBox.ApproxPath.sharp_exponent}.

\paragraph{Applying the lists.}
For the first assertion choose $l$ large enough for
$(2-\delta)a<1$ and $(2-\delta)b\le\eta$.
If $q\le N$ or $q\le K$, the pointwise estimate gives
\[
 |E|\ll N^\eps\left(\frac{q}{NK}+\frac{q}{N^2}+\frac1K\right).
\]
Here $q\le MN$ eventually by $M\asymp N$. Each summand saves a power
when $\eps$ is small enough. Otherwise $N,K<q$, so the lengths fit
the tested ranges. Take a row with the chosen $l$ and $T\ge|t|$.
All sufficiently close fractions then have $|E|\le q^{-g}\le N^{-g}$.
The choices of exponents are independent of the coefficient and the dilate.
\leanref{BeyondBox/ApproxPath/Truelsen}{35}{BeyondBox.ApproxPath.uniform_of_passes}.

For the pair law let $d>1+\sigma/2$, $da<1$, $db<d-\sigma$.
Take a sufficiently small $\omega>0$ with
\[
 \begin{gathered}2\omega\le1,\qquad
 \omega\le2d-2-\sigma,\qquad
 \sigma+4\omega\le d,\\
 (d+\omega)a\le1-2\omega,\qquad
 (d+\omega)b<d-\sigma,\qquad 2\omega\le dg .\end{gathered}
\]
Choose the first convergent $r$ of denominator $q\ge4N^d$, so
$q\le N^{d+\omega}$ eventually. Each $u=jr$ for $j=\pm1,\pm2,\pm4$
has reduced denominator $q'\in[N^d,N^{d+\omega}]$.
Its distance from $j\alpha$ is at most $4/q^2\le(q')^{-e}$
eventually. Thus for $s/2\le t\le2s$ the tests apply at
$R=\lfloor tq'N^{-\sigma}\rfloor$. Both the relative error and
the loss from rounding $R$ give an absolute error
$O_s(N^{2-\sigma-2\omega})$ in each initial rectangle
with sides at most $2N$ and at least $(q')^a$.
If a side is smaller, enlarging to its threshold yields that same
bound by positivity, since $(q')^a\le N^{1-2\omega}$.
The zero residue costs at most $\tau(q')xy/q'$ for side lengths $x,y$,
by grouping the first coordinate according to its gcd with $q'$.
The elementary pointwise divisor bound absorbs this into the error.
\leanref{BeyondBox/ApproxPath/Positive}{106}{BeyondBox.ApproxPath.Window.all_error},
\leanref{BeyondBox/ApproxPath/Zero}{101}{BeyondBox.ApproxPath.zero_saving}.

Combining the two signs and the zero class gives the centered rectangular
count. In coordinates $u'=j'-i$, $v'=j'+i$ the index region is the
triangle $0<u'<v'$, $u'+v'\le2N$ with equal parity.
For $m$ equal vertical strips, the inner and outer normalized areas are
$1\pm1/m$. Each strip requires four initial rectangles. If each corner
count for the multipliers $1,2,4$ has discrepancy at most $E_0$ from
$A$ times normalized area, the triangle terms with divisibilities
$c_1,c_2\in\{1,2\}$ have error at most $A/m+4mE_0$ from $A/(c_1c_2)$.
Removing unequal parity with coefficients $1,-1,-1,2$ gives an error at
most $5(A/m+4mE_0)$ from $A/2$. Set $m=\lceil N^\omega\rceil$,
$A=2tN^{2-\sigma}$ and $E_0=O_s(N^{2-\sigma-2\omega})$, including
the coordinate floors. The main term becomes $tN^{2-\sigma}$ with
a saving $\omega$. Finally $N^2/q^2\le N^{-\sigma-\omega}$, so
taking $t=s\pm N^{-\omega}$ sandwiches the irrational count.
\leanref{BeyondBox/ApproxPath/Polygon}{65}{BeyondBox.ApproxPath.GridRectangles.pair_bound},
\leanref{BeyondBox/ApproxPath/Transfer}{72}{BeyondBox.ApproxPath.ApproxTest.pair}.

For $0<\sigma<2$ take $d=1+\sigma/2+(2-\sigma)/8$ and then $l$ large.
In the four-digit case take $d=1+\sigma/2+0.001$. Throughout
$0<\sigma\le5/4$ one has $0.613d\le0.996738$ and
$0.774d-\sigma\ge0.008524$. These strict margins conclude the proof.
\leanref{BeyondBox/ApproxPath/Main}{15}{BeyondBox.ApproxPath.all_approximants},
\leanref{BeyondBox/ApproxPath/Main}{19}{BeyondBox.ApproxPath.four_digits}.
\end{proof}

\begin{remark}
The range of the first assertion is that of J.~L.~Truelsen,
\emph{Divisor problems and the pair correlation for the fractional parts of
$n^2\alpha$}, Conjecture 1.2,
\url{https://arxiv.org/abs/0908.4389}. The progression parameter in that
conjecture is the inverse of the present multiplier. The conclusion here
is restricted to fractions close to dilates of coefficients in the
constructed set. The signed estimate in the last section of C04 remains open.
\end{remark}

\begin{remark}
The dependence between grid terms at exponent $11/10$ has a
precise integer description. Let $a_1q_0-a_0q_1=\pm1$. For each product
$w$, put $k=\lfloor\alpha w+1/2\rfloor$ and solve
$(w,k)=(q_0X+q_1Y,a_0X+a_1Y)$ over the integers. The inverse has integral
entries by the determinant condition. For
$A=ma_0+na_1$, $Q=mq_0+nq_1>0$, expansion gives
\[
 Aw-Qk=(a_1q_0-a_0q_1)(nX-mY).
\]
If $|(A/Q)w-\alpha w|\le\delta$ and $z+\delta<1/2$, any integer within
$z$ of $(A/Q)w$ is within $1/2$ of $\alpha w$, and hence equals $k$.
Consequently $\|(A/Q)w\|\le z$ is equivalent to $|nX-mY|\le zQ$
throughout the grid with the same $X,Y$.
\leanref{BeyondBox/ApproxPath/Common}{30}{BeyondBox.ApproxPath.unique_coordinates},
\leanref{BeyondBox/ApproxPath/Common}{64}{BeyondBox.ApproxPath.common_product}.
\end{remark}

\section{Spheres, exceptional curves and restriction}

Here the same distinction between a maximum and an average yields
a positive transfer. A uniform count in a slab suffices for an
operator norm by summing an absolutely convergent kernel.
\src{Spherical_Caps} and \src{Spherical_Bands} use (V) with empty
boundary in their direct height comparisons, together with a uniform
curve estimate. Their first route to that estimate invokes the
conditional short-box theorem, and they describe an alternative
via Barreto and Price. Retain the curve estimate as an explicit input.

For a fixed positive definite rational ternary quadratic form $Q$,
let $b(c)$ be the least denominator of $c\in\Q^3$, and set
$b(c)=\infty$ otherwise. The proposed conditional cap theorem is
\[
 \#\{x\in\Z^3:Q(x-c)=R^2,\ |x-z|\le r\}
     \ll_{Q,\eps}(1+r)^\eps\left(1+\frac{r^2}{b(c)R}\right).
\]
This includes the Bourgain--Rudnick bound. In the projective
variety of $t$ equal norms the anticanonical coefficient is $t+2$,
and the discrepancy of blowing up the smooth diagonal is $2t-3$.
Their ratio tends to $1/2$. A Cartesian power of the sites forces
a bounded-degree curve when the tuples lie in the exceptional locus.
This last step matters even at the critical radius. If $M$ is a product
of $j$ distinct primes $1\bmod4$ and $R=\sqrt{M^2+M}$, then
$(u,v,M)$ with $u^2+v^2=M$ is within $\sqrt R$ of the north pole,
since $(R-M)^2<R-M$. The sum-of-two-squares formula gives $4\cdot2^j$
such sites. A constant bound fails.
Via Maffucci's implication, the cap estimate also gives
$\operatorname{Var}(Z_m/\sqrt m)\ll m^{-1/4+\eps}$ for the nodal
intersections of his arithmetic random wave with a fixed straight
segment on the three-torus when $m\not\equiv0,4,7\bmod 8$.

For the origin-centred form, restricting to $x\equiv a\bmod m$
and writing $x=a+my$ gives denominator $m/u$ with
$u=(m,a_1,a_2,a_3)$. The count becomes
$\ll(1+r/m)^\eps(1+ur^2/(m^2R))$. This gain for primitive classes
comes directly from tracking the centre.

For $\mathcal E_d(R)=\{n\in\Z^d:|n|=R\}$, the conditional one-band
case of Zhang and Zhu's conjecture takes the form
\[
 \sup_{|v|=1,a\in\R}\#\{n\in\mathcal E_d(R):|v\cdot n-a|\le H\}
       \ll_{d,\eps}(1+H)R^{d-3+\eps}\quad(d\ge3,\ R\ge2).
\]
On the two-sphere, a chordal cap of radius $r$ about $Rv$ satisfies
$0\le R-v\cdot n\le r^2/(2R)$. An equatorial strip, by comparison,
can extend around the entire sphere. The band argument varies the
normal as an extra projective parameter and controls tangencies
by a logarithmic differential. It also permits homogeneous degree
$b$ polynomials in three variables, with coefficients in a fixed
compact family whose restrictions to the unit sphere are Morse.
A window $|P(n)-a|\le HR^{b-1}$ then contains $O((1+H)R^\eps)$ sites.

\begin{corollary}[Straight segments]\label{an:line}
Under the one-band estimate the toral eigenfunction
$u(y)=\sum_{n\in\mathcal E_d(R)}c_n e^{2\pi i n\cdot y}$ satisfies
\[
  \left(\int_0^1|u(y_0+sv)|^2\,ds\right)^{1/2}
            \ll_{d,\eps} R^{(d-3)/2+\eps}\|u\|_{L^2(\R^d/\Z^d)}
\]
uniformly in position and unit direction.
\end{corollary}
\begin{proof}
Majorize the interval indicator by a nonnegative smooth function
of compact support. On expanding the integral, the matrix entries
are bounded in modulus by $C(1+|v\cdot(n-m)|)^{-2}$ by twice
integrating by parts. For fixed $n$ each unit interval of the
projection contains $O(R^{d-3+\eps})$ possible $m$. Summing over
the intervals gives this same bound for absolute row and column
sums. The Schur test and Parseval give the claim.
\end{proof}

This yields the straight-segment prediction of Huang and Zhang.
On a fixed smooth regular curve in dimension three the same reasoning
on arcs of length $R^{-1/2}$ gives $R^{1/4+\eps}$, with the loss
coming from summing the squared norms over $O(\sqrt R)$ arcs.
For two transverse unit bands in dimension four the manuscript
reduces the count to bounded-degree surfaces after subdivision.
A coordinate three-plane already leaves a whole two-sphere. The
next comparison has to retain both band constraints on this surface.
A polynomial path in a surface can cover only a curve, so the
argument excluding paths that fill a residual curve stops here.

\subsection{Lattice points in spherical caps}

For a positive definite rational quadratic form $Q$ in three variables,
write $b(c)$ for the least positive integer clearing the coordinates of
$c$, with $1/b(c)=0$ for irrational $c$. The Lean function
\leanref{BeyondBox/SphereCaps/Denominator}{27}{BeyondBox.SphereCaps.den} uses zero for a missing denominator,
so the usual totalized field division implements this convention.

\begin{theorem}
Assume the truncated height inequality, the uniform curve estimate,
and the equal-norm resolution data
specified below. For $c,z\in\R^3$, $R>0$, $r\geq 0$ and $\eps>0$,
\[
 \#\{x\in\Z^3: Q(x-c)=R^2,\ \|x-z\|_2\leq r\}
 \ll_{Q,\eps}(1+r)^\eps\left(1+\frac{r^2}{b(c)R}\right).
\]
\end{theorem}
\leanref{BeyondBox/SphereCaps/Main}{40}{BeyondBox.SphereCaps.spherical_caps}

\paragraph{The curve input.}
As specified in the synthesis, retain
\leanref{BeyondBox/SphereCaps/Conditions}{32}{BeyondBox.SphereCaps.CurveBound} as an explicit hypothesis.
On a level $Q(X-c)=u$ with $c\in\Q^3$ and $u>0$ rational, let
$G$ have rational coefficients, degree at most $D$, and a nonzero
value somewhere on the complex level. In any cube of radius $r$
the common zeros in $\Z^3$ number $O_{D,\theta}((1+r)^\theta)$,
for each $\theta>0$. Passing between balls and cubes in this
assumption changes the constant by at most a fixed factor.

\paragraph{The cone.}
Use $t$ blocks of size three with one common scaling and equations
$Q(v_i)=Q(v_j)$ for a fixed reference block $j$. Here are the algebraic
checks behind the choice of model.

For two nonempty principal opens on the complex affine cone, we may
choose witnesses with nonzero common value. At an isotropic witness,
add $s w_i$ to the $i$th block, choosing a real unit vector $w_i$ for
$Q$ orthogonal to the block. There is room for this choice since one
complex linear equation imposes at most two real conditions. The new
common value is $s^2$, and a nonvanishing polynomial at zero stays
nonzero for some $s\ne 0$.

After rescaling, two witness tuples have the same common value.
Write $B(v,w)=Q(v+w)-Q(v)-Q(w)$. To connect two blocks $v,w$, put
$d=v-w$, so $B(v,d)=Q(d)$. If $Q(d)=0$, use the line $v-sd$.
Otherwise take $b$ with $B(v,b)=0$ and $Q(b)\ne0$, and interpolate
$u=(1-s)b+sd$. The reflection numerator
\[
          Q(u)v-B(v,u)u
\]
has norm $Q(u)^2 Q(v)$. Multiply it by
$(1-s)/Q(b)+s/Q(d)$ to normalize the two ends, obtaining a polynomial
path of norm $a(s)^2 Q(v)$ with $a(0)=a(1)=1$.
Multiplying each path by the other blocks' factors synchronizes all
norms. An extra common affine factor undoes the initial rescaling at
the second endpoint. The two polynomials defining the opens restrict
to nonzero univariate polynomials. They are simultaneously nonzero
somewhere, proving primeness of the geometric vanishing ideal.
\leanref{BeyondBox/SphereCaps/Reflection}{73}{BeyondBox.SphereCaps.Form.arc}
\leanref{BeyondBox/SphereCaps/PrimeCone}{77}{BeyondBox.SphereCaps.Form.cone_prime}

Nondegeneracy of the gradient over $\C$ follows by taking real and
imaginary parts separately. A Jacobian relation is encoded by weights
summing to zero whose products with the respective block gradients
all vanish. The rows therefore lose rank exactly at tuples with at
least two zero blocks. Along the diagonal every projective point
passes the rank test.
\leanref{BeyondBox/SphereCaps/Charts}{49}{BeyondBox.SphereCaps.Form.diagonal_regular}

\paragraph{The external realization and the height comparison.}
The remaining geometric input
\leanref{BeyondBox/SphereCaps/Resolution}{68}{BeyondBox.SphereCaps.DiagonalData} supplies for every $t>6$ a
smooth projective fixed pair with empty boundary, a compatible upstream
presentation, a dominant projective chart for the birational inverse,
divisor classes and the Weil height rules. Its class identities are
specified in \leanref{BeyondBox/SphereCaps/Classes}{28}{BeyondBox.SphereCaps.Classes}. In geometric terms
the nonzero isotropic blocks should admit the common value as a local
coordinate, leaving a smooth factor times the cone on the vanishing
blocks. Blowing up the vertex of the cone on $k$ blocks should give
the tautological line bundle over its projectivization. The expected
discrepancy is $3k-1-2(k-1)=k+1$. The input requires the resolution
terms away from the diagonal to be effective divisors with orders
obtained by summing these vertex contributions with nonnegative
multiplicities and additional smooth discrepancies. The construction
and gluing of the resolution, these geometric class identities and
the identification of its heights remain external to the Lean proof.

For background on these inputs see
\href{https://arxiv.org/abs/math/0508332}{Koll\'ar, \emph{Resolution
of singularities -- Seattle lecture}, Theorems 26--27}, the
\href{https://stacks.math.columbia.edu/tag/0FUT}{Stacks Project on
blowing up a smooth center},
\href{https://www.math.utah.edu/~hacon/Kyoto2018-1.pdf}{Hacon,
\emph{Birational geometry of algebraic varieties}, slide 5}, and
\href{https://arxiv.org/abs/2008.08153}{Matsuzawa,
\emph{Height functions associated with closed subschemes}, Theorem 4.33}.

Let $H$ be the hyperplane class, $E$ the divisor of the last blowup,
and $D$ the pullback of the hyperplane class under the difference
map. From adjunction and the diagonal codimension the formal
calculation gives
\[
 K_Y=-(t+2)H+(2t-3)E+F,\qquad H=D+E,\qquad F\geq0.
\]
The Weil rules supply nonnegative representatives generically for the
components of $F$ and compare representatives of the same class up
to bounded error. On the inverse chart the fixed homogeneous embedding
coordinates evaluated at primitive entries give
$h_A\leq(N+1)(h_H+1)$ for some integer $N$. Apply the empty-boundary
height inequality with $\eta=1/(N+1)$. The common exceptional locus
can be removed by a homogeneous section on the embedded target.
Pull this section back by the fixed coordinate forms, and multiply by
a chart equation and one coordinate difference. The principal-open
argument proves the product is still nonzero somewhere on the cone.
Thus off its zero set we have
\[
 (t-6)h(v)\leq(2t-3)h\big((v_i-v_j)_i\big)+O(1).
\]
The ratio $(t+2)/(2t-3)$ equals $1/2+7/(2(2t-3))$ and tends to
$1/2$. Choosing $t>6+9/\xi$ gives slope $2+\xi$ uniformly in the level.
\leanref{BeyondBox/SphereCaps/Ratio}{21}{BeyondBox.SphereCaps.ratio_limit}
\leanref{BeyondBox/SphereCaps/Graph}{72}{BeyondBox.SphereCaps.Graph.lift}
\leanref{BeyondBox/SphereCaps/Classes}{63}{BeyondBox.SphereCaps.Classes.generic_control}
\leanref{BeyondBox/SphereCaps/Main}{24}{BeyondBox.SphereCaps.difference_of_data}

\paragraph{Small caps and the reduction in degree.}
For rational $c=w/b$ in lowest terms, the common value $R^2$ is
rational as soon as the cap is nonempty. For an arbitrary ordered
tuple of sites set $v_i=bx_i-w$, and let $g$ be the content of the
whole tuple. Minimality implies $(b,g)=1$. Thus $bg$ divides every
coordinate difference between blocks. For $r\geq1$, on the chosen
open, comparison with the coordinate maximum yields
\[
 \log(bR/g)-O_Q(1)\leq h(v),\qquad
 h\big((v_i-v_j)_i\big)\leq\log(2r/g).
\]
It follows that $bR\ll_{Q,\xi} r^{2+\xi}g^{-1-\xi}$. If
$bR>C r^{2+\xi}$ for large enough fixed $C$, the whole Cartesian
power therefore lies in the zero set of a fixed homogeneous form.
This includes tuples with all entries equal. On the full complex
product of the given level the pullback of this form is nonzero,
by the nonzero-level deformation and a common rescaling. The
one-block specialization argument of
\leanref{BeyondBox/SphereBands/Tensor}{53}{BeyondBox.SphereBands.complex_tensor_kernel} produces a rational
polynomial of bounded degree vanishing at all sites and nonzero on
the sphere. The curve estimate applies.
\leanref{BeyondBox/SphereCaps/Height}{86}{BeyondBox.SphereCaps.diff_height}
\leanref{BeyondBox/SphereCaps/Small}{55}{BeyondBox.SphereCaps.DifferenceBound.small}

\paragraph{Covering.}
It suffices to count in coordinate cubes. Put $\theta=\xi=\eps/2$.
If $r<1$ or $bR\leq 2C$, elementary box counting and norm comparison
suffice. Otherwise, unless the small-cap estimate already applies,
take $1\leq s\leq r$ with $2Cs^{2+\theta}=bR$. Separate the sites
by a largest absolute gradient coordinate and its sign, giving six
patches. Subdivide the other two coordinates into intervals of width
$s/2$. Two sites in one cell differ by at most $s$ also in the
omitted coordinate. Indeed at each site $x$, the other site $y$
satisfies $\nabla Q(x-c)\cdot(y-x)=-Q(y-x)\leq0$. The two retained
components together cost at most $s$ times the largest absolute
derivative. Use the two supporting inequalities, one at each site.
This gives at most $150(r/s)^2$ cubes of radius $s$.
Summing the curve estimates gives
\[
 O\big((r/s)^2(1+s)^\theta\big)
 = O_{Q,\eps}\big((1+r)^\eps r^2/(bR)\big).
\]
\leanref{BeyondBox/SphereCaps/Cover}{49}{BeyondBox.SphereCaps.Form.cover}
\leanref{BeyondBox/SphereCaps/Rational}{32}{BeyondBox.SphereCaps.small_to_rational}

\paragraph{Irrational centers.}
Choose a $\Q$-linear retraction $f:\R\to\Q$ and an index $j$
with $d=c_j-f(c_j)\ne 0$. For any rational $t$ the map
\[
 L_t(x)=f(x)+(t-f(c_j))f\big((x-f(x))/d\big)
\]
fixes $\Q$ and sends $c_j$ to $t$. In a difference of translated
quadratic equations the constant term cancels. Applying $L_t$
therefore preserves equality of the norms of any two sites after
replacing $c$ by the rational vector $(L_t(c_i))_i$.
By making $t$ large we can put the original sites on a rationally
centered ellipsoid of radius greater than $r^2$. The rational estimate
now gives $O_{Q,\eps}((1+r)^\eps)$.
\leanref{BeyondBox/SphereCaps/Irrational}{95}{BeyondBox.SphereCaps.Form.large_rational}
\leanref{BeyondBox/SphereCaps/Caps}{19}{BeyondBox.SphereCaps.of_rational}

\paragraph{Consequences.}
For $x\equiv a\bmod m$, substituting $x=a+my$ gives center $-a/m$
of denominator $m/u$, where $u=\gcd(m,a_1,a_2,a_3)$. The bound is
$O_{Q,\eps}((1+r/m)^\eps(1+u r^2/(m^2R)))$.
\leanref{BeyondBox/SphereCaps/Residue}{39}{BeyondBox.SphereCaps.residue}

For the origin-centered sphere this gives the estimate in
\href{https://arxiv.org/abs/1105.0018}{Bourgain and Rudnick,
\emph{Restriction of toral eigenfunctions to hypersurfaces and nodal
sets}, Section 2.2}. It supplies the
premise of \href{https://arxiv.org/abs/1611.00571}{Maffucci,
\emph{Nodal intersections for random waves against a segment on the
3-dimensional torus}, Conjecture 1.5 and Theorem 1.6}. The implication
for the normalized variance is passed as an external result for the
chosen variance function.
\leanref{BeyondBox/SphereCaps/Main}{47}{BeyondBox.SphereCaps.round_corollaries}
\leanref{BeyondBox/SphereCaps/Maffucci}{40}{BeyondBox.SphereCaps.random_wave}

\paragraph{Critical-scale obstruction.}
Let $M$ be the product of $j$ distinct primes congruent to one
modulo four and $R=\sqrt{M^2+M}$. Then $0<R-M<1$. Each solution of
$u^2+v^2=M$ gives a distinct point $(u,v,M)$ of squared distance
$M+(R-M)^2<R$ from the north pole. The classical
\href{https://web.maths.unsw.edu.au/~mikeh/webpapers/paper122.pdf}{two-square
formula of Jacobi, recalled in \emph{The number of representations
of a number by various forms}, Section 1} gives $4\cdot2^j$ ordered
signed pairs, since every divisor of $M$ is one modulo four. Its
squarefree specialization is the separate input
\leanref{BeyondBox/SphereCaps/Critical}{26}{BeyondBox.SphereCaps.TwoSquares}. The infinitude of these primes
in Mathlib gives arbitrarily large such counts.
\leanref{BeyondBox/SphereCaps/Critical}{55}{BeyondBox.SphereCaps.critical_prime_product}
\leanref{BeyondBox/SphereCaps/Critical}{77}{BeyondBox.SphereCaps.critical_unbounded}

\subsection*{Spherical bands and projected agreement}

Fix \(d=k+2\), \(k\geq 1\). Write \(Q(x)=\sum_{\ell=1}^d x_\ell^2\)
and \(S_R=\{x\in\R^d:Q(x)=R^2\}\).
For a unit vector \(v\), the band \(B_R(v,a,H)\) consists of the
lattice sites of \(S_R\) for which \(|v\cdot x-a|\le H\).
The conjectural single-band exponent occurs in C.~Zhang and Z.~Zhu,
\href{https://arxiv.org/abs/2606.08650}{\emph{Restriction estimates for
toral eigenfunctions and lattice points in spherical regions}},
Conjecture~2.4, equation~(2.2).

\begin{theorem}
Assume the empty-boundary fixed-pair height inequality, the
three-dimensional geometric data described below and the uniform
curve estimate for the round sphere. For every \(d\ge3\), \(R\ge2\),
\(H\ge0\) and \(\eps>0\),
\[
  \# B_R(v,a,H) \ll_{d,\eps} (1+H)R^{d-3+\eps}.
\]
The constant is uniform in \(v,a\).
\end{theorem}
\leanref{BeyondBox/SphereBands/Main}{35}{BeyondBox.SphereBands.one_band}
\leanref{BeyondBox/SphereBands/Main}{46}{BeyondBox.SphereBands.one_band_of_principal}
\leanref{BeyondBox/SphereBands/UniformBand}{25}{BeyondBox.SphereBands.OneBand.supremum}

\paragraph{What is required of the geometry.}
For each \(t\ge3\) let \(X_t\) consist of projective tuples of \(t\)
vectors of common quadratic value, with one scaling for the entire tuple.
There are \(k\) more projective variables \(w_j\) on the product
\(W=X_t\times(\PP^{d-1})^k\).
The incidence functions in local frames are
\(w_j\cdot(x_i-x_1)\) for \(i\ge2\).
The geometric input concerns a smooth projective resolution
principalizing this ideal. Its boundary for the height inequality
is empty. A compatible presentation supplies actual Weil heights and
a counting model, as in the fixed-pair interface of
\emph{Box congruences and reciprocal moments}.
The more explicit geometric presentation supplies a dominant,
continuous inverse on a fixed principal chart of geometric points.
Use the topology generated by principal rational opens homogeneous
in the tuple block. The inverse image of the complement of a proper
closed subset is nonempty by dominance. By continuity it contains
a nonempty principal open. Its defining form vanishes on the
pullback of the exceptional subset.
\leanref{BeyondBox/SphereBands/PrincipalData}{44}{BeyondBox.SphereBands.PrincipalResolution}
\leanref{BeyondBox/SphereBands/Zariski}{91}{BeyondBox.SphereBands.Dominant.pullback}

The construction of a resolution with these charts and height
representatives is external. We record how their numerical data enter.
At a common level the gradient relations are weights that sum to zero,
with each weight annihilating the gradient in its block. A nonsingular
quadratic form forces every such weight to vanish when at most one
block is zero. At an isotropic block the Euler identity ensures a free
nonzero partial after a nonzero coordinate has been fixed. The
adjunction coefficient is \(-dt+2(t-1)=-(kt+2)\). The zero section
in the blowup of a cone of \(j\) zero blocks has coefficient
\(dj-1-2(j-1)=kj+1\). Pulling back these orders and adding the smooth
Jacobian order gives nonnegative contributions at good finite places.
\leanref{BeyondBox/SphereBands/EqualJac}{56}{BeyondBox.SphereBands.quadric_rank}
\leanref{BeyondBox/SphereBands/Cone}{29}{BeyondBox.SphereBands.regular_blocks}
\leanref{BeyondBox/SphereBands/Cone}{62}{BeyondBox.SphereBands.free_partial}
\leanref{BeyondBox/SphereBands/Cone}{99}{BeyondBox.SphereBands.adjunction}
\leanref{BeyondBox/SphereBands/Cone}{115}{BeyondBox.SphereBands.cone_nonnegative}

The formalization includes an elementary check that two proper
principal opens used here intersect. By rescaling it suffices to use
unit tuples. In each block join the two unit vectors \(x,y\). If
\(v=x-y\) is isotropic, \(x-zv\) stays on the unit sphere. Otherwise
choose a perpendicular unit vector \(u\) and set
\[
 w=(1-z)u+zv,\qquad
 p=Q(w)x-2(x\cdot w)w,\qquad s=Q(w).
\]
Then \(Q(p)=s^2\). At zero the pair is \((x,1)\), and at one it is
\(Q(v)(y,1)\). Multiplying both entries by \(1-z+z/Q(v)\)
normalizes both endpoints. Multiply the numerator in each block by
the product of all other denominators. This is a polynomial path
with a common quadratic value at every parameter. Along it, interpolate
the normal parameters linearly. The restrictions of the two forms
are nonzero at their respective endpoints, so their product is a
nonzero polynomial. A parameter away from its roots supplies the
required evaluation. This proves the principal-open intersection
used in the height comparison for two forms proper at possibly different
points.
\leanref{BeyondBox/SphereBands/Arc}{100}{BeyondBox.SphereBands.Quadric.arc}
\leanref{BeyondBox/SphereBands/Dense}{61}{BeyondBox.SphereBands.Quadric.nonempty_intersection}

\paragraph{Cost of tangency.}
Use analytic frames at a real point with independent normals. In the
orthonormalized coordinates the sphere has equation
\(\sum_{j=1}^k y_j^2+uv=1\), with \(u=z_1+\sqrt{-1}z_2\) and
\(v=z_1-\sqrt{-1}z_2\). At a critical point choose \(y_l\ne0\).
In a regular volume matrix, replace the \(dv\) row by \(dy_l\) and
the \(du\) row by \(du/u\). In the relation for \(2y_l\,dy_l\)
the coefficient of \(dv\) is \(-u\). All other terms repeat rows.
The two replacements therefore multiply the determinant by
\(-1/(2y_l)\), a unit. Next subtract the first site's projected rows
from their copies at every other site. This preserves the determinant
and supplies \(m=k(t-1)\) difference rows.
\leanref{BeyondBox/SphereBands/Critical}{89}{BeyondBox.SphereBands.critical_volume}
\leanref{BeyondBox/SphereBands/Critical}{108}{BeyondBox.SphereBands.differences_det}

For a prime with local equation \(s\) and incidence multiplicity \(e>0\),
each difference pulls back to \(s^e g\). At a general point, multiply
only the column of the normal derivative by \(s\). All entries in
each difference row are then divisible by \(s^e\). This follows by
Leibniz, since every other derivative kills \(s\). An auxiliary
logarithmic row \(d(s^a u)/(s^a u)\), with \(u\) a unit, is regular
after the same column operation. Factoring \(s^e\) from each of
\(m\) rows shows that \(me\le f+1\), where \(f\) is the order before
the column operation. In particular \(f\ge(m-1)e\).
\leanref{BeyondBox/SphereBands/Jacobian}{35}{BeyondBox.SphereBands.LocalFrame.Chart.factor}
\leanref{BeyondBox/SphereBands/Sites}{118}{BeyondBox.SphereBands.LocalFrame.Sites.jacobian}
\leanref{BeyondBox/SphereBands/Jacobian}{78}{BeyondBox.SphereBands.local_discrepancy}

\paragraph{Height comparison.}
Take \(\Delta\) to be an upper bound on the absolute projected
differences divided by \(R|w_j|\). In a chart of the resolution every
generator of incidence factors into a common monomial of orders
\(e_i\) in the local radii \(r_i\), and a continuous residual
generator. The residual generators have no common zero on the compact
part of the chart. Their maximum is bounded above and away from zero,
as is the unit multiplying the discrepancy monomial of orders \(f_i\).
A finite chart cover gives common bounds. Taking logarithms compares
the two local heights with the sums of their orders against the same
nonnegative weights \(-\log r_i\), up to bounded errors.
\leanref{BeyondBox/SphereBands/Uniform}{25}{BeyondBox.SphereBands.maximum_factor}
\leanref{BeyondBox/SphereBands/Uniform}{99}{BeyondBox.SphereBands.Atlas.uniform}
\leanref{BeyondBox/SphereBands/Metrics}{58}{BeyondBox.SphereBands.LocalMetrics.lower}
Consequently \(h_F\ge(m-1)(-\log\Delta)-O(1)\) for the discrepancy
divisor. Write \(h_X\) for the tuple height and \(h_W\) for the
sum of the normal heights. With coefficient dimension \(M\), the
canonical identity is
\[
 h_K=h_F-(kt+2)h_X-Mh_W+O(1).
\]
In primitive coordinates the height of each entry is bounded by
the projective height of its own block. The inverse followed by the
projective embedding has fixed integral polynomial coordinates. Bounds
for finite sums and products, followed by removal of common content,
give \(h_A\le B(h_X+h_W)+O(1)\). Here the input identifies the
ample representative with that projective height up to bounded error.
Choose a positive rational \(\eta\) with \(\eta B<1\). The fixed-pair
inequality at \(\eta\) and the empty boundary give
\[
 (m-1)(-\log\Delta)
 \le (kt+3)h_X+(M+1)h_W+O(1).
\]
This applies to the maximum measured from a distinguished first site.
Taking differences between arbitrary sites costs at most a factor two
inside the logarithm. For arbitrary integral representatives the same
polynomial estimate gives \(h_A\le B(\log R+k\log U)+O(1)\)
when the normal entries have absolute value at most \(U\ge1\).
Using \(h_X\le\log R\) and \(h_W\le k\log U\) yields
\[
  (m-1)(-\log\Delta)
  \le (kt+3)\log R+(M+1)k\log U+O(1).
\]
All constants and the exceptional form now precede the radius.
\leanref{BeyondBox/SphereBands/Primitive}{57}{BeyondBox.SphereBands.Inverse.bound_primitive}
\leanref{BeyondBox/SphereBands/Gap}{65}{BeyondBox.SphereBands.projected_agreement}
\leanref{BeyondBox/SphereBands/Heights}{106}{BeyondBox.SphereBands.height_comparison}

\paragraph{Eliminating moving normals.}
For the linear measurement take \(M=d\). On the compact family of
unit normals of volume at least \(\nu>0\), a common neighbourhood
keeps the normalized volume above \(\nu/2\) and every normal bounded
away from zero. The squared volume is the Gram determinant.
Choose \(0<\delta<1\), then \(t\) so that
\[
 (k(t-1)-1)(1+\delta)>kt+3+2k(M+1).
\]
Let \(D\) be the total degree of the exceptional form. For each normal
\(v_j\) take every choice in
\(\lfloor R^2v_j\rfloor+\{0,\ldots,D\}^{M}\).
The coordinate errors are at most \(D+1\). Hence the new norms are
bounded below by a positive multiple of \(R^2\), and one can take
\(U\ll R^2\). If the original measurements differ by at most
\(2R^{-\delta}\), then \(\Delta\ll R^{-1-\delta}\) works for
every grid point. The height inequality would contradict the strict
choice of \(t\) once \(R\) is sufficiently large. Thus the form
vanishes on every tuple of sites at every grid point.
\leanref{BeyondBox/SphereBands/Normals}{105}{BeyondBox.SphereBands.transverse_margin}
\leanref{BeyondBox/SphereBands/Rounding}{85}{BeyondBox.SphereBands.grid_agreement}
\leanref{BeyondBox/SphereBands/Narrow}{37}{BeyondBox.SphereBands.height_conflict}

Fixing the tuple, the degree in every remaining coordinate is at most
\(D\), so interpolation gives zero at all complex parameter values.
For properness one can also start from a tuple on the zero fibre.
An isotropic block \(x\ne0\) has two coordinates \(p,q\) with
\(x_p^2+x_q^2\ne0\). Indeed if every \(q\ne p\) gave zero for a
fixed nonzero \(x_p\), summing squares would give
\((2-d)x_p^2=0\). The vector with entries \(x_q,-x_p\) in these
positions can be scaled to an orthogonal unit vector \(y\). For
the zero block use a coordinate unit. Simultaneously replacing all
blocks by \(x+zy\) gives common value \(z^2\). A nonzero polynomial
value at \(z=0\) persists at some \(z\ne0\). Homogeneity and common
rescaling now transfer a nonzero evaluation to the desired sphere.
\leanref{BeyondBox/SphereBands/Grid}{50}{BeyondBox.SphereBands.grid_vanish}
\leanref{BeyondBox/SphereBands/Deform}{114}{BeyondBox.SphereBands.nonzero_level}
\leanref{BeyondBox/SphereBands/Proper}{42}{BeyondBox.SphereBands.ProductForm.at_level}

\paragraph{Descent to a single site.}
Hold the successful complex parameters fixed. Replace the sites one
by one while keeping the value nonzero. If some replacement is
impossible, the resulting polynomial in one site has degree at most
\(D\), vanishes at all the integer sites and is nonzero at a geometric
point. To descend its coefficients, expand them in a basis of
\(\C\) over \(\Q\). The finitely many coordinate polynomials still
vanish at rational sites, and some coordinate polynomial has nonzero
evaluation at the indicated geometric point. If every replacement
were possible one would get a nonvanishing tuple of integer sites,
contrary to interpolation. This proves the uniform narrow-band
reduction.
\leanref{BeyondBox/SphereBands/Specialize}{78}{BeyondBox.SphereBands.project_ne}
\leanref{BeyondBox/SphereBands/Tensor}{53}{BeyondBox.SphereBands.complex_tensor_kernel}
\leanref{BeyondBox/SphereBands/Main}{27}{BeyondBox.SphereBands.transverse_support}

\paragraph{Counting.}
For \(d=3\), take \(\delta=\min(\eps/3,1/3)\). The interval
\([a-H,a+H]\) can be covered by at most \(2HR^\delta+1\)
intervals of radius \(R^{-\delta}\). On each piece the auxiliary
curve estimate gives \(O(R^\delta)\), using the rational squared
radius determined by any site. Bounded radii are handled by a finite
cube. For \(d>3\) freeze a coordinate with \(v_i^2\le1/2\). The
remaining normal has length at least \(1/2\), and there are at most
\(3R\) choices for the frozen coordinate. The lower-dimensional
estimate is uniform for radius at most \(R\), including the degenerate
slice. Induction gives the stated exponent.
\leanref{BeyondBox/SphereBands/Count}{71}{BeyondBox.SphereBands.full_measurement}
\leanref{BeyondBox/SphereBands/Slices}{107}{BeyondBox.SphereBands.OneBand.succ}

On the sphere, \(|x-Rv|^2=2R(R-v\cdot x)\), so the cap estimate
proposed by J.~Bourgain and Z.~Rudnick,
\href{https://arxiv.org/abs/1105.0018}{\emph{Restriction of toral
eigenfunctions to hypersurfaces and nodal sets}}, Section~2.2,
follows with half-width \(r^2/(2R)\). In dimension four, assuming the corresponding
geometric presentation with two normals, the two-band subdivision gives at most \((2R^\delta+1)^2\) pieces for unit
half-width. Each has a proper bounded-degree equation on the sphere.
To bound the dimension, use the same reflection paths as above with
the common denominator retained. The endpoints have denominator one.
Clear denominators of any two polynomial evaluations nonzero at the
two endpoints, then avoid their roots and the poles. This gives
simultaneous nonvanishing on the affine sphere, proving that its
complex vanishing ideal is prime. First quotient the four-variable
polynomial ring by the vanishing ideal of the sphere, which contains
the nonzero sphere equation. Then pass to the coordinate ring of the
section, killing a nonzero element of the domain just obtained. Each
quotient drops Krull dimension by at least one, so the resulting
dimension is at most two. A uniform count inside such surface
sections remains open in this argument.
\leanref{BeyondBox/SphereBands/BandSet}{64}{BeyondBox.SphereBands.OneBand.cap_bound}
\leanref{BeyondBox/SphereBands/Level}{92}{BeyondBox.SphereBands.Quadric.level_prime}
\leanref{BeyondBox/SphereBands/Section}{72}{BeyondBox.SphereBands.section_dimension}
\leanref{BeyondBox/SphereBands/TwoBands}{49}{BeyondBox.SphereBands.two_band_cover}

The need to keep the narrow bands can already be seen in a linear
section. The \(N^3\) integer triples in \([N,2N)^3\) have at most
\(12N^2+1\) squared norms. For some \(N\le R\le4N\) at least \(N/13\)
lie on the sphere of radius \(R\). Appending a zero coordinate gives
at least \(R/52\) points on a proper linear section in dimension four.
\leanref{BeyondBox/SphereBands/Surface}{84}{BeyondBox.SphereBands.large_surface}

Over \(\C\) the same section contains the nonconstant path
\((0,R,T,\sqrt{-1}\,T)\). Yet no polynomial path fills it densely.
Projecting the section onto its last two coordinates is surjective
by taking a square root in the remaining free coordinate. The last
two components of any polynomial path are algebraically dependent
since \(\C[T]\) has transcendence degree one. Their relation cuts
out a proper subset of the section.
\leanref{BeyondBox/SphereBands/Path}{66}{BeyondBox.SphereBands.section_has_path}
\leanref{BeyondBox/SphereBands/Path}{49}{BeyondBox.SphereBands.section_path_obstruction}

\subsection*{Polynomial bands on the two-sphere}

For degree $b\ge 1$ put $M=\binom{b+2}{2}$. The multiplicities in
an unordered selection of $b$ elements of a three-element set index
all the ternary monomials of degree $b$. Write $P_c$ for their linear
combination with coefficient vector $c\in\R^M$ and $\Pi_x v =
v-(x\cdot v)x$ at a unit vector $x$. On the sphere the critical
equation is $\Pi_x\nabla P_c(x)=0$. With
$\lambda=x\cdot\nabla P_c(x)$ the Hessian at such a point acts on the
tangent plane by
\[
 u\longmapsto \Pi_x\bigl((\nabla^2P_c(x)-\lambda I)u\bigr).
\]
Indeed, for a spherical path with velocity $u$ and acceleration $a$,
differentiating $x\cdot x=1$ twice gives
$x\cdot a=-u\cdot u$. The second derivative along the path is then
the quadratic form of the displayed operator.
\leanref{BeyondBox/SphereRestriction/Kernel}{155}{BeyondBox.SphereRestriction.surface_second_deriv}

The failure of the Morse condition is witnessed by a pair of unit
vectors $x,u$ satisfying the critical equation, $x\cdot u=0$ and the
vanishing of the displayed vector. These are closed conditions and
the pair ranges over a compact space. The Morse locus is therefore
open. It excludes the zero form and is stable under nonzero scaling.
A compact family $S$ in this locus has a compact thickening $T$
inside the locus. For a sufficiently small $\eta>0$, every sup-norm
perturbation of a point of $S$ by at most $\eta$ lies in $T$ and
has some coordinate of magnitude at least $\eta$. Otherwise the zero
form would lie in the same thickening.
\leanref{BeyondBox/SphereRestriction/Openness}{102}{BeyondBox.SphereRestriction.morse_margin}

At a regular site some minor $x_i\,\partial_jP_c-x_j\,\partial_iP_c$
is nonzero. If all vanished, multiplication by $x_i$ and summation
over $i$ would force $\nabla P_c=(x\cdot\nabla P_c)x$. Replace ambient
coordinates $i,j$ by $P_w$ and the sphere equation while keeping the
last coordinate and all parameters. The differential has zero kernel
by the minor condition, so it gives local holomorphic coordinates.
\leanref{BeyondBox/SphereRestriction/Regular}{98}{BeyondBox.SphereRestriction.regular_chart}

\begin{lemma}
Near a real Morse critical point the critical site and its radial
multiplier can be continued holomorphically in the coefficients.
\end{lemma}
\begin{proof}
Over $\C$ consider the map
\[
 (x,\lambda,w)\longmapsto
 (\nabla P_w(x)-\lambda x,\, x\cdot x-1,\, w)
\]
with the bilinear dot product. A vector in the kernel of its differential
has zero coefficient component. Its remaining components $u,r$ satisfy
$x\cdot u=0$ and $(\nabla^2P_c(x)-\lambda I)u=rx$.
Over the reals projection to the tangent plane gives $u=0$ by the
Morse hypothesis, and then $r=0$. The complex case follows by taking
real and imaginary parts at the real base point. The analytic inverse
function theorem applied to $(0,0,w)$ gives the branch.
\leanref{BeyondBox/SphereRestriction/Branch}{89}{BeyondBox.SphereRestriction.Morse.critical_branch}
\end{proof}

\begin{lemma}
After translation to a critical section, suppose the local holomorphic
Taylor expansion of the measured value is
\[
 p=h(w)+aX^2+2b'XY+c'Y^2,
 \qquad (b')^2-ac'\ne 0
\]
at the base point, where the three quadratic coefficients can depend
on $X,Y,w$. There are holomorphic coordinates $u,v,w$ with $p=h(w)+uv$.
\end{lemma}
\begin{proof}
A constant shear $Y\mapsto Y+kX$ makes $a$ nonzero at the base point.
One of $k=0,1,-1$ works, since otherwise all three coefficients would
vanish there. The discriminant $D=(b')^2-ac'$ is unchanged. Choose
a square root $r_0$ of its base value $D_0$, and set
$r=r_0\exp(\tfrac12\log(D/D_0))$ on a neighbourhood where the logarithm
is analytic. Then
\[
 u=aX+(b'+r)Y,\qquad v=X+\frac{b'-r}{a}Y
\]
have the required product. Their Jacobian determinant at the critical
section is $-2r_0$, since derivatives of the coefficients multiply a
vanishing coordinate. The analytic inverse function theorem applies
with the parameters fixed.
\leanref{BeyondBox/SphereRestriction/Coordinates}{184}{BeyondBox.SphereRestriction.product_coordinates}
\end{proof}

To construct the Taylor expansion used in this argument, let $q(w)$
be the critical branch and take an index $k$ with $q_k\ne0$ at the
base point. Write $i,j$ for the two other indices. Set
$y_i=q_i+X$ and $y_j=q_j+Y$, solving for $y_k$ by the holomorphic
square root of $1-y_i^2-y_j^2$ that agrees with $q_k$ at the base
point. Then
\[
 y_k-q_k=
 -\frac{(2q_i+X)X+(2q_j+Y)Y}{y_k+q_k}.
\]
This writes $d=y-q=Xu+Yv$ with $u,v$ holomorphic and with base
values forming a tangent basis. The inverse projects to the two
free coordinates and subtracts $q_i,q_j$. On the nearby sphere the
last coordinate is forced since $y_k+q_k$ stays nonzero.
\leanref{BeyondBox/SphereRestriction/Graph}{69}{BeyondBox.SphereRestriction.sphere_graph}
\leanref{BeyondBox/SphereRestriction/Graph}{157}{BeyondBox.SphereRestriction.sphere_chart}

There is an exact expansion
\[
 P_w(y)=P_w(q)+\nabla P_w(q)\cdot d+d^{\mathsf T}H d
\]
with $H$ analytic and $H+H^{\mathsf T}$ equal at the base point to
the ambient Hessian. To see this, add polynomial terms linearly.
For multiplication of a term $p$ by the coordinate $y_k$, replace
its previous remainder matrix $H_p$ by
$y_kH_p+\nabla p(q)e_k^{\mathsf T}$. This proves both identities
by polynomial induction. As $2q\cdot d=-d\cdot d$ and
$\nabla P_w(q)=\lambda q$, the exact difference is
\[
 2(P_w(y)-P_w(q))=d^{\mathsf T}(H+H^{\mathsf T}-\lambda I)d.
\]
The matrix on the right at the base point is nonsingular on the
tangent plane. Indeed, if a tangent vector were sent perpendicular to
both $u$ and $v$, it would solve the homogeneous linearized critical
system for some radial multiplier. The kernel argument above rules
this out. Substituting $d=Xu+Yv$ gives the binary quadratic expression
with nonzero discriminant. This constructs the required product chart.
\leanref{BeyondBox/SphereRestriction/Taylor}{132}{BeyondBox.SphereRestriction.TaylorMatrix.family}
\leanref{BeyondBox/SphereRestriction/Projected}{84}{BeyondBox.SphereRestriction.Morse.binary_discriminant}
\leanref{BeyondBox/SphereRestriction/NormalForm}{54}{BeyondBox.SphereRestriction.Morse.normal_form}

\begin{lemma}
In a regular chart of the resolution with $t$ sites and the product
normal forms above, a prime with positive incidence order $e$ and
Jacobian order $f$ satisfies $(t-2)e\le f$.
\end{lemma}
\begin{proof}
The incidence generators $P_w(x_i)-P_w(x_1)$ have bidegree $(b,1)$.
Multiplying every site by a local unit $r$ and all coefficients by a
local unit $v$ scales each generator by the common unit $vr^b$,
preserving divisibility by powers of the local equation.
\leanref{BeyondBox/SphereRestriction/Sections}{50}{BeyondBox.SphereRestriction.pair_scale}
\leanref{BeyondBox/SphereRestriction/Incidence}{46}{BeyondBox.SphereRestriction.LocalIncidence.principal}

Choose the two rows at each critical site to be $dv_i,du_i$ and the
regular rows at each other site to start with $dp_i$. Parameter rows
are retained throughout. At the critical sites substitute
\[
 dp_i=u_i\,dv_i+v_i\,du_i+dh_i .
\]
The last summand is a linear combination of the parameter rows.
Simultaneous substitution thus multiplies the determinant by the
product of the $u_i$ over the critical sites. No $u_i$ can vanish
identically, for then its differential would be a zero row of the
regular Jacobian. In the local discrete valuation ring each is thus
a power of a uniformizer times a unit. Replacing $du_i$ by
$du_i/u_i$ cancels this product in the fraction field. Finally subtract
the first measurement row from every other measurement row. These
operations preserve the original determinant, and the new matrix has
$t-1$ differential rows of functions divisible by the $e$th power of
the local equation $s$. Every remaining row is regular or logarithmic.
In the logarithmic frame only the column normal to $s=0$ can have a pole.
Multiplication of this one column by $s$ leaves a regular matrix whose
$t-1$ special rows are divisible by $s^e$. Hence $f+1\ge(t-1)e$,
as required. The offsets $h_i$ need not be different.
\leanref{BeyondBox/SphereRestriction/Discrepancy}{95}{BeyondBox.SphereRestriction.MorseFrame.chart}
\leanref{BeyondBox/SphereRestriction/Discrepancy}{107}{BeyondBox.SphereRestriction.MorseFrame.discrepancy}
\end{proof}

\begin{theorem}
Assume the empty-boundary height input, the uniform sphere-curve
estimate, and the fixed geometric resolution presentations for compact
Morse coefficient families. For every $\eps>0$ and compact Morse
family $S$ of ternary forms of degree $b\ge1$,
\[
 \#\{n\in\Z^3: |n|=R,\ |P_c(n)-a|\le HR^{b-1}\}
 \ll_{S,b,\eps}(1+H)R^\eps
\]
uniformly for $c\in S$, $a\in\R$, $H\ge0$, $R\ge2$.
\end{theorem}
\begin{proof}
Use the linear measurements with entries $n^\alpha/R^{b-1}$
for $|\alpha|=b$. Their magnitudes on the radius-$R$ sphere are
at most $R$. The principal open where one selected difference
is nonzero is nonempty. Use the two first coordinate axes for the
selected sites and take $P_w=x_1^b$. Intersecting this open with the
fixed chart makes the actual gap
\[
 \Delta_b=\max_i \frac{|P_w(x_i)-P_w(x_1)|}{\lVert w\rVert R^b}
\]
positive. This agrees with the gap of the normalized measurements,
as a common factor $R^{b-1}$ cancels.
\leanref{BeyondBox/SphereRestriction/Sections}{72}{BeyondBox.SphereRestriction.pairSection}
\leanref{BeyondBox/SphereRestriction/PolynomialGap}{68}{BeyondBox.SphereRestriction.polynomial_agreement}

The compact margin above permits the coefficient grids
of C06. The fixed resolution comparison for $k=1$ has coefficient
$t-2$ on the logarithmic gap and height costs $t+3$ and $M+1$.
For $0<\delta<1$ choose
$(t-2)(1+\delta)>t+3+2(M+1)$. The uniform narrow-band reduction,
curve estimate and covering argument of the preceding section now
apply to this measurement. Dividing the stated window and its centre
by $R^{b-1}$ gives exactly the normalized band.
\leanref{BeyondBox/SphereRestriction/Polynomial}{64}{BeyondBox.SphereRestriction.bounded_monomialMap}
\leanref{BeyondBox/SphereRestriction/Main}{28}{BeyondBox.SphereRestriction.polynomial_band}
\end{proof}

The fixed geometric presentations remain explicit hypotheses.
They include the construction of the resolution, the compatibility
of its local charts with the principalized incidence ideal, and the
height and metric data needed by the common comparison theorem.
The formal local computations give the analytic and determinant
steps independently of that global construction.

\subsection*{From one band to restrictions}

We give an alternative proof of the restriction assertions of C06 using
a first derivative and exact integer orthogonality. Write
$e(t)=\exp(2\pi i t)$. For a finite subset $A$ of the lattice sphere
of radius $R$ let
\[
 U(y)=\sum_{n\in A} c_n e(n\cdot y),\qquad E=\sum_{n\in A}|c_n|^2 .
\]
The normalized Haar $L^2$ norm of $U$ on the torus is $\sqrt E$ by
orthogonality. The formal proof identifies $U$ with its continuous
representative on the product of unit circles and uses the corresponding
orthonormal family in Mathlib.
\leanref{BeyondBox/SphereRestriction/Restriction}{158}{BeyondBox.SphereRestriction.haarNorm_sq}

\begin{lemma}
Suppose $\phi_n$ are real $C^1$ phases on $[0,1]$ and $k_n$ are
integers with $|\phi_n'-k_n|\le D$. Suppose also that every integer
is used at most $B$ times. Then
\[
 \int_0^1\left|\sum_{n\in A} c_n e(\phi_n(t))\right|^2dt
 \le 2\bigl(1+(2\pi D)^2\bigr) B E .
\]
\end{lemma}
\begin{proof}
Let $F(t,s)=\sum_n c_n e(\phi_n(s)-k_ns)e(k_nt)$.
Grouping equal frequencies and applying Cauchy--Schwarz on each
group bounds $\int_0^1 |F(t,s)|^2dt$ by $BE$ for every $s$.
Applying the same calculation to $\partial_s F$ gives
$(2\pi D)^2BE$. The fundamental theorem of calculus and
Cauchy--Schwarz give the pointwise bound
\[
 |F(t,t)|^2\le 2|F(t,0)|^2+2\int_0^1|\partial_sF(t,s)|^2ds .
\]
Integration in $t$ and Fubini's theorem finish the proof.
\leanref{BeyondBox/SphereRestriction/Orthogonality}{97}{BeyondBox.SphereRestriction.series_energy}
\leanref{BeyondBox/SphereRestriction/Trace}{68}{BeyondBox.SphereRestriction.trace_estimate}
\leanref{BeyondBox/SphereRestriction/Modulation}{59}{BeyondBox.SphereRestriction.packet_energy}
\end{proof}

\begin{corollary}
Assume every band of half-width $H\ge0$ in a unit normal direction
contains at most $B_0(1+H)$ points of $A$. Let $\gamma$ be a lift of a
unit-speed arc of length $T>0$ whose velocity coordinates have Lipschitz
constant at most $K$. For an integer $N\ge1$ put $L=T/N$.
If $RL^2\le 1$ or $K=0$, then
\[
 \int_0^T |U(\gamma(s))|^2ds
 \le 2\bigl(1+(2\pi(1+dK))^2\bigr)(T+N) B_0 E .
\]
\end{corollary}
\begin{proof}
On a subinterval starting at $a$ use $\phi_n(t)=n\cdot\gamma(a+Lt)$
and $k_n=\lfloor L n\cdot\gamma'(a)\rfloor$. Since $|n_j|\le R$,
\[
 |\phi_n'(t)-k_n|\le 1+dKRL^2\le 1+dK .
\]
The frequencies rounding to $k$ lie in the band with centre $k/L$
and half-width $1/L$ in the direction $\gamma'(a)$. Apply the lemma
with $B=B_0(1+1/L)$ and rescale the interval. The factor of $L$
from rescaling gives $L+1$ per subinterval, hence $T+N$ in total.
\leanref{BeyondBox/SphereRestriction/Local}{90}{BeyondBox.SphereRestriction.UnitPath.local_energy}
\leanref{BeyondBox/SphereRestriction/Partition}{26}{BeyondBox.SphereRestriction.UnitPath.partition_energy}
\end{proof}

For a unit segment take $K=0$ and $N=1$. For an arclength arc of
class $C^2$ take $N=\lceil T\sqrt R\rceil$. Compactness and the
mean value theorem give a common $K$, and $T+N\le (2T+1)\sqrt R$
for $R\ge 2$. Applying the one-band bound at exponent $2\eps$ yields
\[
 \|U\|_{L^2(\mathrm{segment})}
 \ll_{d,\eps}R^{(d-3)/2+\eps}\|U\|_2,\qquad
 \|U\|_{L^2(\gamma)}
 \ll_{\gamma,\eps}R^{1/4+\eps}\|U\|_2\quad(d=3).
\]
\leanref{BeyondBox/SphereRestriction/Restriction}{170}{BeyondBox.SphereRestriction.torus_segment}
\leanref{BeyondBox/SphereRestriction/Restriction}{180}{BeyondBox.SphereRestriction.torus_curve}

For a general compact parametrization, let $\sigma>0$ be its speed,
of class $C^1$ near the measured interval. A smooth cutoff extends
$\sigma$ positively by interpolating with the constant one outside
a smaller neighbourhood. The map $\tau(t)=\int_0^t \sigma(s)\,ds$
is strictly increasing with a $C^2$ inverse on its image. Composing
each local lift with the inverse gives speed one. Change of variables
identifies the integral with density $\sigma(t)$ with the integral
in arclength. No global torus lift is required. A local lift can be
extended with a smooth cutoff on a smaller neighbourhood, and a finite
subdivision subordinate to these neighbourhoods lets us sum the
squared bounds above. This subdivision depends only on the curve.
\leanref{BeyondBox/SphereRestriction/Arcs}{76}{BeyondBox.SphereRestriction.ArclengthArc.partition}
\leanref{BeyondBox/SphereRestriction/Reparam}{35}{BeyondBox.SphereRestriction.RegularArc.arclength}
\leanref{BeyondBox/SphereRestriction/Reparam}{83}{BeyondBox.SphereRestriction.torus_regular}

For context see X. Huang and C. Zhang,
\href{https://arxiv.org/abs/1902.09019}{\emph{Restriction of toral
eigenfunctions to totally geodesic submanifolds}}, Conjecture 2,
and C. Zhang and Z. Zhu,
\href{https://arxiv.org/abs/2606.08650}{\emph{Restriction estimates
for toral eigenfunctions and lattice points in spherical regions}},
Theorem 2.5 on flat restrictions and band counts.
The three-dimensional smooth-curve conjecture would require exponent
$\eps$, beyond the estimate here.

\section{How much of a factorization can be kept?}

\subsection{A localized Titchmarsh theorem}

Let $k\ge1$ and the nonzero integer $s$ be fixed. Take integers
$q\in[Q,2Q)$, $Q\ge1$, set $X=Q\prod_i M_i$, $L=\log X$, and assume
\[
 0<\alpha_i\le1/2,\qquad \log M_i\ge L^{\alpha_i},\qquad
 I_i\subset[M_i,2M_i],\qquad H_i=|I_i|\ge M_i L^{-D}
\]
with fixed $D$. Use real lengths and write $V=\prod_i H_i$,
$S=\sum_i\alpha_i$, $\mathcal I=\prod_i I_i$. The external analytic
input to \src{Localised_Titchmarsh} is the marked prime product
estimate attributed there to Hughes, \emph{Two-point Chowla and
multiplicative functions at shifted primes}, Theorems 12 and 36.
The argument also develops ideas attributed to Pouly for one quotient
and for balanced boxes. The conclusion below is relative to that
analytic estimate and uses neither (V) nor GRH.

\begin{theorem}[Labelled factors]\label{an:titch}
With this input, for rectangular $\mathcal J$ and integer tuples,
\[
 \sum_q\sup_{\mathcal J\subseteq\mathcal I}
 \left|\sum_{\mathbf a\in\mathcal J}\Lambda(q\textstyle\prod_i a_i+s)
         -\anS(q)\operatorname{vol}(\mathcal J)\right|
       \ll QV L^{-S+\eps},
\]
where $\anS(q)=0$ for $(q,s)>1$ and otherwise
\[
 \anS(q)=
 \prod_{p\mid q}\frac p{p-1}
 \prod_{p\mid s}(1-1/p)^{k-1}
 \prod_{p\nmid qs}\frac{1-p^{-1}(1-1/p)^{k-1}}{1-1/p}.
\]
One can replace $\Lambda$ by the logarithmically weighted prime indicator.
\end{theorem}

For $p\nmid qs$ precisely $(p-1)^{k-1}$ tuples modulo $p$ give
a zero, since every coordinate is a unit and the last one is forced.
For $p\mid s$, $p\nmid q$ all coordinates must be units to avoid a
zero. For $p\mid q$, $p\nmid s$ there is no zero. Dividing each
surviving proportion by $1-1/p$ gives the displayed product.
For $Q=1$, $k=3$, $s=1$, $I_i=(Y,2Y]$ this gives
$\anS(1)Y^3+O(Y^3(\log Y)^{-3/2+\eps})$ by choosing
$\alpha_i=1/2$. The supremum allows boxes depending on $q$,
but the error is relative to the outer volume.

\paragraph{A stronger observation.}
For $n=q\prod_i a_i$ compare the measure with mass $\Lambda(n+s)$
to that with mass
\[
 W(n)=\mathbf 1_{(n,s)=1}
 \prod_{p\mid ns}\frac p{p-1}\prod_{p\nmid ns}
                       \left(1-\frac1{(p-1)^2}\right).
\]
Choose $0\le\rho<\min_i\alpha_i$ and sufficiently small $\eta>0$.
Keep bands $2^j<\log p\le2^{j+1}$ wholly within
$(L^{\rho+\eta},L^{\alpha_i-2\eta}]$ for coordinate $i$,
split by $j\bmod4$. Let $J_{ir}$ count the bands in each list.
Search the lists in fixed order until one has $K$ occupied bands,
for a sufficiently large fixed $K$. In the first $K$ of those bands
suppress one uniformly chosen distinct prime divisor each, removing
one copy. Retain the band labels, the quotient, all other coordinates,
$q$ and a fine interval label for the changed coordinate.
On failure reveal everything.

Provided some $q$ is coprime to $s$, the manuscript obtains total
variation distance between the normalized records
\[
 (1+O(L^{-\eta/4}))\,
 \prod_{i,r}\left(2^{-J_{ir}}\sum_{d=0}^{K-1}\binom{J_{ir}}d\right).
\]
This leading term is specific to what the record reveals. Matching
common mass changes at most one coordinate on success, by replacing
$K$ primes in the same bands. With an appropriate partition its
relative change is $O(L^{-D'})$ for any prescribed fixed $D'>0$.
All the Liouville signs $(-1)^{\Omega(a_i)}$ survive because exactly
$K$ prime factors have been removed on each side.

The resulting joint law includes every valuation at $p\le\exp(L^\rho)$.
Start with independent geometric exponents of masses $(1-1/p)p^{-e}$
in the $k$ coordinates, tilt each prime's vector by the local factor
of $W$, and normalize. Distinct primes remain independent in this
model. The signs have the independent uniform law, independent of
these valuations. The summed absolute error over atoms, with the
same outer sum and subbox supremum as in Theorem~\ref{an:titch},
is $O(QV L^{-S+k\rho+\eps})$. Rare atoms need not have small
relative error. This distinction matters for a future version that
prescribes several large prime factors individually.

\subsection{Exceptional tuples and local model in the Titchmarsh comparison}

Write \(H\) for the mass before imposing a finite set \(P\) of sieve tests.
Let \(A_T\) be the subset of a finite sample \(A\) failing every test in
\(T\subseteq P\), and let \(A^*\) pass all tests.  For arbitrary
\(0\leq r_p\leq1\) put
\[
 D_j(A,P,H)=\sum_{\substack{T\subseteq P\\ |T|\le j}}
 \left|\#A_T-H\prod_{p\in T}r_p\right|.
\]
\begin{lemma}
For every \(H\geq0\) and every integer \(j\geq0\),
\[
 \left|\#A^*-H\prod_{p\in P}(1-r_p)\right|
 \le D_j(A,P,H)+H\frac{(\sum_{p\in P}r_p)^j}{j!}.
\]
\end{lemma}
\begin{proof}
At order zero use \(0\leq\#A^*\leq\#A\) and the term indexed by
the empty set. When the order is \(j+1\), split off one test of density
\(x\). Subtract the survivor count among the elements failing this
test from that among all elements, with only the remaining tests
imposed. Apply induction on the number of tests with orders \(j+1\)
and \(j\) and masses \(H\) and \(Hx\), respectively. The two error
sums partition \(D_{j+1}\). Writing \(y\) for the sum of the remaining
densities gives
\[
 \frac{y^{j+1}}{(j+1)!}+x\frac{y^j}{j!}
 \leq\frac{(x+y)^{j+1}}{(j+1)!}.
\]
This proves the claim also when \(x=0\).
\leanref{BeyondBox/SiftTuples/Brun}{87}{BeyondBox.SiftTuples.brun}
\end{proof}

On \([a,b)\cap\N\), let \(R_p\subseteq\Z/p\Z\) be the bad residues,
\(r_p=\#R_p/p\), and \(\#R_p\leq c\). The Chinese remainder
bijection gives \(\prod_{p\in T}\#R_p\) classes for an intersection.
A single class has rounding error at most one at each endpoint.
Hence
\[
 D_j\leq 2\sum_{m=0}^j \binom{\#P}m c^m
 \leq 2(1+c\#P)^j.
\]
For the largest variable \(v\), exclude zero at forbidden band
primes \(B\) and the root of \(dv+s\) at active primes \(U\) coprime
to \(ds\). The root is nonzero. Consequently \(c=2\) suffices even
on the intersection and the surviving density is at most
\(\Delta(B)\Delta(U)\), where
\(\Delta(T)=\prod_{p\in T}(1-1/p)\). This follows from the local
inequality \(1-2/p\leq(1-1/p)^2\).

\leanref{BeyondBox/SiftTuples/Sieve}{71}{BeyondBox.SiftTuples.interval_brun}
For \(d|s|<2^r\) there are fewer than \(r\) exceptional primes
dividing \(ds\) above \(c\geq 2r\), so the sum of their reciprocals
is at most \(1/2\). When the extra sieve uses all primes up to
\(z\geq c\) except those dividing \(ds\), this gives
\[
 \Delta(U)\leq 2\frac{\Delta(\{p\leq z\})}{\Delta(\{p\leq c\})}
 \ll \frac{\log c}{\log z}.
\]
With \(r,c\) of order \(L\) and \(\log z=L/(\log L)^2\), this
pays for the logarithmic weight up to powers of \(\log L\).
Here and for the bands one can use
\href{https://doi.org/10.1215/ijm/1255631807}{J.~B.~Rosser and
L.~Schoenfeld, \emph{Approximate formulas for some functions of
prime numbers} (1962), Theorems 7 and 8}.

For a single coordinate take \(n\in(a,b]\cap\N\) and let
\(d=\prod_{p\in P}p^{e_p}\). Fix one Liouville sign and sieve
among multiples of \(d\) of that sign. The bad tests are \(dp\mid n\)
for \(p\in P\). Thus their intersection over \(T\) is the single
divisibility condition \(m\mid n\), \(m=d\prod_{p\in T}p\), and
passing every test specifies the valuations exactly.
If
\[
 \left|\sum_{1\leq k\leq y}\lambda(k)\right|\leq\delta y
 \qquad(y\geq t),
\]
the count for this intersection differs from \((b-a)/(2m)\)
by at most \(1+\delta b/m\) provided \(mt\leq a\). Indeed the
signed sum up to either endpoint \(z\) is
\(\lambda(m)\sum_{k\leq z/m}\lambda(k)\), by complete
multiplicativity. Combine this with the ordinary floor count.
A published source for the summatory input is
\href{https://arxiv.org/pdf/1108.1524#page=5}{P.~Humphries,
\emph{The distribution of weighted sums of the Liouville function
and P\'olya's conjecture}, Theorem 2.1 with exponent zero}.

Write \(Y\) for a bound on \(p\in P\), assume \(DtY^j\leq a\),
and set \(M=\sum_{p\in P}1/p\). The preceding sieve bounds each
joint atom of smooth part \(d\leq D\) and one sign by the main
term \((b-a)\Delta(P)/(2d)\) with absolute error at most \(E/d\),
where
\[
 E=D(1+\#P)^j+\delta b\prod_{p\in P}(1+1/p)
       +\frac{b-a}2\,\frac{M^j}{j!}.
\]
The argument takes the difference of the two summatory values on
the short intersections only. There is no unsieved sum over the
large divisors of the product of primes.

\leanref{BeyondBox/SiftTuples/Atom}{82}{BeyondBox.SiftTuples.atom_bound}
To compare all the atoms at once, cap each geometric variable at
\(C\geq b\) with \(2^C>D\). At the cap the atom has the probability
of the entire tail. No tested integer reaches the cap since
\(v_p(n)<n\), and the geometric probability of a vector with
\(d\leq D\) is exactly \(\Delta(P)/d\). Choose \(\sigma>0\)
such that \(p^\sigma\leq3/2\) for \(p\in P\). The capped geometric
law satisfies
\[
 \mathbb{E}(d^\sigma)
 \leq \prod_{p\in P}(1-p^{\sigma-1})^{-1}
 \leq \exp(6M).
\]
Indeed \(r=1/p\leq1/2\) and \(t=p^\sigma\leq3/2\) give
\((1-rt)^{-1}\leq1+6r\leq\exp(6r)\). By Markov's inequality
the model tail has mass at most \(\exp(6M)D^{-\sigma}\).
The restriction \(p^\sigma\leq3/2\) can be satisfied by
\(\sigma=\log(3/2)/\log Y\).

For nonnegative measures of equal total mass the absolute
discrepancy on a complementary set is at most the discrepancy
on the core plus twice the reference tail mass. Thus the entire
one-coordinate norm with the sign is at most
\[
 2\left(\frac{2E}{\Delta(P)}
             +(b-a)\exp(6M)D^{-\sigma}\right).
\]
This argument avoids a separate estimate on the integer tail.
More explicitly, the coordinate norm is at most \(12H L^{-A}\) if
\begin{align*}
 \log D+j\log(1+\#P)+2M+A\log L&\leq\log H,\\
 \log\delta+\log b+3M+A\log L&\leq\log H,\\
 4M+A\log L&\leq j\log 2,\\
 6M+A\log L&\leq \sigma\log D.
\end{align*}
Use \(\Delta(P)^{-1}\leq e^{2M}\),
\(\prod(1+1/p)\leq e^M\) and \(M^j/j!\leq e^{2M}2^{-j}\).

\leanref{BeyondBox/SiftTuples/Budget}{43}{BeyondBox.SiftTuples.comparison_saving}
For example, let \(m\) denote the logarithm of the ambient
scale and \(u=\log Y\), with \(1\leq u\leq L\) and
\(uL^\eta\leq m\). Take
\(D=\lceil e^{m/3}\rceil\), \(t=\lceil e^{m/8}\rceil\),
\(j=\lceil(A+8)\log L/\log 2\rceil\), and
\(\delta=L^{-(A+6+F)}\), where \(F\) is fixed with
\(\log b\leq\log H+F\log L\) and
\(m\leq\log H+F\log L\). Assume also \(m-1\leq\log a\).
The lower Mertens product bound gives
\(M\leq 2\log L\) for sufficiently large \(L\). Then
\(ju\leq m/12\) and \(\sigma\log D\gg L^\eta\), so the
four inequalities and the quotient condition all hold.
\leanref{BeyondBox/SiftTuples/Schedule}{98}{BeyondBox.SiftTuples.coordinate_eventually}

For the joint law, switch one marginal at a time. Each change
in the norm is at most the marginal error times the product of
upper bounds for the other masses. Under the reference law,
transpose the exponents on the common range into prime columns,
keeping all other exponents and all signs as independent factors.
There are no missing boundary factors at this step because each
capped law is a probability measure. At a prime \(p\) not dividing
\(qs\), the entire column is zero with probability
\(u=(1-1/p)^k\). Its mean weight is
\[
 u\left(1-\frac1{(p-1)^2}\right)+(1-u)\frac p{p-1}
 =\frac{1-(1-1/p)^{k-1}/p}{1-1/p}.
\]
At \(p\mid s\) only the all-zero column survives and
at \(p\mid q\) the factor is constant, assuming \((q,s)=1\).
Dividing each column by its own mean therefore gives exactly the
specified local tilt. The normalised change on a regular prime
is bounded in the sum of absolute discrepancies by
\[
 2\left(\frac p{p-1}-1+\frac1{(p-1)^2}\right)(1-u)
 \leq \frac{8k}{p^2}.
\]
To see the first inequality, compare both weights to the
all-zero weight times the unweighted law, using that the mean
weight is at least one. Summing over \(p>w\) costs at most
\(8k/w\). Any finite projection can only decrease the discrepancy.

\leanref{BeyondBox/SiftTuples/Tilt}{74}{BeyondBox.SiftTuples.regular_tilt_error}
Truncate both products at \(w\geq |s|\).
For \(N,q<2^r\) there are at most \(r\) exceptional prime divisors
above \(w\), each with local deviation from one at most \(2/p\).
Other deviations are bounded by \(B/p^2\), with \(B=4\) for
the weight and \(B=2k\) for the series. The sum of deviations is
at most \(u=(2r+B)/w\). For \(u\leq1/2\) the tail product
differs from one by at most \(2u\). Both truncated products are
bounded above by \(\prod_{p\leq w}(1-1/p)^{-1}\).
Taking \(w\) a sufficiently large fixed power of \(L\) absorbs
these losses into the target absolute logarithmic error.
When a prime divides both \(q\) and \(s\) the corresponding
weight vanishes and the series is defined to be zero.

\leanref{BeyondBox/SiftTuples/LogModel}{79}{BeyondBox.SiftTuples.ModelData.Scale.joint}
\leanref{BeyondBox/SiftTuples/LogModel}{94}{BeyondBox.SiftTuples.ModelData.Scale.plain}

For a list family \(L_r\) of pairwise disjoint bands let \(J\)
be their union. Admissible occupied subsets \(T\) satisfy
\(\#(T\cap L_r)<K\) for each \(r\). Intersecting with the lists
and taking the union are inverse bijections, so the fair
probability of failure is
\[
 \prod_r 2^{-\# L_r}
       \sum_{d<K}\binom{\# L_r}{d}.
\]
An empty band \(j\) has probability \(\delta_j=\Delta(B_j)\)
under the reference geometric law. Simultaneous emptiness has
product probability by disjointness, and subtracting one extra
empty-band event at a time gives the mass of every exact
pattern. If \(\lvert2\delta_j-1\rvert\leq e_j\) and
\(\sum e_j\leq1/2\), each pattern differs from its fair mass by a
relative error at most \(2\sum e_j\). This follows inductively
since every partial product of the ratios lies between zero
and two. The same relative bound survives summation over an
arbitrary family of patterns. All these bands are disjoint from
the weighted primes, which gives the additional fair probability
factor also in the error arising from the singular series tail.

\leanref{BeyondBox/SiftTuples/Lists}{99}{BeyondBox.SiftTuples.fair_patterns}
For the bands \(2^j<\log p\leq 2^{j+1}\), take
\(e_j=O(2^{-j})\) by dividing two Mertens estimates. The sum
starting at \(2^j\geq T\) is \(O(1/T)\) for each coordinate.

\leanref{BeyondBox/SiftTuples/LogFailure}{57}{BeyondBox.SiftTuples.ModelData.Scale.failure}

\leanref{BeyondBox/SiftTuples/ModelBands}{43}{BeyondBox.SiftTuples.ModelData.Scale.primary}

For simultaneous failure on the primary and reserve lists,
cover the exceptional set by allowing the occupied bands
in a pattern and forbidding all others. For \(m\) disjoint
lists and \(J\) total bands, each pattern has at most
\(m(K-1)\) occupied bands. The product of forbidden-prime
densities is at most \(2^{m(K-1)+1}2^{-J}\) if
\(\sum e_j\leq1/2\). Summing over patterns therefore costs at
most a fixed multiple of the fair mass. In the largest variable
use the two exclusions above for prime values. The other variables
need only avoid the forbidden band primes. The absolute sieve
error per interval must be bounded by a small multiple of
\(H2^{-J}\). Take the truncation order a sufficiently large
multiple of \(\log L\), since \(J=O(\log L)\) and
\(\log L\log z=o(\log H)\) for its particular sieve cutoff.
The contribution from higher prime powers enters separately.

For reserve lists of lengths \(J_r\) the additional fair mass is at most
\[
 2^{-\sum_r J_r}(1+\textstyle\sum_r J_r)^{m(K-1)}.
\]
The reserve contributes \(k\eta\log L/\log 2+O(1)\) bands in
total. The logarithmic factors are thus absorbed with a saving
of \(L^{-\eta/2}\). The distinguished coordinate may be the
modulus or any other variable. Exchanging its index with the
modulus gives an injective decomposition into the remaining
factors and the one-dimensional fibre.

\leanref{BeyondBox/SiftTuples/Reorder}{124}{BeyondBox.SiftTuples.reordered_double_failure}
The formal estimate retains the separate upper bound for the
higher prime powers and the two scalar inequalities on reserve
mass and sieve cost. These must be supplied when applying it
to any particular family of boxes.

\subsection*{Localised Titchmarsh sums. Comparing the marked observations}

The argument here concerns the successful records of the labelled
observation, including success in
the reserve search after all primary lists have failed.  The two analytic
inputs are stated separately below.  Neither input is proved in this
development.

Write $x=(x_i)_{i\in I}$ for a positive integer tuple in a finite set
$\Omega$.  One of its $t=|I|$ coordinates is the modulus.  Put
$N(x)=\prod_i x_i$.  We reserve $Y$ for an upper bound on all products
and shifted dyadic windows used in the argument.  It can be a fixed
multiple of the scale $X$ in the manuscript.  Let $s\in\Z$ be nonzero,
$w\ge |s|$, and put
\[
 C_w=\prod_{q\le w}\frac{q}{q-1},\qquad
 \Lambda_w(n)=C_w{\bf1}_{q\nmid n\ \text{for all primes }q\le w}.
\]
Products with prime indices run over primes.  The reference weight is
\[
 W_s(n)={\bf1}_{(n,s)=1}
 \prod_{q\mid ns}\frac{q}{q-1}
 \prod_{q\nmid ns}\left(1-\frac1{(q-1)^2}\right).
\]
In Lean this product is the infimum of the decreasing sequence obtained
after the cutoff has passed $n|s|$.  Its convergence and a quantitative
truncation inequality are proved below.

\paragraph{Records.}
Make one ordered list of searches.  Each search specifies a coordinate
and a finite ordered family of disjoint bands.  Two bands tested by
different searches of the same coordinate must also be disjoint.
A band is occupied if it contains a prime divisor of the coordinate.
A successful tag consists of the first search with at least $K$ occupied
bands and its first $K$ occupied bands, $K\ge1$.  The first $K$ are
characterised by cardinality and downward closure in the ordered set
of occupied bands.  This proves existence and uniqueness by removing
successive least elements.  Concatenating the primary lists and then the
reserve lists makes a reserve success equivalent to primary failure and
success of the concatenated search.
\leanref{BeyondBox/MarkedComparison/Search}{150}{BeyondBox.MarkedComparison.Search.chosen_unique}
\leanref{BeyondBox/MarkedComparison/Reserve}{66}{BeyondBox.MarkedComparison.Search.reserve_row}

For a fixed tag let $P_j$ denote its selected bands, $p_j\in P_j$,
$m=\prod_jp_j$, and write $x_i=mu$.  All the other coordinates and $u$
form the residual tuple $y$, of product $h$.  A partition depending on
$y$ is permitted.  An interval $(a,b]$ in the original coordinate pulls
back to $(\lfloor a/u\rfloor,\lfloor b/u\rfloor]$ in the multiplier.
The record consists of the tag, $y$, and the cell.  There is a finite
faithful encoding of these data.  The selection is uniform on the
distinct prime divisors in each selected band, with independent choices
across bands.  Thus the transition matrix $K(x,b)$ on any chosen
subcollection of tags has row sum one on its success set and zero
elsewhere.
\leanref{BeyondBox/MarkedComparison/Geometric}{58}{BeyondBox.MarkedComparison.Partition.fromBox}
\leanref{BeyondBox/MarkedComparison/Encoding}{89}{BeyondBox.MarkedComparison.Search.canonical_faithful}
\leanref{BeyondBox/MarkedComparison/Atlas}{127}{BeyondBox.MarkedComparison.Atlas.row}

Put $\omega_j(u)=\#\{p\in P_j:p\mid u\}$.  In selected band $j$,
the divisors of $mu$ in the band form precisely the union of
$\{p_j\}$ and the divisors of $u$ in the band.  Every preceding
test of another band in this coordinate therefore sees exactly the
divisors of $u$ there.  The same holds for the earlier unselected
bands in the winning list.  All these conditions become tests of $y$.
In particular their truth does not depend on the chosen primes once
$y$ is fixed.  This argument applies to earlier primary failures in
the reserve search as well.  The coefficient
\[
                  \rho(y)=\prod_j(1+\omega_j(u))^{-1}
\]
is bounded above by the true selection probability for the specified
divisor.  Equality holds unless some $p_j^2$ divides $x_i$.  Note that
$\omega_j$ is evaluated at $u$, although the analytic input below sums
over the complete product $h$.
\leanref{BeyondBox/MarkedComparison/Rows}{83}{BeyondBox.MarkedComparison.Search.Labels.chosen_iff}
\leanref{BeyondBox/MarkedComparison/Delete}{175}{BeyondBox.MarkedComparison.Separated.rho_choice_eq}

After replacing the selection probabilities by $\rho$, the contribution
of this tag to a signed weight $D(N)$ is bounded in sum of absolute
record masses by
\[
 \sum_y\sum_{c\in\mathcal C_y}
      \left|\sum_{\substack{p_j\in P_j\\
                   a_{yc}<m\le b_{yc}}}D(mh)\right|.
\]
Indeed, for fixed prime choices, deletion and reinsertion of $m$ are
inverse maps.  Residual tuples are the actual image of the valid
deletions.  The preceding-test observation proves that reinsertion is
permitted for every multiplier giving a tuple in the box.  Reindex,
partition by the unique cell, and sum over the record labels.
Each pair $(y,c)$ contributes to only one label and $0\le\rho\le1$.
\leanref{BeyondBox/MarkedComparison/Kernel}{25}{BeyondBox.MarkedComparison.Search.Labels.exchange_divisor}
\leanref{BeyondBox/MarkedComparison/Atlas}{54}{BeyondBox.MarkedComparison.Partition.reduced_formula}
\leanref{BeyondBox/MarkedComparison/Atlas}{71}{BeyondBox.MarkedComparison.Partition.reduced_comparison}

\paragraph{Cofactors and repetitions.}
Let $d_t(n)$ count ordered positive $t$-tuples of product $n$.
Two such tuples have a common refinement by a $t$ by $t$ matrix
whose row products give the first tuple and column products the second.
To fill a row of product $d$ dividing the product of the remaining
column totals, split $d$ into divisors of these column totals by
repeatedly using the elementary factor splitting property for a divisor
of a product.  Divide the totals by these divisors and continue.
The row and column products recover the original pair.  Consequently
\[
 d_t(n)^2\le d_{t^2}(n),\qquad
 \sum_{mn\le Y}d_t(n)\le \frac{Y}{m}(1+\log Y)^t
 \quad(m\text{ fixed and positive}).
\]
For the second inequality majorize each tuple by $Y/(m\prod x_i)$
and sum over the entire box $[1,Y]^t$.  The extra harmonic factor
is harmless in this application.
\leanref{BeyondBox/MarkedComparison/Tuples}{85}{BeyondBox.MarkedComparison.common_refinement}
\leanref{BeyondBox/MarkedComparison/Tuples}{111}{BeyondBox.MarkedComparison.count_square}
\leanref{BeyondBox/MarkedComparison/Tuples}{139}{BeyondBox.MarkedComparison.count_hyperbola}

Suppose all selected primes exceed $w_0\ge1$.  The number of integers
$n\le Y$ divisible by a prime square $q^2$, $q>w_0$, is at most
$2Y/w_0$ by the union bound and a telescoping reciprocal sum.  For
any $P>0$, use $d\le P+d^2/P$ to bound the number of exceptional
tuples by
\[
       2PY/w_0+Y(1+\log Y)^{t^2}/P.
\]
The error in record mass is at most this quantity times a pointwise
bound for $|D|$.  There is no factor for the number of tags here.
The reduced probabilities are dominated pointwise by the true ones,
and the sum of the latter in each row is at most one.
\leanref{BeyondBox/MarkedComparison/Defect}{65}{BeyondBox.MarkedComparison.repeated_count}
\leanref{BeyondBox/MarkedComparison/Defect}{127}{BeyondBox.MarkedComparison.Atlas.exact_comparison}

\paragraph{Interval separation by a finite transform.}
The prime-to-sieve input is the second inequality of S. D. Hughes,
\emph{Two-point Chowla and multiplicative functions at shifted primes},
Theorems 12 and 36 and the band definition in Section 2,
\url{https://arxiv.org/pdf/2612.15815v1}.  With width parameter $2$
and shift $-s$, it bounds, for each shifted dyadic window $(x,2x]$,
\[
 \sum_{h\ge1}\left|
   \sum_{p_j\in P_j}
      {\bf1}_{x<mh+s\le2x}\prod_j \xi(p_j)
        (\Lambda-\Lambda_w)(mh+s)\right|
 \le E_x,\qquad |\xi(q)|\le1.
\]
Here the quoted estimate permits $E_x\ll x(\log x)^{-A}$ with $A$
fixed before choosing $K$.  This is an external preprint input.
The Lean interface only needs the sum over the positive cofactor
indices of the chart.  Disjoint bands make the prime tuple representation
of $m$ unique.

For $\vartheta=1/2-\eta/2$, $\kappa=\eta/4$ the restrictions
$0<\kappa<\min(\vartheta,(1-2\vartheta)/3)$ hold.  In each residue
class modulo four take the least $j_0$ with $2^{j_0}\ge H$.
Then $2^{j_0}\le16H$ for $H\ge1$, and $2^j=2^{j_0}16^{(j-j_0)/4}$
for every eligible index in that class.  Thus one start works for
all the windows when $C_*\log\log x\le H$ and $16H\le(\log x)^\kappa$,
provided the band tops satisfy the indicated upper bound.
The choice $H=(\log X)^{\eta/8}$ has these properties eventually for
$x\asymp X$.  The upper bound works even for the reserve range since
$\alpha_i-\eta\le1/2-\eta<\vartheta$.
\leanref{BeyondBox/MarkedComparison/Bands}{116}{BeyondBox.MarkedComparison.published_to_dyadic}
\leanref{BeyondBox/MarkedComparison/Inputs}{84}{BeyondBox.MarkedComparison.hughes_cover}

Here is a discrete alternative to smoothing a logarithmic interval.
For $m\le Y$ a product of $K$ band primes take
\[
 A_0=(K+1)Y,\qquad N_0=A_0Y+1,\qquad
 d(p)=\lfloor A_0\log p\rfloor,\qquad v(m)=\sum_jd(p_j).
\]
For $1\le b<m\le Y$, the inequality $\log(b/m)\le b/m-1$ gives
$A_0(\log m-\log b)>K$.  The sum of the rounding losses is at most
$K$.  Therefore $m\le b$ if and only if
$v(m)<1+\lfloor A_0\log b\rfloor$.  Use the zero cutoff at $b=0$.
All the codes lie in $[0,N_0)$ when the products are bounded by $Y$.
The period has logarithm at most $\log(K+1)+2\log(Y+1)$.
\leanref{BeyondBox/MarkedComparison/Rounded}{68}{BeyondBox.MarkedComparison.code_lt_cutoff}
\leanref{BeyondBox/MarkedComparison/Rounded}{92}{BeyondBox.MarkedComparison.period_log}

Write $\zeta=\exp(2\pi\mathrm i/N_0)$.  A cutoff at $d$ has Fourier
coefficients $c_j=N_0^{-1}\sum_{a<d}\zeta^{ja}$, $0\le j<N_0$.
Inversion is exact by the finite geometric sum.  The chord estimate
$N_0|1-\zeta^j|\ge4\min(j,N_0-j)$ for $j\ne0$ gives the common
majorant
\[
 |c_j|\le U_j=\frac{1}{j+1}+\frac{1}{N_0-j},
 \qquad\sum_{j<N_0}U_j\le2(1+\log N_0).
\]
The zero mode follows directly from $d\le N_0$.
Subtract two cutoffs.  At each frequency the variable multiplier now
appears only through the permitted prime phases $\xi(p)=\zeta^{-jd(p)}$.
The endpoints of the cell can depend without restriction on $y$.
\leanref{BeyondBox/MarkedComparison/Transform}{61}{BeyondBox.MarkedComparison.prefix_inversion}
\leanref{BeyondBox/MarkedComparison/Transform}{118}{BeyondBox.MarkedComparison.prefixCoeff_le}
\leanref{BeyondBox/MarkedComparison/Windows}{61}{BeyondBox.MarkedComparison.cell_bound}

Let $E=\sum_xE_x$, let $F$ bound the number of cells, and let $B$
bound the absolute gap on the union of the dyadic windows.  Put the
gap equal to zero elsewhere.  At each frequency the number of rows
of product $h$ is at most $d_t(h)$.  For a nonnegative row-sum
bound $e_h\le W_h$ use
$d_t(h)e_h\le Pe_h+d_t(h)^2W_h/P$, with
$W_h=\sum_m |D(mh)|$.  Applying the preceding moment estimate after
interchanging $m,h$ gives a per-tag cost at most
\[
 4F(1+\log N_0)
 \left(PE+\frac{Y(1+\log Y)^{t^2}B}{P}\sum_m\frac1m\right).
\]
The sum over the multipliers is at most $1+\log Y$ by injectivity.
This weaker substitute for Mertens on each chosen band has no exponent
depending on $K$.
\leanref{BeyondBox/MarkedComparison/Hughes}{70}{BeyondBox.MarkedComparison.Hughes.localized}
\leanref{BeyondBox/MarkedComparison/Moment}{59}{BeyondBox.MarkedComparison.moment_bound}
\leanref{BeyondBox/MarkedComparison/BandReciprocal}{42}{BeyondBox.MarkedComparison.Separated.reciprocal_le}

\paragraph{A designated prime.}
Fix all remaining selected primes, of product $m'$, and put $d=m'h$.
Within a dyadic piece $(r,2r]$ of the designated band, each cell
gives an ordinary interval of primes $p>w$.  Suppose $w\ge|s|$.
If $(d,s)>1$, both weights vanish.  Otherwise the active primes
are $q\le w$ with $q\nmid ds$.  For a subset $T$ of the active
primes, the simultaneous exclusions are
$e\mid dp+s$ with $e=\prod_{q\in T}q$.  This is a single reduced
residue class.  Distinct subsets give distinct moduli, and
$\varphi(e)=\prod_{q\in T}(q-1)$.  The argument allows $e=1$.
\leanref{BeyondBox/MarkedComparison/Residue}{21}{BeyondBox.MarkedComparison.affine_class}
\leanref{BeyondBox/MarkedComparison/SieveProducts}{58}{BeyondBox.MarkedComparison.modulus_totient}
\leanref{BeyondBox/MarkedComparison/SieveProducts}{43}{BeyondBox.MarkedComparison.modulus_factorization}

The analytic input here is a maximal Bombieri--Vinogradov estimate
in the $\theta$ formulation.  See R. C. Vaughan,
\emph{The Bombieri--Vinogradov theorem}, Section 1,
\url{https://personal.science.psu.edu/rcv4/Bombieri.pdf}.
The finite version keeps separate upper bounds for reduced-class errors,
the prime number theorem error and the sum after weighting the latter
by $1/\varphi(e)$.  Partial summation bounds the centred prime-count
error by the maximal centred $\theta$ error divided by $\log 2$.
Indeed, the partial-summation coefficients for $1/\log n$ are
nonnegative and telescope.  Two prefixes give every subinterval
without a lower bound on its length.  The level is $w^j$ for
truncation order $j$, and the application uses $(w^j)^3\le r$.
The interval comparison scheme also appears in B. Pouly,
\emph{Prime counts in a fixed residue class and the factorization of
the quotient}, Section 9, equation (9.9),
\url{https://hexagonmath.org/pdf/2612.06027v1}.
\leanref{BeyondBox/MarkedComparison/BV}{130}{BeyondBox.MarkedComparison.abel_prime_count}
\leanref{BeyondBox/MarkedComparison/Residue}{77}{BeyondBox.MarkedComparison.MaximalTheta.prefixes}
\leanref{BeyondBox/MarkedComparison/BV}{75}{BeyondBox.MarkedComparison.PrefixBV.maximal}

Here is an elementary bound for all auxiliary Euler products needed
in this argument.  Double counting the multiples of each prime
$p\le w$ and using
$\sum_{p\mid n}\log p\le\log n$ yields
\[
 \sum_{p\le w}\frac{\log p}{p}\le 2\log w,
 \qquad \lfloor w/p\rfloor\ge w/(2p).
\]
Expand $M=\prod_{p\le w}(1+1/p)$ as the sum of $1/d$ over all
squarefree products of these primes.  Its logarithmic moment
$\sum_d(\log d)/d$ is at most $2M\log w$, by adding one prime at
a time or interchanging the sums over $d$ and $p\mid d$.
Consequently at most $M/2$ comes from $d>w^4$, for $w>1$.
Summing the rest harmonically and using
$\prod_{n=2}^w n^2/(n^2-1)=2w/(w+1)$ gives
\[
 C_w\le 2M\le4(1+4\log w),\qquad
 \sum_{d\le w}\frac1{\varphi(d)}\le4(1+4\log w)(1+\log w).
\]
For the last inequality, $d/\varphi(d)\le C_w$ for $1\le d\le w$.
Thus a bound $E_0$ on the sum of the maximal reduced-class
$\theta$ errors up to $N=w^j>1$ supplies the interval estimate
provided
\[
 \bigl(1+4(1+4\log N)(1+\log N)\bigr)E_0
 \le r B_1(\log2)/2 .
\]
Indeed, the modulus one error already bounds the prime number theorem
remainder.  This estimate uses every modulus up to $N$.
\leanref{BeyondBox/MarkedComparison/LogBudget}{52}{BeyondBox.MarkedComparison.prime_log_sum}
\leanref{BeyondBox/MarkedComparison/HarmonicPrime}{92}{BeyondBox.MarkedComparison.squarefreeMass_le}
\leanref{BeyondBox/MarkedComparison/CramerBound}{76}{BeyondBox.MarkedComparison.cramer_le}
\leanref{BeyondBox/MarkedComparison/CramerBound}{100}{BeyondBox.MarkedComparison.totient_inv_sum}
\leanref{BeyondBox/MarkedComparison/Distribution}{64}{BeyondBox.MarkedComparison.Distribution.prefixes}

Apply the finite Brun inequality with densities $(q-1)^{-1}$ on
the active primes.  Denote by $rB_1$ a uniform bound for the sum of
the absolute progression errors over the eligible moduli.  Restoring
$C_w$ gives the truncated integer model, since
\[
 \frac{q}{q-1}\left(1-\frac1{q-1}\right)
   =1-\frac1{(q-1)^2}.
\]
The case of active $2$ is included.  The omitted term, divided by
the number of candidate primes, is bounded by
\[
 T_w(j)=\frac{(\sum_{q\le w}1/(q-1))^j}{j!}\le C_w^4 2^{-j}.
\]
For the last inequality use $1/(q-1)\le2\log(q/(q-1))$ and bound
the $j$-th term of the exponential series by its sum.
\leanref{BeyondBox/MarkedComparison/Brun}{42}{BeyondBox.MarkedComparison.designated_sieve}
\leanref{BeyondBox/MarkedComparison/Designated}{28}{BeyondBox.MarkedComparison.sift_to_finite}
\leanref{BeyondBox/MarkedComparison/Factorial}{52}{BeyondBox.MarkedComparison.truncation_le}

For the extension to infinity put
$\Delta=(\log(Y|s|)/\log2+2)/w$.  The primes above $w$ dividing
$n|s|$ contribute at most $\log(Y|s|)/(w\log2)$ to the sum of the
absolute deviations of the factors from one.  The other deviations
are bounded by the telescoping comparison
$(q-1)^{-2}\le 2((q-1)^{-1}-q^{-1})$.  If $\Delta\le1/2$, a product
of factors with total absolute deviation at most $\Delta$ differs
from one by at most $2\Delta$, by induction on the number of factors.
The finite model lies in $[0,C_w]$.  Passing to the decreasing tail
limit now costs at most $2C_w\Delta$ per prime.
\leanref{BeyondBox/MarkedComparison/EulerLimit}{76}{BeyondBox.MarkedComparison.model_limit}
\leanref{BeyondBox/MarkedComparison/EulerFinish}{21}{BeyondBox.MarkedComparison.tail_bound}

There are at most $r$ primes in the piece.  Its error is bounded by
$rC_w(B_1+T_w(j)+2\Delta)$.  A nonempty cell requires $rm'h\le Y$.
Counting residual tuples for fixed $m'$ costs at most
$Y(1+\log Y)^t/(rm')$.  The factor $r$ cancels before summing over
the pieces.  With $D_0$ pieces the second per-tag cost is at most
\[
 D_0Y(1+\log Y)^t F C_w(B_1+T_w(j)+2\Delta)
       \sum_{m'}\frac1{m'} .
\]
\leanref{BeyondBox/MarkedComparison/PrimePiece}{86}{BeyondBox.MarkedComparison.prime_piece}
\leanref{BeyondBox/MarkedComparison/PrimeSift}{31}{BeyondBox.MarkedComparison.sift_to_integer}
\leanref{BeyondBox/MarkedComparison/Chart}{83}{BeyondBox.MarkedComparison.Chart.compare}

\paragraph{Quantitative conclusion.}
For clarity, the finite saving criterion uses one majorant $J\ge1$.
It bounds the numbers of tags, pieces and cells, $1+\log N_0$,
$1+\log Y$, both displayed powers of the harmonic bound,
$C_w$, and the pointwise bound $\log(Y+|s|)+2C_w$.
Suppose all multipliers, including the products after omitting the
designated slot, are at most $Y$, and suppose
\[
 E\le Y/P^2,\qquad B_1,\ C_w^4 2^{-j},\ \Delta\le 1/P,\qquad
 P^2\le w_0,\qquad J^6 R\le P.
\]
For $R>0$, the two per-tag costs are at most
$8YJ^5/P$ and $4YJ^5/P$ respectively, and the repeated-prime cost is
at most $3YJ^2/P$.  Summation gives
\[
 \sum_b\left|\sum_{x\in\Omega}
     \big(\Lambda(N(x)+s)-W_s(N(x))\big)K(x,b)\right|
 \le 15Y/R .
\]
This is the finite estimate for the marked comparison.
\leanref{BeyondBox/MarkedComparison/Success}{28}{BeyondBox.MarkedComparison.success_comparison}
\leanref{BeyondBox/MarkedComparison/SavingEndpoint}{38}{BeyondBox.MarkedComparison.marked_saving}

The theorem using the two external estimates takes $w_0=w$ and
$P\ge2$.  It bounds both powers of the harmonic sum by
$(1+\log Y)^{(t+1)^2}$, and uses the elementary upper bound for
$C_w$ just proved.  A common cover starts at $a,2a,\ldots,2^{m-1}a$.
The sum of the starting points is at most $2^ma$.
It suffices to bound every multiplier by
$\sum_j 2^{j+1}\le\log Y$ on the selected indices.
The designated band is intersected with the dyadic intervals
$(2^n,2^{n+1}]$ up to a prescribed power of two.  The intersections
are intervals of primes.  Consequently the reduced-class input over
prefixes applies even to the two end pieces.
\leanref{BeyondBox/MarkedComparison/Cover}{64}{BeyondBox.MarkedComparison.starts_sum}
\leanref{BeyondBox/MarkedComparison/Subdivide}{89}{BeyondBox.MarkedComparison.bandDivision}
\leanref{BeyondBox/MarkedComparison/External}{86}{BeyondBox.MarkedComparison.Chart.External.inputs}
\leanref{BeyondBox/MarkedComparison/Application}{43}{BeyondBox.MarkedComparison.marked_from_external}
\leanref{BeyondBox/MarkedComparison/Endpoint}{60}{BeyondBox.MarkedComparison.Layout.labelled_comparison}

The uniform asymptotic choice of the parameters, with the slot count
fixed before the box and the partition are chosen, is proved in the
threshold argument.
\leanref{BeyondBox/MarkedThreshold/Main}{26}{BeyondBox.MarkedThreshold.eventual_marked}

\paragraph{What matching preserves.}
Put the entire tuple into the record on failure.  For two probability
laws, couple the common mass of each record using the product of the
conditional tuple laws, with zero mass for a zero denominator.  Fill
the remaining marginals by their product divided by their common
total mass.  If that total is zero both deficits vanish.  The resulting
coupling fails to match records with probability at most half the sum
of the absolute record discrepancies.  Matched tuples agree in every
coordinate except possibly the selected one.  There the two values
are $um$ and $um'$ from the same bands and the same cell.  They have
equal valuations below the band threshold and equal Liouville signs.
If the upper endpoint of each integer cell is at most $(1+\delta)$
times its least eligible integer, the coordinate ratio differs from
one by at most $\delta$.
\leanref{BeyondBox/MarkedComparison/Full}{118}{BeyondBox.MarkedComparison.Atlas.tuple_coupling}
\leanref{BeyondBox/MarkedComparison/Retained}{48}{BeyondBox.MarkedComparison.Atlas.valuation_retained}
\leanref{BeyondBox/MarkedComparison/Retained}{37}{BeyondBox.MarkedComparison.Atlas.sign_retained}
\leanref{BeyondBox/MarkedComparison/Retained}{106}{BeyondBox.MarkedComparison.Atlas.matched_ratio}

For an explicit fine partition of $(a,b]\cap\N$, with
$M\le a+1$ and $b\le 2M$, set $d=\lfloor M\delta\rfloor+1$ and
use the label $\lfloor(n-a-1)/d\rfloor$.  Any two eligible integers
in one cell differ by at most $d-1\le M\delta$.  There are at most
$2/\delta+1$ occupied labels because $d>M\delta$.
For a prescribed subbox depending on $q$, a separate application uses
just three cells.  They are the integers to the left of the prescribed
interval, those inside, and those on the right, clipped to the outer
interval.  The middle label decides membership in the selected
coordinate.  The modulus and all unselected coordinates are disclosed.
Thus every pair of tuples with a shared record agrees on membership in
this subbox, jointly with all the signs and small valuations.
\leanref{BeyondBox/MarkedComparison/Grid}{76}{BeyondBox.MarkedComparison.Partition.grid_card}
\leanref{BeyondBox/MarkedComparison/GridAtlas}{45}{BeyondBox.MarkedComparison.Search.grid_match}
\leanref{BeyondBox/MarkedComparison/SubboxAtlas}{57}{BeyondBox.MarkedComparison.Search.subbox_matched}

\subsection{Labelled factors and the observation of a prime product}

\begin{sourceclaim}
The labelled-factor theorem, its variation formula and the joint law concern ordered tuples in real intervals. The analytic
input is attributed to S.~D.~Hughes, \emph{Two-point Chowla and
multiplicative functions at shifted primes}, Theorems 12 and 36,
\url{https://arxiv.org/abs/2612.15815v1}. First we give a reduction with explicit choices of
searches, sieve parameters and costs. We then construct those choices
and prove the uniform bounds from the named analytic inputs in
\leanref{BeyondBox/LocalAssembly/Balanced}{45}{LocalAssembly.balanced} and the accompanying results.
\end{sourceclaim}

\paragraph{Normalization at a prime.}
Let $k\geq 1$ and write the last coordinate separately. If
$p\nmid qs$, every solution of $q\prod a_i+s=0$ in $\F_p$ has
nonzero coordinates. Choose the first $k-1$ entries arbitrarily in
$\F_p^\times$ and solve for the last entry by division. This is a
bijection, giving $(p-1)^{k-1}$ excluded tuples, including the case
$k=1$. For $p\mid s$ and $p\nmid q$ the survivors are the unit tuples.
For $p\mid q$ and $p\nmid s$ every tuple survives. Dividing the three
surviving proportions by $1-1/p$ gives the three Euler factors.
For $p\nmid qs$ the factor may be written
\[
 1+\frac{1-(1-1/p)^{k-1}}{p-1}.
\]
Its logarithm belongs to $[0,(k-1)/(p(p-1))]$, so the absolute
logarithmic tail above $N\geq1$ is at most $(k-1)/N$.
See \leanref{BeyondBox/LocalTitchmarsh/Factors}{163}{normalized_density}, \leanref{BeyondBox/LocalTitchmarsh/Euler}{115}{product_tail} and \leanref{BeyondBox/LocalTitchmarsh/EqualSeries}{37}{series_eq}.

Write $\Sigma_Q=\sum_{Q\leq q<2Q}\mathcal S(q)$.
Expanding $\prod_{p\mid q}(1+1/(p-1))$ by subsets of primes and counting
multiples gives a mean at most
$\prod_{p\leq 2Q}(1+1/(p(p-1)))\leq e$ on $[1,2Q]$.
Thus $V\Sigma_Q\leq C QV$ with $C$ depending only on $k,s$.
When at least one modulus is coprime to $s$, the progression
$1\bmod |s|$ supplies a lower bound for long blocks. For short blocks
one admissible modulus suffices. This proves $QV\leq C V\Sigma_Q$
after enlarging the same constant.
See \leanref{BeyondBox/LocalTitchmarsh/Accounting}{31}{block_upper} and \leanref{BeyondBox/LocalTitchmarsh/Accounting}{39}{block_lower}.

\begin{proposition}
Set $P=QV$, $T=V\Sigma_Q$ and let $B$ denote the product of the
binomial failure probabilities. Let $F$ be the primary failure set
and $D\subseteq F$ the double failure set. Use two kernels whose row
sums are the indicators of $F^c$ and $F\setminus D$, respectively.
Suppose $0\leq B,z\leq 1$ and set $e_0=PBz$.
Assume the two success discrepancies are at most $e_0$, that
$(\mu+\nu)(D)\leq e_0$ and $|\nu(F)-BT|\leq e_0$.
On $F$ assume either $\nu(x)\leq z\mu(x)$ or
$\mu(x)\leq r(x)$ for a nonnegative function with
$\sum_{x\in F}r(x)\leq e_0$. Then
\begin{align*}
 |\mu(1)-\nu(1)| &\leq 3e_0,\\
 \left|\|\mathcal R_*\mu-\mathcal R_*\nu\|_1-2BT\right|
    &\leq (13+2C)e_0 .
\end{align*}
If $P\leq CT$, $8Cz\leq1$ and $|\nu(1)-T|\leq Pz$, both masses are
positive and the probability variation distance differs from $B$
by at most $(18+2C)CBz$.
\end{proposition}
\begin{proof}
Apply the constant test to the reserve success kernel and add the
double failures to get $|\mu(F)-\nu(F)|\leq2e_0$. The primary kernel
bounds the complementary difference by $e_0$. On failure the record
reveals the whole tuple. Its contribution to the norm is exactly
\[
 \mu(F)+\nu(F)-2\sum_{x\in F}\min\{\mu(x),\nu(x)\}.
\]
The overlap is at most $z\mu(F)+e_0$ and
$\mu(F)\leq BT+3e_0$. The success alphabet is disjoint, so the
stated constants follow. For normalization, $\nu(1)\geq T-Pz$ and
$\mu(1)\geq T-Pz-3e_0$. Passing from the common divisor $\nu(1)$
to the respective masses changes the norm by at most
$|\mu(1)-\nu(1)|/\nu(1)$. Substitution and division by two prove
the assertion. See \leanref{BeyondBox/LocalTitchmarsh/Accounting}{82}{Budget.comparison} and \leanref{BeyondBox/LocalTitchmarsh/Accounting}{96}{Budget.probability}.
\end{proof}

\paragraph{Controlling the exceptional terms.}
At a prime the pointwise ratio is bounded by comparing the Euler
weight with the prime logarithm. The elementary inequality
$(p/(p-1))^2\leq p/(p-2)$ for odd primes telescopes after inserting
the missing odd integers. The product up to $w$ is $O(\sqrt w)$.
Taking $w$ a sufficiently large multiple of $1+\log(n|s|)$ makes the
remaining Euler product bounded, so the ratio is $O(L^{-1/2})$.
This suffices for $z$ of order $L^{-\eta/4}$.

For proper powers, let $d_j(n)$ count ordered $j$-factorizations,
including the extra modulus. Refining two factorizations into one
square array and iterating gives
$d_j(n)^{2^t}\leq d_{j^{2^t}}(n)$.
The elementary hyperbola bound for integers up to $X'$ bounds the
right side by $X'(1+\log X')^{j^{2^t}}$. Use a common upper bound
$X'$ for the product and its shift. The Chebyshev estimate for
$\psi(X')-\theta(X')$ in Mathlib and the $2^t$-th root bound give
$O((X')^{1/2+\eps})$ by first choosing $t$ and then $X'$.
The charge is paid once on the original tuples and works for every
partition. See \leanref{BeyondBox/LocalTitchmarsh/PowerSaving}{72}{higher_prime_powers_eventually} and
\leanref{BeyondBox/LocalTitchmarsh/Powers}{63}{record_stability}.

\paragraph{Interface with the two comparisons.}
The analytic data supply a sum of chart errors and a repeated-prime
correction for each of the two searches.
The reference calculation uses the geometric law on columns of
exponents and an independent sign in each coordinate. The selected
prime bands are disjoint from the small Euler cutoff.
On the remaining columns the probability that each list has fewer
than $K$ occupied bands is compared with the fair-coin product $B$.
The error from the individual band probabilities multiplies $B$,
while truncation and one-dimensional sieve errors enter separately.
Summing over $q$ gives \leanref{BeyondBox/LocalTitchmarsh/Failure}{76}{failure_mass}. Moduli sharing a prime
with the shift have identically zero reference weight.
For the intersection of the two failure events, \leanref{BeyondBox/LocalTitchmarsh/Exceptions}{69}{Exceptional.mass}
applies the sieve with a distinguished large coordinate and charges
nonprime values to the preceding power estimate.
The constructor \leanref{BeyondBox/LocalTitchmarsh/Matching}{80}{assemble} takes these bounds, the identifications
of the failure sets, and a family of faithful refined atlases.
The required numerical inequalities on all of these costs remain
explicit conditions on that construction.

\paragraph{Matching records.}
For each record couple the smaller of its two normalized masses
using the two conditional tuple laws. Couple the residual marginals
by their normalized product if any mass remains. The unmatched mass
is at most the variation distance. On the common part a failure
reveals identical tuples. A common success has the same modulus,
band list, residual tuple and cell. Reinserting $K$ primes preserves
the sign in both tuples. A narrow cell bounds the relative change,
as recorded by \leanref{BeyondBox/LocalTitchmarsh/Matching}{140}{Searches.coupling}.

\paragraph{From records to subboxes.}
Choose one subbox for each $q$. In each potentially changed coordinate
cut at the two subinterval endpoints. Three cells suffice, including
empty cells and choices of open or closed endpoints. The other
coordinates are known exactly. The deleted primes exceed the observed
cutoff, and adding back their number recovers the sign. Consequently
the complete joint test is constant on each record. Grouping records
by modulus, subbox membership and label contracts the absolute norm.
For unbounded exponents first test a finite set of atoms, raise the
computational cap above their entries, and sum the independent
unobserved columns to one. The sieve costs do not increase with the
cap. Nonnegative partial sums then give the full absolute sum.
A finite induction over moduli takes the supremum independently at
each modulus, without requiring that any supremum be attained.
See \leanref{BeyondBox/LocalTitchmarsh/Rectangles}{102}{LocalInput.marginal}, \leanref{BeyondBox/LocalTitchmarsh/Local}{67}{joint_classes} and \leanref{BeyondBox/LocalTitchmarsh/Local}{23}{sum_choice_sup}.

Finally each list has length comparable to $\log L$. Counting indices
$j=4n+r$ shows that their combined length times $\log 2$ differs from
$(S-k\rho-3k\eta)\log L$ by a bounded amount.
The top binomial term and the sum of all $K$ terms bound $B$ from
below and above by constant multiples of
$L^{-S+k\rho+3k\eta}(\log L)^{4k(K-1)}$.
Thus $3k\eta<\eps$ absorbs the secondary logarithm. Taking $\rho=0$
gives the scalar exponent. In the balanced triple $L=3\log Y$ and
$S=3/2$. The error is measured against the outer volume even when
the chosen boxes are very small.

The quantitative endpoints are \leanref{BeyondBox/LocalTitchmarsh/Labelled}{67}{Input.labelled_factors},
\leanref{BeyondBox/LocalTitchmarsh/Labelled}{75}{Input.weighted_primes}, \leanref{BeyondBox/LocalTitchmarsh/Labelled}{84}{Input.joint_law},
\leanref{BeyondBox/LocalTitchmarsh/Asymptotic}{53}{localized_family} and \leanref{BeyondBox/LocalTitchmarsh/Balanced}{58}{balanced_asymptotic}.

\subsection{Uniform costs in the labelled-factor comparison}

Here \(L\) is the logarithm of the unrounded product scale.
Take a natural upper bound \(X_*\) for the products and shifted
values with \(L\leq\log X_*\leq6L/5\), and assume shifted logarithms
are at least \(L/2\). Use Mertens in the form
\[
 \left|t\prod_{p\leq e^t}(1-1/p)-C\right|\leq R_0/t
 \qquad (t\geq t_0),
\]
with \(C>0\). See
\href{https://doi.org/10.1215/ijm/1255631807}{Rosser and Schoenfeld,
\emph{Approximate formulas for some functions of prime numbers},
Theorems 7 and 8}.

\begin{proposition}
Take \(0<\eta\leq 1/2\) and fixed \(K\geq1\). The largest interval
has log length at least \(L/A\) for fixed \(A>0\). Its bands
have upper logarithmic endpoints at most \(\sqrt L\). Each other
interval either has no bands and contains at least one integer,
or has upper logarithmic endpoints at most \(u\in[1,L]\) and
log length at least \(uL^\eta/2\). All band lower endpoints
are at least \(L^\eta\). Take four primary and four
reserve lists, with all eight lists disjoint within each coordinate.
Suppose one labelled coordinate contains the reserve range
from \(L^{a-2\eta}\) to \(L^{a-\eta}\) with \(a\geq8\eta\),
sorted by index modulo four.
Write \(V_*\) for the product of integer lengths including the modulus,
and \(B\) for the primary fair failure probability. For any subset of
tuples failing both searches, the combined mass of Mangoldt and
model weights is at most
\[
 e^{3L/4}+V_* B L^{-\eta/2}.
\]
This holds uniformly for sufficiently large \(L\), provided
all products of the remaining variables lie in \([1,X_*]\).
\end{proposition}
\begin{proof}
Use order \(j=\lceil14\log L/\log 2\rceil\). Mertens at \(e^L\)
bounds the sum of prime reciprocals by \(2\log L\).
For a logarithmic cutoff \(u\) the log of the rounding factor
\(1+2\#P\) is at most \(4u\). Hence
\(7\log L+4ju\leq\log H\) suffices for error \(2HL^{-6}\)
on an interval of integer length \(H\). This holds
for the ordinary variables in the stated ranges. For the largest
use \(u=L/(\log L)^2\), which allows the extra prime test and
satisfies the same length requirement.
For \(n\) distinct bands with upper endpoints at most \(L\)
one has \(2^n\leq L\), so the error costs at most \(HL^{-1}2^{-n}\).
When the modulus is short and has no tests, the rounding term is
just two. We allow \(3H2^{-n}\) on every remaining side and keep
the stronger estimate on the largest. This covers \(Q=1\).
\leanref{BeyondBox/TupleBudgets/Geometry}{60}{BeyondBox.TupleBudgets.Other.accurate}

Set \(r=\lceil4L/\log 2\rceil\), \(c=4r+8\).
The prime test multiplies the density by at most
\(6\log c/u\), as the remaining product times the fixed shift
in absolute value is below \(2^r\). Truncating the model at
\(c\) costs at most a factor two and the truncated weight is
bounded by \(2\log c/C\). Together with the factor \(2L\) on
actual primes, the total cost after factoring out the fair
probabilities is at most a constant times \((\log L)^3\),
hence at most \(L^{\eta/4}\) eventually.
\leanref{BeyondBox/TupleBudgets/Cost}{56}{BeyondBox.TupleBudgets.Cut.price_bound}

The number \(N\) of reserve bands of the chosen coordinate
satisfies \(\lvert N\log 2-\eta\log L\rvert\leq5\log 2\).
Count \(j=4n+r'\) satisfying both endpoint
inequalities by rounding the interval for \(n\), separately
for the four residues. Its fair probability of failure is
at most \(2^{-N}(1+N)^{4(K-1)}\leq L^{-3\eta/4}\) eventually.
The other reserve lists only decrease this probability.
Charge the higher powers once on the unsieved domain.
The higher-power tuple bound with exponent \(1/2+1/8\)
gives \(X_*^{5/8}\leq e^{3L/4}\).
\leanref{BeyondBox/TupleBudgets/Double}{26}{BeyondBox.TupleBudgets.double_eventually}
\end{proof}

For the per-modulus subbox estimate take
\(w=\lceil L^{R+4}\rceil\) with \(R\geq0\). Then
\[
 2r+10k+4\leq w L^{-(R+2)},\qquad
 \prod_{p\leq w}(1-1/p)^{-1}\leq L
\]
eventually. Under the coordinate size and separation hypotheses
of the signed geometric comparison, the summatory estimate of
\href{https://arxiv.org/pdf/1108.1524#page=5}{Humphries,
\emph{The distribution of weighted sums of the Liouville function
and P\'olya's conjecture}, Theorem 2.1 at exponent zero}
gives a uniform absolute error at most \(V L^{-R}\).
Here \(V\) is the product of the majorizing outer lengths,
and the same bound holds for the sum of absolute discrepancies
on any finite projected valuation and sign labels.

For primary failures, \(B\geq L^{-k}\) by retaining
the all-empty pattern. The dyadic Mertens errors sum to
\(O_k(L^{-\eta})\) in relative terms. For
\(R\geq k+\eta/3\) the total error for an admissible modulus is
at most \(V(1+\mathfrak S(q))B L^{-\eta/3}\).
\leanref{BeyondBox/TupleBudgets/Estimates}{37}{BeyondBox.TupleBudgets.estimates_eventually}
\leanref{BeyondBox/TupleBudgets/Estimates}{85}{BeyondBox.TupleBudgets.Estimates.primary}

\subsection*{Choosing all thresholds in the labelled factor comparison}

Write $L$ for the logarithm of the outer product and $Y$ for the
integer product bound in the finite comparison.  Assume that $\log Y$
and the logarithms of the starts of the common shifted dyadic cover
lie in $[L/2,2L]$.  The bound $Y$ can include a fixed multiplicative
factor.  Fix positive $\eta<1/16$ and nonnegative integers $f,r$.
We allow at most $L^f$ adaptive cells and seek an error at most
$15Y/L^r$.  Rounding the desired powers up to integers suffices when
$L\ge1$.

Put $T=L^{\eta/16}$ and choose a positive integer $d$ with
$d\eta/16\ge2$.  For large $L$,
\[
 T\ge256,\qquad 1+2L\le T^d.
\]
Use the Hughes parameters $\vartheta=1/2-\eta/2$ and $\kappa=\eta/4$.
When $0\le\rho$, $\rho+8\eta\le\alpha_i\le1/2$, all log-band lower
limits, including those of the reserve, exceed or equal $T^4$.
Their upper limits are at most $L^{1/2-\eta}$.
For $L/2\le y\le2L$ one has
\[
 16T\le y^\kappa,\quad T\le y^{1-\kappa},\quad
 L^{1/2-\eta}\le y^\vartheta\le L/2,\quad
 TL^{1/2-\eta}\le L/2 .
\]
Indeed $L^\kappa=T^4$, $TL^{1/2-\eta}\le L^\vartheta$ and
$TL^\vartheta\le L$.  Replacing $L$ by $y$ in any power with exponent
in $[0,1]$ costs at most a factor of two.  Taking
$\lceil\log L/\log2\rceil$ indices therefore includes every eligible
band.  This count is at most $4d\log T$.
\leanref{BeyondBox/MarkedThreshold/Layout}{40}{BeyondBox.MarkedThreshold.band_indices}
\leanref{BeyondBox/MarkedThreshold/WindowScale}{85}{BeyondBox.MarkedThreshold.WindowScale.window}
\leanref{BeyondBox/MarkedThreshold/Fit}{35}{BeyondBox.MarkedThreshold.fit}

Let $t$ be the number of coordinates including the modulus.  Put
\[
 z=d(t+1)^2+df+d+1,\qquad p=6z+dr,\qquad
 J=T^z,\quad P=T^p,\quad R=L^r .
\]
Thus $J^6 R\le P$.  These exponents are independent of the slot count.
Invoke the prime estimate of S. D. Hughes,
\emph{Two-point Chowla and multiplicative functions at shifted primes},
Theorems 12 and 36, \url{https://arxiv.org/pdf/2612.15815v1},
with saving exponent $2p+2$.  This fixes $K=k+1$, the cutoff exponent
$B$ and the remaining constants.  We use the maximal
Bombieri--Vinogradov input for $\theta$ with exponent $p+6$ and
levels up to the cube root of the dyadic length.  See R. C. Vaughan,
\emph{The Bombieri--Vinogradov theorem}, Section 1,
\url{https://personal.science.psu.edu/rcv4/Bombieri.pdf}.
Both inputs are hypotheses.
\leanref{BeyondBox/MarkedThreshold/Offers}{41}{BeyondBox.MarkedThreshold.HughesInput}
\leanref{BeyondBox/MarkedThreshold/Offers}{45}{BeyondBox.MarkedThreshold.DistributionInput}

Now set
\[
 b=dB+2p+1,\qquad w=\lfloor T^b\rfloor+1,\qquad
 j=\lfloor2(p+8)\log T\rfloor+1 .
\]
All fixed constants, including $K$, are at most $T$ eventually.
The elementary limit $(\log T)^m=o(T)$ for every fixed $m$ gives
$\log w\le T$, $j\le T$, and
$8(t-1)(4d\log T)^K\le T$.  In particular $P^2\le w\le Y$,
and the band product bound follows from $K\le T$.  For every
dyadic start $x$ the Hughes start parameter can be taken in $[T,16T]$
by the alignment argument, since $C_*\log\log x\le T$ eventually.
Also $(\log x)^B\le w\le\exp((\log x)^{1-\kappa})$.
The prime error on one window is at most $x/(2P^2)$ since
$\log x\ge T$ and its fixed error constant is at most $T$.
Summing over the starts costs at most $Y/P^2$.
\leanref{BeyondBox/MarkedThreshold/Threshold}{51}{BeyondBox.MarkedThreshold.eventually_ready}
\leanref{BeyondBox/MarkedThreshold/Offers}{53}{BeyondBox.MarkedThreshold.PrimeOffer.window}

For a nonempty designated piece $(a,2a]$ one has
$\log(2a)\ge T^4$.  The level $N=w^j$ satisfies
$\log N\le T^2$, so $N^3\le a$.  The maximal $\theta$ error is
at most $Ta/(\log a)^{p+6}$.  Including the reciprocal totient
factor proved in the marked comparison gives
\[
 \bigl(1+4(1+4\log N)(1+\log N)\bigr)
     \frac{Ta}{(\log a)^{p+6}}
 \le \frac{a\log 2}{2P}.
\]
In fact the parenthesized factor is at most $T^5/4$ and
$\log a\ge T$.  Also $2^j\ge T^{p+8}$ since $\log2\ge1/2$,
and $4(1+4\log w)\le T^2$.  This yields the required sieve
remainder, at most $1/P$.
\leanref{BeyondBox/MarkedThreshold/Progressions}{30}{BeyondBox.MarkedThreshold.level_cube}
\leanref{BeyondBox/MarkedThreshold/Progressions}{50}{BeyondBox.MarkedThreshold.progression_budget}
\leanref{BeyondBox/MarkedThreshold/Truncation}{59}{BeyondBox.MarkedThreshold.sieve_order_error}

Finally $64(1+\log Y)\le J$ and $(1+\log Y)^{(t+1)^2}\le J$.
These inequalities absorb the period, the number of designated
pieces and the pointwise bounds.  The Euler tail is at most $1/P$
in the displacement estimate since $w\ge P^2$.
Applying the finite comparison gives the claimed $15Y/L^r$ uniformly
over the partitions, the list choices and the two ranges.
The same $K$ works for the fine grid used for the coupling and the
three cells used to test any chosen subbox.
\leanref{BeyondBox/MarkedThreshold/Uniform}{55}{BeyondBox.MarkedThreshold.Frame.uniform}
\leanref{BeyondBox/MarkedThreshold/Main}{26}{BeyondBox.MarkedThreshold.eventual_marked}

\subsection*{Uniform construction for the localized Titchmarsh theorem}

\begin{theorem}
Assume the marked prime estimate with its progression estimate, the
Mertens product bound and the summatory Liouville estimate in
\leanref{BeyondBox/LocalAssembly/Uniform}{24}{BeyondBox.LocalAssembly.Inputs}. Fix an integer $k\geq1$, a nonzero integer $s$, real $D$,
$\eps>0$ and $0<\alpha_i\leq1/2$. For an integer $Q\geq1$ and positive
$M_i$, put
\[
 X_0=Q\prod_i M_i,\qquad L=\log X_0,\qquad
 V=\prod_i |I_i|,\qquad S=\sum_i\alpha_i.
\]
Suppose $\log M_i\geq L^{\alpha_i}$ and
$I_i\subseteq[M_i,2M_i]$ has length at least $M_iL^{-D}$.
The two labelled-factor estimates of the synthesis hold with error
$O(QVL^{-S+\eps})$. The summed absolute error in the joint law of
the signs and the valuations through $\exp(L^\rho)$ is
$O(QVL^{-S+k\rho+\eps})$ for $0\leq\rho<\min_i\alpha_i$.
The variation and coupling conclusions hold for
$0<\eta<1/16$ with $\rho+8\eta\leq\alpha_i$ for every $i$,
provided an admissible modulus occurs.
\end{theorem}

\begin{proof}
Here are the choices that make the finite comparisons simultaneous.
Use the actual modulus as an extra coordinate, with no bands.
Set $P=QV$, $a=2^{k+1}$ and $Y=\lceil4aX_0\rceil$.
All products lie between $X_0$ and $aX_0$. Once
$2|s|\leq X_0$, all shifted products lie in
$(X_0/4,2aX_0]$, covered by $k+4$ successive intervals of ratio two.
For large $L$ the starts have logarithms in $[L/2,2L]$ and
$L\leq\log Y\leq6L/5$.
This gives the common domain of the marked estimate and the two sieves.
See \leanref{BeyondBox/LocalAssembly/Envelope}{165}{BeyondBox.LocalAssembly.Envelope.comparable}.

The two band ranges in coordinate $i$ have consecutive endpoints
\[
 L^{\rho+\eta},\qquad L^{\alpha_i-2\eta},\qquad L^{\alpha_i-\eta}.
\]
Only complete dyadic log bands are used. They all lie below $\log Y$,
so the finite prime sets agree with the prime sets used by the sieves.
Within each range the lists are distinguished by the index modulo four.
A band in both ranges would satisfy
$2^{j+1}\leq L^{\alpha_i-2\eta}\leq2^j$.
Therefore all eight lists on one coordinate are disjoint.
An occupied band means exactly that at least one of its primes divides
the entry. Thus the primary failure event $F$ tests the first four lists
per coordinate and the double failure event $G$ tests all eight.
The reserve record has total row mass $\mathbf 1_{F\setminus G}$.
The integer count of complete bands in the first four lists gives
the same fair-coin product $B$ in both calculations.
See \leanref{BeyondBox/LocalAssembly/Bands}{98}{BeyondBox.LocalAssembly.first_iff},
\leanref{BeyondBox/LocalAssembly/Bands}{106}{BeyondBox.LocalAssembly.both_iff} and
\leanref{BeyondBox/LocalAssembly/Setup}{90}{BeyondBox.LocalAssembly.Setup.fair}.

Fix a desired mesh exponent $\delta\geq0$, and take
\[
 f=\lceil\delta\rceil+1,\qquad
 r=\lceil10+k(D+2)\rceil.
\]
The marked comparison gives one suppression count $K$ for all large
$L$ and every allowed partition with at most $L^f$ cells.
The three cells for each simultaneous choice of subboxes meet this
bound, as does the mesh with at most $2L^\delta+1$ cells.
The same comparison bounds both success discrepancies by $15Y/L^r$.
The three cell names are fixed even when the subbox changes, so the
label alphabet is common to the family of tests. Every deleted prime
exceeds $\exp(L^\rho)$, and the count $K$ recovers the lost sign.
This proves the required decoding property.
See \leanref{BeyondBox/LocalAssembly/Partitions}{69}{BeyondBox.LocalAssembly.Setup.decode}.

Write $N_i$ for the number of integers in $I_i$. Since
$(D+1)\log L\leq L^\eta/2$ eventually,
$M_iL^{-D}\geq2\sqrt{M_i}$ and $N_i\geq\sqrt{M_i}$.
One of $Q,M_1,\ldots,M_k$ has logarithm at least $L/(k+1)$.
The corresponding integer length has logarithm at least $L/(2k+2)$.
Interchange this coordinate with the modulus in the second sieve.
Every other tested length has logarithm at least
$L^{\alpha_i-\eta}L^\eta/2$. An untested modulus has length at least
one, including $Q=1$. After the interchange a genuine reserve family
still exists because $k\geq1$. The interchange preserves the product
of all integer lengths and the primary fair-coin probability.
The second sieve now gives
\[
  \sum_{t\in G}(\mu(t)+\nu(t))
     \leq e^{3L/4}+2^kPB L^{-\eta/2}.
\]
Here $\mu$ is the shifted von Mangoldt mass and $\nu$ is the integer
reference mass. The term $e^{3L/4}$ also covers the prime-power cost
in the overlap and in the change of arithmetic weight.
See \leanref{BeyondBox/LocalAssembly/Geometry}{113}{BeyondBox.LocalAssembly.both_bound} and
\leanref{BeyondBox/LocalAssembly/Scale}{83}{BeyondBox.LocalAssembly.overlap_power}.

For the reference on a subbox take $R=11+2k$,
$H_i=2|I_i|$ and logarithmic prime cutoff $L^{\alpha_i-2\eta}$
for coordinate $i$. Keep both the primes through $\exp(L^\rho)$ and
the initial primes through $\lceil L^{R+4}\rceil$ before projecting
to the observation. These sets are disjoint from the active primary
bands for large $L$. This also handles $\rho=0$.
For a subinterval of nonempty carrier its endpoints lie between the
outer endpoints, and the logarithm of the lower integer cut is at least
$\log M_i-1$. An empty carrier gives zero volume and zero count even
when its endpoints are unrestricted. The one-unit endpoint error
and $L^{R+1}\leq |I_i|$ imply the volume discrepancy is at most
$k2^k V L^{-(R+1)}$. The truncated Euler comparison bounds the singular
series by $2L$. Consequently each admissible modulus has reference
cost at most $(1+2k)2^k V L^{-R}$ for all subboxes.
The primary comparison keeps $B$ as a factor of its main error.
Summing with the actual singular series gives
\[
  \left|\nu(F)-BV\sum_q\mathfrak S(q)\right|
    \leq (1+k)2^k(1+C)\,PB L^{-\eta/3},
\]
where $C$ is the fixed block constant. Inadmissible moduli contribute
zero to both reference terms.
See \leanref{BeyondBox/LocalAssembly/Prices}{94}{BeyondBox.LocalAssembly.rounded_bound} and
\leanref{BeyondBox/LocalAssembly/First}{106}{BeyondBox.LocalAssembly.Setup.first_bound}.

Finally $X_0\leq PL^{kD}$, and the fair-coin lower estimate gives
\[
 X_0 L^{-10-k(D+2)}\leq PB L^{-\eta},\qquad
 L^{-10-2k}\leq B L^{-\eta}.
\]
All fixed constants in the preceding comparisons fit into the common
error scale $PBz$ with $z=L^{-\eta/4}$. The numerical normalization
condition $8Cz\leq1$ holds eventually. Thus the finite comparison
yields absolute variation error at most $(18+2C)CBz$ around $B$,
and the coupling misses the required relation with probability at
most $B+(18+2C)CBz$. This is
\leanref{BeyondBox/LocalAssembly/Synthesis}{48}{BeyondBox.LocalAssembly.records}.
The simultaneous subbox tests and projection to all uncapped atoms
give the absolute discrepancy bound $(14+4C)PB$. Choose $\eta$ small
enough that $3k\eta<\eps$ and use the order of $B$.
Setting $\rho=0$ gives the two scalar bounds. Taking three equal sides,
$Q=s=1$ and $\alpha_i=1/2$ yields the error
$O(Y_0^3(\log Y_0)^{-3/2+\eps})$ on $(Y_0,2Y_0]^3$.
The remaining endpoints are \leanref{BeyondBox/LocalAssembly/Synthesis}{67}{BeyondBox.LocalAssembly.joint_law},
\leanref{BeyondBox/LocalAssembly/Synthesis}{94}{BeyondBox.LocalAssembly.labelled_factors} and
\leanref{BeyondBox/LocalAssembly/Balanced}{45}{BeyondBox.LocalAssembly.balanced}.
\end{proof}

The analytic inputs are stated separately from this construction.
They refer to S.~D.~Hughes, \emph{Two-point Chowla and multiplicative
functions at shifted primes}, Theorems 12 and 36
(\url{https://arxiv.org/pdf/2612.15815v1}),
R.~C.~Vaughan, \emph{The Bombieri--Vinogradov theorem}, Section 1
(\url{https://personal.science.psu.edu/rcv4/Bombieri.pdf}),
J.~B.~Rosser and L.~Schoenfeld, \emph{Approximate formulas for some
functions of prime numbers}, Theorems 7 and 8
(\url{https://doi.org/10.1215/ijm/1255631807}), and
P.~Humphries, \emph{The distribution of weighted sums of the Liouville
function and P\'olya's conjecture}, Theorem 2.1
(\url{https://arxiv.org/pdf/1108.1524}).

\subsection{A density threshold for random products}

In \src{Random_Products} a prime allocated to one of two factors
suggests a binary digit. The abstract model allows arbitrary finite
digits and does not use arithmetic estimates. Let $Y_i>0$ be
independent and identically distributed with absolutely continuous
law, $\anE|\log Y_1|<\infty$, $\chi=-\anE\log Y_1>0$, and
$P_i=\prod_{j\le i}Y_j$, $P_0=1$. Independently choose digits from
a set $\anD\subset\R$ of size $M\ge2$ with joint law $\nu$. Consider
either series
\[
     \sum_{i\ge1} d_i P_{i-1},\qquad
     \sum_{i\ge1} d_i(P_{i-1}-P_i).
\]
The draft obtains a H\"older continuous density conditional on almost
every environment if every prefix of length $k$ has probability at
most $Ce^{-hk}$ with $h>\chi$. A positive value of this continuous
density gives an interval in the support. For two independent
constructions satisfying the prefix bounds with $h_i>0$, the condition
$h_1/\chi_1+h_2/\chi_2>1$ gives the same density conclusion for
$X_1+tX_2$ almost surely \emph{simultaneously} for all real $t\ne0$.

\begin{proposition}[The boundary of the interval criterion]
Subject to the positive density theorem above, the full digit image
contains a nondegenerate interval almost surely exactly when
$\log M>\chi$. Otherwise it has measure zero. For independent identically
distributed digits of largest atom $p_*$ the threshold for a bounded
density is $-\log p_*>\chi$.
\end{proposition}
\begin{proof}
For sufficiency take uniform digits or the stipulated product law.
For necessity take $s=\log M$ or $s=-\log p_*$, respectively, with
$s\le\chi$. Stop at the first $k$ for which $\log P_k+sk\le-A$.
This time is almost surely finite by the strong law for negative
drift, and by oscillation of a nondegenerate centred integrable
random walk at zero drift. Each length-$k$ cylinder lies in a
translate of an interval of length $P_kD_k$, where $D_k$ is the
diameter of the full tail image starting afresh. It is finite almost
surely by exponential decay, with a fixed distribution at the stopping
time by independence. The full image has measure at most
$M^kP_kD_k\le e^{-A}D_k$ in the first case. In the second, density
bounded by $B$ would force $p_*^k\le BP_kD_k$, hence $D_k\ge e^A/B$.
Let $A$ tend to infinity in probability and then take a countable
union over integer $B$.
\end{proof}

This addresses \href{https://arxiv.org/pdf/math/0502200\#page=20}{Question 1 of Peres, Simon and Solomyak} on the interval threshold. In the binary example of Arratia with
$Y=U^{1/\theta}$ and $U$ uniform on $(0,1)$ one needs
$\theta>1/\log 2$. The positive theorem allows substantial dependence
among digits. The following part of the proof explains why a prefix
condition suffices.

\begin{lemma}[Nested constraints]\label{an:nested}
Place $m$ independent samples from the digit law in rows. Write
$U_j$ for column $j$ and let $V_j=U_j$ or $V_j=U_j-U_{j-1}$ with
$U_0=0$. For nested spaces $H_1\subseteq\cdots\subseteq H_n$
in $\R^m$ and omitted positions $E\subseteq[1,n]$,
\[
 \Pr\{V_j\in H_j\text{ for }j\notin E\}
 \le C^m M^{m|E|}\exp\left(-h\sum_{j=1}^n\operatorname{codim}H_j\right),
\]
where the event uses $1\le j\le n$ and $C\ge1$.
\end{lemma}
\begin{proof}
Order the rows so that the first $\dim H_j$ coordinate functionals
form a basis of $H_j^*$ for every $j$. Independence persists under
enlargement, so extend the basis successively. For row $i$, positions
with $\dim H_j<i$ form a prefix of length $T_i$. Once the earlier
rows are fixed, at a constrained position the column entry of $V_j$
is determined. In the difference model the previous digit then fixes
the new digit. At most $M^{|E|}$ prefixes are feasible. Independence
between rows bounds the successive conditional costs by
$CM^{|E|}e^{-hT_i}$. Sum $T_i$ by columns to conclude.
\end{proof}

\subsection{Nested digit constraints and frequency profiles}

We prove the nested constraints lemma and the accompanying column and
volume estimates used in the random-product and divisor bands.
Fix a finite digit alphabet $D$ of cardinality $M>0$ and an injection
$v:D\to\R$.  A path of length $n$ has probability $w(u)$, and every
specified initial segment of length $t$ has probability at most
$C\exp(-ht)$, including $t=0$.  Here $h>0$ and $C\geq 1$.  Take $m$
independent copies as rows.  Write $V_k$ for column $k$ after applying
$v$, or for its difference with column $k-1$, keeping the first
column unchanged.  Indices in the formalization start at zero.  The set
$E$ of omitted columns is fixed.

\begin{lemma}
If $H_k\subset\R^m$ form an increasing family of linear subspaces, then
\[
 \PP(V_k\in H_k\text{ for }k\notin E)
 \le C^m M^{m|E|}\exp\left(-h\sum_k(m-\dim H_k)\right).
\]
\end{lemma}
\begin{proof}
For each $k$ select a set $S_k$ of coordinate functionals forming a
basis of the dual of $H_k$.  These sets can be nested.  Restricting a
linear relation to a smaller space preserves the relation, so a family
independent on the smaller space remains independent on the larger
one.  All the coordinates together separate points and hence span each
dual.  Extend the independent family at each stage.
\leanref{BeyondBox/DigitMatrix/Projection}{121}{BeyondBox.DigitMatrix.nested_projection}

Let $T_i$ count the levels where $i\notin S_k$.  Nesting makes these
the first $T_i$ columns.  For each such $k\notin E$ require only
that some vector in $H_k$ agree with $V_k$ at $i$ and throughout
$S_k$.  Its value at $i$ is determined by the values on $S_k$,
and every row $j\in S_k$ has $T_j<T_i$.  Given the rows of smaller
$T$, the entries at the omitted positions determine the entire
length-$T_i$ prefix by induction, including in the difference model.
Thus each row has conditional cost at most $M^{|E|}C\exp(-hT_i)$.
Summing in decreasing order of $T_i$ multiplies these bounds.
Double counting gives $\sum_iT_i=\sum_k(m-\dim H_k)$.
\leanref{BeyondBox/DigitMatrix/Rank}{23}{BeyondBox.DigitMatrix.prefix_cost}
\leanref{BeyondBox/DigitMatrix/Product}{57}{BeyondBox.DigitMatrix.sum_product_le}
\leanref{BeyondBox/DigitMatrix/Rank}{120}{BeyondBox.DigitMatrix.rank_bound}
\end{proof}

\begin{lemma}
Let $X_i$ be independent with respective probabilities $q_i$ on $D$,
and suppose $a_i(d)$ and $a_i(e)$ differ by more than $v_0-u_0$
whenever $d\ne e$.  If $\ell_i\le 1-q_i(d)$ for every $d$, then
\[
 \left(\sum_i\ell_i\right)
 \PP\left(u_0\le \sum_i a_i(X_i)\le v_0\right)\le 2\sqrt m .
\]
\end{lemma}
\begin{proof}
Let $S=\sum_i a_i(X_i)$ and let $F(S)$ be $1,0,-1$ according as
$S$ is to the left of, in, or to the right of the interval.
The claim is immediate for an empty interval.  Resample one digit
$X_i$ independently to $X_i'$, write $S'$ for the new sum and put
$Z_i=\operatorname{sgn}(a_i(X_i')-a_i(X_i))$.  Monotonicity and
separation give
\[
 {\bf 1}_{[u_0,v_0]}(S){\bf 1}_{X_i\ne X_i'}
 \le Z_i(F(S)-F(S')) .
\]
Exchanging $X_i,X_i'$ shows that the right side has expectation
$2\mathbb E[F(S)g_i(X_i)]$ where $g_i(X_i)=\mathbb E[Z_i\mid X_i]$.
The independent $g_i(X_i)$ are centered and bounded in absolute value
by one.  Their sum has second moment at most $m$.  Sum over $i$
and use Cauchy--Schwarz.  This direct proof also gives the uniform
digit estimate used in the divisor model.
\leanref{BeyondBox/DigitMatrix/Product}{26}{BeyondBox.DigitMatrix.exchange}
\leanref{BeyondBox/DigitMatrix/Scores}{121}{BeyondBox.DigitMatrix.covariance_le}
\leanref{BeyondBox/DigitMatrix/Column}{75}{BeyondBox.DigitMatrix.column_bound}
\end{proof}

\begin{lemma}
Suppose $\Delta>0$ is a lower bound on the distance between any
distinct digit values.  Set $b=h/(32M)$ and $\rho=h/(8M)$.
For all sufficiently large $m$ and then all sufficiently large $n$,
if $R>0$, $|\xi_i|\ge R$ and $|E|\le\rho n$, then
\[
 \PP\left(|V_k\cdot\xi|\le\Delta R/4
          \text{ for every }k\notin E\right)\le \exp(-bn\log m).
\]
\end{lemma}
\begin{proof}
We give an alternative to the prediction argument in the manuscript.
Put $\kappa=h/(16M)$ and $\delta=(\log m)/(8Mm)$.
For large $m$, $0<\delta\le 1/2$ and $2\delta M\le1$.
Take the conditional law $q$ of a digit given its prefix, using a
fixed point mass on prefixes of zero probability.  For an atom $x$
the weighted arithmetic--geometric mean inequality gives
\[
 x^{1-\delta}\le r(x)=x+2\delta(\sqrt{x}-x).
\]
Every path weight factors into its successive conditional probabilities,
also on paths of mass zero.  Bound its power $\delta$ by
$\exp(\delta(\log C-hn))$ and apply this estimate to the remaining
power of every conditional probability.
\leanref{BeyondBox/DigitMatrix/Tree}{107}{BeyondBox.DigitMatrix.transition_prod}
\leanref{BeyondBox/DigitMatrix/Paths}{23}{BeyondBox.DigitMatrix.path_cost}

For a single column at a given past put
$A_i=\sum_d(\sqrt{q_i(d)}-q_i(d))$ and
$T_i=\sum_dr(q_i(d))=1+2\delta A_i$.  Then $0\le A_i\le M$ and
$1\le T_i\le2$.  In particular the total new weight in a column is
at most $\exp(2\delta Mm)$.  If $\sum_i A_i\le2\kappa Mm$, this
improves to $\exp(4\delta\kappa Mm)$.
For every $d,e$ we have
\[
 (\sqrt{q_i(e)}-q_i(e))^2
 \le q_i(e)(1-q_i(e))\le 1-q_i(d).
\]
For $e\ne d$ the last inequality follows from
$q_i(e)+q_i(d)\le1$.  Thus $2\kappa A_i\le
 M(\kappa^2+1-q_i(d))$.  Since $r(x)\ge x$ on $[0,1]$, the
normalized law satisfies
\[
 1-\frac{r(q_i(d))}{T_i}\ \ge\ \frac{1-q_i(d)}2
 \ \ge\ \frac{\kappa(A_i-\kappa M)}M=:\ell_i.
\]
\leanref{BeyondBox/DigitMatrix/Tilt}{66}{BeyondBox.DigitMatrix.excess_loss}

If $\sum_i A_i\ge 2\kappa Mm$, then $\sum_i\ell_i\ge\kappa^2m$.
For a non-omitted column a one-digit change moves the sum by at
least $\Delta R$, while the interval width is $\Delta R/2$.
The previous digit in the difference model is fixed by the past.
The preceding lemma applied to the normalized laws bounds the
successful weight by
\[
 e^{2\delta Mm}\frac{2\sqrt m}{\kappa^2m}
 =\frac{2}{\kappa^2m^{1/4}}\le1
\]
for all sufficiently large $m$.  Consequently every non-omitted
column costs at most $\exp(4\delta\kappa Mm)$ in both cases.
\leanref{BeyondBox/DigitMatrix/TiltColumn}{54}{BeyondBox.DigitMatrix.tilt_column}
\leanref{BeyondBox/DigitMatrix/Trajectory}{88}{BeyondBox.DigitMatrix.factor_step}

Sum over columns from last to first and restore the whole-path factors.
The resulting log bound is
\[
 \delta m\bigl(\log C-hn+4\kappa Mn+2M|E|\bigr)
 \le -\delta mhn/4=-bn\log m
\]
as soon as $4\log C\le hn$.  All estimates are uniform in the
past.  This establishes the claimed quantifiers for either digit model.
\leanref{BeyondBox/DigitMatrix/Paths}{75}{BeyondBox.DigitMatrix.finite_anti_bound}
\leanref{BeyondBox/DigitMatrix/Anti}{67}{BeyondBox.DigitMatrix.anti_explicit}
\leanref{BeyondBox/DigitMatrix/Anti}{102}{BeyondBox.DigitMatrix.anti_bound}
\end{proof}

\begin{lemma}
Let $S\subset\R^m$ be finite, $B\ge0$, $J\ge0$ an integer and
$0<R\le\exp(B(J+1))$.  Write
\[
 H_j(\xi)=\operatorname{span}\{z\in S: |z\cdot\xi|\le e^{Bj}\}
 \qquad(0\le j<J).
\]
There are $O_{S,m}((J+1)^m)$ possible profiles $(H_j)_j$.
For each profile its region in $[-2R,2R]^m$ has volume at most
\[
 O_{S,m,B}\left(\exp\left(B\sum_{j<J}(m-\dim H_j)\right)\right).
\]
\end{lemma}
\begin{proof}
Adjoin the level $J$ with threshold $e^{BJ}$ and all unit vectors
available there.  Extend an independent subset of the defining
vectors to one spanning each successive space.  At the end enumerate
the selected basis by $b_1,\ldots,b_m$.  Its rows belong to the
fixed dictionary consisting of $S$ and the unit vectors.
Linear independence implies that the rows in $H_j$ are exactly
those selected by level $j$.
\leanref{BeyondBox/DigitMatrix/Profile}{86}{BeyondBox.DigitMatrix.adapted_basis}

For each row let $t_i$ count the indices $j<J$ with $b_i\notin H_j$.
The basis and the $m$ entry times $t_i\in\{0,\ldots,J\}$ determine
the profile.  Conversely a profile and a choice of basis determine
all the entry times.  Double counting gives
$\sum_i t_i=\sum_{j<J}(m-\dim H_j)$.  The bound
$|b_i\cdot\xi|\le 2e^B e^{Bt_i}$ holds also for unit vectors admitted
at the final level.
\leanref{BeyondBox/DigitMatrix/ProfileCount}{63}{BeyondBox.DigitMatrix.profiles_card}
\leanref{BeyondBox/DigitMatrix/ProfileCount}{87}{BeyondBox.DigitMatrix.profile_cover}

For a fixed basis with row matrix $A$ the volume bound is
$|\det A|^{-1}(4e^B)^m e^{B\sum_i t_i}$ by linear change of variables.
Sum over the finite set of possible nonsingular matrices.  This
argument applies to both the product model and the divisor model.
For the two product models one may take a common dictionary of columns
from $v(D)\cup(v(D)-v(D))$.  This includes the first digit and preserves
all three bounds since the chosen spaces enter both the rank and volume
estimates.
\leanref{BeyondBox/DigitMatrix/Profile}{27}{BeyondBox.DigitMatrix.V_mem_profile}
The formal proof uses the
\href{https://leanprover-community.github.io/mathlib4_docs/Mathlib/MeasureTheory/Measure/Lebesgue/Basic.html}{Mathlib formula for Lebesgue measure under a matrix map}.
\leanref{BeyondBox/DigitMatrix/Volume}{70}{BeyondBox.DigitMatrix.profile_volume_le}
\leanref{BeyondBox/DigitMatrix/Volume}{103}{BeyondBox.DigitMatrix.profile_volume}
\end{proof}

\subsection{Conditional Fourier bounds for the random product threshold}

The one-series density theorem needs a uniform bound on a dyadic band
moment. The simultaneous scaled-sum theorem needs an integrated bound
at every sufficiently large real radius, since the dilation of a dyadic
band can have any radius. We prove the common estimate here.

Let $P_0=1$ and $P_k=\prod_{i<k}Y_i$, where the multipliers are independent
and identically distributed with an absolutely continuous law on $(0,\infty)$.
Assume $\mathbb E|\log Y_0|<\infty$ and $\chi=-\mathbb E\log Y_0>0$.
Let $D$ be a finite subset of $\R$ with at least two elements. The digit law $\nu$ on
$D^{\N}$ has cylinder probabilities at most
$C e^{-hn}$ for words of length $n$, with $C\geq1$. Use either weights
$P_k$ or $P_k-P_{k+1}$, and write $\mu_P$ for the resulting projection of
$\nu$. We use $e(u)=\exp(2\pi i u)$ and
$\widehat\mu_P(t)=\int e(-tx)\,d\mu_P(x)$.

\begin{lemma}
Let $1\leq p<\infty$ with $\chi<ph$. For every sufficiently large integer
$m$ there is a block length $L$ with the following property. Condition on
the sequence $B$ of products of the consecutive length-$L$ blocks.
Write $\theta_B$ for the conditional path law and put
\[
 G_B(\xi)=\left|\int \prod_{i=1}^m\widehat\mu_P(\xi_i)\,d\theta_B(P)\right|,
 \qquad A_R=\{t\in\R:R\leq |t|\leq 2R\}.
\]
For almost every $B$, for all sufficiently large real $R$,
\[
 \int_{A_R^m}G_B(\xi)^p\,d\xi \leq R^{-12p}.
\]
\end{lemma}

\begin{proof}
Take $\chi<a<ph$ and $0<z<1$ with $(1-z)hp>a$.
Write $b,\rho$ for the constants in the digit matrix small-ball estimate,
$M=|D|$ and $\Delta$ for a positive separation between distinct digits.
Take $m$ sufficiently large for that estimate and for
$zb\log m\geq12a+6$. Choose $\eta>0$ with $3\eta\leq\rho$ and
$3m\eta\log M\leq1$. Next choose $L$ with $\eta L\geq1$ and
$e^{-aL}\leq\Delta/4$. Put $\delta=e^{-d}$, choosing $d>0$ so that
$d\eta\geq (mh+12a+5)L$.

In a single block the transformation
$(y_1,\ldots,y_L)\mapsto (s_1,\ldots,s_L)$,
$s_i=y_1\cdots y_i$, has differentiable inverse
$(s_1,s_2/s_1,\ldots,s_L/s_{L-1})$ on the positive orthant.
The inverse sends null sets there to null sets, so separating the endpoint
$s_L$ from the interiors $W=(s_i)_{1\leq i<L}$ gives an absolutely
continuous joint law. Disintegrate over the endpoint. The conditional law
$\kappa_u$ of $W$ has a density for almost every $u$.
In applying the finite-kernel absolute continuity theorem, one can replace
interior volume by any equivalent finite measure. Sample $\kappa_u$ by
a measurable function of $u$ and a uniform random variable. Pairing
independent endpoint and uniform sequences gives independent copies of
the joint block law. Thus conditionally on $B$ the interiors are independent
with laws $\kappa_{B_j}$. Reconstructing each path by
$P_{jL}=\prod_{r<j} B_r$ and $P_{jL+i}=P_{jL}W_{j,i}$ for $1\leq i<L$
gives a probability kernel with the required mixture law. Its paths satisfy
$P_{(j+1)L}/P_{jL}=B_j$ for every $j$ whenever all the block products are
positive. Thus its joint law with $B$ is the law of the path paired with
its observed sequence of ratios. Uniqueness of disintegration identifies
this kernel with $\theta_B$ outside a single null set.

For almost every $u$, the Riemann--Lebesgue lemma gives
\[
 \left|\int e(-v\cdot w)\,d\kappa_u(w)\right|\leq\delta
 \quad\text{whenever}\quad \max_i |v_i|>K(u).
\]
Indeed the operator norm of the linear form $v$ dominates each
$|v_i|$ by testing on a coordinate vector. Failure at any given cutoff is
measurable by continuity in $v$ and a countable dense subset. Dominated
convergence applied to the failure indicators gives one deterministic
cutoff $K$ with failure probability below $\eta/2$. By the strong law
the fraction of failures is eventually at most $\eta/2$. Also
$P_{jL}\exp(aLj)\to\infty$ since $\mathbb E\log B_0=-L\chi$.
For almost every $B$ and all sufficiently large integers $J$, at most
$\eta J$ of the first $J$ blocks fail either the Fourier bound or the
condition $P_{jL}\exp(aLj)>K$. Call the remaining blocks good.

Fix $\xi\in A_R^m$. Expand the product inside $G_B$ by taking $m$
independent digit paths. The multiplier path is common to all the rows.
By Fubini one can integrate first over the multiplier path and then take
absolute values. Let $U_k$ be column $k$ of the digit matrix, indexing
from $k=0$. Write $V_k=U_k$ or $U_k-U_{k-1}$ as appropriate, with
$U_{-1}=0$. Absolute summability of the multiplier path justifies the
shift of the second sum in the difference case. In detail, the strong law
gives an eventually geometric bound on $P_k$ with full probability,
which passes to almost every conditional law by disintegration.

Put $X_k=\xi\cdot V_k$, $J=\lfloor \log R/(aL)\rfloor$,
$n=LJ$ and $t_j=e^{aLj}$. For fixed rows the modulus of the inner average
is bounded by
\[
 \prod_{j<J}
 \left|\int e\left(-P_{jL}\sum_{i=1}^{L-1}X_{jL+i}w_i\right)
                    \,d\kappa_{B_j}(w)\right|.
\]
To see this, truncate the phase at the end of any block beyond $J$ and
factor its average. First positions give factors of modulus one. Each
extra block contributes a factor of modulus at most one. Passing to the
limit uses dominated convergence. This also accounts for dependence of
the digit tail on the initial digits.

Charge a good block if some interior $|X_{jL+i}|$ exceeds $t_j$. Each
charge saves a factor $\delta$. More than $\eta J$ charges give an upper
bound $\exp(-d\eta J)$. Otherwise omit the charged and the bad blocks
together with the first column of every block. There are at most $2^J$
choices of the omitted blocks, and the omitted column set $E$ has
$|E|\leq 2\eta n+J\leq3\eta n$. At every remaining column in block $j$,
\[
 |X_{jL+i}|\leq t_j\leq e^{-aL}R\leq\Delta R/4.
\]
In particular $V_{jL+i}$ lies in the profile space for that block.

For a fixed omission pattern take $Q$ to be the sum of the codimensions
of the profile spaces over all columns. Apply both digit estimates to the
same event and interpolate with weights $1-z,z$. With $q$ the event
probability, this gives
\begin{align*}
 q &\leq \bigl(C^m M^{m|E|}e^{-hQ}\bigr)^{1-z}
           \bigl(e^{-bn\log m}\bigr)^z \\
   &\leq \exp\{m\log C-(1-z)hQ-(12a+5)n\}.
\end{align*}
This computation is valid for dependent digits. The probability of a
prefix of the row matrix is the product of the row cylinder
probabilities, so each estimate applies directly to the finite prefix
law. Since $Q\leq mn$, the choice of $d$ bounds the many-charge term
by the same expression on every profile. Summing over the at most
$2^J$ patterns and using $J\leq n$ gives
\[
 G_B(\xi)\leq
 \exp\{1+m\log C-(1-z)hQ-(12a+4)n\}.
\]

The profile bound supplies at most $K_0(1+J)^m$ regions, each of
volume at most $K_0e^{aQ}$, with $K_0$ independent of $R$. One may
use measurable supersets of the same outer measure when integrating
the majorants. Since $p(1-z)h>a$, raising the last display to the
power $p$ absorbs the volume cost, and hence
\[
 \int_{A_R^m}G_B(\xi)^p\,d\xi
 \leq K_0^2(1+J)^m
       \exp\{p(1+m\log C-(12a+4)n)\}.
\]
Now $\log R<a(n+L)$ and any fixed polynomial in $J$ is eventually
dominated by $e^J$ times any fixed positive constant. This proves the
claim, with no restriction to dyadic radii. As $0\leq G_B\leq1$ and
the band has finite volume, $G_B$ belongs to $L^p(A_R^m)$ and its norm is
at most $R^{-12}$.
\end{proof}

\begin{corollary}
If $\chi<h$, there is a positive even $m$ such that almost surely in
the block products, for all sufficiently large dyadic $R$,
\[
 \sup_{x\in\R}\int
    \left|\int_{A_R} e(tx)\widehat\mu_P(t)\,dt\right|^m
    \,d\theta_B(P)\leq R^{-8}.
\]
\end{corollary}
\begin{proof}
Use the proposition with $p=1$. The band is real by negation symmetry,
so its $m$th absolute moment equals the integral of its $m$th power.
Expand over $m$ independent frequency variables, use Fubini, and
remove the common factor $e(x\sum_i\xi_i)$ after conditional averaging.
The resulting bound $\int_{A_R^m}G_B(\xi)\,d\xi$ is uniform in $x$.
The same set of endpoint sequences works for every $x$ because the
estimate for $G_B$ contains no spatial parameter.
\end{proof}

The conditional estimate is
\leanref{BeyondBox/RandomOscillation/Main}{29}{BeyondBox.RandomOscillation.eventually_endpoint_Lp}. Its mixture form
\leanref{BeyondBox/RandomOscillation/Main}{44}{BeyondBox.RandomOscillation.eventually_model_Lp} supplies both density
arguments. The dyadic corollary is
\leanref{BeyondBox/RandomOscillation/Main}{59}{BeyondBox.RandomOscillation.conditional_band_at_endpoints}.
The first changes of integration order are
\leanref{BeyondBox/RandomOscillation/Expansion}{74}{BeyondBox.RandomOscillation.moment_le_integral_G} and
\leanref{BeyondBox/RandomOscillation/Rows}{23}{BeyondBox.RandomOscillation.G_le_integral_rows}. The omission
argument is \leanref{BeyondBox/RandomOscillation/Blocks}{81}{BeyondBox.RandomOscillation.charge_dichotomy}.
The analytic inputs come from the Mathlib library,
\href{https://github.com/leanprover-community/mathlib4/blob/58f6e1abecd1dd1ec62c854c5c1d0aa266502bcf/Mathlib/Probability/Kernel/Disintegration/StandardBorel.lean}{disintegration on standard Borel spaces},
\href{https://github.com/leanprover-community/mathlib4/blob/58f6e1abecd1dd1ec62c854c5c1d0aa266502bcf/Mathlib/Probability/Kernel/Representation.lean}{measurable simulation of a kernel},
\href{https://github.com/leanprover-community/mathlib4/blob/58f6e1abecd1dd1ec62c854c5c1d0aa266502bcf/Mathlib/MeasureTheory/Function/Jacobian.lean}{null images under differentiable maps},
\href{https://github.com/leanprover-community/mathlib4/blob/58f6e1abecd1dd1ec62c854c5c1d0aa266502bcf/Mathlib/Analysis/Fourier/RiemannLebesgueLemma.lean}{the Riemann--Lebesgue lemma}
and \href{https://github.com/leanprover-community/mathlib4/blob/58f6e1abecd1dd1ec62c854c5c1d0aa266502bcf/Mathlib/Probability/StrongLaw.lean}{the strong law of large numbers}.

\subsection{Thresholds for random product series}

Let $D$ be a finite alphabet with distinct real values $v(d)$ and
$M=|D|\geq 2$. Let $Y_i$ be independent with a common absolutely
continuous law on $(0,\infty)$, with integrable logarithm and
$\chi=-\mathbb E\log Y_i>0$. Write $P_0=1$ and $P_j=Y_1\cdots Y_j$.
For a probability $\nu$ on digit paths define $\mu_P$ as its image under
\[
 d\longmapsto\sum_{j\geq 0}v(d_j)w_j,\qquad
 w_j=P_j\quad\hbox{or}\quad w_j=P_j-P_{j+1}.
\]
The strong law makes $\sum_j|P_j|$ finite almost surely. In particular,
the series converges uniformly on the compact digit space. Both the
image and the support of $\mu_P$ are compact. Write $[w]$ for a cylinder
and suppose
\[
 \nu([w])\leq C\exp(-hk)\qquad(w\in D^k,\ C\geq1).
\]
The interval problem for product weights was raised by Y.~Peres,
K.~Simon and B.~Solomyak in Section~7 of
\emph{Absolute continuity for random iterated function systems with
overlaps}, \url{https://arxiv.org/abs/math/0502200}.

\begin{theorem}
If $h>\chi$, almost surely $\mu_P$ has a globally H\"older continuous
density and its support contains a nondegenerate closed interval.
For two independent systems with $h_i>0$ and
$h_1/\chi_1+h_2/\chi_2>1$, the corresponding assertion holds for the
law of $X_1+tX_2$ simultaneously for every $t\neq0$, with a common
positive exponent. In particular the sum of the first support and $t$
times the second support contains an interval.
\end{theorem}
\begin{proof}
Use the conditional block estimates with
$A_R=\{\xi:R\leq|\xi|\leq 2R\}$ and
\[
 G(\boldsymbol\xi)=
 \left|\mathbb E\left[\prod_{j=1}^m\widehat\mu_P(\xi_j)
 \,\middle|\,\text{block products}\right]\right|.
\]
For $p\geq1$ with $ph>\chi$ they give
$\int_{A_R^m} G^p\leq R^{-12p}$ for all large $m$ and then all large
real $R$, with an onset depending on the block products. Select an even
$m>0$. In the single system take $p=1$. In the double system choose
$\delta$ strictly between $\max(0,1-h_2/\chi_2)$ and
$\min(1,h_1/\chi_1)$. Take $p=1/\delta$, $q=1/(1-\delta)$ and a common
$m$ for these two estimates. The kernels may depend on this choice of
$m$. The product of the mixing measures with the product kernel gives
the required joint environment law.

Write $F_R(x,t)$ for the inverse Fourier integral over $A_R$ for the
law under consideration. By symmetry it is real. Expanding the even
moment, Fubini and independence give
\[
 \mathbb E\bigl[|F_R(x,t)|^m \mid \text{block products}\bigr]
 \leq \int_{A_R^m}G_1(\boldsymbol\xi)G_2(t\boldsymbol\xi)\,d\boldsymbol\xi .
\]
For one system omit $G_2$. For $1/A\leq |t|\leq A$, changing variables
in the $q$-power integral gives exactly the factor $|t|^{-m}$
and replaces $R$ by $|t|R$. Its value is at most one for all
sufficiently large $R$ uniformly in this range. H\"older's inequality
therefore bounds the moment by $R^{-8}$ in both cases.
\leanref{BeyondBox/ProductDensity/Endpoint}{64}{BeyondBox.ProductDensity.joint_moments}

For $R=2^n$ use separate meshes with spacing at most $R^{-3}$ on
the direction range and on $[-B,B]$. Choose their representatives in
the prescribed sets, using a singleton for the unused direction in one
system. At most $(2A+1)(2B+1)R^6$ pairs suffice. Markov's inequality at
the level $R^{-1/m}$ costs at most $R^{-7}$ per pair. Summability over
$n$ and conditional Borel--Cantelli give eventual success on every mesh.
The event uses only countable unions and intersections, so it passes to
the mixture. Since the second support is compact, the band increment is
bounded by $L R^2(|x-y|+|t-u|)$ with $L$ finite for almost every sampled
pair. Mesh interpolation costs at most $2L/R$. Intersecting over the
integers $A,B$ now gives the required simultaneous decay without any
uncountable intersection of exceptional sets.
\leanref{BeyondBox/ProductDensity/Conditional}{77}{BeyondBox.ProductDensity.uniform_decay}

Adding the integral over $[-1,1]$ gives a locally uniformly convergent
dyadic series. To identify its real part $f$, test the truncations
against a smooth compactly supported $\phi$. Fubini transfers the
cutoff to $\widehat\mu\,\mathcal F^{-1}\phi$. Its absolute value
has an integrable majorant since the transform of a Schwartz function
is Schwartz. Removing the cutoff, applying Fubini again and using
Fourier inversion gives $\int\phi\,d\mu$. Approximate compact interval
indicators by smooth cutoffs supported on shrinking enlargements.
It follows that $\mu([a,b])=\int_a^b f$ for every $a\leq b$.
Continuity implies $f\geq0$, and these masses determine the measure.
Consequently $f$ vanishes outside the support and is positive on some
nonempty open interval.

For $\sigma=1/m$, increments at distance $s<1$ are bounded locally by
a constant times $\min(2^{-\sigma n},4^n s)$ in the $n$th band.
The two geometric sums split at $2^n$ comparable with
$s^{-1/(2+\sigma)}$ give exponent $1/(2m+1)$, including the endpoint.
The bound globalizes by clipping both arguments to a compact interval
containing the support in its interior. In the double system the sum of
the supports is compact and carries the full image law.
\leanref{BeyondBox/ProductDensity/Tests}{109}{BeyondBox.ProductDensity.truncation_tests}
\leanref{BeyondBox/ProductDensity/Interpolation}{75}{BeyondBox.ProductDensity.holder_tsum}
\leanref{BeyondBox/ProductDensity/Main}{32}{BeyondBox.ProductDensity.density}
\leanref{BeyondBox/ProductDensity/Main}{79}{BeyondBox.ProductDensity.sums}
\end{proof}

\begin{lemma}
Let $T$ preserve a probability measure and let $X\geq0$ be finite
and measurable. Suppose $Y$ is integrable, $\mathbb E Y\leq0$,
$\Pr(Y=0)=0$, $Y$ is independent of $X\circ T$ and
$X\leq e^Y(X\circ T)$ almost surely. Then $X=0$ almost surely.
\end{lemma}
\begin{proof}
First consider a finite measurable $g$ with
$g-g\circ T\leq Z$, where $Z$ is integrable and $\mathbb E Z\leq0$.
Clip both values to $[-n,n]$ and call their difference $d_n$.
Then $\mathbb E d_n=0$ and $d_n\leq |Z|$. Thus
$\max(d_n,Z-1)$ has nonnegative mean and absolute value at most
$|Z|+1$. Its limit has nonnegative mean and is at most $Z$, hence
equals $Z$ almost surely. This forces $g-g\circ T=Z$ almost surely.

The event $X>0$ is invariant modulo null sets by the inequality and
measure preservation. For each rational $a$, take
$g=\min(a,\log X)$, with $\log0=0$ at the origin, and
\[
 Z=Y\,{\bf1}_{\{X\circ T>0,\ \log(X\circ T)<a\}} .
\]
Independence implies $\mathbb E Z\leq0$. The inequality for $g$ holds
by the cap and the recursion, hence equality holds for all these caps
on one full-measure set. On $X>0$ a rational cap above both logarithms
gives $\log X-\log(X\circ T)=Y$. If the logarithms differ, a rational
cap strictly between them contradicts equality. Thus $Y=0$ on $X>0$
modulo null sets, proving the lemma.
\leanref{BeyondBox/ProductDensity/Balance}{116}{BeyondBox.ProductDensity.stationary_zero}
\end{proof}

\begin{corollary}
The full projected image contains an interval almost surely exactly
when $\log M>\chi$. Otherwise it is null almost surely. For iid digits
with largest atom $p_*$, a bounded density exists almost surely exactly
when $-\log p_*>\chi$.
\end{corollary}
\begin{proof}
Uniform or given iid digits yield the positive assertions. For $s\leq\chi$
put $U_k=\sum_{j\geq k}|P_j|$ and $X=\inf_k e^{sk}U_k$.
The shift of the iid multipliers gives
$X\leq e^{s+\log Y_1} X\circ T$ by dropping the initial candidate.
The preceding lemma applies since the shifted infimum is independent of
$Y_1$ and absolute continuity excludes the exceptional atom. Thus $X=0$,
including at equality.

Write $B=\sum_{d\in D}|v(d)|$. Each length-$k$ cylinder projects into an
interval of length at most $4B U_k$ in either model. At $s=\log M$ the
sum of these lengths is at most $4B e^{sk}U_k$. Taking the infimum
proves nullity. At $s=-\log p_*$ the heaviest cylinder has mass $e^{-sk}$.
A density bounded essentially by $L$ would give $1\leq4BL e^{sk}U_k$ for
every $k$, an impossibility.
\leanref{BeyondBox/ProductDensity/Infimum}{51}{BeyondBox.ProductDensity.ae_envelope_zero}
\leanref{BeyondBox/ProductDensity/Main}{38}{BeyondBox.ProductDensity.full_threshold}
\leanref{BeyondBox/ProductDensity/Main}{46}{BeyondBox.ProductDensity.iid_threshold}
\end{proof}

\begin{corollary}
For $Y_i=Z_i^{1/\theta}$ with independent uniform $Z_i$ on $(0,1)$
and $\theta>0$, the binary threshold is $\theta>1/\log 2$. This also
applies to the sums of the product points without the initial unit weight.
\end{corollary}
\begin{proof}
The law is absolutely continuous because the inverse power is differentiable
on $(0,\infty)$. Integration of $\log z$ gives $\chi=1/\theta$.
For the binary alphabet the full-image criterion therefore reads
$\log 2>1/\theta$. Removing the initial unit term gives a fresh series
scaled by $Y_1>0$. The density becomes $x\mapsto f(x/Y_1)/Y_1$, preserving
the H\"older exponent, and null images remain null under dilation.
\leanref{BeyondBox/ProductDensity/Main}{56}{BeyondBox.ProductDensity.binary_threshold}
\leanref{BeyondBox/ProductDensity/Main}{68}{BeyondBox.ProductDensity.poisson_points}
\end{proof}

\subsection{From the random model back to divisors}

Take $n$ uniformly up to $X$, $L=\log X$, $r\ge2$ a fixed integer.
Use the centered empirical law
\[
 \mu_n=\frac1{\tau(n^r)}\sum_{d\mid n^r}
                   \delta_{(\log d-(r/2)\log n)/L}.
\]
Let $V$ be the decreasing rearrangement of
$(1-U_i)\prod_{j<i}U_j$ for independent uniforms on $(0,1)$,
so $V$ has the Poisson--Dirichlet law of parameter one. Conditional
on $V$, let $f_V$ denote the density of $\sum_i D_i V_i$, with
independent uniform digits in $\{-r/2,1-r/2,\ldots,r/2\}$.
These weights come from successive differences of products and
$\chi=1$. Thus $M=r+1$ supplies a positive margin $\log M-1$.

The unconditional local theorem in \src{Divisor_Local_Law} supplies
its own proof of regularity. Couple the sorted logarithms of the
prime factors of $n$, with multiplicity and divided by $L$, to $V$
at $\ell^1$ distance tending to zero in probability. Such couplings
are supplied by the prime-factor approximation of Haddad and
Koukoulopoulos. For every such coupling and fixed
$0\le\delta<\log(r+1)-1$, $w=L^{-1-\delta}$, the conclusion is
\[
 \sup_{x\in\R}\left|\frac{\mu_n((x,x+w])}{w}-f_V(x)\right|
                    \longrightarrow 0\quad\text{in probability}.
\]
The supremum and the shrinking width require more than weak convergence.
An intermediate set of primes of exponent one controls dyadic Fourier
bands up to $L^{b_0}$, $1+\delta<b_0<\log M$. In the Poisson model
the weights are $Te^{-s}$ at rate-one points $s$. In a high even
moment, columns with small scalar product against the frequency vector
span nested spaces as the tolerance increases. Codimension $c$ costs
a factor at most $M^{-c}$ per uniform column by coordinate projection.
For small $c$ an antichain estimate on ordered digit choices supplies
a further alternative of order $m^{-1/2}$ for $m$ rows. These two
bounds pay for the volume of admissible frequencies. After the sieve
transfer the unused factors convolve with a probability measure,
which can only decrease the supremum norm of a smoothed band.

For the Erd\H os--Hooley maximum
$\Delta(m)=\sup_u\#\{d\mid m:u<\log d\le u+1\}$, taking the supremum
at $\delta=0$ gives $L\Delta(n^r)/\tau(n^r)\to\|f_V\|_\infty$ in law.
At $r=2$ set $h=L^{-\delta}$. Then
\[
 \frac{L}{h\tau(n^2)}
 \#\{a<b:(a,b)=1,\ ab\mid n,\ \log(b/a)\le h\}
             \ \longrightarrow\ f_V(0)\quad\text{in law}.
\]
Indeed reducing $d/n=b/a$ for $d\mid n^2$ gives $a\mid n$, $b\mid n$
by comparing prime exponents, hence $ab\mid n$. Conversely
$d=nb/a$ divides $n^2$ under these conditions. The draft proves
$f_V(0)>0$ almost surely separately. The endpoint
$\delta=\log(r+1)-1$ has no spare exponent for the band argument.
At $r=1$ even $\delta=0$ is outside its range.

\subsection{Dyadic tails for the divisor measure}

We prove the frequency estimate of C09 using prime counts in a
different range for each band. This permits an application of a
published Poisson approximation directly to primes at their exact
locations. All frequency cutoffs below are on the scale of the
normalized logarithm.

\begin{proposition}
Let $r$ be a positive integer, $M=r+1$ and $1<b<\log M$.
For $L=\log X$, take $n$ uniform on the positive integers at most
$X$ and let $\mu_n$ give equal weight to the centered positions
$(\log d-(r/2)\log n)/L$ for $d\mid n^r$.
Write $e(x)=\exp(2\pi i x)$,
\[
 A_R=\{t:R<|t|\le 2R\},\qquad
 F_R(\mu,x)=\int_{A_R}\widehat\mu(t)e(tx)\,dt .
\]
For every $\eps>0$,
\[
 \lim_{k_0\to\infty}\limsup_{X\to\infty}
 \PP\left\{\sum_{k\ge k_0,\ 2^k\le L^b}
             \|F_{2^k}(\mu_n,\cdot)\|_\infty>\eps\right\}=0.
\]
\end{proposition}

\begin{proof}
We use the following two estimates. First, Kevin Ford,
\emph{Joint Poisson distribution of prime factors in sets}, Theorem~1,
\url{https://arxiv.org/pdf/2006.12650}, applied with singleton prime
sets, compares the vector of divisibility indicators for any primes
in a finite set $P$ below or equal to $\exp U\le X$ to independent
Poisson counts $N_q$ of respective means $1/q$. Its total variation
bound implies the one-sided error
\[
 D\left(\sum_{q\in P}q^{-2}+U/L\right)
\]
for an absolute $D$. Here $U\ge\log 2$, the denominators of the
individual errors are at least one, and $u^{-u}\le u^{-1}$ for
$u=L/U\ge1$. Second, Adam J. Harper,
\emph{Almost sure large fluctuations of random multiplicative functions},
Number Theory Result~2,
\url{https://wrap.warwick.ac.uk/160749/7/WRAP-Almost-sure-large-fluctuations-random-multiplicative-functions-2021.pdf},
gives the following bounds for $\log 100\le a\le a'$ with absolute
$C\ge0,c>0$ and $t\ne0$. The sums are over primes with
$a<\log q\le a'$.
\[
 \left|\sum_q q^{-1}-\log(a'/a)\right|\le C,\qquad
 \left|\sum_q q^{-1}e(-t\log q)\right|
 \le \frac{C}{|t|a}+C(1+|t|)\exp(-c\sqrt a).
\]
The untwisted assertion uses zero shifts and the twisted assertion
absorbs $2\pi$ into the absolute constant. These two literature
inputs are \leanref{BeyondBox/DivisorPoisson/Inputs}{53}{BeyondBox.DivisorPoisson.Ford} and
\leanref{BeyondBox/DivisorPoisson/Inputs}{38}{BeyondBox.DivisorPoisson.Harper}.

\paragraph{Parameter choices.}
Fix $b<h<\log M$. Choose an even $m>0$ so large that
\[
 \frac{4}{\sqrt m}\le
 \exp\left(-h\left(\frac{24h+1}{\log M-h}+24\right)-1\right).
\]
Choose $1<\theta<h/b$ and $\theta^{-1}<z<1$.
Since $-\log z\le z^{-1}-1$, we have $\theta(z-1)<\log z$.
Set $B=d\theta$ and $A=dh$ for an integer $d$ large enough that
\[
 B-C\ge1,\qquad e^A>2,\qquad
 (B-C)(z-1)-d\log z\le -2(m+24).
\]
In particular $A>bB$.
\leanref{BeyondBox/DivisorPoisson/Rates}{47}{BeyondBox.DivisorPoisson.rates_nonempty}

\paragraph{Choice of primes.}
Take $R=2^k\le L^b$, $J=\lfloor\log R/A\rfloor$.
Of the indices $0\le j<J$ keep only those with
$(m+24)j\ge J$. For a retained index choose
\[
 P_j=\{q\text{ prime}:a_j<\log q\le a'_j\},\qquad
 a_j=L e^{-B(j+1)},\quad a'_j=L e^{-Bj}.
\]
All other $P_j$ are empty. The union $P$ is disjoint by blocks.
Every selected prime has logarithm at most
$U=L\exp(-BJ/(m+24))$ and greater than
$L e^{-BJ}\ge \exp((A/b-B)J)$.
Consequently the reciprocal mass $H_j=\sum_{q\in P_j}1/q$
lies in $[B-C,B+C]$ on each retained block for sufficiently
large $k$, uniformly in the allowed $X$. Also
\[
 \sum_{q\in P}q^{-2}\le J(B+C)\exp(-L e^{-BJ})\le e^{-J}.
\]
If $e^{Aj}<|u|\le mrR$, the twisted estimate with $t=u/L$
has $|t|a_j>e^{(A-B)j-B}$, which tends to infinity uniformly
in retained $j$. The factor $1+|t|$ is at most
$1+mr\exp(A(J+1))$, while $\sqrt{a_j}$ grows at least
exponentially in $J$. Thus, writing $\gamma=e^{-h(m+24)-1}$,
\[
 \left|\sum_{q\in P_j}q^{-1}e(-u\log q/L)\right|
 \le H_j\gamma .
\]
\leanref{BeyondBox/DivisorPoisson/Twists}{65}{BeyondBox.DivisorPoisson.Rates.Regime.twists}

\paragraph{One column of digits.}
Write $\mathcal D=\{i-r/2:0\le i\le r\}$,
$\phi_q(t)=M^{-1}\sum_{x\in\mathcal D}e(-tx\log q/L)$.
For $\xi\in A_R^m$ define
\[
 H(j)=\operatorname{span}\{v\in\mathcal D^m:
                  |v\cdot\xi|\le e^{Aj}\},
 \qquad c_j=m-\dim H(j).
\]
The fraction of columns meeting the displayed inequality is at most
$M^{-c_j}$ by an injective coordinate projection on $H(j)$.
It is also at most $4/\sqrt m$. Indeed $2e^{Aj}<R$, so changing
any one digit moves the scalar product by more than the admissible
width. Apply the one-column covariance estimate of C08 with
uniform digits and loss $1/2$ at each coordinate. The smaller
bound is at most $\exp(-h(c_j+24)-1)$, using the rank bound when
$c_j\ge(24h+1)/(\log M-h)$ and the choice of $m$ otherwise.
Expanding $\prod_i\phi_q(\xi_i)$ as the column average and using
$|v\cdot\xi|\le mrR$ gives on every retained block
\[
 \left|\sum_{q\in P_j}q^{-1}\prod_{i=1}^m\phi_q(\xi_i)\right|
 \le H_j\bigl(e^{-h(c_j+24)-1}+\gamma\bigr)
 \le H_j e^{-h(c_j+24)}.
\]
\leanref{BeyondBox/DivisorPoisson/Pressure}{62}{BeyondBox.DivisorPoisson.Rates.letter_average}

\paragraph{A finite Poisson calculation.}
Under the independent count model let $S_j=\sum_{q\in P_j}N_q$.
For complex $u_q$ of modulus at most one the multinomial formula gives
\[
 \int_{\{S_j=n\}}\prod_{q\in P_j}u_q^{N_q}\,d\PP
  =\frac{e^{-H_j}}{n!}
    \left(\sum_{q\in P_j}\frac{u_q}{q}\right)^n .
\]
In particular $S_j$ has Poisson distribution with mean $H_j$.
With $u_q=\prod_i\phi_q(\xi_i)$ the integral restricted to $S_j\ge d$
therefore has modulus at most $\exp(-A(c_j+24))$. On a retained
block the event $S_j<d$ has probability at most
$z^{-d}\exp(H_j(z-1))\le e^{-2(m+24)}$.
These calculations require only the finite discrete Poisson
laws, without a continuous point process at an intermediate stage.
\leanref{BeyondBox/DivisorPoisson/Poisson}{40}{BeyondBox.DivisorPoisson.counts_slice}
\leanref{BeyondBox/DivisorPoisson/Occupancy}{25}{BeyondBox.DivisorPoisson.norm_enough}
\leanref{BeyondBox/DivisorPoisson/Occupancy}{58}{BeyondBox.DivisorPoisson.low_occupancy}

\paragraph{Moment of a band.}
For each subset $s$ of retained indices take the event that exactly
the blocks in $s$ have $S_j<d$ among the retained blocks.
If $(m+24)|s|\ge J$ its probability is at most $\exp(-2J)$.
Otherwise the number of omitted or deficient blocks combined is
at most $3J/(m+24)$ for $J\ge m+24$.
Let $\nu$ denote the original probability restricted to this
event without renormalizing. The Fourier transform of the
selected digits is $\Phi_N(t)=\prod_{q\in P}\phi_q(t)^{N_q}$.
Independence and the calculation above show
\[
 \left|\int\prod_{i=1}^m\Phi_N(\xi_i)\,d\nu\right|
 \le\exp\left(-A\left(\sum_{j<J}c_j+20J\right)\right).
\]
Here each skipped block loses at most $m+24$ from the sum of
$c_j+24$. The geometric estimate in C08 bounds the frequency
volume for each fixed profile $(H(j))_{j<J}$ by
$K\exp(A\sum_{j<J}c_j)$, with at most $K(1+J)^m$ profiles.
The band integral $F_R(N,x)=\int_{A_R}\Phi_N(t)e(tx)\,dt$ is
real by conjugate symmetry. Expand its even moment, use Fubini,
and take absolute values after averaging in $N$ to obtain
\[
 \int |F_R(N,x)|^m\,d\nu
 \le K^2(1+J)^m e^{-20AJ}\le R^{-12}
\]
for all sufficiently large $k$, uniformly in $x$.
\leanref{BeyondBox/DivisorPoisson/Integral}{83}{BeyondBox.DivisorPoisson.Rates.eventually_moment}

\paragraph{Grid and transfer.}
On $[-R,R]$ use a grid of mesh $R^{-3}$ and at most $3R^4$
points. By Markov's inequality the $\nu$-measure of a grid
value exceeding $R^{-1/m}$ in modulus at some point is at most
$3R^4 R R^{-12}\le 3R^{-2}$. Sum over the at most $2^J$
patterns, using $2^J\le R$ for these terms and $2^J\le e^J$
for the rare patterns. The grid event thus costs at most
$3/R+e^{-J}$ in the independent model.

Transfer this grid event to prime divisibility indicators by Ford's
estimate. The probability that $q^2\mid n$ for some $q\in P$
is at most $\sum_{q\in P} q^{-2}$ by counting multiples.
In the integer model the selected digit sum is supported on
$[-r/2,r/2]$ since $\prod_{q\in P,\ q\mid n}q\le n$.
A translation of size $v$ changes a band integral by at most
$16\pi R^2 |v|$. For $|x|>R\ge r$ direct integration gives a
bound $8/R$, using
$|\int_{A_R}e(tu)\,dt|\le 4/|u|$ when $u\ne0$.
It follows that the supremum of the selected band on the good
event is bounded by $(9+16\pi)R^{-1/m}$.
For squarefree selected factors the remaining prime powers
supply independent centered digit laws in the full divisor
measure. Averaging translates against these laws contracts
each band supremum.
\leanref{BeyondBox/DivisorPoisson/Extract}{58}{BeyondBox.DivisorPoisson.divFT_contract}
\leanref{BeyondBox/DivisorPoisson/Arithmetic}{24}{BeyondBox.DivisorPoisson.grid_to_divisors}

In conclusion the probability that the full band exceeds the
last bound is at most
\[
 3/R+2 e^{-J} +D\left(e^{-J}+e^{-BJ/(m+24)}\right).
\]
This is summable in $k$ because $J=\lfloor k\log 2/A\rfloor$.
The deterministic bounds are also summable. Applying the union
bound to all $k\ge k_0$ with $2^k\le L^b$ proves the proposition.
\leanref{BeyondBox/DivisorPoisson/Tail}{97}{BeyondBox.DivisorPoisson.divisor_band_tail}
\end{proof}

\begin{lemma}
Fix $1<b<\log M$. There are an integer $B>0$ and $\sigma>0$ with
the following property. Take a rate-one Poisson process on the
positive half-line. Given its points take independent uniform
digits $D_s\in\mathcal D$. For any fixed $T>0$ let $\omega_R$
be the conditional law of
\[
       \sum_{s<B\lfloor \log R/(bB)\rfloor} T e^{-s}D_s .
\]
Almost surely for all sufficiently large dyadic $R$ one has
$\|F_R(\omega_R,\cdot)\|_\infty\le2R^{-\sigma}$.
\end{lemma}
\begin{proof}
Use the representation by independent Poisson counts of mean $B$
on the blocks of length $B$, with independent uniform positions
$Y_{ji}$ relative to the left endpoint, supplied in random order.
The standard identification with the Poisson
point process follows, for example, from G\"unter Last and Mathew
Penrose, \emph{Lectures on the Poisson Process}, Proposition~3.8,
\url{https://stoch.math.kit.edu/img/Last/lastpenrose2017.pdf}.
Changing the endpoint convention for a uniform position affects
only a null set.
\leanref{BeyondBox/DivisorPoisson/ProcessCounts}{31}{BeyondBox.DivisorPoisson.ProcessLaw}

Use the preceding choice of parameters with $C=0$. To make the block
length integral replace $d,B$ by $nd,\lceil nB\rceil$ with $n$
large. The strict inequality $bB<A=dh$ persists. Rounding up only
improves the bound at $z<1$. Use just the first
$J=\lfloor \log R/A\rfloor$ blocks. This is allowed because a digit
factor omitted from the Fourier transform can only increase the band
supremum. As in the integer proof, omit indices with $(m+24)j<J$.
In block $j$ keep the first $d$ positions if the count is at least $d$,
and none otherwise. This further omission has the same contraction
justification.
\leanref{BeyondBox/DivisorPoisson/IntegerRates}{23}{BeyondBox.DivisorPoisson.integral_rate}
\leanref{BeyondBox/DivisorPoisson/ProcessMarks}{83}{BeyondBox.DivisorPoisson.Rates.contract_blocks}

For a fixed candidate set of deficient blocks the retained array has
a deterministic shape. For any uniform position $Y$ on $[0,B]$
and $v\ne0$, integration by parts gives
\[
 \left|\mathbb E e(-v e^{-Y})\right|
    \le \frac{(B+2)e^B}{B|v|}.
\]
Indeed the derivative of $e^y e(-v e^{-y})$ is the same function
plus $2\pi i v e(-v e^{-y})$. When $|u|>e^{Aj}$,
$v=uTe^{-Bj}$ has modulus at least $T e^{(A-B)j}$. The displayed
bound is therefore at most $\gamma$ for all sufficiently large $k$
uniformly over retained $j$. The column estimate from the integer
proof applies again, now to the uniform average at a single position.
Each block with its $d$ independent positions gives the factor
$\exp(-A(c_j+24))$.
\leanref{BeyondBox/DivisorPoisson/UniformBlock}{23}{BeyondBox.DivisorPoisson.interval_phase}
\leanref{BeyondBox/DivisorPoisson/Location}{61}{BeyondBox.DivisorPoisson.Rates.location_slot}

Use the same count bound and the same profile volume calculation
as before. For a fixed set of fewer than $J/(m+24)$ deficient
blocks the grid failure probability for the specified array is
at most $3R^{-2}$. For larger sets the chance that all specified
blocks are deficient is at most $e^{-2J}$. This argument uses only
the two marginal laws of the counts and positions, because we sum
upper bounds over all patterns. The total exceptional probability
is again at most $3/R+e^{-J}$. The retained sum has support radius
at most $JdrT/2$, eventually at most $R/2$. The grid and
off-support bounds thus apply. By Borel--Cantelli the full band
is almost surely eventually bounded by
$(9+16\pi)R^{-1/m}\le2R^{-1/(2m)}$.
\leanref{BeyondBox/DivisorPoisson/ProcessAverage}{81}{BeyondBox.DivisorPoisson.Rates.eventually_process}
\leanref{BeyondBox/DivisorPoisson/Process}{87}{BeyondBox.DivisorPoisson.poisson_band}
\end{proof}

\subsection*{From Fourier bands to the local divisor law}

Fix $r\geq 2$, $M=r+1$, $L=\log X$ and $n$ uniform on
$\{1,\ldots,\lfloor X\rfloor\}$. Write $\tau(m)$ for the number of
positive divisors. Put
\[
 y_d=\frac{\log d-\tfrac12r\log n}{L},\qquad
 \nu_n=\frac{1}{\tau(n^r)}\sum_{d\mid n^r}\delta_{y_d}.
\]
Let $V$ be the decreasing rearrangement of the sticks
$(1-U_i)\prod_{j<i}U_j$ from independent uniform variables on $(0,1)$.
For the formal distribution, coordinate $k$ of the decreasing
rearrangement, starting with $k=0$, is the supremum over all sets of
$k+1$ indices of the minimum on that set. This is a countable
measurable formula. For distinct positive summable entries the number
of larger entries is a finite, injective rank. Enumerating these ranks
in increasing order gives a permutation realizing the formula.
Only the law of $V$ is needed on the space of the arithmetic coupling.
The sticks are successive differences of the products of the $U_i$,
and $\chi=-\int_0^1\log u\,du=1$. Thus $\log M>\chi$ for $r\geq2$.
Given these weights, let $\nu_V$ be the law of $\sum_i V_iD_i$ with
independent uniform digits $D_i$ in $\{-r/2,1-r/2,\ldots,r/2\}$.
Write $P_i$ for the prime factors of $n$ in decreasing order, with
multiplicity, padded by ones. The coupling condition is
\[
 \sum_i|\log P_i/L-V_i|\longrightarrow 0
 \quad\text{in probability}.
\]
This holds for the coupling of Haddad and Koukoulopoulos by Markov's
inequality. Their Theorem 1 bounds the expectation of the unscaled sum
by an absolute constant. The expectation bound enters as a named
hypothesis only for that instance.

\begin{theorem}
Assume the Ford and Harper estimates of the band argument. Under the
coupling condition, $\nu_V$ almost surely has a continuous density
$f_V$ supported on $[-r/2,r/2]$. For each
$0\leq\delta<\log M-1$ and $w=L^{-1-\delta}$,
\[
 \sup_{x\in\R}\left|\frac{\nu_n((x,x+w])}{w}-f_V(x)\right|
 \longrightarrow 0\quad\text{in probability}.
\]
All four choices of endpoints hold simultaneously.
\end{theorem}

\begin{proof}
First, the sticks have total mass one and are pairwise distinct almost
surely. Their partial sums telescope, hence their sum $S$ is at most
one. Prepending an independent uniform $u$ replaces $S$ by
$1-u+uS\geq S$ and preserves the distribution. The two values must
agree almost surely since their rational upper level sets are nested
with equal probabilities. Thus $S=1$. Equality of the first stick and
a fixed later stick prescribes a single value of $u$ given the tail.
The same observation after removing a finite prefix treats every pair.

For compact frequencies, fix a small $e>0$. Outside an event of
arbitrarily small probability there exists a finite prefix of weights
with remaining mass at most $e$ and all its successive gaps, including
the last gap to the next weight, greater than $3z$ for a deterministic
$0<z\leq e$. This follows by increasing unions as $z$ decreases.
When the matching error is at most $z$, all the corresponding prime
factors have multiplicity one. In a uniform divisor of $n^r$ the digits
on this prefix are independent and uniform. The residual integer has
logarithm at most $(e+z)L$. Both its centered contribution and the error
in replacing the prefix by the infinite digit series are bounded by
$r(e+z)/2$ each. The Lipschitz bound for complex exponentials gives
uniform convergence of characteristic functions in probability on
every fixed compact interval.

Choose $1+\delta<b<\log M$. Use dyadic bands
$2^j<|t|\leq 2^{j+1}$ and denote the supremum norm of the corresponding
inverse Fourier integral by $B_j$. The band bound controls
$\sum_{j\geq k,\ 2^j\leq L^b}B_j(\nu_n)$ in probability as $k$ grows.
Every fixed finite sum transfers to $\nu_V$ by compact frequency
convergence. The bad events for these finite sums increase with their
upper cutoff, so the same probability bound holds for the infinite
tail of $\nu_V$. In particular the series of norms is almost surely
summable. Adding the integral over $[-1,1]$ gives a uniformly convergent
series of continuous functions. Let $f_V$ be its real part.

Take a nonnegative smooth bump $\psi$ supported on $[-1,1]$ with
integral one. Use $\psi_l(x)=l^{-1}\psi(x/l)$,
$l=L^{-c}$ and $1+\delta<c<b$. Fourier inversion and Fubini bound
the error after averaging the last complete truncation by
\[
 \frac{\int_{\R}|t|^q|\widehat\psi(t)|\,dt}{l(lL^b)^q}.
\]
Choose an integer $q$ with $q(b-c)>c$. The bound tends to zero.
Averaging contracts each band in supremum norm. At a fixed lower
cutoff $2^k$ the inverse Fourier integral has a deterministic Lipschitz
constant depending only on $k$. The two tail bounds and compact
frequency convergence therefore give a uniform approximation of
$\nu_n*\psi_l(y)$ by $f_V(x)$ for all $|y-x|\leq w+l$ in probability.

For each window use the integrals over its enlargement and contraction
by $l$ at each end. They bound its mass from above and below regardless
of endpoint conventions. The extra relative length $2l/w$ tends to
zero. Applying the same argument to $\nu_V$ itself, with fixed
intervals and $l\to0$, identifies every half-open interval mass as
the integral of $f_V$. The approximants are nonnegative. The digit
bound gives the claimed support and hence integral one.
\end{proof}

\leanref{BeyondBox/DivisorProfile/Ranking}{110}{BeyondBox.DivisorProfile.pdProcess_order}
\leanref{BeyondBox/DivisorProfile/Coupling}{119}{BeyondBox.DivisorProfile.FactorCoupling.low}
\leanref{BeyondBox/DivisorProfile/Transfer}{105}{BeyondBox.DivisorProfile.summable_ae}
\leanref{BeyondBox/DivisorProfile/Density}{106}{BeyondBox.DivisorProfile.profile_density}
\leanref{BeyondBox/DivisorProfile/Main}{65}{BeyondBox.DivisorProfile.c09_local_law}
\leanref{BeyondBox/DivisorProfile/Main}{100}{BeyondBox.DivisorProfile.c09_max_error}

The band argument needs a strict intermediate exponent. At
$\delta=\log M-1$ there is no such exponent, and for $r=1$ even
$\delta=0$ is outside its range.

\begin{corollary}
Let $\Delta(m)=\sup_u\#\{d\mid m:u<\log d\leq u+1\}$.
Then $L\Delta(n^r)/\tau(n^r)$ converges in law to
$\sup_x f_V(x)$. For $r=2$ and $h=L^{-\delta}$,
\[
 \frac{L}{h\tau(n^2)}
 \#\{a<b:\gcd(a,b)=1,\ ab\mid n,\ \log(b/a)\leq h\}
 \ \longrightarrow\ f_V(0)
 \quad\text{in law},
\]
and $f_V(0)>0$ almost surely.
\end{corollary}

\begin{proof}
For $\Delta$ rescale the translates at $\delta=0$ and take suprema.
For ratios, reduce $d/n=b/a$ to lowest terms. The conditions
$d\mid n^2$ and $ab\mid n$ correspond bijectively, with inverse
$d=(n/a)b$. The required counts use the interval $(0,h/L]$.

The random digit law is invariant under reindexing. In stick order let
$g$ be the density from the independent remaining sticks after rescaling.
The first digit gives, by continuity,
\[
 3u f_V(0)=g(0)+g((1-u)/u)+g(-(1-u)/u).
\]
The zero event on the left implies $g(0)=0$ and the two events have
equal probability. They agree almost surely. Thus for almost every tail
with $g(0)=0$, both other values vanish for almost every $u$. Continuity
then forces $g$ to vanish everywhere, contradicting its integral one.
\end{proof}

\leanref{BeyondBox/DivisorProfile/Main}{79}{BeyondBox.DivisorProfile.c09_delta}
\leanref{BeyondBox/DivisorProfile/Main}{87}{BeyondBox.DivisorProfile.c09_ratios}
\leanref{BeyondBox/DivisorProfile/Stick}{138}{BeyondBox.DivisorProfile.stationary_positive}

\paragraph{Published inputs.}
The coupling estimate is Theorem 1 of T. Haddad and D. Koukoulopoulos,
\emph{On Arratia's coupling and the Dirichlet law for the factors of a
random integer}, \url{https://arxiv.org/abs/2406.09360}.
The prime estimates are specified in the band argument.

\subsection*{The critical window and logarithmic corrections}

\begin{proposition}
Let $r\geq 2$, $L=\log X$, $\lambda=\log L$ and $h=\log(r+1)$.
For every fixed $A\in\R$ take $w=L^{-h}\lambda^A$.
Assuming the classical Erd\H os--Kac theorem, for every $K>0$,
\[
 \liminf_{X\to\infty}\PP\left\{\sup_x
      \frac{\mu_n((x,x+w])}{w}>K\right\}\geq \frac12 .
\]
Thus the normalized suprema fail to be tight even after these
corrections. The case $A=0$ is the exact critical exponent.
\end{proposition}

\begin{proof}
Let $\omega(n)$ count distinct prime divisors and $\Omega(n)$ count
them with multiplicity. Each local factor $1+rk$ with $k\geq 1$
lies between $r+1$ and $(r+1)^k$. Hence
\[
 h\omega(n)\leq\log\tau(n^r)\leq h\Omega(n).
\]
The probability that some $d>B$ satisfies $d^2\mid n$ is at most
$\sum_{d>B}d^{-2}\leq 1/B$ for positive integers $B$. Otherwise
$n=d^2a$ with $a$ squarefree and $d\leq B$, so
$\Omega(n)-\omega(n)\leq 2\Omega(d)$ is bounded in terms of $B$.
The classical normal law for $\omega(n)$ therefore gives the same
standard normal limit for
$(\log\tau(n^r)-h\lambda)/(h\sqrt\lambda)$.

The event $w\tau(n^r)<1/K$ corresponds to a threshold
$(-\log K-A\log\lambda)/(h\sqrt\lambda)$ tending to zero, so its
probability tends to $1/2$. A window ending at the atom for $d=1$
has normalized mass at least $1/(w\tau(n^r))$. This proves the
claim. The continuous compactly supported profile in C09 has an
almost surely finite supremum, so uniform approximation in
probability is impossible.
\end{proof}

\leanref{BeyondBox/DivisorBoundary/Fluctuation}{50}{BeyondBox.DivisorBoundary.tau_gaussian}
\leanref{BeyondBox/DivisorBoundary/Main}{54}{BeyondBox.DivisorBoundary.large_peak}
\leanref{BeyondBox/DivisorBoundary/Main}{88}{BeyondBox.DivisorBoundary.no_corrected_law}

The named input is the distinct-prime specialization on page 738 of
P. Erd\H os and M. Kac, \emph{The Gaussian law of errors in the theory
of additive number theoretic functions}, Amer. J. Math. 62 (1940),
738--742, \url{https://www.renyi.hu/~p_erdos/1940-12.pdf}.
At a standard normal threshold $z$ their parameter is $z/\sqrt{2}$. Whether a larger deterministic correction or
a width adapted to the actual divisor count can restore a local
approximation remains a separate question.

\section{Uniform approximation with restricted prime factors}

A final application of multiplicative structure in
\src{Uniform_Littlewood} has a different quantifier. For a prime set
$S$ define
\[
 |n|_S=\prod_{p\in S}p^{-v_p(n)},\qquad
 U_S(Q,x,\gamma)=Q\min_{1\le n\le Q}|n|_S\|nx-\gamma\|.
\]
The height $Q$ is outside the minimum. A positive homogeneous limsup
here does not imply a positive infimum of $n|n|_S\|nx\|$.
The manuscript makes the following unconditional distinctions.

\begin{enumerate}
\item For one prime $p$, the set where
$\limsup_Q U_{\{p\}}(Q,x,0)>0$ is absolute winning. Along any prescribed
$Q_{j+1}\ge Q_j^{1+\eps}$ tending to infinity one may even require
a positive liminf on that sequence. Writing $n=p^e m$, $(m,p)=1$,
the forbidden interval about $a/n$ has radius $\delta/(Qm)$.
For $M\le m<RM$, two distinct centres are separated by at least
$1/(RQM)$ since their difference has denominator dividing
$p^{\max(e,e')}mm'\le QRM$. This enables a single deletion at the
corresponding scale of the absolute game.
\item For finite $S$ of size $s\ge2$, almost every $x$ satisfies
\[
 \sup_\gamma U_S(Q,x,\gamma)
       \ll_S(\log\log Q/\log Q)^{s-1}.
\]
For $0<c\le1$ the set where the limsup of this supremum is at
least $c$ has dimension at most $1-b_S c^{1/(s-1)}$, $b_S>0$.
The proof uses blocks of prime exponents to bound the probability
of missing an interval. In every nonempty open interval a set of
dimension one also has
$U_S(Q_j,x,0)\gg_S((\log Q_j)^{s-1}\log\log Q_j)^{-1}$
eventually along $Q_j=2^{3^j}$. These statements have different
quantifiers.
\item For positive lower relative density among the primes,
$U_S(Q,x,0)\to0$ for every real $x$, uniformly over shifts when
$x$ is irrational. For thinner sets, if $\|kx\|\gg_x k^{-\tau}$
with $\tau\ge1$ and there are $K>0$ integers in $[X/2,X]$ supported
on $S$, the deterministic estimate is
$\sup_\gamma U_S(X^2,x,\gamma)\ll_{x,\eps}
K^{-1}X^{1-1/(2\tau)+\eps}$. It uses products of two available
integers and separation of the frequencies in blocks of length
$X^{1/\tau}$.
\end{enumerate}

For finite $S$ of size $s\ge2$ the metric upper bound already uses
only supported integers. Under this restriction the power of
$\log Q$ is sharp. Summing one prime's geometric progression first
shows $\sum_{n\le Q,\ n\ {\rm supported}} n\ll_S Q(\log Q)^{s-1}$.
To hit every target at cost $t$ the intervals of radii $tn/Q$
around $nx$ must have total length at least one. Thus
$t\gg_S(\log Q)^{1-s}$. The homogeneous question for every $x$
when $S=\{2,3\}$ is still open here. A step toward it would be
a deterministic bound on the largest gap with
only logarithmically many available prime products. The finite-type
bound needs a power of $X$ many products, and the metric estimate
allows exceptional coefficients.

\subsection{Supported denominators and the worst shift}

Write $w_S(n)=(\prod_{p\in S,\ p\mid n} p^{v_p(n)})^{-1}$ and
$\|t\|=\operatorname{dist}(t,\Z)$. The mixed minimum and its two
worst-shift versions are
\[
 U_S(Q,x,\gamma)=\min_{1\le n\le Q}Qw_S(n)\|nx-\gamma\|,
 \qquad W_S(Q,x)=\sup_\gamma U_S(Q,x,\gamma),
\]
\[
 V_S(Q,x)=\sup_\gamma
   \min_{\substack{1\le n\le Q\\p\mid n\Rightarrow p\in S\ \text{for prime }p}}
       (Q/n)\|nx-\gamma\|.
\]
We have $W_S\le V_S$ since $w_S(n)=1/n$ on supported integers.
These comparisons are in \href{https://github.com/pissedmf/box-congruences-and-reciprocal-moments/blob/b843a3fbdd6b892d894d463fef1b7af3d9ab2db4/box-congruences-and-moments/lean/BeyondBox/UniformLittlewood/Base.lean}{\src{BeyondBox.UniformLittlewood.Base}}
and \leanref{BeyondBox/UniformLittlewood/Base}{21}{BeyondBox.UniformLittlewood.Supported}.

\begin{proposition}
For $S$ finite of size $d+1$, every $x$ satisfies
$V_S(Q,x)\ge 1/(8(4\log Q)^d)$ for $Q\ge e$.
At each $x$ satisfying the supported upper estimate
$V_S(Q,x)\ll(\log\log Q/\log Q)^d$ eventually,
\[
 \lim_{Q\to\infty}\frac{\log V_S(Q,x)}{\log\log Q}=-d.
\]
\end{proposition}

\begin{proof}
For the lower estimate write $n=vr^i$ using any one allowed prime $r$.
If $H=\lfloor\log_2\lfloor Q\rfloor\rfloor+1$, at most $(H+1)^d$
values of $v$ occur, by the range of each remaining exponent.
The sum over $i$ for fixed $v$ is at most twice the largest term.
Hence the total sum of supported $n\le Q$ is at most $2QD$, where
$D=(4\log Q)^d$ since $H+1\le4\log Q$.
The balls about $nx$ of radii $n/(8DQ)$ on the unit circle
have total length at most $1/2$. An uncovered target gives the
claimed lower bound. Taking logarithms and using
$\log t/t\to0$ for $t=\log\log Q$ proves the limit in
\leanref{BeyondBox/UniformLittlewood/LogRate}{208}{BeyondBox.UniformLittlewood.supported_exponent}.
\end{proof}

\subsection{Sparse heights}

\begin{theorem}
Let $S$ contain $d+1$ primes, $d\ge1$, and put $Q_j=2^{3^j}$.
Every open interval of positive length contains a set of Hausdorff
dimension one on which, for all sufficiently large $j$,
\[
 U_S(Q_j,x,0)\ge
 \frac{c_d}{(\log Q_j)^d\log\log Q_j},
 \qquad c_d=\frac{1}{4096\cdot 4^d\cdot64(d+4)} .
\]
\end{theorem}

\begin{proof}
Fix $p\in S$ and write each denominator as $v p^i m$, with
$v$ supported on $S\setminus\{p\}$ and $m$ coprime to $S$.
At height $Q_j$, there are at most $D_j=(3^j+1)^d$ values of $v$.
Use the threshold
\[
 \delta_j=\frac{1}{4096\,D_j\,16(d+4)(j+1)} .
\]
A smaller value forces $x$ to lie within $\delta_j/(Q_jm)$
of a rational centre $a/(vp^im)$.
Assign this exclusion to $k=\lfloor\log_2(Q_jm)\rfloor$.
The bands $3^j\le k\le 2\cdot3^j$ are disjoint, so each $k$ uses
at most one $j$. After multiplication by $2^k$, the radius is at
most $\delta_j$. Two distinct centres for the same $v$ have
scaled separation at least $1/2$ by the common-denominator bound
\leanref{BeyondBox/PowerProbability/Separation}{58}{BeyondBox.PowerProbability.separation}.
Indeed $m<2^{k+1}/Q_j$ throughout the slice.
The resulting forbidden set at scale $k$ is denoted by $P_k$.

At a binary depth $n\ge 8(d+4)$ consider a window of
$L=8(d+4)(\lfloor\log_2 n\rfloor+1)$ scales, and set $B=2^L$.
Divide each surviving interval into $B$ children, then each child
into $B'$ grandchildren using the next window width, so $B'\ge B$.
If $k=n+t$ is active with $0\le t<L$, then
\[
 4096 D_j L\le B,\qquad 4096 D_j L\delta_j\le1 .
\]
For the first inequality put $r=\lfloor\log_2 n\rfloor+1$.
Then $3^j+1\le(n+1)^2\le 2^{2r}$ and $L\le2^{L/2}$.
For the second use $n\le2\cdot3^j$ to get $L\le16(d+4)(j+1)$.
These bounds permit windows crossing either end of a band.

Write $M=BB'$, $q=2^t$. In coordinates multiplied by $2^k$ the
ancestor has length $q$ and the tiles have length $q/M$.
For one $v$, choose a witnessing centre for each marked tile.
There are at most $15q$ distinct choices by spacing, since the
centres lie within $1+q/M$ of the ancestor.
The tile indices attached to one centre lie within
$1+M\delta_j/q$ of one real index, so there are at most
$5+2M\delta_j/q$ of them. The count is therefore at most
$80(q+M\delta_j)$ per $v$.
Summing over $v,t$ gives at most $M/16$ marked grandchildren
by the two inequalities above. This is
\leanref{BeyondBox/UniformLittlewood/Window}{46}{BeyondBox.UniformLittlewood.marks_window}.

Keep children unmarked by the preceding window and with at most
$B'/4$ marked children of their own. Each requirement discards
at most $B/4$ children. The first requirement is empty initially.
Retain alternate children in the ordered list of survivors,
using exactly $D=B/4$ of them.
Every path has a common point by nested closed intervals,
and that point avoids the exclusions of each window two steps later.

To compute dimension, fix $0<s<1$ and start sufficiently late
that $D\ge B^s$ at every step. Use digits obtained by dividing
$[0,1)$ into $D$ equal pieces at this step, with the usual rescaling
of each piece to $[0,1)$. Choose a path point $y(x)$ for each input
$x$. If the current digits differ by $a\ge1$, the input difference
at that step is at most $2a/D$. The output difference, scaled
by the parent length, is at least $a/B$ by the alternate ranks.
Thus the input difference is at most eight times the $s$-th power
of the scaled output difference. If the digits agree, the same
inequality passes to the parent using $D\ge B^s$.
After $m$ equal digits an additive remainder $2^{-m}$ suffices,
as each radix is at least two. Letting $m\to\infty$ proves
injectivity and gives an $s$-H\"older inverse onto $[0,1)$.
The image has dimension at least $s$. Arbitrarily late initial
cells fit in the prescribed interval, and $s$ is arbitrary.
Finally $3^j+1\le4\log Q_j$ and $j+1\le4\log\log Q_j$ for $j\ge5$.
This proves \leanref{BeyondBox/UniformLittlewood/Dimension}{170}{BeyondBox.UniformLittlewood.sparseHeights}.
\end{proof}

\begin{proposition}
There exists $x$ such that
\[
 \limsup_Q U_{\{2\}}(Q,x,0)>0\qquad\text{and}\qquad
 \inf_{m\ge1} m w_{\{2\}}(m)\|mx\|=0 .
\]
\end{proposition}

\begin{proof}
Repeat the sparse construction with $S=\{2\}$.
Now there is a single family of centres per slice, so one can
take the fixed width $L=16$ and threshold $2^{-16}$.
Indeed $4096\cdot16=2^{16}$, so both window inequalities hold.
Start with $[0,1]$ and take the leftmost surviving child at
each step. A common point $x$ on this path satisfies
$U_{\{2\}}(Q_j,x,0)\ge2^{-16}$ at every stage.
The minimum is bounded above by one by taking the largest
power of two at most $Q$.

The open gaps between $2\cdot3^j$ and $3^{j+1}$ in the
binary depth contain arbitrarily long strings of whole windows.
Whenever the current and previous windows both lie in a gap,
there is no exclusion and the chosen child is the leftmost
of all $2^{16}$ children. For any $m$ there is thus a depth
$n$ at which $m$ consecutive such choices begin. The left
endpoint there is $a/2^n$ with $a$ integral, and
$0\le 2^n x-a\le2^{-16m}$. Taking denominator $2^n$, whose
mixed weight is $2^{-n}$, proves the zero infimum.
See \leanref{BeyondBox/UniformLittlewood/Ordinary}{156}{BeyondBox.UniformLittlewood.distinct_quantifiers}.
\end{proof}

\subsection{A uniform bound from the number of available products}

\begin{proposition}
Suppose $\|kx\|\ge c k^{-\tau}$ for $k\ge1$, where $c>0$ and
$\tau\ge1$. Let $A$ be the supported integers in $[X/2,X]$ and
$K=\#A>0$. For every $\eps>0$,
\[
 W_S(X^2,x)\ll_{c,\tau,\eps} K^{-1}X^{1-1/(2\tau)+\eps}.
\]
The constant is independent of $S$.
\end{proposition}

\begin{proof}
We can take $0<c\le1$. Put $a_0=1-1/(2\tau)+\eps$,
$B=X^{1/\tau}$ and $W=X/c$. For $1\le H\le X$ and
$e(t)=\exp(2\pi i t)$ define
\[
 F_h=\sum_{a,b\in A}e(h(abx-\gamma)),\qquad
 T=\{1,\dots,H\}\times A,\qquad m(h,b)=hb .
\]
Multiplying by phases that make $F_h$ nonnegative and absorbing
$e(-h\gamma)$ into their coefficients gives
\[
 \sum_{h\le H}|F_h|=
 \left|\sum_{a\in A}\sum_{u\in T} z_u e(a m(u)x)\right|,
 \qquad |z_u|\le1 .
\]
Cauchy--Schwarz over $a$, extending the resulting sum of squares
to $0\le a<N=\lfloor X\rfloor+1$, and expansion give
\[
 \Big(\sum_{h\le H}|F_h|\Big)^2
 \le K\sum_{v,u\in T} D_N\big((m(u)-m(v))x\big),\qquad
 D_N(t)=\left|\sum_{a=0}^{N-1}e(at)\right|.
\]
This is the application of \leanref{BeyondBox/UniformLittlewood/Bilinear}{54}{BeyondBox.UniformLittlewood.trig_bound}.

We bound the sum over $u$ with $m(v)x$ replaced by any $y$.
For $m=m(u)$ write $t=mx-y$ and let $t_0$ be its representative
of least absolute value. Sort $u$ by the triple
\[
  \big(\lfloor m/B\rfloor,\ \mathbf 1_{t_0\ge0},\
                    i=\lfloor W|t_0|\rfloor\big).
\]
Two entries with this triple have equal products. Otherwise
$0<|m-m'|<B$ implies
$\|(m-m')x\|\ge c/X=1/W$, whereas the signed bins put
the representatives less than $1/W$ apart.
Each triple thus occurs at most $d(m)$ times, where $d(m)$
counts divisors, since $h$ determines $b$. For
$\delta=\min(1,\eps/2)$ we use
$d(m)\ll_\delta m^\delta\le X^{2\delta}$, proved in
\leanref{BeyondBox/Tail/Divisor}{44}{BeyondBox.Pairs.Tail.pointwise}.

The geometric sum gives $D_N(t)|t_0|\le1$ by the chord bound
$|e(t)-1|\ge4|t_0|$. Together with $D_N(t)\le N\le2W$
this gives $D_N(t)\le2W/(1+i)$.
There are at most $2HX^{1-1/\tau}$ first coordinates and
$i\le\lfloor W\rfloor$. Summing the reciprocal weights and
using $\log(2+W)\ll_{c,\delta}X^\delta$ yields
\[
 \sum_{u\in T}D_N(m(u)x-y)
   \ll_{c,\delta} H X^{2-1/\tau+3\delta}
   \ll_{c,\delta} H X^{2a_0}.
\]
As $\#T=HK$, we obtain
$\sum_{h\le H}|F_h|\le C HK X^{a_0}$
for a constant $C\ge1$, uniformly in $\gamma$.
See \leanref{BeyondBox/UniformLittlewood/RowCost}{154}{BeyondBox.UniformLittlewood.row_bound} and
\leanref{BeyondBox/UniformLittlewood/Bilinear}{132}{BeyondBox.UniformLittlewood.average_bound}.

Put $Y=K/(12 C X^{a_0})$, so $0<Y\le X$.
If $Y<2$ every pair has distance less than $1/Y$.
Otherwise, if all distances were at least $1/Y$,
Vaaler's Corollary~21 would give
\[
 K^2\le6\sum_{h\le\lfloor Y\rfloor}|F_h|\le K^2/2,
\]
a contradiction. This use of the interval estimate is implemented
by \leanref{BeyondBox/Vendor/Interval}{345}{card_le_six_mul_sum_fourierChar_of_dist_ge} in
\href{https://github.com/pissedmf/box-congruences-and-reciprocal-moments/blob/b843a3fbdd6b892d894d463fef1b7af3d9ab2db4/box-congruences-and-moments/lean/BeyondBox/Vendor/Interval.lean}{\src{BeyondBox.Vendor.Interval}}.
The hit supplies a supported $ab\in[X^2/4,X^2]$.
Its cost is at most $4/Y$, proving
\leanref{BeyondBox/UniformLittlewood/Effective}{109}{BeyondBox.UniformLittlewood.deterministic}.
\end{proof}

For $\tau\ge1$ and $\eps>0$ the power of $X$ in the numerator
is at least $1/2$. For finite $S$ of size $d+1$, the sum of
supported integers up to $X$ bounds $KX/2$ from above.
Consequently $K\le4(4\log X)^d$, in particular $K\le16\log X$
for two primes. Any fixed positive multiple of the displayed
upper bound stays at least as large as that multiple once $X$
is large and $K>0$. This limitation of the estimate, recorded in
\leanref{BeyondBox/UniformLittlewood/Limitation}{72}{BeyondBox.UniformLittlewood.finite_supply}, leaves the
homogeneous problem for every real coefficient with $S=\{2,3\}$
open here. The worst-shift metric statement genuinely needs exceptions.
At $x=0$ the shift $1/2$ costs at least $1/2$ for every denominator
because $Qw_S(n)\ge1$. See
\leanref{BeyondBox/UniformLittlewood/Limitation}{94}{BeyondBox.UniformLittlewood.zero_exception}.

The interval estimate is Corollary~21, equation~(8.5), in
J.~D.~Vaaler, \emph{Some extremal functions in Fourier analysis},
Bull.\ Amer.\ Math.\ Soc.\ (N.S.) \textbf{12} (1985),
\url{https://doi.org/10.1090/S0273-0979-1985-15349-2}.
The existing Lean development adapts the
\href{https://www.cslib.io/cslib-frontier/CslibFrontier/Foundations/Analysis/SpecialFunctions/BeurlingSelbergVaaler.html}{Cslib Frontier formalization}.

\subsection{Uniform Littlewood minima and products near the height}

Write $\|t\|$ for distance to the nearest integer. For a set $S$ of primes let $w_S(n)=\prod_{p\in S}p^{-v_p(n)}$ and set
\[
 U_S(Q,x,\gamma)=\min_{1\le n\le Q} Q w_S(n)\|nx-\gamma\|,\qquad
 W_S(Q,x)=\sup_\gamma U_S(Q,x,\gamma).
\]
Only primes dividing $n$ contribute to the product. Write $W_S^*$ for the
worst target when the minimum uses only integers supported on $S$.
For these integers $w_S(n)=1/n$.

\begin{lemma}
Fix $v,p>0$ in $\N$. For positive integers $m<H$ and $n=vp^i m\le Q$,
the distinct fractions $a/n$ with $a\in\Z$ have separation at least
$1/(QH)$.
\end{lemma}
\begin{proof}
For $i\le i'$ use the common denominator $vp^{i'}m'm=n'm<QH$.
Its product with a nonzero difference of the two fractions is a nonzero
integer. Interchanging the fractions covers the other order.
\leanref{BeyondBox/PowerProbability/Separation}{58}{BeyondBox.PowerProbability.separation}
\end{proof}

\begin{theorem}
For a prime $p$ and a sequence $Q_j\to\infty$ with
$Q_{j+1}\ge Q_j^{1+\eps}$ eventually for some $\eps>0$, the set
\[
 \{x:\liminf_j U_{\{p\}}(Q_j,x,0)>0\}
\]
is absolute winning. The set with positive limsup over all real heights is
also absolute winning.
\end{theorem}
\begin{proof}
Let $0<\beta<1/3$, $R=2/\beta$, $a=1/(10R)$ and $\delta=\beta^2a/2$.
First assume that successive heights in a tail satisfy $Q'\ge RQ^2$
and $Q\ge1$. At a turn with Bob's radius $\rho$ use a pair
$(Q,M)$, $M=R^i\le Q$, if
\[
 \beta a<\rho QM\le a.
\]
There is at most one such pair. In one stage the scales $QM$ are spaced
by a factor $R$, and the last scale is at most $Q^2$.
For this pair consider the rational centers of the lemma with $v=1$,
$M\le m<RM$, within $(1+\beta/2)\rho$ of Bob's center.
At most one exists since $2(1+\beta/2)aR<1$. Delete the closed interval
of radius $\beta\rho$ about this center if it exists, and otherwise about
Bob's center. In either case the next radius is at most $(1-\beta/4)\rho$
by nesting and disjointness.

For each sufficiently large height, every threshold $a/(QM)$ starts
below the initial radius. Its first crossing satisfies the displayed
test since consecutive radii have ratio at least $\beta$.
If a surviving point $x$ had cost less than $\delta$ at some $n=p^i m$
with $p\nmid m$, it would satisfy
$|x-v'/n|<\delta/(Qm)$ for some integer $v'$.
Choose the block $M\le m<RM$. The last radius bound for the forbidden
interval is below $\beta\rho/2$ at the crossing. Thus its center was
considered and the deletion removed $x$, a contradiction.

For the stated growth choose $h$ with $(1+\eps)^h>3$.
Each residue class modulo $h$ eventually has successive heights
$Q'\ge Q^3$. Run its rule with parameter $\beta^h$ on turns in that
class. The actual deletion contains its prescribed deletion, and the
radius after $h$ turns is at least $\beta^h$ times the starting radius.
The nested closed intervals have a common point. Every such point satisfies
all $h$ lower bounds, whose minimum is positive. Taking $Q_j=2^{2^j}$
gives the limsup assertion.
\leanref{BeyondBox/PowerProbability/Interleaving}{67}{BeyondBox.PowerProbability.interleave}
\leanref{BeyondBox/PowerProbability/Winning}{36}{BeyondBox.PowerProbability.single_liminf}
\leanref{BeyondBox/PowerProbability/Winning}{48}{BeyondBox.PowerProbability.single_limsup}
\end{proof}

The game uses the interval rules in C.~T. McMullen,
\emph{Winning sets, quasiconformal maps and Diophantine approximation},
equations (1.4)--(1.5),
\url{https://people.math.harvard.edu/~ctm/papers/home/text/papers/winning/winning.pdf}.
Alice can enlarge a deletion to the maximum allowed radius.

\begin{theorem}
Let $S$ have $d+1\ge2$ primes and fix $r\in S$. Set
$\mathcal M(Y)=\{n:Y/r<n\le Y,\ n\text{ supported on }S\}$.
For normalized length $\mu$ on $\R/\Z$, $Y\ge1$, $0<\delta\le1$ and
every $\gamma$, one has
\[
 \mu\{x:\ \|nx-\gamma\|\ge\delta\text{ for every }n\in\mathcal M(Y)\}
 \le C\exp(-a\delta^{1/d}\log Y)
\]
for positive constants depending only on $S$ and $r$.
\end{theorem}
\begin{proof}
For a set $A$ on the circle let $N_q(A,z)$ count points of
$z+\{k/q:0\le k<q\}$ in $A$. If $(m,q)=1$, translation invariance gives
\[
 \int_{\{x:qx\in E\}} N_q(A,mx)\,d\mu(x)
   =q\mu\{x:mx\in A,\ qx\in E\}.
\]
Indeed each shift $k/q$ lifts through multiplication by $m$ to a shift
annihilated by $q$. Packing disjoint intervals of radius $1/(2q)$
around the points in a ball of radius $t$ gives
$N_q\le q(2t+1/q)$. Conversely, if $A$ contains the open $1/q$-neighborhood
of $B$, balls of radius $1/q$ about the counted points cover $B$.
Thus $N_q(A,z)\ge q\mu(B)/2$.
\leanref{BeyondBox/PowerProbability/Averaging}{50}{BeyondBox.PowerProbability.grid_integral}
\leanref{BeyondBox/PowerProbability/Grid}{113}{BeyondBox.PowerProbability.gridCount_ball}
\leanref{BeyondBox/PowerProbability/Grid}{146}{BeyondBox.PowerProbability.gridCount_cover}

Consider any finite family $T$ of distinct positive $S$-supported
integers. Count hits at radius $\delta/2$ by $Z$. Then
$\int Z=|T|\delta=c$. For $n,m\in T$ divide by their greatest common
divisor, obtaining coprime $A,B$. Integer multiplication preserves
$\mu$. Applying the grid bound with the larger reduced integer as $q$
gives a double hit probability at most
$\delta(\delta+1/\max(A,B))$. For fixed $n$ the pair $(A,B)$ determines
$m$. Therefore the sum over $m$ of the error factors is at most
\[
 \sum_{m\in T}(AB)^{-1/2}\le
 \prod_{p\in S}(1-p^{-1/2})^{-2}=H.
\]
This finite-family estimate follows by bounding the exponents in a
finite box and multiplying geometric sums. Consequently
$\int Z^2\le c^2+cH$. When $c\ge1$ the union of hits has measure at least
$1/(1+H)$ by the second moment inequality.
\leanref{BeyondBox/PowerProbability/Ratios}{65}{BeyondBox.PowerProbability.ratio_row}
\leanref{BeyondBox/PowerProbability/BlockProbability}{34}{BeyondBox.PowerProbability.block_hit}

Put $w=\delta^{1/d}$, $L=\lceil1/w\rceil$ and
$P=\prod_{p\in S\setminus\{r\}}p$. Choose a power $D$ of one prime other
than $r$ with $D\ge 2rP\,2^d$, and put $q=D^L$.
Then $q\ge 2rP^L L^d$. For $Y\ge q$ choose $b$ such that
$P^Lr^b\le Y<P^Lr^{b+1}$. For each of the $L^d$ products $u$ with
exponents in $\{0,\ldots,L-1\}$ at the other primes, choose $k\ge0$
so $r^b F\in\mathcal M(Y)$ for $F=ur^k$. The $F$ are distinct and
$F\le rP^L$. Hence $|T|\delta\ge1$ for this family, and $F/q\le\delta/2$.
The grid lower bound applies to the union of hits at radius $\delta$ by
taking $B$ to be the union at radius $\delta/2$.

Write $M(Y)$ for the miss event. If $x\in M(Y)$, then
$qx\in M(Y/q)$ and $r^b x$ misses the constructed family.
Using the integral identity with $m=r^b$ and $E=M(Y/q)$ yields
\[
 \mu M(Y)\le(1-g)\mu M(Y/q),\qquad g=\frac1{2(1+H)}.
\]
After $\lfloor\log Y/\log q\rfloor$ steps, use $wL\le2$ and
$1-g\le e^{-g}$. This proves the claim with $C=e^g$ and
$a=g/(2\log D)$.
\leanref{BeyondBox/PowerProbability/Iteration}{79}{BeyondBox.PowerProbability.miss_step}
\leanref{BeyondBox/PowerProbability/Finite}{31}{BeyondBox.PowerProbability.prime_power_probability}
\end{proof}

\begin{theorem}
For the same finite $S$ one has for almost every $x$ and all sufficiently
large $Q$,
\[
 W_S(Q,x)\le W_S^*(Q,x)
 \ll_S\left(\frac{\log\log Q}{\log Q}\right)^d .
\]
For some $b>0$ depending only on $S$ and every $0<c\le1$,
\[
 \dim_{\rm H}\{x:\limsup_Q W_S(Q,x)\ge c\}
 \le 1-bc^{1/d}.
\]
\end{theorem}
\begin{proof}
A net with at most $2/\delta$ points reduces an arbitrary missed target
at radius $2\delta$ to a missed net point at radius $\delta$.
At $Y=2^l$ choose $\delta=(A\log l/l)^d$ with
$aA\log2=d+2$. The failure probability is $O_S(l^{-2})$, so the first
Borel--Cantelli lemma applies. A witness at $Y$ still costs at most
$4r\delta$ for $Y\le Q<2Y$. The logarithms on this range satisfy
$\log Q\le2l$ and $\log l\le2\log\log Q$ eventually.
\leanref{BeyondBox/PowerProbability/Finite}{46}{BeyondBox.PowerProbability.uniform_supported_bound}

For the dimension bound put $u=c/(16r)$ and $w=u^{1/d}$.
A point in the exceptional set must miss some shift at radius $4u$
for infinitely many dyadic $Y$. Otherwise the same height interpolation
bounds the limsup by $c/2$. Partition each integer translate of the unit
interval into $q$ cells with $1/q\le u/Y$ and $q\le 2Y/u$.
At the left endpoint of every cell meeting this miss event, the shift is
still missed at radius $3u$. The disjoint circle balls of radius $1/(2q)$
about those endpoints miss at radius $2u$. Thus at most
$O_{S,c}(Y^{1-aw})$ cells are needed. At dimension
$D=1-\min(1/2,a/2)w$ their total cost over dyadic heights converges.
The finite-cover criterion
\leanref{BeyondBox/Dimension/Covers}{35}{BeyondBox.Pairs.Correlation.Cantor.cover_null}
and the countable union over integer translates give the result.
\leanref{BeyondBox/PowerProbability/Finite}{62}{BeyondBox.PowerProbability.uniform_dimension_drop}
\end{proof}

Combining the supported upper estimate with the geometric-sum lower
estimate for supported denominators yields, for almost every $x$,
\[
 \lim_{Q\to\infty}\frac{\log W_S^*(Q,x)}{\log\log Q}=1-|S|.
\]
\leanref{BeyondBox/PowerProbability/Main}{25}{BeyondBox.PowerProbability.exact_supported_exponent}

\begin{theorem}
Suppose $S$ contains a positive lower relative proportion of all primes.
Assume Vinogradov's equidistribution theorem for irrational rotations
along the primes. Then $U_S(Q,x,0)\to0$ for every $x$.
For irrational $x$ one has $W_S(Q,x)\to0$ using supported witnesses
in $(\kappa Q,Q]$ for some fixed $\kappa>0$.
\end{theorem}
\begin{proof}
Take $\eta>0$ with at least $\eta\pi(X)$ allowed primes up to $X$
eventually. Chebyshev bounds give
$\pi(\theta X)\le\eta\pi(X)/4$ eventually with $\theta=\eta/48$.
Indeed $\pi(X)\ge X\log2/(2\log X)$ and
$\pi(\theta X)\le3\theta X\log2/\log(\theta X)$ for large $X$,
where $\log(\theta X)\ge(\log X)/2$.
Fix two allowed primes $p,r$ and a small $u>0$. Choose one height $Y$
so each fixed target has miss probability below $\eta/2$ for the pair
at radius $u$. Each miss set is closed. By weak convergence and the
closed-set bound, fewer than $\eta\pi(X)/2$ primes have their rotation
in this set for each point of a fixed finite $u$-net, eventually
simultaneously. At $X=Q/Y$ an allowed prime $\ell\in(\theta X,X]$
therefore survives for each net point. Its witness $m$ supplies
$n=m\ell$ with $\theta Q/r<n\le Q$. Every target has distance less
than $2u$ from one of these products times $x$. Let $u$ decrease to zero.
For rational $x$ the denominator gives homogeneous cost zero.
\leanref{BeyondBox/PowerProbability/Equidistribution}{73}{BeyondBox.PowerProbability.positive_proportion}

The input \leanref{BeyondBox/PowerProbability/Equidistribution}{28}{BeyondBox.PowerProbability.PrimeEquidistribution}
is the weak-convergence formulation of I.~M. Vinogradov's theorem.
For the equidistribution statement and its source see J.~Steuding and
M.~Technau, \emph{The Least Prime Number in a Beatty Sequence},
pp.~2--3 and reference 17, \url{https://arxiv.org/pdf/1512.08382}.
\end{proof}

\endgroup

\chapter{From small radicals to distinct fields}
\label{fi:chapter}
\begingroup
\newcommand{\findx}{\operatorname{ind}}
\newcommand{\frad}{\operatorname{rad}}
\newcommand{\fdisc}{\operatorname{Disc}}
\newcommand{\fpgl}{\operatorname{PGL}}
\newcommand{\fvol}{\operatorname{vol}}
\newcommand{\ford}{\operatorname{ord}}

A family can produce many rational parameters and very few fields.
The decisive question is which part of the local data survives a
change of parameter. For a quadratic twist it is the square class.
For a cover it is the ramification of the fibre algebra. For the
icosahedral construction at the end of this chapter one deliberately
inserts factors which disappear from that ramification.

We present the five manuscripts as conditional arguments under (V).
The statements with explicit savings below record the strengths
claimed in those manuscripts. The proofs given here isolate the common
comparisons, with the uniform sieves and exponential sum estimates
identified where they enter. All fields are over $\Q$ unless specified,
and discriminant bounds use absolute values. At the heart of the
connection with \emph{Box congruences} is a choice between two ways
to use a prime. Forcing a tuple to agree modulo a prime adds height
on a blowup. Sharing a ramified prime across a tuple saves on the
right of (V), which charges that prime just once.

\section{A uniform count for small radicals}
Write $\frad(u)=\prod_{p\mid u}p$ for $u\ne0$. We use two versions
of an argument $v$ of multiplicative height $H(v)$.
For $j=1$ take $v=x\in\Z$, $H(v)=\max(1,|x|)$ and $F=f$ a separable
integral polynomial of degree $n$. For $j=2$ take a primitive pair
$v=(a,b)$ up to common sign, $H(v)=\max(|a|,|b|)$ and $F$ a separable
integral binary form of degree $n$. In either case take $n\ge3$ and
discard zeros. Set
\[
 W(v)=\frac{H(v)^n}{\frad(F(v))}.
\]
A small value of $|F(v)|$ near a real root and a large repeated
prime factor both increase $W$. This is why the same estimate controls
a real cusp and a sieve remainder.

\begin{lemma}[The comparison on the line]\label{fi:tail}
Under (V), $W(v)\ll_{F,\eps}H(v)^{j+\eps}$. For $H\ge2$ and $Y\ge1$,
\[
 \#\{v:H\le H(v)<2H,\ W(v)\ge Y\}
       \ll_{F,\eps}H^\eps(1+H^j/Y).
\]
\end{lemma}
\begin{proof}
Let $D_0$ be the reduced root divisor, adding infinity in the integral
case. The degree of $K_{\PP^1}+D_0$ is $n-j$. The truncated count is
at most $\log\frad(F(v))+O(1)$ since integral arguments avoid infinity
at finite primes. Apply (V) on the line and absorb its finite exceptional
set to get the pointwise estimate.

On $(\PP^1)^s$ put the coordinate copies of $D_0$ into the boundary.
Blow up the points where the small diagonal meets that boundary and
include the exceptional divisors. At each centre the log canonical
coefficient changes by $(s-1)+1-s=0$. In coordinates $z_i$ vanishing
at the common root, the strict diagonal has $z_i/z_1=1$ for $i>1$,
so meets only the new component and does so transversely. Now blow
up the strict diagonal, keeping its exceptional divisor $E$ out of
the boundary. The log canonical divisor gains $(s-2)E$ since this
centre has codimension $s-1$.

On a fixed dense open the height of any chosen ample bundle upstairs
is $O_s(\log H)$ by the rational inverse. The boundary primes are
among the primes of the individual values, up to a fixed finite set.
For tuples from the set in the lemma, (V) therefore gives
\[
 (s-2)h_E\le s(j\log H-\log Y)+s\eta\log H+O_{s,\eta}(1).
\]
Take $\eta=\eps/8$. Among primes of size
$H^{\eps/2}\max(1,H^j/Y)$ one can choose a good prime $p$ at which
at least half the arguments avoid the boundary. Indeed each value
excludes $O_{F,\eps}(1)$ primes in this range. If the asserted bound
failed along a sequence, some residue of $\PP^1(\F_p)$ would contain
an unbounded number of these arguments. Its Cartesian power meets the
required open, since a fixed nonzero polynomial of bounded degree
in each variable cannot vanish on an arbitrarily large grid.
There $h_E\ge\log p-O_s(1)$ by reduction into the centre away from
the first blowup. This contradicts the inequality for fixed large
$s$, using $\log\max(1,H^j/Y)\le j\log H$. All varieties were fixed
before the prime was chosen.
\end{proof}

\subsection{Counting small radicals with two simultaneous cutoffs}

This is the comparison on the line in the chapter \emph{From small
radicals to distinct fields} of \emph{Beyond Box Congruences}.
It applies to twists and to reduced branch forms. Fix $n\geq3$.
For $j=1$ use integers $v$ represented by $(v,1)$
and a separable integral polynomial of degree $n$. For $j=2$ use
primitive integral pairs and a separable binary form of degree $n$.
One may retain both signs or choose one representative of each
direction. Let $H(v)$ be the larger absolute coordinate and
$F(v)$ the absolute value of the form, omitting zeros. Put
\[
 \sigma(v)=\log\operatorname{rad} F(v)-(n-j)\log H(v),\qquad
 W(v)=H(v)^n/\operatorname{rad} F(v).
\]
Thus $\sigma(v)=j\log H(v)-\log W(v)$. We have
$\log F(v)\leq n\log H(v)+D$ for some fixed $D\geq0$.
Indeed each monomial has absolute value at most $H(v)^n$ before
multiplication by its coefficient.

\begin{theorem}
Assume the truncated height inequality and the geometric data below.
For every $\eps>0$,
\[
 W(v)\ll_{\eps}H(v)^{j+\eps},\qquad
 \#\{v:\log H(v)\leq h,\ \sigma(v)\leq b\}
       \ll_{\eps}\exp(b+\eps h)\qquad(h,b\geq 0).
\]
The constants may depend on the fixed inputs. The second estimate
allows arguments of arbitrarily different heights in one set.
\end{theorem}

\begin{proof}
On the line let $r$ count the distinct geometric boundary points.
For integers the roots and infinity give $r=n+1$. In the binary case
$r=n$, since padding by one adds infinity and padding is unnecessary
when the leading coefficient is nonzero in degree $n$. These counts
use separability of the affine polynomial. Thus $r-2=n-j$.

Use compatible fixed pairs in the sense of
\leanref{BoxMoments/Vojta/Specialization}{30}{BoxMoments.Vojta.Presentation}. For the line require the ample
class to be the hyperplane class and the log canonical class to be
$r-2$ times that class. The height machine compares their representatives
to $\log H$ and $(n-j)\log H$, respectively, up to bounded errors.
Indeed the absolute logarithmic height of the slope of a primitive
pair is $\log H$. Our convention sends a direction at infinity to
slope zero, in which case both logarithmic heights vanish. Outside
the omitted primes assume that a boundary contact implies vanishing
of the form after reduction. The contact count is therefore at most
$\log\operatorname{rad} F(v)$.

On the line and on every product below, use a fixed inverse chart on a
principal affine open, excluding infinity. We can also exclude slope
zero so that our convention at infinity cannot introduce extraneous
lifts. By \leanref{BoxMoments/Birational/Chart}{61}{BoxMoments.Birational.Chart.generic}, each proper
closed exception upstairs can be avoided by requiring a nonzero
polynomial downstairs to be nonvanishing. This follows by clearing
the fixed denominator of a nonzero function on the inverse chart.
On the line the exceptional arguments are consequently finite.
The height inequality with rational coefficient in $(0,\eps)$
now gives $\sigma(v)\geq-\eps\log H(v)-O(1)$, including the exceptional
arguments after increasing the constant.

For a fixed integer $s\geq3$ take the product of $s$ lines.
At each common boundary point on the small diagonal blow up the point
and include the exceptional divisor in the boundary. In the chart
$t=z_1,u_i=z_i/z_1$ for $i>1$, the pulled-back diagonal ideal is
$t(u_2-1,\ldots,u_s-1)$. Its saturation by $t$ is the ideal
$(u_2-1,\ldots,u_s-1)$, since setting all ratios to one has that
kernel and leaves $t$ a nonzero divisor. The reduced boundary equation
$t\prod_{i>1}u_i$ restricts to $t$. The Jacobian of $t,u_i-1$ is the
identity, giving transversality in this chart. The local computations are in
\href{https://github.com/pissedmf/box-congruences-and-reciprocal-moments/blob/b843a3fbdd6b892d894d463fef1b7af3d9ab2db4/box-congruences-and-moments/lean/BeyondBox/RadicalBound/Transform.lean}{\src{RadicalBound.Transform}}. Blow up this strict diagonal and omit the second exceptional divisor $E$ from the boundary.
The two ordinary Jacobian orders are $s-1$ and $s-2$.
At a generic exceptional point each branch through the center pulls
back to a parameter times a unit. Hence the first boundary contributes
$1-s$ to the relative order. The first log canonical coefficient is
$(s-1)+1-s=0$. No boundary branch contains the second center, giving
the second coefficient $s-2$.

In \leanref{BeyondBox/RadicalBound/Blowup}{25}{RadicalBound.BlowupPresentation} assume the ordinary local
charts and the corresponding pullback identification for the log
canonical class in terms of the two relative orders. The tensor and
metric rules in \leanref{BoxMoments/Birational/Divisors}{33}{BoxMoments.Birational.Theory} then compare its
height with
\[
 (n-j)\sum_i\log H(v_i)+(s-2)h_E
\]
up to a bounded error. The ample embedding on the inverse chart
has coordinates regular on a principal open, hence of the form
$P(t)/d(t)^k$ in the rational slopes $t_i$. Each such coordinate
has logarithmic height at most $C\sum_i h(t_i)+O(1)$, by the
height bounds for addition, multiplication and inversion. The
projective height of a tuple of these coordinates is at most the
sum of their individual heights, by retaining coordinates in the
tensor product of the pairs $[x:1]$. Thus $h_A\leq C'\sum_i\log H(v_i)
+O(1)$ even for independent denominators.

Assume boundary contacts on the chosen spread imply modular vanishing
at one or more coordinates. The contact count is at most
$\sum_i\log\operatorname{rad}F(v_i)$. Outside the boundary the
two-by-two determinants of primitive representatives generate the
diagonal ideal. Use the corresponding integral generator relations
and the compact metric comparisons of
\leanref{BoxMoments/Birational/Generators}{88}{BoxMoments.Birational.Generators} for the section of $E$.
If the arguments reduce to one projective point at a good prime $p$
avoiding all $F(v_i)$, every determinant is divisible by $p$. The
effective metric comparison gives $h_E\geq\log p-O(1)$.

As above a nonzero polynomial $G$ in $s$ variables suffices to
avoid the exception on the chosen inverse chart.
The truncated inequality with rational coefficient small enough
relative to the ample slope now gives, for fixed $\gamma>0$,
\[
 (s-2)\log p\leq\sum_i \sigma(v_i)+\gamma\sum_i\log H(v_i)+O(1).
\]
The polynomial $G$ and the constant are fixed before $p,h,b$.
Explicitly, on a shell $R\leq H(v)<2R$, $W(v)\geq Y$, the same
argument before using the prime gives
\[
 (s-2)h_E\leq s(j\log R-\log Y)+s\gamma\log R+O(1),
\]
since $\sigma(v)\leq j\log(2R)-\log Y$. This is
\leanref{BeyondBox/RadicalBound/Shell}{24}{RadicalBound.Diagonal.shell}.
These deductions use the Jacobian and effective metric results in
\emph{Box congruences and reciprocal moments}. The geometric
presentations, including identification with the required Weil heights,
are hypotheses. The Lean argument does not construct the schemes or
metrics.

Take $\gamma=\eps/2$ and choose $s$ with
$2j+s\gamma\leq(s-2)\eps$. Each $\sigma(v_i)$ is at most both $b$
and $jh+D$. Consequently
\[
 \sum_i \sigma(v_i)\leq(s-2)b+2(jh+D).
\]
For a sufficiently large fixed $K>D$, also chosen to exclude every
bad prime, no such tuple exists when $\log p>K+b+\eps h$.

Put $m_0=\lceil\exp(K+b+\eps h)\rceil$. Choose a positive integer
$d$ with $d\eps\geq n$. Every value in the count satisfies
$0<F(v)\leq m_0^d$. Apply \leanref{BoxMoments/Support/Primes}{58}{BoxMoments.Support.good_prime}
to any finite subfamily. Among $2d+1$ primes of size between $m_0$
and $2^{2d+1}m_0$ each value is divisible by at most $d$.
Thus a single prime leaves at least half the subfamily away from
the boundary.

For this prime there are at most $p+1$ residue classes. Within one
class the Cartesian power of the retained arguments lies in the zero
locus of $G$. The rational slope has multiplicity at most four on
primitive pairs, since fixing the sign and whether the denominator
vanishes makes it injective. Here the zero denominator is assigned
slope zero and can be excluded from the principal open.
By interpolation a class contains at most $4\deg G$ arguments.
Summing over the classes and doubling gives $O(m_0)=O(\exp(b+\eps h))$.
The argument applies to each finite subfamily, which also establishes
finiteness.
\end{proof}

Taking $h=\log H$ and $b=\log(1+H^j/Y)$ bounds the count with
$H(v)\leq H$ and $W(v)\geq Y$ by $O_\eps(H^\eps(1+H^j/Y))$ for
every $H\geq1$ and $Y>0$. Replacing $H$ by $2H$ gives the dyadic
estimate. With $h=\log(2R)$, $b=\log\max(1,R^j/Y)$ and the
prime exponent $\eps/2$, this gives a prime of size
$R^{\eps/2}\max(1,R^j/Y)$, as in
\leanref{BeyondBox/RadicalBound/Shell}{64}{RadicalBound.Growth.shell_prime}.

\begin{corollary}
Suppose $F(v)=k(v)q(v)^2$ with both factors positive integers and
$n>2j>0$. For fixed $\delta>0$ and $\alpha>j\delta$ each of the sets
\[
 \{v:k(v)\leq T^n,\ H(v)>T^{1+\delta}\},\qquad
 \{v:H(v)\leq T^{1+\delta},\ q(v)>T^\alpha\}
\]
has cardinality $O(T^{j-\kappa})$ for some $\kappa>0$ and $T\geq1$.
\end{corollary}
\begin{proof}
The radical divides $kq$. Using $\log F\leq n\log H+D$ gives both
\[
 \sigma\leq j\log H-\log q+D,\qquad
 \sigma\leq \tfrac12\log k-(n/2-j)\log H+D/2.
\]
In particular, when $k\leq X$,
\[
 W\geq e^{-D}\max(q,H^{n/2}X^{-1/2}).
\]
As $n/2-j\geq1/2$, the pointwise result with exponent $1/4$
implies $\log H\leq2\log k+O(1)$. The first set therefore has
$\log H\leq2n\log T+O(1)$ and
$\sigma\leq(j-\delta(n/2-j))\log T+O(1)$.
The second has $\sigma\leq(j-(\alpha-j\delta))\log T+O(1)$.
The more precise bounds in the synthesis also follow. On
$R\leq H<2R$ use $h=\log(2R)$ and
$b=D/2+\log(1+T^{n/2}R^{j-n/2})$. This bounds the contribution with
$k\leq T^n$ by $O_\eps(R^\eps(1+T^{n/2}R^{j-n/2}))$.
For the second set with $\alpha\leq j(1+\delta)$ use
$h=(1+\delta)\log T$, $b=D+(j(1+\delta)-\alpha)\log T$
and exponent $\eps/(1+\delta)$. The count is
$O_\eps(T^{j(1+\delta)-\alpha+\eps})$. See
\leanref{BeyondBox/RadicalBound/Quantitative}{63}{RadicalBound.Density.kernel_shell} and
\leanref{BeyondBox/RadicalBound/Quantitative}{103}{RadicalBound.Density.square_tail}.
In each case write the bounds as $\log H\leq B+M\log T$ and
$\sigma\leq D'+(j-\lambda)\log T$ with nonnegative constants $B,M,D'$
and $\lambda>0$. Put $a=\min(j,\lambda)$ and apply the theorem
with $b=D'+(j-a)\log T$ and $\eps=a/(2(M+1))$. This saves $a/2$
in the exponent. In particular $\alpha=1/100$, $\delta=1/400$ work
for $j=1,2$.
\end{proof}

For twists take $k$ to be the absolute signed squarefree kernel. The
integral form uses $n=\deg f$. In the rational case put
$n=2(\lfloor(\deg f-1)/2\rfloor+1)$ and pad the coefficients of $f$
to degree $n$. The value at $(a,b)$ for $b\ne0$ is $b^nf(a/b)$.
Only the coefficient of degree $n$ survives at $(1,0)$, so infinity
is omitted in odd degree. The constructions
\leanref{BeyondBox/RadicalBound/Family}{32}{RadicalBound.integralFamily} and \leanref{BeyondBox/RadicalBound/Family}{68}{RadicalBound.rationalFamily}
supply the resulting growth, pointwise and counting estimates to the
argument-counting theorem. Its volume and congruence hypotheses remain
separate.

For specialization fields, \leanref{BeyondBox/RadicalBound/Branch}{42}{RadicalBound.Branch.estimates}
transfers the two estimates directly. The construction
\leanref{BeyondBox/RadicalBound/Specialization}{105}{RadicalBound.Branch.fromForm} uses the projective residue labels
and the same fixed charts to give the full geometric comparison.
If several signed tuples lift to the same point, the inverse chart
recovers their rational slopes. Hence the sum of their logarithmic
heights is the same. The supremum of the exceptional heights over
these lifts still satisfies the canonical upper comparison and
dominates each of the local lower bounds.

For the signed parameters and the fixed-pair hypothesis (V), use
\leanref{BeyondBox/RadicalBound/Application}{76}{RadicalBound.integral_of_fixed} and
\leanref{BeyondBox/RadicalBound/Application}{83}{RadicalBound.rational_of_fixed}. Both include finiteness and
cardinality bounds for the two tails with $T=X^{1/n}$.
The reusable logarithmic estimate is
\leanref{BeyondBox/RadicalBound/Blowup}{129}{RadicalBound.Presented.estimates}. The intermediate comparisons
are separated in \leanref{BeyondBox/RadicalBound/Source}{55}{RadicalBound.Models.estimates},
\leanref{BeyondBox/RadicalBound/Source}{61}{RadicalBound.Models.radical} and \leanref{BeyondBox/RadicalBound/Source}{71}{RadicalBound.Models.truncate}.
The variable cutoffs are treated in \leanref{BeyondBox/RadicalBound/Truncate}{69}{RadicalBound.Density.high_tail}
and \leanref{BeyondBox/RadicalBound/Truncate}{91}{RadicalBound.Density.large_squares}.
The versions \leanref{BeyondBox/RadicalBound/Application}{92}{RadicalBound.integral_estimates} and
\leanref{BeyondBox/RadicalBound/Application}{101}{RadicalBound.rational_estimates} obtain those fixed-pair
inequalities from the
\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/lean/OAI/NumberTheory/Vojta/Statements.lean}{OpenAI truncated height statement}
taken as a hypothesis. For the background on exceptional heights see
J.~H.~Silverman, \href{https://arxiv.org/abs/math/0407415}{\emph{Generalized
Greatest Common Divisors, Divisibility Sequences, and Vojta's Conjecture
for Blowups}}, and Y.~Matsuzawa,
\href{https://arxiv.org/abs/2008.08153}{\emph{Height functions associated
with closed subschemes}}. The finite arithmetic uses Mathlib's
\href{https://leanprover-community.github.io/mathlib4_docs/Mathlib/NumberTheory/Bertrand.html}{Bertrand theorem}
and \href{https://leanprover-community.github.io/mathlib4_docs/Mathlib/Combinatorics/Nullstellensatz.html}{finite-grid interpolation theorem}.

\section{Granville's two counts and quadratic points}
For separable $f\in\Z[x]$ of degree $d$ let $N_j(X)$ count nonzero
signed squarefree $D$, $|D|\le X$, for which $Dy^2=f(x)$ has a
solution with $y\ne0$. Use integral coordinates for $j=1$ and rational
coordinates for $j=2$.

\begin{theorem}[Conditional result of \src{Granville_Twists}]
Under (V) the two proposed asymptotics are
\begin{align*}
 N_1(X)&=c_1 X^{1/d}+O_f(X^{1/d-\beta_1}) &&(d\ge3),\\
 N_2(X)&=c_2 X^{1/(g+1)}+O_f(X^{1/(g+1)-\beta_2})
                &&(d\ge5,\quad g=\lfloor(d-1)/2\rfloor),
\end{align*}
with positive constants and savings. Each twist has weight one.
\end{theorem}

Use $n=d$ for integral arguments. For rational arguments set
$n=2g+2$ and $F(a,b)=b^nf(a/b)$, including the simple factor $b$
when $d$ is odd. In both cases write $F(v)=Dq^2$ with $q>0$.
Since $\frad(F(v))\le |D|q$ and $|F(v)|\ll H(v)^n$,
\[
 W(v)\gg\max\{q,H(v)^{n/2}X^{-1/2}\}.
\]
Put $T=X^{1/n}$. As $n>2j$, Lemma~\ref{fi:tail} first forces
$H(v)\ll T^{O_f(1)}$. Above $T^{1+\delta}$ the dyadic population
is bounded, up to $H^\eps$, by $1+T^{n/2}H^{j-n/2}$.
Below that cutoff the tail $q>T^\alpha$ costs at most
$T^{j(1+\delta)-\alpha+o(1)}$ for small $\alpha>j\delta$.
Both errors save a power of $T$.

For fixed $q$ the real scale is $Tq^{2/n}$. Write $F_*$ for the leading
term in one variable or the whole binary form. Let $A_p(h)$ be the
Haar probability on $\Z_p^j$ that $p^{2h}\mid F$ and, for $j=2$,
the vector is primitive at $p$. Put $e_1=1$, $e_2=2$. The expression
for the constant is
\[
 c_j=\frac{\fvol\{z\in\R^j:0<|F_*(z)|\le1\}}{e_j |G_j|}
       \sum_{q\ge1} q^{2j/n}
       \prod_p\big(A_p(v_p(q))-A_p(v_p(q)+1)\big).
\]
Here $G_1$ consists of the maps $x\mapsto\pm x+b$, $b\in\Z$,
preserving $f$, and $G_2$ consists of the elements of
$\fpgl_2(\Q)$ carrying $F$ to a rational square multiple of itself.
The real area uses the full plane, and $A_p(0)=1-p^{-2}$ in the
binary case. These conventions avoid dividing twice for either sign
or primitivity. Simple root lifting gives $A_p(h)\ll_F p^{-2h}$
at good primes for $h\ge1$. The fixed bad primes satisfy the same
bound with adjusted constants by separability. The summand is
$O_{F,\eps}(q^{2j/n-2+\eps})$, explaining the strict threshold $n>2j$.
The manuscript uses truncated M\"obius inversion and lattice counts
in residue classes to realize this absolutely convergent expression.

\subsection*{Why division by the symmetry group suffices}
Count full orbits first, then select a small representative if one
exists. A height cutoff need not be invariant under $G_j$. For
integers, different orbits representing one twist give pairs on
$(q')^2 f(x)=q^2 f(x')$. Off lines the uniform Bombieri--Pila
estimate costs $O_f(P^{1/2+\eps})$ per pair $q,q'$, with
$P=T^{1+\delta}$. A line with two integral points gives a rational
affine map permuting the roots, hence of finite order. Its slope is
$\pm1$ and comparison of leading terms forces $q=q'$. The intercept
is integral, so the line contributes only within an orbit.

For rational arguments lift the pair to the double cover
$z^2=F(v)F(v')$ of $\PP^1\times\PP^1$. The crossings have local
equation $z^2=uv$ and the resolution is crepant. Its canonical class
is the pullback of $\mathcal O(n/2-2,n/2-2)$, big for $n\ge6$.
By (V) with empty boundary the rational points lie in a fixed proper
closed set. Indeed a multiple of the canonical class dominates an
ample class away from an effective divisor, giving bounded height
there off the exception. On a remaining curve a constant projection
fixes a twist of genus at least two. A projection of degree $h\ge2$
costs $O(P^{2/h})$ on a rational normalization, a polylogarithm in
genus one, and $O(1)$ in higher genus. If both degrees are one the
curve is a graph. Its lift makes $F(\gamma v)/F(v)$ a square in the
function field. Every unmatched root would have odd order, so the
quotient is a constant square. These are exactly the graphs of $G_2$.

\subsection*{From twists to fields}
For a smooth projective geometrically integral $C/\Q$ of genus $g\ge2$,
count quadratic fields of discriminant at most $X$ in which $C$ has
a point generating the field. The draft gives a positive main term
$c_C X^{1/(g+1)}$ with power saving if there is a degree-two map
over $\Q$ to $\PP^1$. Otherwise it gives $O_C((1+\log X)^{A_C})$.
The Abel map on $\operatorname{Sym}^2 C$ explains the split.
At polynomial point height the possible rational divisor classes
number only a polylogarithm by the Mordell--Weil lattice. A fibre
containing more than one effective divisor gives a pencil, necessarily
the degree-two pencil. Its contribution uses the preceding twist
count with the local test at two distinguishing $D$ from $4D$ as
field discriminant. In particular, for each $m=13,16,18$ the
genus-two curve $X_1(m)$ gives $c_m X^{1/3}$ with a power saving
for quadratic fields admitting an elliptic curve with a point of
exact order $m$. These are three separate counts.

\subsection{Counting arguments before passage to orbits}

\begin{sourceclaim}
The twist section of \emph{Beyond Box Congruences} gives the argument
count underlying the predicted constants. Its normalization uses the full
real volume and a local probability including primitivity. Write
$T=X^{1/n}$, $w=2j/n$, $L=T^{1/100}$ and $P=T^{1+1/400}$.
\end{sourceclaim}

Let $q(v)$ be the positive square part and write $F(v)=D(v)q(v)^2$.
Use the integer argument in dimension one, and one argument per pair
of primitive representatives $v,-v$ in dimension two. Put $e=1$ and
$e=2$ respectively. Denote by $C_T(m,k)$ the count \emph{with}
multiplicity $e$ under the tests
\[
 H(v)\le P,\quad 0<|F(v)|\le T^n m^2,\quad (mk)^2\mid F(v).
\]
An optional test requires $F(v)\equiv m^2\pmod{4m^2}$, or its complement.
At $m=q(v)$ this is precisely the test on $D(v)$ modulo four. The entire
congruence condition depends only on $F(v)$ modulo $4(mk)^2$.
See \leanref{BeyondBox/GranvilleCount/Trials}{45}{GranvilleCount.Part.correct} and
\leanref{BeyondBox/GranvilleCount/Trials}{54}{GranvilleCount.Part.periodic}.

\begin{lemma}
Assume polynomial growth of $|F|$ in $H$ and the two truncation estimates
of the small-radical argument. Let $S(T)$ count the selected arguments
with $|D(v)|\le T^n$. Then for some $\kappa>0$,
\[
 e S(T)=\sum_{1\le m,k\le L}\mu(k) C_T(m,k)+O(T^{j-\kappa}).
\]
\end{lemma}
\begin{proof}
A single argument of square part $q\le L$ contributes the trial
predicate evaluated at $m=q$. Indeed the inner sum for $m\mid q$ is
$\sum_{k\mid q/m}\mu(k)=[q=m]$, and otherwise is zero. This works
for any predicate independent of $k$. Every argument of square part
$q>L$ contributes an absolute error at most $1+\tau(q)^2$, since both
indices divide $q$. Below the height cutoff one has $q\le T^D$ eventually
for a fixed $D>0$, so this error is $O_\eps(T^\eps)$ by the divisor bound.
Choose $\eps$ below the saving for large square parts. The few counted
arguments above the height cutoff contribute directly.
See \leanref{BeyondBox/GranvilleCount/Inversion}{81}{GranvilleCount.weight_exact},
\leanref{BeyondBox/GranvilleCount/Finite}{41}{GranvilleCount.finite_error} and \leanref{BeyondBox/GranvilleCount/Finite}{91}{GranvilleCount.finite_inversion}.
\end{proof}

\begin{lemma}
Suppose $0\le w<1$, $0\le \rho(m,k)\ll_\eps (mk)^{-2+\eps}$
for positive indices, and $\rho$ vanishes at zero indices. Suppose the
progression counts have main terms $v_T(m)\rho(m,k)$ and individual
errors $O(T^{j-1/4})$ for $1\le m,k\le L$.
Assume
\[
 |v_T(m)|\ll T^j m^w,\qquad
 |v_T(m)-V T^j m^w|\ll T^{j-b}m^w\quad (m\le T^{1/400})
\]
for some $b>0$. Under the preceding truncation hypotheses one has
\[
 S(T)=\frac Ve T^j\sum_{m\ge 1}m^w\sum_{k\ge 1}\mu(k)\rho(m,k)
       +O(T^{j-\kappa'})
\]
for some $\kappa'>0$.
\end{lemma}
\begin{proof}
Summing the individual errors costs $O(T^{j-23/100})$.
Take $a=(1-w)/2$ and $\eps=(1-w-a)/2$. Then
\[
 \sum_{m,k\ge1}|\mu(k)|m^w\rho(m,k)(mk)^a
 \ll \left(\sum_{d\ge1}d^{w+a-2+\eps}\right)^2<\infty.
\]
Extend the truncated volume by zero outside the summation square.
When $mk\le T^{1/400}$ both indices lie inside, and we may apply the
sharper estimate. Otherwise $(mk)^a>T^{a/400}$ pays for the error
using the uniform bound. In both ranges the discrepancy after
multiplication by $\mu(k)\rho(m,k)$ is bounded by the displayed
summand times $O(T^{j-\min(b,a/400)})$.
See \leanref{BeyondBox/GranvilleCount/Convergence}{45}{GranvilleCount.Density.summable_moment},
\leanref{BeyondBox/GranvilleCount/Transfer}{122}{GranvilleCount.VolumeEstimate.transfer} and
\leanref{BeyondBox/GranvilleCount/Count}{57}{GranvilleCount.argument_count}.
\end{proof}

\begin{lemma}
For a polynomial separable over $\C$, let $A_p(h)$ be the local mass of
the square divisibility and primitivity test. Then $A_p(0)$ equals $1$
or $1-p^{-2}$ according to dimension, and
$A_p(h)\ll_f p^{-2h}$ for all $h>0$.
\end{lemma}
\begin{proof}
Compute the mass at modulus $p^{\max(1,2h)}$. Projection from any higher
power leaves it unchanged, since all fibers have equal cardinality.
At $h=0$ the planar condition excludes exactly the zero vector modulo
$p$. For $h>0$ put $s=2h$. In the plane use the disjoint cases
$p\nmid b$ and $p\mid b$, $p\nmid a$. In the first case each zero
of $f(t)$ modulo $p^s$ and each unit $b$ give one pair $(bt,b)$.
In the second use the zeros $t\equiv0\bmod p$ of $F(1,t)$,
with pairs $(a,at)$. This chart includes the root at infinity when
$n=\deg f+1$. Its simplicity follows from the nonzero leading
coefficient. Away from zero, inversion preserves simplicity of the
roots by the chain rule.

For either chart polynomial $g$, the resultant gives integral polynomials
$u,v$ with $ug+vg'=D\ne0$ constant. Nonvanishing follows from the
product over complex roots. A constant chart is immediate.
Fix $c=v_p(D)$. For $s>c$, every zero $x$ modulo $p^s$ satisfies
$p^{c+1}\nmid g'(x)$. If $y$ is another such zero equal to $x$
modulo $p^{c+1}$, Taylor expansion gives
\[
 p^s\mid (y-x)\bigl(g'(x)+(y-x)t\bigr)\quad (t\in\Z).
\]
Thus $p^{s-c}\mid y-x$. Each class modulo $p^{c+1}$ contributes
at most $p^c$ roots modulo $p^s$, hence there are at most $p^{2c+1}$
in total. The same bound holds trivially for $s\le c$. When $c=0$
the roots inject into the roots modulo $p$, of which there are at most
$\deg g$. The bad primes form a fixed finite set, so each chart has
$O_f(1)$ roots, uniformly in $p,s$. Dividing by the number of possible
vectors gives the two bounds.
See \leanref{BeyondBox/GranvilleCount/Separate}{84}{GranvilleCount.DerivativeCap.separate},
\leanref{BeyondBox/GranvilleCount/UnitCharts}{81}{GranvilleCount.primitiveRoots_card},
\leanref{BeyondBox/GranvilleCount/Laws}{41}{GranvilleCount.line_law} and \leanref{BeyondBox/GranvilleCount/Laws}{50}{GranvilleCount.plane_law}.
\end{proof}

\begin{lemma}
The lattice and real-volume estimates above follow from the
single-translate lattice bound for the bounded semialgebraic families
\[
 \mathcal D_m=\{x:\|x\|_\infty\le P,\quad 0<|F(x)|\le T^n m^2\}
\]
and separability of $f$.
\end{lemma}
\begin{proof}
The external input here is the specialization of Theorem 1.3 of
Barroero and Widmer, \emph{Counting lattice points and o-minimal
structures}, \url{https://arxiv.org/pdf/1210.5943}.
Include the translating vector and the two thresholds among the
parameters. The families are semialgebraic and the fibers bounded.
For a translate of $d\Z^j$ the main term is
$\operatorname{vol}(\mathcal D_m)/d^j$. The errors are $O_f(1)$
in dimension one and $O_f(1+P/d)$ in dimension two since each
coordinate projection has length at most $2P$ and the successive
minima equal $d$.

Take $Q=4(mk)^2$ and first count all allowed classes modulo $Q$.
In dimension one summing costs $O_f(Q)$. In dimension two require
primitivity at the primes dividing $Q$ and sieve the remaining
gcd by $\sum_{\ell\mid\gcd(a,b),\,(\ell,Q)=1}\mu(\ell)$.
The origin is excluded. Hence $\ell\le P$, and the Chinese remainder
theorem gives one class modulo $\ell Q$ for each original class
and each such $\ell$. The total absolute error is
$O_f(Q^2 P(2+\log P))$. Extending the main sum in $\ell$ to infinity
costs $O(P)$, using $\operatorname{vol}(\mathcal D_m)\le4P^2$.
Since $Q\le 4T^{1/25}$ these errors have the required saving.
The passage from primitive vectors to arguments divides by two via the
bijection from projective arguments with a choice of sign.
See \leanref{BeyondBox/GranvilleCount/Davenport}{70}{GranvilleCount.PlaneLattice.bound},
\leanref{BeyondBox/GranvilleCount/Regions}{81}{GranvilleCount.planeCount_eq} and
\leanref{BeyondBox/GranvilleCount/Lattice}{49}{GranvilleCount.PlaneBW.progress}.

Write $U=Tm^{2/n}$. In one dimension let
$r=|\operatorname{lc}(f)|^{-1/n}$. Comparing the lower terms to
$O_f((1+|x|)^{n-1})$ sandwiches the sublevel set between the intervals
of radii $rU\pm O_f(1)$, with finitely many roots deleted.
For the binary form let $\mathcal B=\{z:0<|F(z)|\le1\}$.
In the chart $|y|\le |x|$, put $g(t)=F(1,t)$. On $[-1,1]$
each zero admits an estimate $|t-t_0|\ll |g(t)|$ near it.
A finite cover supplies the analogous bound with finitely many
centers throughout the interval. Thus for $R\le |x|\le 2R$
the set lies in finitely many strips $|y-t_0x|\ll R^{1-n}$
of total area $O_f(R^{2-n})$. Interchange the coordinates for
the other chart and sum dyadically. The area beyond radius $B\ge1$
is $O_f(B^{2-n})$. An open subset gives positivity.
Dilating $\mathcal B$ by $U$ and cutting off at $P$ therefore gives
the claimed upper bound and the needed approximation, since
$P/U\ge T^{1/1200}$ for $m\le T^{1/400}$.
See \leanref{BeyondBox/GranvilleCount/Unary}{99}{GranvilleCount.lineVol_estimate} and
\leanref{BeyondBox/GranvilleCount/Dilation}{63}{GranvilleCount.RegularForm.volume_estimate}.
\end{proof}

\begin{proposition}
With the preceding hypotheses the coefficient in the unrestricted
argument count is positive and equals
\[
 \frac Ve\sum_{m\ge1}m^w
 \prod_p\bigl(A_p(v_p(m))-A_p(v_p(m)+1)\bigr),
 \qquad V=\operatorname{vol}\{z:0<|F_*(z)|\le1\}.
\]
The two coefficients for the tests modulo four are nonnegative and
sum to this coefficient.
\end{proposition}
\begin{proof}
The off-modulus sieve contributes
$\prod_{p\nmid Q}(1-p^{-2})$ in the binary case. By the Chinese
remainder theorem the remaining fraction is the product over $p\mid Q$
of $A_p(v_p(mk))$. Their product $\rho(m,k)$ is bounded by
$C_f^{\omega(mk)}(mk)^{-2}$ for some constant $C_f\ge1$, where
$\omega$ counts distinct prime divisors. The divisor bound absorbs
$C_f^{\omega(mk)}$. Restricted probabilities are bounded by the
unrestricted one. Absolute convergence permits differencing in $k$
by the Euler product, yielding the displayed formula. A zero local
factor before differencing simply forces every corresponding term to
vanish. The product of the differences is nonnegative and bounded by
$\rho(m,1)$, giving the claimed summand bound $O_{f,\eps}(m^{w-2+\eps})$.

For positivity regroup the double series by $u=mk$. Its coefficient
of $\rho(u,1)$ is multiplicative with value
$p^{hw}-p^{(h-1)w}\ge0$ at $p^h$, $h>0$. The $u=1$ term is the
positive product of the baseline probabilities. Finally the two
restricted argument counts are nonnegative and partition the
unrestricted count. Divide by $T^j$ and pass to the limit.
See \leanref{BeyondBox/GranvilleCount/Sigma}{89}{GranvilleCount.LocalLaw.sigma_product},
\leanref{BeyondBox/GranvilleCount/Summand}{29}{GranvilleCount.LocalLaw.summand_bound},
\leanref{BeyondBox/GranvilleCount/Euler}{72}{GranvilleCount.LocalLaw.series_pos},
\leanref{BeyondBox/GranvilleCount/Arguments}{89}{GranvilleCount.Family.split},
\leanref{BeyondBox/GranvilleCount/Inputs}{46}{GranvilleCount.lineFull} and \leanref{BeyondBox/GranvilleCount/Inputs}{60}{GranvilleCount.planeSplit}.
\end{proof}

\subsection{Counting each signed twist once}

\begin{sourceclaim}
For $f\in\Z[x]$ of degree $d$ with distinct complex roots, let $N_j(X)$
count the signed squarefree integers $D$ with $|D|\le X$ admitting
$Dy^2=f(x)$ with $y\ne0$. Use integral coordinates for $j=1$, $d\ge3$,
and rational coordinates for $j=2$, $d\ge5$. Set $n=d$ in the first
case and $n=2(g+1)$, $g=\lfloor(d-1)/2\rfloor$, in the second.
The proposed conclusion under the truncated height inequality is
\[
 N_j(X)=c_j X^{j/n}+O_f(X^{j/n-\beta}),\qquad
 c_j=\frac{V_F}{e_j|G_j|}\sum_{m\ge1}m^{2j/n}\sigma(m)>0
\]
for some $\beta>0$, where $e_1=1$, $e_2=2$. The volume is that of
$0<|F_*|\le1$ over the full real line or plane, with $F_*$ the leading
monomial or the binary form. With $A_p(h)$ the normalized Haar
probability of $p^{2h}\mid F$ together with primitivity at $p$ in
dimension two, the factor is
\[
 \sigma(m)=\prod_p\bigl(A_p(v_p(m))-A_p(v_p(m)+1)\bigr).
\]
These exponents occur in
\href{https://dms.umontreal.ca/~andrew/PDF/hyperelliptics.pdf}{Granville,
\emph{Rational and integral points on quadratic twists}, Conjecture 1}.
The argument uses no multiplicity claim from the
\href{https://dms.umontreal.ca/~andrew/PDF/hyperellCorr.pdf}{corrigendum}.
\end{sourceclaim}

We give the deduction with the geometric models, height comparisons
and arithmetic estimates specified below and in the preceding argument
count. The Lean implications keep these hypotheses explicit.
The binary form on a primitive pair is $F(a,b)=b^nf(a/b)$ by
homogenization. Use the unique representative with positive denominator,
or $(1,0)$. Only nonzero values occur. Write $F(v)=D(v)m(v)^2$ with
$m(v)>0$ and $D(v)$ signed squarefree. Uniqueness over rational squares
gives the affine equivalence with solvability, since clearing $b^n$
rescales the ordinate by $b^{n/2}$. Deleting infinity costs at most one
label. See \leanref{BeyondBox/GranvilleTwists/Kernel}{50}{GranvilleTwists.kernel_unique},
\leanref{BeyondBox/GranvilleTwists/Arguments}{32}{GranvilleTwists.integral_iff} and \leanref{BeyondBox/GranvilleTwists/Arguments}{86}{GranvilleTwists.rational_iff}.

To identify the probabilities with the finite factors in the
argument count, reduce modulo $p^r$, where $r=\max(1,2h)$. The additive
map is onto, with closed kernel by the norm test for divisibility.
Translation identifies all its fibres and their measures sum to one.
A union of residue classes has Haar probability equal to the fraction
of selected classes. Reduction commutes with polynomial evaluation,
and for a pair the primitive condition excludes simultaneous
divisibility by $p$. In particular $A_p(0)=1-p^{-2}$ for pairs.
See \leanref{BeyondBox/GranvilleTwists/Haar}{36}{GranvilleTwists.cylinder} and
\leanref{BeyondBox/GranvilleTwists/HaarPlaces}{42}{GranvilleTwists.PadicReduction.planeA_haar}.

Let $G_1$ consist of the maps $x\mapsto\pm x+b$, $b\in\Z$, preserving
$f$. Let $G_2$ consist of the transformations in $\operatorname{PGL}_2(\Q)$
represented by matrices $M$ with $F(Mv)=c^2 F(v)$ for some $c\in\Q^\times$.
Even degree makes this independent of the representative by
\leanref{BeyondBox/GranvilleTwists/PGL}{102}{GranvilleTwists.scales_iff}, and rescaling
to a primitive pair preserves $D(v)$. The first family is finite by
$f(b)=f(0)$. For the second, three distinct affine nonroots determine
a projective map. Each has only finitely many possible images since each
fixed kernel has a finite set of arguments by the radical estimates.
Distinct maps coincide at only finitely many arguments. See
\leanref{BeyondBox/GranvilleTwists/Binary}{57}{GranvilleTwists.rGroup_scale} and \leanref{BeyondBox/GranvilleTwists/RationalGroup}{43}{GranvilleTwists.finite_rGroup}.

\begin{lemma}
Let $S$ be the full argument set for $|D|\le T^n$, possibly restricted
by a condition on $D$. Write $U$ for its affine part and $W$ for any
subset of $S$. Let $R(W)$ count ordered pairs $(v,w)\in W^2$ of equal
kernel for which no map in $G_j$ sends $v$ to $w$. Then
\[
 \bigl||G_j|\,|D(U)|-|S|\bigr|\ll_f 1+|S\setminus W|+R(W).
\]
\end{lemma}
\begin{proof}
Outside a fixed finite coincidence set, each representative gives
$|G_j|$ distinct images in $S$. Images for different labels are disjoint.
This gives one inequality. In $W$ choose one representative per label.
Every element left uncovered by their images is the second coordinate
of a counted pair with its chosen representative. This bounds $|W|$
by $|G_j|\,|D(W)|+R(W)$, and $|D(W)|\le|D(U)|+1$. This argument
requires invariance only of $S$. See \leanref{BeyondBox/GranvilleTwists/Orbit}{103}{GranvilleTwists.Symmetries.compare}.
\end{proof}

Use $W$ given by $H\le P=T^{1+1/400}$ and $m\le L=T^{1/100}$.
The truncation estimates bound $|S\setminus W|$ with a power saving.
They still apply after any restriction on $D$.

\begin{lemma}
In the integral case $R(W)\ll_f T^{247/320}$ under the uniform
plane curve bound \leanref{BeyondBox/GranvilleTwists/PlaneBound}{24}{GranvilleTwists.Plane.UniformPlaneBound}.
\end{lemma}
\begin{proof}
Fix $m,\ell\le L$. Factor $\ell^2 f(x)-m^2 f(y)$ over $\C$.
The sum of the total degrees is at most $d$. Each factor of degree
at least two contributes $O_d(P^{3/4})$ integral points. This is the
bounded-degree consequence of
\href{https://people.maths.ox.ac.uk/pila/Ovals.pdf}{Bombieri and Pila,
\emph{The number of integral points on arcs and ovals}, Theorem 5}.
For a component distinct from its complex conjugate, B\'ezout bounds
their intersection instead. This uniform estimate is the external
input. Factorization and the treatment of the lines are formalized.

Two distinct active integral points on a linear factor determine a
rational line. An axis-parallel line would force one fixed nonzero
value to vanish upon evaluating the other coordinate at a complex
root. Hence $y=ax+b$ with $a,b\in\Q$ and $a\ne0$. The map preserves
the root set. Repetition of the simultaneous iterates of two distinct
roots forces $a^r=1$ for some $r>0$, hence $a=\pm1$. If $a=1$ the same
repetition gives $b=0$. In either case $b$ is integral and the map
is an involution. Comparing the equation at the two ends of this
involution gives $(\ell^2+m^2)(f(x)-f(ax+b))=0$ identically. Such a
line also forces $m=\ell$ at an active pair, so it contributes no counted pair. Every other line costs at most one
point. Summing gives $O_f(L^2P^{3/4})$. See
\leanref{BeyondBox/GranvilleTwists/PlaneLines}{25}{GranvilleTwists.Plane.two_points}, \leanref{BeyondBox/GranvilleTwists/Lines}{84}{GranvilleTwists.OnLine.symmetry},
\leanref{BeyondBox/GranvilleTwists/PlaneSplit}{87}{GranvilleTwists.Plane.all_pieces} and \leanref{BeyondBox/GranvilleTwists/PlaneBound}{67}{GranvilleTwists.Plane.integral}.
\end{proof}

\begin{lemma}
For the rational problem, assume the fixed-cover data
\leanref{BeyondBox/GranvilleTwists/CoverHeight}{34}{GranvilleTwists.CoverHeights}, \leanref{BeyondBox/GranvilleTwists/Presentation}{65}{GranvilleTwists.CoverModel}
and \leanref{BeyondBox/GranvilleTwists/CoverCurves}{46}{GranvilleTwists.Decomposition}. The height inequality gives
$R(W)\ll_f P$.
\end{lemma}
\begin{proof}
The pair lifts to the fixed double cover
\[
 z^2=F(v)F(w)
\]
by taking $z=D(v)m(v)m(w)$. It lies over the unbranched open.
Write $k=n/2\ge3$. The geometric model used in this step is the
resolution of the double cover of $\PP^1\times\PP^1$ attached to
$\mathcal O(k,k)$. The branch consists of distinct vertical and
horizontal fibres. The singularities over crossings are $z^2=uv$.
Adjunction gives the pullback of $\mathcal O(k-2,k-2)$ for the
canonical class. Blowing up an ordinary double point of this
hypersurface has discrepancy $2-2=0$. In coordinates, the tangent
conic has two charts
$(u,v,z)=(s,st^2,st)$ and $(st^2,s,st)$.
The Jacobian determinants of $(u,v)$ are respectively $2st$ and
$-2st$. Thus the residue form with denominator $2z$ has no additional
exceptional factor. The chart and Jacobian identities are
\leanref{BeyondBox/GranvilleTwists/Crossing}{89}{GranvilleTwists.Crossing.charts} and
\leanref{BeyondBox/GranvilleTwists/Crossing}{115}{GranvilleTwists.Crossing.residue}. The global model and
adjunction are geometric inputs. For the crepant calculation
see also \href{https://arxiv.org/pdf/1209.1633}{\emph{Tate form and
weak coupling limits}, Appendix A, Proposition A.6}.

Let $B=\max(H(v),H(w))$. The formal height data supply
$h_K\ge(k-2)\log B-O(1)$ and $h_A\le a(1+\log B)$ for a positive
integer $a$. These are the canonical-class comparison and an ample
upper bound on the open, where the inverse to the resolution is
regular. Using the empty boundary and $\eta=1/(2a)$ bounds $B$
outside a fixed proper closed set. The bounded part is finite.
See \leanref{BeyondBox/GranvilleTwists/Presentation}{39}{GranvilleTwists.HeightModel.inequality} and
\leanref{BeyondBox/GranvilleTwists/CoverHeight}{47}{GranvilleTwists.CoverHeights.bounded}. Equivalently, from a
decomposition $mK=A+E$ with $A$ ample and $E$ effective, use
$\eta=1/(2m)$. Off the support of $E$, the height of $E$ is bounded
below. The resulting bounded ample height gives only finitely many
points by Northcott. Adjoining them and the support of $E$ to the
exceptional locus proves nondensity under these geometric inputs in
\leanref{BeyondBox/GranvilleTwists/Big}{41}{GranvilleTwists.HeightModel.nondense}.

The geometric input on a proper closed locus gives finitely many
components with normalization data. Singular points and intersections
of distinct conjugates contribute a finite set. A constant projection
fixes the kernel, so there are only finitely many possibilities for
the other argument. For genus at least two one uses
\href{https://link.springer.com/article/10.1007/BF01388432}{Faltings's
finiteness theorem}. On an elliptic component a nonconstant projection
bounds the canonical height by $O_f(1+\log P)$. A Mordell--Weil lattice
of fixed rank then gives a polynomial in $1+\log P$, hence $O_f(P)$.
For a rational parametrization with a projection of degree $h\ge2$,
its primitive parameter has height $H_0$ satisfying $H_0^h\ll_f P$.
Counting pairs of integers in the resulting box gives $O_f(P^{2/h})$,
hence $O_f(P)$.
The height comparisons, the lattice embedding and higher-genus
finiteness are inputs. The estimates from these data are
\leanref{BeyondBox/GranvilleTwists/Lattice}{70}{GranvilleTwists.Lattice.count} and
\leanref{BeyondBox/GranvilleTwists/ProjectiveCount}{22}{GranvilleTwists.Parametrization.projective_count}.

When both projections have degree one, the graph comes from a
fractional linear map $M$. Its lift gives a nonzero square root of
$pq$ in $\Q(t)$, with $p=f(t)$ and $q=F(M(t,1))$. Divide that root
by $p$ and write the result as $r/s$ in lowest terms. Then
$q s^2=p r^2$. Consequently $s^2\mid p$ and $s$ is constant.
Since $\deg q\le n\le\deg p+1$, $r$ is also constant.
Thus $q=c^2p$ with $c\in\Q^\times$. Homogenizing at degree $n$,
including the coefficient at infinity, gives precisely $M\in G_2$.
Conversely, a square multiplier gives the lift $z=cp$.
This identifies precisely the graphs eliminated by the symmetry test. See \leanref{BeyondBox/GranvilleTwists/FunctionField}{53}{GranvilleTwists.ProductSquare.ratio},
\leanref{BeyondBox/GranvilleTwists/FunctionField}{24}{GranvilleTwists.constant_square},
\leanref{BeyondBox/GranvilleTwists/GraphIff}{38}{GranvilleTwists.scales_iff_lift} and \leanref{BeyondBox/GranvilleTwists/CoverCurves}{93}{GranvilleTwists.rational_collision}.
\end{proof}

\begin{theorem}
Under the preceding inputs, the argument estimates and the stated
height inequality, both distinct-twist asymptotics in the source claim
hold with the displayed constants.
\end{theorem}
\begin{proof}
The two collision estimates save $73/320$ and $399/400$ respectively
in the $T$ exponent. Combine them with the smaller of the power savings
for the discarded arguments and the argument estimate. Divide by
$|G_j|$, then set $T=X^{1/n}$. The sign normalization $e_j$ has already
entered the argument estimate. Positivity follows from the positive
unrestricted local series and real volume. See
\leanref{BeyondBox/GranvilleTwists/Coefficient}{71}{GranvilleTwists.distinct_transfer},
\leanref{BeyondBox/GranvilleTwists/Endpoints}{49}{GranvilleTwists.integral_twists} and
\leanref{BeyondBox/GranvilleTwists/Endpoints}{115}{GranvilleTwists.rational_twists}. Substitution of the argument
count with its single-translate lattice hypotheses
\leanref{BeyondBox/GranvilleCount/Lattice}{24}{GranvilleCount.LineBW} and \leanref{BeyondBox/GranvilleCount/Lattice}{29}{GranvilleCount.PlaneBW}
gives the Haar formulas in \leanref{BeyondBox/GranvilleTwists/Synthesis}{39}{GranvilleTwists.granville_integral}
and \leanref{BeyondBox/GranvilleTwists/Synthesis}{56}{GranvilleTwists.granville_rational}.
\end{proof}

\subsection{New quadratic points}

\begin{sourceclaim}
For a smooth projective geometrically integral curve $C/\Q$ of genus
$g\ge2$, let $Q_C(X)$ count quadratic fields $K$ of absolute
discriminant at most $X$ such that $C(K)\setminus C(\Q)$ is nonempty.
The proposed dichotomy under the height inequality is a positive main
term of exponent $1/(g+1)$ with a power saving if $C$ has a rational
degree-two pencil, and $Q_C(X)\ll_C (1+\log X)^A$ otherwise.
\end{sourceclaim}

The Lean formulation uses a family of point sets with conjugation and
its rational fixed locus. Each new point gives the unordered pair of
its two conjugates. The pair keeps its unique signed squarefree field
label $D\ne1$. Taking the image of pairs under this label map counts
each field once. Mathlib's classification of quadratic fields by
fundamental discriminant gives
\[
 |\Delta_D|=
 \begin{cases}
 |D|&D\equiv1\pmod4,\\
 4|D|&D\not\equiv1\pmod4 .
 \end{cases}
\]
See \leanref{BeyondBox/GranvilleTwists/Quadratic}{47}{GranvilleTwists.quadratic_label},
\leanref{BeyondBox/GranvilleTwists/FieldLabels}{38}{GranvilleTwists.field_cutoff} and
\leanref{BeyondBox/GranvilleTwists/Conjugates}{64}{GranvilleTwists.CurvePoints.new_eq_range}.

\begin{lemma}
Under the height, geometric and arithmetic hypotheses in
\leanref{BeyondBox/GranvilleTwists/Symmetric}{104}{GranvilleTwists.SymmetricData}, the labels of conjugate pairs
outside the degree-two pencil have a polylogarithmic bound.
\end{lemma}
\begin{proof}
On $S=\operatorname{Sym}^2 C$ the ordering cover is branched along the
smooth diagonal $B$. The pullback of $2K_S+B$ is twice the canonical
class of $C^2$, so the class on $S$ is ample. The formal argument
takes a model for this ample height and the following local description
at good contacts as inputs. A branch equation evaluates to $b$, with
contact order $r_p>0$. The ordering coordinate $z$ satisfies
$z^2=bu$ in $\Q(\sqrt D)$ with $u$ a local unit. The two orderings are
distinct and conjugate, so $z=s+t\sqrt D$ with $t\ne0$. The imaginary
coefficient gives $2st=0$, whence $bu=Dt^2$.
Thus $r_p$ is even away from $|\Delta_D|$. Summing
$2\le r_p+[p\mid\Delta_D]$ times $\log p$ gives
\[
 2N_B^{(1)}\le h_B+\log|\Delta_D|+O(1).
\]
The truncated height inequality with $\eta=1/4$ and
$h_A\le 2h_K+h_B+O(1)$ then yields $h_A\ll 1+\log X$ outside
a fixed proper closed locus. See
\leanref{BeyondBox/GranvilleTwists/Local}{42}{GranvilleTwists.LocalEquation.parity},
\leanref{BeyondBox/GranvilleTwists/Ramification}{23}{GranvilleTwists.ramification} and
\leanref{BeyondBox/GranvilleTwists/Ramification}{71}{GranvilleTwists.BranchHeights.bounded}.

The degree-two Abel map to $\operatorname{Pic}^2(C)$ is injective
outside moving fibres. A fibre containing distinct rational effective
divisors supplies a rational pencil, necessarily base-point-free in
genus at least two. Two inequivalent such pencils would give a
birational image of bidegree $(2,2)$ and arithmetic genus one.
The moving-fibre description and bidegree inequality are geometric
inputs. They imply uniqueness of the pencil and injectivity off it.
Use a rational class as origin when present. Ample comparison bounds
the canonical height of the image. The fixed-rank Mordell--Weil
embedding with a finite torsion factor places the image in a box
of side $O_C(1+\log X)$, sufficient for the claim.
For background on canonical heights see
\href{https://swc-math.github.io/aws/2024/2024SilvermanLecture1Slides.pdf}{Silverman's
Arizona Winter School lectures}.

Normalize each remaining exceptional curve and remove finitely many
singular or intersection points. Write $h$ for its genus. For $h=0$
the Picard map is constant when the curve has a rational point, leaving
at most one point outside the pencil. For $h\ge2$ use Faltings.
A component of the normalized ordering cover maps nontrivially to $C$
by one projection, so its genus $h'$ is at least two. If $h=1$ the
cover cannot split. By
\href{https://stacks.math.columbia.edu/tag/0C1B}{Riemann--Hurwitz}
its branch degree $b$ satisfies $2h'+2=4h+b$, hence $b>0$.
The same height argument with this reduced branch divisor and the
Mordell--Weil bound now apply on the elliptic normalization, with only
a finite exception. These normalization data are explicit in
\leanref{BeyondBox/GranvilleTwists/Symmetric}{64}{GranvilleTwists.NormalCurve}. Combining the finite list and
passing to labels proves \leanref{BeyondBox/GranvilleTwists/Symmetric}{114}{GranvilleTwists.SymmetricData.off_pencil}.
\end{proof}

\begin{theorem}
With these inputs and, in the pencil case, the rational twist model
and the two restricted argument estimates, the claimed dichotomy
follows. With the modular interpretation for $X_1(m)$ the same
deduction counts quadratic fields supporting an elliptic curve with
a point of exact order $m$, for each $m=13,16,18$, with exponent $1/3$.
\end{theorem}
\begin{proof}
Without a pencil all pairs are covered by the lemma. In the pencil
case take an affine chart $y^2=f(x)$. For $x\in\Q$, an irrational
ordinate $s+t\sqrt D$ again has $s=0$ and gives $Dt^2=f(x)$
with $t\ne0$. Conversely such an equation gives a new point for
$D\ne1$. The chart and its finite complement are the inputs in
\leanref{BeyondBox/GranvilleTwists/Pencil}{54}{GranvilleTwists.PencilModel}. The coordinate calculation is
\leanref{BeyondBox/GranvilleTwists/Pencil}{38}{GranvilleTwists.new_fibre}.

Let $c',c''$ be the two restricted twist coefficients for $D\equiv1$
modulo four and its complement. By disjointness and uniqueness of a
leading coefficient, both are nonnegative and $c'+c''=c_2>0$.
The cutoffs in absolute value are $X$ and $X/4$ respectively. Thus
the field coefficient is $c'+4^{-1/(g+1)}c''>0$. The split label,
points at infinity and all labels off the pencil cost at most a
polynomial in $1+\log X$, absorbed by reducing the saving if necessary.
See \leanref{BeyondBox/GranvilleTwists/Conjugates}{75}{GranvilleTwists.CurvePoints.new_without_pencil},
\leanref{BeyondBox/GranvilleTwists/Conjugates}{81}{GranvilleTwists.CurvePoints.new_with_pencil} and
\leanref{BeyondBox/GranvilleTwists/Synthesis}{70}{GranvilleTwists.granville_fields}.

For the modular application the inputs are genus two, the canonical
pencil over $\Q$, the absence of rational noncuspidal points, finite
quadratic cusp pairs and the usual interpretation of noncuspidal
points. See \href{https://arxiv.org/abs/2401.14514}{Banwait and Derickx,
\emph{Torsion subgroups of elliptic curves over quadratic fields and a
conjecture of Granville}, Sections 1 and 5}. Deleting pairs consisting
of cusps removes at most finitely many labels. The group condition is
the exact additive order of a point on a Weierstrass elliptic curve
over the specified quadratic field. The required models remain explicit
hypotheses of \leanref{BeyondBox/GranvilleTwists/Modular}{86}{GranvilleTwists.modular_cases}.
\end{proof}

\section{New points of arbitrary fixed degree}
The natural object for \src{New_Points} is a closed point, which
retains more information than its field. Fix $n\ge2$ and a transitive
$G\le S_n$. Write $M_G(X)$ for the number of degree-$n$ closed
points on $C$ as above with residue discriminant at most $X$ and
permutation group on the embeddings conjugate into $G$. Define
\[
 \findx(\sigma)=n-\#\{\text{cycles of }\sigma\},\qquad
 b(G)=\max_{\sigma\ne1,\ \sigma\in G}
           \frac{1-1/\ford(\sigma)}{\findx(\sigma)}.
\]
Fixed points count as cycles. In particular $b(S_n)=1/2$ and
$b(A_3)=1/3$. Always $b(G)<1/\min_{\sigma\ne1}\findx(\sigma)$.

\begin{theorem}[Conditional bounds for new points]\label{fi:points}
Under (V) the draft obtains $M_G(X)\ll_{C,n,\eps}X^{b(G)+\eps}$
and gives the stronger exponent
$b(G)n(n+1)/(n(n+1)+1)+\eps$ by a canonical pencil.
With the uniform projective counting estimate of Barreto and Price
(Theorem 3.1 and Corollary 1.4 in the version used by the draft)
it gives $b(G)n/(n+g-1)+\eps$. This last input is itself proposed
under an empty-boundary consequence of (V).
\end{theorem}

A point gives a rational orbit on $C^n/G$ away from diagonals.
Ordering its conjugates is a finite \'etale torsor there. The crucial
accounting takes place on products of these spaces, where several
torsors can ramify on the same component. On a smooth model let $e_i$
be the inertia order of the product torsor at a boundary component
$D_i$, and put $\Delta=\sum_i(1-1/e_i)D_i$. The canonical class of
the normalization pulls back $K+\Delta$ in codimension one.

\begin{lemma}[The local comparison]
At a good tame prime meeting a single component of inertia order $e>1$
to order $u$, the excess of the truncated charge over $u/e$ is at most
$b(G)$ times the sum of the discriminant exponents at the sites.
\end{lemma}
\begin{proof}
For inertia generator $\sigma$ the specialized generator is
$\sigma^u=(\tau_i)_i$. Its order $\ell=e/\gcd(e,u)$ is the least
common multiple of the orders $\ell_i$ of the $\tau_i$. Hence
\[
 1-\frac{u}{e}
 \le 1-\frac1\ell
 \le 1-\prod_i\ell_i^{-1}
 \le \sum_i(1-\ell_i^{-1})
 \le b(G)\sum_i\findx(\tau_i).
\]
The last sum of indices is the sum of tame discriminant exponents.
\end{proof}

To justify single-component contact for bounded depth, blow up pairs
of boundary branches. Orders $(u,v)$ become
$(u-w,v-w,w)$ with $w=\min(u,v)$ and zeros deleted. Total contact
decreases at every affected crossing. After $M$ rounds processing all
pairs present at the start of each round, any section of original
depth at most $M$ meets at most one component. Deeper primes cost at
most $1/M$ times the \emph{original} boundary height. Thus the height
constant used to choose $M$ is independent of the later resolution.
Subtracting the local $u/e$ charges from (V) with reduced ramified
boundary now bounds $h_{K+\Delta}$ by $b(G)\sum_i\log|\fdisc K_i|$
plus an arbitrarily small multiple of the initial height and $O(1)$.

\subsection*{Keeping the positive height}
A first comparison with independent coordinate projections to $C$
puts points at polynomial height. On a populated height interval write
$h_{\mathcal L}=(\alpha+o(1))\log X$ for the descent of the exterior
product of $K_C$ and let the population be $X^{\gamma+o(1)}$.
The support selection and transverse hyperplane argument of
\src{New_Points} give, for support dimension $r\ge1$,
\[
                       \gamma+\frac{r}{n}\alpha\le b(G).
\]
Indeed $r$ independent coordinates per site each have height
$h_{\mathcal L}/n+O(1)$ by conjugacy. On $s$ sites the condition of
lying on one transverse hyperplane has codimension $s$. Its blowup
adds $(s-1)\log p$ at a common auxiliary prime, with $\log p$ as
close to $\gamma\log X$ from below as needed. The parameter of the
support and the hyperplane cost $O(\log X)$ once for the product.
The technical selection lemma finds points spanning the required
bounded-degree tests in the fibre. Interpolation in lifts of the
hyperplane coefficients and then in the sites avoids the fixed
exceptional set. Dividing by $s\log X$ gives the inequality in the
limit. The order matters here. The support family is chosen before
$s$, the model before the prime.

A base-point-free canonical pencil induces a finite map to
$\operatorname{Sym}^n\PP^1=\PP^n$ with hyperplane pullback $\mathcal L$.
Thus $\gamma\le(n+1)\alpha$, proving the elementary improvement.
For the sharper bound the Abel map has only polylogarithmically many
rational images. On a positive-dimensional complete linear system
$\mathcal L$ has degree $2g-2$ on lines, by intersecting members
with a canonical divisor. The stated projective estimate on the
intersections with the support gives $\gamma\le(r+1)\alpha/(2g-2)$.
Eliminating $\alpha$ gives
\[
 \gamma\le \frac{b(G)n(r+1)}{n(r+1)+r(2g-2)}
           \le\frac{b(G)n}{n+g-1}.
\]

For all degree-$n$ fields and separately for $S_n$ fields, division
by the Bhargava--Shankar--Wang lower bound
$\gg X^{1/2+1/(n-1)}$ for $n\ge3$ gives proportion
$O(X^{-1/(n-1)+\eps})$ with a new point. For $n=2$ the analogous
bound is $O(X^{-1/2+\eps})$. This addresses the all-fields question
of Khawaja and Siksek over $\Q$ under (V). For prescribed groups or
local conditions a lower bound exceeding $X^{b(G)}$ by a fixed power
is sufficient and must be supplied separately.

\subsection*{New points on curves. Discriminants and heights}

Let $G$ act on $n$ letters and write $\operatorname{ind}(\tau)$ for
$n$ minus the number of cycles of $\tau$, with fixed points counted.
Take any $b\geq 0$ with
\[
 1-\frac1{\operatorname{ord}(\tau)}
     \leq b\,\operatorname{ind}(\tau)\qquad(\tau\in G).
\]
We use the rational truncated inequality on the fixed pairs in the
geometric presentations. It gives an upper bound for $h_{K_Y+B}$ by
$N_B^{(1)}+\eta h_A+O(1)$ off a proper closed set, for each positive
rational $\eta$. The class of pairs and the inequality are explicit
hypotheses. The specialization from the upstream statement is
\leanref{BeyondBox/NewDiscriminant/Main}{28}{BeyondBox.NewDiscriminant.rational}.

\begin{lemma}[Separating shallow contacts]
Suppose that pair blowups have the ordinary coordinate charts for a
strict normal crossings boundary. For any $M$ there is one finite
schedule such that every section of initial total contact at most $M$
meets at most one final component at a good prime.
\end{lemma}
\begin{proof}
Use a fresh label for each exceptional divisor. Empty loci can be
included with order zero. In a round, visit every pair of distinct
old labels. Blowing up a pair of orders $u,v$ replaces them by
$u-a,v-a,a$ with $a=\min(u,v)$. Total contact drops by $a$.
If the total is unchanged throughout the round then every old order
is unchanged and every visited pair had zero minimum to begin with.
Moreover a crossing at the end requires a crossing at the start,
since a step outside a crossing changes no old order and adds a zero.
A crossing surviving $M$ rounds therefore costs at least $M$ in
addition to its positive final mass. This proves the claim.
\leanref{BeyondBox/NewDiscriminant/Contact}{151}{BeyondBox.NewDiscriminant.Contact.separate}
\end{proof}

\begin{proposition}[Uniform tuple comparison]
In the boundary and local chart data of
\leanref{BeyondBox/NewDiscriminant/Comparison}{42}{BeyondBox.NewDiscriminant.Model}, let $\pi$ be the ordering
cover with $s$ sites, let $B$ be its reduced branch divisor and set
$\Delta=\sum_i(1-1/e_i)D_i$. Here $e_i$ are the ramification indices
along the boundary. For each $\rho>0$ there is a fixed model and
generic open on which
\[
 h_{K_Y+\Delta}(y)\leq
 b\sum_{j=1}^s\log|\operatorname{Disc}K_j|+\rho h(x)+O(1).
\]
\end{proposition}
\begin{proof}
At a good prime of shallow contact, suppose the lift meets $B$.
There is then a single component, of order of contact $u>0$, with
geometric inertia generator $\sigma\in G^s$ of order $e$.
In the split tame chart write the section value as $c\varpi^u$,
where $\varpi$ is a uniformizer and $c$ is a unit. For the root order
$m$ prime to the residue characteristic, a root of $X^m-c$ in the
algebraically closed residue field is simple. Hensel's lemma therefore
gives a unit root $a$. Eisenstein and Gauss give irreducibility of
$X^m-\varpi$ over the fraction field. Write $t$ for the adjoined root.
A root-of-unity automorphism sends $t$ to $\xi t$ and fixes $a$.
Consequently it sends $at^u$ to $\xi^u at^u$. Cancellation identifies
the ratio on the specialized root with $\xi^u$. Applying the given
homomorphism on the sheets gives $\tau=\sigma^u$.
\leanref{BeyondBox/NewDiscriminant/Kummer}{30}{BeyondBox.NewDiscriminant.Kummer.unit_root}
\leanref{BeyondBox/NewDiscriminant/Kummer}{55}{BeyondBox.NewDiscriminant.Kummer.uniformizer}
\leanref{BeyondBox/NewDiscriminant/Kummer}{104}{BeyondBox.NewDiscriminant.Kummer.section_action}
\leanref{BeyondBox/NewDiscriminant/Kummer}{121}{BeyondBox.NewDiscriminant.Kummer.chart}
Label the geometric embeddings at a prime $\mathfrak q$ over $p$
by their residue embeddings. The local inputs say these labels are
surjective, have inertia orbits as fibres and that the different
has order $e'-1$ at $\mathfrak q$, with $e'$ the ramification index.
Thus there are $f$ cycles over this prime, with $f$ the residue
degree. In counting cycles we assign a moved letter its unique
nontrivial cycle factor and each fixed letter its own singleton.
These two kinds of names count exactly the labels.
\leanref{BeyondBox/NewDiscriminant/Cycles}{67}{BeyondBox.NewDiscriminant.Cycles.count}
Indeed, the norm of a prime $\mathfrak q$ above $p$ is $p^f$,
and the norms of the other primes are coprime to $p$. Multiplicativity
gives the sum of $f$ times the local exponents of the different.
Its norm is the absolute discriminant, while $\sum_{\mathfrak q}fe'$
is the degree and $\sum_{\mathfrak q}f$ is the number of cycles. Thus
$\operatorname{ord}_p(\operatorname{Disc}K_j)=\operatorname{ind}(\tau_j)$.
\leanref{BeyondBox/NewDiscriminant/Cycles}{111}{BeyondBox.NewDiscriminant.Different.Labelling.value}
\leanref{BeyondBox/NewDiscriminant/Cycles}{126}{BeyondBox.NewDiscriminant.Kummer.numberFieldChart}
\leanref{BeyondBox/NewDiscriminant/Inertia}{160}{BeyondBox.NewDiscriminant.RootChart.power}

The order of $\tau$ is $e/\gcd(e,u)$ and is the least common
multiple of its component orders.
\leanref{BeyondBox/NewDiscriminant/Main}{165}{BeyondBox.NewDiscriminant.specialized_order}
Put $L=\prod_j\operatorname{ord}(\tau_j)$. Since $\sigma^{uL}=1$,
we have $e\leq uL$. Repeated use of
$1-ab\leq(1-a)+(1-b)$ for $a,b\in[0,1]$ gives
\[
 1-u/e\leq 1-1/L
 \leq \sum_j(1-1/\operatorname{ord}(\tau_j))
 \leq b\sum_j\operatorname{ind}(\tau_j).
\]
\leanref{BeyondBox/NewDiscriminant/Inertia}{88}{BeyondBox.NewDiscriminant.IndexBound.local_charge}

For deep contact, $m_p>M$, charge the prime to $(m_p/M)\log p$ on
the original model. For shallow contact, the term $(u/e)\log p$
is the local height of $B-\Delta$. Partial sums of the heights of
these two effective divisors are bounded by their total heights plus
constants. Summing the remaining local exponents uses ordinary
factorization of the absolute discriminants. Bad primes in the
truncated count cost a fixed sum of logarithms. This gives
\[
 N_B^{(1)}(y)\leq h_{B-\Delta}(y)
      +b\sum_j\log|\operatorname{Disc}K_j|
      +M^{-1}h_{D_0}(y_0)+O_M(1).
\]
\leanref{BeyondBox/NewDiscriminant/Comparison}{147}{BeyondBox.NewDiscriminant.Model.count_bound}
First choose $M$ with $C_0/M\leq\rho/2$ using the original
$h_{D_0}\leq C_0h+O(1)$. Next choose the final model, and only then
choose $\eta$ with $\eta C_M<\rho/2$ for its ample comparison
$h_A\leq C_M h+O_M(1)$. Subtraction of $h_{B-\Delta}$ from the
truncated inequality finishes the proof.
\leanref{BeyondBox/NewDiscriminant/Main}{34}{BeyondBox.NewDiscriminant.discriminant_comparison}
\leanref{BeyondBox/NewDiscriminant/Main}{60}{BeyondBox.NewDiscriminant.Residues.comparison}
\end{proof}

\begin{lemma}[Extending ordering maps]
Let $f:U'\to Y$ be the quasi-compact quasi-separated morphism from the
ordered cover of the open chart to its compactification. Suppose all
site maps $g_j:Y\to W$ lift on $U'$ through a finite map $X\to W$.
Then the lifts extend uniquely to the relative normalization of $Y$
in $U'$. On a smooth chart over $Y$ where the pullback of $f$ is
finite \'etale, the normalized cover is \'etale.
\end{lemma}
\begin{proof}
Each lift gives a factorization of $f$ through
$Y\times_{W,g_j}X$, integral over $Y$. Apply the universal property
of relative normalization and compose with the projection to $X$.
All sites use the same normalization. On the smooth chart formation
of the normalization commutes with base change. There the cover is
already integral as a morphism, so the normalization leaves it unchanged.
\leanref{BeyondBox/NewDiscriminant/Normalization}{56}{BeyondBox.NewDiscriminant.Ordering.extend_tuple}
\leanref{BeyondBox/NewDiscriminant/Normalization}{78}{BeyondBox.NewDiscriminant.Ordering.etale}
\end{proof}

\begin{lemma}[Canonical comparison on the cover]
Suppose the normal component is supplied with the coordinate,
differential and absolute-height data of
\leanref{BeyondBox/NewDiscriminant/Cover}{190}{BeyondBox.NewDiscriminant.Cover}. Let $k$ be the relative
transcendence degree of the function field over the parameter and
dual variables. If all site heights $h_{\mathcal L}$ are at least $L$,
and the centre has codimension $m+1$, then
\[
 m h_E+\frac{k}{n}L
 \leq h_{K_Y+\Delta}+(d+1)h_t+(N+1)h_w+O(1).
\]
Here $h_t,h_w$ are the heights on the target projective spaces of
dimensions $d,N$. Missing projective factors contribute zero.
\end{lemma}
\begin{proof}
The coordinate functions on the ordered sites generate a subfield
over which the full function field is algebraic. Choose a
transcendence basis from these functions and index it by $k$ elements.
This simultaneous choice suffices because the same lower bound
holds at every site.
\leanref{BeyondBox/NewDiscriminant/Cover}{42}{BeyondBox.NewDiscriminant.Projections.select}
The height of each chosen curve coordinate is at least $L/n-O(1)$,
by summing the bounded differences between its canonical height
and those of its conjugates and using the descent identity.

At a prime upstairs with ramification index $e$, write $c$ for
the downstairs canonical coefficient and $b'=1_{e>1}$. The
logarithmic pullback has coefficient $e(c+b')$. The adjustment
for $B-\Delta$ is $b'$. Their difference is $ec+e-1$, the upstairs
canonical coefficient by the tame different formula. This calculation
only uses orders in codimension one.
\leanref{BeyondBox/NewDiscriminant/Cover}{85}{BeyondBox.NewDiscriminant.Ramification.canonical}

Let $V=\PP^d\times(\PP^N)^\vee\times C^k$. At each prime above
the centre's exceptional divisor, the map to $V$ factors locally
through the ordinary blowup on the ordered smooth chart. In the
normal coordinates of this chart the blowup sends
$(u,v_1,\ldots,v_m)$ to $(u,uv_1,\ldots,uv_m)$, with determinant $u^m$.
The remaining regular factor may vanish. Away from the exceptional
locus the determinant is regular. Reading the orders of these
factors gives
\[
 K_T-f^*K_V-m\pi^*E\geq 0 .
\]
\leanref{BeyondBox/NewDiscriminant/Cover}{106}{BeyondBox.NewDiscriminant.Differential.effective}
On an integral component finite over $Y$, the image of a proper
closed support is closed and proper. In fact the generic point
specializes to every point of this component, while a finite fibre
is discrete. Thus no other point lies over the image of the generic
point. Avoid that closed image downstairs.
\leanref{BeyondBox/NewDiscriminant/Normalization}{104}{BeyondBox.NewDiscriminant.Ordering.avoid}
Apply additivity, $K_{\PP^j}\sim -(j+1)H$, and the effective divisor
lower bound off the support. The height argument uses only the
$\Q$-Cartier combinations in this computation.
\leanref{BeyondBox/NewDiscriminant/Cover}{215}{BeyondBox.NewDiscriminant.Cover.lower}
\end{proof}

\begin{lemma}[Ordering classes]
Let a closed point have residue field $K$ of degree $n>0$ and
suppose the action on its embeddings is contained in a conjugate
of $G$. Given the equivariant identification of its geometric fibre
with the embeddings of $K$, it gives a Galois-stable $G$-orbit of
distinct tuples. With an equivariant quotient map whose fibres
on distinct tuples are the $G$-orbits, the admissible closed points
inject into rational points of the quotient.
\end{lemma}
\begin{proof}
Separability gives $n$ embeddings into the algebraic closure.
The action on them is transitive by extension of embeddings to
automorphisms of the algebraic closure. Hence a uniform bound for
the variation of curve heights under these automorphisms gives the
required bound on the pairwise differences of conjugate heights.
\leanref{BeyondBox/NewDiscriminant/Orbits}{126}{BeyondBox.NewDiscriminant.Residues.transitive}
\leanref{BeyondBox/NewDiscriminant/Main}{99}{BeyondBox.NewDiscriminant.Fibres.heights}
Label the embeddings and choose $\theta$ so that the permutations of these
labels satisfy $\theta^{-1}\sigma\theta\in G$. Relabel by $\theta$.
Galois conjugation of the resulting tuple thus amounts to an
allowed permutation. The same holds throughout its $G$-orbit.
An equality of two such orbits gives a common tuple. Any entry
determines its closed point, since the geometric fibres of distinct
closed points are disjoint.
\leanref{BeyondBox/NewDiscriminant/Orbits}{188}{BeyondBox.NewDiscriminant.Fibres.injection}

The quotient image is Galois fixed. A geometric point of a scheme
$W$ over an algebraic closure is a pair consisting of a point of $W$
and an embedding of its residue field into that closure. Fixedness
forces each value of the embedding into $\Q$ by infinite Galois
theory, giving a rational point.
\leanref{BeyondBox/NewDiscriminant/Descent}{50}{BeyondBox.NewDiscriminant.Descent.rational}
Conversely a rational image of an ordering is fixed. Equivariance
and separation of orbits show that every conjugate tuple arises
by a permutation in $G$. Since the letters are distinct, the
permutation is unique. Thus the corresponding action is contained
in a conjugate of $G$. The preceding disjointness argument gives
the injection.
\leanref{BeyondBox/NewDiscriminant/Descent}{167}{BeyondBox.NewDiscriminant.OrderingQuotient.represents_iff}
\leanref{BeyondBox/NewDiscriminant/Descent}{160}{BeyondBox.NewDiscriminant.OrderingQuotient.injection}
The field discriminants in this construction are nonzero and
invariant under isomorphism by the Mathlib number field results.
\leanref{BeyondBox/NewDiscriminant/Orbits}{45}{BeyondBox.NewDiscriminant.Residues.equal}
\end{proof}

\begin{corollary}[Uniform cutoff]
Given the indicated presentations on the fixed integral supports and
the dimension descent data, $h_{\mathcal L}(x)\leq
C(1+\log|\operatorname{Disc}K|)$ uniformly.
\end{corollary}
\begin{proof}
On a support of dimension $r>0$ apply the comparison with one site,
$k=r$, no exceptional contribution, and no projective cost.
The embedding height satisfies $h\leq q h_{\mathcal L}+O(1)$.
Choose $\rho$ with $\rho q<r/n$ and absorb the height error into
the positive coefficient on the left. This bounds
$h_{\mathcal L}/(1+\log|\operatorname{Disc}K|)$ on a generic open.
Use the supplied finite covers by smaller supports on the
complement, or on the full rational locus of any support not
geometrically integral. In dimension zero the inputs are finite.
Strong induction bounds the ratio over all supports and permissible
orderings, using a separate generic estimate on each support.
\leanref{BeyondBox/NewDiscriminant/Single}{44}{BeyondBox.NewDiscriminant.Strata.bound}
\leanref{BeyondBox/NewDiscriminant/Main}{148}{BeyondBox.NewDiscriminant.OrderingQuotient.height}
\end{proof}

\begin{proposition}[Fixed product length]
Assume the presentations for a moving support of dimension $r$ and its
$s$-fold product, $s\geq2$. Suppose $\alpha\log X\leq h_{\mathcal L}$
and $|\operatorname{Disc}K|\leq X$ at every retained site,
$h_t\leq C_1\log X+O(1)$, and suppose the transverse spanning
conclusion holds for every fixed test degree and prime cutoff, in
$X^\lambda\leq p\leq X^\mu$. Then eventually
\[
 \left((s-1)\lambda+\frac{sr}{n}\alpha\right)\log X
 \leq \left(B_s+1+(d+1)C_1+(N+1)\mu\right)\log X+O_s(1),
\]
where $B_s=sb$.
\end{proposition}
\begin{proof}
There is one equation at each site. Its nonzero derivative in its own
fibre direction gives a surjective joint differential by varying the
sites independently, even for equal sites.
\leanref{BeyondBox/NewDiscriminant/Choice}{119}{BeyondBox.NewDiscriminant.incidence_surjective}
The cutoff and the fixed parameter height estimate bound the Segre
height by $C_s\log X+O_s(1)$ on lifts with $h_w\leq\mu\log X+O(1)$.
The coefficient $C_s$ is independent of the additive constant for the
lifts. Choose $\rho C_s<1$, fix the model and the exceptional open,
then fix the degree $D$ of its separating equation.

Use the spanning conclusion with this degree. Interpolation on the
coefficient grid and successive replacement of the sites give a tuple
inside the open, with every coefficient of its integral lift bounded
by $p(D+1)$ and with all reductions transverse. The projective height
therefore costs at most $\log p+\log(D+1)$.
\leanref{BeyondBox/NewDiscriminant/Choice}{80}{BeyondBox.NewDiscriminant.Family.choose}
Each integral incidence equation vanishes modulo $p$. The pullback
generators of the centre ideal and the effective metric give
$h_E\geq\log p-O_s(1)$.
\leanref{BeyondBox/NewDiscriminant/Choice}{161}{BeyondBox.NewDiscriminant.Family.Blowup.exceptional}
Combine the upper comparison and the canonical lower bound at this same
lift with $m=s-1$, $k=sr$ and $L=\alpha\log X$.
\leanref{BeyondBox/NewDiscriminant/Product}{191}{BeyondBox.NewDiscriminant.Product.bound}
\end{proof}

\begin{remark}[Geometric inputs]
The implications above use supplied smooth models, spreading and
split tame chart data, the local different and inertia orbit readings,
maps into the ordering quotient, identification of the chosen
normalization, differential chart readings on the normal component,
the absolute height rules, the equivariant quotient with its orbit
fibres, the fixed-support presentations and dimension descent, and separating polynomials
on the family. Producing
these data for a given curve and its torsors is a separate formal
obligation. The transverse spanning hypothesis is passed to the product
argument separately.

See the Stacks Project on
\href{https://stacks.math.columbia.edu/tag/035I}{relative normalization},
\href{https://stacks.math.columbia.edu/tag/03GP}{integral maps},
\href{https://stacks.math.columbia.edu/tag/03GV}{smooth base change},
\href{https://stacks.math.columbia.edu/tag/0BRM}{Abhyankar's lemma},
\href{https://stacks.math.columbia.edu/tag/0BMB}{purity of the branch locus}
and \href{https://stacks.math.columbia.edu/tag/0FUT}{blowups of smooth
centres}. For the different and its norm see A.~V.~Sutherland,
\href{https://math.mit.edu/classes/18.785/2021fa/LectureNotes12.pdf}
{The different and the discriminant}, Theorems 12.17 and 12.27.
For height comparisons see Y.~Matsuzawa,
\href{https://arxiv.org/abs/2008.08153}{Height functions associated
with closed subschemes}, Theorem 4.33, and J.~H.~Silverman,
\href{https://arxiv.org/abs/math/0407415}{Generalized greatest common
divisors, divisibility sequences, and Vojta's conjecture for blowups}.
\end{remark}

\subsection*{Moving supports and a transverse prime}

For a populated height range of positive exponent \(\gamma\), we
need a prime whose logarithm approaches \(\gamma\log X\) from below.
The support family must already be fixed when the number of sites
and the equations defining the exceptional set are chosen.
The selection argument is adapted from K.~Barreto and L.~Price,
\href{https://hexagonmath.org/pdf/2612.02325v1}{Concentration of rational
points, Hypothesis \(K\), and the weak Manin conjecture}, Section~4.
Their Lemma~4.1 is stated in a range whose lower endpoint exceeds a
geometric threshold.  Here the lower endpoint need only be positive.
The following proof uses two independent blocks of samples.

\begin{lemma}
Let the cardinalities of finite sets \(E_i\) tend to infinity.  Suppose
there is an ambient support containing all sites, and a support of
dimension zero contains at most one site.  Along a subsequence there
are supports \(Y_i\) of one positive dimension and bounded degree such
that \(A_i=E_i\cap Y_i\) contains a fixed positive fraction of \(E_i\).
For each fixed \(K\), uniformly over sets whose trace on \(Y_i\) can
be covered by at most \(K\) lower-dimensional supports of degree at
most \(K\), the fraction of \(A_i\) lying in that set tends to zero.
\end{lemma}

\begin{proof}
Minimize the dimension among all possible fixed positive fractions,
degree bounds and subsequences.  The dimension is positive by the
cardinality assumption.  For each lower dimension and fixed degree
bound the largest fraction of the original set captured by a support
tends to zero, since otherwise it would witness a smaller minimum.
There are finitely many lower dimensions.  Sum the resulting bounds
over the cover and divide by the retained fraction.
\leanref{BeyondBox/MovingSupports/Geometric}{58}{BeyondBox.MovingSupports.SupportSystem.selectGeometric}

For rational traces, an irreducible geometric component which does
not descend meets all its rational sites in its intersection with a
distinct conjugate.  Decompose this intersection and continue.  The
dimension decreases at each step.  Given the bounded component and
intersection estimates of B\'ezout and the conjugacy alternative, this
gives a uniform bound for the number and degree of the final supports.
\leanref{BeyondBox/MovingSupports/Family}{182}{BeyondBox.MovingSupports.Pieces.decomposition}

Fix a separating degree for the supports.  The sample spans the
same space of rational evaluation vectors as the rational trace of
its support.  Indeed any functional annihilating the sample gives a
polynomial cut containing all the sample, so escape forces it to vanish
on the rational trace.  A separating form shows that the inverse image of this
linear space is exactly the support on the given chart.  Clear each
row by a nonzero scalar, choose a row basis from the sample, and
pass to a subsequence of fixed span dimension.  The same minimization
for the sequence of parameters in this Grassmannian gives a subsequence
avoiding each fixed lower-dimensional cut eventually.
For a constructible condition, write the good set as a finite union
of differences of closed sets.  If the condition holds infinitely
often on this subsequence, some piece has full outer closed set and
proper inner closed set.  This gives a dense open of good parameters.
For Veronese coordinates bounded by \(X^C\), a minor of size \(k\)
is at most \(k!X^{kC}\) in absolute value, by expanding its determinant.
These statements control the parameter choice and its height.
\leanref{BeyondBox/MovingSupports/Parameter}{56}{BeyondBox.MovingSupports.SupportSystem.DenseSequence.shrink}
\leanref{BeyondBox/MovingSupports/Span}{30}{BeyondBox.MovingSupports.SupportSystem.Escapes.span}
\leanref{BeyondBox/MovingSupports/Span}{107}{BeyondBox.MovingSupports.one_family}
\leanref{BeyondBox/MovingSupports/Span}{74}{BeyondBox.MovingSupports.basis_minors}
\end{proof}

\begin{proposition}
Suppose \(X\to\infty\), \(L=|A|\ge cX^\gamma\), \(c>0\), and
\(0<\lambda<\mu<\gamma\).  Work on a fixed smooth family chart
with injective affine coordinates, integral homogeneous representatives
of size \(X^{O(1)}\), and the principal-open reduction criterion below.
Each good reduction has a nonzero fibre tangent vector.  Assume uniform
escape and bounded lower-dimensional covers of geometrically proper
polynomial cuts in each fixed degree.  In dimension one assume the
reduced components have projections to the affine line with uniformly
bounded total fibre size.  In higher dimension assume the coordinate
functions generate a subalgebra over which the function field is
algebraic, of transcendence degree at least two.

For every fixed degree and lower prime cutoff, all sufficiently
late samples admit a prime \(X^\lambda\le p\le X^\mu\) above the cutoff
and a nonconstant affine equation modulo \(p\).  The good sites on
which the equation cuts the fibre transversely span the same rational
evaluation space in that degree as the rational trace of the fibre.
\end{proposition}

\begin{proof}
Write \(w_p=(\log p)/p\).  Apply the prime number theorem for
\(\theta(y)=\sum_{p\le y}\log p\).  For all sufficiently large \(x\)
we have
\[
 \theta(4x/3)-\theta(x)
   \ge (99/100)(4x/3)-(101/100)x \ge (4x/3)/5 .
\]
Thus each interval \((x,4x/3]\) contributes at least \(1/5\) in
weight.  With \(U=(\mu-\lambda)\log X\), fit \(\lfloor3U\rfloor\) consecutive
such intervals starting at \(X^\lambda\), using \(\log(4/3)\le1/3\).
Their total weight is at least \(U/2\) once \(U\ge2\).
Suppose the integral coordinates of a site and its parameter
have polynomial height, and a fixed principal open describes the
good reduction conditions after excluding finitely many primes.
Multiply its defining form by the required denominators.  This gives
a nonzero integer divisible by every prime of bad reduction in the
range.  Its absolute value is at most \(X^C\) for a common constant
\(C\), by induction using addition and multiplication by a coordinate.  Thus the weighted mean bad fraction, summed over the primes,
is at most \(CX^{-\lambda}\log X\).  On curves one prime therefore keeps
at least half the points.  Project the reduced components to the
affine line with bounded fibres.  This leaves \(O(p)\) classes, so
one class has size tending to infinity.  A proper fixed-degree cut
on a curve lies in a bounded union of zero-dimensional supports,
each containing at most one site.  The class spans, and a nonzero tangent vector at
its reduction gives a transverse equation.
\leanref{BeyondBox/MovingSupports/Supply}{79}{BeyondBox.MovingSupports.prime_mass}
\leanref{BeyondBox/MovingSupports/Principal}{59}{BeyondBox.MovingSupports.principal_chart}
\leanref{BeyondBox/MovingSupports/Interpolate}{110}{BeyondBox.MovingSupports.curve_select}

In higher dimension fix \(K>0\).  Call a site heavy at \(p\) if at
least \(L/(2Kp)\) \emph{other} good sites have the same good reduction.
Write \(b_p\) for the heavy fraction.  We prove
\[
                  \sum_p w_pb_p=o(\log X).
\]
Fix \(n\ge1\) and let \(m=n^2\).  Take two blocks of \(m\) independent
uniform samples with replacement.  Mark each first-block row if it
has a good collision with a distinct original site in the second
block.  Let \(c_p\) be the number of marks.  Conditional on a heavy
first-block site, the probability of a mark is at least \(m/(4Kp)\)
for all large \(X\).  Indeed if the single-draw hit probability is
at least \(u\) with \(mu\le1\), the probability \(q\) of any hit
satisfies \(q\ge mu(1-q)\), by counting the disjoint events of a
unique hit.  Consequently
\[
 \frac{m^2}{4K}\sum_p w_pb_p
             \le {\mathbb E}\sum_p c_p\log p .
\]
\leanref{BeyondBox/MovingSupports/Draws}{65}{BeyondBox.MovingSupports.hit_bound}
\leanref{BeyondBox/MovingSupports/Score}{115}{BeyondBox.MovingSupports.score_average_lower}

If the function field has transcendence degree at least two and
is algebraic over the algebra generated by the affine coordinates,
some two coordinates are algebraically independent.  Use the \(2m\)
monomials in that pair with exponents in
\([0,2n)\times[0,n)\), homogenized to degree \(3n\).  Any nonzero
linear combination is nonzero at the generic point by independence
and the distinct exponent pairs.  Its zero locus is covered by
boundedly many lower-dimensional supports of bounded degree under
the stated geometric estimates.
The cleared rows are integral.  Escape bounds the probability of
each nonzero linear test vanishing by \(1/(2m^2)\) for fixed \(n\)
and all large \(X\).  Replace the rows of the identity matrix by the
sampled rows in turn.  When the previous determinant is nonzero,
the new determinant is a nonzero linear functional of the next row.
The probability of singularity is thus at most \(1/m\).
\leanref{BeyondBox/MovingSupports/Generic}{70}{BeyondBox.MovingSupports.independent_pair}
\leanref{BeyondBox/MovingSupports/Generic}{49}{BeyondBox.MovingSupports.box_nonzero}
\leanref{BeyondBox/MovingSupports/Determinant}{32}{BeyondBox.MovingSupports.singular_mass}

Choose one constant \(C'\) bounding both the logarithmic cost of
each distinct-site collision and the logarithmic size of homogeneous
coordinates in units of \(\log X\).  The former follows by clearing
a nonzero difference of affine coordinates.  If the determinant is
nonzero, subtraction against the untouched second block gives one
factor of \(p\) per mark, since good denominators are units at \(p\).
Hence the score is at most
\(\log((2m)!)+6mnC'\log X\).
For every sample, including a singular one, it is at most
\(m^2 C'\log X\) by summing over pairs across blocks.  Exact duplicate
sites cost nothing by definition.  The expected score is therefore
at most
\[
        \log((2m)!)+m(6n+1)C'\log X .
\]
First choosing \(n\) large and then \(X\) large proves the heavy
fraction estimate.
\leanref{BeyondBox/MovingSupports/Determinant}{74}{BeyondBox.MovingSupports.repeated_dvd}
\leanref{BeyondBox/MovingSupports/Score}{201}{BeyondBox.MovingSupports.heavy_bound}

Let \(H\) bound the dimension of the required restriction space
and set \(K=32H^2\).  Some prime leaves \(M\ge L/2\) good light
sites.  Their residue classes have size at most
\(2M/(Kp)\), including the omitted diagonal.  If the restriction
space has dimension \(k\), every rational hyperplane contains fewer
than \(M/k\) evaluation vectors by escape.  Barthe's radial isotropy
theorem supplies unit vectors \(u_x\), obtained by one invertible
real linear map and individual rescalings, with
\(\sum_xu_xu_x^{\mathsf T}=(M/k)I\).
For this specialization the weights are \(k/M\).  Any nonempty
subset of rank less than \(k\) lies in a rational hyperplane, so its
total weight is strictly less than one and hence less than its rank.
Full-rank proper subsets have total weight less than \(k\).
These are the strict basis-polytope inequalities.  See
S.~Artstein-Avidan, H.~Kaplan and M.~Sharir,
\href{https://arxiv.org/abs/2005.04918}{On radial isotropic position},
Section~2, Lemma~2.6 and Proposition~2.7.
\leanref{BeyondBox/MovingSupports/Isotropy}{95}{BeyondBox.MovingSupports.UniformBarthe.specialize}

Choose an affine equation uniformly, including the constant
coefficient.  Distinct residue points have independent values.
At each site the value and the derivative along one given nonzero
tangent vector are independent and uniform.  Let \(V\) be the squared
Frobenius deviation of the sum of the incident projectors from its
mean, and \(B\) the number of incident sites with zero derivative.
Only same-class covariance contributes, so
\[
 {\mathbb E}V\le\frac{2M^2}{Kp^2},
 \qquad {\mathbb E}B\le\frac{M}{p^2}.
\]
Put \(t=M/(2Hp)\).  For \(p\ge8H\), the expectation of \(V+tB\)
is less than \(t^2\).  Choose an equation attaining a value below
this bound.  The deviation in any unit direction has magnitude less
than \(t\) by Cauchy--Schwarz, and deleting the bad projectors costs
less than \(t\) in that direction.  The expected quadratic mass was
\(M/(kp)\ge2t\), so every unit direction retains positive mass.
This excludes a zero equation and proves spanning.  Pulling each
linear test back through the basis change gives the asserted
interpolation on the rational trace.  The evaluation space contains
a nonzero vector, so the retained set is nonempty and a nonvanishing
derivative forces a nonzero linear coefficient.
Thus one may first choose the
number of sites, then its fixed geometric model and exceptional
equations, and only then the prime for the required degree and cutoff.
\leanref{BeyondBox/MovingSupports/Barthe}{135}{BeyondBox.MovingSupports.affine_select}
\leanref{BeyondBox/MovingSupports/Endpoint}{192}{BeyondBox.MovingSupports.MovingChart.select}
\leanref{BeyondBox/MovingSupports/Literal}{48}{BeyondBox.MovingSupports.MovingChart.span_selection}
\end{proof}

\begin{remark}
The chart and family inputs record arithmetic representatives, good
reduction, tangent directions, and uniform degree bounds.  The
scheme-theoretic identifications require the given geometric model.
For generic flatness, reduced and irreducible fibres, and fibre
dimension see the Stacks Project,
\href{https://stacks.math.columbia.edu/tag/0529}{0529},
\href{https://stacks.math.columbia.edu/tag/0574}{0574},
\href{https://stacks.math.columbia.edu/tag/0553}{0553} and
\href{https://stacks.math.columbia.edu/tag/05F6}{05F6}.
\end{remark}

\subsection*{Degree, permutation index and the counting function}

We count closed points with their
residue fields.  In the formalization a point $x$ has an actual number
field $K_x$ of degree $n$.  An ordering of the embeddings into an
algebraic closure identifies the action on them with a subgroup of
$S_n$.  Admission to the count means that some conjugate of this
subgroup lies in $G$.  Write $D(x)=|\operatorname{disc} K_x|$ and
$M_G(X)=\#\{x\text{ admitted}:D(x)\le X\}$.  In particular, different
points with isomorphic residue fields count separately.
See \leanref{BeyondBox/NewPoints/Closed}{26}{BeyondBox.NewPoints.closedSet}.

For $\sigma\in S_n$, put
\[
 I(\sigma)=n-\#\{\text{cycles, including fixed points}\},\qquad
 b(G)=\max_{\sigma\in G\setminus\{1\}}
       \frac{1-1/\operatorname{ord}(\sigma)}{I(\sigma)}.
\]
If the nontrivial cycles have lengths $j_i$, then
$I(\sigma)=\sum_i(j_i-1)$, so this index is positive away from the
identity.  Index one forces a transposition, giving ratio $1/2$.
Larger indices give ratios less than $1/2$.  A transposition attains
the bound for $S_n$.  In $A_3$ every nonidentity element has order
three and index two, giving $1/3$.  Evaluating at an element attaining
the maximum also gives $b(G)<1/\min_{\sigma\ne1} I(\sigma)$.
These calculations use the actual finite permutations and their
cycle types.  See \leanref{BeyondBox/NewPoints/Actions}{37}{BeyondBox.NewPoints.b_symmetric},
\leanref{BeyondBox/NewPoints/Actions}{53}{BeyondBox.NewPoints.b_alternating_three} and
\leanref{BeyondBox/NewPoints/Index}{129}{BeyondBox.NewPoints.b_lt_a}.

\subsection*{Combining the geometric comparisons}

The geometric inputs are explicit.  The single-site strata and
their height models give a cutoff
$0\le h(x)\le C(1+\log D(x))$ under (V), for the normalized height
of the descent of the exterior product of the canonical bundles.
The moving support system has bounded degree decompositions for
proper cuts.  On one smooth affine family after shrinking, the
reduction charts, the incidence blowups, the resolved fixed pairs
and the finite-cover height data are required as in the local and global
comparisons.  The prime selection uses the radial position input
in the moving-support argument.  To bound the support parameter, take the span of the
Veronese rows of the sample.  A proper subspace of the geometric
span would cut out a lower-dimensional cover containing the
sample, contradicting escape.  A basis drawn from the sample
has polynomially bounded integral representatives.  If each
entry is at most $X^L$ in absolute value and the rank is $m$,
every maximal minor has absolute value at most $m! X^{mL}$.
Pass to one rank and a generic parameter sequence.  The fixed
projection on the resulting parameter variety therefore has
height at most $C_1\log X+O(1)$ with $C_1=mL$ fixed before
taking powers.  See \leanref{BeyondBox/NewPoints/Path}{151}{BeyondBox.NewPoints.Veronese.select}.
These are requirements on the geometric realization of the
comparison.  In particular the formalization does not construct
those models for an arbitrary curve from smoothness and genus.
See \leanref{BeyondBox/NewPoints/Transfer}{45}{BeyondBox.NewPoints.CurveData} and
\leanref{BeyondBox/NewPoints/Transfer}{62}{BeyondBox.NewPoints.Inputs}.

\begin{lemma}
Suppose that, along a sequence $X\to\infty$, finite sets of
admitted points of discriminant at most $X$ have size $\gg X^\gamma$,
where $\gamma>0$.  Suppose the sets escape every bounded-degree
collection of lower-dimensional components in a support of fixed
positive dimension $r$ and bounded degree.  If
$h(x)\ge \alpha\log X$ throughout, with $\alpha\ge0$, then
\[
                    \gamma+(r/n)\alpha\le b(G).
\]
\end{lemma}
\begin{proof}
Choose the support family and affine charts.  Removing proper
bounded cuts costs $o(1)$ of the population.  Fix
$0<\lambda<\mu<\gamma$.  For each fixed product length $s\ge2$
the fixed-pair comparisons use a prime $X^\lambda\le p\le X^\mu$
and a transverse hyperplane.  The exceptional locus is determined
after the model has been fixed.  Its equations have bounded degree
for that model, without any uniform bound in $s$.

There are two separate uses of nonvanishing.  A good geometric tuple
can first be replaced one coordinate at a time by sampled rational
points, since each forbidden slice is covered by boundedly many
proper components.  This avoids an assumption of density of the
rational trace of every individual fibre.  Next take a test
polynomial of degree at most $D$ in each site and in the dual
coordinates.  For a nonzero residue vector $w$ of the transverse
hyperplane use the grid of lifts
\[
           w_i^{(0)}+p j,\qquad 0\le j\le D,\qquad
           0\le w_i^{(0)}<p .
\]
Every lift is nonzero, is at most $p(D+1)$ in each coordinate
and preserves the residue vector.  Vanishing for all grid choices
forces vanishing as a polynomial in the dual coordinates.  Then
vanishing on all site tuples from the spanning subset implies
vanishing on the entire product by successive one-site interpolation.
This contradicts the first nonvanishing.  In Lean these are
\leanref{BeyondBox/NewPoints/Selection}{53}{BeyondBox.NewPoints.Sample.trace_nonempty},
\leanref{BeyondBox/NewPoints/Grid}{52}{BeyondBox.NewPoints.lift_grid} and
\leanref{BeyondBox/NewPoints/Grid}{93}{BeyondBox.NewPoints.lift_tuple}.

At such a tuple the $rs$ coordinate projections retain at least
$sr\alpha\log X/n$ up to a bounded error.  The auxiliary incidence
divisor adds at least $(s-1)\lambda\log X$ up to a bounded error.
Using the independent discriminant charge at the $s$ sites gives
\[
 \left((s-1)\lambda+\frac{sr}{n}\alpha\right)\log X
 \le
 \left(s b(G)+1+(d+1)C_1+(N+1)\mu\right)\log X+O_s(1).
\]
Here $d$ is the parameter dimension and $N$ the affine ambient
dimension.  First compare coefficients at fixed $s$.  If
$\lambda+(r/n)\alpha>b(G)$, choose a single integer $s$ larger
than the fixed cost $1+(d+1)C_1+(N+1)\mu+\lambda$ divided by the
positive difference.  This contradicts the coefficient inequality.
Taking $\lambda$ arbitrarily close to $\gamma$ proves the lemma.
See \leanref{BeyondBox/NewPoints/Transfer}{76}{BeyondBox.NewPoints.CurveData.independent} and
\leanref{BeyondBox/NewPoints/Counting}{142}{BeyondBox.NewPoints.positive_height_bound}.
\end{proof}

\begin{proposition}
Given the comparison inputs above, $M_G(X)\ll X^{b(G)+\eps}$.
With the finite canonical pencil and its height comparison the
exponent can be replaced by
\[
                 \frac{b(G)n(n+1)}{n(n+1)+1}+\eps .
\]
With the Abel data and the uniform projective estimate the exponent
can instead be replaced by
\[
                 \frac{b(G)n}{n+g-1}+\eps .
\]
The bounds hold for all $X\ge2$, with a common implied constant
for the finitely many groups in fixed degree once the corresponding
inputs have been supplied.
\end{proposition}
\begin{proof}
For a proposed exponent $\beta\ge0$, failure with arbitrarily
large constants gives finite sets of size at least $X^\gamma$ for
some $\gamma>\beta$ along an unbounded sequence.  Indeed, in a
counterexample with cutoff $Y_i\ge2$ and implied constant
$(i+2)^\gamma$, replace the cutoff by $X_i=(i+2)Y_i$.  This works
even before finiteness of the full point set has been established.
The moving-support argument now fixes a dimension $r>0$, a degree
bound and a positive fraction escaping lower-dimensional components.

It suffices to find a threshold $t_r\ge0$ with
\[
    b(G)\le\beta+(r/n)t_r
\]
such that on every support of the chosen dimension and bounded
degree the points below $t_r\log X$ have count
$O_\delta(X^{\beta+\delta})$.  Choose $0<\delta<\gamma-\beta$.
Deleting all these points preserves at least half the population for
large $X$ and preserves escape.  Apply the lemma with
$\alpha=t_r$, contradicting $\gamma>\beta$.  This version keeps
the height contribution without taking limits of height intervals.
The main bound uses $t_r=0$ and nonnegativity of the normalized
height.  For the pencil use $t_r=\beta/(n+1)$.  Bounded fibres and
integer homogeneous coordinates of size $O(X^{t_r})$ give the
required low-height estimate by counting vectors in a box.  The
balance condition follows from $r\ge1$ for the displayed elementary
exponent.  See \leanref{BeyondBox/NewPoints/Counting}{42}{BeyondBox.NewPoints.failure_sequence},
\leanref{BeyondBox/NewPoints/Selection}{192}{BeyondBox.NewPoints.count_of_low} and
\leanref{BeyondBox/NewPoints/Pencil}{108}{BeyondBox.NewPoints.elementary_bound}.

For the Abel estimate put $k=2g-2$ and embed by $q$ times the
canonical descent.  The geometric input includes bounded fibres
of the map to effective divisors, bounded degree of the intersections
with the Abel fibres, and the divisor comparison on each complete
linear system.  Incidence with a canonical divisor of degree $k$
gives $k$ hyperplane sections counted with multiplicity, hence
the ambient class restricts to $qk$ times a hyperplane.
On a positive-dimensional subvariety of dimension $j\le r$ a
finite linear projection to $\PP^j$ gives the effectivity of
$K+(j+1)H/(qk)$ on a resolution by its differential determinant.
Using these geometric facts, the uniform estimate applies with the
fixed rational threshold $(r+1)/(qk)$ to each intersection.
At $h\le t_r\log X$ the multiplicative height is at most
$C X^{q t_r}$ with $C\ge2$.  The number of Abel images is at most
a fixed power of $1+\log X$ up to a fixed factor by the
Mordell--Weil lattice estimate and height comparison.  Indeed, each
free coordinate has square at most a fixed multiple of $1+h$.
Counting lattice vectors with a finite torsion label suffices.
See \leanref{BeyondBox/NewPoints/Lattice}{35}{BeyondBox.NewPoints.AbelLattice.bound} and
\leanref{BeyondBox/NewPoints/Lattice}{104}{BeyondBox.NewPoints.Projection.effective}.
Both this factor and the projective epsilon loss can be absorbed
in $X^\delta$ for every $\delta>0$.  Taking
$t_r=\beta k/(r+1)$ gives the low-height estimate, since
\[
              q t_r\frac{r+1}{qk}=\beta.
\]
The inequality $2r/(r+1)\ge1$ gives the balance at
$\beta=b(G)n/(n+g-1)$.  See \leanref{BeyondBox/NewPoints/Abel}{102}{BeyondBox.NewPoints.Abel.on_fibre},
\leanref{BeyondBox/NewPoints/Abel}{152}{BeyondBox.NewPoints.Abel.low} and
\leanref{BeyondBox/NewPoints/Abel}{215}{BeyondBox.NewPoints.refined_bound}.

Bounds on all finite subsets imply finiteness of the full count,
since an infinite set would have finite subsets of arbitrarily
large cardinality.  The admitted subtype maps injectively into
the original points.  The three estimates are
\leanref{BeyondBox/NewPoints/Closed}{64}{BeyondBox.NewPoints.closed_points},
\leanref{BeyondBox/NewPoints/Closed}{70}{BeyondBox.NewPoints.closed_elementary} and
\leanref{BeyondBox/NewPoints/Closed}{77}{BeyondBox.NewPoints.closed_refined}.
\end{proof}

The normalization used in the paper can also be read directly.
An interval of population $X^{\gamma+o(1)}$ and uniform heights
$(\alpha+o(1))\log X$ survives selection with the same exponents.
Apply the product argument with exponents $\gamma-\delta$ and
$\max(0,\alpha-\delta)$ for every sufficiently small $\delta>0$.
The pencil gives $\gamma\le(n+1)\alpha$, and the Abel estimate
gives $\gamma\le(r+1)\alpha/(2g-2)$.  Combining the latter with
$\gamma+(r/n)\alpha\le b(G)$ yields
\[
 \gamma\le\frac{b(G)n(r+1)}{n(r+1)+r(2g-2)}
        \le\frac{b(G)n}{n+g-1}.
\]
See \leanref{BeyondBox/NewPoints/Interval}{103}{BeyondBox.NewPoints.Interval.slope},
\leanref{BeyondBox/NewPoints/Abel}{198}{BeyondBox.NewPoints.eliminate_height} and
\leanref{BeyondBox/NewPoints/Interval}{185}{BeyondBox.NewPoints.dimension_bound}.

\subsection*{Passing to residue fields}

Choose one label for each isomorphism class of fields.  Intersecting
any field family with the image of the point set under its residue
label map gives a numerator bounded by the number of points.
A denominator $\gg X^{b(G)+\delta}$ thus gives a ratio
$O_\eps(X^{-\delta+\eps})$, tending to zero when $\delta>0$.
The local restrictions may be arbitrary provided this lower bound
is available.  For $n\ge3$ the lower bound
$\gg X^{1/2+1/(n-1)}$ for $S_n$ fields applies also to all fields
by inclusion.  For $n=2$ one uses the separate linear lower bound
for quadratic fields.  Together with $b(S_n)=1/2$ this gives the
two rates $X^{-1/(n-1)+\eps}$ and $X^{-1/2+\eps}$ up to constants.
See \leanref{BeyondBox/NewPoints/Density}{93}{BeyondBox.NewPoints.fields_rare},
\leanref{BeyondBox/NewPoints/Closed}{124}{BeyondBox.NewPoints.degree_density} and
\leanref{BeyondBox/NewPoints/Closed}{136}{BeyondBox.NewPoints.quadratic_density}.

The degree-$n$ lower bound for $n\ge3$ is an external input
from Bhargava, Shankar and Wang,
\href{https://arxiv.org/abs/2207.05592}{\emph{Squarefree values of
polynomial discriminants II}}, Theorem 3.  The uniform projective
estimate is the proposed conditional estimate of Barreto and Price,
\href{https://hexagonmath.org/pdf/2612.02325v1}{\emph{Concentration
of rational points, Hypothesis K, and the weak Manin conjecture}},
version 1, Lemma 2.2, Theorem 3.1 and Corollary 1.4.  It remains a
separate input in the formalized refinement.  For the all-fields
question see Khawaja and Siksek,
\href{https://arxiv.org/abs/2511.15635}{\emph{New algebraic points
on curves}}, Conjecture 3.

\subsection*{The degree-six function field in the symmetric example}

For the degree-six example write $q=x^2+x$ and
$F_t=(q+1)^3+(1-t^2)q^2$.  The following verification concerns
the generic field and its group.  The specialization asymptotic and
local mass calculations require separate arguments.

\begin{lemma}
For every field $K$ of characteristic zero, $F_t$ is irreducible
over $K(t)$ and adjoining a root gives a Galois extension of degree
six with group $S_3$.
\end{lemma}
\begin{proof}
The identity
\[
 qF_t'=(2x+1)(q+1)^2(q-2)+2(2x+1)F_t
\]
reduces the monic derivative resultant to the resultants with $q$,
$q+1$, $q-2$ and $2x+1$.  The first three follow by substituting
$q=0,-1,2$ and squaring.  The last equals $31-4t^2$ by evaluating
at $-1/2$ and multiplying by $2^6$.  Therefore
\[
       \operatorname{disc} F_t=(t^2-1)^4(4t^2-31)^3 .
\]
In particular $F_0$ is separable and coprime to $q$.  Regard
$F_0-q^2t^2$ as a polynomial in $t$ over $K[x]$.  Its coefficients
are primitive and any irreducible factor of $F_0$ is an Eisenstein
prime.  Interchanging the two variables and applying Gauss's lemma
gives irreducibility over $K(t)$.

For three distinct coordinates $a,b,c$ the shape $(a-b)/(b-c)$
is invariant under affine renormalization.  Apply a permutation
to the entries of $(x,0,-1)$ and take the shape.  This defines
an action preserving $(q+1)^3/q^2$ and hence the root equation.
A permutation fixing the generating root would give a polynomial
of degree at most two vanishing there by clearing the denominator.
The degree-six minimal polynomial forces that polynomial to be zero.
The transformation would then fix every shape, whereas the six
permutations act faithfully already at the shape $2$.  The six
distinct substitutions therefore exhaust the automorphisms, and
their number equals the degree.  The same argument applies to any
irreducible specialization.  See
\leanref{BeyondBox/NewPoints/Sextic}{139}{BeyondBox.NewPoints.Sextic.discr_fibre},
\leanref{BeyondBox/NewPoints/Generic}{108}{BeyondBox.NewPoints.Sextic.irreducible} and
\leanref{BeyondBox/NewPoints/Galois}{99}{BeyondBox.NewPoints.Sextic.symmetric_cover}.
\end{proof}

\section{Specialization fields and the K\"onig--Legrand question}
Fix a finite map $\varphi:C\to\PP^1$ of degree $m\ge2$ over $\Q$
with $g(C)=g\ge2$. For an unbranched rational parameter $t$ let
$A_t$ be its \'etale fibre algebra. Denote by $S_\varphi(X)$ the
number of distinct isomorphism classes of fields $A_t$ with absolute
discriminant at most $X$. Thus disconnected fibres are excluded.
The result includes non-Galois covers.

Let $F=\prod_i F_i$ be the reduced branch form with primitive
irreducible integral factors, one for each orbit. Write $r=\deg F$,
let $\tau_i$ generate geometric inertia on the $m$ sheets, and put
\[
 a_i=\findx(\tau_i),\qquad
 \Delta_\varphi=\prod_i F_i^{a_i},\qquad
 B=\deg\Delta_\varphi=2m+2g-2 .
\]
The last equality is Riemann--Hurwitz. Write $\Gamma_\varphi$ for
the group of rational projective base transformations admitting a
lift to a rational automorphism of the cover. Count each base map once.
For a primitive local vector $v$ let $d_p(v)$ be the discriminant
exponent of the local fibre algebra, computed in its maximal order.

\begin{theorem}[Conditional asymptotic of \src{Specialization_Fields}]
Put $\sigma=(1-2m/B)/2000$. Under (V) the draft gives
\begin{align*}
 S_\varphi(X)&=c_\varphi X^{2/B}+O_\varphi(X^{(2-\sigma)/B}),\\
 c_\varphi&=\frac{\fvol\{z\in\R^2:0<|\Delta_\varphi(z)|\le1\}}
                    {2|\Gamma_\varphi|}\prod_p I_p,\\
 I_p&=\int_{\Z_p^2\setminus p\Z_p^2}
       p^{2(v_p\Delta_\varphi(v)-d_p(v))/B}\,dv .
\end{align*}
Haar measure gives the full square mass one. Branch zeros of measure
zero can be omitted. The constant is finite and positive. Except for
$O_\varphi(X^{(2-\sigma)/B})$ fields every fibre of the map from
parameters to fields is one free $\Gamma_\varphi$-orbit.
\end{theorem}

\subsection*{Why the exponent is integrable}
At a good prime with $v_p F_i(v)=k>0$, the cycle lengths $e$ of
$\tau_i$ give
\[
 d_p=\sum_e(e-\gcd(e,k)),\qquad 0\le ka_i-d_p\le m(k-1).
\]
For each cycle the difference is $(k-1)(e-1)+\gcd(e,k)-1$,
between zero and $e(k-1)$. Thus for $K=|F|/\frad(F)$ the total
correction $|\Delta_\varphi(v)|/|\fdisc A_t|$ is $O_\varphi(K^m)$.
The finitely many bad primes cost at most a fixed additional factor
by $a_i<m$ and integrality. Also
$|F|^m/|\Delta_\varphi|\ll H^{rm-B}$.
Consequently
\[
 |\fdisc A_t|\gg H^B/W^m,\qquad W=H^r/\frad(F).
\]
For $T=X^{1/B}$ this forces $W\gg(H/T)^{B/m}$. The strict inequality
$B/m>2$ makes the dyadic height tail summable by
Lemma~\ref{fi:tail}. It also makes the local moment converge, since
at good primes depth $k\ge2$ costs $O(p^{-k})$ and contributes weight
at most $p^{2m(k-1)/B}$. The real cusps are integrable since
$2a_i/B<1$. At $g=1$ the first strict inequality disappears.

The draft keeps $H\le P=T^{1+1/500}$ and $K\le L=T^{1/100}$.
For a trial $K=k$ one tests the valuations at the primes of $k$
and at bad primes, then sieves out further squares by M\"obius
inversion up to $L$. The real region includes the exact discriminant
correction at the tested primes. A convenient feature is that the
real region for fixed $k$ is independent of the sieving divisor,
so cancellation of incomplete choices of $k$ is exact when $K\le L$.
The local precision and lattice discrepancy estimates in the draft
give the product above. Quantitative Hilbert irreducibility removes
disconnected fibres.

\subsection*{How the reduced branch form detects equal fields}
For two covers of equal degree and genus first suppose their reduced
forms $F_1,F_2$ have the same degree $r$. Two retained parameters giving
isomorphic fields satisfy $F_1(v)/F_2(w)=a/b$ in lowest terms with
$|a|,b\ll L^2$. Indeed every good prime of exponent one in either
value ramifies and must occur in the other. For an exponent $h\ge2$
use $h\le2(h-1)$. There are $O(L^4)$ ratios. Each produces a surface
\[
                   b F_1(U,V)-a F_2(W,Z)=0\quad\text{in }\PP^3 .
\]
It is smooth because simultaneous vanishing of both derivatives of a
separable binary form forces its coordinate block to be zero. This step
would fail for a general discriminant form with repeated factors.
Heath-Brown's uniform bound off lines gives
$O_{r,\eps}(P^{4/3+16/(9r)+\eps})$ per ratio. Even at $r=3$ the
resulting exponent of $T$ before the $\eps$ loss is
$4/100+(501/500)(52/27)<2$.

An admissible line must project with full rank onto each coordinate
block. A single rank-one block would force a power of a linear form
in the other block, while two rank-one blocks with independent linear
coordinates force both forms to vanish. Thus lines yield graphs matching
the branch sets. Only finitely many base maps match these sets as
$r\ge3$. On such a graph the scheme of fibre isomorphisms is finite
\'etale over the common open. A degree-one component extends to an
isomorphism of covers by normalization. The other components give
$O(P)$ parameters by the curve estimate used for twists. This last
test distinguishes genuine symmetries from accidental agreement of
branch loci.

If branch degrees differ, after discarding small heights and large
$W$ the reduced values have sizes $T^{r_i+O(\delta)}$ with suitably
small losses, incompatible with the ratio bound. Thus inequivalent
covers of equal degree and genus have a power-saving intersection.
In a finite union of fixed degree, sum the constants over equivalence
classes of least genus. Higher genera have strictly smaller exponents.

\begin{proposition}[Uniform repetition from a common set of primes]
Under (V), for fixed $\varphi$ only $O_\varphi(1)$ unbranched rational
parameters have any prescribed product $R$ of ramified good primes.
\end{proposition}
\begin{proof}
At an unramified contact of depth $k$, every cycle length divides
$k$. Hence $k(1-a_i/m)\ge1$ by summing the lengths. For $s$ parameters
with the same $R$, the count for the union of their branch boundaries
is therefore at most
\[
 \log R+(r-B/m)\sum_{\nu=1}^s\log H(t_\nu)+O_s(1).
\]
On the product the log canonical degree per coordinate is $r-2$.
With $c=(B/m-2)/2>0$, (V) yields
$c\sum_\nu\log H(t_\nu)\le\log R+O_s(1)$ off a fixed proper subset.
Yet $R\ll H(t_\nu)^r$ for every $\nu$. Choose $cs>r$. For large
$R$ the entire Cartesian power must be exceptional, and interpolation
bounds the size of the original set. For bounded $R$, local
discriminant exponents are bounded in fixed degree and the height
cutoff applies.
\end{proof}

Thus discarded parameters have boundedly many partners. For every
fixed positive integer $j$ the sum of the $j$th powers of field
multiplicities has leading coefficient $|\Gamma_\varphi|^j c_\varphi$
with the same power saving.

\subsection*{The explicit $S_3$ test}
Consider
\[
 y^2=(x^2+x+1)^3+x^2(x+1)^2,\qquad t=y/(x(x+1)).
\]
The substitutions $x\mapsto-1/(x+1)$ and $x\mapsto1/x$ preserve
$t^2-1$ and lift with $t$ fixed. They generate the six deck maps.
The two branch values $\pm1$ have order three and
$\pm\sqrt{31}/2$ have order two. Their regular indices total
$2\cdot4+2\cdot3=14$. Only the two base maps $t\mapsto\pm t$ lift.
For the full $S_3$ splitting fields of
$z^3-(t^2-1)z-(t^2-1)$ the draft reports
\[
 c_*X^{1/7}+O(X^{1/7-1/196000}),\qquad
 c_*\simeq22.14908224417917 .
\]
The numerical value is from its local computation including wild
primes. The generic multiplicity is two despite the six deck maps.

\subsection*{Branch factors, diagonal comparison and height tails}

We use \(m\) for the number of sheets, \(B=2m+2g-2\) for the
ramification degree and \(r\) for the degree of the reduced branch
form \(F\). Write \(H_t\) for the sup norm of a primitive representative
and put
\[
 R_t=\prod_{p\mid F(t)}p,\qquad K_t=\frac{|F(t)|}{R_t},\qquad
 W_t=\frac{H_t^r}{R_t}.
\]
Here and below binary forms are evaluated at the chosen representative.
All values \(F(t)\) under consideration are nonzero. A bounded number
of representatives per rational coordinate is allowed.

\begin{sourceclaim}
The arithmetic inputs are the sheet lengths at each branch orbit,
the Riemann--Hurwitz identity, and the identification of tame inertia
and the tame discriminant exponent in the sheet action. In the regular
Galois case the specialization rule is Theorem~2.2 of
K\"onig and Legrand, \emph{Density results for specialization sets of
Galois covers}, \url{https://arxiv.org/pdf/1904.05051}.
For a general finite cover the local power charts and the tame
different formula in the permutation action are additional inputs.
The geometric estimates use the rational truncated height inequality
on the line and on the two successive blowups specified below.
\end{sourceclaim}

\begin{lemma}
Let \(e_{ij}\) be the cycle lengths, including fixed sheets, in orbit
\(i\). Put \(a_i=\sum_j(e_{ij}-1)\) and
\(\Delta=\prod_i F_i^{a_i}\). Then \(1\le a_i<m\), \(r\ge3\), and
\(2a_i<B\). At a good prime of depth \(k\) on that orbit, write
\(d_i(k)\) for the local discriminant exponent. Then
\[
 d_i(k)=\sum_j(e_{ij}-\gcd(e_{ij},k)),\qquad
 0\le a_i k-d_i(k)\le m(k-1)\quad(k\ge1).
\]
In particular every good prime of depth one ramifies, and every
ramified good prime divides the reduced branch value.
\end{lemma}
\begin{proof}
Some cycle moves a sheet and all lengths are positive. Subtracting one
from every length gives the asserted bounds on the index. The identity
\(B=\sum_i a_i\deg F_i\le mr\) and \(2m<B\) give the branch count.
On a block of length \(e\), the \(k\)-th power acts by addition of
\(k\) on \(\Z/e\Z\). Its orbits are the cosets of the subgroup generated
by \(k\), of order \(e/\gcd(e,k)\). Subtract the orbit count from the
number of sheets. For \(k\ge1\), the loss on one block equals
\[
 e(k-1)-(k-\gcd(e,k)).
\]
It lies between zero and \(e(k-1)\), since \(1\le\gcd(e,k)\le k\)
and \(e\ge1\). Sum over blocks. At depth one this gives \(d_i(1)=a_i\).
\end{proof}
\leanref{BeyondBox/BranchFactors/Cycles}{35}{BeyondBox.BranchFactors.Pattern.orbit_index}
\leanref{BeyondBox/BranchFactors/Tame}{64}{BeyondBox.BranchFactors.Pattern.loss_le}
\leanref{BeyondBox/BranchFactors/Specialization}{33}{BeyondBox.BranchFactors.BranchData.TameAction.good}
\leanref{BeyondBox/BranchFactors/Tame}{127}{BeyondBox.BranchFactors.BranchData.three_le}

\begin{lemma}
Given the analytic power charts at each fixed prime and local constancy
on the compact complement, there is a constant \(c_p\ge1\) such that
primitive vectors of finite branch depth \(k\) have their local algebra
and all component depths determined modulo \(p^{k+c_p}\).
The mass of depth at least \(k\ge1\) is \(O(p^{-k})\), uniformly in \(p\).
\end{lemma}
\begin{proof}
Work in the two charts obtained by dividing by a unit coordinate.
Near a rational branch point the local coordinate \(z\) vanishes there
and its valuation differs from the branch depth by a bounded amount.
In particular \(|z|_p\ge p^{-k-b}\) for a fixed \(b\). Take a common
multiple \(E\) of all local indices. Choose \(d\) so that
\(p^{-d}<|E|_p^2\). If \(|z'-z|_p\le p^{-k-b-d}\), then
\(|z'/z-1|_p<|E|_p^2\). Hensel's lemma for \(X^E-z'/z\) at \(1\)
gives a unit \(u\in\Q_p\) with \(u^E=z'/z\). This also works at primes
dividing \(E\). The formal proof uses
\href{https://leanprover-community.github.io/mathlib4_docs/Mathlib/NumberTheory/Padics/Hensel.html}{Mathlib's Hensel lemma}. On a chart \(z=c_j w^{e_j}\), replace \(w\) by
\(u^{E/e_j}w\). The map is invertible and commutes with conjugation,
so the geometric fibres are equivariantly bijective. The passage from
the analytic charts to the algebra label uses the classification of
finite \'etale algebras by their geometric points with Galois action.
Uniformity follows by the Lebesgue number lemma for the open cover
of the full integral coordinate chart, including the branch points.
For the actual chart polynomial \(P\), the bound
\(|P(t)-P(\alpha)|_p\le|t-\alpha|_p\) even permits \(b=0\) at a root
\(\alpha\). If two vectors agree modulo \(p^n\) for \(n\ge1\), each
unit coordinate of one is a unit in the other, and their slopes agree
to the same precision by clearing the denominators. The
component valuations are at most \(k\), so congruence modulo
\(p^{k+1}\) suffices for them directly.

For the mass estimate, a projective residue line modulo \(p^k\)
has \(p^{k-1}(p-1)\) primitive representatives. Haar invariance gives
each vector class mass \(p^{-2k}\). At a good prime the derivative has norm one
whenever \(|P(t)|_p<1\). Hensel's lemma lifts that residue to a unique
root \(\alpha\) of \(P\) in the disc. Factoring off \(t-\alpha\)
leaves a polynomial of norm one throughout the disc by the derivative
condition. Thus the polynomial norm there is the distance to the
root. Each chart has at most \(r\) lifted roots, which suffices for
the upper bound.
At a fixed remaining prime, for each chart polynomial \(P\) and
each \(x\in\Z_p\) one has on a neighbourhood
\[
 p^{-b_x}|t-x|_p\le |P(t)|_p .
\]
At a root this follows by factoring off \(t-x\) and using simplicity.
At other points use continuity and \(|t-x|_p\le1\).
Compactness gives finitely many centres and a single \(b\).
Depth \(k>b\) is covered by one projective line modulo \(p^{k-b}\)
per centre. The smaller depths are absorbed by enlarging the
constant, and the exceptional primes are finite.
\end{proof}
\leanref{BeyondBox/BranchFactors/Orbit}{70}{BeyondBox.BranchFactors.PowerCharts.equivariant}
\leanref{BeyondBox/BranchFactors/SimpleRoot}{168}{BeyondBox.BranchFactors.Patches.precision}
\leanref{BeyondBox/BranchFactors/VectorPrecision}{152}{BeyondBox.BranchFactors.LocalForm.simultaneously}
\leanref{BeyondBox/BranchFactors/LocalMass}{141}{BeyondBox.BranchFactors.LocalForm.mass}
\leanref{BeyondBox/BranchFactors/GoodDepth}{45}{BeyondBox.BranchFactors.LocalForm.simple_mass}
\leanref{BeyondBox/BranchFactors/LocalMass}{167}{BeyondBox.BranchFactors.uniform_depth}

\begin{lemma}
Set \(\omega=2/B\), \(\theta=m\omega<1\), and
\(\ell_i(k)=a_i k-d_i(k)\). Writing \(r_{p,i}\) for the number of
projective roots of \(F_i\) at a good prime, one has
\[
 I_p=1-p^{-2}+(1-p^{-1})^2\sum_i r_{p,i}
       \sum_{k\ge2}p^{-k}\big(p^{\omega\ell_i(k)}-1\big).
\]
The product converges absolutely and is positive.
\end{lemma}
\begin{proof}
The mass contributed by a simple root at depth at least \(k\) is
\((1-p^{-1})p^{-k}\). Subtract the mass at depth at least \(k+1\).
On the complement of all depths \(k\ge2\), the correction is one,
so taking the excess over the primitive mass gives the formula.
For \(0\le b<1\) and \(n=k-2\) the uniform majorant is
\[
 p^{-k}\big(p^{b(k-1)}-1\big)
 \le p^{b-2}\big(2^{b-1}\big)^n.
\]
Use \(b=\theta\) for the discriminant and any \(b\in(0,1)\) for
the repeated-factor moment. Since \(b-2<-1\), the errors from one
are absolutely summable over the primes. At fixed bad primes
the contribution at depth \(k\) is bounded by a constant times
\(p^{(\theta-1)k}\) by the depth estimate and
\(\nu_p\Delta\le m\nu_p F\). The integrands are strictly positive
on positive primitive mass. Summability of the logarithms gives
a strictly positive limit.
\end{proof}
\leanref{BeyondBox/BranchFactors/Realization}{39}{BeyondBox.BranchFactors.LocalForm.integral_eq}
\leanref{BeyondBox/BranchFactors/Geo}{84}{BeyondBox.BranchFactors.Pattern.series}
\leanref{BeyondBox/BranchFactors/Places}{71}{BeyondBox.BranchFactors.Place.product}
\leanref{BeyondBox/BranchFactors/Euler}{86}{BeyondBox.BranchFactors.positive_product}

\begin{lemma}
For \(a=\max_i a_i\), the region \(0<|\Delta|\le1\) has finite
positive area, and its area at sup norm at least \(L\ge1\)
is \(O(L^{2-B/a})\).
\end{lemma}
\begin{proof}
In the chart \(|y|\le |x|\), put \(t=y/x\) and \(f(t)=\Delta(1,t)\).
At any real zero of \(f\) precisely one simple reduced factor vanishes,
so the order is at most \(a\). Near each \(t_0\in[-1,1]\) one has
\(|t-t_0|^a\le C_{t_0}|f(t)|\), by extracting that power of the local
parameter which actually vanishes and bounding the remaining factor
away from zero. A finite subcover suffices. In the shell
\(R\le|x|\le2R\), the sublevel condition implies
\(|t-t_0|\le C R^{-B/a}\) for some centre in this fixed finite set.
Thus \(|y-t_0x|\le2C R^{1-B/a}\). Integrate this strip in \(y\)
and then in \(x\) to obtain \(O(R^{2-B/a})\). Interchange the two
coordinates for the other chart and sum over \(R=2^nL\).
The series converges since \(B>2a\). The bounded part has finite
area. Scale a point with nonzero value toward the origin until its
absolute value is strictly between zero and one, then use continuity.
\end{proof}
\leanref{BeyondBox/BranchFactors/Forms}{182}{BeyondBox.BranchFactors.BranchData.archimedeanOfForms}
\leanref{BeyondBox/BranchFactors/Forms}{46}{BeyondBox.BranchFactors.BranchData.Archimedean.area}
\leanref{BeyondBox/BranchFactors/Forms}{67}{BeyondBox.BranchFactors.BranchData.positive_constant}
\leanref{BeyondBox/BranchFactors/Scaling}{91}{BeyondBox.BranchFactors.region_scale}

\begin{proposition}
Assume the truncated height inequality on the fixed models and the
comparison data described below. Then for every \(\eps>0\),
\[
 W_t\ll H_t^{2+\eps},\qquad
 \#\{t:H\le H_t<2H,\ W_t\ge Y\}\ll H^\eps(1+H^2/Y)
\]
for \(H\ge2,\ Y\ge1\).
\end{proposition}
\begin{proof}
On the line the log canonical height is \((r-2)\log H_t+O(1)\)
and the counting function is bounded by \(\log R_t+O(1)\).
Choose the rational error parameter below \(\eps\) and absorb the
bounded-height exceptional set. This gives the first bound.

For the second, fix \(s\ge3\) and first blow up the small diagonal
above the reduced branch divisor. The canonical discrepancy is \(s-1\),
the new boundary contributes one, and the old boundary contributes
\(-s\), for a net change of zero. The strict diagonal meets the
boundary transversally. In coordinates \(z_1,z_i/z_1\) at the
direction \([1:\cdots:1]\), the ratios on the strict diagonal are
one and the remaining boundary is \(z_1=0\). Blow up the strict
diagonal and retain only the strict transform of the preceding
boundary. The new exceptional divisor has coefficient \(s-2\).
The model data in Lean require this height comparison, the estimate
of the counting function by \(\sum_i\log R_{t_i}+O(1)\), an ample-height
bound by a fixed multiple of \(1+\sum_i\log H_{t_i}\), and the local
exceptional height lower bound \(\log p-O(1)\) when the tuple has
common reduction away from the boundary. The geometric realization
of these data is external to the deduction.

Apply the truncated inequality with sufficiently small rational error.
For \(\kappa=\eps/8\), outside the zero set of a fixed nonzero
polynomial in affine coordinates it gives
\[
 (s-2)\log p
 \le\sum_{i=1}^s\big((2+\kappa)\log H_{t_i}-\log W_{t_i}\big)+O(1)
 \le s\big((2+\kappa)\log(2H)-\log Y\big)+O(1).
\]
The exceptional polynomial is chosen before imposing the height
bounds. Choose \(s\) so that
\((s-2)\eps/2>4+s\eps/8\). For a sufficiently large fixed \(D\) set
\[
 n=\left\lceil D H^{\eps/2}\max(1,H^2/Y)\right\rceil .
\]
Write \(b=\log\max(1,H^2/Y)\). Since \(b\le2\log H\), every \(p>n\)
contradicts the previous comparison on such a tuple. The term
\((s-2)\log D\) absorbs all fixed constants.

Here one can avoid averaging over a prime interval. Choose an integer
\(d>2r/\eps\). By
\href{https://leanprover-community.github.io/mathlib4_docs/Mathlib/NumberTheory/Bertrand.html}{Bertrand's postulate as formalized in Mathlib},
choose one prime in each of
\((2^j n,2^{j+1}n]\), \(0\le j<d\). Taking \(D\) larger if needed,
all these primes are good and their product exceeds
\(n^d>|F(t)|\) for every parameter under consideration. Thus each
parameter reduces away from the branch divisor at one of them.
For each prime and each of its \(p+1\) residues, the parameters
reducing there away from the boundary must have only boundedly many
distinct affine coordinates. Otherwise their Cartesian power contains
a tuple on the prescribed open, by repeated univariate interpolation
using the fixed coordinate degrees. This contradicts the comparison.
The multiplicity of a coordinate is bounded, and summing over the
chosen primes gives \(O(n)\), as required.
\end{proof}
\leanref{BeyondBox/BranchFactors/Model}{35}{BeyondBox.BranchFactors.Line.pointwise}
\leanref{BeyondBox/BranchFactors/Model}{85}{BeyondBox.BranchFactors.Blowups.comparison}
\leanref{BeyondBox/BranchFactors/Grid}{84}{BeyondBox.BranchFactors.Chart.card_bound}
\leanref{BeyondBox/BranchFactors/Diagonal}{99}{BeyondBox.BranchFactors.dyadic}

\begin{proposition}
Let \(T=X^{1/B}\), \(z=B/m>2\), and \(d_t=|\operatorname{Disc}A_t|\).
For every \(\delta>0\) and
\(\sigma<\min(2,\delta(z-2))\) the number of parameters with
\(d_t\le X\) and \(H_t\ge T^{1+\delta}\) is \(O(T^{2-\sigma})\).
For \(u>0\), \(0<\alpha\le2u\), and \(\eps>0\), the number with
\(H_t\le T^u\) and \(K_t>T^\alpha\) is
\(O(T^{2u-\alpha+\eps})\).
\end{proposition}
\begin{proof}
Let \(Z\) be a fixed product of bad primes. At good primes use
the loss estimate. At bad primes use
\(\nu_p\Delta\le m\nu_p F\). Prime by prime this gives
\[
 |\Delta(t)|\mid d_t(Z K_t)^m .
\]
Also \(K_t\ll W_t\) by the degree bound for \(F\).
The complementary factors satisfy
\[
 H_t^B\prod_i|F_i(t)|^{m-a_i}\ll H_t^{rm}.
\]
Multiply by \(|\Delta(t)|\) and cancel \(K_t^m\) using
\(|F(t)|=R_tK_t\). One obtains \(H_t^B\ll d_tW_t^m\), uniformly
even near a real branch point. Thus \(d_t\le T^B\) gives
\((H_t/T)^z\ll W_t\).

Combining with the pointwise estimate of exponent
\(2+(z-2)/2\) gives \(H_t\le T^D\) for some fixed \(D\)
when \(T\) is sufficiently large. A dyadic block starting at
\(H\ge T^{1+\delta}\) has size
\[
 \ll H^\eta(1+T^zH^{2-z})
 \le T^{D\eta}(1+T^{2-\delta(z-2)}).
\]
There are \(O(1+\log T^D)=O_\eta(T^{D\eta})\) such blocks.
Take \(2D\eta=\min(2-\sigma,\delta(z-2)-\sigma)>0\).
For the second assertion \(W_t\gg T^\alpha\). Each block contributes
\(O(T^{u\eta}(1+T^{2u-\alpha}))\), and heights below four contribute
only a bounded number. Choose \(2u\eta=\eps\) to absorb the dyadic
sum. The specified constants \(\delta=1/500\), \(u=1+\delta\),
\(\alpha=1/100\), and \(\sigma=(1-2m/B)/2000\) satisfy these strict
height inequalities.
\end{proof}
\leanref{BeyondBox/BranchFactors/Factors}{94}{BeyondBox.BranchFactors.BranchData.loss_dvd}
\leanref{BeyondBox/BranchFactors/Cover}{81}{BeyondBox.BranchFactors.Cover.lower}
\leanref{BeyondBox/BranchFactors/Cutoff}{62}{BeyondBox.BranchFactors.Cover.height_discard}
\leanref{BeyondBox/BranchFactors/Cutoff}{73}{BeyondBox.BranchFactors.k_discard}
\leanref{BeyondBox/BranchFactors/Counting}{64}{BeyondBox.BranchFactors.Cover.discarded_bound}

\subsection*{The parameter count in the specialization-field asymptotic}

Use the reduced branch form $F$, the weighted form $\Delta$ of degree $B$,
and the discriminant $\mathfrak d$ of the maximal order in the fibre algebra.
The parameter space omits the branch locus. Write $H$ for the sup height,
$K=|F|/\operatorname{rad}(|F|)$ on primitive representatives, and put
\[
 \theta=\frac{2m}{B}<1,\qquad \delta=\frac1{500},\qquad
 \sigma=\frac{1-\theta}{2000},\qquad T=X^{1/B},\qquad
 P=T^{1+\delta},\qquad L=\lfloor T^{1/100}\rfloor .
\]
The two signs of a primitive vector represent one parameter. Our local
measure is the restriction of additive Haar measure, of mass one on the
whole integral plane, to the primitive unbranched vectors. It has mass
$1-p^{-2}$. Define
\[
 V=\operatorname{vol}\{x\in\R^2:0<|\Delta(x)|\le1\},\qquad
 I_p=\int p^{2(\nu_p\Delta-d_p)/B}\,d\mu_p .
\]

\begin{proposition}
Assume the fixed-cover inputs described below. Then $V\prod_p I_p$ is
positive and finite, and the number of connected unbranched parameters
with $\mathfrak d\le X$ is
\[
 \frac{V}{2}\left(\prod_p I_p\right)X^{2/B}
   +O\!\left(X^{(2-\sigma)/B}\right).
\]
\end{proposition}

The arithmetic inputs are the fixed-model truncated Vojta hypothesis and
its geometric comparisons, the branch factorization and tame
specialization rules, the bounded wild discriminant exponents, and the
single-prime valuation, precision and mass data. The local models agree
with reduction of the rational primitive vectors. The real model uses
the homogeneous branch polynomial with separated simple roots on its
two slope charts. The identification of the lattice with the signed
parameters times positive contents and the monodromy interpretation of
the subset covers are part of the geometric input. The two external
counting estimates are specified in the proof.

\begin{proof}
Choose a positive integer $b$ supported on the exceptional primes.
Increase each positive exponent in $b$ to at least two and sufficiently
far to absorb its fixed precision overhead. Set $Q=|\Delta|/\mathfrak d$.
For $1\le k,d\le L$, the test has weight $\mu(d)$ and requires
\[
 (bk,d)=1,\quad
 (\nu_p F-1)_+=\nu_p k\quad(p\mid bk),\qquad d^2\mid F .
\]
For each accepted vector impose the real inequalities
\[
 H\le P,\qquad 0<|\Delta|\le T^B Q_k,\qquad
 Q_k=\prod_{p\mid bk}p^{\nu_p\Delta-d_p}.
\]
Terms with non-squarefree $d$ vanish. For squarefree $d$ the arithmetic
test is equivalent to
\[
 k\mid K,\qquad (bk,K/k)=1,\qquad d\mid K/k.
\]
Indeed the valuation equalities specify the full powers at every selected
prime and $d^2\mid F$ tests for positive excess. For $K\le L$ the sum over
$d$ gives zero unless $k=K$, since $Q_k$ is independent of $d$. The
tame rule gives zero loss at valuation at most one at all omitted primes.
Thus $Q_K=Q$, and the signed sum is exactly the discriminant indicator.
For $K>L$ its absolute value is at most $\tau(K)^2$. In the height box
$K$ is polynomially bounded in $T$. Apply the divisor bound with an
arbitrarily small exponent and the two discard estimates for $H>P$
and $K>L$ from the branch comparison. The loss is $O(T^{2-\sigma})$.
The discriminant sublevel sets are finite by the same height envelope.
\leanref{BeyondBox/FieldParameters/Sieve}{52}{BeyondBox.FieldParameters.signed_exact}
\leanref{BeyondBox/FieldParameters/Sieve}{101}{BeyondBox.FieldParameters.signed_bound}
\leanref{BeyondBox/FieldParameters/Correction}{63}{BeyondBox.FieldParameters.Canonical.Q_exact}

Take $q=bk^3d^2$. At a good prime with $a=\nu_p k>0$ we have
$a+2\le3a$. At a prime of $b$ the available precision is at least
$a+\nu_p b$. The test for $p\mid d$ needs only two digits. Consequently
the test and correction on accepted classes are determined by one pair
of digits at each prime power exactly dividing $q$. One can define the
test at a digit by existence of a lift. The precision bounds make its
outcome and the accepted correction independent of this choice.
There are at most $q^2$ joint classes.
\leanref{BeyondBox/FieldParameters/Digits}{66}{BeyondBox.FieldParameters.Modulus.card_tuple}

Consider one such class, with real area $A\le4P^2$. Use the estimate
of Barroero and Widmer, \emph{Counting lattice points and o-minimal
structures}, Theorem~1.3,
\url{https://arxiv.org/abs/1210.5943}.
The fixed bounded-fibre semialgebraic family permits varying box size,
positive level and translation. For the square lattice of step $n$ the
zeroth projection contributes a constant and the two coordinate
projections have length at most $2P$, giving error $D(1+P/n)$ with
$D$ uniform. This unrestricted estimate is an external input.
For a vector in the class the content is positive, at most $P$, and
coprime to $q$. Insert the sum of $\mu(h)$ over its divisors.
For $(h,q)=1$ the two coordinate congruences and divisibility by $h$
combine by the Chinese remainder theorem to a single translate of
step $hq$. The sum of the discrepancies is at most
$D\sum_{h\le P}(1+P/h)$. Completing the area sum costs at most
$4P^2/\lfloor P\rfloor\le8P$, by telescoping
$h^{-2}\le(h-1)^{-1}-h^{-1}$ for $h\ge2$. This proves
\[
 \left|N_{\rm prim}-\frac A{q^2}\prod_{p\nmid q}(1-p^{-2})\right|
 \le (2D+8)P(1+\log P).
\]
Summing over the classes and the two cutoffs gives
$O(P(1+\log P)L^{12})=O(T^{2-\sigma})$.
\leanref{BeyondBox/FieldParameters/Primitive}{79}{BeyondBox.FieldParameters.primitive_discrepancy}

To identify the sum of area terms, take a finite set of primes
containing the test moduli and finite partitions at those primes.
At resolution $n$, record $\min(n,(\nu_p F-1)_+)$ as excess.
On the resolved cells use the exact weight
$R_p=p^{2(\nu_p\Delta-d_p)/B}$.
On the remaining cells use a fixed positive lower bound, equal to
one at good primes. For example a wild exponent bound $d_p\le E_p$
allows $p^{-2E_p/B}$. The resulting weights increase to the true
weights. Each fixed test is read exactly at every sufficiently fine
resolution. The mass of an accepted digit modulo $p^e$ is $p^{-2e}$.
Independence on the finite product therefore gives the area term for
each class, with $\prod_{p\nmid q}(1-p^{-2})$ restricted to the
chosen primes.

Write $K$ also for the finite product of the capped excess powers.
At each prime, depth $i+1$ of this excess has mass at most
$C p^{-i-2}$, including the terminal depth. For $0\le t<1$ the local
$t$-moment exceeds $1-p^{-2}$ by at most
\[
 C\sum_{i\ge0}p^{-i-2}\big(p^{t(i+1)}-1\big)
 \le \frac{C p^{t-2}}{1-2^{t-1}} .
\]
Thus every such finite product moment is bounded uniformly in both
truncations. At good primes $1\le R_p\le K_p^\theta$ for the capped
weight, and at the other primes a fixed multiple suffices for the upper
bound. In particular $R_k=Q_k^{2/B}\ll K^\theta$ for each partial
weight. The integral at level $n$ increases to $I_p$ by monotone
convergence. Positivity at every prime and the summable bound with
$t=\theta$ give a positive convergent product.
\leanref{BeyondBox/FieldParameters/Rows}{109}{BeyondBox.FieldParameters.DepthRows.moment_bound}
\leanref{BeyondBox/FieldParameters/Haar}{65}{BeyondBox.FieldParameters.Realization.integral}

The following pointwise comparison permits a single moment for both
errors. Put $\gamma=(1-\theta)/4$ and $\beta=(1+\theta)/2$.
Let $V(y)$ be the unit region's area with squared sup cutoff $y$.
The geometric tail with maximum multiplicity $a_*\le m$ gives
$0\le V-V(y)\ll y^{-\gamma}$ for $y\ge1$, since
$(B/a_*-2)/2\ge\gamma$. For smaller positive $y$ boundedness suffices.
By homogeneity the real area at weight $R$ is
$T^2R\,V(T^{2\delta}/R)$. For $K\le L$ the signed sum of areas is
exactly this expression with $R=R_K$. Its difference from $T^2VR_K$
is
\[
 \ll T^{2-2\delta\gamma}K^{\theta(1+\gamma)}
 \le T^{2-\sigma}K^\beta .
\]
For $K>L$ use $\tau(K)^2\ll K^\gamma$ and $K>T^\delta$.
Both the sum and the comparison term are bounded by a constant times
$T^2K^{\theta+\gamma}\le T^{2-\sigma}K^\beta$.
Here $\delta\gamma=\sigma$ and $\theta+2\gamma=\beta$.
Integrate this uniform comparison on the finite products. For each
fixed $T$ first let resolution increase, then let the finite prime set
increase. The bound survives both limits by the $\beta$-moment estimate.
The target mean factors into $T^2V\prod_p I_p$.
\leanref{BeyondBox/FieldParameters/Region}{108}{BeyondBox.FieldParameters.signed_area_error}
\leanref{BeyondBox/FieldParameters/Passage}{199}{BeyondBox.FieldParameters.pass_to_product}

Divide by two for the two representatives. A disconnected fibre has a
proper nonempty orbit, so admits a rational lift to one of the finitely
many subset covers of sizes $1,\ldots,m-1$. Generic transitivity rules
out a generic invariant subset of each of those sizes. The external
thin-set estimate is Serre, \emph{Topics in Galois Theory},
Proposition~3.4.2,
\url{https://www.math.mcgill.ca/~darmon/pub/Articles/Serre/c.pdf}.
It bounds the parameters up to height $P$ on each such cover by $O(P)$.
This is within the error, and the higher parameters were already
discarded. Substitute $T=X^{1/B}$.
\leanref{BeyondBox/FieldParameters/Asymptotic}{62}{BeyondBox.FieldParameters.thin_bound}
\end{proof}

\subsection*{From connected parameters to distinct specialization fields}

Let $C\to\PP^1$ be a finite map of degree $m\geq2$ over $\Q$, with
$C$ smooth, projective and geometrically integral of genus $g\geq2$.
Use unbranched rational parameters. Label each parameter by the
isomorphism class of its finite \'etale fibre algebra. Write $D(t)$ for
its absolute discriminant and restrict the count to field labels. In
the regular Galois case these are the full-group specializations and a
label determines a unique normal subfield in a fixed algebraic closure.
Write $\Gamma$ for the group of rational base transformations that lift
to automorphisms of the cover. Its order $k$ counts each base transformation
once, irrespective of the number of lifts. Put
\[
 B=2m+2g-2,\qquad T=X^{1/B},\qquad
 \sigma=(1-2m/B)/2000,\qquad P=T^{501/500},\quad L=T^{1/100}.
\]
The reduced branch form $F$ has degree $r\geq3$. Its values below are
taken at fixed primitive representatives $v$ of points in $\PP^1(\Q)$.
Write $H$ for the sup height, $n=|F(v)|$, $K=n/\operatorname{rad}n$,
and $W=H^r/\operatorname{rad}n$.

\begin{theorem}
Assume the truncated height inequality on the stated models and the
local, geometric and counting inputs described below and in the
parameter estimate. With $I=\prod_p I_p$, the number of distinct
specialization fields satisfies
\[
 S(X)=\frac{V_\infty I}{2k}X^{2/B}
           +O\bigl(X^{(2-\sigma)/B}\bigr).
\]
The coefficient is positive. Apart from $O(X^{(2-\sigma)/B})$
fields, the full parameter fibre of each field counted is one free
$\Gamma$-orbit. If $n(E)$ is its multiplicity, for each integer $j\geq1$
the corresponding sum of $n(E)^j$ has leading coefficient
$k^{j-1}V_\infty I/2$, with the same exponents.
\end{theorem}

\paragraph{Fibre algebras.}
For a finite reduced rational algebra $A$, its geometric sheets are
the algebra maps $A\to\overline{\Q}$. These maps separate points.
Indeed, for each prime ideal the quotient is a finite-dimensional
domain over $\Q$, hence a field which embeds in $\overline{\Q}$.
The intersection of the prime ideals is zero by reducedness. If the
absolute Galois group is transitive on the nonempty sheet set, all
the kernels coincide and hence vanish, so $A$ is a field. Conversely,
two embeddings of a field are conjugate by extension of the isomorphism
of their images. This is \leanref{BeyondBox/SpecializationFields/Algebras}{99}{FibreAlgebra.transitive_iff}.
Thus a disconnected fibre corresponds to a fixed nonempty proper
subset of sheets. The finite covers of subsets give the thin sets
removed in the connected parameter estimate. The output in
\leanref{BeyondBox/SpecializationFields/Unmarked}{68}{FibreAlgebra.unmarked_fields} takes isomorphism classes of actual
finite subfields of $\overline{\Q}$. Hermite finiteness supplies a
finite set at each discriminant bound.

\paragraph{Coincident fields and branch ratios.}
For two covers take the union $\mathcal S$ of their bad prime sets,
write $Z=\prod_{p\in\mathcal S}p$ and let $R$ be the product of ramifying
primes outside $\mathcal S$ in one common field. Tame specialization
gives $R\mid n$ and places each good prime of valuation one in $R$.
Every remaining prime in $\operatorname{rad}n$ divides $ZK$. Hence
\[
 \operatorname{rad}n\mid RZK,\qquad n/R\mid ZK^2 .
\]
In particular, for retained parameters with $H\leq P$ and $K\leq L$,
the two absolute values are in the ratio $a/b$ with
$1\leq a,b\leq ZL^2$. Taking $a=n_1/R$ and $b=n_2/R$ avoids a further
coprimality condition. This deduction is \leanref{BeyondBox/SpecializationFields/Branch}{107}{small_ratio}.

For equal branch degrees these pairs give primitive integral points in
four coordinates on one of
\[
             bF_1(u,v)=\pm aF_2(w,z).
\]
The chosen integral representatives give an injection into this set
of points. Over an algebraic closure, write a split branch form as
$c\prod_i [r_i,x]$, where $[u,v]$ is the two by two determinant and
the root vectors have distinct projective directions. At a nonzero
critical point Euler's identity would force the value to vanish.
Only one factor could then vanish, and differentiating this factor in
a transverse direction gives a nonzero derivative. Applying this in
both coordinate blocks proves smoothness.
\href{https://arxiv.org/pdf/math/0405392}{Heath-Brown, \emph{The density
of rational points on curves and surfaces}, Theorem 10} supplies the
uniform bound $O_r(P^{4/3+16/(9r)+1/200})$ off lines, for each choice
of sign and coefficients.

\paragraph{Lines and isomorphism covers.}
On a geometric line write the two blocks as $Au,Bu$ with joint kernel
zero. Suppose $Au_0$ and $Bu_0$ give an admissible pair. If $Av=0$,
the value $F_2(Bu_0+tBv)$ is nonzero and constant for all $t$.
Every linear factor must be constant in $t$, since a nonconstant linear
polynomial has a root. Thus $Bv$ is in the kernel of every factor and
$Bv=0$. The joint kernel condition gives $v=0$, and interchanging the
blocks proves both maps invertible. This proves \leanref{BeyondBox/SpecializationFields/Lines}{122}{SplitForm.line_is_graph}
without a separate classification of singular projections.

The projective transformation induced by $BA^{-1}$ maps the first root
set bijectively to the second. Three distinct projective arguments
determine such a transformation. One way to see the rigidity is to
expand $[Mu,Nu]$ for two maps $M,N$ in a basis of two arguments. The
pure squares vanish by agreement on the basis. At the third argument
both coordinates are nonzero, so the mixed coefficient also vanishes.
There are at most $r!$ transformations across \emph{all} ratios.
Three rational pairs also certify rational descent. For source vectors
$u,v,w$ and corresponding target vectors $U,V,W$, a matrix representing
the projective map sends $z$ to
\[
     [z,v][u,w][W,V]\, U - [u,z][w,v][W,U]\, V .
\]
Indeed its first two images have the required independent directions
and its third is proportional to $W$. This expression has integral
coefficients when the six vectors are integral. Remaining nonrational
graphs each give at most two rational pairs.

For a rational graph $\gamma$ use the finite \'etale cover of the
common open parametrizing isomorphisms between the two fibre algebras
after pullback by $\gamma$. Its geometric fibres are sets of all
bijections. The action for sheet permutations $a(g),b(g)$ sends
$e$ to $b(g)e a(g)^{-1}$. Thus a fixed bijection is equivariant.
Every fibre algebra isomorphism gives such a bijection by precomposing
embeddings into an algebraic closure with the inverse isomorphism.
For the generic converse take the two function fields $E,F$ inside
a common finite Galois splitting field $L$. If an equivariant
bijection carries the inclusion of $E$ to $u:F\to L$, their stabilizers
are equal. The Galois correspondence gives $E=u(F)$. Thus a degree-one
component gives a generic isomorphism that extends to the smooth
complete curves by normalization. Such graphs are exactly the allowed
base equivalences. On every other graph the liftable rational
arguments form a thin set. The fixed-cover input is
\href{https://indico.math.cnrs.fr/event/11410/attachments/4760/7351/SerreTopicsGaloisTheory.pdf}{Serre,
\emph{Topics in Galois Theory}, Proposition 3.4.2}, which bounds their
number up to height $P$ by $O(P)$. The surface count and this estimate
are separate hypotheses. The geometric interpretation of fibre labels,
the isomorphism covers and extension by normalization are supplied as
realization data.

Thus \leanref{BeyondBox/SpecializationFields/Comparison}{266}{retained_pairs} bounds the total number of retained ordered
coincidences outside allowed graphs by
\[
 O\!\left(L^4 P^{4/3+16/(9r)+1/200}+P\right)
        = O(T^{2-\sigma}).
\]
Indeed $4/3+16/(9r)\leq52/27$ and
$4/100+(501/500)(52/27+1/200)<2-1/2000$.
The branch-ratio count multiplies only the contribution off lines.

\paragraph{Passing to fields.}
For a single cover let $S$ be the complete set of connected parameters
at discriminant at most $X$, and $S'$ the retained subset. The parameter
estimate gives $|S|=(V_\infty I/2)T^2+O(T^{2-\sigma})$ and
$|S\setminus S'|=O(T^{2-\sigma})$. Every nonidentity base transformation
has at most two fixed arguments, by the same three-point rigidity.
Except for at most $2k$ labels represented at such points, every orbit
contains $k$ distinct parameters. This gives $k S(X)\leq |S|+2k^2$.
For the reverse bound, remove the first projections of all retained
off-graph coincident pairs from $S'$. For each surviving parameter,
every remaining parameter with the same label lies in its orbit.
At most $k$ remain per field. Hence $|S|\leq kS(X)+O(T^{2-\sigma})$.
This proves the main term without any invariance of $S'$ or any
uniform bound on individual field multiplicities.

\paragraph{Uniform multiplicity.}
Let $F_i$ have degree $r_i$ and inertia index $a_i$. Put
$b_i=1-a_i/m$. At a good contact of depth $j>0$ with no ramification,
the local inequality $j a_i-d_p\leq m(j-1)$ and $d_p=0$ give
$j b_i\geq1$. Thus the logarithmic mass of unramified good contacts
at $t$ is bounded above by
\[
  \sum_i b_i\log|F_i(v)|
     \leq (r-B/m)\log H(t)+O(1),
\]
using $\sum r_i a_i=B$. For a tuple with a common ramified support
of product $R$, take the union of all good contacts. Its logarithmic
mass is at most
\[
       \log R+(r-B/m)\sum_{\nu=1}^{s}\log H(t_\nu)+O_s(1).
\]
The factor of $\log R$ is one because the counting function is truncated
on the union. On the product of $s$ projective lines with coordinate
branch boundaries, the log canonical degree per coordinate is $r-2$.
The truncated inequality, with Segre height and a rational error smaller
than $c=(B/m-2)/2$, gives a fixed principal open on the affine chart
where
\[
        c\sum_{\nu=1}^{s}\log H(t_\nu)\leq \log R+E_s .
\]
Here the product model, its height and contact comparisons and the
pullback of a generic open are explicit inputs.

Choose $s$ such that $sc>r$. There is no need to separate small and
large $R$. For each coordinate $\log R\leq r\log H(t_\nu)+C$, by
support on the reduced branch value. Sum these $s$ inequalities and
multiply the preceding Vojta bound by $s$. The result is
\[
 (sc-r)\sum_\nu\log H(t_\nu)\leq s(C+E_s).
\]
Every tuple on the open therefore has some coordinate of height at
most $\exp((C+E_s)/(sc-r))$. Delete the bounded set of parameters of
that height. The entire Cartesian power of the rest with any given
support must lie in the zero set of a fixed nonzero polynomial.
Interpolation in each coordinate bounds the size of this remaining
set by the maximum coordinate degree times the chart multiplicity.
This proves \leanref{BeyondBox/SpecializationFields/Uniform}{44}{uniform_ramification} for all unbranched parameters.
The prime factors of the prescribed product recover exactly the
ramified support.

Each discarded parameter now has a bounded number of partners. Adding
both discarded projections to the retained count bounds \emph{all}
off-graph coincidences by $O(T^{2-\sigma})$. A field whose fibre fails
to be a single free orbit is represented by such a pair or by a point
fixed by a nonidentity element. Every exceptional field contributes
$O_j(1)$ to the $j$th moment. The other fields contribute $k^j$ each,
proving the multiplicity and moment assertions.

\paragraph{Two covers.}
For inequivalent covers of equal degree, genus and branch count, a common
field either has a discarded witness or contributes a retained pair
outside all allowed graphs. If $r_1>r_2$, put $\rho=1/(1000r_1)$.
Keep $H_1\geq T^{1-\rho}$, $W_1\leq T^{1/100}$ and
$H_1,H_2\leq T^{1+\rho}$. The elementary small-height count and the
two tail estimates cost a power saving. For a common field, the
radical divisibility above gives
$\operatorname{rad} n_1\leq Z n_2 K_1$. Since $K_1\ll W_1$,
\[
 T^{(1-\rho)r_1}\leq H_1^{r_1}
     \ll W_1^2 H_2^{r_2}\leq T^{2/100+(1+\rho)r_2}.
\]
The difference of the exponents is positive, precluding any common
field in these windows for all sufficiently large $T$. Equivalent
covers give identical field sets by transport of the rational fibres.
In a finite family of equal degree, take one representative per
equivalence class of least genus. Subtract the pairwise intersections
for the lower bound and add the higher-genus terms for the upper bound.
All these errors have smaller exponent, so the main coefficients of
the selected representatives add.

\paragraph{Scope of the density deduction.}
\href{https://arxiv.org/pdf/1904.05051}{K\"onig and Legrand,
\emph{Density results for specialization sets of Galois covers},
Question 1.1} asks about density zero among all $G$-extensions of $\Q$
ordered by their own discriminants, allowing a small exceptional list.
The authors single out genus at least two in the discussion. Their
Theorem 1.3 uses at least seven branch points, the $abc$ conjecture
and the Malle lower bound. The present numerator estimate covers three
branch points under the stated inputs. Its density consequence needs a
separate denominator. If $N_G(X)\gg X^\lambda$ and $\lambda>2/B$,
the proportion is $O(X^{-(\lambda-2/B)})$ and hence tends to zero.

In the regular action, $2/B=1/(m+g-1)<1/m$. The index of an element of
order $h>1$ is $m(1-1/h)<m$, so the weak Malle lower prediction suffices.
For a nontrivial abelian normal subgroup one uses
\href{https://arxiv.org/pdf/1907.06289}{Alberts,
\emph{Statistics of the first Galois cohomology group},
Corollary 1.7} once a realization exists. Its power is the reciprocal of
the minimum nonidentity index on that subgroup and its logarithmic
exponent is nonnegative. The positive specialization main term gives
a realization. A nontrivial solvable group has such a subgroup by its
derived series.

For $S_n$, $n\geq3$, take the squarefree-discriminant family in
\href{https://arxiv.org/pdf/2207.05592}{Bhargava, Shankar and Wang,
\emph{Squarefree values of polynomial discriminants II}, Theorem 3
and the following remark}. It gives $\gg Y^{1/2+1/(n-1)}$ degree-$n$
fields of discriminant at most $Y$. With $m=n!$, the tame transposition
index outside the small primes and fixed bounds at the remaining primes
give $D_{\rm closure}^2\mid Z D_{\rm subfield}^{m}$ for a fixed integer
$Z$. Each closure has at most $2^m$ subfields, by
injection into the subsets of the Galois group via pointwise
stabilizers. Reindexing at
$Y=(X/Z)^{2/m}$ gives the lower exponent $(1+2/(n-1))/m$. The local
index comparison and the literature estimates
are external to this reindexing argument. A second realization at a
strictly smaller genus at least two also gives a sufficient denominator
by the field count. No general denominator estimate for every group
is asserted.

\subsection*{The explicit symmetric-group specialization}
The calculation here supplies the constant and the two-parameter
interpretation in the last example of the specialization chapter.
The general parameter estimate and the geometric comparison inputs are
those of the preceding argument.

\paragraph{A splitting-field coordinate.}
Put $A=u^2-v^2$, $D=4u^2-31v^2$ and $a=t^2-1$. On the open
$x(x+1)\ne0$, write $N=x^2+x+1$. The equation becomes
$N^3=ax^2(x+1)^2$. The three ordered numbers
\[
       \left(\frac{N}{x},-\frac{N}{x+1},-\frac{N}{x(x+1)}\right)
\]
have elementary symmetric functions $0,-a,a$. Conversely, for an
ordering $(r,s,w)$ of the roots of $Z^3-aZ-a$ with $a\ne0$,
the inverse is $x=s/w$. Indeed $r=-s-w$ and
$s^2+sw+w^2=a=-(s+w)sw$. This proves the equivalence and identifies
the field generated by a sheet with the splitting field
(\leanref{BeyondBox/SymmetricCover/Cubic}{136}{chartEquiv}, \leanref{BeyondBox/SymmetricCover/Splitting}{83}{coordinate_splitting_field}).
The substitutions $-1/(x+1)$ and $1/x$ act by cyclic rotation and by
switching the last two entries. The polynomial discriminant is
$a^2(4a-27)$. Over an algebraic closure there are six different
orderings off those zeros. Homogenization gives the cubic
$Z^3-AZ-vA$ with discriminant $A^2D$, split when $v=0$.

The cleared equation at $a=0$ is $N^3=0$. At $4a=27$, four times
its left hand side after subtraction is
$((2x+1)(x-1)(x+2))^2$. The remaining fibres are separable by a
polynomial Bezout identity with right side $a(4a-27)$
(\leanref{BeyondBox/SymmetricCover/Ramification}{70}{ordinary_separable}, \leanref{BeyondBox/SymmetricCover/Ramification}{104}{branch_shapes}). Each rational branch value
has two cycles of length three, of total index four. Each quadratic
branch value has three cycles of length two, of total index three. The total is $14$ and
$\Delta=A^4D^3$. Interpreting the affine data on the smooth proper
model uses the usual geometric correspondence between multiplicity
and inertia and Riemann--Hurwitz.

The two base signs lift by keeping $x$ fixed and sending $y$ to
$\pm y$. Any other lifting matrix preserves the two branch pairs.
After perhaps changing the first row's sign its rows have the form
$(a,b),(b,a)$. Preservation of $D$ up to scalar, evaluated at the two
coordinate vectors, gives $b^2=0$. Consequently only the two signs
remain (\leanref{BeyondBox/SymmetricCover/Symmetry}{28}{matrix_shape}, \leanref{BeyondBox/SymmetricCover/Lifts}{46}{LiftAction.size}). The general
field comparison now divides the parameter main term by two. Its
exceptional set contains all fields for which the full parameter set
is not precisely one pair of distinct opposite parameters.
With $B=14$ and $m=6$ this gives $1/7$ and saving $1/196000$
(\leanref{BeyondBox/SymmetricCover/Endpoint}{38}{sextic_specializations}). This implication takes the parameter
sieve estimate, the branch-contact data, the uniform surface and
isomorphism-scheme inputs, and the truncated height comparison with
its models.

\paragraph{Finite places.}
On restricting the permutation actions to a local Galois image,
the regular character is twice the three-letter character plus the
two-orientation character minus two trivial characters. Applying
an additive conductor functional gives $d=2d_3+d_2$
(\leanref{BeyondBox/SymmetricCover/Deck}{90}{artin_relation}). Here $d_3$ is the maximal cubic discriminant
exponent and $d_2$ is that of the quadratic resolvent $D$.
The conductor-discriminant theorem is an external input, as are
the local order and quadratic rules in \leanref{BeyondBox/SymmetricCover/Local}{133}{CubicTheory} and
\leanref{BeyondBox/SymmetricCover/Two}{21}{DyadicTheory}. For the conductor formula see J.-P. Serre,
\emph{Local Fields}, Chapter VI,
\url{https://doi.org/10.1007/978-1-4757-5673-9}.
For the binary cubic maximality criterion see M. Bhargava, A. Shankar
and J. Tsimerman, \emph{On the Davenport--Heilbronn theorems and
second order terms}, Theorem 14,
\url{https://www.math.toronto.edu/~ila/BST.pdf}.
Its sufficient condition here is that a primitive form take no
value divisible by $p^2$ on a primitive pair.

Let $k=v_p(A)$, $j=v_p(D)$, and $\ell=4k+3j-d$. At positive $k$
we have $v$ a unit, and set $A/v^2=p^k c$. When $k=3h+1$ or $3h+2$
scaling converts the normalized cubic into, respectively,
\[
      Z^3-p^{h+1}cZ-pc,\qquad pZ^3-p^{h+1}cZ-c.
\]
The first is Eisenstein and the reverse of the second is Eisenstein.
Both discriminants have exponent $2+j$ and both binary forms satisfy
the sufficient condition above (\leanref{BeyondBox/SymmetricCover/Tame}{96}{noncube_exponent}). For $k=3h$
the reduced cubic is $Z^3-p^h c Z-c$ of discriminant exponent $j$.

At $p\ge5$ the positive contacts are disjoint. At positive $j$ the
simple root $3v$ modulo $p$ gives $d_3=j\bmod2$. Thus
$d=4{\bf1}_{3\nmid k}+3{\bf1}_{2\nmid j}$.
At $31$ any positive $j$ equals one, so it contributes no correction.
Away from $2,3,31$ the number of quadratic roots is
$1+\left(\frac{31}{p}\right)$. With $x=p^{-1/7}$, summing by
depth gives
\begin{align*}
 U_2&=\frac{x^8(1+x^7)}{1-x^8}-\frac{x^{14}}{1-x^7},\\
 U_3&=x^{10}+\frac{x^9(1+x^7+x^{10})}{1-x^9}-\frac{x^{14}}{1-x^7},\\
 R_s&=1-x^{14}+(1-x^7)^2(2U_3+(1+s)U_2).
\end{align*}
Take $s=(31/p)$, with $s=-1$ at $31$. The two sums use parity
and residue modulo three. The general good-prime estimate gives
absolute convergence and positivity (\leanref{BeyondBox/SymmetricCover/PrimeProduct}{46}{explicit_euler}).

In the wild cases the integrand is $p^{\ell/7}$ on primitive
pairs and zero elsewhere. For $v$ a unit, changing $u$ to $t=u/v$
preserves additive Haar probability at each fixed $v$. Indeed this
permutes the residue classes at every precision. Fubini therefore
multiplies each slope mass by $1-p^{-1}$. Each branch equation has
at most two solutions at fixed $v$, a null set by the shrinking
ball bound (\leanref{BeyondBox/SymmetricCover/BranchNull}{54}{unbranched_ae}). The evaluations are
\leanref{BeyondBox/SymmetricCover/DyadicPoint}{100}{dyadic_integral} and \leanref{BeyondBox/SymmetricCover/BranchNull}{64}{ternary_integral}.

At $2$ the cells with even $u$, or $u$ odd and $v_2(v)=1$, together have mass $3/8$ and zero loss. For odd $u$ and
$4\mid v$, $D/4$ is $1\bmod4$ and the loss is six on mass $1/8$.
When both are odd, $k\ge3$ and the two slope balls at depth $k$
are centred on $\pm1$ modulo $2^{k-1}$. Taking differences of
successive depths yields mass $2^{-k}$. The result is
\[
 I_2=\frac38+\frac{2^{6/7}}8+\frac{x^9(1+x^7+x^{10})}{1-x^9},
 \qquad x=2^{-1/7}.
\]

At $3$, the unit case for $A$ has mass $4/9$. For $k>0$ the exact
mass is $(8/9)3^{-k}$. The two branches of $t^2-1$ above zero lift
one digit at a time since their derivatives are units. The same
calculation with target $3^k c$ gives equal masses for unit
residues of $c$ at any fixed precision. For $3\nmid k$ the loss
is $0,6,4k-2$ at $k=1,2,\ge4$ respectively.
When $k=3h$ and $j=3$, choose $r=\pm1$ congruent to $c\bmod3$.
Exactly one lift satisfies
$r-(1+3^h r)c=0\bmod9$. At this lift translation by $r$, scaling
by three and division by nine give an integral binary form of
discriminant exponent one. Otherwise translation gives an
Eisenstein polynomial. These give losses $4k+6$ and $4k+2$ in
proportions $1/3$ and $2/3$.

For $k=3$, $j=3+l$ where $l=v_3(4c-1)$. The $l=0$ case has
probability $1/2$, while $l\ge1$ has probability $3^{-l}$.
Translation by one gives $Z^3+3Z^2+3(1-c)Z-(4c-1)$.
At $l=1,2$ the direct and reverse Eisenstein arguments give losses
$16,20$. At $l\ge3$, substitution of $3Z$ and division by $27$
give discriminant exponent $l-3$ and quadratic coefficient one.
Positive residual exponent gives a simple root at $0$ or $-1$
modulo three. Hence $\ell=12+6\lfloor j/2\rfloor$ in this range
(\leanref{BeyondBox/SymmetricCover/Table}{83}{table_deep}). Summing the parity and modulo-three blocks with
$z=3^{-1/7}$ and $f=(2z^{-2}+z^{-6})/3$ gives
\[
 I_3=\frac49+\frac89\left(z^7+z^8+\frac{z^9 f}2+z^{12}+z^{15}
 +\frac{z^{12}+z^{19}}{1-z^8}
 +\frac{z^{14}+z^{17}+z^{18} f}{1-z^9}\right).
\]

\paragraph{The real place and numerical verification.}
Tonelli with $u=tv$ and Jacobian $|v|$ sums both signs of $v$.
The integral of $|v|$ on the radial interval is its squared radius,
hence
\[
 V=\int_{\R}|(t^2-1)^4(4t^2-31)^3|^{-1/7}\,dt,
 \qquad c_*=\frac V4\prod_p I_p .
\]
Put $b=31/4$. Passing to $s=t^2$ and using $s=u$,
$s=b-(b-1)u$ and $s=b/u$ on the three successive intervals
reduces $V$ to finite positive Euler integrals. With
$J(a,b',d,z)=\int_0^1 u^{a-1}(1-u)^{b'-1}(1-zu)^{-d}\,du$,
$h=3/7$ and $k=4/7$, the result is
\[
 31^{-h}J(1/2,h,h,1/b)+4^{-h}b^{-1/2}
 \big(J(k,h,1/2,1-1/b)+J(1/2,k,k,1/b)\big).
\]
This uses only real integrals. Evaluation by the beta and
hypergeometric functions is a separate numerical step.

To bound the tail, take $s=\pm1$ and
$P=(1-x^8)(1-x^9)R_s$. For the triples $(j,a,b)$ in
\leanref{BeyondBox/SymmetricCover/Exponents}{19}{acceleration}, multiply $R_s$ by
$(1-x^j)^a(1-sx^j)^b$ and call the resulting function $E_s$.
Use the notation $E_s=P\prod_i(1-\sigma_i x^{j_i})^{w_i}$,
including two factors with weight $-1$ to cancel the cleared
denominators. The exact polynomial check in
\leanref{BeyondBox/SymmetricCover/CertPlus}{36}{certPlus} and \leanref{BeyondBox/SymmetricCover/CertMinus}{36}{certMinus} is
\[
 xP'-P\sum_i w_i j_i
 \sum_{r=1}^{\lfloor49/j_i\rfloor}(\sigma_i x^{j_i})^r=x^{50}Q .
\]
Here $Q$ has absolute coefficient sum at most $2\cdot10^7$,
$P-1$ has order at least eight and absolute coefficient sum at most
$50$, and $\sum_i |w_i|j_i\le5\cdot10^5$.
For $0\le x\le1/5$, we have $P\ge1/2$. The omitted geometric
tails have total absolute value at most $2x^{50}\sum_i |w_i|j_i$.
Consequently $|x(\log E_s)'|\le10^8 x^{50}$. The mean value
theorem gives $|\log E_s(x)|\le10^8 x^{50}$
(\leanref{BeyondBox/SymmetricCover/Adjusted}{72}{adjusted_bound}). For $p>10^5$ we have $x=p^{-1/7}\le1/5$
and $x^{50}\le p^{-7}\le(p-1)^{-6}-p^{-6}$. Telescoping gives
an absolute log-tail bound of $10^{-22}$. Restoring the removed
factors uses absolutely convergent zeta and quadratic character
products at $j/7>1$, omitting $2,3,31$
(\leanref{BeyondBox/SymmetricCover/Restore}{83}{restoration_identity}).

The supplied \href{https://github.com/pissedmf/box-congruences-and-reciprocal-moments/blob/main/beyond-box-congruences/checks/S3_Constant.py}{\mbox{\src{S3_Constant.py}}} uses integer cancellation and
Arb balls. The interval evaluations of the Euler integrals and of
the finite adjusted product with the restored zeta and character
values are numerical inputs. The code run at 200 bits returned
$22.14908224417917$ with displayed radius $8.42\cdot10^{-15}$.
At 256 bits the two inputs, before the tail, were enclosed in
\begin{align*}
V&\in[2.49673474882135658,2.49673474882135659],\\
J&\in[35.48487840710380281,35.48487840710380282].
\end{align*}
Here $J$ denotes the adjusted product with the omitted factors
restored. Given these two intervals, \leanref{BeyondBox/SymmetricCover/Main}{26}{cStar_radius} proves
$|c_*-22.14908224417917|<9\cdot10^{-15}$.
The numerical computation does not require the height conjecture.

\section{Supplying the denominator}
For a regular $G$-cover put $m=|G|$ and let $N_G(X)$ count all
$G$-Galois fields by their own discriminants. K\"onig and Legrand's
density question concerns $S_\varphi(X)/N_G(X)$. The numerator
exponent $1/(m+g-1)$ is less than $1/m$. Thus a lower bound of
order $X^{1/m}$ already suffices. The weak Malle lower prediction
would more than suffice since every nonidentity regular index is
less than $m$.

The specialization draft invokes Alberts for groups with a nontrivial
abelian normal subgroup, including all nontrivial solvable groups.
For $S_n$ the squarefree-discriminant construction of Bhargava,
Shankar and Wang has transposition inertia outside fixed primes.
A degree-$n$ discriminant bound $Y$ yields a closure discriminant
bound $O_n(Y^{m/2})$, giving denominator exponent
$(1+2/(n-1))/m$ for $n\ge3$. A second realization of genus
$2\le g'<g$ also suffices by the asymptotic itself.

The distinct constructions in \src{Icosahedral_Fields} give the
following extensions under (V).
\begin{itemize}
\item If $A_5^r\simeq A\lhd G$, $r\ge1$, and a $G/A$-extension $M$
is fixed, the draft obtains
$N_G(X)\gg_{G,M}X^{10/(9m)}(\log X)^{b-1}$ with that quotient,
where $b$ counts the orbits on the simple factors. The construction
uses prescribed signs over stabilizer fields to handle outer actions.
A regular realization supplies a quotient by specialization.
\item For $G=\prod_{i=1}^{l}G_i$ with $l\ge2$ nontrivial factors,
independent specializations give proportion $O_\varphi((\log X)^{1-l})$,
with a power saving if a factor quotient has smaller normalized
genus $(g_i-1)/|G_i|$ than $(g-1)/m$.
\item For $S_n^\Omega\rtimes J$ with $n\ge2$, $J$ permuting a nonempty
finite set $\Omega$ and a fixed $J$-extension, the denominator
$\gg X^{1/m}$ is obtained independently of (V).
\end{itemize}
These results leave a denominator problem for general simple groups.

\subsection{The critical fibres of the icosahedral quintic}

The quintic and its square discriminant formula are due to
Hashimoto and Tsunogai. Their
\href{https://www.kurims.kyoto-u.ac.jp/~kyodo/kokyuroku/contents/pdf/1324-21.pdf}{RIMS K\^oky\^uroku 1324 (2003), section 8, Theorem 4 and following remark}
also discuss quadratic base change for prime branch values.
Write $Q=x^2-3x+9$, $f=P+vQ$ and
\[
 P=x^5+ux^4-(6u+10)x^3+(-u^2+12u+25)x
      +u^3+24u^2+27u-24.
\]
Put $A=u^2+15u+25$, $B=A+32$ and $W=P'Q-PQ'$.
Write $F=F_0+F_1v+F_2v^2-27v^3$ with
\begin{align*}
 F_0={}&16u^7+840u^6+13624u^5+68280u^4\\
       &+91032u^3-54720u^2-109600u+24000,\\
 F_1={}&332u^4+9240u^3+44284u^2+36240u-28400,\\
 F_2={}&-4u^3-90u^2+1386u+6480 .
\end{align*}
The integral form $R=D^9 F(U/D,V/D^3)$ extends across $D=0$,
where its value is $-V^2(4U^3+27V)$.
\leanref{BeyondBox/Icosahedron/Quintic}{87}{BeyondBox.Icosahedron.R_weight}
\leanref{BeyondBox/Icosahedron/Quintic}{98}{BeyondBox.Icosahedron.R_zero}

\begin{lemma}
Over a field of characteristic different from two and three, one has
\begin{align*}
 \operatorname{disc}_x f &= F^2,&
 \operatorname{Res}_x(P,Q)&=B^3,\\
 \operatorname{disc}_x W &=-2^{18}A^6B^4,&
 \operatorname{disc}_v F&=2^{12}A^5B^3 .
\end{align*}
If $AB\ne0$, the six geometric roots of $W$ are simple.
Their images under $-P/Q$ are the three distinct roots of $F$.
Each corresponding quintic has two double roots and a simple root.
\end{lemma}

\begin{proof}
For the two larger determinants the certificates work first in the
universal domain $\Z[u,v]$ or $\Z[u]$. For polynomials $p,q,r$ of
successive degree bounds $n+2,n+1,n$ they check
\[
 b^2p=a^2r+q(cx+d),\qquad [x^{n+1}]q=b\ne0.
\]
The coefficient $a$ starts at one and is the previous $b$ thereafter.
Taking resultants at the indicated degree bounds gives
\[
 b^{2(n+1)}\operatorname{Res}(p,q)
   =a^{2(n+1)}b^2\operatorname{Res}(q,r).
\]
Indeed adding the multiple of $q$ does not change the determinant,
and padding $r$ by two degrees contributes $b^2$. Starting at a
constant $T$ and working backwards, $\operatorname{Res}(q,r)=b^{2n}T$
therefore gives $\operatorname{Res}(p,q)=a^{2(n+1)}T$.
All cancelled coefficients remain nonzero at the origin of the
parameter space. Specialize only the resulting identity. The two
terminal constants for $(f,f')$ and $(W,W')$ are $F^2$ and
$3\cdot2^{18}A^6B^4$. The signs in the discriminants follow from the
degrees five and six and the leading coefficients one and three.
\leanref{BeyondBox/Icosahedron/Remainder}{88}{BeyondBox.Icosahedron.subresultant_step}
\leanref{BeyondBox/Icosahedron/Discriminants}{68}{BeyondBox.Icosahedron.discr_f}
\leanref{BeyondBox/Icosahedron/Sextic}{66}{BeyondBox.Icosahedron.discr_W}

Modulo $Q$ the remainder of $P$ is $ax+b$ with
$a=1-B$ and $b=u^3+24u^2+189u+489$. Its norm is
$b^2+3ab+9a^2=B^3$. The standard cubic discriminant formula gives
the last identity. The discriminant of $\partial_v F$ is
$4(F_2^2+81F_1)$. Its remainders modulo $A$ and $B$ are respectively
$51200000$ and $-442368$, proving coprimality with the discriminant
of $F$ over $\Q[u]$.
\leanref{BeyondBox/Icosahedron/Pole}{57}{BeyondBox.Icosahedron.resultant_P_Q}
\leanref{BeyondBox/Icosahedron/Cubic}{43}{BeyondBox.Icosahedron.discr_F}
\leanref{BeyondBox/Icosahedron/Cubic}{78}{BeyondBox.Icosahedron.coprime_discriminants}

If $Q(x)=0$, then $P(x)Q'(x)\ne0$. Every zero $x$ of $W$ thus gives
a finite value $v=-P(x)/Q(x)$. At this value $f(x)=f'(x)=0$,
and $W'(x)=f''(x)Q(x)\ne0$, so the root has exact multiplicity two.
In particular $F(u,v)=0$. Each quintic has room for at most two
double roots. Six points distributed over at most three values force
equality at every stage, and the remaining linear factor at each value
has a distinct root.
\leanref{BeyondBox/Icosahedron/Fibres}{60}{BeyondBox.Icosahedron.critical_configuration}
\leanref{BeyondBox/Icosahedron/Fibres}{120}{BeyondBox.Icosahedron.branch_factorization}
\end{proof}

\subsection{Geometric group and reduction tests}

\begin{proposition}
If $K$ is algebraically closed, $2\cdot3\ne0$ in $K$ and $B\ne0$,
the splitting-field group of $f$ over $K(v)$ on its five roots is
$A_5$.
\end{proposition}

\begin{proof}
Over $K[x]$ the polynomial $P+vQ$ is primitive and linear in $v$.
Exchanging the variables and applying Gauss's lemma in the other
direction gives irreducibility over $K(v)$. Also $F$ has degree three
in $v$, hence the generic fibre is separable.
\leanref{BeyondBox/Icosahedron/Generic}{42}{BeyondBox.Icosahedron.generic_irreducible_fraction}
\leanref{BeyondBox/Icosahedron/RationalPoint}{79}{BeyondBox.Icosahedron.generic_F_ne_zero}

We give an algebraic way to detect the large stabilizer. If a polynomial
$H\in K[x][Y]$ has leading coefficient with a simple zero at $x=r$
and $H(r,Y)$ is nonzero, its loss of degree on specialization comes
entirely from one irreducible factor. Indeed at most one factor counted
with multiplicity has vanishing leading coefficient there, and the
degrees add both before and after specialization. Apply this to
\[
 H(x,Y)=Q(x)P(Y)-P(x)Q(Y).
\]
Any root $r$ of $Q$ is simple and $P(r)\ne0$, so the degree drops
from five to two. There is an irreducible factor of degree at least
three, which stays irreducible over $K(x)$ by Gauss's lemma.
\leanref{BeyondBox/Icosahedron/Generic}{50}{BeyondBox.Icosahedron.factor_of_degree_loss}
\leanref{BeyondBox/Icosahedron/Generic}{96}{BeyondBox.Icosahedron.sameFibre_factor}

The function $-P(x)/Q(x)$ is nonconstant. Sending $v$ to this
function embeds $K(v)$ into $K(x)$ and the resulting quintic has
the root $x$. It also has the large irreducible factor just obtained,
since $H$ differs from the quintic by a unit of $K(x)$. Its splitting
field over $K(x)$ therefore has degree at least three, by the degree
of a root of that factor. Restriction injects its Galois group into
the stabilizer of $x$ in the original group, since the five roots
generate the larger splitting field over $K(x)$. Transitivity and
orbit-stabilizer give order at least fifteen.
\leanref{BeyondBox/Icosahedron/RationalPoint}{64}{BeyondBox.Icosahedron.parameter_factor}
\leanref{BeyondBox/Icosahedron/Pointed}{82}{BeyondBox.Icosahedron.gal_card_of_point_factor}
\leanref{BeyondBox/Icosahedron/RationalPoint}{89}{BeyondBox.Icosahedron.generic_gal_lower}

The alternating product of root differences squares to $F^2$, so it
is $F$ or $-F$. Both lie in the base field, so all permutations are even. A proper subgroup
of $A_5$ of order at least fifteen would give a nontrivial coset
action on at most four letters, faithful by simplicity, contradicting
$60>4!$. This also proves the criterion from divisibility by three
and five. In a subgroup of $S_5$ containing elements of orders three
and five both elements are even, so the subgroup contains $A_5$.
\leanref{BeyondBox/Icosahedron/Action}{60}{BeyondBox.Icosahedron.rootAction_even}
\leanref{BeyondBox/Icosahedron/Recognition}{22}{BeyondBox.Icosahedron.alternating_index_bound}
\leanref{BeyondBox/Icosahedron/Recognition}{59}{BeyondBox.Icosahedron.alternatingGroup_le_of_orders}
\leanref{BeyondBox/Icosahedron/Geometric}{24}{BeyondBox.Icosahedron.geometric_group}
\end{proof}

\subsection{Quadratic character on a stabilizer field}

For the prescribed signs used in the quotient construction take
$\alpha^2=d\ne0$ in an extension of a characteristic-zero field.
Write $a=U/D$ and $b=V/D^3$, and put
$u=-15/2+\alpha a$, $v=-90+\alpha b$. Direct expansion gives
\begin{align*}
 16d^2 \alpha^{-5} f_{u,v}(3/2+\alpha x)
  ={}&16d^2x^5+16d^2 a x^4+200d x^3\\
    &+(16d b-216d a)x^2+(625-16d a^2)x\\
    &+16d a^3-2223a+108b .
\end{align*}
Consequently the monic quintic $p=\alpha^{-5}f_{u,v}(3/2+\alpha x)$
is defined over the base field. Similarly $B_d=4F(u,v)/\alpha$
has coefficients integral in $d,a,b$, and its weighted homogenization
$D^9 B_d$ has degree nine. This amounts to the two involutions
$(u,v,x)\mapsto(-15-u,-180-v,3-x)$ sending $f$ and $F$ to their
negatives.
\leanref{BeyondBox/Icosahedron/Twist}{26}{BeyondBox.Icosahedron.f_involution}
\leanref{BeyondBox/Icosahedron/Twist}{31}{BeyondBox.Icosahedron.F_involution}
\leanref{BeyondBox/Icosahedron/Twist}{78}{BeyondBox.Icosahedron.eval_twistPoly}
\leanref{BeyondBox/Icosahedron/Twist}{96}{BeyondBox.Icosahedron.twistR_descent}

Translation preserves the discriminant. Scaling each difference
of roots by $\alpha^{-1}$ thus gives
\[
 \operatorname{disc}(p)=\alpha^{-20} F(u,v)^2
    = d\left(\frac{B_d}{4d^5}\right)^2.
\]
For $B_d\ne0$ the alternating product is
$\pm \alpha B_d/(4d^5)$. Applying a base automorphism of the
splitting overfield shows that the sign of its permutation of the
five roots is exactly its action on $\alpha$. Together with the
two order tests this forces $A_5$ or $S_5$ according to whether the
character is trivial or nontrivial. Obtaining the tests
simultaneously over the chosen split primes uses the finite-field
point estimate in the quotient construction.
\leanref{BeyondBox/Icosahedron/TwistCharacter}{55}{BeyondBox.Icosahedron.twistPoly_discr}
\leanref{BeyondBox/Icosahedron/TwistCharacter}{75}{BeyondBox.Icosahedron.twist_character}
\leanref{BeyondBox/Icosahedron/Recognition}{71}{BeyondBox.Icosahedron.eq_top_of_orders_of_odd}

\subsection{Inertia from a normalized derivative}

Here is an integral argument for the local calculation, avoiding
a choice of lifted critical values. Write $S=f''/2$, with the quotient
understood as an integral polynomial, and put
\[
 E=3x^3+(5u+24)x^2+(u^2-16)x-u^3-24u^2-144u-192.
\]
On $f=0$ and $Q\ne0$ we have
\[
 QF=(f')^2 E .
\]
Indeed direct expansion gives
$Q^3F(u,-P/Q)=W^2E$, while $W=f'Q-fQ'$.
A second identity in $\Z[u,v,x]$ is
\[
 Q(\partial_v F+4SE)=L f+M f'
\]
where
\begin{align*}
 L={}&75x^3+(61u+120)x^2-(6u^2+273u+615)x\\
    &+9u^2+2871u-81v+12600,\\
 M={}&9x^4+(20u+96)x^3+(5u^2-15u-233)x^2\\
    &-(6u^3+150u^2+954u+1488)x+9u^3+207u^2+1296u+1872 .
\end{align*}
The identities follow by coefficient comparison. In particular at any
double root in odd characteristic with $AB\ne0$, both $S$ and $E$
are nonzero. In fact $F=0$ by the first identity, and $\partial_v F$
is nonzero by the cubic discriminant computation.
\leanref{BeyondBox/Icosahedron/Residual}{23}{BeyondBox.Icosahedron.root_branch}
\leanref{BeyondBox/Icosahedron/Residual}{32}{BeyondBox.Icosahedron.residual_certificate}
\leanref{BeyondBox/Icosahedron/Residual}{42}{BeyondBox.Icosahedron.second_residual_ne_zero}

\begin{lemma}
Let $\mathcal O$ be an integrally closed domain with a homomorphism
$\pi$ to a field $k$ of odd characteristic. Suppose $\sigma$ is a
ring endomorphism with $\pi\sigma=\pi$ fixing $D,U,V$. Work at
$\pi(DJ)\ne0$, where
$J=(U^2+15DU+25D^2)(U^2+15DU+57D^2)$.
Suppose $R=t^2 e$ in $\mathcal O$, $t\ne0$ and $\pi(e)\ne0$.
If $\sigma(t)=t$, then $\sigma$ fixes every root in $\mathcal O$ of
$g(Y)=D^5 f_{U/D,V/D^3}(Y/D)$.
If $\sigma(t)=-t$, it moves every such root above a double point
of the reduction.
\end{lemma}

\begin{proof}
Set $Q_h(Y)=D^2Q(Y/D)$ and $E_h(Y)=D^3E(U/D,Y/D)$.
At any root $y$ reducing to a double point the reductions of
$Q_h(y)$, $E_h(y)$ and $g''(y)/2$ are nonzero by the preceding
identities. Homogenizing $QF=(f')^2E$ gives
\[
 Q_h(y)R=g'(y)^2 E_h(y),\qquad
 z=\frac{g'(y) E_h(y)}t,\qquad z^2=e Q_h(y) E_h(y).
\]
Hence $z\in\mathcal O$ by integral closedness, and $\pi(z)\ne0$.
If $\sigma(t)=-t$ and $y$ is fixed then $\sigma(z)=-z$, impossible.
\leanref{BeyondBox/Icosahedron/ScaledBranch}{121}{BeyondBox.Icosahedron.integral_root_branch}
\leanref{BeyondBox/Icosahedron/Collision}{64}{BeyondBox.Icosahedron.normalized_root}
\leanref{BeyondBox/Icosahedron/EvenInertia}{57}{BeyondBox.Icosahedron.moved_odd}

For $\sigma(t)=t$, suppose $w=\sigma(y)\ne y$. The two distinct
roots reduce to the same point, so that point is multiple. Polynomial
division gives $g=(Y-y)(Y-w)h$ with $h\in\mathcal O[Y]$, whence
$g'(y)=(y-w)h(y)$ and $g'(w)=(w-y)h(w)$. Here
$\pi(h(y))=\pi(h(w))=\pi(g''(y)/2)\ne0$.
Multiplying the relation for $z$ by $h(w) E_h(w)$ and that for
$\sigma(z)$ by $h(y) E_h(y)$, adding and cancelling $t$, gives
\[
 z h(w) E_h(w)+\sigma(z) h(y) E_h(y)=0.
\]
Reduction gives $2\pi(z h(y) E_h(y))=0$, a contradiction.
The formal proof uses the explicit divided difference to evaluate
$h(y)$ and $h(w)$.
\leanref{BeyondBox/Icosahedron/Collision}{47}{BeyondBox.Icosahedron.pair_derivative}
\leanref{BeyondBox/Icosahedron/EvenInertia}{25}{BeyondBox.Icosahedron.fixed_even}
\end{proof}

For $R=-nq^2$ and a prime dividing $q$ but not $n$, one takes
$t=q$, $e=-n$. At an odd contact one may instead work in a larger
integral ring with a square root of the local parameter. An inertia
element negating that root exchanges both pairs and fixes the simple
root. The lemma specifies the required action on $t$ explicitly.
The denominator chart $D=0$ needs a separate argument.
\leanref{BeyondBox/Icosahedron/EvenInertia}{74}{BeyondBox.Icosahedron.fixed_simple}
\leanref{BeyondBox/Icosahedron/Denominators}{26}{BeyondBox.Icosahedron.scaledPoly_eq}

\subsection*{Weighted diagonals and distinct branch values}

Fix a number field of degree \(k\). Write triples \(x=(D,U,V)\)
in integral basis coordinates, with weights \(1,1,3\) on the
three blocks. Let \(R\) be the weighted branch form of degree nine,
\(J\) the binary form obtained from its two quadratic critical
factors, and \(N(x)=|\mathrm{N}_{K/\Q}R(x)|\).
We take a box of side lengths comparable with the corresponding
powers of \(H\), on which \(N(x)\asymp H^{9k}\).
All constants below may depend on the box and fixed local conditions.

\begin{sourceclaim}
The comparison uses the truncated height inequality on fixed
projective pairs, as formulated in the Box Congruences library.
Its separate model data are the log resolution, height and local
chart comparisons in \leanref{BeyondBox/WeightedDiagonal/Compare}{67}{BeyondBox.WeightedDiagonal.Resolution}.
The multiplicity argument also requires the geometric inputs of
\leanref{BeyondBox/WeightedDiagonal/Curves}{115}{BeyondBox.WeightedDiagonal.TwistData}.
For a general number field the elementary sieve takes lattice,
residue and packing bounds as input. The rational box below has
these bounds by direct calculation. For field realizations one
also supplies the arithmetic specialization data of
\leanref{BeyondBox/WeightedDiagonal/Arithmetic}{61}{BeyondBox.WeightedDiagonal.Splitting}.
\end{sourceclaim}

\paragraph{The comparison model.}
Here is the origin of the geometric hypotheses. Compactify using
\(\PP(1,1,3,1)\) with boundary \(ZR=0\). The weighted canonical
degree is \(-6\), so the logarithmic degree is \(4=-6+1+9\).
See I.~Dolgachev, \emph{Weighted projective varieties},
\url{https://sites.lsa.umich.edu/idolga/wp-content/uploads/sites/1334/2024/08/weighted82.pdf}.
Resolve the boundary, keeping the locus already smooth with simple
normal crossings. In the intended application, outside fixed
exceptional places one first removes every incidence
\(\mathfrak p\mid R,\ \mathfrak p\mid DJ\). The remaining finite
contacts on \(Z=1\) occur where the derivative in \(V\) is a unit.
At fixed exceptional places use compact subsets away from the
branch, and at infinity require the scaled limits to have \(DR\ne0\).
These are the chart conditions for bounded correction heights.
After Weil restriction, the geometric product over the embeddings
has sum boundary. Blowing up a codimension \(j\) boundary stratum
in \(j\) branches has log discrepancy contribution
\((j-1)+1-j=0\).
The archimedean contribution from the weighted maximum at each
embedding is \(\log H+O(1)\), and a rational prime of contact
divides \(N(x)\), independently of how many conjugates meet the
boundary there.

Take \(s=t+1\) copies. On the affine open principalize the ideal
generated by
\[
 (D_{ij}-D_{1j})^3,\quad (U_{ij}-U_{1j})^3,\quad V_{ij}-V_{1j}
 \qquad(2\le i\le s,\ 1\le j\le k).
\]
Use only the reduced preimage of the old product boundary as the
new boundary \(B'\). Write \(E\) for the excess of \(K+B'\)
over the pulled-back logarithmic canonical class.
For background on principalization and on local heights see
J.~Koll\'ar, \emph{Resolution of Singularities, Seattle Lecture},
Theorems 26--27, \url{https://arxiv.org/abs/math/0508332},
and Y.~Matsuzawa, \emph{Height functions associated with
closed subschemes}, Theorem 4.33,
\url{https://arxiv.org/abs/2008.08153}.
The fixed model supplies, on an open where it maps birationally,
\[
 h_{K+B'}\ge 4ks\log H+h_E-O(1),\qquad
 h_A\le A_0\log H+O(1),\quad
 N_{B'}^{(1)}\le\sum_{i=1}^s\log\mathrm{rad}\, N(x_i)+O(1).
\]
The counting estimate follows by summing over the supplied contacts,
each prime counted once. The open can be shrunk to avoid any fixed
proper closed exceptional locus by excluding the zero set of a
nonzero polynomial in the integral coordinates of the tuple.

\begin{lemma}
For every fixed \(\delta>0\) the number of screened points with
\(\log\mathrm{rad}\,N(x)<(9k-\delta)\log H\) is \(o(H^{5k})\).
\end{lemma}
\begin{proof}
First compute the loss in a normal differential. At a component
with ideal order \(a>0\), the orders of the unpowered differences
are at least \(a/3,a/3,a\) in their respective blocks.
Complete these independent coordinates by the first point.
Differentiating a function divisible by a uniformizer to order \(b\)
gives entries of order at least \(b\) except in the normal
column where \(b-1\) suffices. Each determinant term uses the
normal column once. Thus the Jacobian order \(e\) satisfies
\(3e\ge 5kt\,a-3\ge(5kt-3)a\).
If the points coincide modulo \(p,p,p^3\) in the three blocks
and \(p\) is a good prime avoiding all \(N(x_i)\), all generators
vanish to order at least three. Summing the component inequalities
with their local multiplicities yields
\[
 h_E\ge(5kt-3)\log p-O(1).
\]
This uses the effective divisor lower comparison of the chart.
See \leanref{BeyondBox/WeightedDiagonal/Jacobian}{42}{BeyondBox.WeightedDiagonal.normal_differential},
\leanref{BeyondBox/WeightedDiagonal/Jacobian}{70}{BeyondBox.WeightedDiagonal.discrepancy} and
\leanref{BeyondBox/WeightedDiagonal/Compare}{35}{BeyondBox.WeightedDiagonal.local_lower}.

Fix \(s\ge2\) with \(s\delta\ge5k+5\).
Use the height inequality once on this model, choosing its positive
rational error parameter \(\eta\) with \(\eta A_0\le1\).
For a tuple of the indicated points off the resulting polynomial
zero set it gives
\[
 h_E\le\bigl(s(5k-\delta)+1\bigr)\log H+O(1)
       \le(5kt-4)\log H+O(1).
\]
To meet this open we may work at a fixed proportional prime scale.
Suppose there are at least \(cH^{5k}\) such points for some
\(c>0\) and arbitrarily large \(H\). Choose a large integer \(L\)
after fixing the polynomial, put \(T=\lfloor H/L\rfloor\), and
bound all norms by \(T^b\) for a fixed \(b\) and sufficiently
large \(H\). At most \(b\) primes above \(T\) divide each norm.
Successive applications of Bertrand's theorem give \(2b+1\)
distinct primes between \(T\) and \(2^{2b+1}T\). At one such
prime at least half the points avoid the boundary. Of at most
\(p^{5k}\) weighted residue classes, some class therefore contains
\(\gg_c L^{5k}\) points. Place it in a product of progressions
of step \(p^{w_i}\), each with between \(L\) and \(O(L^{w_i})\)
terms. Its \(s\)-fold power occupies a positive proportion of
the full product, uniformly in \(L\). The grid zero estimate
bounds the proportion of zeros by the sum of the individual
degrees divided by \(L\). Choosing \(L\) large enough gives a
tuple off the exceptional locus, with \(\log p\ge\log H-\log L\).
The two bounds for \(h_E\) are now incompatible.
See \leanref{BeyondBox/WeightedDiagonal/Cluster}{149}{BeyondBox.WeightedDiagonal.cluster} and
\leanref{BeyondBox/WeightedDiagonal/Squares}{31}{BeyondBox.WeightedDiagonal.sparse_radicals}.
\end{proof}

\paragraph{The two tails of the sieve.}
For a prime ideal of norm \(q=p^f\), square divisibility implies
\(p^{2f}\mid N(x)\), hence
\(q\le N(x)/\mathrm{rad}\,N(x)\) since \(2f-1\ge f\).
For \(q>H^\alpha\), use the lemma with \(\delta=\alpha/2\)
and absorb the fixed norm constant. This eliminates large squares.
The screening used before the lemma is independent of this step.
For each short pair with \(DJ\ne0\), the product of the norms of
the primes dividing \(DJ\) is at most \(H^D\) for a fixed \(D\).
At most \(D/\alpha\) have norm greater than \(H^\alpha\).
For each of these there are at most three forbidden residue
classes in \(V\) modulo the prime. A bound
\(O((1+H^3/q^{1/k})^k)\) per class costs \(o(H^{3k})\)
uniformly. Sum over \(O(H^{2k})\) short pairs.

At smaller primes let \(\rho_{\mathfrak p}<1\) denote the
forbidden fraction modulo \(\mathfrak p^2\).
The cubic in \(V\) gives at most three forbidden lifts over each
ordinary short pair and at most \(3q\) over each exceptional pair.
A proportion at most \(J_0/q\) of exceptional pairs gives
\(\rho_{\mathfrak p}\le 3(1+J_0)/q^2\).
A summable family of these fractions gives a uniform positive
lower bound on all finite survival products. Indeed choose a finite
set outside which the sum is below \(1/2\) and use
\(\prod(1-\rho)\ge1-\sum\rho\) there. Use the fixed-level lattice
lower bound for a sufficiently large finite set, then the uniform
single-prime upper bound and a union bound for its complement
up to \(H^\alpha\). Together these arguments leave
\(\gg H^{5k}\) points. See
\leanref{BeyondBox/WeightedDiagonal/Squares}{114}{BeyondBox.WeightedDiagonal.large_squares},
\leanref{BeyondBox/WeightedDiagonal/Cross}{89}{BeyondBox.WeightedDiagonal.crossing_sparse} and
\leanref{BeyondBox/WeightedDiagonal/Clean}{160}{BeyondBox.WeightedDiagonal.SieveData.clean_many}.

\paragraph{Uniformity in the branch value.}
The geometric multiplication argument concerns the cyclic surface
\(S\) given by \(Z^9=R(D,U,V)\) and its twists \(aZ^9=R(D,U,V)\).
Here the supplied local model uses weighted adjunction in degree
\(3=9-6\) and the toric resolutions of
\(x^2+y^\ell+z^9=0\) for \(\ell=2,3,5\).
These are the germs expected from the double roots of the branch
cubic. At \(D=1\) split off the simple root and complete the
square. The vanishing order of the quadratic discriminant gives
\(\ell=5,3\) on the two quadratic factors respectively.
At \(D=0,\ U=1\) the quadratic part \(16D^2-4V^2\) gives
\(\ell=2\). For a ray of weights \(a,b,c\), put
\(w=\min(2a,\ell b,9c)\). The toric adjunction formula gives
discrepancy \(a+b+c-1-w\). To offset it take \(n=4m\)
and multiply free sections by
\[
 Z^{4m}(U^2+15UD+25D^2)^{3m}.
\]
For positive weights and \(\ell\le3\) we have
\(a+b+2c\ge(1/2+1/3+2/9)w>w\), giving a full extra unit
by integrality. For \(\ell=5\) we use
\[
 a+7b/4+2c-w\ge 7b/4-5w/18\ge13b/36 .
\]
This suffices if \(b\ge3\). For \(b=1,2\), using
\(a\ge\lceil w/2\rceil,\ c\ge\lceil w/9\rceil,\ 1\le w\le5b\)
gives lower bounds \(7/4\) and \(3/2\), respectively.
Rays with a zero weight have \(w=0\) and contribute no deficit.
The remaining degree is \(2m\). The \((m+1)^2\) monomials
\(D^i U^j Z^{2m-i-j}\), \(0\le i,j\le m\), are independent
even after multiplication by the fixed nonzero factor, since the
relation has positive degree in \(V\).
Together with extension of these pluricanonical forms this proves
the required quadratic growth. See
\leanref{BeyondBox/WeightedDiagonal/Surface}{35}{BeyondBox.WeightedDiagonal.ray_cost},
\leanref{BeyondBox/WeightedDiagonal/Surface}{83}{BeyondBox.WeightedDiagonal.sections_independent} and
\leanref{BeyondBox/WeightedDiagonal/Sections}{69}{BeyondBox.WeightedDiagonal.Surface.big}.

For weak Lang over \(\Q\), take empty boundary and a lower bound
for a big canonical height by a positive multiple of an ample
height outside a proper closed locus. Choosing a smaller error
coefficient bounds the ample height, and Northcott finiteness
precludes density in positive dimension.
To transfer to a number field, the geometric input takes the
component of the rational closure in the Weil restriction that
dominates the first factor. Dense rational points make the
component geometrically integral, and conjugacy gives dominance
over each factor. Consider the successive images in the first
\(j\) factors. The general fibres at the next projection map
birationally to members of a covering family of the next factor.
A general member of such a family is of general type by taking
a generically finite slice of the evaluation and restricting the
big canonical class to a general smooth fibre. The addition
theorem over a base of general type then propagates general type
up the sequence, contradicting the rational case.
See \leanref{BeyondBox/WeightedDiagonal/Lang}{96}{BeyondBox.WeightedDiagonal.weak_lang} and
D.~Abramovich, \emph{Birational geometry for number theorists},
Theorem 1.2.22 and Exercise 1.2.23,
\url{https://www.math.brown.edu/dabramov/GOTTINGEN/pamphlet.pdf}.

On the ninth power of an equivariant resolution take the diagonal
quotient by \(\mu_9\). At a fixed tuple every nonidentity element
acts nontrivially in each tangent factor. The sum of the nine
contributions to age is at least \(9/9\), with no divisorial
ramification. The quotient input applies the Reid--Tai criterion
and bigness under finite pullback. See M.~Reid,
\emph{Young person's guide to canonical singularities}, Section 4,
\url{https://webhomes.maths.ed.ac.uk/cheltsov/quotient/pdf/reid3.pdf}.
Galois acts on nine lifts of points in a common twist by the same
scalar in all slots. Their quotient point therefore descends.
Weak Lang and the fixed projective embedding give a nonzero
multihomogeneous equation vanishing on every such tuple.

To get a section, begin with a tuple on which this equation is
nonzero. Replace its entries in order by lifts of points in the
given twist, maintaining nonvanishing whenever possible. All nine
replacements cannot succeed. At the first failure the polynomial
in that one slot is nonzero on the surface but vanishes on every
lift from the twist. Its degree is bounded independently of the
twist. The bounded-degree curve inputs give a bounded number of
components. The genus zero and one components lie over a fixed
proper locus, since otherwise the Hilbert families would give a
covering by such curves, contradicting the same restriction
argument. The projection to the weighted base is unchanged by
twisting. Singular points and intersections with distinct conjugate
components have bounded cost. Use the normalization for the rest,
and apply Caporaso--Harris--Mazur,
\emph{Uniformity of rational points},
\url{https://doi.org/10.1090/S0894-0347-97-00195-1},
under weak Lang for each of the finitely many possible genera
at least two. This gives a uniform bound per nonzero value
outside a single hypersurface. See
\leanref{BeyondBox/WeightedDiagonal/Sections}{24}{BeyondBox.WeightedDiagonal.slot_section} and
\leanref{BeyondBox/WeightedDiagonal/Curves}{125}{BeyondBox.WeightedDiagonal.uniform_twists}.
The grid argument removes the hypersurface with loss \(o(H^{5k})\).
Dividing by the uniform bound proves the lower bound
\(\gg H^{5k}\) on the number of distinct branch values in
\leanref{BeyondBox/WeightedDiagonal/Values}{56}{BeyondBox.WeightedDiagonal.weighted_values}.

\paragraph{The rational box and discriminants.}
The rational sieve is constructed in
\leanref{BeyondBox/WeightedDiagonal/Concrete}{26}{BeyondBox.WeightedDiagonal.Rational.rationalSieve}.
Its remaining geometric and arithmetic inputs are listed in
\leanref{BeyondBox/WeightedDiagonal/Concrete}{82}{BeyondBox.WeightedDiagonal.Rational.GeometricData}.
Choose a small positive \(\eps\le1\). Start the three integer
intervals at \(\lceil H\rceil,0,\lceil2H^3\rceil\), respectively,
with lengths \(\lfloor\eps H^{w_i}/2\rfloor\). In this box the
scaled parameters are close to \((1,0,2)\). The five real roots
persist and \(7000H^9<-R<7200H^9\).
For the congruence \(n=-R\equiv a\bmod 4\), one may use
\((D,U,V)\equiv(7,7,343)\) for \(a=1\) and \((1,1,1)\)
for \(a=3\) modulo 60. More general fixed levels are allowed.
The branch is a unit at the level primes.
For an ordinary prime \(p>5\) off the level, the two quadratics
in \(J\) and the factor \(D\) give at most \(5p^3\) exceptional
short pairs modulo \(p^2\). The cubic lift test and the trivial
bound on the exceptional pairs give the preceding local calculation
with \(J_0=5\). A cubic modulo \(p\) cannot vanish everywhere, so
every local factor is positive. For any fixed system of residue
classes the Chinese remainder theorem reduces the count to one
progression in each interval. In an interval of length \(W\)
the count for modulus \(m\) is between \(W/m-2\) and \(W/m+1\).
Thus the joint lower bound holds eventually for each fixed
cutoff, and \(p\le H^{1/8}\) gives an upper bound \(8H^5/p^6\)
per triple of residues. In the positive short box \(DJ\ne0\)
and \(|DJ|\le70000H^5\le H^6\) eventually. For each large prime
dividing it there are at most \(3(1+H^3/p)\) choices of \(V\).

The two affine reductions give a five-cycle and a three-cycle by
the supplied Frobenius comparison. The discriminant identity puts
the group in \(A_5\). The subgroup test gives \(A_5\) itself.
With the local specialization data the primes dividing \(n\)
are exactly the ramified primes, and the inertia generator
is a double transposition. Its tame discriminant indices are
\(30\) and \(2\) in the regular and quintic representations,
respectively. For the index formula see B.~Alberts, R.~J.~Lemke
Oliver, J.~Wang and M.~M.~Wood,
\emph{Inductive methods for counting number fields},
\url{https://arxiv.org/abs/2501.18574}.
Taking \(H=(Y/7200)^{1/9}\) gives \(\gg Y^{5/9}\)
distinct squarefree \(n\le Y\) in the chosen class. Injectivity
of \(n\mapsto n^e\) gives \(\gg X^{1/54}\) distinct regular
discriminants and \(\gg X^{5/18}\) distinct quintic discriminants
up to \(X\). These are the conditional conclusions of
\leanref{BeyondBox/WeightedDiagonal/Main}{113}{BeyondBox.WeightedDiagonal.icosahedral_of_geometric_data},
\leanref{BeyondBox/WeightedDiagonal/Main}{92}{BeyondBox.WeightedDiagonal.regular_lower} and
\leanref{BeyondBox/WeightedDiagonal/Main}{100}{BeyondBox.WeightedDiagonal.quintic_lower}.

\subsection*{A prescribed quotient with an alternating kernel}

The denominator estimate uses a signed action over each stabilizer field.

Let \(\pi\colon G\to J\) be a surjection of finite groups with
kernel identified with \(A_5^I\), where \(I\) is finite and nonempty.
Fix a Galois extension \(M/\Q\) with an identification of its group
with \(J\). Write \(q\) for restriction from
\(\Gamma=\operatorname{Gal}(\overline{\Q}/\Q)\) to \(J\).
Put \(m=|G|\) and let \(b\) count the orbits on \(I\) under conjugation.
Write \(N_{G,M}\) for the number of Galois subfields \(E\) of
\(\overline{\Q}\) with absolute discriminant at most \(X\) that admit
a marking \(\theta\colon\operatorname{Gal}(E/\Q)\simeq G\) satisfying
\(\pi\theta\,\mathrm{res}_E=q\). Such fields contain \(M\).
Each is counted once, since isomorphic normal subfields coincide.
The proof uses Hermite finiteness and the closed subgroup correspondence
from Mathlib.

\begin{sourceclaim}
For each orbit let \(o\) be a representative, \(H_o\) its stabilizer
in \(\Gamma\), and \(K_o=\overline{\Q}^{H_o}\).
The weighted boxes of the preceding argument are required for \(K_o\),
with all conjugates of a good output \(R_o\) of size comparable with
\(H^9\). The output is a fixed nonzero multiple of the weighted twisted
branch form. At exceptional places its ideal valuations are fixed.
Elsewhere the sieve orders must equal its actual multiplicities.
At order zero, the reductions of the five roots in a suitable
local chart are distinct. At order one outside the singularity
screen each residue class contains at most two roots, and two
distinct roots have difference of valuation \(1/2\) in the
base normalization. Inertia preserves reduction, and nonzero
inertia-fixed elements have integral valuation. At the two split
tests for an orbit, for \(n=3,5\), all five roots reduce distinctly.
The distinguished reductions lie in the degree \(n\) residue field
extension and are not all rational over the residue field. At every
other coordinate they are all rational over that field.
The Frobenius and inertia elements must correspond, up to conjugacy,
to the chosen absolute places.

These are local conditions on individual quintics. The construction
of the required open sets, including the monodromy calculation for
the quintic over the test residue fields, remains an input. For the
finite-field Chebotarev step with bounded genus see M.~Kosters,
\emph{A short proof of a Chebotarev density theorem for function
fields}, Corollary~1.3, \url{https://arxiv.org/abs/1404.6345}.
The arithmetic comparison uses cyclic tame inertia, the tame different
formula and bounded discriminant exponents at the finitely many
exceptional primes in fixed degree. See J.-P.~Serre, \emph{Local
Fields}, Chapters III and IV, \url{https://doi.org/10.1007/978-1-4757-5673-9}.
The separate Lean inputs are
\leanref{BeyondBox/QuotientLift/IdealData}{55}{BeyondBox.QuotientLift.Places},
\leanref{BeyondBox/QuotientLift/Residues}{33}{BeyondBox.QuotientLift.Places.Residues},
\leanref{BeyondBox/QuotientLift/TwistedBox}{30}{BeyondBox.QuotientLift.Problem.TwistedBox} and
\leanref{BeyondBox/QuotientLift/Ramification}{26}{BeyondBox.QuotientLift.Ramification}.
\end{sourceclaim}

\begin{proposition}
Under the indicated arithmetic and box hypotheses and the truncated
height inequality,
\[
 N_G(X)\ge N_{G,M}(X)\gg
 X^{10/(9m)}(\log X)^{b-1}.
\]
\end{proposition}
\begin{proof}
For each of the five letters \(i\), let \(V_i\) consist of the identity
and the double transpositions fixing \(i\). These are distinct Sylow
two-subgroups, and conjugation permutes them in the natural way.
Sylow conjugacy exhausts the possibilities. Thus an automorphism
\(a\) of \(A_5\) induces a permutation \(\sigma\) of the letters.
Applying \(a\) to \(x V_i x^{-1}=V_{xi}\) gives
\(\sigma(xi)=a(x)\sigma(i)\). Hence \(a\) is conjugation by the
unique \(\sigma\). A surjection \(A_5^I\to A_5\) restricts nontrivially
to some factor. There it is an isomorphism by simplicity, and each
other factor maps into the trivial centre. Apply this observation to
every output of a product automorphism and to its inverse. The factors
are permuted and each change of letters belongs to \(S_5\).

Consequently conjugation by \(g\in G\) gives a permutation
\(i\mapsto\pi(g)i\) and letter maps \(p(g,i)\) satisfying
\[
 p(gh,i)=p(g,\pi(h)i)p(h,i).
\]
Multiplication on the right by any kernel element independently
multiplies these maps by even permutations. Their signs
\(\chi(\pi(g),i)\) descend to \(J\), and every system of the correct
signs over a fixed element of \(J\) comes from a unique \(g\).
At a distinguished coordinate the sign is a character of \(H_o\).
For the trivial character take \(\alpha=1\). Otherwise choose \(s\)
of negative sign and \(a\) fixed by the character kernel with
\(sa\ne a\), using the closed subgroup correspondence. Then
\(\alpha=a-sa\) transforms by the character, lies in \(M\), and has
square in \(K_o\).

Put \(d=\alpha^2\) and \((x,y)=(U/D,V/D^3)\) for a weighted
triple. Write \(F_d\) for the descended branch polynomial with the
factor four clearing the denominators. The weighted branch output
is proportional to \(D^9 F_d(x,y)\). The descended monic quintic
has discriminant
\[
 d\left(\frac{F_d(x,y)}{4d^5}\right)^2.
\]
A nonzero output gives five distinct roots in the chosen algebraic
closure. Number them once. The coefficients are fixed by \(H_o\),
so this group permutes the roots. The action is continuous because
each root lies in a finite extension and the intersection of the five
open fixing subgroups is open. The alternating product of pairwise
differences transforms by the permutation sign. Its square is the
displayed discriminant, hence the sign is the action on \(\alpha\).
The sieve leaves only order zero and the indicated order-one
contacts. Inertia acts trivially when reductions are distinct, and
its square acts trivially for fibres of size at most two. In the
second case inertia moves a root, since otherwise it would fix the
difference of valuation \(1/2\). At a split test, iterating
Frobenius \(n\) times raises each reduction to the power \(p^n\).
Injectivity on the roots proves that the \(n\)-th power is trivial.
The distinguished action itself is nontrivial and thus has order
\(n\), since \(n\) is prime. The other coordinates are fixed.

Choose transporters \(t_i\in\Gamma\) taking \(o\) to \(i\), with
\(t_o=1\), and letter permutations \(c_i\) of signs
\(\chi(q(t_i),o)\), with \(c_o=1\). For the chosen root action
\(\rho_o\) set
\[
 p_s(i)=c_{si}\rho_o(t_{si}^{-1}s t_i)c_i^{-1}.
\]
The intermediate transporters cancel in products. The sign identity
for \(\chi\) gives precisely \(\chi(q(s),i)\). The unique preimages
define a continuous lift, since there are finitely many coordinates
and the kernels contain identity neighbourhoods. Restriction at \(o\)
recovers \(\rho_o\). In the image of \(\ker q\), the subgroup supported
on the distinguished coordinate contains elements of orders three and
five by the split tests. It is all of \(A_5\) by the degree-five
subgroup criterion. Conjugation gives the entire kernel independently
in every factor, so the lift is onto.

For an orbit of degree \(k=[K_o:\Q]\), the weighted value estimate
gives \(\gg H^{5k}\) distinct generators. Generators of the same ideal
differ by an algebraic integer whose conjugates are uniformly bounded.
Only finitely many such integers occur, uniformly in \(H\).
Consequently there are \(\gg H^{5k}\) ideals of norm
\(\asymp H^{9k}\). The marked lift recovers each ideal by restriction
and the local multiplicities. Surjections with a common kernel differ
by an automorphism of \(G\). Thus a field contributes at most
\(|\operatorname{Aut}(G)|\) tuples, uniformly across the scales.

At a good prime the inertia image is cyclic and has trivial projection
to \(J\). Its square is trivial in each coordinate, so when ramified
its order is two and its discriminant exponent is \(m/2\). A nontrivial
coordinate forces the prime to divide the corresponding norm.
Bounding the remaining exponents by fixed constants gives
\[
 |\operatorname{Disc}E|\ll
 \left(\prod_o |\operatorname{N}_{K_o/\Q}R_o|\right)^{m/2}.
\]
Set \(H_o^{[K_o:\Q]}=B_0^{a_o}\) for a sufficiently large fixed
\(B_0>1\), taking disjoint norm intervals at successive scales.
With all \(a_o\) above a fixed threshold and sum \(L\), there are
\(\gg L^{b-1}\) scale choices, each yielding \(\gg B_0^{5L}\)
tuples. Choosing \(B_0^L\) within a bounded factor below a sufficiently
small multiple of \(X^{2/(9m)}\) proves the assertion.
\end{proof}
\leanref{BeyondBox/QuotientLift/Automorphisms}{96}{BeyondBox.QuotientLift.Five.conjugate_bijective}
\leanref{BeyondBox/QuotientLift/Extension}{68}{BeyondBox.QuotientLift.Factors.coordinates}
\leanref{BeyondBox/QuotientLift/Coordinates}{85}{BeyondBox.QuotientLift.Coordinates.pullback}
\leanref{BeyondBox/QuotientLift/Problem}{79}{BeyondBox.QuotientLift.Problem.quadratic}
\leanref{BeyondBox/QuotientLift/OrbitDegree}{55}{BeyondBox.QuotientLift.Coordinates.Chart.degree}
\leanref{BeyondBox/Icosahedron/TwistCharacter}{75}{BeyondBox.Icosahedron.twist_character}
\leanref{BeyondBox/QuotientLift/Twisted}{32}{BeyondBox.QuotientLift.SignClass.root_action}
\leanref{BeyondBox/QuotientLift/Residues}{50}{BeyondBox.QuotientLift.Places.Residues.localData}
\leanref{BeyondBox/QuotientLift/Local}{57}{BeyondBox.QuotientLift.Places.LocalData.rootTests}
\leanref{BeyondBox/QuotientLift/Full}{112}{BeyondBox.QuotientLift.Coordinates.Chart.Roots.surjective}
\leanref{BeyondBox/QuotientLift/Assembly}{112}{BeyondBox.QuotientLift.Families.disc_le}
\leanref{BeyondBox/QuotientLift/TwistedBox}{74}{BeyondBox.QuotientLift.Problem.twisted_lower}

\leanref{BeyondBox/QuotientLift/Main}{25}{BeyondBox.QuotientLift.prescribed_sign}

\begin{remark}
For the quotient \(J=G/A\) use
\leanref{BeyondBox/QuotientLift/Problem}{93}{BeyondBox.QuotientLift.Problem.of_normal}. A full specialization
of a regular cover gives the requisite quotient by restriction to
the fixed field of the composite kernel, as in
\leanref{BeyondBox/QuotientLift/Denominator}{29}{BeyondBox.QuotientLift.Problem.of_full}. The existence of the
full point is the external Hilbert irreducibility input.
See F.~Legrand, \emph{Specialization results and ramification
conditions}, Section 3.1.2, \url{https://arxiv.org/abs/1310.2189}.
\end{remark}

\subsection{Independent scales and finite groups}

The following counting lemma applies to both the lifting argument and
the direct-product argument. The symbols \(N(X)\) and \(S(X)\) count
unmarked fields and specializations, respectively.

\begin{lemma}
Let \(J\) have size \(b>0\), let \(B>1\), and let \(p,q,C,D,M>0\).
For each \(j\) and each integer \(a\ge a_0\) let \(U_{j,a}\) be a
finite set of size at least \(CB^{pa}\), disjoint for different
\(a\) at fixed \(j\). Suppose the associated tuples give fields
counted by \(N(X)\) whenever \(DB^{q\sum a_j}\le X\), with at most
\(M\) tuples per field across all scales. Then
\[
 N(X)\gg X^{p/q}(\log X)^{b-1}.
\]
\end{lemma}
\begin{proof}
Fix one distinguished coordinate. For a nonnegative integer \(L\),
set all other coordinates to \(a_0+t_j\) with \(0\le t_j\le L\).
Set the distinguished one to \(a_0+bL-\sum t_j\). This gives
\((L+1)^{b-1}\) different scale vectors, each with sum \(b(a_0+L)\).
The corresponding products are disjoint, and each has at least
\(C^b B^{pb(a_0+L)}\) elements. For large \(X\) take the largest
\(L\) with \(DB^{qb(a_0+L)}\le X\). Increasing \(L\) by one would
multiply this cost by the fixed number \(B^{qb}\), so the exponential
factor is \(\gg X^{p/q}\) and \(L+1\gg\log X\). Division by \(M\)
gives the claim. See \leanref{BeyondBox/FieldProducts/Scales}{27}{BeyondBox.FieldProducts.simplex_box},
\leanref{BeyondBox/FieldProducts/Scales}{71}{BeyondBox.FieldProducts.scale_tuples} and
\leanref{BeyondBox/FieldProducts/Dyadic}{75}{BeyondBox.FieldProducts.dyadic_lower}.
\end{proof}

\begin{lemma}
A subgroup \(H\) of a finite group \(G\) meeting every conjugacy
class equals \(G\).
\end{lemma}
\begin{proof}
Choose representatives \(t_z\) for the left cosets \(z\) and
consider \((z,h)\mapsto t_zht_z^{-1}\) on \(G/H\times H\).
The image is the union of the conjugates of \(H\), hence all of \(G\).
The source and target have the same finite cardinality, so the map
is injective. All pairs \((z,1)\) have the same image. Consequently
there is only one coset. See
\leanref{BeyondBox/FieldProducts/ClassTests}{26}{BeyondBox.FieldProducts.full_of_conjugates}.
\end{proof}

\subsection{Direct products}

\begin{proposition}
Suppose \(G=\prod_{i=1}^{l}G_i\) with \(l\ge2\), all factors
nontrivial, and let a regular cover over \(\Q\) have genus \(g\ge2\).
Write \(m=|G|\), \(m_i=|G_i|\), let \(g_i\) be the genus of the
factor cover, and set
\(\delta_i=(g_i-1)/m_i\), \(\delta=(g-1)/m\).
Using the specialization upper bound \(S(X)\ll X^{1/(m+g-1)}\)
and the arithmetic inputs below, one obtains
\[
 \frac{S(X)}{N(X)}\ll(\log X)^{1-l}.
\]
If some \(\delta_i<\delta\), one obtains a power saving.
\end{proposition}
\begin{proof}
The abelian-normal-subgroup case uses Alberts, Corollary 1.7.
Hilbert irreducibility supplies a realization. Every nonidentity
regular index is positive and less than \(m\), so the resulting
lower exponent \(1/a\) with \(0<a<m\) exceeds \(1/(m+g-1)\).
Division gives a power saving, which dominates every fixed
logarithmic saving.

Otherwise every factor is nonsolvable. Indeed the last nontrivial
term of its derived series would give a nontrivial abelian normal
subgroup of the product. Hence \(g_i\ge2\). For genus one, the
translations form an abelian normal subgroup with cyclic quotient
over \(\C\). For genus zero, the classification of finite subgroups
of \(\mathrm{PGL}_2(\C)\) leaves only \(A_5\) in the nonsolvable
case. An element of order five on a rationally defined genus-zero
curve would act on global vector fields with rational trace.
Conjugating over \(\C\) to \(z\mapsto\zeta z\) gives trace
\(t=1+\zeta+\zeta^{-1}\), where \(\zeta\) is a primitive fifth
root. But \((2t-1)^2=5\), impossible over \(\Q\).
Riemann--Hurwitz gives \(\delta_i\le\delta\).

Choose a full specialization and, by Chebotarev, a good unramified
prime for each conjugacy class in its Galois group. Hensel lifting
of the finite \'{e}tale fibres preserves the local tests on small
neighbourhoods. Each factor parameter may vary independently there.
The joint image meets every class of \(G\), so is full by the
preceding lemma. Clearing the finitely many congruences, one can
use primitive pairs in a fixed residue class \((a,b)\bmod M\)
with no prime of \(M\) dividing both residues.

Here is an explicit estimate for these pairs. Take \(0\le a,b<M\)
and write the coordinates as \(ML+a+Mi\) and \(ML+b+Mj\) with
\(0\le i,j<L\). A common prime divisor \(p\) is coprime to \(M\)
and at most \(2ML\). Each interval of \(p\) consecutive slots has
at most one offending slot in each coordinate, so \(p\) removes
at most
\[
 (L/p+1)^2\le (5/4)L^2/p^2+5
\]
pairs. Since \(\sum_{r\ge2}r^{-2}\le 1/4+\sum_{r\ge3}1/(r(r-1))
=3/4\), at most \((15/16)L^2+10ML\) pairs are lost.
Thus at least \(L^2/32\) survive for \(L\ge320M\). The boxes at
\(L=2^r\) are disjoint, and primitive positive pairs specify
distinct rational parameters. Fixed moduli only change constants.

An unmarked compositum of degree \(m\) has boundedly many subfields.
For each factor field there are boundedly many group identifications.
Each identification specifies a twist on which a matching fibre
has a rational point. With a right deck action the descent action
is \(x\mapsto s(x)\rho(s)^{-1}\). Uniformity for curves of genus
\(g_i\ge2\), from Caporaso--Harris--Mazur using the weak Lang
consequence of (V), bounds the rational points on each twist.
Hence a compositum arises from boundedly many tuples across
all boxes.

With the tensor-order bound and the individual cover height
estimates, full image gives
\[
 |\operatorname{Disc} E|
 \le \prod_i|\operatorname{Disc} E_i|^{m/m_i}
 \ll \prod_i(2^{a_i})^{2m(1+\delta_i)}.
\]
Every exponent here is at most \(Q=2(m+g-1)\). Apply the counting
lemma with \(p=2\), \(q=Q\) to obtain
\(N(X)\gg X^{1/(m+g-1)}(\log X)^{l-1}\). At a strict coordinate
vary only that one while the others stay at their first scale.
The exponent becomes \(1/(m(1+\delta_i))>1/(m+g-1)\).

The Lean arguments include the two elementary group and trace
obstructions, the primitive-pair estimate, the class test, the
multiplicity count and the exponent comparison. See
\leanref{BeyondBox/FieldProducts/Primitive}{135}{BeyondBox.FieldProducts.primitiveBox_count},
\leanref{BeyondBox/FieldProducts/Twists}{95}{BeyondBox.FieldProducts.ProductData.count},
\leanref{BeyondBox/FieldProducts/Pencils}{73}{BeyondBox.FieldProducts.Pencils.compositum},
\leanref{BeyondBox/FieldProducts/Deck}{97}{BeyondBox.FieldProducts.Deck.parameters_cover} and
\leanref{BeyondBox/FieldProducts/Product}{123}{BeyondBox.FieldProducts.direct_density}. The geometric and
number-field inputs giving the local test, twist and discriminant
data remain explicit.
\end{proof}

\subsection{A symmetric kernel with permuted factors}

\begin{proposition}
For \(G=S_n^\Omega\rtimes J\), \(n\ge2\), with \(J\) acting on a
nonempty finite set \(\Omega\) and with a fixed \(J\)-extension
\(M/\Q\), put \(m=|G|\). The construction below gives
\(N(X)\gg X^{1/m}\) without (V). The specialization upper estimate
for \(g\ge2\) then yields
\[
 S(X)/N(X)\ll X^{-(g-1)/(m(m+g-1))}.
\]
\end{proposition}
\begin{proof}
On each orbit use a monic degree-\(n\) polynomial over the field
fixed by the stabilizer of a representative. The usual coset formula
\(\rho(t_{si}^{-1}st_i)\) transports roots from \(i\) to \(si\)
and composes by cancellation. Together with the map to \(J\) this
gives the required permutation action. For each orbit and each
conjugacy class of \(S_n\), choose a distinct sufficiently large
rational prime splitting completely in \(M\). At one place over it
impose that class through the squarefree factor degrees of the
residue polynomial. Impose full splitting at the other places and
on the other orbits. There are enough distinct irreducible residue
polynomials in each required degree for large primes. The Chinese
remainder theorem makes these requirements simultaneous.

The image contains a representative of every class supported in
one coordinate per orbit. Apply the class lemma to its intersection
with that factor. Conjugation by lifts of \(J\) transports the full
factor around the orbit. This gives the whole direct power in the
kernel and surjectivity on \(J\) finishes the argument. It uses
neither faithfulness nor transitivity of \(J\) on \(\Omega\).
See \leanref{BeyondBox/FieldProducts/Orbit}{85}{BeyondBox.FieldProducts.full_orbit_tests}.

Fix all but one orbit of size \(k\). For its stabilizer field \(K\),
impose \(|\sigma a_i|\le T^i\) at all embeddings on the coefficients
of \(x^n+\sum_{i=1}^n a_i x^{n-i}\). Each congruence class contains
a translate of a common lattice generated by a modulus times an
integral basis. Integer basis coefficients in
\([0,\lfloor T^i/(2D)\rfloor]\), with a fixed \(D\) dominating
the offset and sum of basis lengths at every embedding, suffice
when \(T\ge2D\) and \(T\ge1\). Thus one has
\(\gg T^{kn(n+1)/2}\) polynomials, each irreducible over \(K\) by
the full image. For any root \(z\) with \(|z|>T\), the monic
equation gives \(|z|^n\le nT|z|^{n-1}\). Hence all roots have
modulus at most \(nT\).

A fixed Galois field \(E\) of degree \(m\) contains boundedly many
possible intermediate root fields \(L\) of degree \(kn\).
In any one \(L\), roots of different polynomials differ by a nonzero
algebraic integer, so the absolute norm of the difference is at least
one. Some real or imaginary coordinate differs by at least \(1/2\).
Using one complex embedding per conjugate pair and both of its
real coordinates, there are \(kn\) real coordinates in all.
Partition the interval \([-nT,nT]\) into half-unit cells by taking
\(\lfloor 2(x+nT)\rfloor\). The multiplicity is at most a constant
times \((4nT+1)^{kn}\). Consequently the number of Galois fields
is \(\gg T^q\) with \(q=kn(n-1)/2\).

The product of the \(kn(n-1)\) ordered root differences over all
embeddings bounds the norm of the polynomial discriminant by
\((2nT)^{2q}\). The tower and order discriminant formulas give
\(|\operatorname{Disc} L|\ll T^{2q}\).
Outside the primes ramifying in \(M\), the fixed auxiliary fields
and their conjugates, and the primes dividing \(m\), tame inertia
acts through the varying blocks. This action on the \(kn\)
embeddings is faithful. For its generator \(\tau\), let \(I\)
be the sum of the lengths minus one over nontrivial cycles.
Then
\[
 m(1-1/\operatorname{ord}\tau)\le (m/2) I.
\]
Indeed \(I=0\) gives the identity and \(I=1\) forces exactly one
cycle of length two. For \(I\ge2\) the right side is at least \(m\).
Multiply the resulting inequalities for tame discriminant exponents,
absorbing the fixed primes by local finiteness in bounded degree.
This yields \(|\operatorname{Disc} E|\ll T^{mq}\).
The choice \(T=(X/D')^{1/(mq)}\) for a suitable \(D'>0\)
gives the claimed exponent.

The proof uses \leanref{BeyondBox/FieldProducts/Induce}{68}{BeyondBox.FieldProducts.Chart.induce},
\leanref{BeyondBox/FieldProducts/EmbeddingBox}{106}{BeyondBox.FieldProducts.embedded_difference},
\leanref{BeyondBox/FieldProducts/OrbitCosts}{122}{BeyondBox.FieldProducts.OrbitData.lower} and
\leanref{BeyondBox/FieldProducts/Symmetric}{168}{BeyondBox.FieldProducts.wreath_lower}.
The local splitting tests and their realization by congruence classes,
the field and root interpretations of the polynomial actions, and
the discriminant inputs are recorded in
\leanref{BeyondBox/FieldProducts/Symmetric}{60}{BeyondBox.FieldProducts.OrbitModel.Arithmetic}.
\end{proof}

\subsection{Many everywhere unramified extensions}

\begin{lemma}
Let \(\rho_i:\Gamma\to A\) be finitely many surjections with
pairwise distinct kernels, where \(A\) is nonabelian simple.
For any map \(\chi:\Gamma\to B\) of groups with \(B\) abelian,
the map \((\rho_i)_i\) takes \(\ker\chi\) onto \(\prod_i A\).
\end{lemma}
\begin{proof}
Distinct kernels are different maximal proper normal subgroups.
Thus for \(j\ne i\), \(\rho_i(\ker\rho_j)\) is nontrivial and
normal in \(A\), hence all of \(A\). Also the commutator subgroup
of \(\Gamma\) lies in \(\ker\chi\) and maps onto \(A\) by
perfectness. If two normal subgroups \(P,Q\) both map onto \(A\),
then their commutator subgroup lies in \(P\cap Q\) and maps onto
\([A,A]=A\). Iteration provides elements in \(\ker\chi\) with
arbitrary \(i\)-th component and all others trivial. Taking
products proves the assertion. See
\leanref{BeyondBox/FieldProducts/Independent}{86}{BeyondBox.FieldProducts.independent_over_abelian} and its
specialization \leanref{BeyondBox/FieldProducts/Independent}{116}{BeyondBox.FieldProducts.independent_A5}.
\end{proof}

\begin{proposition}
Suppose a set of good odd squarefree integers \(n>1\) has
\(\gg Y^\beta\) elements up to \(Y\), with \(\beta>0\).
For each such \(n\) suppose there is a totally real \(A_5\)-Galois
field over \(\Q\) ramified precisely at primes dividing \(n\), with
all nontrivial inertia groups of order two. For each sign,
\(0<c<\beta\) and \(r<\beta-c\), at least \(X^r\) quadratic fields
of that sign and absolute discriminant at most \(X\) admit
\(c\log X/\log\log X\) or more independent everywhere unramified
\(A_5\)-extensions, for all sufficiently large \(X\).
\end{proposition}
\begin{proof}
Set \(h=\lceil c\log X/\log\log X\rceil\).
Choose \(h\) distinct good integers in a set \(U\) and write
\(P=\prod_{u\in U}u\). For a variable good \(n\), take
\(N=\prod_{p\mid Pn}p\) and \(k=\Q(\sqrt{\pm N})\).
The variable \(n\) may repeat a fixed choice, since all \(h\)
required extensions already come from \(U\). Their different
ramification supports distinguish the kernels, so the preceding
lemma gives independence over \(k\). At a prime ramifying in an
individual field of \(U\), the prime is odd and divides \(N\).
The quadratic field ramifies there. Indeed its discriminant
\(D\) equals the signed radicand or four times it. Write its ring
of integers as \(\Z[w]\), with \(w^2=a+bw\) and \(b^2+4a=D\).
Two images \(u,v\) of \(w\) satisfy
\((u-v)(u+v-b)=0\). If they differ, then \((u-v)^2=D\).
Thus all automorphisms act trivially on the residue field at a
prime dividing \(D\). See
\leanref{BeyondBox/FieldProducts/Signed}{50}{BeyondBox.FieldProducts.quad_discr} and
\leanref{BeyondBox/FieldProducts/QuadraticInertia}{50}{BeyondBox.FieldProducts.quadratic_inertia}.
The joint inertia image of the pair is cyclic by tameness and both
projections have exponent two. A
generator projects nontrivially to the quadratic group, so each
power in that kernel has even exponent and trivial other projection.
At all other primes the other projection is already trivial.
Total reality handles infinity. See
\leanref{BeyondBox/FieldProducts/Independent}{153}{BeyondBox.FieldProducts.tame_pair}.

The quadratic discriminant is at most \(4Pn\) in absolute value.
Knowing \(N\) specifies the prime divisors of \(n\) outside those
of \(P\). The remaining subset of primes of \(P\) recovers \(n\),
which is squarefree. Take real numbers
\(c<d<e<\beta\) with \(r<\beta-e\).
The supply at \(Y=(\log X)^{1/\beta}\) gives \(\gg\log X\)
choices, enough to select \(h\), and
\[
 \log P\le (h/\beta)\log\log X\le (d/\beta)\log X
\]
eventually. Let \(v=(\beta-e)/\beta\) and use \(n\le X^v\).
Then \(4PX^v\le X\) for large \(X\). The number of subsets of
the prime divisors of \(P\) is \(O_\eta(P^\eta)\) for any
\(\eta>0\), since \(2\le p^\eta\) for all sufficiently large
primes and the small primes cost a fixed factor.
Choosing \(\eta<\beta-e-r\) gives the claimed lower bound.

Apply this argument with \(\beta=55/94\) allowing arbitrarily
small losses. For fixed \(r<\beta-c\), first choose \(\beta'\)
strictly between \(\max(c,r+c)\) and \(\beta\), then apply the
argument with the supply at \(\beta'\). The correspondence for the
actual relative compositum is proved in
\leanref{BeyondBox/FieldProducts/Joint}{78}{BeyondBox.FieldProducts.relative_group}. All places above a
given prime are handled by conjugation in
\leanref{BeyondBox/FieldProducts/Everywhere}{27}{BeyondBox.FieldProducts.everywhere_of_inertia}.
The count uses actual signed field discriminants as isomorphism
invariants. The lower bound for the controlled-square parameters is
the hypothesis of
\leanref{BeyondBox/FieldProducts/Combined}{81}{BeyondBox.FieldProducts.LocalTheory.independent_combined}.
The standard restriction, conjugacy and tame cyclicity inputs
are explicit in \leanref{BeyondBox/FieldProducts/LocalTheory}{25}{BeyondBox.FieldProducts.LocalTheory}.
\end{proof}

\paragraph{References for the arithmetic inputs.}
The abelian-normal-subgroup estimate is Corollary~1.7 of
B.~Alberts, \href{https://arxiv.org/abs/1907.06289}{Statistics of
the first Galois cohomology group, a refinement of Malle's conjecture}.
The uniformity input is Theorem~1.1 of L.~Caporaso, J.~Harris
and B.~Mazur, \href{https://doi.org/10.1090/S0894-0347-97-00195-1}
{Uniformity of rational points}, with their
\href{https://arxiv.org/abs/2012.14461}{corrections}.
For the group classification see A.~Beauville,
\href{https://arxiv.org/abs/0909.3942}{Finite subgroups of
\(\mathrm{PGL}_2(K)\)}.
For Hilbert irreducibility see J.-P.~Serre,
\href{https://indico.math.cnrs.fr/event/11410/attachments/4760/7351/SerreTopicsGaloisTheory.pdf}
{Topics in Galois Theory}, Chapter~3.
For Chebotarev see J.~S.~Milne,
\href{https://www.math.ucsd.edu/~csorense/teaching/math204B_W19/Milne_ANT.pdf}
{Algebraic Number Theory}, version~3.07, Theorem~8.31.
The tensor-order and tame permutation-index formulas are reviewed in
J.~Wang, \href{https://arxiv.org/abs/1705.00044}
{Malle's conjecture for \(S_n\times A\) for \(n=3,4,5\)}, Section~2.

\section{Prescribing a square to reduce discriminants}
In the Hashimoto--Tsunogai quintic family
\begin{align*}
 f_{u,v}(x)={}&x^5+ux^4-(6u+10)x^3+vx^2\\
 &+(-u^2+12u+25-3v)x+u^3+24u^2+27u-24+9v
\end{align*}
write $\fdisc_x f=F(u,v)^2$ with leading $v$-term $-27v^3$ in $F$.
Take $(u,v)=(U/D,V/D^3)$ and $R=D^9F(u,v)$, with $D,U,V$ on
scales $H,H,H^3$. Work near $(D/H,U/H,V/H^3)=(1,0,2)$, where
the roots are real. The fixed local tests at two and three give
elements of orders five and three in a subgroup of $A_5$, forcing
the full group. At good primes the construction avoids singular
contacts and imposes
\[
              -R=nq^2,\qquad (n,q)=1,\qquad n,q\ \text{squarefree}.
\]
A simple branch value corresponds to two simple critical points.
An odd contact gives a double transposition, while the prescribed
depth two at $p\mid q$ gives trivial inertia. The denominator primes
are separately checked in the local model. Thus the splitting field
$E$ and quintic subfield $L$ have
$|\fdisc E|=n^{30}$ and $|\fdisc L|=n^2$.

For a numerical check, the example $(D,U,V)=(7,19,-13193)$ has
$-R=11^2 n$ with $n=31\cdot2585830103$. Multiplying a root by seven
gives an integral generator with polynomial discriminant
$(7\cdot11^2 n)^2$. The integral basis in \src{Square_Divisors}
has trace determinant $n^2$. Thus the prime eleven contributes to
the index of the order generated by this element and disappears from
the field discriminant.

The squarefree construction of \src{Icosahedral_Fields} gives
$\gg Y^{5/9}$ distinct $1<n\le Y$ for either class $1,3\bmod4$.
The refinement in \src{Square_Divisors} prescribes $q\asymp H^\kappa$.
There are about $H^\kappa$ choices up to logarithmic losses, each
costing a fraction $H^{-2\kappa}$ of the $H^5$ triples. If repetitions
are bounded, this gives exponent $b=(5-\kappa)/(9-2\kappa)$ for $n$.
\begin{center}
\begin{tabular}{@{}cccl@{}}
\toprule
$\kappa$ & $b$ & $b/30$ & Meaning\\
\midrule
$0$ & $5/9$ & $1/54$ & Squarefree construction\\
$3/2$ & $7/12$ & $7/360$ & Complete periods in $V$\\
$25/16$ & $55/94$ & $11/564$ & Analytic limit from below\\
$2$ & $3/5$ & $1/50$ & Repetition argument alone\\
$4$ & $1$ & $1/30$ & Open Malle target\\
\bottomrule
\end{tabular}
\end{center}

\subsection*{The two independent limits}
Once $q^2>H^3$, counting full periods in $V$ loses the main term.
The draft factors $q$ into three primes. Two arithmetic differencing
steps and a two-dimensional stationary phase estimate give a saving
of $1/8$ up to arbitrarily small losses in the short coordinates.
They need $2\kappa-3<1/8$, hence $\kappa<25/16$. Three auxiliary
congruences control unwanted large square factors within this sparse
set. A squarefree sieve in the original full box alone would not
give the required relative error.

For repetition consider $X_0=\PP(1,1,3)$ and the curve $\mathcal D$
cut out by $R$. Off the vertex and singular boundary points the draft
exhibits two weighted tangent vectors of component weights $(3,3,5)$
whose determinant with the Euler vector is $-1944R$ in its transformed
coordinates. At a smooth boundary point the logarithmic tangent basis
is $z\partial_z,\partial_y$ for boundary equation $z=0$. Its ordinary
determinant removes the simple zero, giving
$\Omega^1_{X_0}(\log\mathcal D)\simeq\mathcal O(2)^{\oplus2}$
on that open.

On a resolved support of dimension $e\ge s$ in $X_0^s$, wedge $e$
independent pullbacks. Their log canonical height is at least
$2e\log H-O(1)$ away from a proper subset. This uses local avoidance
of the omitted locus to bound the height of any poles there.
For tuples with common $n$, (V) charges at most
\[
           \log n+\sum_{i=1}^s\log q_i+O(1)
                    \le (9+s\kappa)\log H+O(1).
\]
Choose $(2-\kappa)s>10$. Descending on the exceptional subvarieties
leaves a fixed union of dimension less than $s$. Projecting separately
to the $u$ and $v$ coordinates gives two proper closed subsets of
affine $s$-space. Grid interpolation bounds the number of possible
values of each coordinate, hence the number of triples since
$D>0$ and $(D,U)=1$. This explains the second threshold $\kappa<2$.

\subsection*{Consequences and next tests}
The resulting proposed lower bounds under (V) are
$X^{11/564-\eps}$ for $N_{A_5}(X)$ and $X^{55/188-\eps}$ for
distinct totally real quintic discriminants with this closure group,
up to positive constant factors. For each sign there are
$\gg_\eps X^{55/94-\eps}$ quadratic fields admitting an everywhere
unramified $A_5$-extension with group $A_5\times C_2$ over $\Q$.
Indeed take $k=\Q(\sqrt n)$ for $n\equiv1\bmod4$ or
$\Q(\sqrt{-n})$ for $n\equiv3\bmod4$. Simplicity gives disjointness.
At common ramified primes tame inertia in the compositum is cyclic
inside $C_2\times C_2$, hence has order two and maps isomorphically
to the quadratic inertia. Total reality handles infinity.

\begin{corollary}[Combining the two constructions]
Let $\beta=55/94$. Assume (V) and the stated controlled-square lower
bound. For each sign and each fixed $0<c<\beta$ there are at least
$X^{\beta-c-o(1)}$ quadratic fields of that sign and absolute
discriminant at most $X$ with at least $c\log X/\log\log X$
independent everywhere unramified $A_5$-extensions.
\end{corollary}
\begin{proof}
Apply the independence argument of \src{Icosahedral_Fields}, which
uses $5/9$ there, with the improved supply of $n$. Distinct
$A_5$-Galois fields are jointly linearly disjoint since a simple
nonabelian quotient of a direct product of copies of $A_5$ factors
through one copy. Put $h=\lceil c\log X/\log\log X\rceil$ and choose
$h-1$ fields with $n_i\le h^{1/\beta+o(1)}$ by inverting the lower
bound. Write $P=\frad(\prod_i n_i)$, so $P\le X^{c/\beta+o(1)}$.
Vary one more field with $n\le X/(4P)$, avoiding the previous choices.
Take $k=\Q(\sqrt{\pm\frad(Pn)})$. The product group has no quadratic
quotient, and the same cyclic inertia argument gives an unramified
extension with group $A_5^h$ over $k$. Each $k$ allows at most
$2^{\#\{p:p\mid P\}}=X^{o(1)}$ choices of squarefree $n$, since only
the primes of $P$ can vary. This yields the claimed exponent.
\end{proof}

The next theoretical gains have distinct tests. For larger groups
one needs families with controllable inertia and enough independent
local choices to exceed the specialization exponent. For new points
one needs uniform counts on the linear systems occurring in Abel
fibres. For the icosahedral lower bound the concrete target at
$\kappa=4$ is $H^{1+o(1)}$ triples producing nearly as many distinct
$n$ of size $H$. Even ideal cancellation in the present Fourier
calculation would leave the term $\sum_i\log q_i$ too large. A useful
first test for a new comparison would be a subpower bound on average
repetition past $\kappa=2$, allowing exceptional large fibres. The
stronger rational icosahedral count does not by itself transfer to
the prescribed-sign families over stabilizer fields.

\subsection*{Local conditions and repeated remainders in the quintic family}

The quintic and the branch square are those of Hashimoto and Tsunogai,
\href{https://www.kurims.kyoto-u.ac.jp/~kyodo/kokyuroku/contents/pdf/1324-21.pdf}
{RIMS K\^oky\^uroku 1324 (2003), Theorem 4, p.~214}.
Write $u=U/D$, $v=V/D^3$ and $R=D^9F(u,v)$. Unless otherwise indicated
the theorem names below belong to \href{https://github.com/pissedmf/box-congruences-and-reciprocal-moments/tree/b843a3fbdd6b892d894d463fef1b7af3d9ab2db4/box-congruences-and-moments/lean/BeyondBox/SquareAlgebra}{\src{BeyondBox.SquareAlgebra}}.

\paragraph{The real box and the local charts.}
At the normalized centre $(1,0,2)$ the quintic alternates signs at
$-4,-2,0,1,2,3$ and the negative branch value is $7096$.
Continuity and five applications of the intermediate value theorem give
one product box with five distinct real roots and
$7000H^9<-R<7200H^9$.
The five roots exhaust the complex roots after any embedding.
See \leanref{BeyondBox/SquareAlgebra/Box}{87}{good_box} and \leanref{BeyondBox/SquareAlgebra/Reality}{61}{splitting_totallyReal}.

The reduction at two is $g_2+1$ where $g_2=X^5+X^4+X^2+X$.
Every nonzero polynomial of degree at most two over $\F_2$ divides
$g_2^2$ by inspection of its three coefficients.
A common divisor with $g_2+1$ divides
$(g_2+1)(1-g_2)+g_2^2=1$. This proves irreducibility in degree five.
At three the factors are $X-1,X+1,X^3+X^2-1$, and the last has
no root. These tests are \leanref{BeyondBox/SquareAlgebra/Local}{32}{small_pattern}.

If $p\mid D$ then $R=-V^2(4U^3+27V)$ in the residue field.
The two integral charts reduce to $Y^2(Y^3+UY^2+V)$ and
$V(X^2-3X+9)+U^3$.
In both cases the relevant factor and its derivative have a
polynomial combination equal to $V(4U^3+27V)$.
Thus the cubic gives three simple nonzero roots and the quadratic gives
two simple roots over the algebraic closure when $R$ is a unit.
For $p\mid R$ the condition $p\nmid DJ$ gives a unit $V$-derivative.
The cubic in $V$ has at most three roots, and the first-order expansion
in the square-zero ideal $p\Z/p^2\Z$ gives a unique lift of each simple
root. In $-R=nq^2$ with coprime squarefree $n,q$, the exact depths are
one for $p\mid n$ and two for $p\mid q$.
See \leanref{BeyondBox/SquareAlgebra/Denominator}{84}{denominator_simple}, \leanref{BeyondBox/SquareAlgebra/Lift}{31}{roots_card_eq} and \leanref{BeyondBox/SquareAlgebra/Local}{67}{local_case}.
These are the residue data for the separate inertia calculation.

\paragraph{A free logarithmic frame.}
Set $t=2U+15D$, $w=V+90D^3$, $d=D$, and write $C$ for eight
times the branch polynomial in these coordinates. For the two explicit
columns in the centered coordinates, direct polynomial multiplication gives
\[
 L_1\times L_2=-27\nabla C,\qquad
 (d,t,3w)\cdot\nabla C=9C .
\]
Both columns annihilate $C$, and the Euler determinant is
$-243C=-1944R$. On $d=1$ project a column $(a,b,c)$ to
$(b-ta,c-3wa,-9a)$. The third entry records the logarithmic
derivative of the equation. The cross product of the two projected
columns is $243(C_t,C_w,-C)$. On $t=1$ the corresponding product
is $-243(C_d,C_w,-C)$.

Whenever the normal row has a right inverse and $243$ is a unit,
Cramer's rule gives a basis of its kernel over the local ring.
This argument also applies on the smooth boundary, where a partial
derivative is a unit. On the overlap put $z=1/t$. The coordinate change
is $(t,w)\mapsto(z,z^3w)$, the logarithmic derivative changes by
$-9\,dt/t$, and each column acquires the factor $z^2$ after applying
this change. The dual frame therefore has weight two.
The algebraic statements are \leanref{BeyondBox/SquareAlgebra/Charts}{48}{log_frame_D}, \leanref{BeyondBox/SquareAlgebra/Charts}{54}{log_frame_T},
\leanref{BeyondBox/SquareAlgebra/Charts}{75}{on_overlap}.
At good primes, primitivity excludes the vertex, and the unit
$V$-derivative excludes a singular branch point
(\leanref{BeyondBox/SquareAlgebra/Regular}{96}{regular_mod}).

\paragraph{Repetition conditional on the height inputs.}
Fix $\kappa<2$, $C_0>0$ and an integer $s$ with $(2-\kappa)s>10$.
Consider tuples of $s$ points with one common $n$ and
$q_i\le C_0H^\kappa$. On a prime component with dominant projection
to any $s$ of the $2s$ affine coordinates, those coordinates are
algebraically independent. The derivations from
\leanref{BeyondBox/Jacobian/Partial}{35}{BeyondBox.Jacobian.partials} give independent differentials.
Away from the branch the dual frame spans the raw differentials.
Consequently it has an independent spanning subfamily of size $e\ge s$.
See \leanref{BeyondBox/SquareAlgebra/Differentials}{107}{selected_log_forms}.

The determinant of this family is nonzero on some $e$ derivations.
Under a monomial boundary pullback the logarithmic derivative of the
equation is regular, by the product rule. Decomposing the resulting
tangent vectors in the two frames proves regularity of the determinant
after multiplying the prescribed weight-two factors.
The statements are \leanref{BeyondBox/SquareAlgebra/Pullback}{41}{Tangent.monomial}, \leanref{BeyondBox/SquareAlgebra/LocalForms}{38}{integral_forms} and
\leanref{BeyondBox/SquareAlgebra/Wedge}{64}{top_wedge_of_independent}. The arithmetic height for a primitive
point is one third the log sup norm of
$(D^3,D^2U,DU^2,U^3,V)$. The lower branch bound excludes a fixed
neighbourhood of the origin in normalized coordinates and gives a lower
bound $\log H-O(1)$ for this height.

The geometric input in \leanref{BeyondBox/SquareAlgebra/Atlas}{35}{Atlas} supplies a metrized realization of
the section on a positive tensor power and the local comparisons for
a fixed resolution. The section estimate
\leanref{BoxMoments/Sections/Metric}{39}{BoxMoments.Sections.Realization.lower} uses the product formula.
The finite pole terms vanish at good reductions and the remaining
terms are bounded by the local comparisons. These give the lower
bound $2e\log H-O(1)$ on a dense open.
For a finite set $P$ of primes meeting the branch values,
\[
 \prod_{p\in P}p\mid n\prod_i q_i,\qquad
 \sum_{p\in P}\log p\le (9+s\kappa)\log H+
        \log 7200+s\log C_0 .
\]
Thus the common remainder is charged once. Choosing the reciprocal
integer error in the truncated height inequality small enough costs
at most $\tfrac12\log H+O(1)$, contradicting the strict slope for
large $H$. The resolution, metric realization, local comparisons and
truncated inequality remain inputs. The proof also accepts their
combined form \leanref{BeyondBox/SquareAlgebra/Model}{83}{Models}.

To descend, a nonprime ideal containing $ab$ and containing neither
factor splits into the two strict cuts by $a$ and $b$.
On a prime component with a dominant projection, the excluded open
gives a strict cut by its equation. On a nondominant component use
an existing projected relation. Noetherian induction multiplies these
relations while retaining a uniform threshold. Applying this to all
coordinate projections yields a fixed support of transcendence degree
less than $s$, since any transcendence basis chosen from the coordinates
cannot contain $s$ members. In particular the projections to $u$ alone
and $v$ alone satisfy fixed nonzero equations on the whole Cartesian
power. Grid interpolation bounds each coordinate set by its equation's
total degree. A reduced fraction with positive denominator determines
$(D,U)$, and $v$ determines $V$. This proves the conditional bound
\leanref{BeyondBox/SquareAlgebra/Multiplicity}{23}{uniform_repetitions}.

\paragraph{The order of index 847.}
For $(D,U,V)=(7,19,-13193)$ put $n=31\cdot2585830103$.
The scaled quintic for $y=7x$ is
\[
 g(y)=y^5+19y^4-1288y^3-13193y^2+397593y-1681925 .
\]
Its mod-two irreducibility gives degree five. Direct substitution gives
$-R=11^2 n$ and scaling the resultant gives discriminant $(847n)^2$.
Set $a=(y^3-4y^2-y+2)/11$ and
$b=(y^4+40y^3+21y^2+2y)/77$.
Monic integer equations certify integrality of $a$ and
$(y^4-2y^3+2y)/7$, and $b$ is twice the latter minus $3ya$.
The traces of the powers through degree eight are obtained by reducing
products in the power basis. The matrix from $(1,y,y^2,a,b)$ to
the powers is upper triangular with diagonal $(1,1,1,11,77)$.
The displayed lattice thus has discriminant $n^2$.

For maximality take respectively
\[
 X_{31}=y^3+11y^2+6y+8,\qquad
 X_{2585830103}=y^3+155788839y^2+73493298y-727027752 .
\]
Reduction modulo $g$ shows $X_p^2\in p\Z[y]$, but
$p^2\nmid\operatorname{Tr}(X_p^2)$.
For every integer of the field $v$, multiplication by $X_pv$ becomes
square-zero modulo $p$ and hence has trace zero there. If the integral
trace determinant were a unit at $p$, this would force $X_p$ to lie in
$p$ times the ring of integers, contradicting the trace test.
Thus both prime factors of $n$ divide the field discriminant.
The square of the remaining lattice index divides the squarefree
integer $n$, so this lattice is the full ring of integers.
The power order has index $847=7\cdot11^2$ and eleven does not divide
the field discriminant. See \leanref{BeyondBox/SquareAlgebra/TracePrime}{42}{ramified_criterion},
\leanref{BeyondBox/SquareAlgebra/Field}{48}{Example.explicit_basis}, \leanref{BeyondBox/SquareAlgebra/Field}{52}{Example.field_discriminant} and
\leanref{BeyondBox/SquareAlgebra/Index}{76}{Example.eleven}.

\subsection*{The prescribed square in the weighted quintic family}

The short-coordinate saving in the combined paper is $1/8$ up to
arbitrarily small losses. Write $\alpha_1=7/16$, $\alpha_2=3/8$,
$\alpha_3=\kappa-13/16$, and $q=p_1p_2p_3$ with the three primes in
the stated dyadic intervals and congruent to $2\bmod 15$.
For $3/2<\kappa<25/16$, put
\[
 \Delta=25/8-2\kappa,\qquad
 0<\lambda<\min(1/100,\Delta/5),\qquad
 1\le m\le H^\lambda,\quad (m,q)=1 .
\]
In any one residue triple modulo $m$, the desired sum of the product
weight over $q^2\mid R(D,U,V)$ and $(q,DJ)=1$ is
\[
 \frac{H^5}{m^3q^2}\bigl(c_W+O(H^{-\lambda})\bigr).
\]
Here $c_W$ is the product of the three integrals. The argument also
works with $5/4<\kappa<3/2$ and $2\lambda\le3-2\kappa$, omitting the
prime-square cancellation step. The constants below may depend on the
fixed weights.

\paragraph{Translated covers.}
Write $F(u,v)=F_0(u)+F_1(u)v+F_2(u)v^2-27v^3$ for the cubic
$R(1,u,v)$ defined in the preceding branch calculation. Work over an
algebraically closed field $k$ of sufficiently large characteristic.
A rational root of $F$ over $k(u)$ would be a polynomial root by the
constant leading coefficient. Comparing degrees forces degree at most
three. Substituting $a u^3+b u^2+c u+d$ and comparing coefficients
from the top down gives only the candidates
\[
 (a,b,c,d)=(0,2,58,236),\quad (0,-2,-2,4),\quad
 (-4/27,-10/3,-14/3,0).
\]
The first two fail at the coefficient of $u^4$, the last at $u^5$.
These comparisons, including all branches, give
\leanref{BeyondBox/CubicFourier/Irreducible}{33}{BeyondBox.CubicFourier.generic_irreducible}.

For distinct translates $(b_i,c_i)$ in $\F_p^2$, the four slopes of
$A_0 B_0$ lie outside $\F_p$, by quadratic reciprocity for $5$
and the absence of a primitive cube root of unity. Thus
$U=\gamma(D+b_i)-c_i$ is private to its translate. Equal slopes would
otherwise give $\gamma\in\F_p$, and different slopes give at most one
exceptional specialization of $D$ per pair. Exclude also $D+b_i=0$.
For a good fixed $D$, or with $D$ transcendental, take the coefficient
field containing $D$ and the four slopes and work over its rational
function field in $U$. Affine substitution
$u=(U+c_i)/(D+b_i)$ preserves irreducibility. The discriminant is
$2^{12} A_0(u)^5 B_0(u)^3$. Multiplying any nonempty set of
discriminants leaves a private linear factor of odd order. Hence
their square classes are independent.

For clarity, in a common splitting field let $\chi_i$ be the sign of
the permutation on the three roots in slot $i$. The square of their
Vandermonde is the corresponding discriminant divided by $27^4$.
A trivial product of signs would make the corresponding product of
Vandermondes fixed by the Galois group, contradicting independence.
Every prescribed pattern $e_i\in\{1,-1\}$ therefore occurs. Indeed
the average of $\prod_i(\chi_i+e_i)$ equals $\prod_i e_i$ by character
orthogonality. Choose the pattern negative at only one index and cube
the resulting permutation. This gives a transposition at that index
and the identity elsewhere. Conjugation and individual transitivity
now move any chosen root independently. This proves transitivity on
every set of simultaneous choices. Over the simple-root open the
finite \'etale cover is therefore geometrically integral.

\paragraph{Two-dimensional stationary phase.}
Set
\[
 G_p(x;c)={\bf1}_{p\nmid DJ}
      \sum_{R(x,v)=0\bmod p^2} e_{p^2}(cv),\qquad x=(D,U).
\]
Each sum has at most three terms. Four distinct translates with
signs $(+,-,-,+)$ define the phase $\Phi=v_1-v_2-v_3+v_4$ on the
simultaneous cover. To test its Hessian, take $D=T$, $U=Tu$ and lift
the three simple branches at $u=0$ in the variables $T^{-1},u$.
Indeed, rescale $v_i=T^3w_i$ and divide each equation by $T^9$.
At $T^{-1}=0$ the result is $F(u,w_i)=0$, with invertible derivative
in $w_i$ at each root over $u=0$. Formal implicit lifting permits any
choice in each slot. Three equal leading branches and one different
give $\Phi=T^3 f(u)+O(T^2)$ for a signed root difference $f$.
With $\partial_U=T^{-1}\partial_u$ and
$\partial_D=\partial_T-uT^{-1}\partial_u$ the leading Hessian
determinant is $T^2(6ff''-4(f')^2)$.

Here a test at $u=0$ suffices. If the expression vanished for all
three pairwise differences, apply it to two consecutive differences
and their sum. For values $a,b$, first derivatives $c,d$ and second
derivatives $r,s$, eliminating $r,s$ gives $4(bc-ad)^2=0$.
Thus the three first derivatives would be $A x+B$ at the respective
roots $x$ of $F(0,x)$. Then
$F_u+(Ax+B)F_v-3AF$ at $u=0$ is a quadratic vanishing at those
three points. Its coefficients in descending order are
\[
 -6480A-81B+1386,\quad 56800A+12960B+36240,\quad
 -72000A-28400B-109600 .
\]
The combination with multipliers $-34000,-8910,-3969$ gives
$64980000$, a contradiction for sufficiently large $p$.
This is \leanref{BeyondBox/CubicFourier/Orthogonality}{240}{BeyondBox.CubicFourier.hessian_test}.

Consequently the gradient has invertible differential on a nonempty
open. Every curve in any one fibre is contained in the Hessian zero
locus and is an irreducible component of that locus, since the surface
is integral. Each contracted component contributes just one target.
All defining equations have bounded degree after introducing one
inverse for the excluded denominators. Affine B\'ezout bounds the
sum of component degrees uniformly, both for the Hessian locus and
for any fibre. The isolated points are bounded in number. A curve
has $O(p)$ rational points by slicing in any nonconstant coordinate.
Equivalently, every two-coordinate projection of a curve obeys a
polynomial relation of bounded degree, and every one-coordinate
projection of the isolated points does too. Relations over an extension
give relations over $\F_p$ by taking a nonzero coefficient functional.

Over $x_0\bmod p$ vary the lift by $p z$. The simple Hensel roots
change by $p\nabla v_i\cdot z$. In the complete Fourier coefficient
of the product of the four $G_p$'s, orthogonality in $z$ contributes
$p^2$ exactly when $c\nabla\Phi+\ell=0\bmod p$ and zero otherwise.
For unit $c$ the preceding fibre bounds thus give $O(p^2)$ off
$O(1)$ exceptional classes $\ell\bmod p$, and $O(p^3)$ everywhere.
Here \leanref{BeyondBox/CubicFourier/Kernel}{236}{BeyondBox.CubicFourier.rootPacket_realizes} and
\leanref{BeyondBox/CubicFourier/Orthogonality}{162}{BeyondBox.CubicFourier.Packet.fourier} implement the lifting
and orthogonality.

\paragraph{Two arithmetic differencing steps.}
Write $L=H/m$. For a product weight on a box of side $O(L)$, the
one-dimensional discrete Fourier transform at signed representative
$n\bmod p^2$ is $\ll L(1+|n|L/p^2)^{-2}$. Indeed the sum of absolute
second differences is $O(L^{-1})$, and Fourier transformation multiplies
a first difference by $e_{p^2}(n)-1$. For $p\le L\le p^2$ the sum of
the one-dimensional bounds is $O(p^2)$ and that in a fixed residue
class modulo $p$ is $O(L)$. Affine substitution with unit multiplier
permutes the classes and introduces unit phases. Hence after inversion
and division by $L^2$ the fourfold sum is
\[
 \ll \frac{p^2 p^4+p^3 L^2}{p^4 L^2}
 = \frac{p^2}{L^2}+\frac1p.
\]
The product weights used here include all products of a bounded
number of translated copies.

Translate the whole weighted sum by each $b z$, $z\in[0,T)^2\cap\Z^2$,
where $b$ is a period of one bounded factor and $bT\le L$.
Average and apply Cauchy--Schwarz on the enlarged support of
$O(L^2)$ points. For normalized sums the square is bounded by a
constant times the average over the $T^4$ ordered pairs of shifts
of the absolute twofold correlations of the remaining factors and
weights. Apply this with $b=p_1^2,p_2^2$ successively and
$T_i=\lfloor L/p_i^2\rfloor$. The first diagonal costs $T_1^{-2}$.
Off it, the first difference is nonzero modulo $p_3$ since the
shift ranges are shorter than $p_3$. For each second shift at most
three partners make the corners collide. The second difference
must vanish or equal the first up to sign modulo $p_3$.
This costs $O(T_2^{-2})$ at the second stage. Two square roots
and the completed bound therefore give
\[
 T_1^{-1}+T_2^{-1/2}
 +(p_3^2/L^2+1/p_3)^{1/4}\ll H^{-1/8+\lambda}.
\]
This establishes the saving in the combined paper. The arithmetic
step is \leanref{BeyondBox/CubicFourier/Step}{67}{BeyondBox.CubicFourier.step} and both applications are
combined in \leanref{BeyondBox/CubicFourier/Loss}{128}{BeyondBox.CubicFourier.twice}.

\paragraph{Zero mode and final summation.}
Put $r_i=G_{p_i}(\,\cdot\,;0)$, of period $p_i$ by unique lifting.
Telescope
\[
 r_1r_2r_3-1=(r_1-1)+r_1(r_2-1)+r_1r_2(r_3-1).
\]
Use two steps on each term, padding with factors of period one and
taking $T=\lfloor H^{1/16}\rfloor$. At the remaining prime $p$,
for all but $O(1)$ rows $D$, the product of any nonempty subset
of the four distinct root counts sums to $p+O(\sqrt p)$ over
$U\bmod p$. It counts points on the integral cover just proved.
The degree is at most $3^4$, and branch points occur among the at
most sixteen finite intercepts and infinity. For $p>81$ ramification
is tame. Riemann--Hurwitz bounds the genus, and deleting the fibres
over these points costs $O(1)$ points. The Hasse--Weil inequality
now applies. Centering cancels all main terms by inclusion-exclusion.
Periodizing each weight modulo $p$ gives total absolute mass $O(L)$,
supremum $O(L/p)$ and oscillation $O(1)$ by first variation.
One thus obtains a terminal bound
$O(p^{-1/2}+p/L+1/p)$, including the exceptional rows.
All three terms are $O(H^{-1/8})$, so the zero-mode error after
differencing is $O(H^{-1/32})$.

In $V=a_3+m z$ the admissible classes of $z\bmod q^2$ correspond by
CRT to triples of local roots. One-dimensional Poisson summation
contributes $H^3/(m q^2)$ and the Fourier weights
$\widehat W_3(hH^3/(m q^2))$ times a unit phase and the three local
sums with arguments $h$ times fixed local units. The zero term
has normalized main term $c_W$ with additional Riemann error
$O(L^{-1})$. Write $B=H^{2\kappa-3+\lambda}$, $P=H^{3/8}$ and
$\delta=H^{-1/8+\lambda}$. For $|h|=n+1$ the Fourier weight is
\[
 \ll \frac{B^2}{(B+n)(B+n+1)}.
\]
When $B\ge1$ the terms with $|h|<P$ save $\delta$. Use the
bounded local sums for frequencies $|h|\ge P$.
Telescoping the majorant gives $O(B\delta+B^2/P)=O(H^{-\lambda})$.
For $\kappa<3/2$ all nonzero frequencies together are already
$O(B)=O(H^{-\lambda})$. Multiplication by $L^2H^3/(m q^2)$
gives the asserted scale.

\paragraph{Inputs and verification boundary.}
The Lean estimate retains explicit data for the geometric models
of the row curves, the bounded-degree component decomposition of
the gradient fibres, and the regularity and Poisson data of the
individual weights. We treat these requirements in stages below. A finite
Fourier expansion handles the weights directly. The arguments for the
row curves and the gradient fibres specify the geometric theorems used
in each count.

For the affine degree bounds see J.~Heintz, \emph{Definability and
fast quantifier elimination in algebraically closed fields},
Theoretical Computer Science 24 (1983), Theorem~1,
\url{https://www.sciencedirect.com/science/article/pii/0304397583900026}.
For the curve estimate see B.~Poonen, \emph{Rational Points on
Varieties}, Corollary~7.2.1,
\url{https://math.mit.edu/~poonen/papers/Qpoints.pdf}.
For Poisson summation see A.~Sutherland, MIT 18.785 Lecture~17
(2017), Theorem~17.8,
\url{https://math.mit.edu/classes/18.785/2017fa/LectureNotes17.pdf}.

\paragraph{Concrete weights for the short-coordinate saving.}
Take $0<r\le1$ and $w_r(x)=\max(0,1-|x|/r)$.
The product of $w_r$ at $D/H-1,U/H,V/H^3-2$ has support inside the
prescribed box and takes values in $[0,1]$. On a progression each
factor becomes $w_B(n-A)$ with arbitrary real $A$ and $B=rL$,
where $L=H/m$ or $H^3/m$. For $L\ge1$ the integer interval
$[\lfloor A-3L\rfloor,\lceil A+L\rceil)$ has at most $6L$ terms
and contains the support after both shifts of length at most $L$
towards the left.

Put $g(x)=\max(0,x)$. Then
\[
 B w_B(x)=g(x+B)+g(x-B)-2g(x).
\]
Replacing $g$ by $g^2/2$ and dividing by $B$ gives a primitive.
Its unit increment differs from $w_B$ by at most $2/B$ since
$0\le g(x+1)^2-g(x)^2-2g(x)\le1$. Telescoping gives normalized
mean $r+O(12/(rL))$. Each mean is bounded by six, so the error
in the threefold product is at most $516m/(rH)$.

The first differences have supremum at most $4/(rL)$.
Each second difference of a translate of $g$ lies between zero
and one and is supported on at most two consecutive integers.
Thus the sum of absolute second differences is at most $8/(rL)$.
For bounded factors of modulus at most one suppose the first
difference supremum and second difference sum over any $24L$
sites are at most $D/L$. The discrete product rule gives the
same bounds for their product with constant $2D+48D^2$.
The mixed term costs at most $2(24L)(D/L)^2$. Two iterations
cover the translated correlations. The finite vertical inversion
and the short-variable period estimates now supply all the
weight data in \leanref{BeyondBox/CubicWeights/Main}{21}{BeyondBox.CubicWeights.boxes}. Its remaining
hypothesis concerns the geometric models of the cubic covers.

\paragraph{The row model in the zero-frequency term.}
For $p>81$ and $p\equiv2\bmod15$, discard the at most
$16+16^2$ exceptional rows furnished by the translated-line argument.
For any subset $S$ of the four slots in a remaining row $D$, put
$d_i=D+b_i$. Since $d_i\ne0$, the substitution $v\mapsto v/d_i^3$
identifies local root choices with roots of
$F((U+c_i)/d_i,Y)$. Their branch intercepts form a set $E$ of at most
sixteen elements, all outside $\F_p$. Off $E$ the cubic discriminants
are nonzero. The simultaneous transitivity result applies to the
generic fibres of these very equations.

The standard completion theorem used here follows by taking the
finite \'etale product of the simple-root covers off $E$.
Over the geometric generic point transitivity means the finite
\'etale algebra is a field. Hence the cover is geometrically
integral, and passing to the nonsingular projective model preserves
the open fibres. See the Stacks Project, Lemma 58.2.2,
\url{https://stacks.math.columbia.edu/tag/04JI}, and Theorem 53.2.6,
\url{https://stacks.math.columbia.edu/tag/0BXX}.

The degree is $n=3^{|S|}\le81<p$. In the tame Riemann--Hurwitz
formula each geometric branch value contributes $n$ minus its fibre
cardinality, so $2g+2n\le 2+17n$. See the Stacks Project,
Section 53.12, \url{https://stacks.math.columbia.edu/tag/0C1B}.
Only the fibre over infinity can contribute deleted rational points.
It has at most $n$ of them. The finite fibres count exactly the
products of local root counts, including multiplicity one for each
choice. The Hasse--Weil inequality for the projective model gives
the required input to the centered estimate. See B.~Poonen,
\emph{Rational Points on Varieties}, Corollary 7.2.1,
\url{https://math.mit.edu/~poonen/papers/Qpoints.pdf}.
The common bound $1377$ for genus, deleted points and exceptional
rows is recorded in \leanref{BeyondBox/CubicRows/Main}{21}{BeyondBox.CubicRows.rows}.

\subsection*{The differential of the four translated gradients}

\begin{lemma}
Over an algebraically closed field in which $64980000$ is nonzero,
any four translates of the weighted cubic admit a simultaneous point
on the simple-root open at which the signed sum of their gradients
has invertible differential.
\end{lemma}

\begin{proof}
For a root $v$ of $R(d,u,v)$ the gradient has coordinates
$g_i=-R_i/R_v$, for $i=d,u$. Its differential has entries
\[
 H_{ij}=-\frac{R_{ij}+R_{iv}g_j+R_{jv}g_i+R_{vv}g_i g_j}{R_v}.
\]
The calculation in \leanref{BeyondBox/CubicHessian/Dual}{104}{BeyondBox.CubicHessian.tangent_sheet}
evaluates both the equation and the gradient over the dual numbers.

Work on the line $(D,U)=(1/t,0)$ and rescale each translate to
$(1+t b_{i,1},t b_{i,2})$. The Hessian has weight one.
At $t=0$ all four cubics coincide and have three distinct roots.
For each root $x$, the entries $H_{dd},H_{du}$ equal $6x,2g_u$.
By \leanref{BeyondBox/CubicFourier/Orthogonality}{240}{BeyondBox.CubicFourier.hessian_test}, some pair of roots
$x,y$ gives a nonsingular difference of Hessians. Use the four roots
$(x,y,y,y)$ with signs $(+,-,-,+)$. Clearing the four nonzero
derivative denominators and multiplying by the product of the four
$dJ$ factors gives a polynomial $P$ nonzero at this point.

If $P$ vanished on all simultaneous sheets at $t\ne0$, the
Nullstellensatz would put $(tP)^N$ in the ideal of their equations
for some $N$. Lift each chosen root modulo $t^{N+1}$ by successive
linear corrections using its unit derivative. Substitution now forces
$t^{N+1}\mid t^N P^N$, impossible since $P$ has nonzero constant term.
Rescaling back proves \leanref{BeyondBox/CubicHessian/Main}{56}{BeyondBox.CubicHessian.exists_regular_sheet}.
The separate geometric argument uses irreducibility to pass from this
point to the generic point.
\end{proof}

\subsection{Three auxiliary congruences for the prescribed square}

The sieve must remove exceptions on the scale of
$H^{5-\kappa}/(\log H)^3$ after summing the prescribed moduli.
An unrestricted $o(H^5)$ error alone would allow a term as large as
$H^{5-\kappa}$ for $\kappa>0$. Its ratio to the required scale is $(\log H)^3$. See \leanref{BeyondBox/SquareTail/Scale}{105}{BeyondBox.SquareTail.full_box_not_enough}.

\begin{proposition}
Fix $0<\kappa<2$, $\delta,\sigma>0$ and $C\geq1$.
Take a finite family of pairs $(q,x)$, with $x=(D,U,V)$ integral,
\[
 |D|,|U|\leq CH,\qquad |V|\leq CH^3,\qquad
 0<|DR|\leq CH^{10},\qquad C^{-1}H^\kappa\leq q\leq CH^\kappa .
\]
Suppose $q$ is a product of three distinct primes at least $H^\sigma$,
$q^2\mid R$ and $(q,DJ)=1$. Require on every pair a prime $p>H^\delta$
satisfying one of the tests
\[
 p\mid q,\ p^3\mid R \qquad\text{or}\qquad
 p\nmid q,\ (p^2\mid R\ \text{or}\ p^2\mid D)
\]
or dividing both $R,DJ$ or both $D,U$.
Assume the truncated height inequality and the fixed resolution and
height data described below on a domain containing the triples.
Set
\[
 \gamma=\max(\kappa,3-\kappa),\qquad
 t=\min\left(1,\frac{4-\kappa-\gamma}{30},\frac{\delta}{126}\right).
\]
Then $t>0$ and the number of pairs is at most
$(11/\sigma)^3H^{5-\kappa-t}$ for sufficiently large $H$.
The same estimate applies on either side of the complete-period
threshold $\kappa=3/2$. See \leanref{BeyondBox/SquareTail/Main}{116}{BeyondBox.SquareTail.large_explicit}.
\end{proposition}

\begin{proof}
The arithmetic tests and bounds are recorded in
\leanref{BeyondBox/SquareTail/Conditions}{44}{BeyondBox.SquareTail.Conditions}.
We may first erase the choice of $q$.
Indeed $|DR|\leq H^{11}$ once $H\geq C$, so at most $11/\sigma$
prime factors of $DR$ can be at least $H^\sigma$.
For fixed $D,U,q$, the simple-root calculation gives at most three
classes in $V$ modulo the square of each prime in $q$.
The three residues determine the class modulo $q^2$ by coprimality.
The integer quotient on division of $V$ by $q^2$ has absolute value
at most $\lceil C^3 H^{\gamma-\kappa}\rceil$ since
$H^3\leq H^{\gamma-\kappa}(H^\kappa)^2$.
Summing over $q$ bounds every long fibre of the projected set by
$27(2C^3+3)CH^\gamma$. In particular $\gamma=\kappa$ when
$\kappa\geq3/2$ and $\gamma=3-\kappa$ below that point.
See \leanref{BeyondBox/SquareTail/Fibres}{99}{BeyondBox.SquareTail.fixed_fibre} and
\leanref{BeyondBox/SquareTail/Multiplicity}{59}{BeyondBox.SquareTail.restore}.

\paragraph{Local loss.}
The geometric data use the compactification $\PP(1,1,3,1)$ with
boundary $ZDR=0$. To see the class, in the chart $D\ne0$ write
$z=Z/D$, $u=U/D$, $v=V/D^3$. The affine volume form in the original
coordinates has order $-6$ at $z=0$.
The three boundary degrees sum to $11$, giving logarithmic degree $5$.
Resolve the boundary and principalize the ideals of $(R,DJ)$ and
$(D,U)$, preserving the smooth open needed at the prescribed primes
and the limiting archimedean box. In the quintic application the domain
keeps $D/H$ and $|R|/H^9$ bounded away from zero and imposes
$D,R$ units at the finitely many excluded primes of the first
resolution. Thus the hyperplane height on the integral chart is
$\log H+O(1)$. The cubic discriminant in $V$ is generically nonzero,
and the leading coefficient is constant and nonzero. Hence $DR$
is reduced over $\Q$, and $(R,DJ)$ has no divisorial part.
At a good prime dividing $DR$, let $l_E$ be the contacts of the lift,
$m_E$ the orders of $DR$ and $A_E$ one plus the Jacobian orders.
The input records $\operatorname{ord}_p(DR)=\sum_E m_E l_E$ and
the signed correction $\sum_E(A_E-m_E)l_E\log p$ to the height.
The data require $A_E\geq1$, with $m_E=1$ and zero order of the
product of the two centre ideals when $A_E=1$.

Put $w_p=\sum_E A_E l_E$. If some divisor with $A_E\geq2$
is met then $w_p\geq2$. Otherwise $w_p=\operatorname{ord}_p(DR)$.
In particular a square costs at least one unit beyond the truncated
count. Positive order of the product of centre ideals forces a
contact with $A_E\geq2$ by principalization.
At a prime dividing $q$ the resolution preserves the smooth chart,
so $w_p\geq\operatorname{ord}_p R$. The only possible extra test
there is cubic divisibility. Thus even if the witnessing prime $p_0$
divides $q$, we have
\[
 w_p\geq 1+\mathbf1_{p\mid q}+\mathbf1_{p=p_0}\qquad(p\mid DR).
\]
This is \leanref{BeyondBox/SquareTail/Local}{123}{BeyondBox.SquareTail.local_weight}. Summing with
$\log p$ and using the factorization of $|DR|$ and squarefreeness
of $q$ gives
\[
 \sum_{p\mid DR}\log p-5\log H-
 \sum_{p\mid DR}(w_p-\operatorname{ord}_p(DR))\log p
 \leq(5-\kappa-\delta)\log H+2\log C .
\]
See \leanref{BeyondBox/SquareTail/Local}{189}{BeyondBox.SquareTail.allowance}.

\paragraph{The fixed product.}
Use $s=r+2$ copies and principalize the three ideals of equality
of an individual coordinate across all slots. Keep the reduced
inverse boundary. The relative logarithmic divisor is effective
over the boundary by the logarithmic determinant calculation of
the Box Congruences library. In the interior suppose an equality
ideal has order $a>0$. Choose $r+1$ independent differences among
the local coordinates. Write each as $t_0^{m_i}u_i$ at the divisor
with parameter $t_0$, unit $u_i$ and $m_i\geq a$.
Extract these factors from the Jacobian rows. The remaining matrix
has regular part plus a matrix of rank at most one divided by $t_0$,
since the polar terms are multiples of $\mathrm{d}t_0/t_0$.
Consequently the Jacobian order is at least
$\sum_i m_i-1\geq(r+1)a-1\geq ra$.
See \leanref{BeyondBox/SquareTail/Wedge}{66}{BeyondBox.SquareTail.Wedge.clear_one}
and \leanref{BeyondBox/SquareTail/Wedge}{112}{BeyondBox.SquareTail.Reading.charge}.

The fixed geometric inputs in \leanref{BeyondBox/SquareTail/Compare}{39}{BeyondBox.SquareTail.Model}
give a presentation of a smooth projective pair, a rational inverse
chart on a principal open after any proper closed exclusion, the local
readings just described, and metric comparisons.
In particular each contact of the product outside the finite omissions
comes from a slot. A congruence across slots off the boundary at a
good prime forces contact with a component of positive equality-ideal
order. Effective-divisor heights, adjusted by bounded constants,
dominate their good finite contributions. The logarithmic canonical
height is bounded below by the sum of the corrected slot heights
and the relative height up to a constant. The ample height is
$O_s(\log H)$. These geometric and metric identifications are external
to the formal implication.
The underlying resolution results are Koll\'ar,
\emph{Resolution of singularities, Seattle lecture},
Theorems 26--27, \url{https://arxiv.org/abs/math/0508332},
and Bierstone, Da Silva, Milman and Vera Pacheco,
\emph{Desingularization by blowings-up avoiding simple normal crossings},
Theorem 1.4, \url{https://arxiv.org/abs/1206.5316}.
For local heights see Matsuzawa, \emph{Height functions associated with
closed subschemes}, Theorem 4.33, \url{https://arxiv.org/abs/2008.08153}.

For distinct auxiliary primes $p_1,p_2,p_3$ imposing equality of
$D,U,V$ respectively, the contributions add to at least
$r\sum_i\log p_i$.
Specialize the truncated inequality with rational coefficient small
enough to cost at most $(\delta/4)\log H$.
The resulting fixed nonzero polynomial in $3s$ variables specifies
an open on which
\[
 r\sum_i\log p_i\leq
 (s(5-\kappa-\delta)+\delta/4)\log H+O_s(1).
\]
The specialization and addition of the local contributions appear in
\leanref{BeyondBox/SquareTail/Compare}{94}{BeyondBox.SquareTail.compare_product}. The rational-point
fixed-pair inequality suffices. The wrapper
\leanref{BeyondBox/SquareTail/Main}{159}{BeyondBox.SquareTail.large_upstream} uses the existing reduction
from the bounded-degree version to compatible fixed pairs.

\paragraph{Selecting a tuple.}
The chosen $t$ satisfies $t\leq1$, $30t\leq4-\kappa-\gamma$
and $63t<\delta$.
Write $T=H^t$. Suppose the projected family has at least
$H^{5-\kappa-t}$ leaves. View it as a tree in order $D,U,V$.
For large $H$ its three branching bounds are $X,X,Y$, where
$X=HT$ and $Y=H^\gamma T$.
Bin the last branching counts between successive powers of $T$,
retaining the bin with most leaves. Do this again at the middle
level. The number of bins is bounded independently of $H$ and is
eventually at most $T$. The second selection retains whole last
fibres. For the resulting $A$ leaves and branching caps $a,b,c$,
\[
 H^{5-\kappa-t}\leq AT^2,\qquad
 A\leq abc\leq AT^2,\qquad a,b\leq X,\quad c\leq Y .
\]
The constraint on $30t$ gives
$H^{5-\kappa-t}\geq T^{27}XY$, hence $a,b,c\geq T^{25}$.
This is \leanref{BeyondBox/SquareTail/Regular}{86}{BeyondBox.SquareTail.regularize} followed by
\leanref{BeyondBox/SquareTail/Mass}{22}{BeyondBox.SquareTail.Regular.large_levels}.

At a level of cap $m$, take primes between $m/T^{20}$ and
$16m/T^{20}$. The elementary Chebyshev estimate of the existing
library supplies at least $m/T^{22}$ primes even after removing
the two earlier choices. For any leaf, a nonzero sibling difference
and the boundary value each have at most $T$ such prime divisors
since their absolute logarithms are $O(\log H)$. If $P$ primes
are available, the sibling counts summed over primes are at most
$P+mT$, including the leaf itself.
At least half the primes avoid $DR$ and have sibling count at most
$T^{25}$. Averaging over the currently retained leaves selects a
prime preserving at least half of them. Use the original tree for
all sibling counts. The three selections leave at least $A/8$ leaves.
See \leanref{BeyondBox/SquareTail/Selection}{84}{BeyondBox.SquareTail.select_primes}.

Pigeonhole by the three residues. Some joint cell has size at least
$T^{58}/32768$ by the prime upper bounds and $abc\leq AT^2$.
All its branching counts are at most $W=T^{25}$.
For the fixed polynomial degree $d$, pruning prefixes with at most
$d$ surviving children removes at most $3dW^2$ leaves. Thus a
subtree with more than $d$ children at every level survives.
Peel off the leading coefficients in order $V,U,D$ in each slot,
then specialize in reverse order. A nonzero leading coefficient
allows at most $d$ forbidden choices. This gives a tuple in the
fixed principal open by \leanref{BeyondBox/SquareTail/Tree}{179}{BeyondBox.SquareTail.escape}.
The prime lower bounds give
$\sum_i\log p_i\geq (5-\kappa-63t)\log H$.
Choosing $r$ large makes
$r(5-\kappa-63t)> (r+2)(5-\kappa-\delta)+\delta/4$,
contradicting the product comparison for large $H$.
Restoring $q$ proves the claimed bound.
\end{proof}

\subsection*{The prescribed square, the final sieve and the field counts}

The following argument concerns the weighted quintic construction in
the section on prescribing a square. It uses the two geometric
comparisons and the uniform congruence count developed separately.
All parameters of a comparison, including its exceptional set, are
chosen independently of the height.

\begin{proposition}
Fix $a\in\{1,3\}$. Assume the rational-point truncated inequality
on the fixed pairs, the presentations of the repetition and
large-exception comparisons, and the analytic models for the
uniform progression counts. Use the prime number theorem in the
fixed progression $2\bmod 15$. Then for each $\eps>0$ the sieve
produces $\gg_\eps Y^{55/94-\eps}$ distinct squarefree $1<n\le Y$,
$n\equiv a\bmod 4$, with the prescribed local conditions.
\end{proposition}

\begin{proof}
Choose $3/2<\kappa<25/16$. Write $q=p_1p_2p_3$, with distinct primes
congruent to $2\bmod 15$ in the three intervals
\[
   [H^{\alpha_i},2H^{\alpha_i}],\qquad
   (\alpha_1,\alpha_2,\alpha_3)=(7/16,3/8,\kappa-13/16).
\]
Eventually $p_2<p_1<p_3$, so the product determines the ordered
triple. Subtracting the prime-count estimates at the endpoints
gives at least $H^\kappa/(64^3(\log H)^3)$ products for large $H$.
Each lies in $[H^\kappa,8H^\kappa]$ and every prime divisor is at
least $H^{3/8}$. See \leanref{BeyondBox/SquareSieve/Primes}{205}{BeyondBox.SquareSieve.PNT15.products}.

Take a fixed product neighborhood of $(1,0,2)$ in the rescaled
coordinates. It can be chosen so that all five roots are real,
$D>0$ and $7000 H^9\le -R\le 7200 H^9$. For each $q$ keep the
points with $q^2\mid R$ and $(DJ,q)=1$. Give them weights in $[0,1]$.
Write $m$ for a modulus coprime to $q$. The uniform estimate
puts the weight of every class modulo $m$ between one half and
twice $cH^5/(q^2m^3)$ for all $m\le H^\lambda$, with $c,\lambda>0$
fixed. Choose $0<\delta<\min(\lambda/3,3/16)$.

One explicit residue triple suffices for the fixed conditions.
Take $P\ge200$ large enough to include any additional fixed primes,
$M=P!$, and
\[
   (D,U,V)\equiv(s,s,s^3\,102913^{P!})\pmod M,\qquad
   s=-1\ \text{if }a=1,\quad s=1\ \text{if }a=3.
\]
For $p\le P$ prime the power is $1$ modulo $p$ unless $p\mid102913$,
in which case it is $0$. As $F(1,1)=102913$ and $F(1,0)=33472$
are coprime, both $D$ and $R$ are units at these primes.
The congruences give $U\equiv D$ and $V\equiv D^3\bmod 12$.
They force $-R\equiv a\bmod4$.

For $P<\ell\le H^\delta$ prime one has $\ell\nmid q$.
Among triples modulo $\ell^2$, the conditions $\ell^2\mid D$
and $\ell\mid(D,U)$ cost at most $\ell^4$ each.
Modulo $\ell$, $DJ=0$ has at most $5\ell$ pairs, by the two
quadratic factors of $J$. There are at most three roots in $V$
for each pair. These singular exceptions have at most
$15\ell^4$ lifts. Off that locus each fixed $(D,U)$ modulo
$\ell^2$ has at most three roots in $V$ modulo $\ell^2$ by
simple lifting. Thus the union has at most $20\ell^4$ classes.
Use $24\ell^4$ as an upper bound and write $B=cH^5/(q^2 M^3)$.
Each forbidden class paired with the fixed residue gives at most
one class modulo $M\ell^2\le H^\lambda$ by the Chinese remainder
theorem. The remaining weight is at least
\[
 B\left(\frac12-48\sum_{P<\ell\le H^\delta}\frac1{\ell^2}\right)
 \ \ge\ B\left(\frac12-\frac{48}{200}\right)\ \ge\ B/4.
\]
Here $1/j^2\le1/(j-1)-1/j$ telescopes even over the larger
set of all integers $j>P$. This proves a uniform positive
lower bound directly. See \leanref{BeyondBox/SquareSieve/Sieve}{130}{BeyondBox.SquareSieve.sift}
and \leanref{BeyondBox/SquareSieve/Retained}{22}{BeyondBox.SquareSieve.retained_mass}.

Summing over $q$ gives $\gg H^{5-\kappa}/(\log H)^3$ quadruples.
The product comparison applied to this set gives a total cost
$O(H^{5-\kappa-\eta})$ for some $\eta>0$ at larger primes,
including primes of $q$ where the extra test excludes $p^3\mid R$.
The hypotheses are checked in
\leanref{BeyondBox/SquareSieve/Tail}{68}{BeyondBox.SquareSieve.largeBad_conditions}.
The survivors have $-R=nq^2$, $n$ squarefree and $(n,q)=1$.
Since $q$ is odd, $n\equiv a\bmod4$. Uniqueness of the squarefree
decomposition makes the projection to triples injective.
The repetition bound applies to each fibre over $n$ even with
$q$ varying, so there are still $\gg H^{5-\kappa}/(\log H)^3$
distinct values. They lie in
\[
  \frac{7000}{64} H^{9-2\kappa}\ \le n\le\
       7200 H^{9-2\kappa}.
\]
See \leanref{BeyondBox/SquareSieve/Supply}{82}{BeyondBox.SquareSieve.Setup.distinct}.

Choose $\kappa=25/16-\min(1/32,\eps)$ and
$H=(Y/7200)^{1/(9-2\kappa)}$.
Then $(9-2\kappa)(55/94-\eps)<5-\kappa$, so the positive
power margin absorbs $(\log H)^3$. The same proof using
$\kappa=3/2-\min(1/16,\eps)$ and the complete-period estimate
gives exponent $7/12-\eps$ for $n$.
\end{proof}

\begin{proposition}
With the preceding hypotheses and the local field inputs specified
below the lower exponents, with an arbitrarily small loss, are
$11/564$ for $A_5$-Galois extensions of $\Q$, $55/188$ for distinct
totally real quintic discriminants with that closure group, and
$55/94$ for quadratic bases of each sign admitting an everywhere
unramified $A_5$-extension with absolute group $A_5\times C_2$.
\end{proposition}

\begin{proof}
Work in a fixed algebraic closure of $\Q$. Label the five roots
of the quintic. The discriminant identity and the alternating
product of the differences show that their action is even.
The kernel is open because the five roots generate a finite
extension. Every complex embedding sends each root to one of
the five real roots.

Write $E$ for the fixed field of the kernel. The polynomial
$g(y)=D^5 f_{u,v}(y/D)$ is monic integral and splits over
the ring of integers of $E$. Reducing there at a prime over
$p=2,3$ shows that $f_{u,v}$ splits in the residue field since
$D$ is a unit. The irreducible quintic modulo two and the
irreducible cubic factor modulo three have degrees dividing
the respective residue degrees. Both divide $[E:\Q]$ by the
Galois prime decomposition formula. Hence the image contains
elements of orders five and three and is all of $A_5$.

Fix a prolongation of each rational prime and write $\pi$ for
the reduction map on its valuation ring. Inertia acts trivially
on simple roots modulo the maximal ideal by uniqueness.
If $p\nmid DR$, separability applies directly. If $p\mid D$,
a scaled root $y$ with $\pi y\ne0$ reduces to a simple root of
$Y^3+UY^2+V$. For $\pi y=0$ one has $D\mid y$ in the valuation
ring. Indeed, otherwise $D=yz$ with $\pi z=0$ by comparability
of divisibility. Substituting and dividing by $y^2$ would give
$\pi V=0$, contrary to the denominator conditions. Thus $y=Dx$
and $x$ reduces to a simple root of $VQ(X)+U^3$ with
$Q(X)=X^2-3X+9$. This also fixes the scaled root.

Suppose $p^j\Vert R$, $p\nmid DJ$ and $p>5$. Write $R=t^2 e$
with $e$ a unit. For even $j$ use $t=p^{j/2}$, and for odd $j$
use $t=p^{(j-1)/2}\sqrt p$. The normalized collision identities
show that fixing $t$ fixes all roots. Conversely, negating $t$
moves each root reducing to a critical point. Such a root exists
because the reduced quintic splits and its resultant with its
derivative vanishes. The standard ramification input for
$\Q_p(\sqrt p)$ supplies an inertia element negating $\sqrt p$.
The inertia image therefore has order two exactly at the primes
of $n$, and its nonidentity element is a double transposition.
This calculation uses \leanref{BeyondBox/SquareSieve/Contact}{86}{BeyondBox.SquareSieve.Labels.contact}.

A point stabilizer has index five and trivial normal core.
Its fixed field $L$ thus has normal closure $E$. The tame
discriminant formula gives $|\operatorname{Disc} E|=n^{30}$
and $|\operatorname{Disc} L|=n^2$, using the two permutation
indices. In the regular action the index of $\sigma$ equals
$60-60/\operatorname{ord}(\sigma)$, with minimum nonzero value
$30$.

The quadratic fundamental discriminant is $n$ for $a=1$ and
$-n$ for $a=3$. Simplicity gives the full direct product over
$\Q$. At each ramified prime the compositum inertia is cyclic
by tameness, with both projections of order two. The kernel
of the projection to the quadratic factor is trivial. At
infinity total reality of $E$ gives the same vanishing.
The field formulation checks all conjugates of the chosen
inertia subgroups. Hermite finiteness makes the bounded
discriminant sets finite, and normality ensures that two
isomorphic normal subfields of the algebraic closure coincide.
The exact powers of $n$ give injections of the parameter
sets into the respective counting sets, yielding the three
asserted lower bounds by change of variable.
\end{proof}

\begin{remark}
The strict Fourier requirement $2\kappa-3<1/8$ gives
$\kappa<25/16$. At $8/5$ it would take a saving beyond $1/5$,
and the formal regular exponent would be $17/870$.
The independent repetition constraint $(2-\kappa)s>10$
already fails for fixed $s>0$ once $\kappa\ge2-10/s$.
The row $\kappa=4$ predicts size $H$ for both the count and
the remainders. It is an open target. See
\leanref{BeyondBox/SquareSieve/Ratio}{41}{BeyondBox.SquareSieve.ratio_table} and
\leanref{BeyondBox/SquareSieve/Family}{92}{BeyondBox.SquareSieve.target_values}.
\end{remark}

\paragraph{Inputs and references.}
The fixed-pair inequality, geometric chart presentations and analytic
models remain explicit hypotheses. For the progression count see
I. Soprunov, \emph{A short proof of the prime number theorem for
arithmetic progressions}, Theorem 2.1,
\url{https://academic.csuohio.edu/soprunov-ivan/wp-content/uploads/sites/93/2023/02/primes.pdf}.
For total ramification of Eisenstein extensions see
A. Sutherland, \emph{18.785 Number Theory I}, Lecture 11,
\url{https://math.mit.edu/classes/18.785/2021fa/LectureNotes11.pdf}.
For tame inertia and the discriminant-index rule see
J. Wang, \emph{Malle's conjecture for $S_n\times A$ for $n=3,4,5$},
Section 2, \url{https://arxiv.org/abs/1705.00044}.
For the quadratic discriminants and ramification criterion see
B. Conrad and A. Landesman, \emph{Math 154 Algebraic Number Theory},
\url{https://virtualmath1.stanford.edu/~conrad/154Page/handouts/undergraduate-number-theory.pdf}.
For the conjectural benchmark see G. Malle,
\emph{On the distribution of Galois groups},
J. Number Theory 92 (2002), 315--329,
\url{https://www.sciencedirect.com/science/article/pii/S0022314X01927131}.

\subsection*{The same weights in the Fourier calculation and the sieve}

\begin{lemma}
Let $\rho>0$ be the radius supplied by the real-root calculation and
$r=\min(\rho,1)$. Under the finite-field hypotheses on the translated
rows and gradient fibres, the uniform congruence estimate for the
prescribed-square sieve holds with main coefficient $r^3$ throughout
$3/2<\kappa<25/16$.
\end{lemma}

\begin{proof}
Use $T(t)=\max(0,1-|t|/r)$ and
\[
 W_H(D,U,V)=T(D/H-1)T(U/H)T(V/H^3-2).
\]
Every factor belongs to $[0,1]$, so clipping the weight leaves it
unchanged. A nonzero term belongs to the certified open box, even
when $r=\rho$. On this support the remaining tests are exactly
$q^2\mid R$ and $\gcd(q,|DJ|)=1$, since a common prime divisor
of $q$ and $|DJ|$ is precisely an excluded prime.
Thus the finite rectangular sums in the Fourier calculation count
exactly the weighted samples in each sieve class.

For clarity, the vertical Fourier expansion here is finite. Put
$N=q^2$, $L=H^3/m$ and let $u(z)$ be the sum of the vertical
progression weights $g(y)$ for $y\equiv z\bmod N$. Write
$e_N(t)=\exp(2\pi i t/N)$. Orthogonality gives
\[
 \frac{N}{L}u(z)=\sum_{k\bmod N} b_k e_N(zk),\qquad
 b_k=\frac1L\sum_{t\bmod N}u(t)e_N(-tk).
\]
Choose one signed representative of each nonzero residue with
absolute value $j\le N/2$, resolving the possible midpoint once.
Set all unused coefficients to zero. For the second backward
difference $\Delta^2$, the weight bounds give $\sum |u|\le ML$
and $L\sum|\Delta^2 u|\le M$. Hence
$|b_k|\le M$ and $|b_k|(jL/N)^2\le M$, since
$|e_N(-k)-1|\ge j/N$. Thus $|b_k|(1+jL/N)^2\le4M$.
The signed partial sums stabilize once their length reaches $N$,
and the constant coefficient equals $\sum_y g(y)/L$.
This proves the exact vertical input in
\leanref{BeyondBox/SquareAssembly/Spectrum}{57}{BeyondBox.SquareAssembly.Spectrum.line}.

Choose $0<\ell<\min(1/100,(25/8-2\kappa)/5)$.
The rectangular estimates for these three tents now give the
uniform estimate for every $m\le H^\ell$ coprime to $q$, with the
same $r$ and $r^3$ for every height and class. For $5/4<\kappa<3/2$
one may instead take $0<\ell<1/100$ with $2\ell\le3-2\kappa$
and use the period estimate, omitting the gradient-fibre input.
See \leanref{BeyondBox/SquareAssembly/Main}{32}{BeyondBox.SquareAssembly.estimate} and
\leanref{BeyondBox/SquareAssembly/Main}{45}{BeyondBox.SquareAssembly.bounds}.
\end{proof}

The remaining finite-field assumptions supply the bounded-genus row
counts with the Hasse--Weil bound and the bounded-degree projection
relations for the gradient fibres in the square range. The height
presentations and the local field hypotheses of the sieve are
unchanged.

\subsection*{The exceptional gradients of four translated roots}

\begin{lemma}
For $p>64980000$ prime with $p\equiv2\bmod15$, take four distinct
translations modulo $p$. On their simultaneous simple-root cover
let $(A,B)$ be the gradient of $v_0-v_1-v_2+v_3$.
There is an absolute constant $D$ such that every fibre has
$O(p)$ rational points, and all but at most $6D^2$ fibres have
$O(1)$ rational points. This uses the classical inputs specified
in \leanref{BeyondBox/CubicSurface/Standard}{81}{BeyondBox.CubicSurface.Standard}.
\end{lemma}

\begin{proof}
Work first over an algebraic closure. With $d,u$ independent,
write $d_i=d+b_i$, $u_i=u+c_i$. The change
$v_i=d_i^3w_i$ identifies the generic equations with
$F(u_i/d_i,w_i)=0$. Over the rational function field in $d$,
the branch intercepts $\gamma d_i-c_i$ are pairwise distinct
by the private-line calculation. Thus the simultaneous generic
root tuples form one Galois orbit, by the translated cover
theorem. On the open where each $d_i J(d_i,u_i)$ is nonzero,
the equations are finite \'etale. The orbit criterion gives
irreducibility there and hence on the graph of $(A,B)$.

Each gradient summand is $(-R_d/R_v,-R_u/R_v)$.
The nonzero Hessian calculation gives a point where the two
tangent vectors obtained by varying $d,u$ separately have
independent images under $(A,B)$. The dual-number calculation
checks both tangent equations and both images.
By the Jacobian criterion this map is dominant. The relevant
classical facts are the normal-base finite \'etale criterion
and the local \'etale criterion in the Stacks Project,
\url{https://stacks.math.columbia.edu/tag/0BQJ} and
\url{https://stacks.math.columbia.edu/tag/02GU}.

We use bounded-degree equations on projections of the graph
to any three coordinates. To see why this general input is
uniform, consider $m$ cubics with polynomial coefficients of
bounded degree and invertible scalar leading coefficients, and
two sums of rational functions of bounded degree on their sheets.
Clear a common denominator to power $t$ in all monomials of
degree at most $t$ in the three chosen coordinates. The resulting
polynomials have degree $O(t)$. Reducing by the cubics leaves
at most $3^m$ root monomials, with coefficients in two base
variables still of degree $O(t)$. Their total dimension is
$O(t^2)$, while there are $\binom{t+3}{3}$ input monomials.
For sufficiently large fixed $t$ this gives a relation over
the ground field. Let $D$ bound the degrees, uniformly over
the translations.

For each pair $x_i,x_j$ of the six source coordinates take a
nonzero relation in $A,x_i,x_j$, and for each $x_i$ take one in
$A,B,x_i$. In each case minimize the maximum degree of the
coefficients in the target variables. A common factor of positive
degree could be cancelled by irreducibility and dominance,
contradicting minimality. This is
\leanref{BeyondBox/CubicSurface/Primitive}{56}{BeyondBox.CubicSurface.primitive_relation}.
The first relation therefore stays nonzero at every $A=a$,
since otherwise $A-a$ would divide all coefficients.
For the second relation the common zeros of the coefficients
form a set of size at most $D^2$ by plane B\'ezout. Indeed, over
the algebraic closure take one nonzero coefficient and a linear
combination of the others avoiding its finitely many irreducible
factors. See B. Conrad, \emph{Math 145, Bezout's Theorem},
Theorem 2.1,
\url{https://math.stanford.edu/~conrad/145Page/handouts/bezout.pdf}.

The union for all six coordinates has size at most $6D^2$.
The grid bound now applies with a relation on every coordinate
outside the union and on every pair everywhere. Each exceptional
entry may be the entire fibre. Reduction of the lifted roots is
injective on the packet, and the square-zero Taylor identities
identify the packet target with $-c(A,B)$ for $c\ne0$.
This preserves the exceptional count and proves the bounds.
See \leanref{BeyondBox/CubicSurface/Surface}{24}{BeyondBox.CubicSurface.surface_models}.
\end{proof}

Combining these data with the translated row theorem supplies the
two finite-field hypotheses of the weighted count.
\leanref{BeyondBox/CubicSurface/Main}{37}{BeyondBox.CubicSurface.bounds} retains the height presentations,
the truncated inequality and the previously specified number-field
and prime-counting inputs.

\paragraph{From the cubic estimate to independent extensions.}
The corollary can also be stated without a separate hypothesis on the
number of controlled squares. Fix a class $a\in\{1,3\}$ and use the same
inertia choices in the sieve and in the compositum. The estimate
\leanref{BeyondBox/CubicSurface/Main}{30}{CubicSurface.distinct_parameters} gives the required supply at
exponent $55/94$. Its height hypothesis is the restriction to the
presented pairs, obtained by \leanref{BeyondBox/SquareSieve/Resolution}{27}{SquareSieve.rational_of_upstream}.
For either choice of sign, \leanref{BeyondBox/FieldProducts/Combined}{81}{FieldProducts.LocalTheory.independent_combined}
then gives at least $X^r$ distinct quadratic bases for every fixed
$r<55/94-c$ once $X$ is large. Each supports at least
$c\log X/\log\log X$ independent everywhere unramified extensions
with group $A_5$. This is \leanref{BeyondBox/FieldConsequences/Main}{24}{FieldConsequences.many_extensions}.
The additional geometric, progression and local field assumptions of
the two steps are retained.

\endgroup

\chapter{Small points on quadratic twists}
\label{tw:chapter}
\markboth{Small points on twists}{}
The final branch combines two different counting problems. For several independent points the common twist cuts the possible configurations down to curves. For one point the remaining parameter space is already a line. An abundance of square divisors changes the main term.

\section{Two height thresholds}
Fix a separable $f(x)=x^3+Ax+B$ over $\Z$. Set
\[
 E:y^2=f(x),\quad E_d:dy^2=f(x),\quad
 G(a,b)=a^3+Aab^2+Bb^3,\quad Q(a,b)=bG(a,b).
\]
Use rational points and $\widehat h(P)=\tfrac12 h(x(P))+O_E(1)$, with absolute logarithmic projective height. The uniformity in $d$ follows by using the isomorphism to the fixed curve over $\Q(\sqrt d)$ preserving $x$. For $x=a/b$ primitive, $b>0$, the identity $b^4 f(a/b)=Q(a,b)$ says that the signed squarefree part of $Q$ determines the twist, away from its zeros.

For $r\ge2$, $R_r(X,c)$ counts squarefree $0<|d|\le X$ with $r$ rational points independent modulo torsion and of maximum canonical height at most $c\log X$. Its positive version requires $d>0$. The one-point function $N_\alpha(X)$ counts positive squarefree $d\le X$ with some point satisfying $0<\widehat h(P)\le(1/8+\alpha)\log d$. The moving threshold here uses $d$ itself.

\section{Why two points can force a family of curves}
Let $x_i,y_i$ come from independent points. Each pair with the first point gives a rational point on the same surface
\[
                    z_i^2=f(x_1)f(x_i),\qquad z_i=d y_1y_i .
\]
The resolution of the double cover of $\PP^1\times\PP^1$ branched over four vertical and four horizontal fibres is a Kummer K3 surface. The branch crossings are ordinary double points with crepant resolution. The double-cover canonical class is the pullback of $(-2,-2)+(2,2)=0$.

Section 3 of \src{Small_Twists} uses the small-count-on-an-open-set argument of McKinnon, with (V) and the geometric inputs specified there. For each $\xi>0$, outside finitely many curves and points one gets $O(X^\xi)$ relevant pairs, since the heights on the fixed resolution are polynomial in $X$. The first coordinate determines the twist. Thus a pair lying in the open accounts for at most this many twists, regardless of the number of choices for the other points. This is a useful instance where counting objects is easier than counting their presentations.

For the rest, discard components with a constant projection and take fibre products of the retained curves over the first coordinate. Nonconstant projections of projective curves are finite, so the surviving supports are again curves. Normalizations of positive genus contribute polylogarithmically many rational parameters of polynomial height by Mordell--Weil in genus one and Faltings in larger genus. For a rational component with rational parameter $t$, adjoining $w^2=f(x_1(t))$ gives maps
\[
                     (x_1,w),\qquad (x_i,z_i/w)\quad(i\ge2)
\]
to $E$. This double cover is geometrically connected since otherwise a rational curve would map nontrivially to $E$. Removing squares gives a model $H_F:w^2=F$ with $F$ separable binary of degree $2g+2$. Each map is odd under the involution $\iota$. Any integral relation among the induced Jacobian homomorphisms makes the corresponding combination of maps constant, hence 2-torsion by oddness. This contradicts independence at the original specialization.

\subsection{Small twists, exceptional pairs and fixed covers}

Write $f(x)=x^3+Ax+B$ with $A,B\in\Z$ and $4A^3+27B^2\ne0$.
Let $E_d$ be $d y^2=f(x)$, where $d$ is signed squarefree.
We count affine points with $y\ne0$. Fix one square root of each $d$
over $\overline{\Q}$. All independence tests take place in the same
geometric group $E_1(\overline{\Q})$ using $(x,\sqrt d\,y)$.
Independence means that a torsion integral combination has all coefficients
zero. We allow either sign for $d$, with the option to restrict to $d>0$.

\begin{lemma}
For $x=a/b$ in lowest terms, set $H(x)=\max(|a|,|b|)$ and
$Q(a,b)=b(a^3+Aab^2+Bb^3)$. Away from $Q=0$, the only possible $d$ is
the signed squarefree kernel of $Q$, and it occurs. Uniformly in $d$,
\[
  |2\widehat h(P)-\log H(x)|\le D_E,\qquad
  \widehat h(P)\ge
  \frac{\log|d|-\log(1+|A|+|B|)-4D_E}{8}.
\]
Only finitely many twists contain torsion off the branch.
\end{lemma}

\begin{proof}
Since $Q=b^4 f(a/b)$, writing $Q=d m^2$ with $m>0$ gives the
ordinate $m/b^2$. Uniqueness follows by comparing rational squares.
Use the homogeneous doubling formula
\[
 D(a,b)=
 (a^4-2Aa^2b^2-8Bab^3+A^2b^4,\ 4Q(a,b)).
\]
The symmetric addition and subtraction map on two copies of the same
point gives $D(a,b)$ and the vanishing third coordinate. The projective
identity includes doubling to infinity. The symmetric square height
comparison and the degree-two height comparison for that map give
$|h(Dz)-4h(z)|\le C_E$ on rational representatives.
Thus $4^{-n}h(D^nz)$ converges to $2\widehat h(P)$ with error from the
initial value at most $C_E/3$. Combining this with
$|d|\le |Q|\le(1+|A|+|B|)H(x)^4$ gives the asserted floor.
For torsion, the multiples $2^nP$ run through a finite set. Two rational
representatives of the same geometric projective point have equal
height, so the limit vanishes and the floor bounds $|d|$.
See \leanref{BeyondBox/TwistKummer/Heights}{42}{BeyondBox.TwistKummer.occurs_iff},
\leanref{BeyondBox/TwistKummer/Iterates}{57}{BeyondBox.TwistKummer.Geometric.iterate},
\leanref{BeyondBox/TwistKummer/Canonical}{46}{BeyondBox.TwistKummer.Duplication.bounds} and
\leanref{BeyondBox/TwistKummer/Torsion}{80}{BeyondBox.TwistKummer.Geometric.torsion_finite}.
For context see \href{https://arxiv.org/abs/1404.7738}{Le Boudec,
Section 2.2, on heights of quadratic twists}.
\end{proof}

\paragraph{Small radicals.}
Take a degree-$n$ integral binary form $F$ with reduced branch divisor.
On primitive vectors $v$ with $F(v)\ne0$, put
$H(v)=\max(|v_1|,|v_2|)$, $|F(v)|=k(v)m(v)^2$ with $k$ squarefree,
and $W(v)=H(v)^n/\operatorname{rad}(F(v))$.
Assume the fixed line and diagonal models of the radical estimate and
the rational truncated height inequality. The common radical argument
gives $W(v)\ll H(v)^{2+\eps}$ and a bound
$\ll_\eps\exp(b+\eps h)$ for vectors with
\[
 \log H(v)\le h,\qquad
 s(v)=\log\operatorname{rad}(F(v))-(n-2)\log H(v)\le b
 \quad(h,b\ge0).
\]
On $H(v)\le H$, either $W(v)\ge Y$ or $m(v)\ge Y$ implies
$s(v)\le C+\log(1+H^2/Y)$. For the second implication use
$\operatorname{rad}(F(v))\le k(v)m(v)$ and polynomial growth.
This gives $\ll_\eps H^\eps(1+H^2/Y)$ for the whole box, hence also
for the shell with lower endpoint $H$ by using $2H$.
For $k(v)\le X$ the same inequality gives
\[
 s(v)\le \tfrac12\log X-(n/2-2)\log H(v)+O_F(1).
\]
For $n>4$, the pointwise bound first gives a polynomial height cutoff.
With $T=X^{1/n}$ and $H(v)>T^{1+\xi}$ the coefficient of $\log T$
in this last upper bound is $2-(n/2-2)\xi$. Taking the maximum with
zero and choosing the initial loss sufficiently small saves a positive
power of $T$ compared with $T^2$. For $n=4$ use $H(v)\le b_0X^M$
and initial loss $\eps/(M+1)$, giving $O(X^{1/2+\eps})$.
The arithmetic adapters are \leanref{BeyondBox/TwistKummer/Samples}{60}{BeyondBox.TwistKummer.BinaryForm.boxes},
\leanref{BeyondBox/TwistKummer/Samples}{72}{BeyondBox.TwistKummer.BinaryForm.high} and
\leanref{BeyondBox/TwistKummer/Samples}{77}{BeyondBox.TwistKummer.BinaryForm.quartic_count}.

\begin{proposition}
Fix $c>0$ and $r\ge2$. Assume the truncated height inequality and the
geometric and arithmetic data described below. Among $0<|d|\le X$ admitting
$r$ independent points of canonical height at most $c\log X$,
all but $O_\xi(X^\xi)$ distinct twists are supported on finitely many
fixed binary covers for each $\xi>0$. The original cutoff tests remain
in force after specialization. For $r=2$ this exception counts all
ordered pairs. Each contributing cover has genus $g\ge r$ and
independent induced homomorphisms.
\end{proposition}

\begin{proof}
The pair image is $(x_1,x_i,z_i)$ with $z_i=d y_1 y_i$ on
$z_i^2=f(x_1)f(x_i)$. It determines $d$ by the preceding lemma,
then the first sign determines the pair. The full list of images
and that one sign determine the entire tuple.

We use the repulsion argument of
\href{https://arxiv.org/abs/1011.5825}{McKinnon, Theorem 3.1 and
Corollary 4.3}. Here is the deduction with the precise additional
inputs. Take the smooth Kummer model of the double cover of
$(\PP^1)^2$ branched on four fibres of each ruling, including infinity.
Its local crossings $z^2=uv$ resolve crepantly. The double cover
formula gives trivial canonical class, and
$\mathcal O\oplus\mathcal O(-2,-2)$ gives irregularity zero.
See \href{https://arxiv.org/abs/math/0609473}{Kuwata and Shioda
on product Kummer surfaces}. For the explicit packing argument
use half the projective chordal distance on each base coordinate,
taking the maximum. Give distinct sheets over an identical base point
distance one. Denote this separation function by $\delta$.
The pair ideal to principalize is now the pullback of the base
diagonal. Its two graphs contribute either equal points or zero
logarithmic cost.

For a dominating pair stratum other than the two graphs, take a
resolution principalizing this ideal with divisor $D$ and simple
normal crossings support $D_{\rm red}$. A covering family of rational
curves would project nontrivially to at least one K3 factor, since the
resolution is birational onto the stratum. Both projections dominate,
so this would give a covering family there. Consequently the canonical
class is pseudoeffective by
\href{https://arxiv.org/abs/math/0405285}{Boucksom, Demailly,
P\u{a}un and Peternell}. On a dense open the ample perturbation and
Kodaira's lemma give $h_K\ge-\nu h_L-O(1)$ for rational $\nu>0$.
At a good contact prime the canonical section of the reduced divisor
has order at least one. Retaining the real term in the sum of local
heights bounds the finite contact sum, with the bad places absorbed
in a constant. For $m$ at least the largest multiplicity of $D$ the
correction $mD_{\rm red}-D$ is effective. A compact metric ratio
compares its section and the generator norm of the principalized
ideal with the $m$-th power of the reduced section. This gives
\[
 -\log\delta\le \lambda_D+O(1)
  \le m\lambda_{D_{\rm red}}+O(1),\qquad
 \lambda_{D_{\rm red}}\le h_{K+D_{\rm red}}-h_K-N^{(1)}+O(1).
\]
Use the truncated inequality for $K+D_{\rm red}$ and the inverse
height comparison $h_L\le A_0(h(P)+h(Q))+O(1)$, where $h$ is the
maximum of the two base logarithmic heights. For
$0<\nu<\rho/(2mA_0)$ this gives
$-\log\delta(P,Q)\le\rho(h(P)+h(Q))+O(1)$ generically.
On the exceptional components repeat by dimension descent. A deficient
projection deletes a proper locus on one factor. Rational points on a
component with distinct conjugates lie in intersections of smaller
dimension. Finite unions preserve a fixed deleted locus and the
constants can be maximized. This is the deduction in
\leanref{BeyondBox/TwistKummer/Resolution}{53}{BeyondBox.TwistKummer.Resolution.generic_separation}
and \leanref{BeyondBox/TwistKummer/Descent}{90}{BeyondBox.TwistKummer.Strata.separation}. The inverse
height comparison follows from projective polynomials in the six affine
coordinates of the two surface points. In particular $z^2=f(u)f(v)$
bounds $h(z)$ by $4\max(h(u),h(v))+O_E(1)$. See
\leanref{BeyondBox/TwistKummer/Inverse}{76}{BeyondBox.TwistKummer.PairModel.Inverse.bound}.

For each base coordinate $x$, use $(x+1)/2$ on $|x|\le1$,
and $(x^{-1}+1)/2$ otherwise. On each chart the absolute coordinate
difference equals
$|x-y|/(2\max(1,|x|)\max(1,|y|))$. Add the sign of $z$ to the two
chart choices. In these eight charts, if $h\le B$, round both scaled
coordinates down with scale $L=\exp(C+2\rho B)$. No cell contains
two points, so there are at most $8(L+1)^2$ points. This gives an
arbitrarily small exponential rate in $B$, by
\leanref{BeyondBox/TwistKummer/Atlas}{111}{BeyondBox.TwistKummer.Kummer.atlas} and
\leanref{BeyondBox/TwistKummer/Packing}{62}{BeyondBox.TwistKummer.repulsion}. The height bound gives
$B\le2c\log X+O(1)$. A tuple meeting the open in any face therefore
costs $O_\xi(X^\xi)$ twist labels, or ordered pairs in rank two.

The fixed deleted locus decomposes into finitely many constant
coordinate exceptions and curves finite over both coordinates.
One constant coordinate fixes the twist. On each fixed twist the
Mordell--Weil lattice with its positive height pairing gives finitely
many torsion and sign tags, and coordinate bounds polynomial in $B+1$.
Even the tuple count is then polynomial in $B+1$. For the remaining
faces take the fibre product over $x_1$ and normalize components. A
finite set of bad anchor values has finite fibres. On a genus-one
component the pullback of the anchor height is ample and the same
lattice bound applies. Higher genus contributes finitely many points
by \href{https://doi.org/10.1007/BF01388432}{Faltings' finiteness theorem}.
A genus-zero component with a rational point has rational parameter
$t$, with finitely many exceptions. These decompositions, normalizations
and genus alternatives are geometric inputs, independent of the cutoff.

For a rational component write $x_1=p/q$ in lowest terms and
$m=\max(\deg p,\deg q)>0$. Set
$G=q(p^3+Apq^2+Bq^3)$ and $W=p'q-pq'$. Coprimality in characteristic
zero gives $W\ne0$. With $U,V$ the two partial derivatives of the
binary quartic evaluated at $(p,q)$,
\[
 UW=qG'-4q'G,\qquad VW=4p'G-pG'.
\]
Explicit quadratic cofactors express
$48(4A^3+27B^2)r_0^5$ in $(U,V)$ for each $r_0=p,q$.
The identities are verified by polynomial expansion in
\leanref{BeyondBox/TwistKummer/Gradient}{55}{BeyondBox.TwistKummer.Quartic.bezout}. If $L^2\mid G$ then
$L$ divides both $G$ and $G'$, hence both $p^5 W$ and $q^5 W$,
so $L\mid W$. Choosing $r_0$ of degree $m$ also gives
$5m+\deg W<3m+\deg G$. Since $\deg G\le4m$, this precludes
$G$ being a scalar times a square. This accounts for poles as well
as finite zeros.
Write $G=L^2D$ with $D$ squarefree. Clear denominators by multiplying
$D$ by a rational square and compensate in $L/q^2$. Homogenization
to the next even degree $2g+2$, allowing one branch at infinity,
gives a fixed integral form $F$. See
\leanref{BeyondBox/TwistKummer/NoLine}{96}{BeyondBox.TwistKummer.no_line_of_discriminant} and
\leanref{BeyondBox/TwistKummer/Clear}{47}{BeyondBox.TwistKummer.clear_cubic}.

On $w^2=f(x_1(t))$ the maps have ordinates $w$ and $z_i/w$.
Cofinite rational identities give polynomial identities by interpolation.
Squaring verifies the equations and changing $w$ to $-w$ negates both
ordinates. See \leanref{BeyondBox/TwistKummer/Specialization}{70}{BeyondBox.TwistKummer.Presentation.specializes}. At $t=a/b$ the
change of square factor includes $b^{g+1}$. The signed kernel of
$F(a,b)$ and one ordinate determine all others from $z_i$,
giving exactly the simultaneous sign ambiguity.
The \href{https://jmilne.org/math/CourseNotes/AV.pdf}{Jacobian
universal property in Milne's \emph{Abelian Varieties}} supplies
a common geometric Abel--Jacobi map and translations for the extended
morphisms. A zero integral combination of the homomorphisms leaves
a constant sum of translations. Negating the common ordinate negates
that sum, making it two-torsion. Independence at one specialization
therefore excludes every nonzero relation. Faithful pullback of a
fixed invariant differential in characteristic zero maps the rational
homomorphisms additively into $\Q^g$. Clearing denominators now gives
$r\le g$. This proves the needed genus bound directly.
See \leanref{BeyondBox/TwistKummer/Jacobian}{75}{BeyondBox.TwistKummer.Cover.independent_jac},
\leanref{BeyondBox/TwistKummer/Jacobian}{96}{BeyondBox.TwistKummer.Cover.genus_bound} and
\leanref{BeyondBox/TwistKummer/Multiplicity}{39}{BeyondBox.TwistKummer.Cover.card_le_twice}.

The final finite unions and the two support bounds are
\leanref{BeyondBox/TwistKummer/Main}{64}{BeyondBox.TwistKummer.fixed_twists} and
\leanref{BeyondBox/TwistKummer/Main}{71}{BeyondBox.TwistKummer.fixed_pairs}. The formal implications use
\leanref{BeyondBox/TwistKummer/Concrete}{31}{BeyondBox.TwistKummer.Inputs}. Constructing smooth models,
the required effective sections and metrics, the normalized components and
the Jacobian and Mordell--Weil data from the cited geometry remains
external. The radical estimates separately require the line and
blowup presentations.
\end{proof}

\section{The proposed exponent in arbitrary fixed rank}
For such an $H_F$ let $\phi_i:H_F\to E$ be $r$ odd $\Q$-maps with independent induced homomorphisms. Set $m=\max_i\deg\phi_i$. For the positive count require that $F$ have a positive real value. Define the empty maximum to be zero and set
\begin{equation}\label{tw:exp}
        b_r(E,c)=\max_{F,(\phi_i)}
                   \min\left\{\frac1{g+1},\,\frac{4c}{m}\right\}.
\end{equation}
The maximum ranges over models with $g\ge2$. A positive lower bound on this minimum leaves only finitely many integer pairs $(g,m)$, so a positive supremum is attained.
\begin{sourceclaim}[\src{Small_Twists}, Theorem 2]\label{tw:rank}
Under (V), for fixed $r\ge2,c>0$, writing $\beta=b_r(E,c)$, the proposed law is
\[
  R_r(X,c)=aX^\beta+O(X^{\beta-\delta})\quad(\beta>0),
  \qquad R_r(X,c)\ll_\eps X^\eps\quad(\beta=0),
\]
where $a,\delta>0$ in the first case. The sign convention must be fixed in forming both sides.
\end{sourceclaim}
The formula has a simple source. A primitive binary argument of size $H$ gives values of order $H^{2g+2}$ away from directions near real roots. There are order $H^2$ arguments. The descended $x$-map of $\phi_i$ has degree $\deg\phi_i$ on the parameter line by comparing the two degree-two maps. Thus $\widehat h(P_i)=\tfrac12\deg(\phi_i)\log H+O(1)$. The two cutoffs suggest $H\le X^{1/(2g+2)}$ and $H\ll X^{2c/m}$, giving \eqref{tw:exp}.

An asymptotic needs more than these estimates. The small-radical tail of Chapter~\ref{fi:chapter} bounds large square factors and real cusps. The draft uses local height functions on the compact parameter spaces when several degree-$m$ maps bind at once. An $O(1)$ error in a logarithmic height could otherwise change the leading constant. For coincidences of two binary forms of degrees $n,n'\ge6$, the double cover
$z^2=F(v)F'(v')$ has canonical class pulled back from
$(n/2-2,n'/2-2)$ after resolution. It is big. Under (V) the rational points therefore lie in a fixed proper closed set. A residual rational curve whose projection to either parameter line has degree at least two gives $O(P)$ pairs of parameters of height at most $P$, by height functoriality. Degree one on both sides gives a projective change of parameter. Its graph can contribute at leading order only when the square classes match identically. This accounts for the finite stabilizers, with the height tests united over their translates before division.

\begin{proposition}[Two restrictions on the exponent]
In \eqref{tw:exp} one has $g\ge r$, $m\ge2$, and, for $f$ irreducible, $2g+2\ge3r$. In particular
\[
     b_r(E,c)\le\min\{2c,1/(r+1)\},\quad
     b_r(E,c)\le1/\lceil3r/2\rceil\quad(f\text{ irreducible}).
\]
\end{proposition}
\begin{proof}
The independent homomorphisms give an $E^r$ quotient up to isogeny by complete reducibility and $\operatorname{End}_{\Q}(E)=\Z$. Dimension gives the first assertion, and degree one would give an isomorphism to a genus-one curve. When $f$ is irreducible choose a Galois element acting as a three-cycle on the cubic roots. Its characteristic polynomial on the Jacobian's 2-torsion contains $(T^2+T+1)^r$ by reducing the characteristic polynomial on the 2-adic Tate module. This avoids assuming that an isogeny splits on 2-torsion. For a hyperelliptic curve the 2-torsion is the space of even subsets of its branch points modulo complements. The full permutation representation thus adds two trivial factors. A cycle of length $k$ contributes $T^k-1$, with multiplicity of $T^2+T+1$ equal to zero for $3\nmid k$ and to $2^{v_2(k)}\le k/3$ otherwise. Summing gives $r\le(2g+2)/3$.
\end{proof}

\section{Two contrasting curves and a third independent point}
For $E:y^2=x^3-x$ take
\[
    w^2=6(t^2-8)(t^2-2)(t^2+4),\qquad
    \phi_1=\left(\frac{t^2-2}{6},\frac{w}{36}\right),\quad
    \phi_2=\left(\frac{16/t^2-2}{6},\frac{8w}{36t^3}\right).
\]
Substitution verifies the maps. Their differential pullbacks are $12t\,dt/w$ and $-24\,dt/w$, hence independent. Both have degree two. The sextic has positive directions. This attains $b_2=\min(2c,1/3)$.

For $E:y^2=x^3-x+1$, the conic $x^2+xz+z^2=1$ forces $f(x)=f(z)$. With $D=t^2+t+1$, $z=-(2t+1)/D$, $x=1+tz$, one obtains
\[
 D^4 f(x)=(t^2+t+1)(t^6+5t^5+11t^4+7t^3+t^2+t+1).
\]
The separable octic gives two degree-two maps independent because $dx/dz$ is nonconstant. Excluding genus two is an additional step. Section 7 of the twist draft checks absolute irreducibility of $E[p]$ at each prime using the rational isogeny list, traces at $3,5,19$ and the $S_3$ action at two. The span of the Galois action then fills the matrix ring on each Tate module. A rational finite subgroup of $E^2$ must arise from a submodule in the multiplicity factor. The resulting quotient is again $E^2$ by an integral matrix isogeny. A rational principal polarization on it corresponds to a positive definite integral unimodular binary form, equivalent to the identity. A product polarization cannot be the Jacobian polarization of a smooth genus-two curve. With this exclusion the proposed exponent is $\min(2c,1/4)$.

For a third point the construction attributed to Long in the draft uses $f_0=x(x-120)(x+8)$ and
\[
 D_0(t)=-2(3t^2+1)(5t^2+3)(4t^2-t+1)(4t^2+t+1).
\]
The three maps in Section 7 have degrees $4,8,4$ and pull back the invariant differential to the independent multiples $5t^2+1,2(t^2+1),2t$ of $dt/w$. Thus the signed version attains $1/4$ for $c\ge1/2$. The displayed form is negative on the real line. A sign change of the curve gives the positive version described there.

\callout{Scope of the general law}{The formula is for every fixed $r$ with a height restriction. Existence of a supplying cover for every pair $(E,r)$ is a separate problem. An estimate for twists of unrestricted Mordell--Weil rank does not follow.}

\subsection{Primitive parameters on a fixed double cover}

Let $F$ be a separable integral binary form of even degree $n\ge 6$.
We count primitive vectors $v$ of both signs, excluding $F(v)=0$.
Write $F(v)=d(v)t(v)^2$ with $d(v)$ signed and squarefree and $t(v)>0$.
A positive count imposes $F(v)>0$ in every real region.
For a family of tuples of odd maps let $N(X)$ count vectors with
$|d(v)|\le X$ for which all the points of some \emph{one} tuple
pass the height and independence conditions.
This is the vector count used before dividing by cover symmetries
in the chapter on small points on quadratic twists. For $n=2g+2$,
the exponent $2/n=1/(g+1)$ comes from the size of the form.
For a family of tuples transported to this cover, group those with the
same value of $\beta=\min(2/n,4c/m)$, where $m$ is the largest
degree in a tuple. A group with a strictly slack tuple at $\beta=2/n$
can use that tuple alone for the lower bound. In all other groups
the maximal degree is common.

\begin{proposition}[Conditional parameter law]
Write $T=X^{\beta/2}$ with $\beta>0$ as above. Suppose the box and large-height
estimates of the radical argument hold, and suppose the local and
ordinary lattice data described below hold for each sufficiently small
positive resolution exponent. Then
\[
 N(X)=\mathfrak C X^\beta+O(X^{\beta-\eta}),\qquad
 \mathfrak C=\sum_{t\ge 1}\int_{\mathcal U_t}
               \operatorname{vol}(\Omega_t(u))\,d\mu(u),\qquad
 \eta>0 .
\]
Here $\mu$ is the restriction of the original product Haar probability
to locally primitive pairs. The set $\mathcal U_t$ prescribes
$\lfloor v_p(F(u_p))/2\rfloor=v_p(t)$ at every prime.
The constant is positive given a common positive-area sector and
positive total primitive mass.
The formal hypotheses are in \leanref{BeyondBox/TwistParameters/Data}{124}{BeyondBox.TwistParameters.ParameterData}.
The conclusion with the specified coefficient is
\leanref{BeyondBox/TwistParameters/Law}{35}{BeyondBox.TwistParameters.ParameterData.asymptotic}.
\end{proposition}

\begin{proof}
Put $L=X^\delta$ and $P=T L^{1/4}$. At each resolution take a finite
box of height at most $P$ and two tests for each candidate square
part $s$. Require that the tests at $s=t(v)$ bracket membership,
up to a fixed finite exceptional set, with all accepted parameters
of height at most $P$ present in the box. Write $g(s,t)$ for the integral
over $\mathcal U_t$ of the area of a bracket for $s$, in coordinates
scaled by $T$. Put $\sigma_t=\mu(\mathcal U_t)$ and let $I_t$ be the
corresponding exact integral for $t$. The quantitative inputs are
\[
 \sigma_t\ll t^{-31/16},\quad
 |g(s,t)|+|I_t|\ll \sigma_t t^{3/4}\quad(s\mid t),\qquad
 |g(t,t)-I_t|\ll \sigma_t t^{3/4}L^{-\theta}\quad(t\le L)
\]
for a fixed $0<\theta\le 1/16$. The integral $I_t$ is bounded below
by a positive constant times $\sigma_t$ in the asserted positive case.

First remove primitivity from one sector in an admissible residue class
modulo $q$. Let $A$ denote its physical area divided by $q^2$.
For the additional requirement $d\mid\gcd(v)$ with $1\le d\le P$,
the ordinary lattice input is a discrepancy $O(1+P/d)$ from
$\mathbf 1_{(d,q)=1} A/d^2$. Indeed an incompatible class contributes
zero, and a compatible class is one translate modulo $qd$.
For bounded semialgebraic families this ordinary input follows from
F.~Barroero and M.~Widmer,
\href{https://arxiv.org/abs/1210.5943}{\emph{Counting lattice points and
o-minimal structures}}, Theorem~1.3, applied after translation with
first minimum $qd$. The two projection lengths are $O(P)$.
Exclude the origin. Insert the M\"obius sum over the content, add the
discrepancies by the harmonic bound, and extend the area series using
$\sum_{d>N}d^{-2}\le 1/N$ by telescoping.
The primitive discrepancy is at most
$CP(4+2\log P)$ when $C$ bounds both the ordinary discrepancy constant
and $|A|/P^2$. See \leanref{BeyondBox/TwistParameters/Primitive}{109}{BeyondBox.TwistParameters.Tile.Regular.error}.

For a function $f(s)$ of the candidate define
\[
 K_L(t,f)=\sum_{\substack{1\le s,k\le L\\ sk\mid t}}\mu_{\rm M}(k) f(s),
\]
where $\mu_{\rm M}$ is the arithmetic M\"obius function.
When $t\le L$, the inner sum over $k\mid t/s$ vanishes unless $s=t$.
For all $t>0$, $|K_L(t,f)|\le \tau(t)^2\max_{s\mid t}|f(s)|$ since
both indices divide $t$. These assertions are
\leanref{BeyondBox/TwistParameters/Sieve}{70}{BeyondBox.TwistParameters.kernel_exact} and
\leanref{BeyondBox/TwistParameters/Sieve}{49}{BeyondBox.TwistParameters.kernel_bound}.
Apply the kernel to each of the two bracket indicators separately.
Within the box assume $t(v)\le X^A$ for fixed $A>0$. The earlier
\leanref{BoxMoments/Pairing/Orient}{80}{BoxMoments.Pairing.divisor_subpower} gives
$\tau(t(v))^2+1\ll X^{\delta/8}$. Use the radical box estimate
with $\epsilon=\delta/(8(\beta/2+\delta/4))$ to bound the number
of $t(v)>L$ by $O(X^{\delta/8}(1+P^2/L))$.
Thus the total replacement error for either bracket is
$O(X^{\beta-\delta/4})$ if $\delta\le\beta$.
This use of the exact bracket counts avoids comparing signed sums
term by term. See \leanref{BeyondBox/TwistParameters/Truncation}{72}{BeyondBox.TwistParameters.SquareBound.truncate}.

For each $s,k\le L$ use the ordinary classes for $(sk)^2\mid F(v)$.
Assume at most $CL^\kappa$ classes including sector labels and
the disintegration of their primitive area terms as
$X^\beta\sum_{sk\mid t} g(s,t)$. The two sieve indices and the crude
bound $P\log(2P)\ll P^{3/2}$ cost
\[
 O(L^{2+\kappa}P^{3/2}) =
 O\bigl(X^{3\beta/4+\delta(\kappa+19/8)}\bigr).
\]
We may take $\delta(\kappa+3)\le\beta/4$.
At finite $L$ exchange summation with the exact local strata. For
$t>L$ charge the loss using $1\le t^{1/16}L^{-\theta}$, and for
$t\le L$ use the diagonal bound. In both cases,
\[
 |K_L(t,g(\cdot,t))-I_t|
  \ll L^{-\theta}(\tau(t)^2+1)\sigma_t t^{3/4+1/16}.
\]
The majorant without $L^{-\theta}$ is $O(t^{-17/16})$ by
$\tau(t)\ll t^{1/32}$. This proves the local error bound and absolute
convergence, including the dependence of the real region on local data.
See \leanref{BeyondBox/TwistParameters/Local}{140}{BeyondBox.TwistParameters.Approx.error}.
A finite box exception costs $O(1)$. For accepted vectors above $P$,
take the separate saving $\eta_0>0$ in the large-height estimate.
The two brackets now squeeze the desired count with
$\eta=\min(\eta_0,\delta\theta)$.
\end{proof}

\paragraph{Specialization and the local inputs.}
Each odd map of degree $m_i$ descends on the $x$-line to a morphism
of the same degree. The functorial and canonical height inputs are
J.~H.~Silverman, \href{https://doi.org/10.1007/978-0-387-09494-6}{\emph{The
Arithmetic of Elliptic Curves}}, second edition, VIII.5.6, VIII.9.1
and VIII.9.3. The isomorphism over the quadratic extension fixes $x$.
Thus $2\widehat h(P_i)=m_i\log H(v)+O(1)$, also for the pair sums
with their own degrees. Polarization gives a matrix equal to a
fixed degree matrix times $\log H(v)$ plus bounded entries.
The degree form comes from the squared norm of the pulled-back
invariant differential on the complex curve, by integration and the
degree identity. The rational Gram matrix is nonsingular since an
integer null vector would give a constant integral combination of
the maps. After division by $\log H(v)$ the determinant therefore
tends to a nonzero limit. Any torsion relation is in its kernel, so
all sufficiently large specializations are independent. The formal
linear algebra in \leanref{BeyondBox/TwistParameters/Specialization}{47}{BeyondBox.TwistParameters.specialize} takes
nonsingularity, bounded entries and the vanishing of torsion pairings
as inputs.

For the fixed form, dehomogenize in the two primitive charts. After
removing fixed contents the number of roots modulo $p^e$ is bounded
uniformly in $e$ at the finitely many exceptional primes. One may use
the Nagell--Ore bound reviewed by C.~L.~Stewart,
\href{https://uwaterloo.ca/pure-mathematics/sites/default/files/uploads/documents/1361991000.pdf}{\emph{On
the number of solutions of polynomial congruences}}, p.~271.
Removing a content of valuation $a$ costs at most $p^a$ residue
lifts. At the remaining primes simple roots lift uniquely. Consequently
$\rho(h)=\mu\{u:h^2\mid F(u)\}\ll B^{\omega(h)}h^{-2}$
for fixed $B$. The finite-prime factors are absorbed by
\leanref{BoxMoments/Arithmetic/Subpower}{44}{BoxMoments.omega_subpower}. The zero sets have measure zero,
and the sum of the masses at $h=p$ converges. Thus the exact strata
partition the primitive locus up to null sets and have total mass
$\prod_p(1-p^{-2})$. Absolute convergence permits inversion
$\sigma_s=\sum_{k\ge 1}\mu_{\rm M}(k)\rho(sk)$.

\paragraph{Slack heights.}
If $4c/m>2/n$ for one tuple of maximal degree $m$, take $\beta=2/n$.
For small $\delta$ all its height tests follow from
$m(\beta/2+\delta/4)<2c$ and the bounded height error in the box.
The omitted large vectors are covered by the large-height estimate
with $T=X^{1/n}$. For candidate $s$ use $0<|F(v)|\le Xs^2$.
The full scaled area is $V_Fs^{4/n}$, with $V_F$ the area for $s=1$.
On circles of large radius $r$, simplicity of the real projective
roots bounds the allowed angular length by $O(r^{-n})$. Integration
against $r\,dr$ gives a tail $O(U^{2-n})$ at $U\ge1$.
Writing $z=t^{2/n}/L^{1/4}$, the loss from the box cutoff is at most
a constant times
\[
  t^{4/n}\min(1,z^{n-2})\le t^{4/n} z^{1/4}
        \le t^{3/4} L^{-1/16}.
\]
Hence $\mathfrak C=V_F\sum_{s\ge1}s^{4/n}\sigma_s$.
The corresponding formal count is
\leanref{BeyondBox/TwistParameters/SlackFamily}{88}{BeyondBox.TwistParameters.SlackFamily.asymptotic}.

\paragraph{Binding heights.}
Now all tuples have the same maximal degree $m$, with
$\beta=4c/m\le 2/n$. Let $D$ be a quartic pair inducing duplication on
the $x$-line. Homogeneous coordinates for the initial maps and $D$
have good reduction outside a fixed finite set of primes $S$.
At a place $w$, write $A_k$ for the log norm of the $k$th iterate
on these coordinates. Telescoping $A_{k+1}=4A_k+\ell_k$ gives
$G_w=A_0+\sum_{k\ge0}4^{-k-1}\ell_k$.
On the unit spheres the defect function and the duplication map in
the chordal metric are Lipschitz, by compactness of normalized charts
and absence of common zeros. For two inputs at distance $d$ the
defect difference is $O(\min(1,a^kd))$ with fixed $a\ge1$.
Choose $0<\theta\le1$ with $a^\theta<4$. The bound by
$a^{k\theta}d^\theta$ gives a convergent geometric series of
H\"older bounds. The argument is uniform across the finite family. The convergence,
H\"older estimate and assembly over finitely many places are
\leanref{BeyondBox/TwistParameters/Potential}{48}{BeyondBox.TwistParameters.Green.limit},
\leanref{BeyondBox/TwistParameters/Green}{47}{BeyondBox.TwistParameters.Green.holder} and
\leanref{BeyondBox/TwistParameters/Places}{25}{BeyondBox.TwistParameters.Green.canonical}.
Good finite places contribute zero on primitive pairs.
The height formula and homogeneity therefore give, for $v/T=r\omega$,
\[
  2\widehat h(P_{ji})=m_{ji}(\log T+\log r)+G_{ji}(\omega,u),
  \qquad G_{ji}=G_{ji,\infty}+\sum_{p\in S}G_{ji,p}.
\]
Bounded $G$ and a maximal degree test force $r$ bounded. Smaller
degrees then pass automatically for large $X$. At least one whole
tuple must pass. The joint condition becomes
\[
  r\le R(\omega,u)=
  \max_j\min_{i:m_{ji}=m}\exp(-G_{ji}(\omega,u)/m).
\]
The radius has uniform positive lower and finite upper bounds and
inherits the H\"older estimate. Use it together with the sign
restriction. At $\beta=2/n$ impose $|F(r\omega)|\le s^2$.
For $\beta<2/n$, $T^n=o(X)$ makes that test automatic in the disk.

Subdivide into $O(L)$ sectors and residues modulo
$M=\prod_{p\in S}p^{\lceil\log_p L\rceil}\ll_S L^{|S|}$.
Sample each nonempty cell and bracket its radius by margins
$O(L^{-\theta})$, clipping the lower radius at zero. The additional
radial cutoff can only decrease the absolute change of radii.
The area integrand is half the squared clipped radius. Its uniform
error is $O(L^{-\theta})$ on the circle and hence
$O(\sigma_t L^{-\theta})$ after integration on the exact stratum.
One common small sector with $0<|F|\le1$ gives the required lower
bound whenever the prescribed sign is attainable. A single
divisibility test now has modulus $M(sk)^2$ and hence at most
$O(L^{9+2|S|})$ sector and residue pairs. Within a cell the real
region has bounded semialgebraic complexity. The binding theorem is
\leanref{BeyondBox/TwistParameters/Model}{108}{BeyondBox.TwistParameters.Binding.Model.asymptotic}.
The two cases give the same interface for counting after a change of
labels, with arbitrary changes on a fixed finite set allowed in
\leanref{BeyondBox/TwistParameters/Reduction}{52}{BeyondBox.TwistParameters.Reduction.transport}.

\begin{remark}
The formal parameter law uses the radical estimates through explicit
box and large-height hypotheses. It also needs the realization of
the arithmetic, local measure and ordinary lattice inputs for the
chosen cover. The geometric arguments here explain those inputs.
The Lean reduction alone does not supply the algebraic curve,
its Green functions or its product Haar model.
\end{remark}

\subsection{The local square-part law for the parameter count}

Let $F$ be a degree-$n$ binary form whose dehomogenization $f$ has
simple complex roots and degree $n$ or $n-1$. Write $\rho(d)$ for the
primitive plane density of $d^2\mid F$ and set $\rho(0)=0$.
The two-chart local law \leanref{BeyondBox/GranvilleCount/Laws}{68}{BeyondBox.GranvilleCount.plane_density}
gives $\rho(d)\ll_{F,\eps}d^{-2+\eps}$ for $d\ge1$.
Here $\rho(1)$ is the positive unnormalised mass of primitive vectors.

For the count with slack, form the exact weights
$\sigma(t)=\sum_{k\ge1}\mu(k)\rho(tk)$, with $\sigma(0)=0$.
Each is nonnegative by the product of differences of successive
prime-power probabilities, including the case when some factor vanishes.
For $d>0$ the series of $\mu(k)\rho(djk)$ is absolutely summable in
$j,k\ge1$. Grouping by $jk$ leaves only $jk=1$, by the divisor sum of
$\mu$. Thus
\[
 \sum_{t\ge1,\ d\mid t}\sigma(t)=\rho(d).
\]
This proves positive support and $\sigma(t)\le\rho(t)\ll_F t^{-31/16}$.
See \leanref{BeyondBox/RankStrata/Inversion}{70}{BeyondBox.RankStrata.multiples} and
\leanref{BeyondBox/RankStrata/Discrete}{57}{BeyondBox.RankStrata.make}.

For binding heights, retain the entire profinite point.
Let $E_d$ be the measurable square-divisibility tests on the primitive
space, with mass $\rho(d)$, $E_0=\varnothing$ and $E_1$ the whole space.
Since $\sum_d\rho(d)<\infty$, the first Borel--Cantelli lemma gives
only finitely many successful tests almost everywhere. Their largest
index $t$ is a multiple of each successful index, by closure under least
common multiples. Every divisor of $t$ succeeds. Hence restricting the
original measure to $E_d$ gives the sum of the exact-stratum restrictions
over $d\mid t$. Their masses satisfy the same support and decay estimates.
See \leanref{BeyondBox/RankStrata/Measure}{66}{BeyondBox.RankStrata.Profile.sum_restrict} and
\leanref{BeyondBox/RankStrata/Main}{41}{BeyondBox.RankStrata.Profile.massData}.

\subsection{The strictly slack case of the fixed-rank parameter count}

Let $f\in\Z[x]$ have simple complex roots and
$\deg f\le n\le\deg f+1$, with $n\ge6$. Write $F$ for its degree-$n$
homogenization. The count uses both primitive representatives of a
rational direction. Omit $F=0$ and impose either sign convention.
In the positive case assume $F$ takes a positive real value.
For $\beta n=2$, suppose a single tuple has maximum degree $m$
satisfying $m\beta<4c$. The real volume and lattice subdivision
needed by the parameter estimate can be constructed as follows.

Set $T=X^{\beta/2}$, $L=X^\delta$, and $P=TL^{1/4}$.
Write $U$ for the real region $0<|F|\le1$ with the chosen sign,
and $V$ for its area. Simplicity on the two real charts follows
from separability and the degree condition, which allows at most a
simple zero at infinity. The two-chart strip estimate
\leanref{BeyondBox/GranvilleCount/Area}{46}{BeyondBox.GranvilleCount.RegularForm.tail} therefore gives
\[
  \operatorname{area}(U\setminus[-B,B]^2)\le C B^{2-n}
  \qquad (B>0).
\]
In particular $V$ is finite. It is positive by continuity and
dilating one allowed direction to a point where $0<|F|<1$.
These assertions for both signs are proved in
\leanref{BeyondBox/RankSlack/Geometry}{38}{BeyondBox.RankSlack.full_pos} and
\leanref{BeyondBox/RankSlack/Geometry}{73}{BeyondBox.RankSlack.control}.

For a candidate square part $s\ge1$, take the box of radius $P$
and the level $0<|F|\le Xs^2$. Division of both coordinates by
$Ts^{2/n}$ changes the box radius to $1/r$, with
$r=s^{2/n}/L^{1/4}$. The physical area is $X^\beta A_s$, where
\[
 A_s=s^{4/n}\operatorname{area}\bigl(U\cap[-1/r,1/r]^2\bigr),
 \qquad
 |A_s-Vs^{4/n}|\le C' s^{4/n}\min(1,r^{n-2}).
\]
Here $C'$ also bounds $V$. The scale identity and uniform truncation
bound are \leanref{BeyondBox/RankSlack/Level}{67}{BeyondBox.RankSlack.scaled_area} and
\leanref{BeyondBox/RankSlack/Integrals}{63}{BeyondBox.RankSlack.scaled_bounds}.

For each candidate and inversion index $1\le s,k\le L$, use
$q=4(sk)^2$ and retain the primitive residue classes modulo $q$
on which $(sk)^2\mid F$. This is precisely the divisibility test
on the square part. The extra factor four allows reuse of the
congruence tables for the discriminant count. There are at most
$q^2\le16L^8$ classes. The single-translate lattice estimate used
here is Theorem 1.3 of Barroero and Widmer,
\emph{Counting lattice points and o-minimal structures},
\url{https://arxiv.org/pdf/1210.5943#page=5}.
Include translation as two parameters of the bounded semialgebraic
family. For the lattice $d\Z^2$ its first minimum is $d$ and the two
projection lengths have sum at most $4P$. Thus the discrepancy is
$O(1+P/d)$ uniformly in the box radius, the level, and the translate.
The Lean input \leanref{BeyondBox/RankSlack/Region}{32}{BeyondBox.RankSlack.BW} is exactly this
specialization. On a retained class, a further content divisor
$\ell$ coprime to $q$ combines by the Chinese remainder theorem
into a translate of $q\ell\Z^2$. This establishes the ordinary
cell conditions in \leanref{BeyondBox/RankSlack/Ordinary}{30}{BeyondBox.RankSlack.ordinary}.

Let $\sigma_t$ denote the exact primitive square-part masses of
\leanref{BeyondBox/RankStrata/Discrete}{57}{BeyondBox.RankStrata.make}. If $N$ classes are retained, their
combined mass satisfies
\[
 \sum_{sk\mid t}\sigma_t
   = N \sum_{(\ell,q)=1} \frac{\mu(\ell)}{(q\ell)^2}.
\]
Every class here uses the same real region. Consequently we can
allocate $\sigma_t/N$ to each class when $sk\mid t$ and zero
otherwise, without computing the true conditional distribution
in each class. The allocation has the correct sum for each class
and gives the required area integral when summed across classes.
If $N=0$ the displayed identity and nonnegativity imply all those
$\sigma_t$ vanish. This is the argument of
\leanref{BeyondBox/RankSlack/Shares}{54}{BeyondBox.RankSlack.share_integral}.
The decay, nonnegativity and nonempty support proved for these
masses give valid strata with integral $V\sigma_t t^{4/n}$,
using $4/n\le3/4$.

Assigning each vector to its reduced residue now gives the grid
in \leanref{BeyondBox/RankSlack/Cover}{25}{BeyondBox.RankSlack.cover}. The remaining height and
tail argument is the slack estimate for primitive parameters.
In particular the coefficient is
$V\sum_{t\ge1}\sigma_t t^{4/n}>0$ before the passage to orbits.
The construction \leanref{BeyondBox/RankSlack/Main}{33}{BeyondBox.RankSlack.slack} takes the
geometric radical models under the truncated-height assumption
and the single slack tuple's upper height and finite-exception
conditions. The acceptance test may allow additional tuples.

\subsection{The binding chart of the fixed-rank parameter count}

Let $F$ be the degree-$n$ homogenization of $f\in\Z[x]$ with simple
complex roots, $\deg f\le n\le\deg f+1$ and $n\ge6$. Keep both
primitive representatives, discard zeros and apply the prescribed sign
test. The binding case has $0<\beta n\le2$. We explain the finite
subdivision used in \leanref{BeyondBox/RankGrid/Main}{30}{BeyondBox.RankGrid.grids}.

Use the circle with angular measure $\sigma$, and the primitive
profinite pairs with the restriction $\nu$ of product Haar measure.
The fixed presentation records polar integration, reduction maps
compatible under divisibility, and the mass of a primitive residue
cylinder $C_q(a)$,
\[
  \nu(C_q(a))=q^{-2}\prod_{p\nmid q}(1-p^{-2}).
\]
Indeed, the primes dividing $q$ contribute the mass of a single
residue pair, which already enforces primitivity there. The others
exclude just the zero pair modulo $p$. These data are independent
of $F$. At each positive $d$, read $d^2\mid F(u)$ at level $d^2$.
At any multiple of this level the same event is exactly the union
of the corresponding primitive cylinders. Congruence invariance
proves this assertion even if the level and the additional factor
have common prime divisors. Adding the masses gives the planar
density. The tests are nested under divisibility and closed under
least common multiples. This gives \leanref{BeyondBox/RankGrid/Haar}{131}{BeyondBox.RankGrid.Local.profile}.
Write $U_t$ for the exact stratum on which the tests hold precisely
at divisors of $t$. The exact-stratum decomposition in
\leanref{BeyondBox/RankStrata/Measure}{66}{BeyondBox.RankStrata.Profile.sum_restrict} gives
\[
  \sum_{t\ge1}\nu(C_q(a)\cap U_t)=\nu(C_q(a)).
\]
This is \leanref{BeyondBox/RankGrid/Resolution}{89}{BeyondBox.RankGrid.Local.mass_sum}.

Take $T=X^{\beta/2}$, $L=X^\delta$, $P=TL^{1/4}$. For the fixed
finite set $S$ of local places used by the height corrections, let
$M=\prod_{p\in S}p^{j_p}$ where $j_p$ is the least nonnegative
integer with $p^{j_p}\ge L$. Thus $M\le(\prod_{p\in S}p)L^{|S|}$.
The fixed sample map depends only on a half-open angular sector
among at most $HL$ sectors and a residue pair modulo $M$. Each
bracket has constant radius on such a product, bounded by the fixed
disk radius. For the square-part and inversion indices $s,k\ge1$
use
\[
                   q=M(sk)^2.
\]
Keep just the primitive residue pairs $a$ at level $q$ satisfying
$(sk)^2\mid F(a)$. Reduction to level $M$ fixes the bracket radius
$R_i$ for each label $i=(E,a)$ with angular sector $E$. There
are at most $HLq^2$ labels.

Let $W_i$ be the sector $E$ cut at radius $R_i$, omitting the origin,
the zeros of $F$ and the excluded sign. Impose $|F|\le s^2$ there
exactly when $\beta n=2$. A radial ceiling $Z_s$ on the fixed disk
encodes these real tests. It is zero in excluded directions, equals
the disk radius on allowed directions off the transition, and at
the transition can be taken to be the smaller of the disk radius
and $(s^2/|F(\omega)|)^{1/n}$ on allowed unit vectors $\omega$.
The disintegration proved in
\leanref{BeyondBox/RankGrid/Integral}{98}{BeyondBox.RankGrid.Presentation.disintegrate} reads
\[
 \sum_{i=(E,a)}\operatorname{area}(W_i)\nu(C_q(a)\cap U_t)
 ={\bf1}_{sk\mid t}
 \int_{\mathbb{S}^1\times U_t}
 \frac{\min(R_{\rm bracket}(\omega,u), Z_s(\omega))^2}{2}
 \,d(\sigma\times\nu).
\]
Indeed, at a point of the product exactly one retained label applies
if $sk\mid t$, and none applies otherwise. On each product cell the
angular integral is the polar area of $W_i$.

Dilating $W_i$ by $T$ multiplies area by $X^\beta$ and converts the
transition inequality into $|F(v)|\le Xs^2$ since $T^n=X$ in that
case. The disk bound puts every dilated sector inside $[-P,P]^2$
for all sufficiently large $X$. The angular assignment, residue and
integer sign test now give a bijection between primitive points of
$TW_i$ reducing to $a$ and passing parameters with label $i$.
Both directions use the same half-open boundaries.

The only lattice input, \leanref{BeyondBox/RankGrid/Shapes}{53}{BeyondBox.RankGrid.BW}, follows from
F. Barroero and M. Widmer, \emph{Counting lattice points and
o-minimal structures}, Theorem~1.3,
\url{https://arxiv.org/pdf/1210.5943#page=5}.
The sectors with the disk, sign and optional form inequalities give
a fixed semialgebraic family of bounded fibers. Include dilation
and translation as parameters and translate the region to count a
single class modulo $d$ on $d\Z^2$. The determinant is $d^2$,
the first minimum is $d$, and the sum of the two projection lengths
is at most $4P$. Hence the error for the unrestricted class is
$O_F(1+P/d)$. The primitive adapter
\leanref{BeyondBox/RankSlack/Ordinary}{30}{BeyondBox.RankSlack.ordinary} and the preceding identities now
supply the required grids for both brackets. This step uses the
fixed chart and its sampling law. It does not construct the local
height functions of the underlying geometric model.

\subsection{Distinct quadratic twists with several small points}

Let $f(x)=x^3+a_2x^2+a_4x+a_6$ have integral coefficients and nonzero
discriminant. For $r\ge 2$ and $c>0$, let $R_r(X,c)$ count squarefree
integers $d$ with $0<|d|\le X$ for which $dy^2=f(x)$ has $r$ rational
points, independent modulo torsion, of canonical height at most $c\log X$.
The positive convention also requires $d>0$. Each integer is counted once.
In the Lean count the change $x'=9x+3a_2$, $y'=27y$ puts the model in
short form. Choosing $\sqrt d$ identifies the points with geometric points
of that elliptic curve. The simultaneous change of sign does not affect
independence or the height. The canonical height is evaluated by the
duplication limit used in the Kummer argument.
See \leanref{BeyondBox/TwistRank/Geometric}{80}{BeyondBox.TwistRank.R}.

An admissible certificate consists of a separable $F\in\Q[t]$ of degree
$2g+2$, with $g\ge r$, and $r$ reduced nonconstant fractions $A_i/B_i$
of degrees $m_i\ge 2$. In the positive convention $F$ must be positive
at some rational argument. Write $f(A,B)$ for the homogenized cubic.
Require linearly independent $L_i\in\Q[t]$ with
\[
 J_i=A_i'B_i-A_iB_i', \qquad
 f(A_i,B_i)B_i L_i^2=FJ_i^2.
\]
These are the identities for the odd maps with coordinates
$(A_i/B_i,wJ_i/(B_i^2L_i))$ on $w^2=F$ and pulled-back differentials
$L_i\,dt/w$. Substitution at $F(t)=d u^2$ gives points of the twist
with ordinates $uJ_i/(B_i^2L_i)$ at regular parameters.
Put $m=\max_i m_i$ and
\[
 b=\max \min\{1/(g+1),4c/m\},
\]
where the maximum runs over these certificates and is zero for an empty
collection. For any positive threshold there are only finitely many
possible pairs $(g,m)$ reaching it. Thus a nonempty collection attains
a positive maximum. See
\leanref{BeyondBox/TwistRank/Spectrum}{102}{BeyondBox.TwistRank.beta_attained}.

\begin{theorem}
Assume the truncated height inequality and the fixed geometric and
parameter inputs described below. For either sign convention, if $b>0$
then some $a,\delta>0$ satisfy
\[
 R_r(X,c)=aX^b+O(X^{b-\delta}).
\]
If $b=0$, the count is $O_\eps(X^\eps)$ for every $\eps>0$.
In all cases it is $O(X^{\min\{2c,1/(r+1)\}})$.
With the three-cycle data for an irreducible cubic, the denominator
$r+1$ can be replaced by $\max\{r+1,\lceil 3r/2\rceil\}$.
\end{theorem}

The conditional endpoints are
\leanref{BeyondBox/TwistRank/Fixed}{79}{BeyondBox.TwistRank.FixedInputs.all_ranks},
\leanref{BeyondBox/TwistRank/Fixed}{87}{BeyondBox.TwistRank.FixedInputs.upper} and
\leanref{BeyondBox/TwistRank/Fixed}{92}{BeyondBox.TwistRank.FixedInputs.irreducible}.
The inputs specify the fixed Kummer models, curve normalizations and
Jacobian data in the support argument, transport to the common charts,
degree-pairing and bounded height errors for specialization, the resolved
coincidence surfaces and their exceptional curves, and the local and
real parameter data used by the slack and binding estimates. In particular,
passing from geometric maps to all the indicated polynomial certificates
and realizing the local counting regions for a general curve are external
steps. No existence of such input packages for every curve follows from
the Lean theorem. The assertion concerns the stated height cutoff.

\paragraph{Intrinsic degree constraints.}
The inequality $g\ge r$ also follows directly from the map identities.
For one map write $J=A'B-AB'$. If $J=0$, coprimality implies that
$A\mid A'$ and $B\mid B'$, contradicting nonconstancy in characteristic
zero. Reducing the fraction $J/L$ shows that its denominator squared
divides $F$, hence is constant. Thus $F\mid f(A,B)B$ and $2g+2\le4m_i$.
For the differential bound put $p=\deg A$, $q=\deg B$. The derivative
gives $\deg J<p+q$. When $p>q$ the degree of $f(A,B)B$ is $3p+q$.
When $p\le q$ replace $A$ by $D=A-\lambda B$ with
$\deg D=s<q$. This preserves $J$. Expanding about $\lambda$, the
degree of $f(A,B)B$ is $4q$ if $f(\lambda)\ne0$ and $s+3q$ otherwise,
since $f'(\lambda)\ne0$ in the latter case. In either case
$2\deg J+2<\deg(f(A,B)B)$, so $\deg L<g$. The $r$ independent
coefficient vectors lie in $\Q^g$.
See \leanref{BeyondBox/TwistRank/Pullback}{93}{BeyondBox.TwistRank.Model.four_degree} and
\leanref{BeyondBox/TwistRank/Differentials}{75}{BeyondBox.TwistRank.genus_bound}.

\paragraph{Projective equivalence and coincidences.}
For a matrix $M$ with rows giving affine linear forms $N,D$, and
weight $n$, put $T_M F=D^nF(N/D)$. Coordinates with infinity branched
are allowed at this stage. Squarefreeness of the binary form means that
$F\ne0$ has degree at most $n$ and admits no factorization
$F=U^2V$ with $k>0$, $\deg U\le k$ and $\deg V\le n-2k$.
Indeed this excludes ordinary repeated factors and tests infinity by
taking $U=1$. Applying the adjugate substitution to a putative such
factorization of $T_M F$ gives one of $\det(M)^n F$ of the same
weights. Thus the transformed form is still squarefree of degree
$n$ or $n-1$. This argument uses polynomial identities obtained on
the cofinite affine chart.

Two nonzero integer values with equal signed squarefree kernels have
product a square. For a graph arising from two degree-one projections,
a generic lift to the product double cover gives
$u^2=F\cdot(T_M G)v^2$ in $\Q[t]$, with $v\ne0$. Reducing $u/(Fv)$ gives
$F A^2=(T_M G) B^2$ with coprime $A,B$. Squarefreeness forces both
$A,B$ to be constant. Thus $T_M G=s^2F$ with $s\in\Q^\times$.
The even weights must coincide since the affine degrees agree.
Conversely, such an equivalence preserves the kernel at regular
rational arguments because all denominator factors have even exponent.
See \leanref{BeyondBox/TwistRank/Full}{113}{BeyondBox.TwistRank.Mobius.equivalence} and
\leanref{BeyondBox/TwistRank/Lines}{82}{BeyondBox.TwistRank.Mobius.label}.

The stabilizer $\Gamma_F$ is finite. Each finite branch root maps to
another root or infinity. Agreement on at least three roots makes the
cross product of the two linear fractions vanish identically, since
it has degree at most two. Distinct transformations therefore agree
at only finitely many rational arguments. Remove the branch points
and the finite orbit of infinity. On this common chart use both signs
of the primitive representative. The resulting orbit size is
$2|\Gamma_F|$ off a finite set. Saturating the accepted vectors by
these symmetries does not change their set of twist labels.
See \leanref{BeyondBox/TwistRank/Projective}{84}{BeyondBox.TwistRank.Stabilizer.finite_of_genus},
\leanref{BeyondBox/TwistRank/Regular}{26}{BeyondBox.TwistRank.safe_cofinite},
\leanref{BeyondBox/TwistRank/Signs}{67}{BeyondBox.TwistRank.signedChart} and
\leanref{BeyondBox/TwistRank/Saturation}{87}{BeyondBox.TwistRank.Symmetries.labels_saturate}.

The geometric input on the resolved double cover of
$\PP^1\times\PP^1$ supplies heights $h_K,h_L$ and
$h_L\le m h_K+O(1)$ outside a proper locus, with $m>0$.
The empty-boundary inequality at $1/(2m)$ gives
$h_K\le h_L/(2m)+O(1)$ outside a second proper locus. Northcott now
leaves only finitely many points outside their union. The normalization
data on the remaining curves supply a polylogarithmic bound for
constant projections and positive genus, using finiteness on a fixed
higher-genus twist and the Mordell--Weil height estimate. On a rational
component with at least one projection of degree $\ge2$, a pair of
height at most $P$ has parameter numerator and denominator of absolute
value $O(\sqrt P)$ by height functoriality. Counting this box costs
$O(P)$. The two linear projections give exactly the graph test above.
Thus off the equivalence graphs there are $O(P)$ pairs. The resolution,
bigness, height comparisons and normalization data remain geometric inputs.
See \leanref{BeyondBox/TwistRank/Coincidences}{40}{BeyondBox.TwistRank.Surface.sparse}.

\paragraph{From vector estimates to the rank law.}
The specialization data give the degree matrix $Q$ with $\det Q\ne0$
and a Gram matrix $hQ+O(1)$ at parameter height $h$. A torsion relation
is in its kernel. Dividing by $h$ and using continuity of the determinant
excludes such a nontrivial relation for large $h$. Only a fixed finite
set of exceptional labels remains for each tuple.
See \leanref{BeyondBox/TwistRank/Specialize}{59}{BeyondBox.TwistRank.Specialization.independent_large}.

For a finite nonempty family group the tests first by equivalent cover
and equal exponent $e$. If no test is slack, equality of $4c/m$ forces
equal maximal degrees within the group. The local estimates are applied
to the union in a group. Write $S$ for its successful signed vectors,
$L$ for the labels and $w=2|\Gamma_F|$. Let $T$ count vectors above
$P=X^{3e/4}$, and let $B$ be the exceptional pairs of height $\le P$.
Then
\[
 w|L|\le |S|+O(1),\qquad
 |S|\le w|L|+T+|B|.
\]
For the first inequality all labels outside the exceptional stabilizers
contain a full orbit. For the second, choose a short representative for
each label admitting one. Every additional short vector outside that
representative's orbit charges a distinct exceptional pair. The same
selection between inequivalent groups of equal exponent bounds their
intersection by the two tails and the cross-pair count. Both errors
save a power of $X$ by the local tail estimate and $3e/4<e$.
Thus the leading vector coefficient is divided by $w$. Only groups of
largest exponent contribute to the main term. Pairwise intersections
of these groups save a power, so the coefficients add.
See \leanref{BeyondBox/TwistRank/Quotient}{39}{BeyondBox.TwistRank.Chart.leading} and
\leanref{BeyondBox/TwistRank/Atlas}{94}{BeyondBox.TwistRank.Atlas.finite_law}.

For $b>0$ use finite support with error $O(X^{b/2})$ and adjoin
a maximizing tuple. Specialization bounds the excess of the resulting
union over the actual count by a constant. The missing twists are
controlled by the support error. For $b=0$ there are no admissible
tuples and arbitrary positive support exponents suffice.
The universal bound follows from $m\ge2$ and $g\ge r$.
See \leanref{BeyondBox/TwistRank/General}{32}{BeyondBox.TwistRank.Atlas.all_ranks} and
\leanref{BeyondBox/TwistRank/Bounds}{30}{BeyondBox.TwistRank.rank_cap}.

\paragraph{The three-cycle bound.}
For irreducible $f$ the geometric data use an element acting as a
three-cycle on the roots. They supply integral Tate matrices, the
isogeny factor in characteristic zero, and the identification of
Jacobian two-torsion with even subsets of the branch locus modulo
complements. For the latter description see
\href{https://arxiv.org/abs/1403.2924}{Creutz and Viray,
\emph{Two torsion in the Brauer group of a hyperelliptic curve},
Section 4}. Monic polynomial division descends the characteristic
polynomial divisibility from the fraction field to the integral ring.
Reduction then gives $(T^2+T+1)^r$ as a factor in characteristic two.
A basis adapted to the flag of complements and even subsets gives two
extra factors $T-1$ in the branch permutation polynomial
$P(T)=\prod_j(T^{k_j}-1)$.

Let $\omega$ be a root of $T^2+T+1$. In any cycle factor in which
$\omega$ occurs, replacing $T$ by $\omega T$ preserves that factor.
Its multiplicity at $1$ is therefore at least the multiplicity at
$\omega$, even for even cycle lengths. Consequently $(T-1)^r$ also
divides $P$. Coprimality yields $(T^3-1)^r\mid P$, hence
$3r\le\sum k_j=2g+2$. This proves the stated improvement without
a splitting assumption on the reduced isogeny.
See \leanref{BeyondBox/TwistRank/Tate}{86}{BeyondBox.TwistRank.TateAction.bound} and
\leanref{BeyondBox/TwistRank/Bounds}{35}{BeyondBox.TwistRank.three_cycle_cap}.

\paragraph{The two contrasting rank-two examples.}
For $f=x^3-x$ use
$F=6(t^2-8)(t^2-2)(t^2+4)$. The fractions
$(t^2-2)/6$ and $(16/t^2-2)/6$ have $L_1=12t$ and $L_2=-24$.
Both degrees are two and $g=2$. For $f=x^3-x+1$ put
$D=t^2+t+1$, $z=-(2t+1)/D$, $x=1+tz$ and $F=D^4f(x)$.
The fractions $x,z$ have degree two and give independent differentials
on the genus-three cover. This uses the conic in
\href{https://arxiv.org/abs/1303.4220}{Xarles,
\emph{Hyperelliptic curves covering an elliptic curve twice}, Theorem 1}.
Both forms have a positive value at zero. Polynomial identities and
explicit Bezout certificates verify separability, the coprimality of
the coordinates and the differential tests.

Here is the genus-two obstruction used for the second curve. Its
discriminant as a cubic is $-23$. Counting affine solutions at
$\ell=3,5,19$ gives traces $-3,-2,-2$ respectively. For every prime
$p$ on the rational isogeny list a probe with $\ell\ne p$ gives
$T^2-a_\ell T+\ell$ without roots modulo $p$. The three lists of
$p$ used by the computation are
\[
 \{2,5,11,17\},\qquad \{3,7,19,43,67,163\},\qquad \{13,37\}.
\]
For the list and the invariant-line criterion see
\href{https://arxiv.org/abs/2209.03153}{Michaud-Jacobs,
\emph{Mazur's isogeny theorem}, Theorem 1 and Lemma 2.1}.
The external inputs include this criterion, the usual Frobenius
trace and determinant formulas and the actions of conjugation and
the root permutation at $5$.

Represent a rational isogeny kernel killed by $M$ as a subgroup of
two rows in $(\Z/M\Z)^2$. For $p\mid M$, reduce the integral matrices
preserving this subgroup modulo $p$. They form a matrix algebra.
If all its elements have off-diagonal product zero, adding two with
opposite strict orientations shows that one coordinate line is common.
This contradicts the probe at a prime on the isogeny list. At odd $p$
complex conjugation supplies $\operatorname{diag}(1,-1)$, so the
algebra contains the first diagonal projector. At $2$, choose the
basis interchanged by the transposition at $5$. The Frobenius at $3$
has trace and determinant one. Adding the transposition to its matrix
gives one of the diagonal projectors. The other is obtained from the
identity. Multiplication by the projectors on both sides of a matrix
with both off-diagonal entries nonzero gives the other matrix units,
up to nonzero scalars.

The integral lifting step can be performed by induction on an annihilator
$n\mid M$ of a given kernel element $x$. For $n>1$, take $p\mid n$.
For any integral matrix $A$, some $A-pB$ preserves the subgroup by the
residual result. Since $px$ is killed by $n/p$, induction puts $B(px)$
in the subgroup, hence also $Ax$. The four integral matrix units now
give a common row subgroup $L$. Its preimage lattice contains $M\Z^2$.
Choose the least positive value $d=ax+by$ of any integral linear form
on any lattice vector. Division with remainder, varying the form on
this vector, gives $(x,y)=d(u,v)$ and $au+bv=1$. Varying the vector
for the chosen form shows that every first coordinate $aX+bY$ is
divisible by $d$. Subtracting multiples of $(x,y)$ leaves the line
generated by $(-b,a)$. Its lattice intersection is generated by
$e(-b,a)$ for a positive $e$. Thus the coordinates
$(aX+bY,uY-vX)$ diagonalize the lattice and $d,e\mid M$.
See \leanref{BeyondBox/TwistRank/Kernel}{45}{BeyondBox.TwistRank.kernel_diagonal}.

In the geometric dictionary, the quotient by the resulting product of
torsion subgroups is again the square of the elliptic curve. A principal
polarization then yields a symmetric integral form
$ax^2+2bxy+dy^2$ with $a>0$ and $ad-b^2=1$. A nearest-integer shear
gives $2|b'|\le a$. If $a>1$, the new second entry
$(1+(b')^2)/a$ is strictly smaller than $a$, so swapping and descending
gives a vector $(x,y)$ of norm one. Its oriented orthogonal companion
is $(-bx-dy,ax+by)$. This proves decomposability, contradicting the
canonical polarization of a smooth genus-two Jacobian. The isogeny
kernel and Rosati dictionary and the genus-two Jacobian implication
are explicit hypotheses. For the polarization inputs see
\href{https://arxiv.org/abs/1209.3653}{Orr,
\emph{Families of abelian varieties with many isogenous fibres},
Section 4.1} and
\href{https://jvoight.github.io/quat-book.pdf}{Voight,
\emph{Quaternion Algebras}, Theorem 43.5.1}.
See \leanref{BeyondBox/TwistRank/Exclusion}{41}{BeyondBox.TwistRank.SquareGeometry.decomposition}.

Consequently the two conditional exponents are $\min(2c,1/3)$ and
$\min(2c,1/4)$, including equality of the two cutoffs in either case.
See \leanref{BeyondBox/TwistRank/Applications}{28}{BeyondBox.TwistRank.congruent} and
\leanref{BeyondBox/TwistRank/Applications}{33}{BeyondBox.TwistRank.second}.

\paragraph{Three points.}
For $f_0=x(x-120)(x+8)$ use
\[
 F=-2(3t^2+1)(5t^2+3)(4t^2-t+1)(4t^2+t+1).
\]
The three fractions in
\href{https://hexagonmath.org/pdf/2612.01930v1}{Long's genus-three
construction} have degrees $4,8,4$ and the checked differential
coefficients $5t^2+1,2(t^2+1),2t$. The form is strictly negative
on the real line. Negating the form and all three fractions replaces
$f_0$ by $-f_0(-x)$ and gives a positive example. Since $g=3$ and
$m=8$, the signed original and positive reflected counts both have
conditional exponent $1/4$ when $c\ge1/2$. Only the displayed
model and its algebraic identities enter this application.
See \leanref{BeyondBox/TwistRank/Applications}{39}{BeyondBox.TwistRank.signed_three} and
\leanref{BeyondBox/TwistRank/Applications}{44}{BeyondBox.TwistRank.positive_three}.

\subsection{Passing from binary chart data to the fixed-rank count}

Fix the sign convention and the cubic. Assume the geometric atlas,
specialization, Kummer and coincidence data of the fixed-rank argument.
For each occupied block take its representative integral binary form,
of degree $n=2g+2$, and the transported tuples, including stabilizer
translates. Assume that off a fixed finite set their individual tests
on primitive vectors describe the corresponding atlas tests. Pull back
the union through the chart injection and delete those exceptions.
A vector is accepted exactly when its twist passes the size test and
some \emph{whole} tuple passes every height test. Restoring the deleted
vectors changes every count by a bounded amount.
See \leanref{BeyondBox/RankAssembly/Packet}{82}{BeyondBox.RankAssembly.Packet.exact_test}.

Let $b$ denote the block rate. Each label $j$ has
$b=\min(2/n,4c/m_j)$, with $m_j$ its maximal map degree, and $n\ge6$.
If $m_jb<4c$ for some label then $nb=2$. The short Weierstrass
abscissa of a transported map of degree $e$ is supplied as a quotient
of integral forms of degree $e$. Its reduced numerator and denominator
are bounded by $C H(v)^e$. The uniform duplication estimate gives
$2\widehat h\le e\log H(v)+O(1)$, also after increasing the constant
on the fixed finite set. Thus this one label supplies the sufficient
test in the slack count, while every accepted vector satisfies the
twist bound. See \leanref{BeyondBox/RankAssembly/Rates}{96}{BeyondBox.RankAssembly.Packet.from_slack}.

Otherwise all $m_jb=4c$. Positivity of $b$ gives a common $m$.
Take the local duplication data and angular and primitive Haar charts.
The normalized initial norms and the $4^{-k-1}$-weighted defects
supply the bounded correction to the degree times the logarithmic norm.
The sampled estimates give a power modulus of continuity with the very
same sample map as the finite residue and angular partition.
The upper brackets converge to the actual radius, proving its
measurability. See \leanref{BeyondBox/RankAssembly/Binding}{54}{BeyondBox.RankAssembly.Packet.sampled} and
\leanref{BeyondBox/RankAssembly/Area}{86}{BeyondBox.RankAssembly.measurable_radius}.

On an allowed unit ray $\omega$ at square part $t>0$, impose the
additional ceiling $(t^2/|F(\omega)|)^{1/n}$ when $nb=2$ and the whole
fixed disk otherwise. Use zero on the excluded rays. Homogeneity gives
the exact form test. Scale an allowed nonzero point towards the origin
until it lies strictly inside the disk and $0<|F|<1$.
A small open neighborhood has radii at least some $a>0$.
All its angles therefore admit radius $a$ for every positive index,
and polar integration shows that the common set of such angles has
positive length. The tuple radius is bounded away from zero, so the
intersection gives a positive constant times each exact Haar mass
as a lower bound on its area integral. The fixed disk gives the upper
bound and integrability. See \leanref{BeyondBox/RankAssembly/Sector}{78}{BeyondBox.RankAssembly.sector_exists}
and \leanref{BeyondBox/RankAssembly/Model}{31}{BeyondBox.RankAssembly.model}.

For both branches the ordinary single-translate lattice bounds are
explicit inputs from \href{https://arxiv.org/pdf/1210.5943#page=5}
{Barroero and Widmer, \emph{Counting lattice points and o-minimal
structures}, Theorem 1.3}. The fixed semialgebraic families include
the translate parameters. Substitution of the resulting slack and
binding estimates now constructs every required window. The original
orbit and coincidence argument gives the stated positive-exponent law
and the arbitrary positive power bound at exponent zero, conditional
on the remaining geometric data and the truncated height inequality.
See \leanref{BeyondBox/RankAssembly/Main}{90}{BeyondBox.RankAssembly.Inputs.all_ranks}.

\section{The disputed one-point logarithm}
Let $\lambda$ count the rational irreducible factors of $f$ and $\ell=\lambda+1$ those of $Q=bG$. Write $j$ for the number of linear factors of $Q$. Page 3 of J. Petit's \href{https://arxiv.org/pdf/2004.02500v3}{arXiv:2004.02500v3} defines the exponent using the cubic and states this exponent in Conjecture 1 and Theorem 1. Our comparison is with that exact version. This is separate from questions about a typical generator. In a primitive pair $\gcd(b,G(a,b))=1$, so the square part of the denominator can vary independently of the square part of the cubic.

\begin{sourceclaim}[Proposed correction in \src{Small_Twists}]
Put $u_+=\max(u,0)$. The draft proposes
\[
 N_\alpha(X)\sim K_E P_E(4\alpha)\sqrt X(\log X)^\ell,\qquad
 P_E(L)=\frac{L^\ell-(4j/3)(3L/4-1/8)_+^\ell}{\ell!},
\]
with $K_E>0$ given by the local densities there. Its stated ranges are $0<\alpha\le1/88$ without (V), and $0<\alpha\le1/8$ under (V). Monotonicity would rule out the cubic power $\lambda$ for every fixed $\alpha>0$. Under (V) the upper bound for all fixed $\alpha$ is $O(X^{1/2+\eps})$.
\end{sourceclaim}

One diagnostic is the volume used in the argument discussed in Section 8 of the twist draft. With $u,v>0$, $Z=vG(t,u^2v)$, put $t=\sqrt{u}\,x$, $v=u^{-3/2}z$. Then
\[
            Z=zG(x,z),\qquad dt\,dv\,du=dx\,dz\,du/u .
\]
On a fixed positive-area compact set with $z>0$ and $1/4<zG(x,z)<1/2$, the quantities $|t|/Z^{1/4+2\alpha}$, $u^2v/Z^{1/4+2\alpha}$ and $u/(C_0^{1/2}Z^{4\alpha})$ all tend uniformly to zero with $u$. Extending this region down to $u=0$ gives an infinite volume. A defect in a volume computation by itself would not disprove an asymptotic. The following direct count provides a stronger test.

\subsection*{Logarithmic profiles for the directional count}

This is the directional step of the proposed one-point correction. The underlying count
uses the moving threshold defined at the start of this chapter. All Lean names here have prefix
\href{https://github.com/pissedmf/box-congruences-and-reciprocal-moments/tree/b843a3fbdd6b892d894d463fef1b7af3d9ab2db4/box-congruences-and-moments/lean/BeyondBox/TwistDirections}{\src{BeyondBox.TwistDirections}}. A profile records the positive integer
$m_0$ supported at the exceptional primes and the positive integer
$m_i$ assigned to each of the $\ell$ irreducible factors, with
$m=m_0\prod_i m_i$. Write $t_i=\log m_i/\log X$, $t=\sum_i t_i$,
$L=4\alpha$, and let $J$ be the indices of the linear factors.
For $c\geq 0$ write
\[
 D(J,L,c)=\{(t_i)\geq0:t\leq L,\quad 2t_i\leq c+t/2\ \text{for } i\in J\}.
\]

\begin{lemma}
For $\ell\geq1$ and $0\leq L\leq2c$, this region is a compact Jordan
set of volume
\[
 \frac{L^\ell-\frac43 |J| \max(3L/4-c/2,0)^\ell}{\ell!}.
\]
\end{lemma}
\begin{proof}
The region is convex and closed and lies in the cube $[0,L]^\ell$.
The frontier of a finite-dimensional convex set has zero Lebesgue
measure. Integration in one coordinate gives the simplex volume
$L^\ell/\ell!$ by induction. In the cap excluded by index $i$, fix
the other coordinates and denote their sum by $s$. The remaining
coordinate lies in
\[
 ((2c+s)/3,L-s].
\]
Its length is $4/3$ times the fiber length of the simplex of radius
$\max(3L/4-c/2,0)$. Two distinct exclusions would force $t>2c$,
so summing the cap volumes is exact. See
\leanref{BeyondBox/TwistDirections/Geometry}{174}{volume_cap}, \leanref{BeyondBox/TwistDirections/Geometry}{138}{disjoint_caps}, \leanref{BeyondBox/TwistDirections/Geometry}{231}{volume_frontier_region}
and \leanref{BeyondBox/TwistDirections/Geometry}{260}{volume_log_region}. Setting $c=1/4$ gives the polynomial
with a positive part used in \leanref{BeyondBox/TwistAsymptotic/Scale}{25}{BeyondBox.TwistAsymptotic.poly}.
\end{proof}

\begin{lemma}
Suppose a nonnegative profile weight $w$ on a countable family satisfies
the hypotheses of \leanref{BeyondBox/TwistDirections/Residue}{32}{Factorization}. Thus, for $s_i>0$,
\[
 \sum_{\text{profiles}}w\prod_i m_i^{-s_i}
    =B(s)\prod_i Z_i(s_i),\qquad
 \lim_{s\downarrow0}sZ_i(s)=r_i>0,
\]
where $B$ is continuous at zero and $B(0)>0$. Set
$C=B(0)\prod_i r_i$. On compact Jordan sets in the positive orthant,
the weighted counting measures on $(t_i)$ divided by $(\log X)^\ell$
converge to $C$ times Lebesgue measure. If the hypotheses also hold for
$w m_0^\nu$ with some fixed $\nu>0$, the condition $m_0\leq X^\delta$
can be imposed for every fixed $\delta>0$.
\end{lemma}
\begin{proof}
Evaluate at $s_i=(1+k_i)/\log X$ for nonnegative integer $k_i$.
The limiting moments are $C\prod_i(1+k_i)^{-1}$, the integrals of
$\exp(-\sum_i(1+k_i)t_i)$ against the proposed limit. Multiply all
measures by $\exp(-t)$ and use $u_i=\exp(-t_i)$. The new total masses
are bounded by the zero moment, and ordinary polynomial tests converge
on the cube. The algebra generated by coordinate functions separates
points. Stone--Weierstrass therefore gives all continuous tests there.
For a compactly supported continuous test in the original variables,
choose $R$ beyond its support and use
$-\log(\max(u_i,e^{-R}))$ to extend the test continuously to the
whole cube after dividing by the weight. Inner and outer continuous
approximations to a compact Jordan set now give the assertion.
For $t\leq L$ the omitted weight is bounded by $e^L X^{-\delta\nu}$
times the zero moment of the tilted measures.
See \leanref{BeyondBox/TwistDirections/Moments}{113}{polynomial_tests}, \leanref{BeyondBox/TwistDirections/Extension}{93}{compact_tests}, \leanref{BeyondBox/TwistDirections/Extension}{141}{tendsto_jordan},
\leanref{BeyondBox/TwistDirections/Residue}{60}{Factorization.laplace} and \leanref{BeyondBox/TwistDirections/BadPart}{126}{Weight.finite_limit}.
\end{proof}

On the diagonal the same tilt bounds the error in inserting
$m_0^{-s}$ by $s/\nu$ times the tilted series, using
$1-u^{-s}\leq s\log u\leq(s/\nu)u^\nu$ for $u\geq1$.
Whenever the weights over a fixed $m$ sum to $m\sigma(m)$, regrouping
the nonnegative series gives
\[
 \lim_{s\downarrow0}s^\ell\sum_{m\geq1}m^{1-s}\sigma(m)=C>0.
\]
The precise regrouping and the error bound are
\leanref{BeyondBox/TwistDirections/Constant}{110}{Weight.constant_limit} and \leanref{BeyondBox/TwistDirections/Constant}{51}{Weight.diagonal_bounds}.

\subsection*{From a moving window to a directional count}

\begin{proposition}[Conditional directional step]
Let $A(X)$ count the qualifying rational $x$-directions, with both
choices of the ordinate identified. Suppose the data in
\leanref{BeyondBox/TwistDirections/Conclusion}{23}{DirectionalData} are available. For $0<\alpha\leq 1/8$,
\[
 \frac{A(X)}{\sqrt X(\log X)^\ell}
   \longrightarrow w K\,P_E(4\alpha),\qquad K>0.
\]
Here $w$ is the torsion multiplier, $V$ is the area of $0<Q\leq1$,
$C_a$ is the profile constant for the exact weight, and $VC_a=2wK$.
The short branch requires $\alpha\leq 1/88$. The longer branch requires
the uniform square-part box bound.
\end{proposition}
\begin{proof}
Fix a small $\eta>0$. Put $x=\sqrt X$, $U=\sqrt{xm}$ and
$M=X^{\eta/10000}$. The inner region is
$D(J,L-2\eta,1/4-\eta)$ with $m_0\leq X^{\eta/20}$.
The outer region is $D(J,L+\eta,1/4+\eta)$ with the same bound on
$m_0$. The stronger inner cutoff maintains the cap disjointness
condition at $L=1/2$.

The physical census supplies signed primitive vectors sorted by their
profiles, a bounded torsion correction, the canonical height comparison
and the linear divisibilities $m_i^2\ll H$. In the inner region the
whole real window
\[
 \eta^2 X<d\leq X,\qquad H\leq U/\eta
\]
passes the moving height threshold for large $X$. Indeed
$\log U=(1/4+t/2)\log X+\tfrac12\log m_0$, leaving a positive
multiple of $\eta\log X$ to absorb the fixed errors. Conversely,
violating a linear inequality of the outer region forces $H\geq U/\eta$
for large $X$.

For one projective root the pointwise annulus input for $H\geq U$
is $O(1+U^4/(m^2H^2))$. The determinant gives the spacing
$m^2/H^2$ in an affine chart by \leanref{BeyondBox/TwistDirections/Spacing}{71}{line_gap}. To sum the annuli
above $RU$, $R\geq1$, use $H\ll x$ and $m\ll x$ on nonempty
fibers. There are $O(x/(RU))$ occupied scales by $i+1\leq2^i$,
and this is $O(x/(Rm))$. The geometric terms sum to
$O(x/(mR^2))$. Thus the whole tail is $O(x/(Rm))$, including
the endpoint. With the small ball input this bounds the count per
profile by $O(x b_*)$ where $b_*$ is the number of roots divided
by $m$. Replacing $x$ by $\eta x$ bounds the small twists. These
facts give \leanref{BeyondBox/TwistDirections/Prune}{30}{Census.boundary_bound}. After division by
$x(\log X)^\ell$, the boundary cost tends to zero in the successive
limits $X\to\infty$ and $\eta\downarrow0$, by
\leanref{BeyondBox/TwistDirections/Profiles}{124}{Profiles.boundary_vanishes}.

Inside the window, write $Q=d s^2$ with $d$ squarefree. The exact
indicator of $s=m$ is $\sum_{mk\mid s}\mu(k)$, and $mk\mid s$
is equivalent to $(mk)^2\mid Q$. The local primitive residue count
for modulus $p^{2h}$, $h\geq1$, is the number of projective root
classes times $\varphi(p^{2h})$, since a primitive representative
has a free unit orbit. Dividing by $p^{4h}$ gives the density used
in \leanref{BeyondBox/TwistDirections/Local}{65}{Classes.density}. The row input supplies the exact local
lifting ratios and absolute convergence. Finite inclusion-exclusion
followed by passage to the limit in \leanref{BeyondBox/TwistDirections/Arithmetic}{85}{Density.inversion} computes
the main weight. Writing $K_0=X^\kappa$ for the truncation and
$B_*$ for the sum of $b_*$ on the inner region, the extension cost
is $O(x B_*/M)$ by comparison with $\sum k^{-3/2}$.
The lattice input bounds the error of each retained root by
$M(1+U/\lambda)$, where $\lambda\geq1$ is its shortest length.
The lift input bounds the number at $k$ by
$M b_* m\, k^{\eta/10000}$.

In the short branch take $\kappa=1/10$. The retained errors sum
directly, since $m\leq X^{L-\eta}$ and
$U\leq X^{1/4+(L-\eta)/2}$. For larger $k$, coprimality of the two
factors forces a square divisor $q^2$ of one factor with
$q>\sqrt{K_0}$. Put $\beta=1/4+2\alpha$. The pointwise crowd
bound $M(1+X^{2\beta}/q^2)$ and the size bound
$q\leq M X^{3\beta/2}$ cost at most
\[
 M^2X^{3\beta/2}+2M X^{2\beta}/\sqrt{K_0}.
\]
Both exponents leave a power saving even at $\alpha=1/88$.

In the longer branch take $\kappa=\eta/20$. The box estimate
controls vectors of height at most $H$ and square part at least $Y$
by $M(1+H^2/Y)$ on the relevant scales. For $D\leq m<2D$ and
$k>K_0$ use $H^2\leq 2M xD$ and $Y=K_0D$, including the
given multiplicity bound. For ordinary shortest vectors the input
gives a primitive label of height $H$ and square part $s$, and
content $e$, with $eH\leq\lambda\leq M u$ and $u\leq e s$
for the lifted modulus parameter $u$. Thus $H\leq Ms$.
On each dyadic height range the box estimate bounds the reciprocal
height sum, and summing $1/e$ costs only a harmonic factor.
With the specified multiplicity bound this gives
$\sum 1/\lambda\leq5M^5$ in \leanref{BeyondBox/TwistDirections/Budget}{69}{Margins.inverse}.
For exceptional vectors use $m^2\leq\lambda(m_0m_i)^2$ and
$m_i^2\leq U X^{-\eta}$ to get
$U/\lambda\leq X^{2\eta/20-\eta}x/m$. The loss from
$k\leq K_0$ is absorbed by this saving. The exponent comparisons in
both branches are \leanref{BeyondBox/TwistDirections/Exponents}{66}{eventually_margins}.

The resulting inner-window error is at most
$(x/M)(8+3B_*)$ by \leanref{BeyondBox/TwistDirections/Frame}{68}{Frame.arithmetic}. The leading term is
$x$ times the area of $\eta^2<Q\leq1$, $\|z\|\leq1/\eta$, times
the sum of the exact weights. Apply the profile lemma for fixed
$\eta$, then let $\eta$ tend to zero. The area tends to $V$ by
dominated convergence, the inner volume tends to $P_E(L)$, and
the two vector signs give the factor $1/2$.
This proves \leanref{BeyondBox/TwistDirections/Main}{33}{directional_limit}.
\end{proof}

\begin{remark}
The theorem separates directions from distinct twists. Its inputs
include the Euler decompositions, the geometric census and the
pointwise root estimates. Below we construct these data for the actual cubic, using the
specified number field inputs. Passing to a count of distinct twists
requires a separate bound for collisions. The geometric and analytic arguments
use the Mathlib developments on
\href{https://leanprover-community.github.io/mathlib4_docs/Mathlib/Analysis/Convex/Measure.html}{measure of convex sets}
and
\href{https://leanprover-community.github.io/mathlib4_docs/Mathlib/Topology/ContinuousMap/StoneWeierstrass.html}{Stone--Weierstrass approximation}.
\end{remark}

\subsection*{Local root estimates for the one-point sieve}

For $f(X)=X^3+AX+B$ write $\Delta=4A^3+27B^2\ne0$.
A projective root label at $p^k$ with $k\ge1$ chooses a divisor of
$p^k$ coprime to its complement. It is either $p^k$, giving the
unique label at infinity, or $1$, giving a root of $f$ modulo $p^{2k}$.
The first label count is at most $1+p^2<p(p+1)$. Passing from
$k$ to $k+1$ multiplies the count by at most $p^2$, by reduction of
the affine residues.
\leanref{BeyondBox/TwistRootBounds/Projective}{57}{BeyondBox.TwistRootBounds.projective_card}
\leanref{BeyondBox/TwistRootBounds/Projective}{89}{BeyondBox.TwistRootBounds.bad_nonneg}

Set $U(X)=4A^2+3X(2AX-3B)$. The identity
\[
 \Delta=U(X)f'(X)-9(2AX-3B)f(X)
\]
implies, for any two roots $x,y$ modulo $N=p^n$, $n\ge1$,
\[
 N\mid (y-x)\bigl(\Delta+(y-x)(y+2x)U(x)\bigr).
\]
For $p\nmid\Delta$ and $p\mid y-x$ the second factor is a unit
modulo $N$, proving injectivity of reduction to residues modulo $p$.
Surjectivity follows by lifting one step at a time.
If $f(x)=p^n a$, the identity makes $f'(x)$ invertible modulo $p$.
Choose $t$ with $a+tf'(x)\equiv0\bmod p$. Then $x+p^nt$ is a root
modulo $p^{n+1}$. In particular the lifting preserves the assigned
prime-field root.
\leanref{BeyondBox/TwistRootBounds/Lift}{74}{BeyondBox.TwistRootBounds.good_bij}

For every prime, put $D=|\Delta|$ and attach to each root $0\le x<N$
the labels
\[
    x\bmod p,\qquad x\bmod D^2,\qquad \lfloor xD/N\rfloor.
\]
Equality of the first two labels gives $y-x=\Delta^2 t$ and
$p\mid\Delta t$. Factoring $\Delta$ out of the second factor in the
divisibility formula leaves a unit modulo $N$. Hence $N\mid D(y-x)$.
Equality of the last labels now gives $x=y$. The cubic has at most three
roots over the prime field, so at most $3D^3$ affine roots occur.
By the Chinese remainder decomposition, the projective count
is bounded by a product of $1+3D^3$ over distinct prime divisors.
For each $\eps>0$ all sufficiently large primes satisfy
$1+3D^3\le p^\eps$. The remaining finite product is absorbed into
the constant, proving $O_{A,B,\eps}(u^\eps)$.
For a good prime the projective reduction map fixes the label at infinity
and reduces the affine label modulo $p^2$. Its injectivity follows by
reducing further modulo $p$, and equality of the finite cardinalities
gives surjectivity.
\leanref{BeyondBox/TwistRootBounds/Affine}{49}{BeyondBox.TwistRootBounds.affine_bound}
\leanref{BeyondBox/TwistRootBounds/Reduction}{21}{BeyondBox.TwistRootBounds.good_root_bij}
\leanref{BeyondBox/TwistRootBounds/Reduction}{50}{BeyondBox.TwistRootBounds.concrete_root_bound}

\subsection*{Primitive counts in the quartic window}

In the short range,
one can work directly in the original two coordinates. We give the
argument for the exact primitive density since dividing out the common
content changes the lattice at primes of the modulus. Lean names in this
part have prefix \href{https://github.com/pissedmf/box-congruences-and-reciprocal-moments/tree/b843a3fbdd6b892d894d463fef1b7af3d9ab2db4/box-congruences-and-moments/lean/BeyondBox/TwistPlanar}{\src{BeyondBox.TwistPlanar}}.

Put $Q(x,y)=y(x^3+Axy^2+By^3)$ with $A,B\in\Z$. For $0<\eta<1$
let
\[
 W=\{p\in\R^2:\eta^2<Q(p)\leq 1,\quad
                    \eta\|p\|_\infty\leq 1\},\qquad V=\operatorname{vol}(W).
\]
A projective root at modulus $u^2$ gives $u=dg$ with $(d,g)=1$
and a residue $r$ modulo $g^2$. Its lattice is
\[
 \Lambda=\{(a,b)\in\Z^2:d^2\mid b,\quad g^2\mid a-rb\}.
\]

\begin{lemma}
Count both signs of primitive vectors. Uniformly for all such lattices
and $U>0$,
\[
 \#\{v\in\Lambda\cap UW:\gcd(v_1,v_2)=1\}
 =\frac{U^2V}{u^2}\prod_p(1-p^{-2})\prod_{p\mid u}(1+p^{-1})^{-1}
       +O_\eta\big((1+U)\log(2+U)\big).
\]
For fixed $\eta$ and all sufficiently large $X$, the absolute error for
$0<U\leq X$ is at most $X^{\eta/10000}(1+U)$.
\end{lemma}

\begin{proof}
We first impose the congruences $D\mid b$, $G\mid a-rb$ with any
positive integral $D,G$. For $T>0$ put $Y=T/\eta$. Each horizontal or
vertical line has at most ten marked points such that every interval
whose endpoints differ in membership in $TW$ contains a mark.
The ends of the coordinate interval contribute two. Each of the levels
$\eta^2T^4,T^4$ contributes at most four polynomial roots by continuity
and the degree bound. An identically attained level requires no marks
since its truth value is constant. This handles the open lower edge and
closed upper edge without changing the count. See \leanref{BeyondBox/TwistPlanar/Cuts}{107}{horizontal_cuts}
and \leanref{BeyondBox/TwistPlanar/Cuts}{114}{vertical_cuts}.

The rectangle $[0,G)\times[0,D)$ tiles the plane under translation
by this lattice. Round down the second coordinate to a multiple $b$
of $D$, then round down the first in the progression $rb+G\Z$.
This also proves uniqueness. Move every lattice point by the same
vector in the rectangle, first horizontally and then vertically.
The horizontal move affects at most $1+2Y$ integral rows. In any
one row the segments swept out by distinct points are disjoint,
since their starting positions are separated by at least $G$ and
the move has length less than $G$. A change requires a marked point,
so at most ten points per row change. The vertical move has the
same bound. The columns now have first coordinates in a single
translate of $\Z$, and points in one column have separation at
least $D$. Thus the change of count is at most $20(1+2Y)$.

Integrating the translated count over the rectangle gives
$\operatorname{vol}(TW)$, since the intersections with the translated
tiles partition $TW$. Only finitely many tiles can meet the window.
By quartic homogeneity and dilation the volume is $T^2V$.
It follows that the discrepancy from $T^2V/(DG)$ has absolute value
at most $20(1+2Y)$. See \leanref{BeyondBox/TwistPlanar/Crossing}{91}{count_shift} and \leanref{BeyondBox/TwistPlanar/Scaling}{70}{raw_discrepancy}.

Now let $N=\lceil U/\eta\rceil$. Every vector of interest has $b\ne0$,
so its content is at most $N$. Invert over common divisors $e\leq N$,
writing $v=ew$. The new scale is $T=U/e$ and the moduli are
\[
 D=\frac{d^2}{\gcd(d^2,e)},\qquad
 G=\frac{g^2}{\gcd(g^2,e)},\qquad DG=\frac{u^2}{\gcd(u^2,e)}.
\]
This gives \leanref{BeyondBox/TwistPlanar/Content}{104}{content_sum}. The coefficient after removing $U^2V/u^2$
from the main term is the partial sum of
$\mu(e)\gcd(u^2,e)/e^2$. The series is absolutely convergent, and
extending it costs at most $U^2V/N\leq UV$ in the count, since
$\sum_{e>N}e^{-2}\leq 1/N$. Its local factors are $1-p^{-2}$
for $p\nmid u$ and $1-p^{-1}$ for $p\mid u$, yielding the asserted
product by \leanref{BeyondBox/TwistPlanar/Euler}{99}{density_formula}. The remaining error is bounded by
\[
 20\sum_{e=1}^N\left(1+\frac{2U}{e\eta}\right)
 \leq 20\left(N+\frac{2U}{\eta}(1+\log N)\right).
\]
For $U\leq X$ use $N\leq 2X/\eta$ when $X\geq1$, and
$\log X=o(X^{\eta/10000})$. See \leanref{BeyondBox/TwistPlanar/Main}{49}{primitive_discrepancy},
\leanref{BeyondBox/TwistPlanar/TailCost}{89}{cost_eventually} and \leanref{BeyondBox/TwistPlanar/Main}{68}{planar}.
\end{proof}

\begin{lemma}
For $q\geq1$ and $Y>0$, let $R(q)$ count the projective root labels
at modulus $q^2$. Any finite set of primitive integral vectors $v$
with $\|v\|_\infty\leq Y$ and $q^2\mid Q(v)$ has cardinality at most
\[
                 8R(q)(1+Y^2/q^2).
\]
\end{lemma}

\begin{proof}
Assign the vectors to root lattices. In any one lattice, determinants
of pairs are divisible by $q^2$. These two steps use
\leanref{BeyondBox/TwistFrames/Roots}{96}{BeyondBox.TwistFrames.tag_spec} and
\leanref{BeyondBox/TwistFrames/Roots}{107}{BeyondBox.TwistFrames.span_cross}. Cover the vectors by four
charts according to the coordinate of larger absolute value and
its sign. Use this coordinate as denominator. The slopes lie in
$[-1,1]$, and distinct vectors in a chart have distinct slopes by
primitivity and the prescribed sign. Thus each slope gap is at least
$q^2/Y^2$ by the determinant divisibility. There are at most
$1+2Y^2/q^2$ slopes per chart. Summing over charts and roots proves
the claim by \leanref{BeyondBox/TwistPlanar/Crowd}{137}{single_class} and \leanref{BeyondBox/TwistPlanar/Crowd}{161}{crowd}.
\end{proof}

The estimates above supply the lattice and angular bounds for the
short range. They do not use a saving in the first minimum for the
extended conditional range.

\subsection*{The two Euler products for cubic profiles}

We now evaluate the weights for the one-point count. The local notation comes from the density and profile
formulas of \emph{Small Twists}. Lean names in this section have prefix
\href{https://github.com/pissedmf/box-congruences-and-reciprocal-moments/tree/b843a3fbdd6b892d894d463fef1b7af3d9ab2db4/box-congruences-and-moments/lean/BeyondBox/TwistEuler}{\src{BeyondBox.TwistEuler}}.

Write $\ell$ for the number of irreducible factors of the binary
quartic $Q=bG(a,b)$, including the denominator factor. Let $S$ contain
the exceptional primes. For good $p$ write $r_i(p)$ for the number of
roots of factor $i$ and assume $\sum_i r_i(p)\leq4$. Write $R_p(h)$
for the total number of projective roots at modulus $p^{2h}$, $h>0$.
It equals $\sum_i r_i(p)$ at a good prime. At an exceptional prime
the elementary inputs of \leanref{BeyondBox/TwistEuler/LocalData}{26}{Bounds} are
\[
 R_p(1)<p(p+1),\qquad R_p(h+1)\leq p^2R_p(h),\qquad
 \sup_{h\geq1} R_p(h)<\infty .
\]
A profile assigns a positive prime power $p^h$ to one factor at each
of finitely many good primes and records an unsplit power at each
active exceptional prime. Each prime power is used in full. The
modulus and the good labels recover the profile uniquely by
\leanref{BeyondBox/TwistEuler/Assignment}{20}{exists_profile} and \leanref{BeyondBox/TwistEuler/Assignment}{50}{uniqueness_of_m_and_good_indices}.
Labels with zero mass are harmless. The finite region selector
\leanref{BeyondBox/TwistEuler/Selection}{62}{select} uses $m\leq \exp((\delta+L)\log X)$ on a simplex of
radius $L$ with $m_0\leq X^\delta$.

Set
\[
 A_p(0)=1-p^{-2},\quad A_p(h)=(1-p^{-1})p^{-2h}R_p(h)
 \quad(h>0),\qquad z_p=A_p(0)-A_p(1).
\]
The weight $a$ uses $z_p$ at inactive primes, and
$p^h(A_p(h)-A_p(h+1))$ at active primes, splitting the good terms
by replacing the total count by $r_i(p)$. The weight $b_*$ uses $1$
at inactive primes and $p^{-h}R_p(h)$ at active primes with the same
splitting.

\begin{proposition}
For either weight $w$, real $\nu<1$ and $s_i>0$,
\[
 \sum_q w(q)m_0(q)^\nu\prod_i m_i(q)^{-s_i}
   =B_{w,\nu}(\mathbf s)\prod_i\zeta_{K_i}(1+s_i).
\]
Here $K_i$ is the root field, with $\Q$ for a linear factor. The
regular factor has a continuous extension to $\mathbf0$ with strictly
positive value. Consequently the profile constant is
$B_{w,0}(\mathbf0)\prod_i\operatorname{Res}_{s=1}\zeta_{K_i}(s)>0$.
\end{proposition}

\begin{proof}
The exceptional bound at $h=1$ makes $z_p>0$. For good $p$, putting
$u=1/p\leq1/2$ gives
\[
 z_p=(1-u)(1+u-u^2\textstyle\sum_i r_i(p))\geq1/4,\qquad
 |z_p-1|\leq5u^2 .
\]
Hence $U=\prod_p z_p>0$ by absolute log convergence
(\leanref{BeyondBox/TwistEuler/LocalData}{85}{Bounds.initial_pos}). For $a$, extract $U$ and divide each
active coefficient by $z_p$. For $b_*$ take $U=1$ and leave the
coefficients unchanged. At an exceptional prime the lift bound makes
the difference nonnegative and the tilted coefficients are bounded by
a constant depending on $p$ times $p^{-(1-\nu)h}$. Thus the local sum
$G_p$ converges and is positive by \leanref{BeyondBox/TwistEuler/Bad}{64}{Bounds.badTerm_summable}.

At a good prime put $x_i=p^{-1}\exp(-\max(s_i,0)\log p)$, which
extends the expression continuously to all real arguments. Then
\[
 G_p=1+\theta_p\sum_i r_i(p)\frac{x_i}{1-x_i},\qquad
 \theta_p=\frac{(1-u)(1-u^2)}{z_p}\quad\text{for }a,\qquad
 \theta_p=1\quad\text{for }b_* .
\]
We have $0\leq\theta_p\leq4$ and $|\theta_p-1|\leq12u$. The inner sum
is at most $8u$ and differs from $\sum_i r_i(p)x_i$ by at most
$8u^2$. The inequality $|\log(1+y)-y|\leq2y^2$ for $y\geq-1/2$
now gives an error at most $2152u^2$ between $\log G_p$ and
$\sum_i r_i(p)x_i$ (\leanref{BeyondBox/TwistEuler/Good}{81}{Bounds.good_log_error}).

Let $d_{ipj}$ be the residue degrees above $p$ in $K_i$, listed
with one entry per prime ideal. Four slots suffice and unused slots
contribute $1$. The literature inputs in \leanref{BeyondBox/TwistEuler/Dedekind}{29}{Dedekind} are the usual
Euler product with factors $(1-x_i^{d_{ipj}})^{-1}$ for positive
degrees, and the equality between the number of degree-one entries
and $r_i(p)$ at good $p$. The latter follows from Dedekind--Kummer
away from the discriminant. For each positive degree $d$,
\[
 |\log(1-x_i^d)+\mathbf{1}_{d=1}x_i|\leq4u^2 .
\]
This follows from the same logarithm inequality and $x_i^d\leq u^2$
for $d\geq2$. The linear terms therefore cancel in
\[
 \Delta_p=\log G_p+\sum_{i,j:\ d_{ipj}>0}\log(1-x_i^{d_{ipj}}).
\]
The bound $|\Delta_p|\leq(2152+16\ell)u^2$ at good primes and the
finite exceptional set give uniform convergence. Consequently
$B_{w,\nu}=U\exp(\sum_p\Delta_p)$ is continuous and positive
(\leanref{BeyondBox/TwistEuler/Correction}{84}{PoleData.continuous_regular}, \leanref{BeyondBox/TwistEuler/Correction}{89}{PoleData.regular_pos}).

To recover the original sum, take a finite set of primes and a finite
set of local choices including the inactive choice. Finite
distributivity identifies the sum over this rectangle with the product
of the corresponding local sums. Every finite collection of profiles
lies in a rectangle. Nonnegativity bounds each finite subsum by the
limiting product. Conversely, exhausting the local choices first gives
every finite product as a lower bound on the total sum. This proves
\leanref{BeyondBox/TwistEuler/Products}{72}{euler_sum}. Assignments at nonprimes and forbidden exceptional
labels have zero coefficient, so removing them leaves the sum unchanged.
The factorization follows from \leanref{BeyondBox/TwistEuler/Series}{64}{Bounds.series_of_product} and
\leanref{BeyondBox/TwistEuler/Global}{43}{PoleData.product}. Mathlib's class number formula supplies the
positive simple pole limit via \leanref{BeyondBox/TwistEuler/Dedekind}{39}{pole_limit}. Taking $\nu=0$ and
$\nu=1/2$ gives the two laws required by \leanref{BeyondBox/TwistEuler/Main}{68}{profiles}.
\end{proof}

For the two standard field inputs see A.~V.~Sutherland, MIT 18.785
(2021), \emph{Lecture 6}, Theorem 6.14,
\url{https://math.mit.edu/classes/18.785/2021fa/LectureNotes6.pdf},
and \emph{Lecture 19}, the Dedekind zeta Euler product,
\url{https://math.mit.edu/classes/18.785/2021fa/LectureNotes19.pdf}.

\subsection{From the moving height test to the profile census}

In the proposed one-point formula, count the rational directions before
passing to distinct twists. Let $A(X)$ denote this direction count
with $0<\widehat h\le(1/8+\alpha)\log d$ and $0<d\le X$ squarefree.
Fix a nonsingular cubic and $0<\alpha\le 1/8$. Use the profile labels
of the directional sieve. The following construction is
\leanref{BeyondBox/TwistCensus/Main}{72}{BeyondBox.TwistCensus.physical}.

For a primitive pair $v=(a,b)$ with $Q(v)>0$ put $Q(v)=dm^2$,
where $d$ is squarefree. Then $b\ne0$ and the direction $a/b$ gives
a point with ordinate $m/b^2$ on $E_d$. Conversely, clearing the
denominator of the square in a rational point gives the same integer
factorization. Each reduced direction has exactly two vector
representatives, obtained by choosing the sign of the denominator.
The equality for positive heights is
\leanref{BeyondBox/TwistCensus/Count}{82}{BeyondBox.TwistCensus.twice}. The canonical height comparisons
of \leanref{BeyondBox/TwistAsymptotic/Count}{42}{BeyondBox.TwistAsymptotic.height_data} and
\leanref{BeyondBox/TwistAsymptotic/Count}{47}{BeyondBox.TwistAsymptotic.height_upper} bound its difference
from $\frac12\log H(v)$ by a constant $c$, where
$H(v)=\max(|a|,|b|)$. Consequently every excluded nonpositive height
lies in the single finite box $H\le e^{2c}$. Even after including
these vectors the count is $2A(X)+O(1)$, uniformly in $X$.

The moving test implies
\[
 H(v)\le e^{2c}d^{1/4+2\alpha},\qquad
 m\le (1+|A|+|B|)^{1/2}e^{4c}d^{4\alpha}.
\]
Here the second assertion uses $dm^2=Q(v)\le(1+|A|+|B|)H(v)^4$.
In particular $H(v),m\ll\sqrt d$. For any fixed $\eta>0$ and
sufficiently large $X$, the second estimate places every vector
in the enlarged profile simplex with logarithmic budget $4\alpha+\eta$.
Assign it to the profile of its actual root modulo $m^2$.
This assignment is single valued, so the sum of the profile counts
equals the vector count.

To verify the packing estimate take either $Y=X$ or $Y=\eta^2 X$,
and put $x=\sqrt Y$ and $U^2=xm$. For a fixed root, every determinant
of two vectors in its span is divisible by $m^2$. Split according to
the sign of $b$ and a coordinate of largest absolute value, fixing
a rule for ties. Within each of the four classes distinct vectors
give distinct directions. The absolute difference of their slopes
equals the absolute determinant divided by the product of their
heights. In $H<U$ these slopes lie in $[-1,1]$ and have spacing
at least $m^2/U^2$. This costs $O(1+x/m)$ per root.

In $R\le H<2R$ with $R\ge U$, normalize each vector to the unit
square boundary by dividing by $H$. There $|Q|\le U^4/R^4$.
The finite cover in \leanref{BeyondBox/TwistAsymptotic/Cusp}{95}{BeyondBox.TwistAsymptotic.Cusp.cover}
gives finitely many linear forms $b$ or $a-rb$, each with its own
bound $O(U^4/R^4)$ on the corresponding patch. Two normalized
vectors on one patch have determinant $O(U^4/R^4)$ by expanding
in that linear form. In each slope chart this bounds the diameter
while the spacing is at least $m^2/(4R^2)$. This proves the annular
bound $O(1+U^4/(m^2R^2))$ in
\leanref{BeyondBox/TwistCensus/Arc}{92}{BeyondBox.TwistCensus.Fan.arcs}. Both constants are uniform
in $m$ and $Y$.

Finally choose the initial finite box large enough to contain the
moving test and the real cutoff $H\le U/\eta$ for $Y=X$.
Since $U^4=Xm^2$, the latter window with $\eta^2 X<d\le X$
is exactly the primitive region $\eta^2 U^4<Q\le U^4$,
$H\le U/\eta$, with the prescribed exact square part and root label.
The profile structure and its Euler weights enter separately.

\paragraph{Identifying the linear factors.}
A polynomial B\'ezout identity with the derivative proves separability
of $x^3+Ax+B$ over $\Q$ when $4A^3+27B^2\ne0$.
The monic irreducible factors occur once and their degrees sum to three.
Thus there is at most one nonlinear factor. Add the denominator branch,
represented by $(1,0)$, to the reduced primitive pairs for the rational
roots. Exclude primes dividing the discriminant or a determinant of two
distinct branch representatives. The remaining primes distinguish the
branches in the projective root set, since equal root labels force
the determinant to be divisible by $p^2$.

Assign each such branch its own color, and assign all remaining roots
the color for the nonlinear factor. When all factors are linear the
four distinct colors already exhaust the projective root set, by the
degree bound and simple lifting. Reduction from modulus $p^{2h}$
to modulus $p^2$ is injective on projective roots at a good prime.
For the affine roots this follows from uniqueness of the simple lift
modulo $p^{2h}$ of a root modulo $p$. The point at infinity is distinct
in the other chart. Consequently, if the reduced color is that of a
branch vector $w$, the full root is also the root of $w$. Its entire
span satisfies $p^{2h}\mid\det(v,w)$, with nonzero determinant when
$Q(v)>0$. These are the required integral linear forms in
\leanref{BeyondBox/TwistCensus/Branches}{93}{BeyondBox.TwistCensus.Branch.colors}. The local root count for
each linear color is one. The possible remaining color has count
equal to the affine root count modulo $p$ less the number of rational
roots, as in \leanref{BeyondBox/TwistCensus/DegreeOne}{30}{BeyondBox.TwistCensus.Branch.residual_count}.

\paragraph{Constructing the short one-point sieve.}
Let $G(a,b)=a^3+Aab^2+Bb^3$, $Q(a,b)=bG(a,b)$ and
$4A^3+27B^2\ne0$. Use the labels of the irreducible factors of
$Q$ from the moving-height census. Let $\ell$ be their number,
$j$ the number of linear labels and $c_a$ the positive residue
constant of the exact profile weight. Write
\[
  K_E=\frac{\operatorname{vol}\{(x,y)\in\R^2:0<Q(x,y)\le1\}\,c_a}{2j}.
\]
The following construction supplies the profiles, rows, and all
short-range estimates for the directional sieve.

\begin{proposition}
Assume the degree-one prime counts and Dedekind Euler products in
\leanref{BeyondBox/TwistEuler/Dedekind}{29}{TwistEuler.Dedekind} for the branch labels. Then $K_E>0$ and
for $0<\alpha\le1/88$ the count of rational directions divided by
$\sqrt X(\log X)^\ell$ tends to $jK_EP_E(4\alpha)$. With the
uniform surface theorem in \leanref{BeyondBox/TwistAsymptotic/Salberger}{61}{TwistAsymptotic.UniformSurfaceBound}
one has
\[
 N_\alpha(X)\sim K_EP_E(4\alpha)\sqrt X(\log X)^\ell.
\]
For every fixed $\alpha>0$ the quotient of $N_\alpha(X)$ by
$\sqrt X(\log X)^{\ell-1}$ tends to infinity under the same inputs.
\end{proposition}

\begin{proof}
For a primitive vector, $\gcd(b,G(a,b))=1$ follows by reduction
modulo $b$. If $u^2\mid Q(a,b)$ there is a unique factorization
$u=dg$ with $(d,g)=1$, $d^2\mid b$ and $g^2\mid G(a,b)$.
Inverting $b$ modulo $g^2$ gives a unique $0\le t<g^2$ with
\[
 t^3+At+B\equiv0\pmod {g^2},\qquad a\equiv tb\pmod {g^2}.
\]
The pair $(d,t)$ specifies the lattice. At a divisor $m\mid u$
the new infinity component is $(d,m)$ and the affine residue
reduces to the complementary square modulus. The Chinese remainder
theorem therefore multiplies the counts even after imposing
separate restrictions at each prime.
\leanref{BeyondBox/TwistFrames/CRT}{59}{BeyondBox.TwistFrames.down_surjective}
\leanref{BeyondBox/TwistFrames/Constrained}{78}{BeyondBox.TwistFrames.restricted_factorization}

Fix a profile $q$ with modulus $m$ and let $N_p(h)$ count the
compatible roots at $p^{2h}$. A prime in the good support of $q$
must have its specified label after reduction. At all other primes
the root is unrestricted. Put $L_q(k)$ equal to the set of compatible
roots at $(mk)^2$. For $h>0$ set
\[
 A_p(h)=\frac{N_p(h)}{p^{2h}(1+1/p)},\qquad A_p(0)=1,
 \qquad z=\prod_p(1-p^{-2}).
\]
After the dilation $U=X^{1/4}\sqrt m$, the normalized primitive
mass for $k$ is
\[
 W_q(k)=mz\prod_{p\mid mk}A_p(v_p(mk)).
\]
Writing $h_p=v_p(m)$, put $\rho_p=A_p(h_p+1)/A_p(h_p)$, with
zero ratio if the denominator vanishes. In the latter case every
lift is empty by reduction. For squarefree $k$ we have
$W_q(k)=W_q(1)\prod_{p\mid k}\rho_p$. The prime-power estimates
give $\rho_p=O(p^{-2})$ outside a fixed finite set for each $q$.
They also give
$|L_q(k)|\ll_\eps |L_q(1)|k^\eps$ uniformly in $q$, by allowing
a bounded factor at each distinct prime of $k$. Hence the masses
are summable. At each prime,
$(1-p^{-2})A_p(h)=(1-1/p)p^{-2h}N_p(h)$ for $h>0$.
Taking the difference at $h_p$ and $h_p+1$ gives exactly the
local weight of the profile, including the unrestricted case
$h_p=0$. Thus
\[
 W_q(1)\prod_p(1-\rho_p)=a(q),\qquad |L_q(1)|=m b(q).
\]
\leanref{BeyondBox/TwistFrames/Exact}{57}{BeyondBox.TwistFrames.Colors.exact_density}

In the cut-off window take primitive signed vectors with
$m^2\mid Q$ and profile $q$ at $m$. Within the row for $k$, a
fixed compatible residue gives exactly the section of its lattice
in the real window. Compatibility under reduction proves both
inclusions. Apply the planar estimate to each section with the
short-range parameter $\lambda=1$.

For the discarded events, a fixed vector determines the label
once $m$ is given. Both $m$ and $k$ divide $|Q|$, so the
multiplicity is at most $\tau(|Q|)^2$. Here $|Q|\le X^2$ and
the height is at most $Y/\eta$ with $Y=X^{1/4+2\alpha}$.
For $s^2$ dividing either coprime factor $|b|$ or $|G|$, the
projective determinant spacing bound gives at most
$8\,\#\mathcal R(s)(1+(Y/\eta)^2/s^2)$ distinct vectors, where
$\mathcal R(s)$ is the root set at $s^2$. For fixed $\eta$, the
divisor count and the root count are subpower. Absorbing them and
the window constants costs at most $X^{\eta/10000}$ for sufficiently
large $X$. The two factors are bounded by the height and a fixed
multiple of its cube respectively. These are the hypotheses of
the short discarded-row estimate.
\leanref{BeyondBox/TwistFrames/Discard}{58}{BeyondBox.TwistFrames.Colors.short_data}

The moving-height census now gives the frames for every sufficiently
small $\eta$ and then every sufficiently large $X$. The factor $2$
in $K_E$ accounts for the two signed representatives. Apply the
directional limit and the passage from occupied directions to
distinct twists, including its one-sided limit at $1/88$.
Monotonicity at any smaller positive shift gives the divergence.
\leanref{BeyondBox/TwistFrames/Main}{58}{BeyondBox.TwistFrames.actual_directional}
\leanref{BeyondBox/TwistFrames/Main}{64}{BeyondBox.TwistFrames.actual_short_one_point}
\leanref{BeyondBox/TwistFrames/Main}{70}{BeyondBox.TwistFrames.actual_cubic_scale_divergence}
\end{proof}

The field inputs are the ones discussed with the Euler products,
as in A.~V.~Sutherland,
\href{https://math.mit.edu/classes/18.785/2021fa/LectureNotes6.pdf}{MIT 18.785, Lecture 6}
and
\href{https://math.mit.edu/classes/18.785/2021fa/LectureNotes19.pdf}{Lecture 19}.
The surface input is the specialization described with the
collision estimate from
\href{https://doi.org/10.1112/plms.12508}{P.~Salberger, Theorem 0.5}.

\subsection{Projecting independent pairs to directions}

Put $c=1/8+\alpha>0$ and $T_d=c\log d$. Assume the fixed Kummer geometry,
the truncated height inequality and the uncut parameter data for each
surviving cover. On each rational twist subgroup assume the affine point
description, integral free coordinates $q$ with torsion kernel and the
canonical multiplication law. For the last two standard inputs see the
\href{https://web.math.princeton.edu/~shouwu/teaching/RatP.pdf}
{Princeton notes on rational points, Theorems 4.1 and 4.3}.

Let $P_X$ be the ordered independent pairs of height at most $c\log X$
on the positive twists through $X$. Finite Kummer support, at most two
simultaneous signs per parameter, and the uncut estimate
$O(X^{1/(g+1)})$ with $g\ge2$ give $|P_X|\ll X^{1/3}$.
Let $U_X$ be the image under
$(d,P,Q)\mapsto ((d,x(P)),x(Q))$. Thus $|U_X|\le |P_X|$.
See \leanref{BeyondBox/TwistProjection/Estimate}{38}{BeyondBox.TwistProjection.estimate} and
\leanref{BeyondBox/TwistProjection/Estimate}{68}{BeyondBox.TwistProjection.charged_le}.

Suppose an eligible $x(P)$ on twist $d$ does not occur in the first
slot of $U_X$. Then $q(P)\ne0$. Every point $Q$ of height at most
$T_d$ has $q(Q)$ collinear with $q(P)$. Otherwise a nonzero
two-by-two minor excludes an integral relation modulo torsion.
Both affine ordinates are then nonzero and the actual points form an
ordered pair in $P_X$ since $d\le X$. This charges the omitted direction.
See \leanref{BeyondBox/TwistProjection/Charge}{32}{BeyondBox.TwistProjection.Coordinates.charge}.

Take the full preimage of the rational line. Project onto a coordinate
nonzero at $q(P)$ and divide by a generator of the resulting subgroup
of $\Z$. The normalized map is onto $\Z$ with the same torsion kernel.
Outside finitely many twists this kernel consists of infinity and the
rational branches, by finiteness of twists with affine torsion away from
the branches. All these labels are killed by two, so the multiplication
law gives invariance under translation by them. A nonzero free coordinate
forces positive height since otherwise all positive multiples would give
distinct directions in one bounded rational height box.

Every cutoff $T_d/k^2$ for $k\ge1$ uses the same subgroup. Thus the
signed-line lemma supplies its primitive generator and unsigned
multiplicity formula. This proves the alternative required by
\leanref{BeyondBox/TwistAsymptotic/Coefficient}{46}{BeyondBox.TwistAsymptotic.PairInput} for sufficiently large $d$.
See \leanref{BeyondBox/TwistProjection/Main}{46}{BeyondBox.TwistProjection.PairData.input}.

\subsection*{Ordinary minima in the longer one-point range}

Write $Q(a,b)=b(a^3+Aab^2+Bb^3)$ and $H(a,b)=\max(|a|,|b|)$.
For primitive $v$ with $Q(v)\ne0$ let $w(v)$ be the largest positive
integer whose square divides $|Q(v)|$. Set $w(v)=0$ otherwise.
The sign matters because a shortest vector can have negative quartic
value. Conditional on (V) and the line and diagonal presentations of
the radical estimate, for $R,Y\ge1$ we have
\[
 \#\{v\in\Z^2:H(v)\le R,\ w(v)\ge Y\}
 \ll_{A,B,\eps} R^\eps(1+R^2/Y).
\]
Indeed the separable cubic, padded to degree four, has the extra
boundary point at infinity. Its binary value at the rational argument
$a/b$ is exactly $Q(a,b)$ because the two primitive representatives
differ by sign. Recording the sign of $b$ gives an injection into two
copies of the projective argument family, preserving the height and
square part. Apply \leanref{BeyondBox/TwistKummer/Main}{30}{BeyondBox.TwistKummer.square_estimates}.
\leanref{BeyondBox/TwistLong/Box}{47}{BeyondBox.TwistLong.box}

For a root of modulus $u^2$ write $u=dg$ with $(d,g)=1$ and
$t^3+At+B\equiv0\bmod g^2$. Reducing $(b,a-tb)$ modulo
$(d^2,g^2)$ gives at most $u^2$ labels on $\{0,\ldots,u\}^2$.
Two equal labels give a nonzero difference in the lattice of height
at most $u$. Hence its shortest height $\lambda$ satisfies
$1\le\lambda\le u$.
\leanref{BeyondBox/TwistLong/Minima}{86}{BeyondBox.TwistLong.lam_upper}

Write a shortest vector as $ev$ with $e>0$, $v=(a,b)$ primitive.
For an ordinary root assume $Q(v)\ne0$. We have $d^2\mid eb$ and
$g^2\mid e(a-tb)$. The cubic factor satisfies
\[
 a^3+Aab^2+Bb^3=(a-tb)(a^2+tab+(t^2+A)b^2)
                  +(t^3+At+B)b^3.
\]
Multiplying by $e$ and combining the two coprime divisibilities
gives $u^2\mid eQ(v)$. If $|Q(v)|=D w(v)^2$ with $D$ squarefree,
then $u^2\mid D(ew(v))^2$, so $u\mid ew(v)$.
\leanref{BeyondBox/TwistLong/Content}{56}{BeyondBox.TwistLong.modulus_divides}
\leanref{BeyondBox/TwistLong/Content}{87}{BeyondBox.TwistLong.square_bound}

For fixed $e,v$ set $N=e|Q(v)|$. In the retained range
$u\le\sqrt X$,
\[
  1\le N\le |Q(ev)|\le (1+|A|+|B|)H(ev)^4\ll_{A,B} X^2 .
\]
The full modulus parameter $u$ and the marked divisor $k$ in $u=mk$
both divide $N$. Once those are given, the remaining label is a
projective root at $u^2$. Applying the divisor and projective root
estimates with sufficiently small exponents makes the number of labels
at most $X^{\eta/10000}$ for each fixed $\eta>0$ and large $X$.
This supplies the ordinary vectors and their multiplicities for the
reciprocal-minimum argument.
\leanref{BeyondBox/TwistLong/Multiplicity}{89}{BeyondBox.TwistLong.multiplicity}
\leanref{BeyondBox/TwistLong/Main}{47}{BeyondBox.TwistLong.minima}

\subsection*{Retaining the first minimum in the primitive count}

For the extended range,
let $W$ be the region $\eta^2<Q(p)\leq1$, $\eta\|p\|_\infty\leq1$
of area $V$, where $Q(x,y)=y(x^3+Axy^2+By^3)$. The root lattice
$\Lambda$ has congruences $d^2\mid b$, $g^2\mid a-rb$ with
$dg=u$ and $(d,g)=1$. Write $\lambda$ for its first minimum in the
sup norm. We have $1\leq\lambda\leq u$ by
\leanref{BeyondBox/TwistLong/Minima}{78}{BeyondBox.TwistLong.one_le} and
\leanref{BeyondBox/TwistLong/Minima}{86}{BeyondBox.TwistLong.lam_upper}. The following argument is formalized in
\href{https://github.com/pissedmf/box-congruences-and-reciprocal-moments/tree/b843a3fbdd6b892d894d463fef1b7af3d9ab2db4/box-congruences-and-moments/lean/BeyondBox/TwistMinimum}{\src{BeyondBox.TwistMinimum}}.

\begin{lemma}
For each fixed $0<\eta<1$, all sufficiently large $X$, all $u\leq X$
and all $0<U\leq X$, the primitive count in $\Lambda\cap UW$ with
both signs differs from
\[
 \frac{U^2 V}{u^2}\prod_p(1-p^{-2})\prod_{p\mid u}(1+p^{-1})^{-1}
\]
by at most $X^{\eta/10000}(1+U/\lambda)$.
\end{lemma}
\begin{proof}
Consider first any lattice with $D\mid b$, $G\mid a-rb$ and minimum at
least $L>0$. Put $\Delta=DG$. A shortest vector $v$ has coprime
coordinates in the basis $(G,0),(rD,D)$ and hence extends to a basis
$v,w$ by B\'ezout. By translating $w$ by a multiple of $v$ we can
make its coordinate along the largest component of $v$ at most
$H(v)/2$ in absolute value. The determinant equation gives
\[
 H(v)H(w)\leq\Delta+H(v)^2/2\leq\Delta+H(v)H(w)/2.
\]
Thus $H(w)\leq 2\Delta/L$. In basis coordinates the preimage of $TW$
lies in the square of radius $4T/(\eta L)$ by the inverse matrix
formula. Its area is $T^2V/\Delta$. Along any coordinate line there
are at most twelve marks witnessing membership changes, eight from
the two quartic levels and four from the original square. The unit
translation argument gives an error at most
$24(1+8T/(\eta L))$. See \leanref{BeyondBox/TwistMinimum/Reduction}{68}{short_basis} and \leanref{BeyondBox/TwistMinimum/Transform}{105}{raw}.

In the content inversion at $e$ put $h=\gcd(e,u^2)$.
The new moduli are $d^2/\gcd(d^2,e)$ and $g^2/\gcd(g^2,e)$.
Multiplying a point of this reduced lattice by $h$ returns it to
$\Lambda$, so we may take $L=\lambda/h$, $T=U/e$ and
$\Delta=u^2/h$. If $T/\eta\geq L$ the error is at most
$(216/\eta)(U/\lambda)(h/e)$. Otherwise there are no points, and
the main term alone is at most $V(U/\lambda)(h/e)$ since
$T\lambda\leq u^2$. This is \leanref{BeyondBox/TwistMinimum/Local}{95}{local_error}.

Take the extended cutoff $N=\lceil U\lambda/\eta\rceil$.
It includes every possible content, and the Euler tail costs
at most $U^2V/N\leq VU/\lambda$. The injection
$e\mapsto(h,e/h)$ gives
\[
 \sum_{e\leq N}\frac{\gcd(e,u^2)}{e}
 \leq \tau(u^2)(1+\log N).
\]
Since $N\leq X^4$ for large $X$, the divisor bound and logarithmic
growth absorb this factor and all fixed constants. See
\leanref{BeyondBox/TwistMinimum/Weight}{22}{sum_weight}, \leanref{BeyondBox/TwistMinimum/Weight}{66}{weight_eventually}, \leanref{BeyondBox/TwistMinimum/Main}{35}{primitive} and
\leanref{BeyondBox/TwistMinimum/Main}{63}{planar}.
\end{proof}

\paragraph{First minima and the extended one-point count.}
Keep the integral cubic, nonzero discriminant, and coefficient $K_E$
of the short one-point construction. Assume the truncated height
inequality (V), in the form of the
\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/lean/OAI/NumberTheory/Vojta/Statements.lean}{OpenAI truncated height statement},
and the fixed binary geometric data of
\leanref{BeyondBox/TwistLong/Presentation}{41}{BeyondBox.TwistLong.Presentation}.

\begin{proposition}
For every fixed $\alpha>0$ and $\eps>0$,
$N_\alpha(X)=O(X^{1/2+\eps})$. Suppose also that the branch fields
have the degree-one counts and Euler products in
\leanref{BeyondBox/TwistEuler/Dedekind}{29}{BeyondBox.TwistEuler.Dedekind}. Then for $0<\alpha\le1/8$
the normalized direction count tends to $jK_EP_E(4\alpha)$.
With the additional Kummer, parameter, and group data in
\leanref{BeyondBox/TwistProjection/Main}{25}{BeyondBox.TwistProjection.PairData}, this gives
\[
 N_\alpha(X)\sim K_EP_E(4\alpha)\sqrt X(\log X)^\ell.
\]
\end{proposition}

\begin{proof}
The positive squarefree label $d$ of a rational direction $x$ is
determined by the positive quartic value at its primitive
representative, since that value is $d$ times the square of its
full square part. Thus the map $(d,x)\mapsto x$ embeds the labelled
parameters into the rational arguments of the homogenized cubic in
degree four. It preserves the height and the absolute polynomial
value. The radical density inequality for these arguments therefore
pulls back to the labelled parameters, with unchanged constants.
The quartic upper bound gives the first assertion.
\leanref{BeyondBox/TwistExtended/Upper}{50}{BeyondBox.TwistExtended.parameter_density}
\leanref{BeyondBox/TwistExtended/Upper}{64}{BeyondBox.TwistExtended.actual_upper}

For the longer sieve use $k\le X^{\eta/20}$, $u=mk$ and the actual
sup-norm first minimum $\lambda$ of the lattice at the projective
root $r$ modulo $u^2$. The primitive planar result gives the required
error $X^{\eta/10000}(1+U_m/\lambda)$ for each root, while the
normalized masses and lifts are unchanged. The retained rows satisfy
$u\le\sqrt X$. A triple $(u,k,r)$ recovers its row because $m=u/k$
and the reduction of $r$ at $m$ determines the profile.

It remains to exclude zero values of $Q$ in the argument with first
minima. Suppose $w\ne0$ lies in the lattice and $Q(w)=0$. Then $w$
is parallel to a primitive rational branch vector $z_i$. This includes
the branch at infinity when its second coordinate vanishes. A
B\'ezout relation for the coordinates of $z_i$ gives $w=c z_i$
with integral $c$. Fix a good prime power $p^h\parallel m$ assigned
to a label different from $i$. Reduction of the lattice at $p^h$
and the branch lattice of $z_i$ give distinct projective roots
at $p^{2h}$. The vector $w$ lies in both lattices. If one root
is at infinity, the two congruences force both coordinates of $w$
to vanish modulo $p^{2h}$. Otherwise the affine residues differ
by a unit modulo $p$, by uniqueness of lifting at a good prime.
Subtracting the two congruences again forces both coordinates to
vanish modulo $p^{2h}$. Multiplication over these primes gives
\[
  \left(\frac{m}{m_0m_i}\right)^2\mid w_1,\qquad
  \left(\frac{m}{m_0m_i}\right)^2\mid w_2.
\]
Thus if $H(w)\le\lambda$ the row is exceptional, since
$m^2\le\lambda(m_0m_i)^2$. This proves the required exclusion
for every ordinary row. The directional sieve handles the exceptional
ones by the strict linear face inequality.
\leanref{BeyondBox/TwistExtended/Intersection}{35}{BeyondBox.TwistExtended.intersection}
\leanref{BeyondBox/TwistExtended/Exclude}{36}{BeyondBox.TwistExtended.ordinary_nonzero}
\leanref{BeyondBox/TwistExtended/Regular}{27}{BeyondBox.TwistExtended.regular_rows}

For the remaining shortest vectors use the square part of $|Q|$
on primitive vectors with nonzero value and weight zero elsewhere.
This treats both signs and prevents nonprimitive multiples from
entering the height estimate. On discarded rows the vectors are
primitive with positive value, so this same weight equals their
actual square part. Each vector occurs at most $\tau(|Q|)^2$ times
as in the short construction. Applying the minimum and square-part
bounds and then the directional limit proves the second assertion
with the same local constant. Finally the projected independent-pair
estimate and the integral free-line argument give the passage to
distinct twists.
\leanref{BeyondBox/TwistExtended/Discard}{26}{BeyondBox.TwistExtended.long_data}
\leanref{BeyondBox/TwistExtended/Main}{38}{BeyondBox.TwistExtended.extended_directional}
\leanref{BeyondBox/TwistExtended/Main}{47}{BeyondBox.TwistExtended.actual_extended_one_point}
\end{proof}

The binary and Kummer presentations, local parameter data and
integral Mordell--Weil coordinates remain explicit inputs to this
implication. The formal statement of (V) is itself a hypothesis.

\subsection*{Small twists. From directions to occupied rows}

Let $f(T)=T^3+AT+B$ be separable, $G(a,b)=a^3+Aab^2+Bb^3$
and $Q(a,b)=bG(a,b)$. A row is a positive squarefree $d\le X$.
In a row take the rational $x$ for which $d y^2=f(x)$ with $y\in\Q$
and
\[
 0<\widehat h_d(x)\le(1/8+\alpha)\log d.
\]
Write $\mathcal A_\alpha$ for the total number of entries and $N_\alpha$
for the number of occupied rows. The model takes the normalized duplication limit on the rational
$x$-line. The height comparison bounds the numerator and positive
denominator of $x$ in lowest terms and gives a finite row. The results below distinguish algebraic and analytic
implications from the arithmetic inputs needed to apply them.

\paragraph{The unrestricted volume.}
Let $Z=vG(t,u^2v)$ and $c>0$. For every real $A,B$ and $\alpha\ge0$,
the region in $u,v>0$ defined by
\[
 0<Z\le1,\qquad
 |t|,u^2v\le Z^{1/4+2\alpha},\qquad u\le c Z^{4\alpha}
\]
has infinite three-dimensional Lebesgue measure.
\leanref{BeyondBox/TwistAsymptotic/Volume}{65}{BeyondBox.TwistAsymptotic.proposed_volume_infinite}

\begin{proof}
Choose $x_0$ with $f(x_0)=3/8$ by the intermediate value theorem.
Put $t=rx$, $u=r^2s$, $v=z/r^3$ for $r>0$.
Then $Z=zG(x,s^2z)$ is independent of $r$. At $(x,s,z,r)=(x_0,1,1,0)$
the inequalities $1/4<Z<1/2$, $|rx|,rs^2z<Z^{1/4+2\alpha}$ and
$r^2s<c Z^{4\alpha}$ are strict.
Continuity gives a common
$0<\delta\le1$ such that these inequalities hold whenever each coordinate
increases from its central value by less than $\delta$. For each
$r=\delta/2^{n+1}$, $n=0,1,\ldots$, this gives a rectangular box of
side lengths $r\delta,r^2\delta,\delta/r^3$ inside the region.
Their $u$-intervals are pairwise disjoint. Each has measure $\delta^3$,
so countable additivity proves the assertion.
\end{proof}

This concerns the unrestricted volume in J.~Petit,
\emph{On the number of quadratic twists with a rational point of almost minimal height},
\url{https://arxiv.org/pdf/2004.02500v3}, Section~3.3, pp.~16--19,
with $c=\sqrt{C_0}$. An extra logarithm in the discrete problem requires
a separate counting argument. The comparison below uses the cubic factor
count on p.~3 of that version.

\paragraph{Height and branch multiplicity.}
Let $D$ denote the homogeneous duplication pair
\[
 \bigl(a^4-2Aa^2b^2-8Bab^3+A^2b^4,\ 4Q(a,b)\bigr).
\]
The height used in the count is
$\tfrac12\lim_n4^{-n}h(D^n(x,1))$. The uniform one-step height defect
gives $|\widehat h_d(x)-\tfrac12\log H(x)|\le C_E$ by a geometric sum.
Here $H(a/b)=\max(|a|,b)$ in lowest terms.
For a rational root $r$ write
\[
 T_r(x)=\frac{rx+2r^2+A}{x-r},\qquad c_r=3r^2+A\ne0.
\]
Expanding and eliminating $B=-r^3-Ar$ gives
$(x-r)^4D(T_r(x),1)=c_r^2D(x,1)$.
The projective heights agree from the first iterate on. A root lands
at infinity in one step. If $T_r(x)=x$, the identity
\[
 D_1(x,1)-rD_2(x,1)=(x^2-2rx-2r^2-A)^2
\]
shows that two steps suffice. Both types have height zero.
This supplies the height hypotheses for the concrete count.
\leanref{BeyondBox/TwistAsymptotic/HeightLaw}{50}{BeyondBox.TwistAsymptotic.canonical_data}
\leanref{BeyondBox/TwistAsymptotic/Count}{52}{BeyondBox.TwistAsymptotic.occupied_iff}

The coordinate $T_r(x)$ has ordinate $c_ry/(x-r)^2$ on the same twist.
If $T_r(x)=T_s(x)$ for distinct roots, elementary subtraction gives
$f(-r-s)=0$ and $T_{-r-s}(x)=x$. This cannot happen at positive height.
Consequently every occupied row has at least $w=1+\#\{r\in\Q:f(r)=0\}$
entries. This also equals the number $j$ of rational linear factors of
$Q$, since the finite linear factors are precisely $T-r$.
\leanref{BeyondBox/TwistAsymptotic/Orbit}{59}{BeyondBox.TwistAsymptotic.orbit_card}
\leanref{BeyondBox/TwistAsymptotic/Factors}{78}{BeyondBox.TwistAsymptotic.linear_factors_card}

\paragraph{Short-range collision bound.}
Writing $x=a/b$ in lowest terms with $b>0$, we have
$Q(a,b)=d(b^2y)^2=dm^2$ with $m$ a positive integer.
Indeed the squared reduced denominator of $b^2y$ divides squarefree $d$.
The height comparison gives $H(x)\ll d^\beta$ with
$\beta=1/4+2\alpha$, whence $m\ll d^{4\alpha}$ by the quartic bound.
Two entries from one row with fixed square parts $m,m'$ give
\[
 [a:b:a':b']=[x:1:zy:z],\quad
 Q(zy,z)=u^2Q(x,1),\quad z=b'/b,\quad y=a'/b',\quad u=m'/m.
\]
Here $y$ denotes the second direction. Its projective chart recovers
both directions, and the first in lowest terms together with $m$
recovers $d$.

On a rational line through this point choose a second vector $(p,0,q,r)$.
If $p=0$, the quartic $Q(zy+tq,z+tr)$ would be constant and nonzero.
First setting $t=-z/r$ rules out $r\ne0$, then the cubic coefficient
rules out $q\ne0$. Thus $p\ne0$, and the line gives a linear graph
$M$ with $Q(Mv)=u^2Q(v)$.
If infinity maps to a finite root $r$,
postcompose with the homogeneous matrix of $T_r$, whose quartic
multiplier is $c_r^2$. We now have
$Q(pt+q,d)=v^2 f(t)$ with $v\ne0$. Comparing the cubic and quadratic
coefficients gives $dp^3=v^2$ and $q=0$.
For $B\ne0$ the constant term gives $d^4=v^2$, so $p=d$.
For $B=0$, separability gives $A\ne0$ and the linear term gives
$p^2=d^2$. The square multiplier excludes $p=-d$.
Therefore $y=x$ or $y=T_r(x)$.
\leanref{BeyondBox/TwistAsymptotic/Lines}{82}{BeyondBox.TwistAsymptotic.line_rigid}

The two partial derivatives of $Q$ can vanish together away from the
origin only if $4A^3+27B^2=0$. Indeed for $b\ne0$ their vanishing implies
$Ab^2=-3a^2$ and $Bb^3=2a^3$. This proves smoothness in both blocks.
We use as input P.~Salberger, \emph{Counting rational points on
projective varieties}, Theorem~0.5,
\url{https://doi.org/10.1112/plms.12508}.
At height $P$ the surface has $O(P^{3/2}\log^4 P)$ points off all lines
and a bounded number of exceptional lines, uniformly in the coefficients.
If two distinct rational chart points are on any one geometric line,
their span supplies the rational line just considered. Thus discarding
only the rational-line coincidences adds at most one point per
exceptional line.
\leanref{BeyondBox/TwistAsymptotic/Salberger}{68}{BeyondBox.TwistAsymptotic.salberger_of_uniform}

Picking one direction in each occupied row leaves at most $w$ entries
on its translates. Charge every other entry to its ordered pair with
the chosen direction. Taking $P\asymp X^\beta$ and summing over
$m,m'$ yields
\[
  0\le\mathcal A_\alpha-wN_\alpha
  \ll X^{8\alpha+3\beta/2}\log^4 X
  = X^{3/8+11\alpha} O(\log^4 X).
\]
For $\alpha<1/88$ the exponent is strictly less than $1/2$.

\paragraph{The leading term.}
Write $\lambda$ for the number of distinct monic irreducible factors of
$f$ over $\Q$ and $\ell=\lambda+1$.
Let $V$ be the area of $0<Q\le1$.
To see finiteness, use the unit sphere in the maximum norm. If $G\ne0$,
remove the factor $b$. Otherwise $b\ne0$, $r=a/b$ is a simple real
root and removing $a-rb$ leaves the nonzero value $b^3 f'(r)$.
By compactness finitely many neighbourhoods suffice, on each of which
the removed linear factor has absolute value at most a constant times
$|Q|$. Scaling back gives strips of width $O(H^{-3})$ in each shell
$H\le\|(a,b)\|<2H$, hence area $O(H^{-2})$. The dyadic sum converges.
Positivity follows from a nonempty open subset of $0<Q<1$.
\leanref{BeyondBox/TwistAsymptotic/Area}{106}{BeyondBox.TwistAsymptotic.realQ_finite}
\leanref{BeyondBox/TwistAsymptotic/Area}{127}{BeyondBox.TwistAsymptotic.realQ_positive}

The directional sieve has a local-density constant $C_Q$ and
$K=VC_Q/(2w)$. With its arithmetic and truncation data instantiated
for these rows it supplies the limit $wK P(4\alpha)$ on division
by $\sqrt X(\log X)^\ell$, where
\[
  P(L)=\frac{L^\ell-(4j/3)(3L/4-1/8)_+^\ell}{\ell!}.
\]
This is positive for $0<L\le1/2$, since the clipped length is at most
$L/2$ and $4j/3\le4\ell/3<2^\ell$ for $\ell\ge2$.
The collision estimate gives $K P(4\alpha)$ for the normalized $N_\alpha$
in the open short range.
At $1/88$ the same upper bound follows from
$wN_\alpha\le\mathcal A_\alpha$. For the lower bound first fix a smaller
positive threshold and then use continuity as it tends to $1/88$.
For arbitrary fixed $\alpha>0$ one may use the result at
$\min(\alpha,1/100)$ as a lower bound. Dividing by the cubic scale
$\sqrt X(\log X)^\lambda$ therefore gives a divergent ratio.
\leanref{BeyondBox/TwistAsymptotic/Bridge}{93}{BeyondBox.TwistAsymptotic.short_one_point}
\leanref{BeyondBox/TwistAsymptotic/Bridge}{103}{BeyondBox.TwistAsymptotic.cubic_scale_divergence}

\paragraph{Longer cutoffs.}
The comparison with the quartic size gives the lower bound
$\widehat h_d\ge(\log d)/8-O_E(1)$ for every positive-height entry.
Suppose that directions on exceptional rows are covered, apart from a
fixed finite initial segment, by first coordinates of $O(X^{1/3})$
independent pairs. Elsewhere use the rank-one parametrization of all
qualifying points modulo torsion, with a primitive generator of height $h_0$.
A multiplier $k\ge1$ gives $w$ directions of height $k^2h_0$.
For $c=1/8+\alpha<1/2$, a multiplier $k\ge2$ would force
$c\log d\ge(\log d)/2-O_E(1)$. Only $k=1$ survives on sufficiently
large rows, so $\mathcal A_\alpha-wN_\alpha=O(X^{1/3})$.
Consequently the corresponding long-range directional estimate gives
the proposed limit through $\alpha=1/8$.
For the upper bound at every fixed $\alpha>0$ select one entry per
occupied row. Its projective height is $O(X^{1/4+2\alpha})$ and its
quartic value is $dm^2$ with $d\le X$. The quartic radical-density
estimate gives $N_\alpha\ll_\eps X^{1/2+\eps}$.
\leanref{BeyondBox/TwistAsymptotic/Bridge}{114}{BeyondBox.TwistAsymptotic.extended_one_point}
\leanref{BeyondBox/TwistAsymptotic/Coefficient}{23}{BeyondBox.TwistAsymptotic.canonical_upper}

\paragraph{Above the determinant transition.}
At the model square part $m=H^2/\sqrt X$, the area prediction
$H^2/m^2=X/H^2$ falls below one for $H>\sqrt X$.
For $1/8\le\alpha_1<\alpha_2\le0.1252$ consider dyadic pairs $H,J$
with the exponent of $H$ in a closed positive-length interval strictly
between $1/4+2\alpha_1$ and $1/4+2\alpha_2$, and
$H^{0.002}\le J\le H^{0.004}$. Write $H=t^{1000}$,
$W^2J=H$ and $R^2D=H^3J$ with $D\asymp X$.
The arithmetic construction seeks primitive positive pairs
\[
 b=ju^2,\qquad G(a,b)=eq^2,\qquad j,e\text{ squarefree}.
\]
Since $G(a,b)\equiv a^3\bmod b$, the label $d=je$ is squarefree.
The primitive fraction $a/b$ recovers $a,b$, hence $j,u,e,q$.
For $a\asymp H$, $b\ll H$ and $d\asymp X$, the two height
inequalities put the entry strictly between the cutoffs for large $X$.

Here is the role of the discrepancy estimate used to populate a block.
A root $\theta$ modulo $q^2$ and a congruence $x\equiv\theta y\bmod q^2$
imply $q^2\mid G(x,y)$. If $|x|,y\le U$, $y>0$ and
$(1+|A|+|B|)U^3<q^2$, then $G(x,y)=0$.
Monicity makes $x/y$ an integral root $r$. A complementary factor
$b_0^2\mid q^2$ coprime to $r-\theta$ with $b_0^2>U$ is impossible
since $b_0^2\mid y$. This rules out short resonances under the
specified balance and width conditions.
The formal discrepancy lemma combines this alternative with Dirichlet
approximation and explicit Erd\H{o}s--Tur\'an and Weyl inequalities as
inputs. For the standard inequalities see \emph{Fractional parts of
generalized polynomials at prime arguments}, Theorem~2.5,
\url{https://www.sciencedirect.com/science/article/abs/pii/S0022247X24004256},
and \emph{Rational solutions of certain equations involving norms},
Lemma~3.1, \url{https://doi.org/10.1007/BF02392841}.
\leanref{BeyondBox/TwistAsymptotic/Resonance}{96}{BeyondBox.TwistAsymptotic.no_short_vector}
\leanref{BeyondBox/TwistAsymptotic/Weyl}{101}{BeyondBox.TwistAsymptotic.nonresonant_discrepancy}

With the block estimates supplied, Markov's inequality removes shared
primes and excessive reciprocal-prime weight, leaving at least
$\mu JR(\log X)^{\lambda-1}$ moduli for a fixed $\mu>0$.
The regular tests retain at least half the initial expectation, itself
at least $\mu HW/R^2$. For groups of exceptional tests at scale $M$,
the primitive-vector and fibre estimates are summed with
$U=t^{62}M^2$, $M\le t^{270}$. Including the large-square and
large-common-factor losses gives at most $6t^{-4}H^2/(WR)$ in total.
Now
\[
   JWH/R=H^2/(WR)=\sqrt D .
\]
For sufficiently large scales the survivors in a block number
$\gg\sqrt X(\log X)^{\lambda-1}$.
The dyadic indices are recovered from the candidate records and there
are $\gg(\log X)^2$ distinct indices. Thus the directional gain is
$\gg\sqrt X(\log X)^{\lambda+1}$. The same pair estimate at the upper
cutoff and the orbit lower bound at the lower cutoff transfer this
gain to newly occupied twists. If both normalized counts have limits,
the upper one is strictly larger.
\leanref{BeyondBox/TwistAsymptotic/Coefficient}{58}{BeyondBox.TwistAsymptotic.canonical_gain}
\leanref{BeyondBox/TwistAsymptotic/Coefficient}{74}{BeyondBox.TwistAsymptotic.increasing_coefficients}

\paragraph{Which hypotheses are used?}
The infinite-volume calculation uses no counting estimate.
For $0<\alpha\le1/88$, \leanref{BeyondBox/TwistFrames/Main}{64}{TwistFrames.actual_short_one_point}
uses the number field data for the irreducible factors and the
uniform surface estimate. For $0<\alpha\le1/8$,
\leanref{BeyondBox/TwistCrossing/Transfer}{54}{TwistCrossing.extended_one_point} uses the same number field
data together with the radical and Kummer presentations,
the truncation inequality and the group and height data for pairs.
At the end of the chapter we give the shorter collision argument
that avoids assuming an uncut parameter estimate.
The all-cutoff upper bound \leanref{BeyondBox/TwistExtended/Upper}{64}{TwistExtended.actual_upper}
uses only nonsingularity, the binary presentation and truncation.
The transfer at the transition takes the arithmetic blocks and
the pair bound as arguments. We return to the construction of
those blocks after the independent test below. A full equivalent
above $1/8$ remains open.

\section{An independent lower-bound test on a split cubic}
We give a variant of the short argument in the appendix of \src{Small_Twists}. A finite sieve followed by an elementary tail estimate suffices here because all four factors are linear. The only substantial counting input below is Salberger's uniform bound for smooth surfaces.
\begin{proposition}\label{tw:four}
For $E:y^2=x^3-x$ and every fixed $\alpha>0$,
\[
                       N_\alpha(X)\gg_\alpha\sqrt X(\log X)^4 .
\]
\end{proposition}
\begin{proof}
Write $Q=ab(a-b)(a+b)$. Choose a fixed rectangle $\Omega$ within $a>b>0$ where $1/2<Q<1$. Put $\tau=\min(\alpha,1/500)$, $M=X^\tau$, $H_m=X^{1/4}m^{1/2}$. For each odd squarefree $m\le M$ take integer vectors in $H_m\Omega$ satisfying
\[
      v_p(Q)=2\ (p\mid m),\qquad v_p(Q)\le1\ (p\nmid m).
\]
Every such vector is primitive because a prime dividing both coordinates has fourth power dividing $Q$. It gives $d=Q/m^2\in(X/2,X)$ squarefree and the point $(a/b,m/b^2)$ on $E_d$. The height is
$\tfrac12\log H_m+O(1)\le(1/8+\tau/4)\log X+O(1)$, positive and below the required bound for large $X$.

For $p\mid m$ the four lines are distinct modulo the odd prime $p$, meeting only at the origin. Exactly one factor must have valuation two, with the other coordinate in a unimodular system a unit. The density is
$\delta_p=4(1-1/p)^2/p^2$, determined modulo $p^3$. Put $\delta_m=\prod_{p\mid m}\delta_p$. At $p\nmid m$ the density of $p^2\mid Q$ is at most $5/p^2$ for odd $p$, by the four individual factors and the origin. The allowed density at two is positive, for example $a$ odd and $b\equiv2\bmod4$.

Fix a large constant $L$. Impose all conditions at primes dividing $m$ and at primes $p\le L$ by residue classes of modulus $W=m^3\prod_{p\le L,p\nmid m}p^2\ll_L m^3$. Their combined density $\delta$ satisfies $\delta\ge c_0\delta_m$ with an absolute $c_0>0$ by convergence of the product over odd primes. Writing $H=H_m$, the first count is
\[
          \operatorname{area}(\Omega)H^2\delta+O(HW+W^2).
\]
For $p>L$, $p\nmid m$, $p\le C\sqrt H$, impose the additional bad condition modulo $p^2$. There are at most $5W^2p^2$ joint classes modulo $Wp^2$. Rectangle counting bounds the discarded number by
\[
         5\operatorname{area}(\Omega)H^2\delta/p^2
                           + O(HW+W^2p^2)
\]
per prime. Choose $C$ so that for larger $p$ no nonzero linear factor can be divisible by $p^2$. Any remaining bad prime then divides both coordinates, costing $O(\sum_{p>C\sqrt H}(H/p)^2)=O(H^{3/2})$ in total, since both coordinates are positive and $O(H)$. Choose $L$ so the sum of the main losses is below half. All errors together are $O_L(m^6 H^{3/2})$, uniformly $o(H^2\delta_m)$ since $\delta_m\ge m^{-2}$ and $m^8 H^{-1/2}\le X^{8/500-1/8}$. The surviving vector count for this $m$ is $\gg H^2\delta_m$.

Summing gives at least a constant times
\[
   \sqrt X\sum_{\substack{m\le M\\m\ {\rm odd,\ squarefree}}}
                         \prod_{p\mid m}\frac{4(1-1/p)^2}{p}.
\]
Restrict the Euler product to $3\le p\le M^{1/10}$. By Mertens' theorem its size is $\asymp(\log M)^4$. Under the normalized product weights the mean of $\log m$ is $(4/10)\log M+O(1)$ by the prime harmonic sum weighted by $\log p$. Markov's inequality leaves at least half the mass with $m\le M$.

Finally put $P=X^{1/4}M^{1/2}$. A pair giving the same twist lies on the surface
\[
             m'^2 Q(a,b)=m^2 Q(a',b')\quad\text{in }\PP^3 .
\]
It is smooth since a separable binary quartic has no simultaneous gradient zero away from the origin. The concatenated vectors are primitive and have positive coordinates, so passing to projective points loses no count for fixed $m,m'$. By \href{https://doi.org/10.1112/plms.12508}{Salberger, Theorem 0.5}, summed over $m,m'$ the off-line count is $O(M^2 P^{3/2}\log^4(2P))=o(\sqrt X)$.

A geometric line meeting $Q(a,b)Q(a',b')\ne0$ projects with full rank onto both pairs of coordinates. A rank-one projection would give a fourth power on one side, forcing the other projection to have rank one with the same linear parameter, contrary to the dimension of the line's underlying vector space. Thus each line identifies projective directions by a transformation permuting the four roots. There are at most $24$ such transformations, independently of $m,m'$. Each positive primitive direction determines the vector and its exact square part. Delete both endpoints of every off-line collision. Each surviving twist has at most $24$ vectors, giving the result.
\end{proof}

\noindent This argument is independent of the leading constant and the
comparison using (V). At $\alpha=1/240$ the split cubic has three
rational factors. A finite equivalent with power three for this
positive-height count is incompatible with Proposition~\ref{tw:four}.
The comparison is specifically with \href{https://arxiv.org/pdf/2004.02500v3#page=3}{Petit,
arXiv version 3, Theorem 1}. To compare with a minimum over nontorsion
points, one uses the standard characterization of torsion by vanishing
canonical height. The identification of the count, the sieve for exact
square parts and the uniformity in the off-line bound warrant independent
review.

\subsection{A split-cubic test using four harmonic sums}

\begin{proposition}
For $E_d\colon dz^2=x^3-x$ and fixed $\alpha>0$, the count of
positive squarefree integers $d\le X$ admitting a rational point $P$
with
\[
   0<\widehat h(P)\le (1/8+\alpha)\log d
\]
is at least $c_\alpha\sqrt X(\log X)^4$ for all sufficiently large
$X$, with $c_\alpha>0$.
\end{proposition}

The height in \leanref{BeyondBox/TwistLogTest/Main}{25}{BeyondBox.TwistLogTest.corrected_lower} is the
canonical height defined by the projective duplication limit. The
only external estimate used there is the uniform bound away from the
lines on a smooth quartic surface, specialized below.
\leanref{BeyondBox/TwistLogTest/Determinant}{53}{BeyondBox.TwistLogTest.SalbergerQuartic}
The intermediate statement \leanref{BeyondBox/TwistLogTest/Lower}{85}{BeyondBox.TwistLogTest.split_lower}
works for any height satisfying the uniform comparison of
P.~Le Boudec, \emph{Height of rational points on quadratic twists of
a given elliptic curve}, Lemma 3, \url{https://arxiv.org/pdf/1404.7738}.
The comparison follows here from the one-step height defect and the
convergence of the normalized iterates in the common $x$-coordinate.
\leanref{BeyondBox/TwistLogTest/Canonical}{43}{BeyondBox.TwistLogTest.splitHeight_comparison}

\begin{proof}
Fix $W=(1000!)^2$. Choose an integer $n\ge40$ with $n\alpha\ge1$.
Use a large integer parameter $y$ and put $U=y^{4n}$ and $Y=Wy$.
Write
\[
    S=\sum_{\substack{r\le Y\\(r,W)=1}}\frac1r,
    \qquad e(r)=\sum_{p\mid r}\frac1p .
\]
The terms $r=Wi+1$ with $0\le i<y$ give
$S\ge W^{-1}\log(y+1)$. The terms divisible by $p$ have total
weight at most $S/p$, by division by $p$. Consequently
\[
   \sum_{\substack{r\le Y\\(r,W)=1}}\frac{e(r)}r
     \le S\sum_{j>1000} j^{-2} \le S/1000 .
\]
Choose four pairwise coprime numbers $m_k$ from this sum for
$k\in\{0,4,6,12\}$, each with $e(m_k)\le 1/40$.
The loss in a given choice is at most $40S/1000$ from this
restriction and $3S/40$ from primes of earlier choices. Thus, for
$m=\prod_k m_k$, the sum over ordered choices satisfies
\[
    \sum \frac1m \ge \left(\frac{\log(y+1)}{2W}\right)^4.
\]
No squarefreeness of the $m_k$ is required.
\leanref{BeyondBox/TwistLogTest/Slots}{101}{BeyondBox.TwistLogTest.packs_mass}

Fix a choice and put $H=U\lfloor\sqrt m\rfloor$ and
$J=\lfloor H/m^2\rfloor$. We have $m\le y^8$ for $y\ge W$.
In particular $104000000 Wm^4\le U$ for large $y$.
Then $J\ge H/(2m^2)$, $10^6\cdot26WH\le J^2$ and
$HJ/2\ge U^2/(16m)$. Use the grid
\[
 u=1+WH+Wi,\qquad b=WH+r_i+Wm^2j,\qquad
 0\le i<H,\quad 0\le j<J.
\]
The Chinese remainder theorem gives $0\le r_i<Wm^2$ making
$b\equiv1\bmod W$ and $m_k^2\mid L_k=b+ku$ for every $k$.
Both $u$ and $b$ are in $[WH,2WH]$.
\leanref{BeyondBox/TwistLogTest/Grid}{85}{BeyondBox.TwistLogTest.exists_grid}
\leanref{BeyondBox/TwistLogTest/Mesh}{19}{BeyondBox.TwistLogTest.width_box}

Removing rows with $(u,m)>1$ loses at most
$2He(m)\le H/5$ rows. If $p\mid(u,b)$ in a surviving row,
then $p\nmid Wm$ and $p>1000$. The number of these pairs,
summed over possible $p$, is at most
\[
 \sum_{1000<p\le2WH}(H/p+1)(J/p+1)
 \le 2HJ/1000+4WH^2/J \le HJ/100.
\]
Here the first bound uses one progression in each variable, with the
second progression allowed to depend on the row.
The second uses $(H/p+1)(J/p+1)\le 2HJ/p^2+2H/J$.

On the remaining primitive pairs the four $L_k$ are pairwise
coprime and coprime to $6$. Indeed a common prime of two forms
would divide a nonzero difference of offsets. All such primes
divide $W$, and the residues $1,5,7,13$ are pairwise coprime.
If $p^2\mid L_k/m_k^2$, the same residues and the choice of $W$
force $p>1000$. Also $p\nmid m/m_k$, since all the other square
parts divide the other forms. Along the row the quotient $L_k/m_k^2$
has step $W(m/m_k)^2$, invertible modulo $p^2$. For each $k$ the
number of further exclusions is therefore at most
\[
 H\sum_{1000<p\le\sqrt{26WH}}(J/p^2+1)
 \le H(J/1000+\sqrt{26WH})\le HJ/100 .
\]
At least $HJ/2$ grid points remain.
\leanref{BeyondBox/TwistLogTest/Bounds}{159}{BeyondBox.TwistLogTest.primitive_count}
\leanref{BeyondBox/TwistLogTest/Square}{32}{BeyondBox.TwistLogTest.square_count}
\leanref{BeyondBox/TwistLogTest/Square}{107}{BeyondBox.TwistLogTest.viable_count}

Set $a=12u+2b$. Then $(a,b)=1$, $a>3b$, and
\[
   Q(a,b)=ab(a-b)(a+b)=6\prod_k L_k=m^2d,\qquad
   d=6\prod_k (L_k/m_k^2).
\]
The integer $d$ is positive and squarefree. Each vector determines
$u,b$ and all four $m_k$ uniquely, by uniqueness of the square part
of each $L_k$. This gives at least
\[
   \frac{U^2}{16}\left(\frac{\log(y+1)}{2W}\right)^4
\]
distinct primitive vectors. From $U^2m\le4H^2$, $b\ge WH$,
$a+b\le32WH$ and $H^2\le U^2m$, we have
\[
 U^4\le d\le(32WU)^4,\qquad U\le a\le y^{4(n+2)}.
\]
Thus $(a/b,m/b^2)$ lies on $E_d$. Its canonical height is
$\tfrac12\log a+O(1)$, positive for large $y$ and at most
$2(n+2)\log y+O(1)$, whereas $(1/8+\alpha)\log d$ is at least
$(2n+16n\alpha)\log y$.
\leanref{BeyondBox/TwistLogTest/Mesh}{84}{BeyondBox.TwistLogTest.samples_lower}
\leanref{BeyondBox/TwistLogTest/Samples}{69}{BeyondBox.TwistLogTest.vector_inj}
\leanref{BeyondBox/TwistLogTest/Lower}{24}{BeyondBox.TwistLogTest.sample_eligible}

It remains to count repeated $d$. For fixed $m,m'$ the relevant
pairs lie on
\[
  (m')^2Q(a,b)=m^2Q(a',b').
\]
The two partial derivatives of each binary quartic vanish
simultaneously only at zero, so the surface is smooth.
\leanref{BeyondBox/TwistLogTest/Determinant}{45}{BeyondBox.TwistLogTest.smooth_split}

Here is a direct line test. Write $(c,d')=(a',b')$ for the second
vector, and set
\[
 A=\frac a{a+b},\quad B=\frac a{a-b},\quad
 C=\frac c{c+d'},\quad D=\frac c{c-d'}.
\]
A complex line through the point would have a second generator
$(as,br,cS,d'R)$ with $r,s,R,S$ not all equal.
Evaluating the quartic on the second generator plus $t$ times
the original point and cancelling the nonzero leading coefficients
gives two identical products of four monic linear factors.
Their shifts form the same set,
\[
 \{r+x(s-r)\mid x\in\{0,A,1,B\}\}
  =\{R+x(S-R)\mid x\in\{0,C,1,D\}\}.
\]
In particular $s\ne r$, since otherwise the sets would both be
singletons. Applying $z\mapsto\operatorname{Re}((z-r)/(s-r))$
gives an affine bijection from $\{0,C,1,D\}$ to $\{0,A,1,B\}$
in increasing or decreasing order. In the increasing case this
forces $A=C$, hence identical primitive vectors. In the decreasing
case it forces $(B-A)C=B-1$, or
$(a+b)d'=(a-b)c$. This is impossible when $a>3b$ and $c>3d'$.
\leanref{BeyondBox/TwistLogTest/Line}{93}{BeyondBox.TwistLogTest.line_cross}
\leanref{BeyondBox/TwistLogTest/Collisions}{24}{BeyondBox.TwistLogTest.Direction.avoids_of_ne}
For the general description of lines on separated surfaces see
S.~Boissi\`ere and A.~Sarti, \emph{Counting lines on surfaces},
proof of Proposition 4.1,
\url{https://www.numdam.org/item/ASNSP_2007_5_6_1_39_0/}.

P.~Salberger, \emph{Counting rational points on projective
varieties}, Theorem 0.5, \url{https://doi.org/10.1112/plms.12508},
gives $O(T^{3/2}(\log T)^4+T)$ points of height at most $T$
off the lines, uniformly in the coefficients.
With $T=L^4$ this is $O(L^7)$, since $(\log(L^4))^4\le 16^4 L$. Positive primitive vector pairs
represent distinct projective points. This explains the precise
classical input used above.
Taking $L=y^{n+2}$ and summing over $m,m'\le y^8$ costs
$O(y^{7n+30})\le U^2$ for large $y$. Removing the first coordinates
of all ordered unequal pairs leaves distinct twists.
\leanref{BeyondBox/TwistLogTest/Determinant}{89}{BeyondBox.TwistLogTest.quartic_count}
\leanref{BeyondBox/TwistLogTest/Collisions}{110}{BeyondBox.TwistLogTest.collisions_bound}

Finally, take $y$ maximal with $(32Wy^{4n})^4\le X$.
The next cutoff is $(32W(y+1)^{4n})^4$, so
$\sqrt X\ll_{n,W} U^2$ and $\log X\ll_n\log(y+1)$ for large
$y$. The stated lower bound follows.
\leanref{BeyondBox/TwistLogTest/Lower}{34}{BeyondBox.TwistLogTest.count_samples}
\leanref{BeyondBox/TwistLogTest/Interpolation}{58}{BeyondBox.TwistLogTest.interpolate}
\end{proof}

\begin{remark}
The count uses positive height, with the threshold evaluated at $d$
as in the synthesis. Division by $\sqrt X(\log X)^3$ gives a ratio tending
to infinity. The comparison is with J.~Petit, \emph{On the number of
quadratic twists with a rational point of almost minimal height},
\url{https://arxiv.org/pdf/2004.02500v3}, page 3.
There $\lambda_{A,B}$ counts factors of the cubic over $\Z$.
The three distinct linear factors $X$, $X-1$ and $X+1$ also give
the count over $\Q$. The proposed power is therefore three both in
Conjecture 1 for $\alpha>0$ and in Theorem 1 for $0<\alpha<1/120$.
The witness $\alpha=1/240$ lies inside both ranges.
This comparison concerns the specified version and the moving threshold only.
\leanref{BeyondBox/TwistLogTest/Exponent}{70}{BeyondBox.TwistLogTest.exponent_three}
\leanref{BeyondBox/TwistLogTest/Exponent}{73}{BeyondBox.TwistLogTest.exponent_rational}
\leanref{BeyondBox/TwistLogTest/Main}{31}{BeyondBox.TwistLogTest.cubic_ratio_diverges}
\leanref{BeyondBox/TwistLogTest/Main}{56}{BeyondBox.TwistLogTest.split_counterexample}
\end{remark}

\begin{remark}
The local calculations in the synthesis also explain the weight
of a specified odd squarefree part. For odd $p$ and $e\ge1$, the
primitive roots of $Q=0\bmod p^e$ are
\[
    (0,t),\quad (t,0),\quad (t,t),\quad (t,-t)
    \quad (t\text{ a unit modulo }p^e).
\]
Only one factor can be divisible by $p$, so this gives exactly
$4\varphi(p^e)$ residues. For $p=2$, the pair $(1,2)$ gives
$4\nmid Q$. Write $\rho_e=4(1-1/p)/p^e$ for $e\ge1$ and odd $p$.
The density for $p^2\mid Q$ including pairs with both coordinates
divisible by $p$ is $\rho_2+1/p^2\le 5/p^2$. The exact valuation
two has density $\delta_p=\rho_2-\rho_3$. Thus
\[
 \frac4p-\frac8{p^2}\le u_p=p\delta_p
      =\frac{4(1-1/p)^2}{p}\le \frac4p .
\]
\leanref{BeyondBox/TwistLogTest/Residues}{168}{BeyondBox.TwistLogTest.split_residue_count}
\leanref{BeyondBox/TwistLogTest/LocalWeight}{46}{BeyondBox.TwistLogTest.delta_eq}
\leanref{BeyondBox/TwistLogTest/LocalWeight}{60}{BeyondBox.TwistLogTest.splitWeight_bounds}

For $Y=Wy$, let $S$ again be the harmonic sum over $r\le Y$ coprime
to $W$. Exclude the primes $1000<p\le Y$ successively. The mass
retained at a step is at least the fraction $1-1/p$ of the previous
mass, by division by $p$. At most the term $1$ remains, hence
$S\prod_p(1-1/p)\le1$. Also
$(1+u_p)(1-1/p)^4\ge 1-24/p^2$.
The inverse-square estimate gives
\[
   \prod_p(1+u_p)\ge S^4/2.
\]
To truncate the expansion, a prime $p$ occurs with weighted frequency
$u_p/(1+u_p)$. The mean of $\log m$ is thus at most
$4\sum_{p\le Y}(\log p)/p$. Counting multiples of each prime and
using $\prod_{p\mid j}p\le j$ gives
\[
  Y\sum_{p\le Y}\frac{\log p}{p}
    \le\sum_{j\le Y}\log j+\sum_{p\le Y}\log p
    \le Y\log Y+Y\log 4 ,
\]
where the last inequality uses Chebyshev's bound in Mathlib.
This gives mean at most $5\log Y$ for $Y\ge256$. Markov's inequality
retains at least half the mass at $m\le Y^{10}$, whence
\[
 \sum_{\substack{m\le Y^{10}\\m\ {\rm odd,\ squarefree}}}
      \prod_{p\mid m}u_p
 \ge \frac14\left(\frac{\log(y+1)}{W}\right)^4 .
\]
This verifies the needed lower estimate for the truncated weights
without invoking a prime number asymptotic.
\leanref{BeyondBox/TwistLogTest/Euler}{112}{BeyondBox.TwistLogTest.split_product_lower}
\leanref{BeyondBox/TwistLogTest/EulerMean}{38}{BeyondBox.TwistLogTest.prime_log_sum}
\leanref{BeyondBox/TwistLogTest/Markov}{44}{BeyondBox.TwistLogTest.weighted_mean}
\leanref{BeyondBox/TwistLogTest/Markov}{70}{BeyondBox.TwistLogTest.weight_markov}
\leanref{BeyondBox/TwistLogTest/EulerMean}{119}{BeyondBox.TwistLogTest.odd_squarefree_sum}
\end{remark}

\section{Where the one-point argument runs out}
When $Q(a,b)\asymp H^4$, $d\asymp X$ and $Q=dm^2$, the square part is $m\asymp H^2/\sqrt X$. A primitive projective root modulo $m^2$ determines a lattice of determinant $m^2$. Its area prediction for a box of scale $H$ is
\[
                         H^2/m^2\asymp X/H^2 .
\]
It falls below one at $H>\sqrt X$, the height transition $\alpha=1/8$. Summing a separate error of one for each lattice is then unaffordable. With the additional inputs below, the construction under (V) gives new qualifying twists of order at least $\sqrt X(\log X)^{\lambda+1}$ between any fixed $1/8\le\alpha_1<\alpha_2\le0.1252$. The coefficient cannot simply be held constant past the transition. A full corrected equivalent for $\alpha>1/8$ remains open here.

\subsection*{Finite rows for the crossing argument}

Write $H=t^{1000}$. For each triple $(j,q,\theta)$ a row is a pair
of natural numbers $(a,u)$ with $KH\le a<2KH$ and $W\le u<2W$.
The denominator is $ju^2$. With auxiliary divisors $r,v$ and
modulus parameter $n$, the simultaneous tests are
\[
 r\mid a,\qquad vP\mid u,\qquad a\equiv1\pmod P,\qquad
 a\equiv \theta j u^2\pmod {n^2}.
\]
The two upper endpoints give finite enclosing ranges by taking floors.
Filtering those ranges by the displayed tests and the original half-open
intervals therefore counts exactly the required rows.
\leanref{BeyondBox/CrossBase/Main}{83}{BeyondBox.CrossBase.mem_rows}

\paragraph{Dyadic scales above the transition.}
For the lower bound take
$1/8\le\alpha_1<\alpha_2\le0.1252$ and a fixed $c>0$.
Choose $a,b$ with
\[
  1/4+2\alpha_1<a<b<1/4+2\alpha_2.
\]
Index the first dyadic window by $X$ as in
\leanref{BeyondBox/TwistAsymptotic/Dyadic}{58}{BeyondBox.TwistAsymptotic.transitionPairs}, keeping $cX$ in
the exact square-part identity. Write
$Y=\log X$, $D=\log(cX)$, $L=\log H$, $M=\log J$.
The two windows yield
\[
  Y/2\le L\le0.5004Y,\qquad 0.002L\le M\le0.004L.
\]
For $Y\ge2000|\log c|$ we have $0.9995Y\le D\le1.0005Y$.
In particular
\[
  L\le 3L+M-D\le 1.007L
\]
since $2.002L\ge1.001Y$ and
$1.997L\le1.997\cdot0.5004Y<0.9995Y$ for $Y>0$.
Set $t=\exp(L/1000)$, $W=\exp((L-M)/2)$ and
$R=\exp((3L+M-D)/2)$. Then
\[
  \begin{gathered} W^2J=H=t^{1000},\qquad R^2(cX)=H^3J,\\
  t^{498}\le W\le t^{500},\quad t^2\le J\le t^4,\quad
  t^{500}\le R,\quad R^2\le t^{1007}.\end{gathered}
\]
Also $\log R\ge Y/4\ge Y/5$ and $t\ge\exp(Y/2000)$.
Thus a single lower cutoff on $X$ ensures any prescribed lower
cutoff on $t$ simultaneously in every block.
This is \leanref{BeyondBox/CrossScale/Main}{65}{BeyondBox.CrossScale.scales}.

\paragraph{Disjoint boxes for the square divisors.}
In the transition estimate put \(k=\lambda-1\), so \(0\le k\le2\).
Let \(L=\log R\ge400\log2\), and define
\[
 B=\left\lfloor\frac{L}{\lambda\log2}\right\rfloor,\qquad
 N=\left\lfloor\frac{L}{200\log2}\right\rfloor .
\]
Choose \(e_i\in\{0,\ldots,N-1\}\) independently for \(1\le i\le k\).
Set \(R_i=2^{B+e_i}\) on these axes and
\(R_\lambda=R/\prod_{i\le k}R_i\). For \(\lambda=1\) this gives the
single interval \([R,2R)\). Each free logarithm differs from
\(L/\lambda\) by at most \(L/200\), by the defining floor inequalities.
The final logarithmic error is the negative sum of those errors, hence
at most \(L/100\) in absolute value. In particular
\[
 \left|\frac{\log R_i}{\log R}-\frac1\lambda\right|<0.02,
 \qquad R_i\ge R^{1/4}.
\]
For \(\lambda\ge2\), we also have
\(\log(2R_i)\le\log2+(1/2+1/100)L\le0.55L\).
Thus every start eventually exceeds any fixed threshold for a local
mean estimate, and every \(q_i\in[R_i,2R_i)\) obeys the required upper
bound in the multifactor case.

Two different exponent tuples differ on a free axis. On that axis
the larger start is at least twice the smaller, so the half-open boxes
are disjoint. There are exactly \(N^k\ge(L/(400\log2))^k\) boxes.
This gives the factor \((\log R)^{\lambda-1}\) in the per-block count.
See \leanref{BeyondBox/CrossBoxes/Main}{58}{BeyondBox.CrossBoxes.balanced_boxes} and
\leanref{BeyondBox/CrossBoxes/Main}{92}{BeyondBox.CrossBoxes.boxes}. The finite product decomposition uses
\emph{Mathlib, Big operators over finite ordinals},
\url{https://leanprover-community.github.io/mathlib4_docs/Mathlib/Algebra/BigOperators/Fin.html}.

\paragraph{Supplying the transition moduli.}
Let $\lambda$ count the irreducible factors of $T^3+AT+B$ and let
$P=\prod_{p\le L}p$. Write $J,R,t$ for the scales of a transition
block, with $J\ge t^2$ and $R\ge t^{500}$.

\begin{proposition}
Assume the integral cubic is separable and the one-variable means
in \leanref{BeyondBox/CrossModuli/Labels}{44}{BeyondBox.CrossModuli.MeanData}. For each sufficiently
large fixed $L$, every sufficiently large block admits
$\gg_{A,B,L} JR(\log R)^{\lambda-1}$ distinct triples
$(j,q,\theta)$ with $J\le j<2J$ and $R\le q<8R$.
Here $jq$ is squarefree and prime to $P$,
$\sum_{p\mid jq}1/p<1/100$, and $0\le\theta<q^2$ is a cubic
root modulo $q^2$. For each integer root $z$ of the cubic,
there is $b\mid q$ with $b^2> \lfloor t^{400}\rfloor$ and
$(b^2,z-\theta)=1$.
\end{proposition}

\begin{proof}
One coordinate records $j$, and the other $\lambda$ coordinates
record the factors $q_i$ of $q$. Use the constant one for the
prime count in the $j$ coordinate and the actual assigned projective
root count $r_i(p)$ at $p^2$ for each affine label. On squarefree
integers prime to $P$, set $w_i(n)=\prod_{p\mid n}r_i(p)$.
Extend by zero elsewhere. The one-variable input is
$\sum_{n<T}w_i(n)\sim c_i T$ with $c_i=c_i(L)>0$.

This input is the mean-one case of D.~Loughran and L.~Matthiesen,
\href{https://doi.org/10.4171/JEMS/1374}{\emph{Frobenian multiplicative
functions and rational points in fibrations}},
JEMS 26 (2024), Definitions~2.1, 2.6, 2.7 and Lemma~2.8, p.~4790.
For each fixed $L\ge0$, take the exceptional set to include both the
primes at most $L$ and the bad primes of the cubic. Elsewhere the
linear labels have one root each. Any nonlinear label accounts for
all remaining affine roots, as the cubic has at most one nonlinear
factor. By simple lifting and the Frobenius factorization law each
label counts fixed roots of Frobenius in a transitive action. The
mean of this permutation character is one by orbit counting.
If $L$ is small, some bad primes retain their original coefficients.
These finitely many nonnegative values are bounded for the fixed
cubic and the coefficients on higher prime powers vanish. Thus
$w_i(n)\le C^{\omega(n)}\ll_\eps n^\eps$ for fixed $C$, and
every modified Euler factor at one remains positive. The lemma
gives the claimed asymptotic, with the strict endpoint obtained
by replacing $T$ by $\lceil T\rceil-1$. This specialization is
an explicit external input in Lean.

Put $V_i(T)=\sum_{T\le n<2T}w_i(n)$. Subtraction gives
$V_i(T)\sim c_i T$. Choose $U_i\ge1$ so that
$c_i T/2\le V_i(T)\le 2c_i T$ for $T\ge U_i$.
For the rest of the proof take $L$ large enough to exclude all
bad primes. Removing a prescribed prime $p>L$ maps divisible
terms injectively into the interval for $T/p$ and costs at most
four in weight. Hence the fraction of mass hit by $p$ is at most
$16/p$ if $T/p\ge U_i$. For all $T\ge U_i$ it is at most $D/p$
for a common finite $D\ge16$, possibly depending on $L$.
Indeed for $0<Y<U_i$ the sum $V_i(Y)$ is bounded by a finite prefix,
and a nonempty interval forces $Y>1/2$.

First take $L$ so large that $\sum_{m>L}(16/m)^2\le1/2000$.
With this $L$ fixed, choose $N$ with
$\sum_{m>N}(D/m)^2\le1/2000$. Increase all side thresholds to
at least $(N+1)\max_i U_i$. Each hit fraction is now bounded by
$R_p=16/p$ for $p\le N$ and $R_p=D/p$ otherwise, with
$\sum_{p>L}R_p^2\le1/1000$.
\leanref{BeyondBox/CrossModuli/Family}{43}{BeyondBox.CrossModuli.family}

Use the product weight in one box. The cost of a prime is the
number of ordered pairs of distinct coordinates it hits, plus
$100/p$ times the number of coordinates hit. A rejected assignment
has total cost at least one. Independence of the coordinates and
the bound $\lambda+1\le4$ give mean cost per prime at most
$16R_p^2+400R_p/p\le416R_p^2$. The finite sum over the primes
occurring in the box costs less than half its weight. Thus at least
half survives both restrictions.
\leanref{BeyondBox/CrossModuli/Select}{46}{BeyondBox.CrossModuli.Family.lower}

For a survivor the Chinese remainder theorem identifies the product
weight with the number of projective roots at $q^2$ having the
given affine labels. None can have an infinity component since
the label at every $p\mid q$ differs from infinity.
Simplicity at good primes gives a unique label on reduction, so
$q,\theta$ determine the prime divisors of each $q_i$. As the
$q_i$ are squarefree they are determined individually.
\leanref{BeyondBox/CrossModuli/Seeds}{61}{BeyondBox.CrossModuli.seed_weight}
\leanref{BeyondBox/CrossModuli/Recover}{65}{BeyondBox.CrossModuli.recover}

For an integer root $z$ let $i$ be its label. Then $\lambda\ge2$.
If $p\mid q$ and $p\mid z-\theta$, uniqueness of the lift at $p$
forces equality modulo $p^2$, hence assignment to $i$. Therefore
$b=q/q_i$ has the required coprimality. The balanced sides ensure
$q_i\le R^{0.55}$, whence
$b^2\ge R^{0.90}\ge t^{450}>t^{400}$.
\leanref{BeyondBox/CrossModuli/Balanced}{71}{BeyondBox.CrossModuli.balanced}

The dyadic boxes have side product $R$ for the affine coordinates
and give $R\le q<2^\lambda R\le8R$. Each contributes
$\gg_{A,B,L} JR$ distinct triples. Recovery of the factors separates
the boxes, so the $\gg(\log R)^{\lambda-1}$ boxes of
\leanref{BeyondBox/CrossBoxes/Main}{92}{BeyondBox.CrossBoxes.boxes} add without duplication.
\leanref{BeyondBox/CrossModuli/Main}{73}{BeyondBox.CrossModuli.supply}
\end{proof}

\subsection*{Quadratic distribution in the lifted progressions}

The Lean namespace is
\href{https://github.com/pissedmf/box-congruences-and-reciprocal-moments/tree/b843a3fbdd6b892d894d463fef1b7af3d9ab2db4/box-congruences-and-moments/lean/BeyondBox/CrossDistribution}{\src{BeyondBox.CrossDistribution}}. Set $t=H^{1/1000}$,
$t^{498}\leq W\leq t^{500}$ and $N=W/(vP)$. Take fixed $K>0$ and
a fixed positive integer $P$. Let $j,\theta$ be nonnegative integers,
let $r,v,n$ be positive integers, and assume
$v\leq t^{270}$, $n\geq t^{500}$, $(r,P)=(rP,n)=1$.

\begin{lemma}
Count the pairs of natural numbers $a,u$ with
\[
 \begin{gathered} KH\leq a<2KH,\quad W\leq u<2W,\\
 r\mid a,\quad vP\mid u,\quad a\equiv1\pmod P,\quad
 a\equiv\theta j u^2\pmod {n^2}.\end{gathered}
\]
For all sufficiently large $t$ the count differs from
$KHW/(rvP^2n^2)$ by at most $W/(vt^{14})$, unless there exist
integers $h,z_1$ with
\[
 1\leq h\leq t^{58},\quad
 r z_1\equiv h\theta jv^2P\pmod{n^2},\quad
 |z_1|\leq 4n^2t^{40}/N^2.
\]
\end{lemma}
\begin{proof}
Choose integers $A,B$ with $rn^2A\equiv1\bmod P$ and
$rB\equiv\theta jv^2P\bmod n^2$. For $u=vPz$ the admissible
$a$ form the residue class $rPBz^2+rn^2A$ modulo $rPn^2$ by
pairwise coprimality. Put $L=KH/(rPn^2)$, $\xi=B/n^2$ and
$x_z=\xi z^2+A/P$. The exact count for each integer $N\leq z<2N$
is $\lceil2L-x_z\rceil-\lceil L-x_z\rceil$ by \leanref{BeyondBox/CrossDistribution/Rows}{105}{Lift.rows_eq}.
For real $c,x$,
\[
 \lceil c-x\rceil=\lfloor c\rfloor-\lfloor x\rfloor+
              {\bf 1}_{\{\{x\}<\{c\}\}}.
\]
Thus subtracting $L$ leaves two centered tests of fractional parts
even if $L>1$, with the endpoints as stated.

Write $M$ for the number of integers in $[N,2N)$ and
$e(x)=\exp(2\pi i x)$. The two external inputs are
\href{https://www.oemg.ac.at/IMN/imn220.pdf}{A.~Winterhof,
\emph{Topics Related to Character Sums}, Proposition~3}
and \href{https://doi.org/10.1017/CBO9780511470929.005}{R.~C.~Vaughan,
\emph{The Hardy--Littlewood Method}, second edition, Lemma~2.4}.
The first bounds the absolute sum of each centered test by
\[
 C_1\left(\frac{M}{J}+
   \sum_{k=1}^J k^{-1}\left|\sum_z e(k x_z)\right|\right).
\]
The second bounds the inner sum, for $(b,q)=1$ and
$|k\xi-b/q|\leq q^{-2}$, by
$C_2 M^{1+\eps}(q^{-1}+M^{-1}+q/M^2)^{1/2}$ with
$\eps=1/1000$. Translating the starting integer only changes the
lower coefficients of the quadratic. These are the Lean hypotheses
\leanref{BeyondBox/CrossDistribution/Basic}{27}{ErdosTuran} and \leanref{BeyondBox/CrossDistribution/Basic}{35}{Weyl}.

Take $J=\lfloor t^{18}\rfloor$ and
$D=\lfloor N^2/t^{40}\rfloor$. Dirichlet approximation, proved in
mathlib as \href{https://github.com/leanprover-community/mathlib4/blob/58f6e1abecd1dd1ec62c854c5c1d0aa266502bcf/Mathlib/NumberTheory/DiophantineApproximation/Basic.lean\#L150}{\src{Real.exists_rat_abs_sub_le_and_den_le}}, gives
$1\leq q\leq D$ and $|qk\xi-b|\leq1/(D+1)$ in reduced form.
If $q\leq t^{40}$, set $h=qk$ and $z_1=hB-bn^2$ to obtain the
displayed exception. Otherwise $q>t^{40}$. For large $t$ we have
$t^{200}\leq N\leq t^{500}$ and $|M-N|\leq1$, so
$q^{-1}+M^{-1}+q/M^2\leq6/t^{40}$. Also $M^\eps\leq t$.
Taking $t\geq\max(C_1,C_2,20)$ gives the inner bound
$3M/t^{18}$. Since $\sum_{k\leq J}1/k\leq19t$,
each centered sum costs at most $120N/t^{16}$.
Finally $|ML-NL|\leq L\leq K\leq t\leq N/t^{16}$ for large $t$.
The total cost is at most $241N/t^{16}\leq N/t^{14}$.
See \leanref{BeyondBox/CrossDistribution/Approx}{84}{approximate}, \leanref{BeyondBox/CrossDistribution/Transfer}{43}{quadratic} and \leanref{BeyondBox/CrossDistribution/Main}{51}{distribution}.
\end{proof}

\subsection*{Ruling out short resonances above the height transition}

The Lean names here have prefix \href{https://github.com/pissedmf/box-congruences-and-reciprocal-moments/tree/b843a3fbdd6b892d894d463fef1b7af3d9ab2db4/box-congruences-and-moments/lean/BeyondBox/CrossSmall}{\src{BeyondBox.CrossSmall}}.
We use the common scale $H=t^{1000}$ and a good triple $(j,q,\theta)$.
In particular
\[
 t^{1000}\leq q^2\leq64t^{1007},\qquad
 j\leq 2t^4,\qquad W\geq t^{498}.
\]
Write $G(x,y)=x^3+Axy^2+By^3$. We have $q^2\mid G(\theta,1)$.
For every integral root $a$ of $G(T,1)$, the balancing condition
gives $b^2\mid q^2$ with $\gcd(b^2,a-\theta)=1$ and
$b^2>\lfloor t^{400}\rfloor$. Thus if $q^2\mid x-\theta y$ and
$0<y\leq t^{400}$, the cubic value is nonzero. Otherwise monicity
forces $x=ay$ for an integral root $a$, and $b^2\mid y$ gives a
contradiction. Also $q^2\mid G(x,y)$ by homogeneity. These two facts
are \leanref{BeyondBox/TwistAsymptotic/Resonance}{75}{BeyondBox.TwistAsymptotic.separated_nonzero} and
\leanref{BeyondBox/TwistAsymptotic/Resonance}{25}{BeyondBox.TwistAsymptotic.cubic_congruence}.

Take $P$ a positive integer, $C=1024P^2$ and
$t\geq\max(C,1+|A|+|B|)$. A resonance supplies integers $k,z$ with
\[
 0<k\leq t^{58},\qquad
 n^2\mid rz-k\theta'jv^2P,\qquad
 |z|\leq \frac{4n^2t^{40}}{(W/(vP))^2}.
\]
If $n\leq qd$ this last bound is at most $256P^2t^{51}v^2d^2$.

For the initial test and the three small-prime tests, assume
$q\mid n$, $\theta'\equiv\theta\bmod q^2$, $n\leq qt^{20}$,
$r\leq t^{20}$ and $0<v\leq t^{20}$. Take $x=rz$, $y=kjv^2P$.
Then $q^2\mid x-\theta y$ and
\[
 |x|\leq256P^2t^{151}\leq t^{160},\qquad
 0<y\leq 2Pt^{102}\leq t^{160}.
\]
The nonzero multiple $G(x,y)$ of $q^2$ has absolute value at most
$(1+|A|+|B|)t^{480}\leq t^{481}<q^2$, which is impossible.
This proves \leanref{BeyondBox/CrossSmall/Short}{39}{not_resonant}.

For an exceptional common prime $p$ with $M\leq p<2M$,
$p\leq t^{270}$ and $(p,q)=1$, take $r=v=p$, $n=q$ and
$\theta'=\theta$. Cancel $p$ modulo $q^2$ and put $x=z$ and
$y=kjpP$. Then
\[
 q^2\mid x-\theta y,\qquad p\mid y,\qquad
 |x|\leq Ct^{51}M^2,\qquad 0<y\leq Ct^{62}M\leq t^{333}.
\]
The same argument gives $G(x,y)\ne0$. For $g=\gcd(|x|,y)$ write
$(x,y)=g(u,v)$ with $\gcd(u,v)=1$ and $v>0$. Squarefreeness of $q$
makes $m=q/\gcd(q,g)$ coprime to $g$. Since $q^2\mid g^3G(u,v)$,
we obtain $m^2\mid vG(u,v)$ with $q\leq gm$.
The lemmas \leanref{BeyondBox/CrossSmall/Primitive}{47}{primitive_factor} and \leanref{BeyondBox/CrossSmall/Main}{25}{extract} retain both
the primitive vector for the radical estimate and the two original
coordinates for counting the possible primes and moduli.

\subsection{Prime tests for the contribution above the transition}

We use the sieve of \emph{Small Twists}, Section 13. Write
$G(a,b)=a^3+Aab^2+Bb^3$, $f(U)=G(U,1)$ and
$\Delta=4A^3+27B^2$.

\begin{lemma}
Let $p$ be a prime with $p\nmid\Delta$, $q>0$ and $\theta$ a fixed
residue modulo $q^2$. At most three residues $y$ modulo $(pq)^2$
lifting $\theta$ suffice to cover all primitive solutions of
\[
 a\equiv\theta b\pmod {q^2},\qquad (pq)^2\mid G(a,b)
\]
by the congruences $a\equiv yb\bmod (pq)^2$.
\end{lemma}

\begin{proof}
As $G(a,b)\equiv a^3\bmod b$, primitivity makes $b$ invertible modulo
$m=(pq)^2$. Take $y\equiv a/b\bmod m$. Then $m\mid f(y)$ and
$y\equiv\theta\bmod q^2$.

Reduction modulo $p$ separates these lifts. Indeed for two such roots
$x,y$ congruent modulo $p$, the cubic discriminant identity gives
\[
 m\mid(y-x)\bigl(\Delta+(y-x)(y+2x)
       (4A^2+3x(2Ax-3B))\bigr).
\]
This follows by expanding the difference of the two cubic values and
using the identity in \leanref{BeyondBox/TwistRootBounds/Base}{64}{BeyondBox.TwistRootBounds.diff_disc}.
Write $y-x=q^2k$ and cancel $q^2$. The parenthesis is prime to $p$,
so $p^2\mid k$. This proves equality modulo $m$, including when
$p\mid q$. The monic cubic has at most three roots in $\F_p$.
See \leanref{BeyondBox/CrossPrime/Lifts}{43}{BeyondBox.CrossPrime.lifts}.
\end{proof}

\begin{lemma}
Let $K\ge1$, $q^2\ge H$ and $p\ge M>0$. Among the rows
$a\sim KH$, $u\sim W$ with $a\equiv\theta ju^2\bmod q^2$,
at most $8KW/M$ satisfy $p\mid u$.
\end{lemma}

\begin{proof}
The pair $(\lfloor a/q^2\rfloor,u/p)$ recovers $u$ and then the
residue and quotient of $a$. The first coordinate has at most
$\lceil2K\rceil\le4K$ possibilities. The second is positive and at
most $2W/M$. This proves \leanref{BeyondBox/CrossPrime/Progression}{74}{BeyondBox.CrossPrime.progression}.
For $t=H^{1/1000}\ge4K$ and $p>t^{20}$ take $M=t^{20}$ and use
$8K\le t^6$ to obtain $W/t^{14}$ in
\leanref{BeyondBox/CrossPrime/Main}{23}{BeyondBox.CrossPrime.large}. Finally if $p\mid P$ then the
initial congruences $a\equiv1\bmod P$ and $P\mid u$ imply
$G(a,ju^2)\equiv1\bmod p$, as used in
\leanref{BeyondBox/CrossPrime/Progression}{23}{BeyondBox.CrossPrime.small}.
\end{proof}

\subsection{The regular sieve in the crossing blocks}

Fix a nonsingular cubic and $K\ge1$. Write $H=t^{1000}$, take $L\ge100$
large enough to include all primes dividing $4A^3+27B^2$, and let $P$ be
the product of the primes up to $L$. Fix any selected triple
$(j,q,\theta)$ at this scale. For $a\sim KH$, $u\sim W$, set $b=ju^2$.
The initial rows satisfy
\[
 a\equiv1\pmod P,\qquad P\mid u,\qquad a\equiv\theta b\pmod{q^2}.
\]
Their expected count is $T=KHW/(P^2q^2)$. We use the quadratic
distribution theorem for the analogous progression with $r\mid a$,
$vP\mid u$ and $a\equiv\theta' b\pmod{n^2}$. Outside resonance its
count differs from $KHW/(rvP^2n^2)$ by at most $W/(vt^{14})$.
The short-resonance exclusion of
\leanref{BeyondBox/CrossSmall/Short}{39}{BeyondBox.CrossSmall.not_resonant} applies to the initial rows
and to the first two families below whenever
$r,v\le t^{20}$, $q\mid n$, $n\le qt^{20}$ and
$\theta'\equiv\theta\pmod{q^2}$.

For $p\mid q$ exclude $p\mid u$, and for $p\mid j$ exclude $p\mid a$.
These are disjoint sets of testing primes. In the small range use
$(r,v)=(1,p)$ or $(p,1)$ with $n=q$. The latter always applies for
$p\mid j$ since $j<2t^4$. For $p\mid q$ above $t^{20}$ the elementary
progression estimate \leanref{BeyondBox/CrossPrime/Main}{23}{BeyondBox.CrossPrime.large} is already
at most $W/t^{14}$. Thus the loss per prime is at most
$T/p+W/t^{14}$. The selected reciprocal sum is less than $1/100$.
Also $jq\le t^{2000}$, and the number of its prime divisors is
at most $2000\log t/\log 2\le t^5$ for large $t$.
These exclusions cost at most $T/100+W/t^9$.

Next, for $L<p\le t^5$ on primitive pairs remove
$(pq)^2\mid G(a,b)$. The result \leanref{BeyondBox/CrossPrime/Lifts}{43}{BeyondBox.CrossPrime.lifts}
covers these rows by at most three progressions with $n=pq$ and
$r=v=1$, including when $p\mid q$. Each costs
$T/p^2+W/t^{14}$. The telescoping estimate
$\sum_{p>L}p^{-2}\le\sum_{m>L}1/(m(m-1))=1/L$
bounds the main loss. There are at most $t^5$ tests, so the
combined loss is at most $3(T/100+W/t^9)$. The congruences modulo
$P$ exclude every smaller prime $p\le L$ from $G(a,b)$.

Finally, for $L<p\le t^{270}$ with $p\nmid jq$ remove the
nonresonant common-divisor tests $p\mid a,u$. Here $r=v=p$ and
$n=q$. Each costs $T/p^2+W/(pt^{14})$. The harmonic sum up to
$t^{270}$ is at most $1+270\log t\le t^5$, giving total loss at
most $T/100+W/t^9$. Any remaining common prime in this range
is resonant, since the earlier tests already rule out primes
dividing $jqP$.

The union therefore removes at most $T/20+5W/t^9$, as proved in
\leanref{BeyondBox/CrossCensus/Total}{49}{BeyondBox.CrossCensus.Early.removal}. Since
$q^2\le64R^2\le64t^{1007}$, we have $W\le64P^2t^7T$.
The initial error is at most $W/t^{14}$. Thus one union of
rejected rows suffices for the regular census with cost $64P^2$,
uniformly for every selected triple once $t$ is large in terms
of the fixed data. This gives \leanref{BeyondBox/CrossCensus/Main}{62}{BeyondBox.CrossCensus.census}.
The large-prime and exceptional losses enter separately.

\subsection{The two large-prime exclusions}

Fix a nonsingular cubic $G(a,b)=a^3+Aab^2+Bb^3$ and write $Q=bG$.
Use the fixed geometric presentations and the
\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/lean/OAI/NumberTheory/Vojta/Statements.lean#L261}
{OpenAI statement of the truncated Vojta inequality} as inputs.
Set $H=t^{1000}$, $C=8K$ and $D=t^{1/8}$. For all sufficiently large $t$,
the radical estimate \leanref{BeyondBox/CrossExceptional/Radical}{46}{BeyondBox.CrossExceptional.box_eventually}
bounds the number of primitive vectors of height at most $U\le CH$
with nonzero quartic value and square part at least $Y>0$
by $D(1+U^2/Y)$. We may also take $\tau(n)\le D$ for
$1\le n\le (CH)^3$ and $4C^2D^3\le t$.
See \leanref{BeyondBox/CrossLarge/Cost}{36}{BeyondBox.CrossLarge.cost_eventually}.

Consider any finite set of valid rows with labels $(j,q,\theta)$.
Write $b=ju^2$, $g=\gcd(a,b)$ and $w=(a,b)/g$.
The squarefree decomposition of $b>0$ recovers $j,u$.
Given $a,b$, the modulus $q$ divides $G(a,b)$, which is positive and
at most $(CH)^3$. The congruence $a\equiv\theta b\bmod q^2$ determines
$\theta$ since $(q,b)=1$ and $0\le\theta<q^2$.
If $g$ is a fixed function of a divisor of $w_2$, each $w$ therefore
accounts for at most $D^2$ rows.
See \leanref{BeyondBox/CrossLarge/Fibres}{78}{BeyondBox.CrossLarge.reduced_fibre}.

On primitive rows with $(pq)^2\mid G(a,b)$ for some prime $p>t^5$,
the square part of $Q$ is at least $uq p\ge WRt^5$. Taking $g=1$
in the preceding argument gives at most $t(1+H^2/(WRt^5))$ rows.

Now suppose $p>L=t^{270}$ divides $a,u$. Since $g$ is coprime to $q$,
we have $q^2\mid G(w)$. The square part of $Q(w)$ is at least $R$.
Also $g^3q^2\le G(a,b)$ and $q\ge t^{500}$, so
$g\le CH/t^{300}$. Use $n=\lfloor CH/t^{300}\rfloor$.
If $p^2\mid g$, put $g=\lceil L^2\rceil+i$.
Otherwise write $g=p(i+1)$. In this case $p^2\mid b$ forces $p\mid w_2$.
In each case $0\le i<n$, and for fixed $i$ the preceding $D^2$ bound
applies. The corresponding lower bounds for $g$ are
$V_i=L^2+i$ and $V_i=L(i+1)$. In either case the charge at $i$ is at most
\[
 D^3\left(1+\frac{C^2H^2}{V_i^2 R}\right).
\]
For $x\ge1$, $x^{-2}\le 2/x-2/(x+1)$, giving
$\sum_{i<n} V_i^{-2}\le 2/L^2$ for each choice.
Summing both contributions gives at most
$t(H/t^{300}+H^2/(t^{540}R))$ rows, uniformly in the auxiliary primorial.
See \leanref{BeyondBox/CrossLarge/Ranges}{33}{BeyondBox.CrossLarge.common_stratum},
\leanref{BeyondBox/CrossLarge/Count}{47}{BeyondBox.CrossLarge.charged_box} and \leanref{BeyondBox/CrossLarge/Main}{85}{BeyondBox.CrossLarge.losses}.

\subsection{Counting the exceptional common primes together}

Write $H=t^{1000}$, $W^2J=H$, $t^{500}\le R$ and
$R^2\le t^{1007}$. Fix $K\ge1$ and a positive integer $P$. We use
the signed quartic $Q(x,y)=yG(x,y)$ with
$G(x,y)=x^3+Axy^2+By^3$ and $4A^3+27B^2\ne0$.
Assume (V) and the line and diagonal presentation used for the radical
estimate for $Q$. All thresholds below may depend on these fixed data.

\begin{lemma}
For all sufficiently large $t$, uniformly over the admissible scales
and all finite families of valid entries, the exceptional common primes
$p\le t^{270}$ admit a cover by groups indexed by $j$ and dyadic $M$.
For $U=t^{62}M^2$ each group has size at most
\[
  a_{j,M}^3 \frac{W}{M}\left(U+\frac{U^2}{R}\right),
  \qquad \sum_{j,M} a_{j,M}^3 \le t J .
\]
Here the size counts entries, each consisting of a triple
$(j,q,\theta)$ and a row $(a,u)$.
\end{lemma}

\begin{proof}
Use $D=t^{1/32}$, $C=1024P^2$ and $a_{j,M}=D^4$.
For a prime $p$ dividing both $a$ and $u$ put
$M=2^{\lfloor\log_2 p\rfloor}$. Validity supplies coprimality of $p$
to $jq$ and the short resonance. The extraction lemma
\leanref{BeyondBox/CrossSmall/Main}{25}{BeyondBox.CrossSmall.extract} gives $z=(z_1,z_2)$ with
\[
  |z_1|\le Ct^{51}M^2,\qquad 0<z_2\le Ct^{62}M,\qquad
  p\mid z_2,\qquad q^2\mid G(z),\qquad G(z)\ne0 .
\]
It also gives $z=gv$ with $g\ge1$, $v$ primitive and $v_2>0$, and
$m\ge1$ with $q\le gm$ and $m^2\mid Q(v)$.
Thus $g\le CU$, $\|v\|_\infty\le CU/g$ and the largest integer
whose square divides $Q(v)$ is at least $R/g$.

For primitive vectors of norm at most $B_0\le Ct^{1000}$ with
nonzero quartic value divisible by $d^2$ for some integer $d\ge Y>0$,
\leanref{BeyondBox/CrossExceptional/Radical}{46}{BeyondBox.CrossExceptional.box_eventually} gives the bound
$D(1+B_0^2/Y)$. Indeed the underlying box estimate allows an
arbitrarily small power of $B_0$ and both signs of $Q$.
If the box is nonempty then $B_0\ge1$. Replacing $Y$ by $\max(1,Y)$
preserves the counted vectors, so the estimate also applies when
$g>R$. Taking $B_0=CU/g$ and $Y=R/g$ bounds the vectors at fixed
$g$ by
\[
  D\left(1+\frac{C^2U^2}{gR}\right)
  \le D^4\left(1+\frac{U^2}{gR}\right).
\]
This is \leanref{BeyondBox/CrossExceptional/Vectors}{95}{BeyondBox.CrossExceptional.vector_cost}.

Now fix $g$ and $v$, hence $z$. Both $z_2$ and $|G(z)|$ are positive
integers of size at most $t^{4000}$ for large $t$, since
$CU\le t^{1000}$ and $1+|A|+|B|\le t$. Enumerate divisors $p$ of
$z_2$, divisors $q$ of $|G(z)|$, then the roots $\theta$ modulo $q^2$.
The divisor and root estimates give at most $D$ choices at each
step by using exponent $1/256000$ before absorbing constants.
The affine root is included by the index $(1,\theta)$ of the
projective root set. For each admissible triple with $p\ge M$,
the progression bound \leanref{BeyondBox/CrossPrime/Progression}{74}{BeyondBox.CrossPrime.progression}
gives at most $8KW/M\le DW/M$ rows with $p\mid u$. Thus the cost at
fixed $(g,v)$ is at most $D^4W/M$. This counts $p$ with $q$ and
$\theta$ and avoids a further factor of $M$.
See \leanref{BeyondBox/CrossExceptional/Fibres}{103}{BeyondBox.CrossExceptional.fibre_card} and
\leanref{BeyondBox/CrossExceptional/Fibres}{112}{BeyondBox.CrossExceptional.fibre_mem}.

There are at most $D^4U$ common factors to sum over, with reciprocal
sum at most $1+\log(t^{1000})\le D^2$. The latter is the usual
harmonic estimate from
\href{https://leanprover-community.github.io/mathlib4_docs/Mathlib/NumberTheory/Harmonic/Bounds.html}{Mathlib, Bounds on harmonic numbers}.
Combining the three bounds gives the claimed group size by
\leanref{BeyondBox/TwistAsymptotic/Exceptional}{42}{BeyondBox.TwistAsymptotic.ExceptionalGroup.combined}.
There are at most $2J$ integers $j$ and at most $D^2$ dyadic bins.
Consequently the sum of cubed coefficients is at most
$2JD^{14}\le JD^{32}=tJ$. The finite cover with these bounds is
\leanref{BeyondBox/CrossExceptional/Main}{59}{BeyondBox.CrossExceptional.groups_eventually}.
\end{proof}

To see the saving, use $M\le t^{270}$ and $R\ge t^{500}$ to obtain
\[
 \frac{U+U^2/R}{RM}
 \le t^{62-500}M+t^{124-1000}M^3 \le 2t^{-66}.
\]
Since $JRW=(R^2/H)H^2/(WR)$ and $R^2/H\le t^7$, the sum over the
cover fits the bound $2H^2/(WRt^4)$ used in
\leanref{BeyondBox/TwistAsymptotic/Late}{50}{BeyondBox.TwistAsymptotic.LateLoss.exceptional_le}.

\subsection*{Small twists. Primitive directions from the surviving rows}

For the cubic $G(a,b)=a^3+Aab^2+Bb^3$ choose
\[
 K=32(|A|+|B|+1),\qquad c=(32K^3)^{-1},\qquad
 \delta=K^3c/128.
\]
Let $H,J$ be dyadic and $W,R>0$ satisfy $W^2J=H$ and
$R^2cX=H^3J$. Write $v\sim V$ for $V\le v<2V$.

\begin{lemma}
Suppose a surviving row has $a\sim KH$, $u\sim W$, $j\sim J$,
$R\le q<8R$, $b=ju^2$, and $j$ squarefree. Suppose also that
\[
 0\le\theta<q^2,\qquad G(\theta,1)\equiv0\pmod{q^2},\qquad
 a\equiv\theta b\pmod{q^2},\qquad (q,b)=(j,a)=1.
\]
The exclusions remove every prime common to $a,u$, and, on primitive
pairs $(a,b)$, every prime $p$ with $(pq)^2\mid G(a,b)$.
Then $G(a,b)=eq^2$ for a positive squarefree $e$, and $d=je$
is squarefree with $\delta X\le d\le X$. The surviving rows
give distinct rational directions $a/b$.
\end{lemma}

\begin{proof}
Put $t=H^{1/1000}$. In the regular census, any common prime of $a,u$
up to $t^{270}$ lies in the exceptional class. The exceptional and
large common prime exclusions thus give $(a,u)=1$. Since $(a,j)=1$,
the pair $(a,b)$ is primitive. This justifies applying both the census
test up to $t^5$ and the large square exclusion above $t^5$.
\leanref{BeyondBox/CrossOutput/Divisibility}{26}{BeyondBox.CrossOutput.survives}
\leanref{BeyondBox/CrossOutput/Primitive}{21}{BeyondBox.CrossOutput.primitive}

We have $b\le8H$, so $b,4|A|b,4|B|b$ are all at most $a$.
Each of $|Aab^2|,|Bb^3|$ is at most $a^3/4$. Consequently
\[
 K^3 H^3/2\le G(a,b)\le16K^3H^3 .
\]
Homogeneity gives $G(a,b)\equiv b^3G(\theta,1)\pmod{q^2}$.
Thus $e=G(a,b)/q^2$ is a positive integer, and the square
exclusions give squarefreeness even at primes dividing $q$.
A common prime of $j,e$ would divide $b$ and $G(a,b)$, hence $a$,
contrary to primitivity. This proves squarefreeness of $d$.
Using the ranges for $j,q$ gives
\[
 \delta X=\frac{K^3H^3J}{128R^2}
 \le \frac{jG(a,b)}{q^2}
 \le\frac{32K^3H^3J}{R^2}=X.
\]
\leanref{BeyondBox/CrossOutput/Bounds}{39}{BeyondBox.CrossOutput.G_bounds}
\leanref{BeyondBox/CrossOutput/Divisibility}{20}{BeyondBox.CrossOutput.G_dvd}
\leanref{BeyondBox/CrossOutput/Primitive}{27}{BeyondBox.CrossOutput.numerator}
\leanref{BeyondBox/CrossOutput/Main}{60}{BeyondBox.CrossOutput.fits}

The direction determines the primitive positive pair $(a,b)$.
The decompositions $b=ju^2$ and $G(a,b)=eq^2$ then recover $j,u,e,q$
by uniqueness of squarefree parts. Since $(b,q)=1$, cancellation
of $b$ modulo $q^2$ determines the selected representative $\theta$.
The half-open windows for $a,j$ determine the dyadic indices.
\leanref{BeyondBox/TwistAsymptotic/Candidate}{113}{BeyondBox.TwistAsymptotic.Candidate.x_injective}
\leanref{BeyondBox/TwistAsymptotic/Band}{50}{BeyondBox.TwistAsymptotic.Candidate.Fits.unique}
\leanref{BeyondBox/CrossOutput/Primitive}{62}{BeyondBox.CrossOutput.recover}
\leanref{BeyondBox/CrossOutput/Main}{79}{BeyondBox.CrossOutput.output}
\end{proof}

\subsection*{Assembly of the crossing estimate}

Let $1/8\le\alpha_1<\alpha_2\le0.1252$ and put $n=\lambda-1$.
We use the estimates of the preceding crossing argument with fixed
curve coefficients $A,B$. Choose the numerator constant $K$ as in
the construction of the surviving records, and put $c=1/(32K^3)$.
The small primes up to $L$ have product $P$. First choose $L$ so
that the modulus supply and the regular census both apply, then take
the dyadic scales sufficiently large for all the individual estimates.
For each scale write $H=t^{1000}$,
$W^2J=H$ and $R^2 c X=H^3J$.

The modulus supply gives at least $dJR(\log R)^n$ good triples for
some fixed $d>0$. A triple has expected row count
$KHW/(P^2q^2)$. Since $q<8R$ and $\log R\ge(\log X)/5$, choose
a common $\mu>0$ such that
\[
 \mu^2\le c,\qquad 64P^2\mu\le1,\qquad 2\cdot5^n\mu\le d.
\]
There are at least $2\mu JR(\log X)^n$ triples, each with expectation
at least $\mu HW/R^2$. The regular census keeps at least half this
expectation. Using $JWH/R=\sqrt{cX}$, its total is therefore at
least $(\mu^2/2)\sqrt{cX}(\log X)^n$.
\leanref{BeyondBox/TwistCrossing/Regular}{62}{BeyondBox.TwistCrossing.regular_rows}
\leanref{BeyondBox/TwistCrossing/Block}{68}{BeyondBox.TwistCrossing.block}

From these rows remove the large square and common prime cases and
the union of exceptional groups. The combined upper bound is
$6t^{-4}\sqrt{cX}$, so $24\le\mu^2 t^4$ suffices to leave at least
$(\mu^3/4)\sqrt X(\log X)^n$ rows. If a common prime of $a,u$
survived, it would be either above $t^{270}$ or in the exceptional
groups. Both cases have been removed. Primitivity follows using
$(a,j)=1$. A further square in $G/q^2$ is excluded for primes at
most $t^5$ by the early tests and above $t^5$ by the large square
bound. This gives the exact squarefree decompositions required by
the output construction.
\leanref{BeyondBox/TwistCrossing/Late}{28}{BeyondBox.TwistCrossing.late}

The uniform lower bound on $t$ in the dyadic choices permits these
arguments in every block at once. The output maps are injective
inside the blocks. Equality of two rational directions recovers the
primitive numerator and denominator, hence both squarefree
decompositions. The half-open ranges of the numerator and of $j$
then recover the block. There are $\gg(\log X)^2$ blocks, so the
gain in directions is $\gg\sqrt X(\log X)^{\lambda+1}$.
\leanref{BeyondBox/TwistCrossing/Family}{40}{BeyondBox.TwistCrossing.assemble}
\leanref{BeyondBox/TwistCrossing/Main}{35}{BeyondBox.TwistCrossing.crossing}

\subsection*{A pair estimate sufficient for both one-point conclusions}

The passage from directions to twists needs only a power strictly
below $1/2$. The following argument avoids the uncut parameter
asymptotic. It uses (V), the fixed Kummer geometry, the line and
diagonal presentations of the binary forms, and integral free
coordinates with the canonical height multiplication law.

For an admissible cover of genus $g\ge2$, put $m=2g+2$ and
$T=X^{1/6}$. Its primitive samples with absolute squarefree kernel
at most $X$ also have kernel at most $T^m$. For heights at most
$T^{11/10}$ use the density estimate with slack $1/10$ and the
elementary bound $2\log H+O(1)$ on the logarithmic score.
This costs $O(T^{231/100})$. Above that cutoff the radical tail
estimate costs $O(T^{2-\kappa})$ for some $\kappa>0$. Both are
$O(T^{12/5})=O(X^{2/5})$. The bound holds on every finite subset,
so the parameter set is finite with the same cardinality bound.
A rational parameter uses its coprime numerator and denominator as
a sample. Each parameter contributes at most two ordered
specializations. The fixed-cover support theorem, with error
exponent $2/5$, gives $O(X^{2/5})$ independent pairs in total.
\leanref{BeyondBox/TwistCrossing/Weak}{50}{BeyondBox.TwistCrossing.weak_count}
\leanref{BeyondBox/TwistCrossing/Projection}{53}{BeyondBox.TwistCrossing.weak_projection}

After charging the exceptional directions to those pairs and to a
fixed finite set of twists, the saturated line calculation gives
\[
 |A_\alpha(X)-w_E N_\alpha(X)|\ll X^{2/5}
 \qquad(0<\alpha<3/8).
\]
Here $w_E$ is the number of rational branch points. The error is
negligible on the main scale, giving the one-point asymptotic
through $1/8$. For the crossing result subtract the exact lower
bound $A_{\alpha_1}\ge w_E N_{\alpha_1}$ from the upper estimate
at $\alpha_2$.
\leanref{BeyondBox/TwistCrossing/Error}{80}{BeyondBox.TwistCrossing.PairGeometry.error}
\leanref{BeyondBox/TwistCrossing/Transfer}{54}{BeyondBox.TwistCrossing.extended_one_point}

Consequently
\[
 N_{\alpha_2}(X)-N_{\alpha_1}(X)\gg\sqrt X(\log X)^{\lambda+1}.
\]
Any two limiting coefficients at these thresholds must be strictly
ordered. Existence of an equivalent beyond the transition is not
established.
\leanref{BeyondBox/TwistCrossing/Main}{53}{BeyondBox.TwistCrossing.gain}
\leanref{BeyondBox/TwistCrossing/Main}{62}{BeyondBox.TwistCrossing.strict}

\chapter{Where more theory would pay off}
\label{fw:chapter}
\markboth{Research priorities}{}
\section{A choice of next problem}
\callout{First research priority}{Develop an average over sparse projective root lattices with exact square part. Start with the split quartic $ab(a-b)(a+b)$ immediately above $H=\sqrt X$. It has a known contribution from that range in the conditional draft, explicit local factors, and an independent multiplicity test. If successful, try the same comparison on the weighted icosahedral family.}
This choice reflects three criteria. The estimate should be testable on a family already computed, the missing step should have a specified scale, and a successful proof should address more than one conjecture. The field and twist problems meet all three. Progress on signed interval errors would have a large payoff too, but even a sharp count on every individual small box has the wrong logical form to settle it.

\section{Sparse lattices with the square part kept exact}
For a first experiment fix $0<\zeta<1/2500$ and take dyadic
$H=X^{1/2+\zeta}$, $m\asymp H^2/\sqrt X$. Work in a compact archimedean sector on which $Q(v)\asymp H^4>0$ and impose
\[
        v=(a,b)\ {\rm primitive},\quad Q(v)=m^2d,\quad
        d\ {\rm squarefree},\quad X/2<d\le X .
\]
Here $m/H\asymp X^\zeta$ and the area per projective root lattice is $\asymp X^{-2\zeta}$. Restrict first to odd $m$, separate the four linear factors and prescribe disjoint odd prime supports. Count with smooth weights in each of the four square parts, away from the edges of the logarithmic region. The first target is an asymptotic for a \emph{sum} of the root-lattice counts with error smaller than the sum of their local-volume predictions. Insisting on a relative error on each lattice would be impossible since a positive integer cannot approach a positive mean tending to zero.

The exactness condition is essential. Replacing it by divisibility marks all divisors of a square part, changing the predicted logarithms. A proof must either bound the tail uniformly after M\"obius inversion or impose exact valuations at the outset. The positive result in the short strip of Chapter~\ref{tw:chapter} supplies a check on the size of the answer. Once the sector estimate is available one still has to restore cusps, transition faces, nonprimitive vectors and multiples of smaller points.

\subsection{Two distinct estimates suffice for a field count}
The comparison can be organized with an elementary lemma. It shows why it can be wasteful to demand pointwise bounds on every exceptional field.
\begin{lemma}[Counting after removing symmetries]\label{fw:orbits}
Let a finite group $\Gamma$ act on a finite parameter set $T$ preserving a map $\pi:T\to\mathcal O$. Let $B$ count elements with nontrivial stabilizer. Let $C$ count ordered pairs of \emph{distinct orbits} having the same image. Then
\[
 \left|\,|\pi(T)|-\frac{|T|}{|\Gamma|}\right|\le B+C/2 .
\]
If $J=|T/\Gamma|$, one also has $|\pi(T)|\ge J^2/(J+C)$ when $T$ is nonempty.
\end{lemma}
\begin{proof}
Exceptional orbits change the free orbit quotient by at most $B$. With $k_o$ the number of orbits over $o$, one has
$J-|\pi(T)|=\sum_{k_o>0}(k_o-1)\le\sum_o k_o(k_o-1)/2=C/2$.
Cauchy--Schwarz gives the second assertion.
\end{proof}
In a specialization asymptotic, small $B$ and $C=o(J)$ recover the leading coefficient. For a lower bound of the right power, $C\le J^{1+o(1)}$ suffices. Even this can be weakened by deleting a small set of high-multiplicity images while retaining $J^{1-o(1)}$ orbits. This distinction suggests using weighted pair counts over square divisors before trying to control the largest individual fibre.

\subsection{A numerical target for icosahedral fields}
In the notation of Chapter~\ref{fi:chapter}, set $q\asymp H^\kappa$ and write $-R=nq^2$. The three tests below separate the arithmetic and geometric losses.
\begin{enumerate}
\item \textbf{A first gain.} At $\kappa=8/5$, the missing short-coordinate saving is $2\kappa-3=1/5$ in place of $1/8$. Test the count on three balanced prime factors of $q$, keeping the local nonsingularity and squarefree remainder conditions. If the predicted exponent survives all sieves and repetitions, then $b=17/29$ and $b/30=17/870$. This is a proposed benchmark.
\item \textbf{The independent geometric limit.} As $\kappa$ approaches two the present repetition argument needs increasingly many copies. Its strict margin vanishes at two. The diagnostic is an average off-symmetry collision bound of the strength in Lemma~\ref{fw:orbits} when $\kappa$ first exceeds two. Sharper Fourier estimates by themselves do not supply it.
\item \textbf{The distant target.} At $\kappa=4$ the formal count is $H^{1+o(1)}$ and $n$ is of size $H$. Enough distinct $n$ would yield the regular $A_5$ lower exponent $1/30$. This extrapolation requires new estimates on both sides of the preceding divide.
\end{enumerate}
A complementary programme would construct other regular covers with simple inertia, then test the ratio between the supply of fields and the fixed-cover specialization exponent $1/(|G|+g-1)$. A count for a single cover gives only the numerator of a density problem.

\section{Signed errors for the universal thin window}
The sharpest outstanding analytic target in this volume is the centered pair count at exponent $11/10$ for \emph{every} coefficient of irrationality exponent two. The moment theorem, the metric result and the dimension-one set of selected coefficients all allow exceptional coefficients. Even a very good variance over multipliers need not exclude the single multiplier selected by a given convergent.

A useful quantitative test follows by separating a coherent mean from its energy. Write $z_i$ for the normalized primitive-character discrepancies indexed by a family of $L$ nearby fractions. Then
\[
       \left|\frac1L\sum_i z_i\right|^2=
       \frac1{L^2}\sum_i|z_i|^2+
       \frac1{L^2}\sum_{i\ne j}z_i\overline{z_j}.
\]
The last sum is real. Once the first term is $o(1)$ an upper bound $o(L^2)$ on the unnormalized second sum suffices. The identity is elementary. The difficult part is to make it useful while retaining the sharp cutoff on the target and the primitive conductor condition of Chapter~\ref{an:chapter}. Replacing every term by its absolute value can lose precisely this cancellation.

\subsection*{Square parts, symmetries and signed discrepancies}

\paragraph{The sparse scale.}
Put \(H=X^{1/2+\zeta}\), where \(X>0\) and \(\zeta>0\).
The inequalities \(cH^2/\sqrt X\le m\le CH^2/\sqrt X\) with \(c>0\) give
\[
 cX^\zeta\le m/H\le CX^\zeta,\qquad
 C^{-2}X^{-2\zeta}\le H^2/m^2\le c^{-2}X^{-2\zeta}.
\]
Thus the first ratio tends to infinity and the area prediction tends to zero.
Whenever \(0<p\le1/2\) and \(n\) is a nonnegative integer,
\(\lvert n/p-1\rvert\ge1\). Indeed, \(n=0\) gives equality and \(n\ge1\)
gives \(n/p\ge2\). This rules out a relative asymptotic on each lattice
with a positive vanishing prediction. See \leanref{BeyondBox/Frontiers/Sparse}{42}{BeyondBox.Frontiers.sparse_bounds}
and \leanref{BeyondBox/Frontiers/Sparse}{96}{BeyondBox.Frontiers.sparse_obstruction}.

For \(q=m^2d>0\) with \(d\) squarefree, the marks \(r^2\mid q\) are indexed
by all divisors \(r\mid m\). To prove the forward implication write
\(r=ga,\ m=gb\), where \((a,b)=1\). Cancelling \(g^2\) yields
\(a^2\mid b^2d\), hence \(a^2\mid d\) and \(a=1\).
The reverse implication follows by squaring. In particular, two such
square parts divide one another and coincide. For any candidate \(u^2\mid q\),
apply this description to \(q/u^2=v^2e\) with \(e\) squarefree. It gives
\[
 \sum_{(ur)^2\mid q}\mu(r)=\sum_{r\mid v}\mu(r)
   ={\bf1}_{v=1}={\bf1}_{q/u^2\ {\rm squarefree}}.
\]
The middle equality uses the M\"obius--zeta convolution in
\emph{Mathlib, Arithmetic functions, M\"obius function},
\url{https://leanprover-community.github.io/mathlib4_docs/Mathlib/NumberTheory/ArithmeticFunction/Moebius.html}.
The finite identity \leanref{BeyondBox/Frontiers/Exact}{78}{BeyondBox.Frontiers.exact_marks} leaves the
analytic tail estimate open.

\paragraph{Counting after removing symmetries.}
Let a finite group \(\Gamma\) act on a finite set \(T\) and preserve
\(\pi:T\to\mathcal O\). Write \(J=\lvert T/\Gamma\rvert\) and let \(B\)
count parameters with a nontrivial stabilizer.
By Burnside's lemma,
\[
 J\lvert\Gamma\rvert-\lvert T\rvert
  =\sum_{1\ne g\in\Gamma}\lvert\operatorname{Fix}(g)\rvert
  \in[0,(\lvert\Gamma\rvert-1)B],
\]
since each summand counts only such parameters.
The action formula is proved in \emph{Mathlib, Group actions and quotients},
\url{https://leanprover-community.github.io/mathlib4_docs/Mathlib/GroupTheory/GroupAction/Quotient.html}.
Invariance gives a map on the orbit quotient with exactly the same image.
For each output \(o\) let \(k_o\) count its preimages in this quotient.
The number \(C\) of ordered pairs of distinct orbits with a common image
is \(\sum_o k_o(k_o-1)\). Thus, writing \(D=\lvert\pi(T)\rvert\),
\[
 0\le J-D=\sum_{k_o>0}(k_o-1)\le C/2,\qquad
 J^2\le D\sum_o k_o^2=D(J+C).
\]
The first inequality uses \(2(k-1)\le k(k-1)\) for every integer \(k\ge1\).
The second is Cauchy--Schwarz over the image. Subtracting the two
nonnegative losses gives
\[
 \left|D-\frac{\lvert T\rvert}{\lvert\Gamma\rvert}\right|
 \le\max(B,C/2)\le B+C/2.
\]
For nonempty \(T\), division by \(J+C\) also gives the stated lower bound.
See \leanref{BeyondBox/Frontiers/Orbits}{93}{BeyondBox.Frontiers.count_after_symmetries}
and \leanref{BeyondBox/Frontiers/Orbits}{74}{BeyondBox.Frontiers.orbit_lower}.

If \(B,C=o(J)\) and the sets are eventually nonempty, both
\(D/J\) and \(\lvert T\rvert/(\lvert\Gamma\rvert J)\) tend to one.
For a fixed group the leading coefficient of the parameter count is
therefore divided by \(\lvert\Gamma\rvert\).
For the weaker exponent claim, retain \(K\) orbits with \(C'\) ordered
collisions among them. The same second moment gives \(K^2\le D(K+C')\).
If \(J\to\infty\), \(K\ge J^{1-\delta}\) and \(C'\le J^{1+\delta}\)
eventually for each \(\delta>0\), then
\[
 D\ge \tfrac12 J^{1-3\delta}\ge J^{1-\eps}
\]
eventually on taking \(\delta=\eps/4\).
This includes keeping every orbit. See \leanref{BeyondBox/Frontiers/Leading}{69}{BeyondBox.Frontiers.leading_coefficient}
and \leanref{BeyondBox/Frontiers/Leading}{106}{BeyondBox.Frontiers.retained_exponent}.

\paragraph{The numerical targets.}
On the formal scales \(H^5H^\kappa H^{-2\kappa}=H^{5-\kappa}\)
and \(H^9/(H^\kappa)^2=H^{9-2\kappa}\), the two exponents are
\(b=(5-\kappa)/(9-2\kappa)\) and \(b/30\).
At \(8/5\) these are \(17/29\) and \(17/870\).
The saving \(2\kappa-3=1/5\) exceeds \(1/8\) by \(3/40\).
For an integer \(s\ge0\), the strict inequality \((2-\kappa)s>10\)
is achievable exactly when \(\kappa<2\). It forces \(s>L\)
once \(\kappa>2-10/(L+1)\) for any fixed nonnegative integer \(L\).
At \(4\) both powers of \(H\) equal one and \(b/30=1/30\).
These computations in \leanref{BeyondBox/Frontiers/Benchmarks}{27}{BeyondBox.Frontiers.formal_scales}
and \leanref{BeyondBox/Frontiers/Benchmarks}{64}{BeyondBox.Frontiers.copies_grow} give no new field count.

\paragraph{Signed errors.}
For complex \(z_i\) indexed by a finite family of size \(L>0\), expand
the product of the sum with its conjugate and partition the ordered pairs.
This gives
\[
 \left|\frac1L\sum_i z_i\right|^2
   =\frac{1}{L^2}\sum_i |z_i|^2
    +\frac{1}{L^2}\sum_{i\ne j} z_i\overline{z_j}.
\]
The unnormalized off-diagonal sum is real as the difference of two real
numbers. If it is at most \(U=o(L^2)\) and the normalized diagonal tends
to zero, the nonnegative left side is squeezed to zero. Taking square
roots gives convergence of the complex mean to zero. This uses only
a signed upper bound. See \leanref{BeyondBox/Frontiers/Energy}{56}{BeyondBox.Frontiers.signed_identity},
\leanref{BeyondBox/Frontiers/Energy}{45}{BeyondBox.Frontiers.cross_real} and
\leanref{BeyondBox/Frontiers/Energy}{70}{BeyondBox.Frontiers.mean_tendsto_zero}. Proving the required bound
for the sharp primitive-character discrepancies remains open.

The first computation should classify common contributions with
$Aw-Qk=\pm(nX-mY)$ in the convergent basis of Chapter~\ref{an:chapter}. A single product $w$ can be selected by many neighbouring fractions. Isolate these terms before applying a large-sieve or dispersion estimate. A second test should compare a smoothed target with the original indicator by a bound on both boundary intervals of the requisite strength. A proof for product-shaped weights alone would leave that last step unresolved.

\section{The next genuinely local comparison}
BC has a concrete stress test. Take three comparable odd primes $p,r,s\asymp P$, conductor triple
\[
                 (p^5s^5,p^5r^5,r^5s^5)
\]
and lengths near $P^{5-1/12}$. At conflicting depth-one cancellations BC, Proposition 13.2, shows that every single-cancellation reading can miss the desired period scale by a power of $P$. This is unusually valuable negative evidence. Test any new determinant criterion on the explicit configuration there before attempting a general proof.

The natural object to measure is the lattice of \emph{all six} entries in a collision, with the three local congruences imposed together. At each prime record the successive images of a saturated direction lattice at the relevant powers, including the change in rank under reduction. A valid comparison should specialize to Lemmas~\ref{pr:flat} and \ref{pr:converse} at one level, combine compatible signs on forests, and bound the weighted sum over collisions when no sign works globally. A test that only reselects a single period fails the last benchmark. The desired bound is still \eqref{bc:moment}, without a new power loss.

\section{Three further tests of transferability}
\begin{description}[style=unboxed,leftmargin=1.4em,labelwidth=0pt]
\item[Hyperelliptic sources.] For a given $E$ and $r=3,4$, determine the smallest genus and map degrees of an odd independent tuple. For an irreducible cubic, start at $2g+2\ge3r$ with $g\ge r$. Determine whether the branch permutation module and the principal polarization allow the extremal isogeny factor. A positive result would turn a geometric maximum into an explicit twist count. A negative result would improve the upper exponent.

\item[Prime factors and divisor laws.] At the critical power
$\delta=\log(r+1)-1$, a single atom rules out the proposed
uniform approximation. The same obstruction survives multiplying
the width by any fixed power of $\log\log X$, as shown in
Chapter~\ref{an:chapter}. What happens at a width adapted to the
actual divisor count, or with a larger deterministic correction?
The averaged Titchmarsh problem also requires prime distribution.

\item[Moving varieties.] In the cap and band arguments isolate the weakest uniform curve bound that still excludes accumulation on the exceptional locus. Compare the short-box route with the independent height-counting route on the same degenerating conics. An explicit uniform dependence on degree here would also clarify what can be varied in the projected-curve comparison.
\end{description}

\section{What the dependencies separate}
The sharp cutoff, recombination of divisors and dilation argument in
Chapter~\ref{pa:chapter} use analytic estimates independent of the
geometric comparison of Chapter~\ref{pr:chapter}. The split-cubic test in
Proposition~\ref{tw:four} is also independent of the proposed higher-rank
equivalent. In contrast, branches using a fixed model need its construction
and local comparisons before the conditional count can be applied. An
exponent obtained from the formal implication alone does not establish that
such a model exists.

\section*{How to tell whether a new comparison is stronger}
\noindent A proposed improvement should change a conclusion on at least one of these explicit tests. The second column describes an actual limitation of a proof in this volume. The last column specifies what success would look like.
\par\medskip
\noindent{\small\renewcommand{\arraystretch}{1.24}\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\dimexpr\linewidth-3pt\relax}{@{}L{31mm}XX@{}}
\toprule
\textbf{Test} & \textbf{Current limitation} & \textbf{Useful outcome}\\
\midrule
Three conductor edges & Depth patterns $(1,1,1)$ and $(1,1,2)$ at exponent five can evade a single period. & A bound for all six entries with no power loss on either pattern.\\
A fixed irrational & Variance in the multiplier allows an exceptional sequence of convergents. & Cancellation in the signed primitive average with the unweighted interval retained.\\
Weighted quintic family & The analytic count reaches $\kappa<25/16$ and repetition control uses $\kappa<2$. & Demonstrate the sieve at $8/5$, then treat repetition separately at two.\\
One-point twists & The expected occupancy becomes smaller than one beyond $H=\sqrt X$. & An equivalent in a fixed sector with $H=X^{1/2+\zeta}$ and exact square part.\\
Higher-rank twists & The maximum defining $b_r$ may be empty. & Construct an extremal family for a new $(E,r)$ or exclude one candidate genus.\\
\bottomrule
\end{tabularx}}
\par\medskip
\noindent The common lesson is to keep the variable that the final assertion quantifies over. The modulus, arc centre, square part and symmetry orbit each disappear in a tempting weaker formulation. Restoring one of them after averaging is a separate theorem.

\appendix
\chapter{Guide to the original manuscripts}\label{ap:guide}
\markboth{Manuscript guide}{}

The following short names identify the drafts from which the statements
were drawn. The numbers after the titles refer to their original page
counts. These names record provenance. Earlier formulations can differ
from the results proved in this edition.

\capline{Reading the status labels}
\noindent\textbf{Height input} includes (V) and the additional arguments specified in the text. \textbf{No (V)} indicates a draft with no dependence on that height assumption. \textbf{External input} signals a named analytic estimate that requires verification. \textbf{Mixed} separates results with different assumptions. A \textbf{pilot}, \textbf{partial} result or \textbf{reduction} identifies a target or a conditional route. The earlier version and internal review are part of the history of one argument.

\section*{A\quad Boxes, projections and sparse equations}
\par\medskip\noindent\begin{minipage}{\linewidth}
{\color{sea}\bfseries\sffamily A01}\enspace\src{Box_Congruences}\hfill{\footnotesize\sffamily\color{quiet}Height input\enspace / \enspace 55 pp.}\par
\vspace{1pt}{\small\raggedright The foundational text. Short boxes, partial leading coefficients, signed lists, conductor cycles and the fifth-power obstruction.\par}\end{minipage}
\par\medskip\noindent\begin{minipage}{\linewidth}
{\color{sea}\bfseries\sffamily A02}\enspace\src{Projected_Boxes}\hfill{\footnotesize\sffamily\color{quiet}Pilot\enspace / \enspace 7 pp.}\par
\vspace{1pt}{\small\raggedright A second equation cuts the rank-two surface down to curves. The supporting surface motivated the next argument.\par}\end{minipage}
\par\medskip\noindent\begin{minipage}{\linewidth}
{\color{sea}\bfseries\sffamily A03}\enspace\src{Progression_Fibres}\hfill{\footnotesize\sffamily\color{quiet}Height input\enspace / \enspace 15 pp.}\par
\vspace{1pt}{\small\raggedright Arbitrary fixed ranks and bounded doubling. Sharp product scale, energy and a short character-sum application.\par}\end{minipage}
\par\medskip\noindent\begin{minipage}{\linewidth}
{\color{sea}\bfseries\sffamily A04}\enspace\src{Reciprocal_Progressions}\hfill{\footnotesize\sffamily\color{quiet}Height input\enspace / \enspace 7 pp.}\par
\vspace{1pt}{\small\raggedright A projected partial-coefficient test, all fixed weighted moments and bilinear reciprocal cancellation.\par}\end{minipage}
\par\medskip\noindent\begin{minipage}{\linewidth}
{\color{sea}\bfseries\sffamily A05}\enspace\src{Mixed_Norms}\hfill{\footnotesize\sffamily\color{quiet}Height input\enspace / \enspace 19 pp.}\par
\vspace{1pt}{\small\raggedright Translated circles, norms from squarefree algebras, invertible mixed products and a sparse-matrix refinement.\par}\end{minipage}
\par\medskip\noindent\begin{minipage}{\linewidth}
{\color{sea}\bfseries\sffamily A06}\enspace\src{Sparse_Varieties}\hfill{\footnotesize\sffamily\color{quiet}Height input\enspace / \enspace 28 pp.}\par
\vspace{1pt}{\small\raggedright A common comparison for blocks, cubics, higher degrees, exceptional paths and common grids.\par}\end{minipage}
\par\medskip\noindent\begin{minipage}{\linewidth}
{\color{sea}\bfseries\sffamily A07}\enspace\src{Expansion_Threshold}\hfill{\footnotesize\sffamily\color{quiet}Pilot\enspace / \enspace 10 pp.}\par
\vspace{1pt}{\small\raggedright The cubic at the square-root scale. A reduction motivating the stronger plane estimate.\par}\end{minipage}
\par\medskip\noindent\begin{minipage}{\linewidth}
{\color{sea}\bfseries\sffamily A08}\enspace\src{Projected_Curves}\hfill{\footnotesize\sffamily\color{quiet}Height input\enspace / \enspace 31 pp.}\par
\vspace{1pt}{\small\raggedright Area bound for path-free plane curves. Independent review of the descent to bounded contact is important.\par}\end{minipage}
\par\medskip\noindent\begin{minipage}{\linewidth}
{\color{sea}\bfseries\sffamily A09}\enspace\src{One_Structured_Input}\hfill{\footnotesize\sffamily\color{quiet}Partial\enspace / \enspace 7 pp.}\par
\vspace{1pt}{\small\raggedright Mixed energy reduction and a Gaussian special case under Hecke GRH. The unrestricted estimate is open here.\par}\end{minipage}
\clearpage
\section*{B\quad Quadratic pairs, correlations and gaps}
\par\medskip\noindent\begin{minipage}{\linewidth}
{\color{sea}\bfseries\sffamily B01}\enspace\src{Quadratic_Pair_Correlation}\hfill{\footnotesize\sffamily\color{quiet}Earlier draft\enspace / \enspace 13 pp.}\par
\vspace{1pt}{\small\raggedright Original pair-correlation argument. Use the revision and audit for the operative version.\par}\end{minipage}
\par\medskip\noindent\begin{minipage}{\linewidth}
{\color{sea}\bfseries\sffamily B02}\enspace\src{Pair_Correlation_Audit}\hfill{\footnotesize\sffamily\color{quiet}Review\enspace / \enspace 5 pp.}\par
\vspace{1pt}{\small\raggedright Internal review of the shape comparison, Lemma 6, recombination, error terms and order of limits.\par}\end{minipage}
\par\medskip\noindent\begin{minipage}{\linewidth}
{\color{sea}\bfseries\sffamily B03}\enspace\src{Quadratic_Pair_Correlation_Revised}\hfill{\footnotesize\sffamily\color{quiet}No (V)\enspace / \enspace 15 pp.}\par
\vspace{1pt}{\small\raggedright The main analytic paper. Rational product estimates and moving-arc pair correlation below irrationality exponent three.\par}\end{minipage}
\par\medskip\noindent\begin{minipage}{\linewidth}
{\color{sea}\bfseries\sffamily B04}\enspace\src{Quadratic_Endpoint}\hfill{\footnotesize\sffamily\color{quiet}Reduction\enspace / \enspace 6 pp.}\par
\vspace{1pt}{\small\raggedright Continued-fraction criterion using the rational product estimate. Necessity is separate.\par}\end{minipage}
\par\medskip\noindent\begin{minipage}{\linewidth}
{\color{sea}\bfseries\sffamily B05}\enspace\src{Thinner_Quadratic_Windows}\hfill{\footnotesize\sffamily\color{quiet}No (V)\enspace / \enspace 13 pp.}\par
\vspace{1pt}{\small\raggedright Logarithmic thinning and consecutive targets. Does not establish arbitrary power thinning.\par}\end{minipage}
\par\medskip\noindent\begin{minipage}{\linewidth}
{\color{sea}\bfseries\sffamily B06}\enspace\src{Quadratic_Correlations}\hfill{\footnotesize\sffamily\color{quiet}No (V)\enspace / \enspace 6 pp.}\par
\vspace{1pt}{\small\raggedright A fourth-order failure construction compatible with Poissonian pairs on a set of dimension three quarters.\par}\end{minipage}
\par\medskip\noindent\begin{minipage}{\linewidth}
{\color{sea}\bfseries\sffamily B07}\enspace\src{Quadratic_Scale_Spectrum}\hfill{\footnotesize\sffamily\color{quiet}No (V)\enspace / \enspace 8 pp.}\par
\vspace{1pt}{\small\raggedright Metric shrinking scales and Hausdorff dimensions of failure sets.\par}\end{minipage}
\par\medskip\noindent\begin{minipage}{\linewidth}
{\color{sea}\bfseries\sffamily B08}\enspace\src{Quadratic_Targets}\hfill{\footnotesize\sffamily\color{quiet}No (V)\enspace / \enspace 7 pp.}\par
\vspace{1pt}{\small\raggedright A fixed irrational and almost every target. A prescribed center requires more.\par}\end{minipage}
\par\medskip\noindent\begin{minipage}{\linewidth}
{\color{sea}\bfseries\sffamily B09}\enspace\src{Pell_Minimal_Gaps}\hfill{\footnotesize\sffamily\color{quiet}No (V)\enspace / \enspace 5 pp.}\par
\vspace{1pt}{\small\raggedright Quadratic irrational minimum spacings, multiplicities and a norm-two construction for billiards.\par}\end{minipage}
\par\medskip\noindent\begin{minipage}{\linewidth}
{\color{sea}\bfseries\sffamily B10}\enspace\src{Billiard_Gap_Law}\hfill{\footnotesize\sffamily\color{quiet}No (V)\enspace / \enspace 7 pp.}\par
\vspace{1pt}{\small\raggedright A metric convergence and divergence criterion for the smallest rectangular billiard gap.\par}\end{minipage}
\clearpage
\section*{C\quad Mean values, local laws and exceptional sets}
\par\medskip\noindent\begin{minipage}{\linewidth}
{\color{sea}\bfseries\sffamily C01}\enspace\src{Modular_Mean_Values}\hfill{\footnotesize\sffamily\color{quiet}Height input\enspace / \enspace 12 pp.}\par
\vspace{1pt}{\small\raggedright Modular power sums with separate degree thresholds and a conditional sharp weighted mean value.\par}\end{minipage}
\par\medskip\noindent\begin{minipage}{\linewidth}
{\color{sea}\bfseries\sffamily C02}\enspace\src{Averaged_Hyperbola_Moments}\hfill{\footnotesize\sffamily\color{quiet}Mixed\enspace / \enspace 12 pp.}\par
\vspace{1pt}{\small\raggedright Translated-box variance, unconditional and conditional estimates, and a fourth-moment criterion.\par}\end{minipage}
\par\medskip\noindent\begin{minipage}{\linewidth}
{\color{sea}\bfseries\sffamily C03}\enspace\src{Shared_Frequency}\hfill{\footnotesize\sffamily\color{quiet}Mixed\enspace / \enspace 11 pp.}\par
\vspace{1pt}{\small\raggedright One-translation variance and the effect of changing the target weight. Some estimates also require GRH.\par}\end{minipage}
\par\medskip\noindent\begin{minipage}{\linewidth}
{\color{sea}\bfseries\sffamily C04}\enspace\src{Exceptional_Multipliers}\hfill{\footnotesize\sffamily\color{quiet}Partial\enspace / \enspace 14 pp.}\par
\vspace{1pt}{\small\raggedright Primitive-character reduction, selected coefficients and the common signed bias required for failure at scale 11/10.\par}\end{minipage}
\par\medskip\noindent\begin{minipage}{\linewidth}
{\color{sea}\bfseries\sffamily C05}\enspace\src{Spherical_Caps}\hfill{\footnotesize\sffamily\color{quiet}Height input\enspace / \enspace 6 pp.}\par
\vspace{1pt}{\small\raggedright The proposed cap bound, including rational centers. Requires control of exceptional curves.\par}\end{minipage}
\par\medskip\noindent\begin{minipage}{\linewidth}
{\color{sea}\bfseries\sffamily C06}\enspace\src{Spherical_Bands}\hfill{\footnotesize\sffamily\color{quiet}Height input\enspace / \enspace 8 pp.}\par
\vspace{1pt}{\small\raggedright Unit slabs, the one-band estimate and restriction to straight geodesics with a curve input.\par}\end{minipage}
\par\medskip\noindent\begin{minipage}{\linewidth}
{\color{sea}\bfseries\sffamily C07}\enspace\src{Localised_Titchmarsh}\hfill{\footnotesize\sffamily\color{quiet}External input\enspace / \enspace 10 pp.}\par
\vspace{1pt}{\small\raggedright Marked factors in short intervals at shifted primes. The marked prime estimate is a named analytic input.\par}\end{minipage}
\par\medskip\noindent\begin{minipage}{\linewidth}
{\color{sea}\bfseries\sffamily C08}\enspace\src{Random_Products}\hfill{\footnotesize\sffamily\color{quiet}No (V)\enspace / \enspace 6 pp.}\par
\vspace{1pt}{\small\raggedright Conditional densities for random series. The regularity threshold depends on the largest prefix mass.\par}\end{minipage}
\par\medskip\noindent\begin{minipage}{\linewidth}
{\color{sea}\bfseries\sffamily C09}\enspace\src{Divisor_Local_Law}\hfill{\footnotesize\sffamily\color{quiet}No (V)\enspace / \enspace 5 pp.}\par
\vspace{1pt}{\small\raggedright Uniform local laws in probability for divisors of powers and close divisor ratios.\par}\end{minipage}
\par\medskip\noindent\begin{minipage}{\linewidth}
{\color{sea}\bfseries\sffamily C10}\enspace\src{Uniform_Littlewood}\hfill{\footnotesize\sffamily\color{quiet}No (V)\enspace / \enspace 5 pp.}\par
\vspace{1pt}{\small\raggedright One prime versus several primes for the uniform mixed minimum, with distinct metric and game conclusions.\par}\end{minipage}
\clearpage
\section*{D\quad Fields, square divisors and quadratic twists}
\par\medskip\noindent\begin{minipage}{\linewidth}
{\color{sea}\bfseries\sffamily D01}\enspace\src{Granville_Twists}\hfill{\footnotesize\sffamily\color{quiet}Height input\enspace / \enspace 9 pp.}\par
\vspace{1pt}{\small\raggedright Integral and rational squarefree twist counts, including the finite symmetry factor.\par}\end{minipage}
\par\medskip\noindent\begin{minipage}{\linewidth}
{\color{sea}\bfseries\sffamily D02}\enspace\src{New_Points}\hfill{\footnotesize\sffamily\color{quiet}Height input\enspace / \enspace 11 pp.}\par
\vspace{1pt}{\small\raggedright New points of fixed degree and prescribed permutation groups. The strongest bound has an additional projective input.\par}\end{minipage}
\par\medskip\noindent\begin{minipage}{\linewidth}
{\color{sea}\bfseries\sffamily D03}\enspace\src{Specialization_Fields}\hfill{\footnotesize\sffamily\color{quiet}Height input\enspace / \enspace 14 pp.}\par
\vspace{1pt}{\small\raggedright Distinct fields from covers of source genus at least two, including the explicit regular S3 cover.\par}\end{minipage}
\par\medskip\noindent\begin{minipage}{\linewidth}
{\color{sea}\bfseries\sffamily D04}\enspace\src{Icosahedral_Fields}\hfill{\footnotesize\sffamily\color{quiet}Height input\enspace / \enspace 14 pp.}\par
\vspace{1pt}{\small\raggedright The first icosahedral supply bound, density applications and independent unramified extensions.\par}\end{minipage}
\par\medskip\noindent\begin{minipage}{\linewidth}
{\color{sea}\bfseries\sffamily D05}\enspace\src{Square_Divisors}\hfill{\footnotesize\sffamily\color{quiet}Height input\enspace / \enspace 11 pp.}\par
\vspace{1pt}{\small\raggedright Controlled square factors improve the regular A5 lower exponent from 1/54 to 11/564 up to epsilon.\par}\end{minipage}
\par\medskip\noindent\begin{minipage}{\linewidth}
{\color{sea}\bfseries\sffamily D06}\enspace\src{Small_Twists}\hfill{\footnotesize\sffamily\color{quiet}Mixed\enspace / \enspace 22 pp.}\par
\vspace{1pt}{\small\raggedright Higher-rank exponents, two contrasting curves, a rank-three example and a proposed correction for one point.\par}\end{minipage}

\clearpage
\section*{Computation and source notes}

\noindent We reran the six programs below. The repository includes their source and output. Finite checks distinguish examples and catch normalization errors. They cannot verify a uniform asymptotic or an application of (V).

\capline{The analytic arguments}
\href{https://github.com/pissedmf/box-congruences-and-reciprocal-moments/blob/main/beyond-box-congruences/checks/Pair_Correlation_Checks.py}{\mbox{\src{Pair_Correlation_Checks.py}}} checks finite inequalities and identities used by the revised pair proof. These include a rational test of the sign-rank margin. \href{https://github.com/pissedmf/box-congruences-and-reciprocal-moments/blob/main/beyond-box-congruences/checks/Titchmarsh_Check.cpp}{\mbox{\src{Titchmarsh_Check.cpp}}} computes a truncated Euler product, box counts and residue classes. The classes were requested with the option \texttt{-{}-classes}.

\capline{Fields and twists}
\href{https://github.com/pissedmf/box-congruences-and-reciprocal-moments/blob/main/beyond-box-congruences/checks/S3_Constant.py}{\mbox{\src{S3_Constant.py}}} uses ball arithmetic to enclose the distinct-field coefficient at $22.14908224417917$ with radius below $9\cdot10^{-15}$. \href{https://github.com/pissedmf/box-congruences-and-reciprocal-moments/blob/main/beyond-box-congruences/checks/Icosahedral_Checks.py}{\mbox{\src{Icosahedral_Checks.py}}} and \href{https://github.com/pissedmf/box-congruences-and-reciprocal-moments/blob/main/beyond-box-congruences/checks/Square_Checks.py}{\mbox{\src{Square_Checks.py}}} test polynomial identities, local examples and exponent arithmetic. \href{https://github.com/pissedmf/box-congruences-and-reciprocal-moments/blob/main/beyond-box-congruences/checks/Small_Twists_Checks.py}{\mbox{\src{Small_Twists_Checks.py}}} checks explicit maps, the Frobenius tests and local weights. The programs use Python 3, SymPy, python-flint and a C++17 compiler as indicated in their headers.

Two finite numerical enclosures for the $S_3$ coefficient
enter the Lean estimate as explicit premises. The proof in Lean verifies
how the enclosures and the analytic tail yield the stated error.

\capline{External references for the additional arguments}

The proof sections give references near their applications. Four further references clarify the versions used in the text.

\begin{enumerate}
\item B. Green and I. Z. Ruzsa, \href{https://arxiv.org/abs/math/0505198}{\emph{Freiman's theorem in an arbitrary abelian group}}, Theorem 1.1. This supplies the structured progression covering step.
\item D. McKinnon, \href{https://arxiv.org/abs/1011.5825}{\emph{Vojta's conjecture implies the Batyrev--Manin conjecture for K3 surfaces}}, especially Corollary 4.3. The twist manuscript specifies the form of the reduction it uses.
\item J. Petit, \href{https://arxiv.org/abs/2004.02500v3}{\emph{On the number of quadratic twists with a rational point of almost minimal height}}, version 3, p.~3 and pp.~16--19. The comparison in Chapter~\ref{tw:chapter} concerns that text.
\item P. Salberger, \href{https://doi.org/10.1112/plms.12508}{\emph{Counting rational points on projective varieties}}, Proceedings of the London Mathematical Society 126 (2023), 1092--1133, Theorem 0.5. The estimate on the complement of the lines is the one used in Proposition~\ref{tw:four}.
\end{enumerate}

\end{document}